\documentclass[10pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[letterpaper,textwidth=6.48in,textheight=9.14in,headheight=14pt,headsep=16pt,footskip=28pt]{geometry}
\usepackage{microtype,booktabs,fancyhdr,xcolor}
\usepackage{hyperref}
\pdftrailerid{}
\input{glyphtounicode}
\definecolor{ink}{RGB}{22,55,81}
\definecolor{link}{RGB}{13,77,113}
\newcommand*{\Contributor}{Erdit Hoxha}
\newcommand*{\ContributorORCID}{0009-0002-3463-0775}
\newcommand{\PaperTitle}{A bound below one quarter for the Gaussian Benjamini-Hochberg coefficient}
\hypersetup{colorlinks=true,linkcolor=link,citecolor=link,urlcolor=link,
 pdftitle={\PaperTitle},pdfauthor={\Contributor},
 pdfsubject={Gaussian probability},
 pdfkeywords={multiple testing, Gaussian dependence, false discovery rate, likelihood ratios, Gaussian mixtures, entropy, Gaussian processes}}
\allowdisplaybreaks[1]
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\eps}{\varepsilon}
\newcommand{\dd}{\,\mathrm{d}}
\newcommand{\RR}{\mathbb R}
\newcommand{\FDR}{\operatorname{FDR}}
\newcommand{\FDP}{\operatorname{FDP}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\op}{\operatorname{op}}
\newcommand{\DOI}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\newcommand{\HS}{\mathrm{HS}}

\newcommand{\cA}{\mathcal A}

\newcommand{\cV}{\mathcal V}
\newcommand{\cB}{\mathcal B}
\newcommand{\cL}{\mathcal L}

\newcommand{\one}{\mathbf 1}

\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\Var}{\operatorname{Var}}

\newcommand{\Coeff}{0.2495}
\newcommand{\rNum}{1.168}
\newcommand{\cNum}{0.29475}
\newcommand{\avg}[1]{\left\langle#1\right\rangle}
\newcommand{\cov}{\operatorname{Cov}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\cE}{\mathcal E}
\newcommand{\cR}{\mathcal R}
\newcommand{\Ent}{\operatorname{Ent}}

\newcommand{\Id}{\mathrm{Id}}
\newcommand{\Div}{\operatorname{div}}
\numberwithin{equation}{section}
\hypersetup{bookmarksdepth=2}

\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink}A bound below one quarter for the Gaussian\\[4pt]
Benjamini--Hochberg coefficient\par}
\medskip
{\large\Contributor\par}
{\small\href{https://orcid.org/\ContributorORCID}{ORCID \ContributorORCID}\par}
\medskip{\small AI-generated preprint \enspace$\cdot$\enspace Independent human review pending}
\end{center}

\begin{abstract}
For ordinary Benjamini--Hochberg testing with jointly Gaussian
scores, the false discovery rate is at most
$(\Coeff\,\pi_0+o(1))q\log(1/q)$ as the nominal level $q$
tends to zero. Here $\pi_0$ is the true null fraction.
The bound holds uniformly over finite dimensions, means and
correlation matrices. It applies separately to right-sided
and two-sided tests. The proof exploits the restrictions
that Gaussian alternatives impose on the largest successful
rank. We reduce the contributing ranks to a selection from
a family of Gaussian likelihoods. Two estimates for this
selection use the entropy of a random observation and
the change of a quadratic function of posterior probabilities.
We give integer certificates for the resulting numerical
inequalities. The sharp constant remains open.
\end{abstract}

\section{The upper bound}\label{main:result}
Let $Z\sim N_m(\mu,\Sigma)$ with $\Sigma_{ii}=1$ and $\Sigma$
a correlation matrix. In particular one may require $\Sigma\succ0$.
All estimates below allow singular matrices as well. Use the
same convention for the entire family. Write $\phi,\Phi,Q$
for the standard normal density, distribution function and upper
tail. The observations, nulls and $p$-values are related as follows.
\[
\begin{array}{c|ccc}
 &\text{true null}&p\text{-value}&c_{\rm t}\\ \hline
\text{right-sided}&\mu_i\le0&Q(Z_i)&1\\
\text{two-sided}&\mu_i=0&2Q(|Z_i|)&2
\end{array}
\]
At level $0<q<1/2$ the Benjamini--Hochberg procedure \cite{BH}
chooses the largest $R\ge1$ with at least $R$ values at most
$qR/m$, or zero when no such rank exists. It rejects all
values at most $qR/m$. There are exactly $R$ rejections
by maximality. Write $m_0$ for the number of true nulls and
$V_0$ for the number rejected among them. Set
\[
 \pi_0=m_0/m,\qquad \FDP=\frac{V_0}{R\vee1},\qquad
 \FDR=\E\FDP,\qquad D=\log(1/q).
\]
All logarithms are natural.
\begin{thm}\label{th:testing}
For either convention, uniformly over the preceding choices,
\[
      \FDR\le (\Coeff\,\pi_0+o(1))qD\qquad(q\downarrow0).
\]
\end{thm}
Thus along any sequence with $\pi_0\to p$ the upper limit
of $\FDR/(qD)$ is at most $\Coeff\,p$. For the unrestricted
supremum $S(q)$ over all finite $m$, means and positive-definite
correlation matrices, this gives
$\limsup_{q\downarrow0} S(q)/(qD)\le\Coeff$.
The error term in the theorem is additive in the coefficient.
No assumption is made about how fast $m$ grows.

\paragraph{Context.}
Benjamini and Hochberg \cite{BH} proved the original
independence guarantee. With arbitrary dependence the
harmonic bound of Benjamini and Yekutieli \cite{BY} can
grow with $m$. Lei \cite{Lei} asked for the worst rate in
the Gaussian problem. Wei \cite{Wei} gave a dimension-free
upper bound of order $qD$, and \cite{Hoxha} gives Gaussian
examples attaining that order. Meng \cite{Meng} obtained
the sharp leading coefficient one for the unrestricted envelope
with centered Gaussian true scores and arbitrary alternatives.
Here joint Gaussianity includes the false nulls. It constrains
the way a large true count at one threshold can coexist with
a choice of a different rank at a nearby observation.

\subsection{The three ranges of the selected threshold}
Represent each score on a common standard Gaussian vector $W$.
List one sign in right-sided testing and both signs in
two-sided testing, with the sign included in both the mean
and the loading. Each row is affine,
$f_i(w)=\mu_i+b_i\cdot w$, $\|b_i\|=1$. Write
\[
 N_w(x)=\#\{i:f_i(w)\ge x\},\quad
 K(x)=c_{\rm t}mQ(x)/q,\quad
 \widehat x=Q^{-1}(qR/(c_{\rm t}m)),
\]
with $\widehat x=\infty$ at $R=0$. At most one sign of any
test passes a positive threshold. We have
\begin{equation}\label{main:rank}
 N_W(\widehat x)=K(\widehat x)=R\quad(R>0),\qquad
 N_W(x)<K(x)\quad(0<x<\widehat x).
\end{equation}
Indeed if $N_W(x)\ge K(x)$ then $N_W(x)$ itself is a
successful rank. This argument permits ties. Throughout
the proof an infinite selected threshold contributes zero.

When $m_0>0$, let $\pi$ be uniform on the $c_{\rm t}m_0$ true
signed labels and write $U$ also for a label's unit loading.
Labels retain multiplicity. Write $X_U=U\cdot W$ for
the centered score and $Z_U=X_U-d_U$ for the actual
score, with $d_U\ge0$ in one tail and $d_U=0$ in two tails.
We use the following two measures on labels at $x>0$,
\[
 M_x(U)=\frac{\pi_U}{Q(x)}\ind_{\{X_U\ge x\}},\qquad
 M_x^{\rm act}(U)=\frac{\pi_U}{Q(x)}\ind_{\{Z_U\ge x\}} .
\]
Write $|\mu|$ for total mass. Then
\begin{equation}\label{main:price}
  \FDP=q\pi_0|M_{\widehat x}^{\rm act}|
  \le \min\{1,q\pi_0 M_*\},\qquad
  M_*=\sup_{x\ge0}\frac{\sum_U\pi_U\ind_{\{|X_U|\ge x\}}}{Q(x)}.
\end{equation}
Set the two measures equal to zero at infinity. When using
a likelihood, we distinguish the physical strength $x$ from
its logarithm $t$. In particular
\[
   \mathcal F_x(w)=\sum_U\pi_U e^{xU\cdot w-x^2/2},
     \qquad F_t(w)=\mathcal F_{e^t}(w),\qquad
     H(w)=\log\sup_{x\in\RR}\mathcal F_x(w).
\]
The centered empirical quantities depend on the true
loadings alone. The choice of $\widehat x$ always includes
all rows.

\subsection{Proof of the upper bound using the three ranges}\label{main:proof}
We give the deduction here, so the inputs and their order
of use can be checked independently. The proofs of all the
inputs follow. Write $x_*=\exp(10^{16}D)$.

\begin{proof}[Proof of Theorem~\ref{th:testing}]
Consider any sequence of finite problems with $q\downarrow0$.
It suffices by subsequence selection to take $\pi_0\to p$.
If $m_0=0$ the false discovery proportion vanishes.
For $m_0>0$, integrating \eqref{main:price} by
Lemma~\ref{bg:weak} gives
\[
                \FDR\lesssim q\pi_0(1+D+\log(1/\pi_0)).
\]
This is $o(qD)$ when $p=0$. Henceforth $\pi_0$ is bounded
below by a positive constant.

First, $\E[\FDP\,\ind_{\{\widehat x<x_*\}}]=o(qD)$.
Indeed, by Theorem~\ref{lc:main} the part with
$\widehat x\ge e^{cD}$ in this range is $o(qD)$ for
every fixed $0<c<10^{16}$. If the claim failed, pass to a
subsequence with normalized contribution bounded below.
For each successive $j$ choose a member of this subsequence
with $D$ increasing to infinity and with at least half
that lower bound coming from $\widehat x\le e^{D/j}$.
This contradicts Proposition~\ref{md:main} with $b_D=D/j$
along the new sequence.

Next fix $\eta>0$ small. On the remaining positive ranks
Proposition~\ref{tr:goal} gives an event $A_0$ and a choice
$Y=\log(\widehat x-\log\widehat x)$ on it such that
\[
 \frac{\FDR}{qD}
   \le \frac{\pi_0}D\E[\ind_{A_0} F_Y(W)]+O(\eta)+o(1).
\]
The coefficient in $O(\eta)$ is independent of $\eta$.
When this range is nonempty, $m>1$ for large $D$, and the
physical strength $e^Y$ lies between $Q^{-1}(q/c_{\rm t})$
and $Q^{-1}(q/(c_{\rm t}m))$ by \eqref{bg:mills} and $R\ge1$.
Use the log endpoints of this interval. Move $Y$ to a
fixed point outside it off $A_0$. The height bounds and
\eqref{eq:loss} in Proposition~\ref{tr:goal} hold for this
single choice for every sufficiently small fixed $\rho$
with integer reciprocal. Theorem~\ref{th:location} therefore
bounds the upper limit by $\Coeff\,p+O(\eta)$. Let
$\eta\downarrow0$. This gives the claimed uniform result,
since any violation would produce a sequence with the
coefficient exceeding $\Coeff\,\pi_0$ by a fixed positive amount.
\end{proof}

\clearpage
\subsection{A guide to the proof}\label{main:guide}
The statistical issue is the second half of \eqref{main:rank}.
A large true count is useful only if the chosen rank survives
comparison with every larger rank. For instance, let $y$ be the
cutoff at $w$, take $v>0$ small and suppose another observation
$w'$ has cutoff above $y$. At $y-v/y$ the count at $w'$ must be
strictly less than
\[
                K(y-v/y)=K(y)(1+v+O(v^2+v/y^2)).
\]
This follows from \eqref{bg:mills} for large $y$. If many old
rows still pass and enough new rows enter, the inequality fails.
Parts II--IV turn this comparison into probability estimates.

\medskip
\noindent\textbf{Where each estimate enters}\par
\smallskip
\noindent\begin{tabular}{@{}p{1.36in}p{4.84in}@{}}
\toprule
Sections & Conclusion used in the deduction on page~\pageref{main:proof}\\
\midrule
\ref{sec:location}--\ref{sec:certificate}
 & Under the loss condition \eqref{eq:loss}, Theorem~\ref{th:location}
 bounds the expected selected likelihood divided by $D$.
 It uses only the true loadings and holds for a data-dependent time.\\[3pt]
\ref{ey:sec}--\ref{md:sec}
 & Proposition~\ref{md:main} covers $\widehat x\le e^{b_D}$ when $b_D=o(D)$.
 For the remaining intermediate range, Proposition~\ref{md:levels}
 converts a positive contribution to large smoothed true counts.\\[3pt]
\ref{ct:sec:groups}--\ref{ct:move}
 & Such counts force two ordered observations on one line by
 Proposition~\ref{ct:later}. Lemma~\ref{tr:project} proves this
 comparison for two families of densities and is reused in Part IV.\\[3pt]
\ref{rf:sec}--\ref{lc:sec:contacts}
 & Theorem~\ref{lc:main} rules out this contribution for
 $cD\le\log\widehat x\le10^{16}D$, each fixed $c>0$ in range.
 The local count estimates are assembled in
 Section~\ref{lc:sec:contacts}.\\[3pt]
\ref{tr:transfer}--\ref{tr:density}
 & At $\widehat x\ge x_*$, the retained true mass is bounded
 in expectation using a likelihood at a smaller strength.
 Equation~\eqref{tr:margin} controls true scores near the cutoff.\\[3pt]
\ref{tr:calendar}--\ref{tr:gainsection}
 & If \eqref{eq:loss} fails, a displacement produces additional
 rejections in \eqref{tr:gain}. The last rank comparison contradicts
 \eqref{main:rank}, completing Proposition~\ref{tr:goal}.\\
\bottomrule
\end{tabular}

\paragraph{Which counts are used.}
$K(x)$ is the real-valued count required by the testing line.
$M_x$ and $M_x^{\rm act}$ have weights normalized by $Q(x)$.
The latter gives equality in \eqref{main:price} for every null mean.
The former suffices for its upper estimates in Parts II and III.
Even there the rank is always computed on the original scores.
When observations are assigned to log levels $a$, the cost of
discarding a set in a level is its Gaussian probability times
$e^a$. We add these costs before dividing by $D$.

\paragraph{How to check the coefficient.}
The two inequalities \eqref{eq:proj} and \eqref{eq:target} use the
same count \eqref{eq:I}. Check the entropy sum \eqref{pc:total}
for the first, and the record identity \eqref{eq:record} and
localization \eqref{eq:X}--\eqref{eq:high} for the second.
Section~\ref{sec:certificate} eliminates the count. The only
computer checks concern inequalities in Sections~\ref{sc:sec}
and \ref{sec:certificate}. Appendix~\ref{app:data} gives all
input integers. Constants in order bounds throughout the paper
are independent of dimension and testing configuration unless
explicitly stated.

\paragraph{Limit order.}
For the likelihood estimates first take $D\to\infty$ with
a fixed height mesh, clipping parameter $\rho$ and block length.
Then take $\rho\downarrow0$, let the block length increase and
remove the collars and the mesh as in
Subsection~\ref{sec:activation}. In the application,
Proposition~\ref{tr:goal} must supply the \emph{same} event and
time for every such fixed $\rho$. The tolerance $\eta$ in that
proposition goes to zero last. The small and intermediate range
estimates are separate and use none of these auxiliary limits.

\clearpage
\begingroup
\makeatletter
\renewcommand*\l@section{\@dottedtocline{1}{0em}{2.6em}}
\makeatother
\tableofcontents
\endgroup
\clearpage

\section{Gaussian tools}\label{bg:tools}
All Gaussian spaces in this paper are finite dimensional.
We use ordinary real analysis, probability and stochastic calculus
(in particular Gaussian integration by parts, It\^o's formula,
conditional expectation and stopping of martingales).
We give the specific inequalities used in the proof. Write
$\gamma$ for standard Gaussian probability in the dimension
indicated by the argument, $G\sim\gamma$, and
\[
 P_s f(w)=\int f(e^{-s}w+\sqrt{1-e^{-2s}}\,g)\,\gamma(\dd g),
 \qquad \cL=\Delta-w\cdot\nabla .
\]
The Gaussian formula gives $P_{s+v}=P_sP_v$, invariance and
self-adjointness by exchangeability of a correlated pair.
Differentiation and integration by parts give
$\partial_sP_s f=\cL P_s f$ and
$\int a\cL b\dd\gamma=-\int\nabla a\cdot\nabla b\dd\gamma$.

\subsection{Differentiation and volume}
\begin{lem}\label{bg:area}
A locally Lipschitz map $S$ between Euclidean spaces is
differentiable almost everywhere. In equal dimensions, on
a measurable set $E$ where $S$ is injective, for $h\ge0$
Borel we have
\[
          \int_{S(E)}h(z)\dd z=
          \int_E h(S(w))|\det DS(w)|\dd w.
\]
\end{lem}
\begin{proof}
Work locally on bounded open balls with a Lipschitz bound.
Absolute continuity on lines and Fubini identify the directional
derivative almost everywhere with the corresponding combination
of the distributional partial derivatives, first for each of
a countable dense set of unit directions. At points where
all these identities hold, uniform Lipschitz continuity of
the difference quotients in direction gives differentiability
by finite nets.

In dimension $d$, cube coverings show that null sets have null
images. The images in the formula are measurable by
exhaustion up to a null set by compact sets. Fix $0<\eta<1$.
Partition differentiability points into countably many measurable
pieces on each of which, with one fixed matrix $A$,
\[
  \|DS-A\|_{\op}\le\eta,\qquad
  \|S(w)-S(u)-A(w-u)\|\le 2\eta\|w-u\|.
\]
Indeed approximate $DS$ from a countable net and subdivide
according to a radius $1/n$ of validity of the first order
estimate with error $\eta$ at each base point, then into
sets of diameter below $1/n$.
On the singular part take $A$ singular as well.
The image of the portion in a cube of side $l$ lies in a box
of side lengths $O(l)$ with one side $O(\eta l)$, in axes
adapted to the range of $A$. Summing coverings and sending
$\eta$ to zero gives zero image volume for this part.
On the part where $\|(DS)^{-1}\|_{\op}\le k$ take $\eta<1/(4k)$.
Now $A^{-1}S$ differs from the identity by a function of
Lipschitz constant at most $4k\eta$. A change of this kind
increases outer volume by at most $(1+8\sqrt d\, k\eta)^d$
by cube coverings. Its inverse differs from the identity
by a function of Lipschitz constant at most $4k\eta/(1-4k\eta)$.
Thus volume on each piece changes under $S$ by the factor
$|\det A|(1+O_{k,d}(\eta))$, also valid with the determinant
replaced by its pointwise counterpart in the integral.
Sum by injectivity, then send $\eta$ to zero and $k$ to
infinity. The result for $h$ follows by simple approximation.
\end{proof}

\subsection{Convex sets}
\begin{lem}[Gaussian quantile concavity]\label{bg:ehrhard}
If $C\subset\RR^j\times\RR^d$ is closed and convex, then
\[
      x\longmapsto\Phi^{-1}\big(\Prob\{(x,G)\in C\}\big)
\]
is concave, with endpoints interpreted by limits.
In particular this gives the Gaussian quantile inequality for
convex interpolation of sets.
\end{lem}
\begin{proof}
We prove the assertion for a nonempty set. For $a,b>0$ put
$u_0(x,w)=a-b\,\dist((x,w),C)$ and
\[
 u(t,x,w)=\Phi^{-1}\E\Phi(u_0(x,w+\sqrt t\,G)).
\]
The gradient in $w$ has norm at most $b$ by differentiation
and Jensen, since $\phi\circ\Phi^{-1}$ has derivative
$-\Phi^{-1}$ on $(0,1)$. At $t>0$ the heat equation gives
\[
  2\partial_t u=\Delta_w u-u\|\nabla_w u\|^2.
\]
For two points $z_i=(x_i,w_i)$ and positive weights
$p_1+p_2=1$ set $\bar z=\sum_i p_i z_i$ and
$B=u(t,\bar z)-\sum_i p_i u(t,z_i)$. Write $u_i,u_*,g_i,g_*$
for the values and $w$-gradients at $z_i,\bar z$ respectively.
Since $\nabla_{w_i}B=p_i(g_*-g_i)$,
\[
 (2\partial_t-\Delta_{\rm diag}+\|g_*\|^2)B
      =-\sum_i u_i(g_i+g_*)\cdot\nabla_{w_i}B ,
 \quad
 \Delta_{\rm diag}=\sum_k(\partial_{w_{1k}}+\partial_{w_{2k}})^2.
\]
With $x_1,x_2$ fixed the drift coefficients grow at most
linearly on $0<t\le1$, by the gradient bound and continuity
of the values at the spatial origins. Initial concavity gives
$B\ge0$ at zero. Add $\epsilon e^{Kt}(1+\sum_i\|w_i\|^2)$
to $B$. For $K$ sufficiently large, the operator with
the drift moved to the left is strictly positive on this
sum. The sum grows to positive infinity in space uniformly on
the time interval. A first zero would have nonpositive time
derivative, vanishing spatial gradient and nonnegative diagonal
Laplacian, a contradiction. Send $\epsilon$ to zero.
At $t=1,w=0$ first let $b\to\infty$, then $a\to\infty$.
Dominated convergence proves the claim wherever the quantiles
are finite, and gives the limiting inequalities whenever
the right side is defined. For two compact convex sets
$A,B$ take sections at $0,1$ of the convex hull of
$\{0\}\times A$ and $\{1\}\times B$, then exhaust more
general convex sets from inside. A convex set of positive
measure has interior and null boundary, as seen on rays
from an interior point.
\end{proof}

\begin{cor}[Gaussian translations and sections]\label{bg:anderson}
The section probability in Lemma~\ref{bg:ehrhard} is
log-concave. In particular the probability of a symmetric
convex set translated on a fixed line through the origin,
or its Gaussian section perpendicular to a fixed unit
vector, is even and nonincreasing in absolute displacement.
\end{cor}
\begin{proof}
$\log\Phi$ is increasing and concave by differentiation
(the inequality $(-v)\Phi(v)\le\phi(v)$ for $v<0$ follows by
integration). Compose it with the concave quantile.
Translations are sections of a convex inverse image under
addition. Even log-concavity implies the claimed monotonicity.
\end{proof}

\begin{lem}[Transport to a convex set]\label{bg:contraction}
For closed convex $C$ with $p=\gamma(C)>0$, there exists a
$1$-Lipschitz map $S$ taking $\gamma$ to $\gamma(\cdot\mid C)$.
It takes values in $C$ everywhere. With $e(w)=w-S(w)$,
almost everywhere
\[
  \operatorname{div}e-w\cdot e+
       \tfrac12\big(\|e\|^2+\|De\|_{\HS}^2\big)
              \le\log(1/p).
\]
\end{lem}
\begin{proof}
Set $f_t=P_t(\ind_C/p)$, $t>0$. Then $f_t$ is positive and
log-concave by Corollary~\ref{bg:anderson}. Differentiating
the Gaussian density in the integral gives
$\nabla^2\log f_t\succeq -(e^{2t}-1)^{-1}\mathrm{Id}$.
The remaining term is a positive multiple of the conditional
covariance of the Gaussian noise. For $T>\epsilon>0$ run
\[
            \dot S_s=\nabla\log f_{T-s}(S_s),
     \qquad S_0(w)=w,\quad 0\le s\le T-\epsilon .
\]
The velocity is smooth with uniformly bounded derivative on
this interval, so the flow exists, is invertible and is
$1$-Lipschitz by concavity. Its derivative $A=DS_s$ satisfies
$\dot A=-HA$, with $H=-\nabla^2\log f_{T-s}(S_s)\succeq0$.
The continuity equation for $f_{T-s}\gamma$ holds by the
equation for $P_t$. Equivalently, differentiating the logarithm
shows
\[
 f_{T-s}(S_s(w))\,e^{-\|S_s(w)\|^2/2}\det A
                      =f_T(w)\,e^{-\|w\|^2/2}.
\]
Thus $S_s$ takes $f_T\gamma$ to $f_{T-s}\gamma$.
For the Jacobian we have
\[
 \frac{\dd}{\dd s}\left\{\tr(A-\mathrm{Id})-\log\det A
                 -\tfrac12\|A-\mathrm{Id}\|_{\HS}^2\right\}
 =\tr\!\left(H(\mathrm{Id}-A)(\mathrm{Id}-A)^\top\right)\ge0.
\]
The expression starts at zero. The density identity and
$f_{T-s}\le1/p$ give the claimed inequality for $S_s$ with
an additional $-\log f_T(w)$ on the right.

At $s=T-\epsilon$, take $T\to\infty$, $\epsilon\downarrow0$.
The initial densities converge to one locally uniformly and
in $L^1(\gamma)$, and the final densities converge to $\ind_C/p$
in $L^1(\gamma)$ by Gaussian averaging. Hence the images of
$\gamma$ converge in total variation. The maps have bounded
values at zero by tightness and the Lipschitz bound. Extract
a locally uniformly convergent subsequence. The limit has
the required law, and continuity gives pointwise membership
in $C$. On compact balls derivatives converge weakly in $L^2$
by the uniform bound and distributional convergence. Integrate
the inequalities against nonnegative smooth compactly supported
weights and use weak lower semicontinuity of the squared norm.
This gives the asserted almost everywhere inequality.
\end{proof}

\subsection{Entropy and Gaussian averaging}
For $f\ge0$, put $m(f)=\int f\dd\gamma$ and
$\Ent(f)=\int f\log(f/m(f))\dd\gamma$, zero at zero mass.
We use
\begin{equation}\label{bg:ls}
                \Ent(f)\le \frac12\int
                              \frac{\|\nabla f\|^2}{f}\dd\gamma .
\end{equation}
For smooth bounded $f$ bounded away from zero with bounded
derivative, differentiate $\Ent(P_s f)$. Its negative
derivative is the integral on the right without $1/2$, at
$P_s f$. Since $\nabla P_s f=e^{-s}P_s\nabla f$,
Cauchy--Schwarz bounds that integral by $e^{-2s}$ times
its initial value. Integrate to infinity. The inequality
extends to $f=g^2$ with locally Lipschitz $g$ and finite
Gaussian second moments of $g,\nabla g$, using the bound
$2\int\|\nabla g\|^2\dd\gamma$ on the right. Indeed first
add a small positive constant to the square, then use
smooth approximation of $g$ cut off on large balls, with
cutoff gradient bounded by two. The second moments converge
and the entropy inequality passes by Fatou's lemma since
$x\log x\ge-1/e$.

\begin{lem}\label{bg:concentration}
For a $b$-Lipschitz function $h$ and $s\in\RR$,
$\E e^{s(h(G)-\E h(G))}\le e^{s^2 b^2/2}$. Each one-sided
tail about the mean at $u>0$ is at most $e^{-u^2/(2b^2)}$
when $b>0$.
\end{lem}
\begin{proof}
For $s>0$ and $L(s)=\log\E e^{s h(G)}$, \eqref{bg:ls} gives
$(L(s)/s)'\le b^2/2$. Integrate from zero, use also $-h$,
then optimize the exponential Markov bound.
\end{proof}

\begin{lem}[Forward and reverse hypercontractivity]\label{bg:hyper}
For $s>0,p>1$ and $h\ge0$,
$\|P_s h\|_{1+(p-1)e^{2s}}\le\|h\|_p$ under $\gamma$.
If $G,G'$ are standard Gaussian vectors with joint Gaussian
law and cross covariance $r\,\mathrm{Id}$, $0\le r<1$, then
for measurable $A,B$,
\[
         \Prob(G\in A,G'\in B)^{1-r}\ge\gamma(A)\gamma(B).
\]
\end{lem}
\begin{proof}
Take smooth positive $h$ bounded above and away from zero
with bounded derivatives. For $f=P_s h,\ a=1+(p-1)e^{2s}$
one has
\[
   m(f^a)\frac{\dd}{\dd s}\log\|f\|_a
   =\frac{2(a-1)}{a^2}\Ent(f^a)
             -(a-1)\int f^{a-2}\|\nabla f\|^2\dd\gamma ,
\]
where $\|f\|_a=m(f^a)^{1/a}$ for $a\ne0$, extended by
continuity at zero. Apply \eqref{bg:ls}. The derivative
is nonpositive for $p>1$ and nonnegative for $0<p<1$,
including across $a=0$ by continuity. The first assertion
extends by smoothing, truncation and monotone convergence.
For $0<r<1$ take $p=1-r$, $s=-\log r$, so $a=1-1/r$.
The inequality
$\int g f\dd\gamma\ge\|g\|_p\|f\|_a$ for $g\ge0$
follows by ordinary H\"older applied to $(gf)^p f^{-p}$.
Set $g=\ind_A$ and apply the increasing norm estimate,
then approximate $\ind_B$ by bounded positive smooth inputs
converging almost everywhere, passing in the integrals
and the initial $p$-power. Independence treats $r=0$.
\end{proof}

\subsection{Maxima over strengths}

We record three weak estimates which apply to finite lists with
repeated entries and require no independence of the projections.
Write $\gamma$ for standard Gaussian measure and put
\[
 T_r f(w)=\int f(rw+\sqrt{1-r^2}\,g)\,\gamma(\dd g),
 \qquad 0\le r\le1.
\]
Thus $T_r=P_{-\log r}$ for $r>0$.

\begin{lem}\label{bg:weak}
Let $W\sim\gamma$, and let $\pi$ be a finitely supported
nonnegative measure of mass $p\le1$. For unit loadings define
\[
 M_*=\sup_{x\ge0}\frac{\sum_U\pi_U\ind_{\{|U\cdot W|\ge x\}}}{Q(x)} .
\]
Then $\Prob\{M_*>A\}\le Cp/A$ for every $A>0$.
For arbitrary loadings put
\[
 r_t(v,w)=\exp\{tv\cdot w-t^2\|v\|^2/2\},\qquad
 H(w)=\log\max\left\{1,\sup_{t\in\RR}\sum_v\pi_v r_t(v,w)\right\}.
\]
Then $\Prob\{H(W)>z\}\le2pe^{-z}$ for $z>0$.
Finally for every nonnegative finite even convex $f\in L^1(\gamma)$,
\[
 \Prob\{\sup_{0\le r\le1} T_r f(W)>A\}\le A^{-1}\int f\dd\gamma
 \qquad(A>0).
\]
In particular for $B\ge0$ the integrals of
$M_*\wedge e^B$ and $e^H\wedge e^B$ are $O(1+B)$.
\end{lem}

\begin{proof}
Let $K_0$ be symmetric and convex. Consider nonnegative
even convex functions $f_1,\ldots,f_n$ for which the integrals
over any symmetric convex set are nonincreasing with the index.
Put $K_i=K_{i-1}\cap\{f_i\le A\}$. Telescoping gives
\begin{equation}\label{bg:exit}
 A\gamma\big(K_0\cap\{\max_i f_i>A\}\big)
 \le\sum_i\int_{K_{i-1}\setminus K_i}f_i\dd\gamma
 \le\int_{K_0} f_1\dd\gamma .
\end{equation}
For the likelihood use the sum over both signs of $t$
at increasing nonnegative values of $|t|$. Each term satisfies the
integral comparison by Corollary~\ref{bg:anderson} applied to a
Gaussian translated along a fixed ray. This also permits
different nondecreasing shift lengths for the different labels.
Use the whole space as $K_0$ and take increasing finite grids
with dense union.

For the empirical estimate, at $x\ge2$ let $h=x-1/x$ and take
\[
 f_x(w)=\sum_U\pi_U\frac{(|U\cdot w|-h)_+}{\E(|Z|-h)_+},
 \qquad Z\sim N(0,1).
\]
The Gaussian section of a symmetric convex set at $U\cdot W=s$
is even and nonincreasing for $s\ge0$ by log concavity
(Corollary~\ref{bg:anderson}). The law of $|Z|$ weighted by
$(|Z|-h)_+$ and normalized is stochastically increasing in $h$,
since the density ratio for larger $h$ is nondecreasing on
the old support. Thus \eqref{bg:exit} applies on increasing grids
of $x$. Integration by parts in the standard normal density $\phi$
gives
\begin{equation}\label{bg:mills}
 \frac{x}{1+x^2}\phi(x)\le Q(x)\le\frac{\phi(x)}x
 \quad(x>0),\qquad
 \E(Z-h)_+\le\frac{\phi(h)}{h^2}\quad(h>0).
\end{equation}
Indeed $Q(x)=\phi(x)/x-\int_x^\infty\phi(v)/v^2\,\dd v$,
and $\phi(h+v)\le\phi(h)e^{-hv}$ for $v\ge0$.
Consequently $\E(|Z|-h)_+\le C Q(x)/x$ and $f_x$ dominates
the empirical ratio up to a constant. Use continuity of $f_x$
and the deterministic bound $p/Q(2)$ at $x<2$.

For the last assertion, first take $f$ Lipschitz. We show that
\begin{equation}\label{bg:restricted}
       \int_K\cL g\,\dd\gamma\ge0
\end{equation}
for smooth convex $g$ with bounded first and second derivatives
and symmetric convex $K$ of positive Gaussian measure.
We can close $K$, since its boundary is null. Indeed
$K$ contains a full dimensional simplex, and any strict
contraction of its closure about an interior point lies
in the interior. Apply this on bounded balls about that
point and let the contraction factors increase to one. Use the
$1$-Lipschitz map $S$ of Lemma~\ref{bg:contraction}
carrying $\gamma$ to the normalized restriction to $K$.
For Lipschitz scalar $a,b$ the covariance identity
\[
 \Cov(a(W),b(W))=
      \int_0^1\E\big[(T_r\nabla a)(W)\cdot\nabla b(W)\big]\dd r
\]
follows by differentiating $\int (T_r a)b\dd\gamma$ and
Gaussian integration by parts, first after smooth convolution
and then by dominated convergence. Apply this to each component
of $S$ and $\nabla g(S)$, using $\E S(W)=0$. In the resulting
trace the Hessian of $g$ at $S(W)$ is multiplied by a product
of $DS(W)$ and $(T_r DS)(W)^\top$ of operator norm at most one.
Positivity of the Hessian bounds the trace above by $\Delta g(S(W))$,
proving \eqref{bg:restricted}. For $0<r<1$, $g=T_r f$
has the required regularity by Gaussian smoothing, and
$r\,\partial_r T_r f=-\cL T_r f$ by differentiation.
Apply \eqref{bg:exit} on increasing grids and use continuity.
For general $f$, approximate increasingly by the maxima of
zero, finitely many supporting affine functions at a countable
dense set, and their reflections. Local boundedness of the
slopes on compact sets gives pointwise convergence. Monotone
convergence and commutation of the two suprema prove the claim.
The last estimates follow by integrating the weak bounds.
\end{proof}

\subsection{Jacobians of short displacements}
For a map $S$ let $J_\gamma S$ denote the absolute Jacobian
multiplied by $\exp((\|w\|^2-\|S(w)\|^2)/2)$. Write
$\operatorname{div}_\gamma v=\operatorname{tr} Dv-w\cdot v$.
For $|\lambda|\|Dv\|_{\op}\le1/2$ the series for the log
determinant gives
\begin{equation}\label{tr:taylor}
 \left|\log J_\gamma(I+\lambda v)-\lambda\operatorname{div}_\gamma v\right|
          \le\lambda^2(\|Dv\|_{\HS}^2+\|v\|^2),
\end{equation}
using $|\operatorname{tr} B^j|\le\|B\|_{\HS}^2\|B\|_{\op}^{j-2}$
for $j\ge2$. Here $I$ denotes the identity map.
For closed convex $C$ of Gaussian probability at least
$e^{-a D}$, $a=3$ or $4$, use the $1$-Lipschitz
map $S$ with values in $C$ from Lemma~\ref{bg:contraction}.
For $e=I-S$ it gives
\begin{equation}\label{tr:reference1}
 \operatorname{div}_\gamma e+R_e/2\le aD,\qquad
                    R_e=\|De\|_{\HS}^2+\|e\|^2
\end{equation}
almost everywhere. Since $\operatorname{Lip}(e)\le2$,
$I+\lambda e$ is a bijection with $2$-Lipschitz inverse
for $|\lambda|\le1/4$ by iteration in the inverse equation.
In particular,
\begin{equation}\label{tr:tail}
 \begin{gathered}
 \gamma\{|\operatorname{div}_\gamma e|+R_e>x\}\le e^{C'D-c'x},\\
                 \log J_\gamma(I+\lambda e)\le aD\lambda-\tfrac14\lambda R_e
                   \quad(0\le\lambda\le1/4).
 \end{gathered}
\end{equation}
The second inequality follows directly from \eqref{tr:taylor}.
For the first use $\lambda=-1/8$ in \eqref{tr:taylor},
so the log Jacobian is at least
$c'(|\operatorname{div}_\gamma e|+R_e)-C'D$
by \eqref{tr:reference1}. Its exponential integrates to
one by Lemma~\ref{bg:area}. In using this change of variables
or any other below, a Lipschitz bound on the set of
injectivity suffices for integration there.

\subsection{A weighted estimate on translated observations}

Let $\pi$ be a finite
subprobability of mass $p$, and for each label $v$ let
$R_v$ be positive and log convex, with $\int R_v^2\dd\gamma\le C$
and $\log R_v$ of at most quadratic growth, the growth constant
allowed to depend on the data. For $I=[r,Ar]$, $r>0$,
$1<A<\infty$, put
\[
              \Psi_t(w)=\sum_v\pi_v r_t(v,w)R_v(w-tv).
\]
For $B\ge0$ we have
\begin{equation}\label{tr:weighted}
 \E\big(\min\{e^B,\sup_{t\in I}\Psi_t(W)\}-1\big)_+
                                          \le C' p(1+B),
\end{equation}
where $C'$ depends only on $A,C$. To see this put
$Z_t=\log\max\{1,\sup_{r\le u\le t}\Psi_u\}$. This is
convex in space by H\"older's inequality and nondecreasing
in $t$. It is locally Lipschitz jointly, since the functions
maximized are locally Lipschitz on compact time intervals.
Where its time derivative is positive, $e^{Z_t}=\Psi_t$.
The increase in $\E e^{\min(B,Z_t)}$ over $I$ is therefore
\[
   \sum_v\pi_v\E_G\left[R_v(G)
       \int_I\ind_{\{Z_t(G+tv)<B\}}(\partial_t Z_t)(G+tv)\dd t
                       \right],\qquad G\sim\gamma .
\]
This follows by translating in the integral at each time.
Along this path $v\cdot\nabla Z_t(G+tv)\ge-Z_{Ar}(G)/t$
by convexity. Integrating the total derivative of the
clamped function thus bounds the inner integral by
$B+(\log A)Z_{Ar}(G)$. The chain rule holds almost
everywhere for almost every path by translation and
Fubini. At level sets the derivative of a Lipschitz
function on a line vanishes almost everywhere.

The initial excess above one costs $O(p)$. For $p>0$ put
$M=p^{-1}\sum_v\pi_v\E[R_v(G)Z_{Ar}(G)]$, finite by the
growth and moment assumptions. The preceding argument gives
$\Prob(Z_{Ar}>B)\le C'e^{-B}(1+B+M)$ for $B\ge1$.
Integrating this tail after $2\log(2+M)$ yields
$\|Z_{Ar}\|_{L^2(\gamma)}\le C'(1+\log(2+M))$.
By Cauchy--Schwarz $M\le C'(1+\log(2+M))$, so $M$
is bounded, proving \eqref{tr:weighted}.

\subsection{A Gaussian product bound}
For unit vectors $e_i$, let $I_i$ be indicators depending only on
$e_i\cdot Z$ with $Z$ a common standard Gaussian vector. For $p_i\ge0$,
$A>0$ and $\sum_i p_i e_i e_i^\top\preceq A\,\mathrm{Id}$,
\begin{equation}\label{ey:bl}
 \E\exp\left(t\sum_i p_i I_i/A\right)\le
 \exp\left((e^t-1)\sum_i p_i\E I_i/A\right)\qquad(t\in\RR).
\end{equation}
Indeed put $c_i=p_i/A$ and
$P_s f(y)=\E f(e^{-s}y+\sqrt{1-e^{-2s}}\,Z_1)$ with $Z_1$ standard
normal in one dimension. Start with smooth bounded positive $f_i$
bounded away from zero, with bounded derivatives. Differentiate the
Gaussian integral of $\prod_i(P_s f_i(e_i\cdot Z))^{c_i}$.
Since $\partial_s P_s f=(P_s f)''-y(P_s f)'$, Gaussian integration by
parts gives the integral of that product times
$\sum_i c_i h_i^2-\|\sum_i c_i h_i e_i\|^2\ge0$, where
$h_i=(\log P_s f_i)'(e_i\cdot Z)$. The sign follows from the matrix
assumption. Let $s$ tend to infinity, approximate
$f_i=\exp(t I_i)$ by uniformly bounded smooth positive functions
converging almost everywhere and use $1+a\le e^a$.

\subsection{A covering bound for nearly opposite slopes}

\begin{lem}\label{sg:cover}
For a nonempty compact family of pairs $(f_i,g_i)$ of affine
functions on a Euclidean space, write $F=\max_i f_i$,
$G'=\max_i g_i$. Suppose the sums of the slopes in each pair
have norm at most $\delta$. Let $B\ge1$, $b\in\RR$,
$\zeta>0$, and $\zeta\ge C_0\delta$ for a sufficiently large
absolute $C_0$. There is a deterministic list of first slopes
with log cardinality at most
\begin{equation}\label{sg:opp}
 C\left(1+\frac{((\E_\gamma F+\E_\gamma G'-b)_+
                              +\delta\sqrt B)^2}{\zeta^2}\right)
\end{equation}
such that, except with Gaussian probability $e^{-B}$, the first
slope of every pair with $f_i+g_i\ge b$ lies within $\zeta$ of
the list.
\end{lem}

\begin{proof}
Start with a finite family. Select a qualifying pair at a point
$X$ of any law bounded by $e^B\gamma$, allowing randomization.
Write $U,H$ for the half-difference and sum of its slopes. The symbols
$H,B,X$ are local to this proof. We will cover half of the
distribution of $U$ by a deterministic list. Work with natural
logarithms, writing $h(J)$ for the entropy of a finite label
and $I$ for mutual information, the relative entropy of the joint
law against the product. We use the chain rule obtained by
factoring densities. In particular information decreases on
passing one variable through a channel conditionally independent
of the other, by expanding the information with both input and
output in the two orders.

\paragraph{A simultaneous Gaussian coupling.}
For nested finite labels $J_j$, each a function of the next,
there are coupled vectors $W_j$ with law $\gamma$ given $J_j$,
such that for all nonnegative $c_j$,
\begin{equation}\label{sg:nest}
 \E\left\|\sum_j c_j(X-W_j)\right\|^2
 \le 2\sum_{j,k}c_jc_k(B+h(J_{\min(j,k)})).
\end{equation}
In fact take $X_s=sX+B_s^\circ$, $0\le s\le1$, using an
independent standard Brownian bridge from zero to zero.
Given $J_j$, the path law relative to Brownian motion has
density $f(X_1)$ for the corresponding conditional density
$f$ of $X$ relative to $\gamma$. This $f$ is bounded since
the label is finite. Up to $s<1$ the density is
$D_s(X_s)=\int f(X_s+\sqrt{1-s}\,z)\dd\gamma(z)$.
The conditional drift is
\[
 u_j(s)=\nabla\log D_s(X_s)
       =\frac{\E[X\mid J_j,(X_v)_{v\le s}]-X_s}{1-s}.
\]
The identity follows by differentiating the Gaussian kernel,
and the drift follows by conditioning the bridge increments
given the endpoint. Thus $X_s-\int_0^s u_j(v)\dd v$ is Brownian
conditionally on $J_j$, by its martingale property and bracket.
Indeed for any such continuous martingale $M$ starting at zero
with bracket $sI$, It\^o's formula makes
$\exp(i z\cdot M_s+s\|z\|^2/2)$ a martingale on bounded time
intervals. Conditional characteristic functions then give
independent standard Brownian increments.
Under Brownian motion, It\^o's formula for $D_s\log D_s$
gives the conditional expected energy through $s$, divided by
two, as the relative entropy through $s$. One may apply this
first to $(D_s+\varepsilon)\log(D_s+\varepsilon)$ and let
$\varepsilon\downarrow0$, since $D_s$ is bounded and the
second derivatives increase. By Jensen the entropy is at most
that of the endpoint. Averaging the labels gives
\[
 \E\int_0^1\|u_j(s)\|^2\dd s\le2(B+I(X;J_j))\le2(B+h(J_j)).
\]
Take $W_j=X-\int_0^1u_j(s)\dd s$ by continuity. For $j\le k$,
conditioning $u_k(s)$ on the path through $s$ and $J_j$ gives
$u_j(s)$. Cauchy--Schwarz in time followed by expanding the
square proves \eqref{sg:nest}.

\paragraph{Splitting the slopes.}
Fix $T>0$ and put $T_j=2^j T$. Construct nested partitions
$J_j$ of $V=(U,H)$ as follows. Start with a trivial partition
at a sufficiently negative index. At scale $T_j$ within any
cell split off a subset of relative mass $0<p\le1/2$ if
its mean differs from the cell mean by more than
$\sqrt{\log(1/p)/T_j}$. Continue until no split is possible.
The starting index may be chosen so its trivial partition
already satisfies the stopping condition. Stop at a positive
index where $J_j$ determines $V$, possible by finite support.
Put
\[
 M_j=\E[U\mid J_j]-\E[U\mid J_{j-1}],\quad
 e_j=\E\|M_j\|^2,\quad h_j=h(J_j)
\]
and define $b_j$ as $e_j$ with $H$ in place of $U$. Then
\begin{equation}\label{sg:split}
 h_j-h_{j-1}\lesssim T_j(e_j+b_j),\qquad
                                  \sum_j b_j\le\delta^2 .
\end{equation}
Indeed each conditional entropy increase is $O(p\log(1/p))$,
and mean increments are orthogonal across successive splits.

After centering in a parent cell $J_{j-1}$, any unit projection
$Y$ of $V$ satisfies $\log\E e^{tY}\le C t^2/T_j$ there.
For $u\ge1/\sqrt{T_{j-1}}$ the upper tail at $u$ has mass
at most $1/2$, since otherwise its complement would force a
split by centering and $p\sqrt{\log(1/p)}<1/2$.
The stopping condition then bounds the tail by $e^{-T_{j-1}u^2}$,
and likewise for $-Y$. For an independent copy $Y'$, integration
gives $\E(Y-Y')^{2k}\le k!(C/T_j)^k$. Use Jensen and the even
series for $\E e^{t(Y-Y')}$ to obtain the asserted bound.
In particular for any vector $R$ in this conditional law,
\begin{equation}\label{sg:subg}
 \big|\E[(V-\E V)\cdot R]\big|
          \le C\sqrt{I(V;R)\E\|R\|^2/T_j}.
\end{equation}
Indeed condition on $R$ and apply Jensen with the change of
density to the exponential test in the direction of the mean
shift. Optimizing $t$ bounds the shift by $C/\sqrt{T_j}$ times
the square root of the conditional relative entropy. Average
by Cauchy--Schwarz.

\paragraph{Comparing the two maxima.}
Apply \eqref{sg:nest} to these partitions. For one small
absolute $c>0$, at every scale,
\begin{equation}\label{sg:cgain}
 c\sqrt{T_j}\,e_j\le
   L+\E[H\cdot(X-W_j)],\qquad
                 L=(\E_\gamma F+\E_\gamma G'-b)_+ .
\end{equation}
To prove this, condition on a parent cell. Then $M_j$ is
centered and independent of $W_j$. For either sign take a
Brownian motion $N_s$ ending at $W_j$ at time one by adding
a fresh bridge. It is independent of $M_j$ in this cell.
With $t=c\sqrt{T_j}$ observe $Y_s=N_s\pm tsM_j$ and put
$P_s=\E[M_j\mid Y_s]$. The current value suffices for this
conditional mean given the whole past, by the Gaussian
likelihood. Thus $Y_s\mp t\int_0^s P_v\dd v$ is a continuous
martingale with bracket $s\,\mathrm{Id}$, so
$W_\pm=W_j\pm tM_j\mp t\int_0^1P_s\dd s$ is standard Gaussian.

Draw a copy $M'$ from the posterior given $Y_s$ independently
of all other variables given that observation. In the parent
cell, writing $e=\E\|M_j\|^2$, we have
\[
 I(V;M')\le I(Y_s;M')=I(Y_s;M_j)\le st^2 e/2.
\]
For the last step compare the conditional Gaussian output
given $M_j$ to $N(0,s\,\mathrm{Id})$ and drop the nonnegative
relative entropy of the output marginal. Thus
$|\E U\cdot P_s|=|\E U\cdot M'|\lesssim te/\sqrt{T_j}$
by \eqref{sg:subg} with $(M',0)$, and likewise for $H$.
This step permits arbitrary dependence of $W_j$ on the
original pair within a child cell.

Evaluate the first maximum at $W_+$ and the second at $W_-$,
using the original selected index at both. Average over the
parents. Relative to the sum of the two affine functions at
$X$, which is at least $b$, the change in expectation is
\[
   \E[H\cdot(W_j-X)]+2t e_j+O(t^2 e_j/\sqrt{T_j}),
\]
since the slopes are $U+H/2,-U+H/2$ and
$\E U\cdot M_j=e_j$.
Taking $c$ small proves \eqref{sg:cgain}.

\paragraph{Summation.}
By \eqref{sg:nest}, the last term of \eqref{sg:cgain} is
at most $\delta\sqrt{2(B+h_j)}$. Put $L_*=L+\delta\sqrt B$.
Summing \eqref{sg:split} up to zero yields
\[
 h_0\lesssim (L_*+\delta\sqrt{h_0})\sqrt T+\delta^2 T,
 \qquad h_0\lesssim L_*\sqrt T+\delta^2T.
\]
For $j>0$ sum \eqref{sg:cgain} after dividing by $\sqrt{T_j}$,
retaining the sign of its last term. Write
$V_*=\sum_{j>0}e_j=\E\|U-\E[U\mid J_0]\|^2$.
By \eqref{sg:nest}, geometric summation and \eqref{sg:split},
\[
 \E\left\|\sum_{j>0}\frac{X-W_j}{\sqrt{T_j}}\right\|^2
 \lesssim \sum_{j>0}\frac{B+h_j}{T_j}
 \lesssim \frac{B+h_0}T+V_*+\delta^2.
\]
Thus $V_*\lesssim L/\sqrt T+
\delta\sqrt{(B+h_0)/T+V_*+\delta^2}$, giving
$V_*\lesssim L_*/\sqrt T+\delta^2$ by the bound on $h_0$.

Choose $\sqrt T=C_1(L_*+\zeta)/\zeta^2$ with $C_1$ sufficiently
large and then $C_0$ sufficiently large. We get $V_*\le
\zeta^2/64$ and $h_0\lesssim1+L_*^2/\zeta^2$. Keep the cells
of mass at least $e^{-4(h_0+1)}$ and their means of $U$.
Markov's inequality on log reciprocal mass and on squared
error shows this deterministic list covers at least half of
the law of $U$ within $\zeta/4$. The first slopes are therefore
covered within $\zeta/2$. The list size is bounded by some
integer $M$ with $\log(2M)$ bounded by \eqref{sg:opp}.

If no list of at most $2M$ first slopes works, sample a
Gaussian point conditional on the presence of a qualifying
index farther than $\zeta$ from all slopes already selected.
This event has probability above $e^{-B}$. Append the first
such slope in a fixed order and repeat up to $2M+1$ samples.
Take a uniformly random one of the resulting pairs. Its point
law is bounded by $e^B\gamma$. Yet every deterministic ball
of radius $\zeta/2$ contains at most one of the slopes in
each realization. A list of length $M$ cannot cover half
this law, a contradiction.

For a compact family take increasing finite subsets dense
in the family, using threshold $b-\zeta$. The same size
bound holds up to an absolute constant. Pad by repetitions
and take a convergent subsequence of lists. A full-family
failure for the limiting list gives a failure on every
sufficiently late subset by the strict distance test and
the relaxed threshold. Fatou's lemma finishes the proof.
The events are measurable since a strict distance test is
a countable union of closed tests on a compact index space.
\end{proof}

\subsection{A projection estimate for data-dependent weights}

We will use the following observation in three different ranges.
A tuple of draws from a selected distribution has a random span.
An estimate on fixed spans suffices if we charge tuples before
the selection is made.

\begin{lem}\label{bg:tuples}
Let $G$ be standard Gaussian. Fix vectors $v_i$ in the unit ball,
caps $c_i\ge0$ on this finite list, $s>1$, and $\delta>0$. Suppose
\[
        r=s\exp((1-s^2)/2)\sum_i c_i<1 .
\]
Except with probability at most $r^2/(\delta(1-r))$, the following
holds for every probability vector $p_i\le c_i$ and integer $n\ge2$.
Write $B=\sum_i p_i v_i$, $N=\sum_i p_i v_i v_i^\top$, and
$L=\max_{p_i>0}|v_i\cdot G|/s$. For the eigenvalues $\lambda_j$ of $N$,
\begin{equation}\label{bg:tuple}
 \sum_j\frac{(n-1)\lambda_j^2}{2+(n-1)\lambda_j}
       \le 2(1-B\cdot G/s)+n\|B\|^2+2Ln\delta .
\end{equation}
The left side is at least $\frac15\sum_j\lambda_j\min(1,n\lambda_j)$.
\end{lem}
\begin{proof}
For a fixed ordered tuple of $n$ rows, repeats allowed, the squared
projection of $G$ on their span exceeds $ns^2$ with probability
at most $(s\exp((1-s^2)/2))^n$. Use the Gaussian square moment
generating function at $(1-s^{-2})/2$ on at most $n$ coordinates.
Sum the bad indicators times the products of the caps over tuples
and $n\ge2$. Its expectation is at most $r^2/(1-r)$. Off the stated
exception every law $p^{\otimes n}$ thus assigns bad tuples mass
at most $\delta$, even if $p$ was chosen using $G$.

Fix such $G,p,n$. For independent draws $U_j$ of vectors under $p$,
put $D_j=U_jU_j^\top$, $T=(2I+(n-1)N)^{-1}$ and
\[
 V=\frac1n\sum_{j=1}^n\left(U_j-D_j T\sum_{l\ne j}(U_l-B)\right).
\]
Then $\E V=B$ and $n\E\|V-B\|^2\le2\tr(TN)$. Indeed
\[
 n(V-B)=2\sum_j T(U_j-B)-\sum_{j\ne l}(D_j-N)T(U_l-B).
\]
Each pair term has zero conditional mean given either argument,
so the two sums are orthogonal in expectation. In the second
squared norm only identical or reversed ordered pairs contribute.
Use Cauchy--Schwarz for reversals, $\E(D_j-N)^2\preceq N$ since
$\|U_j\|\le1$, and $\Cov(U_j)\preceq N$. After division by $n$
the bounds sum to $4\tr(T^2N)+2(n-1)\tr(T^2N^2)=2\tr(TN)$.

On good tuples $2V\cdot G/s\le1+n\|V\|^2$ by projection.
Always $|V\cdot G|/s\le nL$, as each coefficient inside the
average has magnitude at most $1+(n-1)\|T\|_{\mathrm{op}}\,2\le n$.
Average and use $\tr N\le1$. This gives \eqref{bg:tuple} since
the left side is $\tr N-2\tr(TN)$. The last assertion follows
from $n-1\ge n/2$.
\end{proof}

\part{Selection from a family of likelihoods}

\section{An inequality for selected likelihoods}\label{sec:location}
We first solve a selection problem that will be used at large
physical thresholds. In Sections~\ref{sec:location}--\ref{sec:certificate}
the time coordinate of a likelihood is always a logarithm.
Let $\pi$ be a finitely supported probability on the unit
sphere. With $P_s,\cL$ of Section~\ref{bg:tools} put
\[
 F_t(w)=\int e^{e^t a\cdot w-e^{2t}\|a\|^2/2}\pi(\dd a),
 \quad L_t=\log F_t,\quad
 H(w)=\sup_{t\in\RR}\max\{0,L_t(w),L_t(-w)\}.
\]
Then $P_sF_{t+s}=F_t$ for $s\ge0$ and
$(\partial_t+\cL)F_t=0$. The function $H$ is even and convex
by H\"older's inequality and
$\gamma\{H>z\}\le 2e^{-z}$ for $z>0$ by Lemma~\ref{bg:weak}.

Fix deterministic endpoints $l_0<l_1$ on the log scale.
Let $W\sim\gamma$ and let $Y$ be a selected \emph{log}
strength, which can use additional randomness.
Throughout the likelihood theorem $D\to\infty$ and
the space, prior, endpoints and selection may depend on $D$.
Put
\[
 \cE=\{l_0\le Y\le l_1,\ H(W)\le D+\sqrt D,\
                        L_Y(W)\ge\sqrt D\},
 \qquad M_D=D^{-1}\E\ind_{\cE}F_Y(W).
\]
One may restrict to a smaller event by moving the selection
outside the interval on its complement. Use a single selection sequence for all sufficiently small
fixed $\rho>0$ with integer reciprocal, including $\rho/2$
when needed. On $\cE$ put
\[
 \ell_0=\rho D\left\lfloor L_Y(W)/(\rho D)\right\rfloor,\qquad
 d_Y=\lceil e^{\ell_0}\rceil e^{-(1+8\rho)D}.
\]
Take $b(Y)$ to be the second grid point strictly after $Y$
on the grid of spacing $d_Y$ starting at $l_0$ and
continuing indefinitely, including beyond $l_1$.
Thus $b(Y)-Y\in[d_Y,2d_Y]$. The hypothesis is
\begin{equation}\label{eq:loss}
 \E\ind_{\cE}
 P_{b(Y)-Y}\!\left[(F_{b(Y)}-e^{(1+\rho)D})_+\right](W)=o(D).
\end{equation}
Thus the positive part is taken before averaging. An
integrand multiplied by an event indicator is understood to
be zero outside that event. The weak bound implies $M_D=O(1)$.

\begin{thm}\label{th:location}
Under \eqref{eq:loss}, $\limsup M_D\le\Coeff$.
\end{thm}

\subsection{How the two estimates fit together}
We shall use the same number $I\in[0,1]$ in two estimates
for any limiting mass $M$. It is a normalized expected count
of log heights reached after a sufficiently long interval
of increase, defined precisely in \eqref{eq:I}. The first
estimate is
\begin{equation}\label{eq:proj}
            2M\le C_*\big(r_*(1-I)+1/r_*\big),
            \qquad C_*=\cNum,\quad r_*=\rNum .
\end{equation}
We prove this in Sections~\ref{sc:sec} and \ref{sec:predict}.
The first bounds maxima of Gaussian averages on a range of
scales. The second applies it after conditioning on an earlier
observation. A random time chosen by placing marks on the
observation path gives one entropy budget for all these estimates.

For the second estimate we work directly with the marginal
$F_t$. Given $w$, the posterior weights of $v=e^t a$ are
proportional to $e^{v\cdot w-\|v\|^2/2}\pi(\dd a)$.
If all pairwise inner products of these vectors are nonnegative,
a typical field in the proof is the minimizer $z$ of
\[
                \avg{(1-v\cdot z)_+^2}+\lambda\|z\|^2
\]
under the posterior, for $\lambda\ge1$. We use a dual
formulation that allows arbitrary signs. Its value provides
a bounded function of the posterior, whose change along
the observation path controls derivatives of $z$. Integrating
in the penalty parameter gives a time estimate at many
scales simultaneously. An integration by parts relates
these fields to the running maximum of the original likelihood,
and yields
\begin{equation}\label{eq:target}
        \frac{1-I}2\ \ge\ \tau I+(\bar\alpha-\tau)M,
        \qquad \bar\alpha\ge2.22345,\qquad \tau=-5.72597.
\end{equation}
The numerical input for this estimate is checked in
Section~\ref{sec:certificate}. The gain over using
\eqref{eq:proj} alone comes from forcing a difference between
$I$ and $M$ when $M$ is large.

\section{Observation paths and the count of heights}\label{sec:path}

Write $\avg{\cdot}$ for posterior averaging, using independent
posterior draws for distinct indices inside the brackets. Put
\[
 b=\nabla L_t=\avg{v},\quad X=\|b\|^2,\quad
 Q_t=\nabla^2 L_t=\cov(v\mid w)\succeq0,\quad
 \cA=\partial_t+\cL+2b\cdot\nabla .
\]
The vector $b$ here is distinct from the grid point $b(Y)$.
Use $\E_t g=\int F_t g\dd\gamma$. In particular
$\partial_t\E_t g=\E_t\cA g$.

\subsection{The tilted path}
Draw $a\sim\pi$ and an independent stationary centered
Ornstein--Uhlenbeck process $(Z_t)$ of covariance
$e^{-|t-s|}\mathrm{Id}$. Use the process
\[
                          W_t=Z_t+e^t a .
\]
This coupling is auxiliary. The selected observation $W$
in the theorem retains its original law. The one-time
law of $W_t$ is $F_t\gamma$. Given $W_t$, the history is
the centered backward process, independent of $a$ and of
the future. Indeed for each label the shift at an earlier
$s$ is $e^{s-t}$ times the shift at $t$. In particular, the
posterior of $a$ given observations through $t$ depends only
on $W_t$. The law of the observed path through $t$ relative
to the centered law has density $F_t(W_t)$.

Use the same notation $L_t,X_t$ for evaluations along this
path when no confusion results. The observation filtration
and the full filtration including $a$ give respectively
\begin{equation}\label{eq:drift}
 \dd L_t=X_t\dd t+\dd M_t^{(1)}
        =(2e^t b_t\cdot a-X_t)\dd t+\dd M_t^{(2)} ,
 \qquad \dd\langle M^{(j)}\rangle_t=2 X_t\dd t .
\end{equation}
These follow from It\^o's formula with drift $-W_t+2e^t a$
and its projection $-W_t+2b_t$. Thus the observed
space-time generator is $\cA$. All formulas may start
at $-\infty$ with $L_{-\infty}=0$, since $X_t\le e^{2t}$
and $e^t\|W_t\|\to0$ there almost surely by the Gaussian
second moment for the maximum on a unit interval and
Borel--Cantelli. Denote first passage through height $a_0>0$
by $T(a_0)$, set to infinity if missing. Conditional on
a finite first passage, a later drop below $a_0-x$ has
probability at most $e^{-x}$ by the martingale $1/F_t(W_t)$.
Almost surely $L_t\to\infty$ as $t\to\infty$,
since the summand of the sampled label alone has logarithm
$\log\pi_a+e^{2t}/2+e^t a\cdot Z_t$ and
$e^{-t}\|Z_t\|\to0$ by the same unit interval argument.

For $B_1<B_2$ and any observation stopping time, the expected
subsequent occupation
\begin{equation}\label{eq:occupation}
         \int X_t\ind_{\{B_1\le L_t\le B_2\}}\dd t
\end{equation}
conditional on the observation history is at most $B_2-B_1$.
Indeed the function
\[
 f(x)=\int_{B_1}^{B_2}\min(1,e^{y-x})\dd y
\]
satisfies $0\le f\le B_2-B_1$ and
$f'+f''=-\ind_{(B_1,B_2)}$ off the endpoints. Apply
\eqref{eq:drift} and use the zero occupation of individual
levels in quadratic variation. The function has continuous
first derivative, so there is no local time correction.
Integrating twice in increasing time gives a second moment
bound of $2(B_2-B_1)^2$. For $A\ge0$ apply the same
argument to $f_A(x)=(A-x+1)\ind_{\{x\le A\}}+
e^{A-x}\ind_{\{x>A\}}$. Its derivative is bounded by
one in absolute value and $f_A\ge0$. Apply the identity
on finite intervals, then exhaust the line using
$L_t\to0$ in $L^1$ as $t\to-\infty$ and monotone convergence.
Thus $\E\int_{\RR} X_t\ind_{\{L_t\le A\}}\dd t\le A+1$,
in particular $\E\int_{-\infty}^{T(D)}X_t\dd t\le D+1$.

\subsection{Persistence of large gradients}

Consider finitely many deterministic heights with gaps
proportional to $D$. With probability tending to one, after
the first of them is reached, all subsequent levels are
reached, with no drops of any fixed positive multiple of $D$
below levels already reached. On a gap from time $s$ to time $t$
between two such hits with height difference $H$ we have
\begin{equation}\label{eq:gap}
  \int_s^t X_r\dd r=H+o(D),\qquad
  X_u\ge \frac{H}{8\min(1,t-s)}\quad(u\ge t)
\end{equation}
outside an event of probability tending to zero. We allow
$s=-\infty$ at height zero. In this subsection only,
$H$ denotes a height difference.

Here are details, including a variant for large values on
part of a gap. The integrated $X$ through the last hit, up
to any fixed height $cD$, is at most $2cD$ with high
probability on a hit. Indeed a hit with larger integral forces
$\exp(-M^{(1)}/4-\int X/16)$ to exceed $e^{cD/8}$.
After stopping at this integral cap, the two martingales
have second moments $O(D)$, which gives the first estimate
in \eqref{eq:gap}. For any multiplier predictable in the observation filtration
$0\le J_r\le1$ define
\[
       z=\int_s^t e^r b_r J_r\dd r,\qquad
       B_J=\int_s^t X_r J_r\dd r .
\]
Use the event that $t<\infty$ and the integral through $t$
is at most $2cD$, with $cD$ at least the height at $t$.
It is measurable at $t$. On this event the difference $z\cdot a-B_J$ is half the difference of the
two martingale integrals by \eqref{eq:drift}. Set this
variable to zero off that event. Its second moment is
$O(D)$, by stopping the integrals also at the cap. The
maximal inequality for its conditional expectation in the
observation filtration now gives, on the event and
simultaneously at all $u\ge t$,
\[
                    z\cdot e^{-u}b_u=B_J+o(D)
\]
in probability. Indeed the event, $z$ and $B_J$ are then
known and $e^{-u}b_u$ is the posterior mean of $a$.
For $J=1$, Cauchy--Schwarz gives
$\|z\|^2\le2H e^{2t}\min(1,t-s)$ with high probability.
This proves \eqref{eq:gap}. For
$J_r=\ind_{\{X_r\ge J_*\}}$ with any deterministic $J_*>0$,
$\|z\|\le e^t B_J/\sqrt{J_*}$. Thus for fixed $\xi>0$,
\begin{equation}\label{eq:highpersist}
        B_J\ge\xi D\quad\Longrightarrow\quad
            X_u\ge J_*/4\quad\text{for all }u\ge t
\end{equation}
with the same exceptional probability convention.
The constants in these statements can depend on the fixed
list of height fractions, and the list will always be fixed
before taking $D\to\infty$.

\subsection{The common count}\label{sec:activation}

Take a fixed integer $n\ge3$, $B=D/n$, $a_i=iB$ and
$0<\delta<1/10$. Write
\[
 t_i=T(a_i),\qquad t_i^-=T(a_i-\delta B/2),\qquad
 d_i=\exp(a_i-(1+10\rho)D).
\]
For $1\le i<n$ set
\begin{equation}\label{eq:I}
 A_i=\{t_i<\infty,\ t_i-t_i^-\ge c_\delta d_i\},
 \qquad I_D=\frac1n\sum_{i=1}^{n-1}\Prob(A_i),
 \qquad c_\delta=\delta/200 .
\end{equation}
We call a band active on the event $A_i$.
By \eqref{eq:gap}, on reaching $a_i$ in a shorter interval
than $c_\delta d_i$, the path reaches $a_{i+1}+\delta B$
before $t_i^-+d_i$ with high probability. Indeed the
subsequent $X$ is at least $\delta B/(16(t_i-t_i^-))$
and the next rise costs at most $2B$ in integrated $X$.
Exclude also drops by $\delta B/3$ from the listed levels.
Consequently, outside an event of probability $o(1)$,
\begin{equation}\label{eq:trigger}
 L_t\in[a_i+\delta B,a_{i+1}-\delta B],\quad
 t\ge t_i^-+d_i\quad\Longrightarrow\quad
 A_i,\qquad t_i\le t\le t_{i+1}^- .
\end{equation}

All limits below may be taken along subsequences realizing
a chosen limiting $M$. At each stage fix the mesh and all
auxiliary parameters before sending $D$ to infinity. Take
$\rho\downarrow0$ through reciprocal integers after this
limit. The block length of Section~\ref{sec:predict}
goes to infinity next, in the order stated there. The collar
parameters and finally $1/n$ go to zero. Additional bounded
quantities such as $I_D$ can be given limits by further
subsequences at each step. We use $o(1)$ for errors
vanishing with $D$ at fixed parameters, and $o_*(1)$ when
the successive limits are needed. Uniformity in the
dimension and in the locations of the deterministic time
endpoints will be implicit.

\section{A maximal estimate for Gaussian mixtures}\label{sc:sec}

Here $P_v$ denotes Gaussian averaging at correlation $e^{-v}$.
The estimate in this section is uniform even when individual
translations grow arbitrarily fast.
\begin{prop}\label{sc:main}
Let $f$ be any finite nonnegative combination of standard Gaussian
translates, as a density relative to standard Gaussian measure
$\gamma$. Put $m=\int f\dd\gamma$ and
$H=\int f\log(f/m)\dd\gamma$, with $H=0$ if $m=0$. For
\[
                       C=0.29475,\qquad r=1.168
\]
we have, uniformly as $L\to\infty$,
\begin{equation}\label{sc:goal}
 \int\sup_{e^{-L}/20\le v\le 1}P_v f\dd\gamma
 \ \le\ m+\frac C2\left(r Lm+\frac Hr\right)
                    +O\big(L^{-1/4}(Lm+H)\big).
\end{equation}
\end{prop}

The proof bounds the absolute time derivative of the projected
mixture. Its second moment is easy to control but gives a larger
constant. We will also use two quadratic estimates and a change
of velocity in space to test that derivative against functions
of the score and its gradient. The last step is a polynomial
inequality verified by \texttt{verify\_upper.py}.

\subsection{The time derivative}
By homogeneity suppose $m=1$. Use notation local to this section.
At time $\tau>0$ set
\[
 s=1-e^{-\tau},\qquad v=(1-s)/s,\qquad
 F=P_{-\log s}f,\qquad l=\log F,\qquad
 \partial=\sqrt v\,\nabla .
\]
Thus $v$ now denotes the local derivative scale. If $f$ mixes
shifts $a$, then $F$ mixes $e^{s a\cdot w-s^2\|a\|^2/2}$.
Define
\[
 \begin{gathered}
 c=\partial l/r,\quad Q=\partial c,\quad x=\|c\|^2,\quad
 q=Qc,\quad z=c\cdot q,\quad U=\tr Q^2,\quad
 t=\partial_\tau l/r,\quad g=\partial t,\\
 \cL=\Delta-w\cdot\nabla,\qquad
 \cA=\partial_\tau+v\cL+2rc\cdot\partial .
 \end{gathered}
\]
In particular $Q$ is positive semidefinite since $\nabla^2l$
is the posterior covariance of the shifts $sa$.
Write $\E_\tau$ for integration against $F\dd\gamma$, and
$\delta$ for the adjoint of $\partial$ in this measure,
acting row by row on a matrix. Derivative matrices have output
in the first index. With $a_0=\sqrt v\,w-rc$ we have
$\delta b=a_0\cdot b-\tr\partial b$ and
\begin{equation}\label{sc:adj}
 \E_\tau(\delta b)^2=\E_\tau\{\tr((\partial b)^2)
                                  +b\cdot(v\,\mathrm{Id}-rQ)b\}
\end{equation}
by commuting one derivative past $\delta$. The equation
$(\partial_\tau+v\cL)F=0$ gives
$(\E_\tau u)'=\E_\tau\cA u$. Differentiation gives
\begin{align}
 t&=\delta c, & \delta Q&=g+r q-v c, & \partial x&=2q,\notag\\
 \cA c&=(v-1)c/2, &\cA Q&=(v-1)Q-2rQ^2,
       &\cA x&=(v-1)x+2U,\label{sc:id}\\
 \cA t&=-(1+v)t, & \cA g&=-(3/2+v/2)g-2rQg .
 \notag
\end{align}
Indeed $\partial_\tau v=-v(1+v)$ and
$\cA l=r^2x$. For $t$ differentiate the backward heat
equation in time. For spatial derivatives use
$[\cA,\partial]u=((v-1)\mathrm{Id}/2-2rQ)\partial u$,
acting on scalar components. All calculations can first be made
on compact time intervals at fixed finite data. Spatial
derivatives of $l$ of positive order are then bounded, and
Gaussian moments control the polynomial factors in $w$.

At both ends of $(0,\infty)$ the expectation of $x$ tends to
zero since $v s^2=s(1-s)$. Also $\E_\tau t^2\to0$ at infinity,
as $\partial_\tau s=1-s$ and the shifts are fixed for these
endpoint limits. Integrating the equations for $l,x$, using
\eqref{sc:adj} with $b=c$ and then the equation for $t^2$ gives
\begin{align}
 \int_0^\infty\E_\tau x\dd\tau
   &=H/r^2=\int_0^\infty\E_\tau(vx+2U)\dd\tau,\notag\\
 \E_\tau t^2&=\E_\tau(vx+U-rz)\le \E_\tau(vx+U),\label{sc:energy}\\
 \int_1^\infty\E_\tau\|g\|^2\dd\tau
   &\le\int_1^\infty(1+v)\E_\tau t^2\dd\tau\le 2H/r^2 .\notag
\end{align}
The entropy endpoints are $0,H$ by dominated convergence for
each fixed mixture.

It suffices to take the maximum over $0\le\tau\le L+\log 40$,
where $F_0=1$. Indeed $1-e^{-u}\ge u/2$ for $0\le u\le1$.
Starting at $1$ and integrating the positive derivative of $F$,
the expected maximum is bounded by
\[
       1+\frac r2\int_0^{L+\log 40}\E_\tau |t|\dd\tau
\]
since $\E_\tau t=0$. Set $A_0=L+H$. Choose endpoints
$a\in[\sqrt L,2\sqrt L]$ and $b\in[L-\sqrt L,L]$
at each of which $\E_\tau(x+t^2+\|g\|^2+U)\le O(A_0/\sqrt L)$
by averaging. The omitted parts of the integral cost
$O(\sqrt{H\sqrt L})=O(A_0 L^{-1/4})$ by \eqref{sc:energy}.
Use
\[
          \avg{u}=A_0^{-1}\int_a^b \E_\tau u\dd\tau .
\]
Our remaining goal is
\begin{equation}\label{sc:local}
            \avg{|t|}\le C\avg{1+x}+O(L^{-1/2}) .
\end{equation}
This implies \eqref{sc:goal} by \eqref{sc:energy}.

In brackets, equality up to $O(L^{-1/2})$ is denoted by
$\simeq$. We have $\avg{\cA u}\simeq0$ and
$\avg{\partial_\tau u+r t u}\simeq0$ whenever the endpoint
values in absolute expectation are $O(A_0/\sqrt L)$.
Terms bounded by $v$ times a quantity with bounded absolute
bracket can be dropped since $v\le 2 e^{-\sqrt L}$.
In particular
\begin{equation}\label{sc:base}
    \avg{2U-x}\simeq0,\qquad
    \avg{t^2+rz-x/2}\simeq0,\qquad
    \avg{\|g\|^2-t^2}\simeq0 .
\end{equation}

\subsection{Spatial and quadratic tests}

Fix $\lambda=.93$ and $\rho=.48$. Define
\[
 \begin{gathered}
 R=(\mathrm{Id}+\lambda Q)^{-1},\quad P=QR,\quad
 d=\det(\mathrm{Id}+\lambda Q)e^{-\lambda\tr Q},\\
 V=\tr(QP),\quad W_\rho=\tr\big(Q^2((1-\rho)\mathrm{Id}
                                                    +\lambda Q)^{-1}\big),\\
 u=Rc,\quad y=Rg,\quad h_1=c\cdot y,\quad \zeta=c\cdot Pc .
 \end{gathered}
\]
Here $0<d\le1$ and $V+W_\rho\le 3U$. We will use
\begin{equation}\label{sc:cofactor}
 \delta(du)=d\{t+\lambda V-\lambda h_1-\lambda r\zeta
                                             +\lambda v\,c\cdot u\}.
\end{equation}
Indeed the cofactor matrix $\det(\mathrm{Id}+\lambda Q) R$
has rows of zero divergence. Differentiating the determinant
and inverse gives opposite terms by the full symmetry of
$\partial Q$. Thus
$\delta(du)/d=(a_0+\lambda\partial\tr Q)\cdot u-\tr(QR)$.
Substitute $\partial\tr Q=Qa_0+vc-rq-g$ and
$\tr Q-\tr(QR)=\lambda V$.

All test functions below depend on $x,t$. We first use smooth
functions, bounded with the derivatives used below, with the one
exception that $H_0$ may grow linearly in $t$. Their precise
tail behavior and joins are specified below. In particular
$\partial f=2f_x q+f_tg$ for a test $f$. The expression below
has bracket $\simeq0$.
\begin{align}
 \mathcal B={}&2(tG-c\cdot\partial G)
       +(c\cdot g-U+rz)J-q\cdot\partial J\notag\\
 &+(2U-x)(H_0)_x-t(H_0)_t+4\|q\|^2(H_0)_{xx}
       +4(q\cdot g)(H_0)_{xt}+\|g\|^2(H_0)_{tt}\notag\\
 &+d\{(t+\lambda V-\lambda h_1-\lambda r\zeta)W
                                             -u\cdot\partial W\}.
                                                    \label{sc:B}
\end{align}
Use $t=\delta c$, $\delta q=c\cdot g+rz-vx-U$,
$\cA H_0$ and \eqref{sc:cofactor}. The discarded terms
are bounded by a constant times $v(x+|t|)$.

For $a'=c,g$ write
\[
 Y_{a'}=Ra',\quad N_{a'}=\partial a'-\lambda(\partial Q)[Y_{a'}],
 \quad m_{a'}=\tr(P N_{a'}),\quad k_{a'}=\delta Y_{a'} .
\]
The tensor contraction is over one index. Both $N_{a'}$ are
symmetric, since $a'$ is a gradient, and $\partial Y_{a'}=RN_{a'}$.
Put $k=k_g$, $K=k-\lambda m_g$ and
\[
 D_c=\|u\|^2-2r\lambda\|Pc\|^2,\qquad
 D_g=3\|y\|^2+(2\lambda+4r)y\cdot Qy+2r\lambda\|Pg\|^2 .
\]
Define the two quadratic expressions
\begin{equation}\label{sc:quad}
 T_c=2m_c^2/V-D_c,\qquad
 T_g=2\rho k^2+2m_g^2/W_\rho-D_g+2\rho r\, y\cdot Qy ,
\end{equation}
using zero for $0/0$. Each has bracket at most $O(L^{-1/2})$.

To prove this, differentiate
$a'\cdot Ra'=\max_Y(2a'\cdot Y-Y\cdot(\mathrm{Id}+\lambda Q)Y)$.
The first derivative holds the optimizer fixed. In the second
derivative the extra term comes from $\partial Y_{a'}=RN_{a'}$,
giving
\begin{align*}
 \cA(a'\cdot Ra')&=2Y_{a'}\cdot\cA a'
 -\lambda Y_{a'}\cdot(\cA Q)Y_{a'}+2\tr(N_{a'} R N_{a'})\\
 &=-D_{a'}+O(v\|a'\|^2)+2\tr(N_{a'} R N_{a'})
\end{align*}
by \eqref{sc:id}. Hence $\avg{2\tr(N_{a'} R N_{a'})}
\simeq\avg{D_{a'}}$. For $a'=g$ subtract twice $\rho$ times
\eqref{sc:adj} for $y$. In an eigenbasis of $Q$ with eigenvalues
$s_i$ and $R_i=(1+\lambda s_i)^{-1}$ the remaining matrix terms
divided by two are
\[
   \sum_{i,j} R_i(1-\rho R_j)(N_g)_{ij}^2
                 \ \ge\ \sum_i R_i(1-\rho R_i)(N_g)_{ii}^2
                 \ \ge\ m_g^2/W_\rho
\]
by Cauchy--Schwarz. For $c$ use the same calculation with zero
in place of $\rho$. This proves the bounds on \eqref{sc:quad}.
Since $|D_{a'}|\le O(\|a'\|^2)$, it gives bounded brackets
of $k^2$, $m_c^2/V$ and $m_g^2/W_\rho$. Thus $m_c,m_g,K$
have bounded absolute brackets.

Writing $a'=Y_{a'}+\lambda QY_{a'}$ and applying $\delta$ gives
\begin{equation}\label{sc:k}
 k_{a'}-\lambda m_{a'}=\delta a'
                       -\lambda Y_{a'}\cdot(g+r q-v c).
\end{equation}
With tests $\psi,b_1,B_c,B_g$ we obtain
$\avg{\mathcal J}\simeq0$ for
\begin{align}
 \mathcal J={}&\psi(K+\lambda y\cdot(g+r q))-\partial\psi\cdot g
                     -b_1 k+\partial b_1\cdot y\notag\\
 &+4\sum_{a'=c,g}\left\{
        B_{a'}(Y_{a'}\cdot(g+r q)-m_{a'})-\partial B_{a'}\cdot P a'
                              \right\}.                  \label{sc:J}
\end{align}
Indeed integrate \eqref{sc:k} for $g$ against $\psi$, use
$k=\delta y$ against $b_1$, then integrate \eqref{sc:k}
against each $B_{a'}$ using $Y_{a'}-a'=-\lambda P a'$.
The $v$ terms cost $O(\avg{v(x+\|g\|^2)})$.

\subsection{A derivative along moving points}

The purpose of the inverse matrix $R$ is to allow a time
derivative of $Q$ in terms of the controlled matrix $N_g$.
Let
\[
 \mathcal D=\partial_\tau-\lambda y\cdot\partial,\qquad
 Z=\mathcal D t,\quad j=1+v .
\]
Direct differentiation gives
\begin{align}
 \mathcal D c&=y-jc/2,&
 \mathcal D Q&=N_g-jQ,\notag\\
 \mathcal D d&=\lambda^2 d(jV-m_g),&
 Z&=K-jt-(r+\lambda v)h_1.\label{sc:move}
\end{align}
Indeed $\partial_\tau c=g-jc/2$ and
$\partial_\tau Q=\partial g-jQ$. For $d$ use
$\mathcal D\log d=-\lambda^2\tr(P\mathcal D Q)$.
For $Z$ differentiate $t=\delta c$ to obtain
$\partial_\tau t=\delta g-jt-r c\cdot g$, then apply
\eqref{sc:k} and $c\cdot g-\lambda y\cdot q=h_1$.

For three tests $\phi,\eta,f_0$ put
$\Phi=\phi+\eta h_1+f_0\zeta$.
Differentiating $d\Phi$ in time and using the spatial adjoint
on the velocity term gives
\begin{equation}\label{sc:transport}
          \avg{d\{\mathcal D\Phi+
                      (rt+\lambda K+\lambda^2jV)\Phi\}}\simeq0 .
\end{equation}
In fact $\lambda k$ from that adjoint combines with
$-\lambda^2m_g$ from \eqref{sc:move}. The endpoint
cost is allowed since $|\Phi|\le O(1+x+\|g\|^2)$.

We need two further derivatives. From $\partial y=RN_g$ one gets
\[
  \mathcal D g=\partial Z-jg/2+\lambda N_g y,\qquad
  \mathcal D y=R\partial Z-jy/2+\lambda jP y.
\]
Together with $\mathcal D P=R(N_g-jQ)R$ this yields
\begin{align*}
 \mathcal D h_1&=\|y\|^2-jh_1+\lambda j c\cdot P y+u\cdot\partial Z,\\
 \mathcal D\zeta&=q\cdot R y-j\zeta-j u\cdot Q u+u\cdot\partial h_1 .
\end{align*}
For the last line use
$u\cdot\partial h_1=q\cdot R y+u\cdot N_g u$.

In \eqref{sc:transport} move both spatial derivatives in the
last display by \eqref{sc:cofactor}. In particular the
$\eta_t h_1 Z$ terms cancel. After removing the terms in $v$
this gives $\avg{\mathcal M}\simeq0$ with
\begin{align}
 Z_0&=K-t-rh_1,\qquad B_0=t+\lambda V-\lambda h_1-\lambda r\zeta,
                                                        \notag\\
 \mathcal M/d={}&(rt+\lambda K+\lambda^2 V)\Phi
     +(2h_1-x)(\phi_x+\eta_x h_1+(f_0)_x\zeta)\notag\\
 &+Z_0(\phi_t+(f_0)_t\zeta+\eta B_0-2\eta_x\zeta)
                   +h_1(f_0 B_0-2(f_0)_x\zeta-(f_0)_t h_1)\notag\\
 &+\eta(\|y\|^2-h_1+\lambda c\cdot P y)
            +f_0(q\cdot R y-\zeta-u\cdot Q u).            \label{sc:M}
\end{align}
Precisely, before the removal use $jV$ in the first term,
$2h_1-jx$ in the next, $Z$ in place of $Z_0$ and
$B_0+\lambda v c\cdot u$ in place of $B_0$, with $j$
as in the two derivatives above. The three tests vanish
for $|t|>13/5$ and are bounded with bounded first derivatives.
Those of $\eta,f_0$, including the functions themselves,
are $O((1+x)^{-2})$. These bounds, $|h_1|\le\sqrt x\|g\|$,
$|\zeta|+|c\cdot u|\le O(x)$ and $dV=O(1)$ bound the
absolute error pointwise by
$O(v(1+x+\|g\|^2+|K|))$. For $dV=O(1)$ sum
$\log(1+b)-b\le-b^2/(2(1+b))$ over $b=\lambda s_i$.

\subsection{The scalar comparison}
Here are the precise tests needed for the estimate. They are
functions of $x\ge0$, $t\in\RR$, smooth on each of the pieces
cut out by $t=0,\pm T$, $T=13/5$, and continuous at all joins.
Use one-sided derivatives consistently on a join. $H_0$
is continuously differentiable. In addition to the conditions
above, for $|t|>T$ the functions
$J,W,\phi,\eta,\psi,b_1,f_0$ vanish, $G,B_c,B_g$ are
constant in $t$ on either tail, and $H_0$ is affine in $t$
with slopes independent of $x$. All used derivatives and
function values are bounded except for this possible growth
of $H_0$. For these tests the approximate equalities above
still hold. Indeed one can smooth in $t$ by a one-sided
convolution and pass to the limit at fixed finite data by
dominated convergence. The indicated derivatives are locally
bounded uniformly during this step, since only $H_0$
needs a second derivative across a join. Each calculation
is first an identity with the indicated endpoint and $v$
terms, so only the bounds on these errors need to be uniform
in the data.

For constants $h>\beta>0$ and $\alpha,\nu_c,\nu_g>0$ form
\begin{align}
 \mathcal S={}&C(1+x)-|t|+h(t^2+rz-x/2)+\alpha(2U-x)
                                      +\beta(\|g\|^2-t^2)\notag\\
 &+\mathcal B+\mathcal J+\mathcal M+\nu_c T_c+\nu_g T_g.
                                                       \label{sc:S}
\end{align}
We now specify a scalar inequality implying $\mathcal S\ge0$.
In \eqref{sc:M}, the terms in $K h_1$ cancel. The part of
$\mathcal M/d$ quadratic in $h_1,\zeta$ is
$\omega(h_1^2+r\zeta h_1)$ with
\[
             \omega=\lambda r\eta+2\eta_x-(f_0)_t-\lambda f_0 .
\]
For another function $\vartheta(x,t)$ replace this part by
\begin{equation}\label{sc:aux}
 x\vartheta(2h_1+r\zeta)+x^2(\omega l_1^2-2\vartheta l_1)
                                   -r^2\omega x\|Pc\|^2/4 .
\end{equation}
Use variables $s_1,b_2\ge0$, $B_*\in\{1/2,1\}$, and
$w_1,k,u_g,u_c,l_1\in\RR$. For any scalar function $A$
of a matrix use the coordinate rule
\begin{equation}\label{sc:coord}
 \left(c\cdot A(Q)c,\ c\cdot A(Q)g,\ g\cdot A(Q)g\right)
          \ \longmapsto\ x A(s_1)(1,w_1,w_1^2) .
\end{equation}
Use also
\begin{equation}\label{sc:replace}
\begin{aligned}
 R_1&=(1+\lambda s_1)^{-1},&
 U&=s_1^2+(3-2B_*)b_2,\\
 V&=s_1^2R_1+B_* b_2,&
 d&=(1+\lambda s_1)e^{-\lambda s_1-\lambda^2 b_2/2},\\
 W_\rho&=\frac{s_1^2}{1+\lambda s_1-\rho}+\frac{b_2}{1-\rho},&
              m_c&=V u_c,\quad m_g=W_\rho u_g .
\end{aligned}
\end{equation}
In \eqref{sc:quad} this means $m_c^2/V=V u_c^2$ and
$m_g^2/W_\rho=W_\rho u_g^2$, also at zero.

\begin{lem}\label{sc:certificate}
The functions and constants specified below satisfy the stated
conditions. For $x\ge0$ and real $t$,
\[
       \omega\ge0,\qquad 2\alpha+2(H_0)_x-J\ge0 .
\]
With \eqref{sc:aux}--\eqref{sc:replace} the expression
\eqref{sc:S} is nonnegative for all the indicated variables.
\end{lem}

\begin{proof}[Proof of Proposition~\ref{sc:main} given the lemma]
First take $x>0$ with all $c_i\ne0$ in an eigenbasis of $Q$.
For a selected $i$ set $s_1=s_i$, $w_1=g_i/c_i$,
\[
 b_2=\frac2{\lambda^2}\sum_{j\ne i}
       (\lambda s_j-\log(1+\lambda s_j)),\qquad
 B_* b_2=\sum_{j\ne i}s_j^2R_j.
\]
Use $B_*=1$ for $b_2=0$. For $b\ge0$ we have
\[
 b-\log(1+b)\le\frac{b^2}{1+b}\le2(b-\log(1+b)),\qquad
 b^2+2\frac{b^2}{1+b}\ge6(b-\log(1+b))
\]
by differentiation. Thus $B_*\in[1/2,1]$ and the substitution
for $U$ is a lower bound, permitted by the second sign in
the lemma. The substitutions for $d,V$ are exact. The new
$W_\rho$ is at least the old one since
$(1+\lambda s_j-\rho)^{-1}\le R_j/(1-\rho)$.
Keeping $m_g$ fixed, this increase only decreases the test.
Choose $u_g,u_c$ to preserve $m_g,m_c$, taking zero at
zero denominators. The scalar expression for fixed auxiliary
variables is affine in $B_*$, so both endpoint tests suffice.

Use a common $l_1=(h_1+r\zeta/2)/x$ computed before the
substitutions. For this choice \eqref{sc:aux} does not
exceed the original expression, by $\zeta^2\le x\|Pc\|^2$.
Averaging the coordinate rules with weights $c_i^2/x$
recovers all the bilinear forms in the modified expression
once $U,W_\rho$ have been restored. Thus $\mathcal S\ge0$.
Continuity in $c$ with fixed $Q,g,m_c,m_g,k,t$ removes
the nonzero assumptions. In bracketing \eqref{sc:S}, the
terms after $C(1+x)-|t|$ have sum at most $O(L^{-1/2})$
by \eqref{sc:base}, \eqref{sc:B}, \eqref{sc:quad},
\eqref{sc:J} and \eqref{sc:M}. This gives \eqref{sc:local}.
\end{proof}

\subsection{Finite verification of Lemma~\ref{sc:certificate}}

We give the construction and the exact tests carried out by
\texttt{verify\_upper.py}. It uses the Bernstein basis
$B_i^n(u)=\binom ni u^i(1-u)^{n-i}$ and its tensor products.
Use shape coordinates
\[
 u_0=\frac{x}{a+x},\quad a=5/4,\quad Z_1=1-u_0,\quad
 X_1=a u_0=Z_1 x,\quad o=\operatorname{sign}t,\quad
 v_0=|t|/T .
\]
First take $0\le v_0\le1$. At zero use either orientation
throughout a test. The tuple \texttt{NUMERATORS} divided by
$10^{10}$ gives the following Bernstein data. Read in
increasing index order with the second index fastest,
positive orientation before negative. An omitted final row
is zero, and a prescribed final column is also omitted.

\begin{enumerate}
 \item The first entries are $1,C,h,\alpha,S_+$.
 Read the degree four polynomials at $t=0$ for
 $G,(H_0)_t,H_0,J$ in $u_0$, omitting the final row of
 the second and fourth.
 \item For each orientation read the degree $(4,7)$ arrays
 of $G_t,(H_0)_{tt},o J_t$, with the last row of $o J_t$
 zero. Read $S_-$ immediately before the negative orientation.
 Prescribe the last columns of the last two arrays by
 $(H_0)_t=o S_o T/8$ and $J=0$ at $v_0=1$.
 Integration with respect to $|t|$ gives
 $oG,o(H_0)_t,J$. Integrate $o(H_0)_t$ once more for $H_0$.
 \item Read degree four $W(x,0)$, then both degree $(4,7)$
 arrays of $oW_t$, all with zero last rows. Prescribe
 $W=0$ at $v_0=1$ and integrate as before.

 \item For each of $\phi,\eta/Z_1^2,\psi,b_1,
 \vartheta/Z_1^2,f_0/Z_1^2$, in order, read the common
 initial column of degree two, then the interior columns
 for each orientation in degree $(2,6)$. The last column
 is zero for each.
 \item For each of $B_c,B_g$ read a degree two initial
 column, then both degree $(2,4)$ arrays of derivatives
 in $|t|$, then the corresponding $\nu_c$ or $\nu_g$.
 The final entry is $\beta$.
\end{enumerate}
This accounts for 557 numbers. Every prescribed column
is uniquely determined since the integral on $[0,T]$
of a degree seven basis polynomial in $v_0$ is $T/8$.
Extend as in the scalar comparison, taking $\vartheta=0$
on the tails. The regularity and decay stated there follow
from this construction and $\partial_x=(Z_1^2/a)\partial_{u_0}$.

\paragraph{Reduction to polynomials.}
Apply \eqref{sc:aux}--\eqref{sc:replace} and multiply
\eqref{sc:S} by $Z_1$. On a tail evaluate at $t=oT$
using the outward derivatives and add
\[
 Z_1\{2(h-\beta)T+o(2G-(H_0)_t)-1\}v_1+Z_1(h-\beta)v_1^2,
               \qquad v_1=|t|-T\ge0 .
\]
The result is polynomial in $u_0,v_0$ of degrees at most
$7,9$, with $v_0=1$ for the tail. For the two spectral
coordinates $\xi\ge0,p_1\in[0,1]$ write
\[
 \lambda s_1=p_1\xi,\qquad \lambda^2 b_2=2(1-p_1)\xi .
\]
Multiply further by $(1+\lambda s_1)^2(1+\lambda s_1-\rho)$.
This clears the remaining denominators. The result is affine
in $e^{-\xi}$ with polynomial coefficients in $\xi,p_1$.
The first step of the verifier expands these formulas as sums
of products of polynomials in the two shape variables and
polynomials in the two spectral variables. For example the
coefficient of $k$ before multiplying by the spectral
denominator is
\[
 Z_1\{d(\phi_t+\lambda\phi+\eta(t+\lambda V))+\psi-b_1\}
                               - d\, p_s X_1\omega,\qquad
                      p_s=s_1 R_1 .
\]

Use the successive endpoints
$0,1/3,2/3,1,3/2,2,3,5,8,11,14$ for $\xi$.
On each interval $[a_1,a_2]$ use both polynomials
\[
  u_-(a_2)\sum_{j=0}^{12}\frac{(a_2-\xi)^j}{j!},
  \quad
  u_+(a_2)\left(\sum_{j=0}^{12}\frac{(a_2-\xi)^j}{j!}
       +\frac{(a_2-\xi)^{13}}{13!\,(1-(a_2-a_1)/14)}\right)
\]
in place of $e^{-\xi}$. Here $u_\pm(b)$ bound $e^{-b}$
by raising the alternating Taylor sums of orders $25,26$
at $-b/(\lfloor b\rfloor+1)$ to the power $\lfloor b\rfloor+1$.
The omitted positive terms are bounded by the displayed
geometric estimate. For $\xi\ge14$, use $j_0=14/\xi$ and the
two bounds $0,u_+(14)j_0^7$ since $e^{-\xi}\xi^7$ decreases.
Also replace $w_1$ by $(1+\lambda s_1)w_1'$ in this region
and multiply by $j_0^5$ to obtain polynomials in $j_0,p_1$.

\paragraph{Coefficient comparison.}
Subdivide $[0,1]$ uniformly into $9,12,3$ intervals
respectively for $u_0,v_0,p_1$. Use one interval for
$j_0$. Expand each polynomial in Bernstein form on the
product cells, with degrees $7,9,8$ for $u_0,v_0,p_1$,
$19$ for $\xi$ and $12$ for $j_0$. In a tail using $v_1$
take no $v_0$ variable. All degree bounds are checked.
Specifically the degree $n$ Bernstein coefficient at index $i$
of a monomial $u^j$ on $[a_1,a_2]$ is
\[
 \binom nj^{-1}\sum_h\binom ih\binom{n-i}{j-h}a_2^h a_1^{j-h},
\]
by binomial expansion. The coefficients of
$\omega/Z_1^2$ and $2\alpha+2(H_0)_x-J$ are nonnegative
on the central cells. On a tail the former vanishes and
the latter has its endpoint value.

Each paired coefficient for the expression being tested is
a diagonal quadratic
\[
                A+\sum_i(L_i v_i+D_i v_i^2)
\]
in $w_1,k,u_g,u_c,l_1$ and, where present, the tail variable
$v_1$, with $w_1'$ used in the last spectral interval.
The test is $D_i\ge0$ and
$A\ge\sum_i L_i^2/(4D_i)$, using only the negative part
of the linear coefficient of $v_1$. At a zero denominator
the numerator must vanish. Thus nonnegativity follows
from the nonnegative Bernstein basis and linearity in
the bounded exponential.

\paragraph{Integer arithmetic.}
All polynomial manipulations use exact rational numbers.
Clear each coefficient row by a common positive denominator,
then scale its largest absolute entry to $q_*=2^{50}$
and truncate toward zero. Keep exact zeros distinct from
nonzero entries truncated to zero. A zero row can be discarded.
After scaling, each product of one shape entry and one
spectral entry incurs error at most $2q_*+1$, zero if
a factor was exactly zero. Form the required dot products
with the sum of these errors weighted by the absolute
multipliers. Divide by $q_*$ and round outward.
Use lower bounds on $A,D_i$, upper bounds on the required
magnitudes of $L_i$ and round the quotients upward. For
the $u_g$ linear term the code uses the negative of the
coefficient, carrying the denominator of $\lambda$
separately until squaring. This sign is immaterial since
$u_g$ is unrestricted.

For $l_1$ the two coefficients share the nonnegative
spectral factor from $d$. Its sign and that of the shape
factor in the quadratic coefficient are checked exactly.
Compute the quotient first for the shape factors, rounding
up, then multiply by an upper bound on the common factor
and divide by $q_*$, again rounding up. Where a quotient
is needed its rounded denominator is checked to be positive.
The intermediate quotient for $l_1$ is checked to be at
most $16q_*$. Signed 128-bit arithmetic suffices. Each
dot product has at most 12 terms with multipliers at most
100, so even with errors it has magnitude below $2^{112}$.
The bounds after division are below $2^{62}$, and squares
plus the denominator for upward rounding are below $2^{125}$.
The six quotients also fit in sum, since each is at most
$2^{122}+1$.

Run \texttt{python3 verify\_upper.py} with Python 3.10
or later and a C++17 compiler named \texttt{c++} supporting
signed 128-bit integers and the overflow trap option
\texttt{-ftrapv}. The script includes the table
and compiles its integer loop in a temporary directory.
Identical scaled and rounded rows can be checked once,
since the intervals cover every original row represented.
All $14\,080$ shape rows
and $12\,538$ spectral rows pass the checks on all
$176\,535\,040$ pairs. This proves Lemma~\ref{sc:certificate}.

\section{From a selected time to Gaussian mixtures}\label{sec:predict}

We prove \eqref{eq:proj} using Proposition~\ref{sc:main}. On the
observation path of Section~\ref{sec:path} we choose a random last
mark. Its time relative to the selection determines the range of
averaging relevant to each part of the mixture. Two estimates are
essential. The count \eqref{eq:I} limits the total length of these
ranges in logarithmic units. The entropy of the last mark controls
the sum of the entropies after conditioning. To use the proposition
we also show that the conditioning can be replaced, up to small
errors, by a restriction on the Gaussian shifts.

\subsection{Gaussian averaging estimates}

Write
\[
 m(g)=\int g\dd\gamma,\quad \Ent(g)=\int g\log(g/m(g))\dd\gamma,
 \quad J_\lambda(g)=\Ent(\lambda+g),\;
 \mathcal I(g)=\int \|\nabla g\|^2/g\dd\gamma .
\]
Take $\Ent(0)=0$. For bounded nonnegative $g$ and $\lambda\ge0$,
Gaussian integration by parts and gradient commutation give
for positive averaging times, with $\mathcal I(0)=0$,
\begin{align}
 -\partial_v J_\lambda(P_vg)&=\mathcal I(\lambda+P_vg),&
 \mathcal I(P_v f)&\le e^{-2v}\mathcal I(f).
 \label{pc:info}
\end{align}
The second inequality uses Cauchy--Schwarz with weight $f$.
Integrating to infinity gives $\Ent(f)\le\mathcal I(f)/2$ and
$J_\lambda(P_vg)\le e^{-2v}J_\lambda(g)$. One may first smooth
and add a positive constant, then pass to the limit by bounded
convergence for entropy. We also use \eqref{pc:info} for finite
mixtures of translates, for which the logarithmic gradient is
bounded and all differentiations on compact time intervals are
justified by Gaussian tails.

If $0\le g\le h$, then
\begin{align}
 J_\lambda(g)&\le J_\lambda(h)+m(h)\log2,\notag\\
 J_\lambda(g)-J_\lambda(P_vg)
 &\le J_\lambda(h)-J_\lambda(P_vh)+2m(h)\log2.
 \label{pc:thin}
\end{align}
Indeed for $\Phi(x)=(x+\lambda)\log(x+\lambda)$,
$\Phi(x+y)-\Phi(x)-\Phi(y)+\Phi(0)$ lies between zero and
$(x+y)\log2$. This follows from the second derivative and
the bound at $\lambda=0$. Thus $J_\lambda(h)$ differs from
$J_\lambda(g)+J_\lambda(h-g)$ by at most $m(h)\log2$.
Use monotonicity under $P_v$ for the second assertion.
For $\lambda>0$ we have
$J_\lambda(g)\le m(g)\log(1+\|g\|_\infty/\lambda)$ by
subtracting the affine tangent of $\Phi$ at zero.

For a union $\mathcal V$ of $j$ disjoint intervals in $(0,\infty)$
of total log length $l=\int_{\mathcal V}\dd v/v$, we use
\begin{equation}\label{pc:var}
 \int\sup_{v\in\mathcal V}(P_vg-\lambda)_+\dd\gamma
 \ \le\ j m(g)+2\sqrt{l\,m(g)J_\lambda(g)}.
\end{equation}
To see this, put $f=\lambda+P_{v/2}g$, and take independent
standard Gaussians $Z,U$ and $W'=e^{-v/2}Z+\sqrt{1-e^{-v}}\,U$.
By integration by parts, for smooth bounded tests $\varphi$
with bounded derivatives,
\[
 \int\varphi\,\partial_v P_vg\dd\gamma
 =-e^{-v/2}\E[\nabla f(Z)\cdot\nabla\varphi(W')]
 =-\frac{\E[(U\cdot\nabla f(Z))\varphi(W')]}{\sqrt{e^v-1}} .
\]
Conditioning on $W'$ and applying Cauchy--Schwarz with weight
$f(Z)$ gives
\[
 v\int\frac{|\partial_vP_vg|^2}{\lambda+P_vg}\dd\gamma
 \le\mathcal I(f).
\]
The integral of the right side over $v>0$ is $2J_\lambda(g)$.
Add the left endpoint values and integrate the absolute
derivative on $\{P_vg>\lambda\}$, where
$\lambda+P_vg\le2P_vg$. Cauchy--Schwarz proves \eqref{pc:var}.

\subsection{A last mark on the observation path}

Take a finite interval $[a_-,a_+]$ containing $[l_0-2,l_1+1]$
and, with probability $1-o(1)$, containing every finite time
$t_i^-,t_i$ in \eqref{eq:I}. Conditional on the path, place
Poisson marks on this interval with rate
\[
 K=e^\Lambda,\qquad \Lambda=(1+11\rho)D,\qquad
 \lambda_t=K e^{-L_t(W_t)}\ind_{\{L_t(W_t)\le\Lambda\}} .
\]
Let $\tau$ be the last mark. Integrals involving $\tau$ ignore
the case of no mark, without renormalizing. Put
$R_s(w)=\Prob(\tau>s\mid W_s=w)$, requiring a mark to exist.
The density $h_t$ of $(\tau,W_\tau)$ relative to
$\dd t\,\dd\gamma$ is zero off the interval and satisfies
\begin{align}
 h_t&=K\ind_{\{L_t\le\Lambda\}}(1-R_t),&
 F_s R_s&=\int_s^{a_+} P_{t-s}h_t\dd t .
 \label{pc:marks}
\end{align}
Indeed the conditional last mark density is
$\lambda_t\exp(-\int_t^{a_+}\lambda_u\dd u)$ and only uses the
path from $t$ onward. Use the forward kernel
$P_{t-s}(w,\dd x)F_t(x)/F_s(w)$ from the posterior at $(s,w)$.
At every deterministic $(s,w)$ draw the label from that
posterior and use fresh Gaussian innovations. This defines
the kernel pointwise. Evaluate the resulting identity at
$(Y,W)$, without supposing that $Y$ is a stopping time or
that $(Y,W)$ has a stopped path law. In particular
\begin{equation}\label{pc:budget}
 \int m(h_t)\dd t\le1,\qquad
 \int J_1(h_t)\dd t\le \log(1+K).
\end{equation}

On $A_i$ the integrated rate from $t_i^-$ to $t_i$ is at
least $c_\delta d_i K e^{-a_i}=c_\delta e^{\rho D}$ when
these times lie on the interval. Thus except with probability
$o(1)$, each such $i$ gives a mark after $t_i^-$ and
$L_\tau\ge a_i-\delta B/2-\sqrt D$, the latter by the
reciprocal martingale bound of Section~\ref{sec:path}.
The largest such index bounds their count, and
$\E(-L_\tau)_+\le1$ by the same martingale bound from $-\infty$.
Consequently
\begin{equation}\label{pc:chron}
 \E(\Lambda-L_\tau)
 \le (1-I_D+11\rho+\delta/(2n))D+o(D).
\end{equation}

At a selection $(Y,w)$ on $\cE$, put $d=b(Y)-Y$.
In the forward law from this point keep the fraction
$\min(1,e^{(1+\rho)D}/F_{Y+d}(W_{Y+d}))$ of each path.
The resulting mass is
\[
 m_0=1-\frac{P_d[(F_{Y+d}-e^{(1+\rho)D})_+](w)}{F_Y(w)} .
\]
At lag $v$ use coordinates $x=e^{-v}w+\sqrt{1-e^{-2v}}\,u$.
The full density in $u$ relative to $\gamma$ is
$p_v(u)=F_{Y+v}(x)/F_Y(w)$. For $0<v\le d/D^4$ the kept
density is the Gaussian average of
$\min(p_d,e^{(1+\rho)D}/F_Y(w))$ at correlation
$\sqrt{(e^{2v}-1)/(e^{2d}-1)}\le D^{-2}$, by the
centered Gaussian bridge. Its entropy is $O(D^{-3})$ by
\eqref{pc:info} since the terminal entropy is $O(D)$.
Its $L^1(\gamma)$ distance to $m_0$ is $O(D^{-3/2})$ by
Cauchy--Schwarz and
$x\log x-x+1\ge(x-1)^2/(2(x+1))$.

Since $\gamma\{p_v>D\}\le1/D$, outside kept mass $o(1)$
at least half this lag interval has $p_v\le D$, by integration
and Markov's inequality. At these times $L_{Y+v}\le\Lambda$ since
$L_Y(w)\le D+\sqrt D$. The integrated rate is therefore at
least $Kd/(2D^5 F_Y(w))\ge e^{2\rho D}/(2D^5)$.
This proves $R_Y(w)\ge m_0-o(1)$ uniformly. By
\eqref{eq:loss}, \eqref{pc:marks} and $M_D=O(1)$,
\begin{equation}\label{pc:gain}
 DM_D\le \E\ind_{\cE}\int_{t>Y}P_{t-Y}h_t(W)\dd t+o(D).
\end{equation}

\subsection{Blocks and conditional densities}

We first restrict the lag $v=t-Y$ in \eqref{pc:gain}.
Lags $v<1/K$ cost at most one by $h_t\le K$.
Lags $v>1$ cost $O(1+\sqrt D)$. Indeed first subtract
$e^{-v}$ and take the positive part, at cost one. For each
$t$ bound the resulting supremum from infinity by $m(h_t)$
plus the integral of $|\partial_vP_v h_t|$ on
$\{P_vh_t>e^{-v}\}$. The threshold increases toward smaller
$v$, so it adds nothing. On $[j,j+1]$, $j\ge1$, apply the
derivative estimate in \eqref{pc:var} to $P_{j/2}h_t$
with threshold $e^{-j-1}$ and durations $v-j/2$. By
\eqref{pc:info} the derivative cost is at most
$C e^{-j/2}m(h_t)\sqrt{\Lambda+j+2}$. Sum and integrate in $t$.

Fix $L$ large, to be sent to infinity after $D$, and put
\[
 N=\lceil\Lambda/L\rceil,\qquad
 R=e^{-kL},\qquad r=Re^{-L},\qquad
 \eta=e^{-4L},\qquad 0\le k<N .
\]
Keep the blocks with $R\le e^{-\eta D}$ and within each
the range $8r\le v\le R/8$. The discarded part of $[1/K,1]$
consists of $O(N)$ intervals of total log length at most
$\eta D+O(N+L)$. Subtract one on this part at cost at most
one, then use \eqref{pc:var} for each $h_t$ and integrate
in $t$, using \eqref{pc:budget} and Cauchy--Schwarz.
This loses $O(D/\sqrt L)+o(D)$.
Write $A=\Lambda+\log R$ in the block. We may omit
$L_t>A+\eta D$ in its input at cost $o(D)$ over all blocks.
Indeed there $h_t\le e^{-\eta D}F_t/R$,
and $P_{t-Y}F_t=F_Y$.

Partition each block's time axis into cells $C=[\ell,\ell+r)$
with a grid origin uniform modulo $r$, independent of the other
randomness. Use cells meeting $[a_-,a_+]$ with $\ell\ge a_-+R$.
At an output use the whole cell if it meets the retained lag
range within the calendar. These active cells are all included
by the margin at $a_-$. For each cell set
\[
 y=\ell-r,\quad z=\ell-R,\quad
 p=e^{-(R-r)},\quad b_0=\sqrt{1-p^2}.
\]
Under the reference law write the output as $W=pZ+b_0U$
for independent standard Gaussians $Z,U$, preserving the
conditional law of the selection given $W$ independently of
this split. The inputs $0\le h'_t\le h_t$ may depend on the block,
the calendar and the input space point. They are fixed
independently of the split variables $Z,U$ and the
selection. For each such input put
\[
 G_{C,Z}(U)=\int_C P_{t-y}h'_t(pZ+b_0U)\dd t,\qquad
 s_C=-\log\frac{e^{-(y-Y)}-p^2}{1-p^2}.
\]
For active cells $2e^{-L}\le s_C\le1$ for large $D$.
Indeed $6r\le y-Y\le R/8$ and
$1-e^{-s_C}=(1-e^{-(y-Y)})/(1-e^{-2(R-r)})$.
The projection in \eqref{pc:gain} is recovered by
\begin{equation}\label{pc:split}
 \int_C P_{t-Y}h'_t(W)\dd t
 =\E\big[(P_{s_C}G_{C,Z})(U)\mid W,Y\big],
\end{equation}
where $P_{s_C}$ acts in $U$ alone. For fixed $Y$ the
correlation after this averaging is
$p^2+(1-p^2)e^{-s_C}=e^{-(y-Y)}$. This proves the identity
for every choice from the output using the indicated kernels.

Let $\Sigma$ denote summation over all included cells and blocks,
integration over $Z$, and averaging over the grids. There is a
single entropy estimate for all such inputs,
\begin{equation}\label{pc:total}
 \Sigma J_r(G_{C,Z})\le\Lambda+O(N).
\end{equation}
In fact, with $B_s=\int_C P_{t-s}h'_t\dd t$, integration in
$Z$ gives $J_r(B_y)-J_r(B_z)$, since the mean in $U$ is
$B_z(Z)$. Integrate the first identity in \eqref{pc:info}
along $z\le s\le y$ and use Cauchy--Schwarz inside the cell
with denominator $1+P_{t-s}h'_t$. Since $|C|=r$, this gives
the upper bound
\[
 \int_C\big\{J_1(P_{r+\xi}h'_t)-J_1(P_{R+\xi}h'_t)\big\}\dd t,
 \qquad \xi=t-\ell.
\]
Replace $h'_t$ by $h_t$ at cost $2m(h_t)\log2$ in the
integrand by \eqref{pc:thin}. Removing $\xi$ only increases
the difference, since the negative derivative in
\eqref{pc:info} is nonincreasing. Thus the differences at each
$t$ telescope over blocks, proving \eqref{pc:total} by
\eqref{pc:budget}.

Call the expected contribution of an input on active cells
in \eqref{pc:split}, summed on $\cE$, its gain. Any parts
$0\le g_{C,Z}\le G_{C,Z}$ of total mass $T=\Sigma m(g_{C,Z})$,
fixed for a given cell and pilot before choosing the output,
have gain at most
\begin{equation}\label{pc:small}
 O(1)+T+O(\sqrt{LTD}).
\end{equation}
Indeed subtract $r$ per active cell at total cost $O(1)$,
since the active cells have combined length $O(R)$ per block.
Apply \eqref{pc:var} with $\lambda=r$ and $2e^{-L}\le v\le1$,
sum and use \eqref{pc:thin}, \eqref{pc:total} and
$\Sigma m(G_{C,Z})\le N$.

Use this to remove the strip $|L_t-A|\le\eta D$, of total
mass at most $1+2\eta D/L$ since each $(t,w)$ contributes
to at most this many blocks. It costs
$O(\sqrt\eta\,D)+o(D)$. Henceforth use
\[
 h'_t=h_t\ind_{\{L_t\le A-\eta D\}},\qquad
 E_C=\{\tau\in C,\ L_\tau\le A-\eta D\}.
\]
By the backward kernels at a mark, $G_{C,Z}(U)$ is exactly
the joint density of
$(W_z,(W_y-pW_z)/b_0)$ restricted to $E_C$, relative to
$\gamma\otimes\gamma$. In particular, counting the blocks
with $kL\le\Lambda-L_\tau$ gives
\begin{equation}\label{pc:mass}
 L\,\Sigma m(G_{C,Z})\le L+\E(\Lambda-L_\tau).
\end{equation}

\subsection{Two continuations from the same observation}

For a cell as above, call $W_z$ the pilot. Draw a single shift
label $a$ from the posterior given this pilot, then take two
independent continuations of the path and its marks given
the pilot and $a$. Write $\tau_j$ for the last mark on
$(z,a_+]$ of continuation $j$, with a separate value for
no mark, and $L^{(j)}$ for the corresponding log likelihood.

\begin{lem}\label{pc:pair}
Put $d=\eta r=\omega R$, with $\omega=\eta e^{-L}$.
Conditional on any pilot, the joint probability that the first
continuation has $E_C$ and the second has no mark or
$|\tau_2-\tau_1|\ge d$ is $O_L(e^{-\kappa D})$
for some $\kappa=\kappa(L)>0$.
\end{lem}

\begin{proof}
We may assume $L_z\le A-\eta D/2$ by the reciprocal martingale
bound. Set $\xi=\eta\omega/10^5$. We give two estimates under
this fixed pilot.

First, at a deterministic $s\in(z,z+2R]$ the event
$L_s\ge A-2\xi D$ on one continuation together with a mark
on it after $s+d/2$ has exponentially small probability.
Indeed the log increment is at least $g=\eta D/4$. Put
\[
 J=\int_z^s X_t\dd t,\qquad B_*=\int_z^s e^t b_t\dd t.
\]
Restart the martingales of \eqref{eq:drift} at $z$.
We have $J\ge g/2$ except for an exponentially small error by
$\E\exp(M_s^{(1)}/4-J/16)\le1$. For $\theta=1/8$,
\[
 \E\exp\{\theta(J-B_*\cdot a)-\theta^2J\}\le1
\]
by $J-B_*\cdot a=(M_s^{(2)}-M_s^{(1)})/2$ and Cauchy--Schwarz
applied to the two exponential martingales. Take conditional
expectations of this exponential given the observations through
$u\ge s$. By the maximal inequality and Jensen, except with
probability $e^{-\theta g/8}$, simultaneously
\[
 B_*\cdot e^{-u} b_u\ge(1-\theta)J-g/8\ge J/2
 \qquad (u\ge s,\ J\ge g/2).
\]
Use rational times and continuity here. Since
$\|B_*\|^2\le2Re^{2s}J$, we get $X_u\ge g/(16R)$.
Also $M_u^{(1)}-M_s^{(1)}\ge-\xi D-\tfrac12\int_s^u X_t\dd t$
for all $u\ge s$ except with probability $e^{-\xi D/2}$,
again by the exponential martingale. Thus for $u\ge s+d/2$,
\[
 L_u\ge A+\eta D(u-s)/(256R).
\]
Integrate the resulting rate bound
$R^{-1}\exp(-\eta D(u-s)/(256R))$ to prove the estimate.

Second, let $0<v<v'\le2R$ with $v'-v\ge d/10$.
For distinct continuations $i,j$ and every $h$,
\begin{equation}\label{pc:two}
 \Prob\{L^{(i)}_{z+v}\ge h,\ L^{(j)}_{z+v'}<h-\xi D
                      \mid W_z\}\le e^{-\omega\xi D/40}.
\end{equation}
In fact on one continuation, conditional also on $a$, the two
observations are Gaussian with scalar correlation
$c=\sqrt{(e^{2v}-1)/(e^{2v'}-1)}\le\sqrt{v/v'}\le1-\omega/40$.
By Lemma~\ref{bg:hyper}, the product
of the two test probabilities under this conditioning is at most
the probability of both on a single continuation raised to $1-c$.
Average over $a$ and use concavity of the power $1-c$.
The single continuation now requires a drop of at least
$\xi D$, which proves \eqref{pc:two}.

Partition $C$ into $O_L(1)$ intervals of length at most $d/100$.
Suppose the low last mark $\tau_1$ belongs to the interval
starting at $x$. Any deterministic interval in the calendar
of length at least $.1d$ containing no mark has $L\ge A-\xi D$
on at least half its length except with probability at most
$\exp(-.05\omega e^{\xi D})$, by conditioning on the path.
If $\tau_2$ is missing or $\tau_2\le\tau_1-d$, the interval
$[x-.6d,x-.4d]$ has no second mark. The first path at $x-.2d$
has $L^{(1)}<A-2\xi D$ except for a drop of at least
$(\eta-2\xi)D$ before the low mark. Probe the second path
uniformly in the empty interval and apply \eqref{pc:two} at
each fixed pair of times. This costs at most twice the bound
there plus the exceptions, since a uniform probe hits the high
part with probability at least $1/2$.

If $\tau_2\ge\tau_1+d$, probe the first path uniformly in
$[x+.1d,x+.2d]$, which has no first mark. These times and
$s=x+.4d$ lie within the calendar whenever this case is
possible. By the same argument $L_s^{(2)}\ge A-2\xi D$
except for exponentially small joint probability. But
$\tau_2\ge s+d/2$, so the first estimate applies.
Summing over the partition proves the lemma.
\end{proof}

\subsection{Removing the conditioning on the noise}

Write $G=G_{C,Z}$ within a cell. Fix
$0<\nu<\min(\eta/8,\kappa/2)$ and use only pilots with
\begin{equation}\label{pc:elig}
                   m(G)\ge e^{-\nu D}\max(1,F_z(Z)).
\end{equation}
We first show that the other pilots cost $o(D)$ in gain.
On them discard the part where
$G(U)\le e^{-\nu D/4}F_y(pZ+b_0U)$.
Equation \eqref{pc:split} applied to the single function $F_y$
projects it to $F_Y$, so this costs $o(D)$ since there are
$O(Ne^L)$ active cells per selection and $M_D=O(1)$.

On the remaining part we may assume
$F_y(pZ+b_0U)\ge e^{-\nu D/8}\max(1,F_z(Z))$.
Indeed, on a marked path with $L_\tau\le\Lambda$, except
on probability $o(1)$, no fall through $\nu D/8$ occurs up
to $\tau$, including from level zero at $-\infty$.
A hit of $3D$ followed by a mark costs at most
$e^{\Lambda-3D}$. Otherwise use the reciprocal martingale
bound at zero and after first hitting each of the positive
multiples of $\nu D/16$ up to $3D$. Since the density $G$
represents the law restricted to $E_C$, and only one cell
occurs per block on any path, this exception costs $o(N)$
in mass and hence $o(D)$ by \eqref{pc:small}.

Now $r\le e^{-\eta D}$ and failure of \eqref{pc:elig} give
$\log((r+G)/(r+m(G)))\ge\nu D/2$ on the remainder. The
nonnegative function
\[
 (r+G)\log\frac{r+G}{r+m(G)}-G+m(G)
\]
integrates to $J_r(G)$ in $U$. Thus \eqref{pc:total} bounds
the remaining mass by $O_\nu(1)$, which suffices by
\eqref{pc:small}.

On an eligible pilot write $\pi_i(Z)$ for the posterior
probabilities of the labels $a_i'$ and
$\alpha_i=\Prob(E_C\mid W_z=Z,a=a_i')$. Conditional on this
pilot and label, $(W_y-pZ)/b_0$ is a standard Gaussian
translated by $b_0 e^y a_i'$. Denote its density relative
to $\gamma$ by $f_i$ and the corresponding subdensity
restricted to $E_C$ by $g_i$. Thus
\[
 G=\sum_i w_i g_i,\quad
 w_i=F_z(Z)\pi_i(Z),\qquad
 0\le g_i\le f_i,\qquad m(g_i)=\alpha_i .
\]
On ineligible pilots set the weights to zero. We claim
\begin{equation}\label{pc:pure}
 \Sigma\sum_i w_i\alpha_i(1-\alpha_i)
                 \le O(1+\eta D/L)+o(1).
\end{equation}
This is the cost of $E_C$ on the first continuation but not
the second, integrated with the pilot density. The exception
in Lemma~\ref{pc:pair} costs
$O_L(e^{-(\kappa-\nu)D}N)$ by \eqref{pc:elig}.
The last mark $\tau_1$ of the first continuation within
$d$ of either boundary of its cell costs
at most $2\eta N$ after averaging the grids. Indeed integrating
the pilot density gives the original first marginal path, and
a last mark in $C$ is the last mark of the full calendar.
Otherwise the last mark of the second continuation lies in the same cell. Its
having height above $A+\eta D$ costs at most
$(r/R)e^{-\eta D}$ per pilot by integrating the rate, so
\eqref{pc:elig} again suffices. The remaining failure requires
$|L_{\tau_2}^{(2)}-A|\le\eta D$. Use the original second marginal
path and count at most $1+2\eta D/L$ blocks per marked point.
This gives \eqref{pc:pure}.

Set $\beta=e^{-2L}$. In each cell keep only the labels with
$\alpha_i\ge1-\beta$ and write $g=\sum w_i g_i$, $f=\sum w_i f_i$
over these labels. The additional omitted mass is at most
$\beta^{-1}$ times \eqref{pc:pure}, so the loss in gain is
$O(e^{-L}D)+o(D)$ by \eqref{pc:small}.

\begin{lem}\label{pc:restore}
For such $f,g$ and every $s>0$,
\[
 \Ent(P_s f)\le\frac{\Ent(g)+3m(f)}{1-\beta}
                         +\frac{4\beta m(f)}{s}.
\]
\end{lem}
\begin{proof}
Normalize $m(f)=1$, ignoring the trivial zero case.
Write $h=P_s f$, $k=P_s g$, $\ell=(\log h)_+$ and
$J(s)=\Ent(h)$. Since $k\log(h/k)\le h-k$ and $m(k)\le1$,
\[
 \int k\ell\dd\gamma\le\int k(\log k)_+\dd\gamma+1
                       \le\Ent(g)+2 .
\]
Under each translate $h_i=P_s f_i$ the ratio $(P_sg_i)/h_i$
lies in $[0,1]$ with mean at least $1-\beta$ and variance
at most $\beta$. Thus
\[
 (1-\beta)\int h_i\ell\dd\gamma
 \le\int(P_sg_i)\ell\dd\gamma
       +\sqrt{\beta\int h_i\|\nabla\ell\|^2\dd\gamma}
\]
by Cauchy--Schwarz and Gaussian Poincar\'e. The latter follows
by integrating the derivative of $\int(P_v\ell)^2\dd\gamma$
and commuting the gradient, then translating. Here $\ell$ is
Lipschitz. Average over the labels and apply \eqref{pc:info}
to obtain
$(1-\beta)J(s)\le\Ent(g)+3+\sqrt{-\beta J'(s)}$.
Where $J$ exceeds $(\Ent(g)+3)/(1-\beta)$, the reciprocal of
the excess has derivative at least $(1-\beta)^2/\beta$.
Integrate from zero and restore the mass.
\end{proof}

\subsection{The projection bound}

Take $\sigma=e^{-L}$ and $\widetilde f=P_\sigma f$, still
a mixture of translates. On eligible pilots $m(G)\ge r$,
so by \eqref{pc:thin} at threshold zero, twice,
\[
 \Ent(g)\le\Ent(G)+m(G)\log2\le J_r(G)+3m(G)\log2 .
\]
Equations \eqref{pc:total}, \eqref{pc:mass}, \eqref{pc:chron}
and Lemma~\ref{pc:restore} now give
\begin{align*}
 \Sigma\Ent(\widetilde f)&\le\Lambda+O(D/L)+o(D),\\
 L\,\Sigma m(\widetilde f)&\le
 \frac{(1-I_D+11\rho+\delta/(2n))D}{1-\beta}+o(D).
\end{align*}
Here we used $(1-\beta)m(f)\le m(g)\le m(G)$.

In \eqref{pc:split} we may increase $g$ to $f$ and bound
$P_{s_C} f$ by the supremum of $P_v\widetilde f$ for
$e^{-L}\le v\le1$. Drop the activity and selection indicators,
then apply Proposition~\ref{sc:main} in $U$ and sum.
The error there is $O(L^{-1/4}D)+o(D)$, and the losses
in \eqref{pc:gain} and thereafter are $O(D/\sqrt L)+o(D)$.
Send $D$ to infinity at fixed parameters, then $\rho$ to
zero, then $L$ to infinity. Removing the remaining meshes
as in Section~\ref{sec:activation} gives \eqref{eq:proj}.

\section{First visits with a past condition}\label{sec:first}

We now return to log strengths. The aim is to express
the same selected mass by spatial derivatives of $F_t$
at heights reached after the delays $d_i$ of
Section~\ref{sec:activation}. All cutoff functions used
below can be chosen as squares of smooth functions with
the stated derivative bounds on their square roots.
Constants in estimates in this section can depend on the
fixed mesh and cutoff parameters.

\subsection{A square estimate}

Write $\delta_F Y=(w-b)\cdot Y-\operatorname{tr}DY$
for the spatial adjoint of the gradient under $F_t\gamma$.
The first index of a derivative matrix is the output index.
For smooth compactly supported $Y$, two integrations by parts give
\[
 \E_t(\delta_F Y)^2
  =\E_t Y\cdot\nabla\delta_F Y
  =\E_t\{\|Y\|^2-Y^\top Q_tY+\tr((DY)^2)\}.
\]
Indeed differentiating $\delta_F Y$ gives
$(\mathrm{Id}-Q_t)Y$ and the adjoint applied to each
derivative of $Y$. Hence for a scalar cutoff $\psi$,
\begin{equation}\label{eq:adjoint}
 \E_t\psi^2(\delta_F Y)^2\lesssim
 \E_t\{\psi^2(\|Y\|^2+\|DY\|_{\HS}^2)
                         +\|\nabla\psi\|^2\|Y\|^2\}.
\end{equation}
This follows by applying the square formula to $\psi Y$.
The equality of the first and last expressions extends to
weakly differentiable fields with $Y,DY,\|w\|Y$ square
integrable under $F_t\gamma$. Cut off on large balls, then
mollify there, where the weight is smooth and bounded above
and away from zero. This gives convergence in all three
norms. For fixed data and a compact time interval the score
$b$ and its derivative are bounded, so each term in that
equality converges. We use the same approximation for
products in \eqref{eq:adjoint}. Weak derivatives vanish
almost everywhere on each fixed level set, as follows by
restriction to almost every coordinate line and the
one-dimensional differentiation theorem.

For $A=(1+\rho)D$ and $t<s$ write
\[
           Z(t,s)=P_{s-t}(F_s\wedge e^A).
\]
The following bound has no dependence on the time horizon,
\begin{equation}\label{eq:strip}
   \int_{-\infty}^{\infty}\int_{-\infty}^s
    \int\frac{(\partial_t Z(t,s))^2}{F_t}\dd\gamma\dd t\dd s
                     \le (A+1)/2 .
\end{equation}
In fact $C=\nabla Z/F_t$ satisfies $\cA C=C$ by the
Gaussian commutator and $\partial_t Z/F_t=\delta_F C$.
The derivative of $\E_t\|C\|^2$ at fixed $s$ is
$2\E_t(\|C\|^2+\|DC\|_{\HS}^2)$. Integrate and apply
the square formula. At the right endpoint this expectation
is bounded by $\E_s X_s\ind_{\{L_s<A\}}$.
For instance,
\[
      C(t,W_t)=e^{t-s}
       \E[b_s\ind_{\{L_s<A\}}\mid W_t]
\]
on the tilted path, by Gaussian differentiation. This
also justifies passage to the nonsmooth terminal cap.
Integrating over $s$ gives \eqref{eq:strip} by the
occupation potential at $A$ in Section~\ref{sec:path}.

\subsection{The past is usually available at a selected point}

For $1\le i<n$ let
\[
       K_i(t,w)=\Prob(t_i^-\le t-d_i\mid W_t=w).
\]
Take the version given by the centered backward process,
so this is defined also at selected observations.

\begin{lem}\label{le:launch}
Suppose a selection in $[l_0,l_1]$ satisfies
\eqref{eq:loss}. For every fixed $\eps>0$ and $i$, the cost
in $\ind_{\cE}F_Y(W)$ of
\[
           L_Y(W)\ge a_i,\qquad K_i(Y,W)\le1-\eps
\]
is $o(D)$. The assertion is uniform for a family satisfying
the clipping hypothesis uniformly.
\end{lem}

\begin{proof}
Keep $H(W)\le L_Y(W)+B_0$ at a cost $O(e^{-B_0}D)$,
for fixed $B_0>0$. Put $r=d_i$ and tile the line by
cells $[d,d+r]$ with a uniformly random common origin
modulo $r$, independent of everything else. On each cell
define
\[
 R_t=Z(t,d+2r),\qquad
 Z_t^0=\Prob(t_i^->d-r\mid W_t).
\]
At a selected point in the lemma $Z_t^0\ge\eps$.
The lag $d+2r-t$ is at most $2r$, less than $d_Y$
for large $D$ because $L_Y\ge a_i$. Clipping loss at fixed $t$
is nondecreasing in the lag by Jensen's inequality.
Thus $R_t\ge.99F_t$ at the selection except at $o(D)$
cost, uniformly in the origin by \eqref{eq:loss}.

Choose smooth $0\le\varphi\le1$ vanishing through $\eps/2$
and one from $\eps$ onwards, and set $c=e^{-B_0}/4$.
It suffices to bound the sum over cells of the expected
maxima of
\[
       \ind_{\{a_i\le H\le D+\sqrt D\}}
                         (R_t\varphi(Z_t^0)-c e^H)_+ .
\]
Use the average and the total variation on each cell.
Where these terms are supported,
$Z_t^0\ge\eps/2$ and $a_i+\log c\le L_t\le D+\sqrt D$.
The total area in units $F_t\dd\gamma\dd t/r$
is bounded even on the enlarged sets
\[
       Z_t^0\ge\eps/3,\qquad L_t\ge a_i-\delta B/4 .
\]
Indeed insert $3Z_t^0/\eps$ and return to the tilted path,
on which $d-r<t_i^-\le t$ in this integral. For any
finite hit the times have total length at most $2r$.
This bounds the average terms since $R_t\le F_t$.

For the variation, the expectation over origins of
\[
        \sum_d\int_d^{d+r}\int
                      r\,(\partial_t R_t)^2/F_t\dd\gamma\dd t
\]
is $O(D)$ by \eqref{eq:strip}, since at each $t$ averaging
uses a uniform lag in $[r,2r]$. Also $Z_t^0$ is a
forward Gaussian evolution of a function between zero
and one from $d-r$, so
\[
     \partial_t Z_t^0=\cL Z_t^0,\quad
     \|\nabla Z_t^0\|\lesssim r^{-1/2},\qquad
     \|\nabla^2 Z_t^0\|_{\HS}\lesssim r^{-1}
\]
by the first two orders of Gaussian kernel differentiation
and Bessel's inequality. The sum of the integrals of
$r|\cL Z_t^0|^2$ in $F_t\dd\gamma\dd t$ on the support
is $O(D)$. To see this write
$\cL Z_t^0=-\delta_F\nabla Z_t^0-b\cdot\nabla Z_t^0$.
In the first term use \eqref{eq:adjoint} with a smooth
product cutoff equal to one on the support and supported
on the enlarged sets with $L_t\le2D$, with derivatives
$O(1)$ in $Z_t^0$ and $O(1/D)$ in $L_t$. The resulting
bound is an integral of
$C(r^{-1}+1+X/D^2)$ over these sets, which is $O(1)$
by the area and occupation estimates. For the second term
use the $O(D)$ occupation of $X$ on the height range.
Since $R_t\le F_t$, Cauchy--Schwarz against the area bound
now gives summed variation $O(\sqrt D)$ after averaging.
This proves the claim on sending $B_0\to\infty$.
\end{proof}

\subsection{Differentiating the past condition}

For fixed $0<\eps<1/10$ choose $k_i=\phi(K_i)$ with
$\phi$ smooth and nondecreasing, zero near zero, one
on $[1-\eps,1]$, and
$0\le\phi(x)\le\min(1,(1+3\eps)x)$ on $[0,1]$.
Such a function with smooth square root is obtained by
making the transition within $[1-2\eps,1-\eps]$.
Use $0\le f_i\le1$ supported on
$[a_i+\delta B,a_{i+1}-\delta B]$, one outside the
collars of width $2\delta B$ on that band, with first
derivatives $O(1/D)$. Here and below $f_i$ is a height
cutoff, independent of the switch notation in
Section~\ref{sec:predict}.

We need
\begin{align}
 \int\E_t\|\nabla\sqrt{k_i}\|^2\ind_{\{L_t\ge a_i\}}\dd t
                  &\lesssim 1, \label{eq:pastspace}\\
 \int F_t\ind_{\{L_t\ge a_i\}} e^{-2(L_t-a_{i+1})_+}
                   |\dd_t k_i|\dd\gamma &\lesssim1+\sqrt D .
                                                  \label{eq:pasttime}
\end{align}
The second integral allows the time derivative to be a
measure. For the first, note that
\begin{equation}\label{eq:collar}
 \int\E_t\ind_{\{L_t\ge a_i-\delta B/4,\ K_i\le1-\eps/2\}}\dd t
                 \le2d_i/\eps .
\end{equation}
Indeed insert $2(1-K_i)/\eps$ and the times lie within
$d_i$ after $t_i^-$ on the tilted path.
By conditioning at $t-d_i$ the same gradient and Hessian
bounds as for $Z_t^0$ hold with $r=d_i$, proving
\eqref{eq:pastspace}.

The forward equation for the past probability has a
nonnegative source,
\[
            \dd_t K_i=(\cL K_i)\dd t+\dd\nu_i,\qquad
                    \int F_t\dd\nu_i\dd\gamma\le1.
\]
Indeed under the centered stationary path take the joint
hitting measure of $(t_i^-,W_{t_i^-})$ on finite hits.
Propagate each mass by the centered Gaussian kernel up to
$t$, starting its contribution at $t_i^-+d_i$. This represents
$K_i(t,\cdot)\gamma$ by the strong Markov property. The
source inserts the hit mass after propagation by $d_i$.
Its pairing with $F_t$ equals the hitting probability under
the tilt, by $P_{d_i} F_{t_i^-+d_i}=F_{t_i^-}$ at each
given hit time and optional stopping of the likelihood
on finite intervals followed by exhaustion. Equivalently,
one may use stopping times bounded above and the density
of the path up to that upper endpoint.
This representation is of locally bounded variation in time
for fixed $w$. On positive lag the kernels and their time
derivatives are bounded locally in $w$, uniformly in the
starting point when the lag is bounded below.
The hitting time has no finite atom since $L_t$ at each
fixed time has a continuous law. Indeed $F_t$ is strictly
convex on lines parallel to any label. Thus the time product rule applies to
$\phi(K_i)$, and the source costs $O(1)$ in
\eqref{eq:pasttime}.

For the generator term use
$\cL K_i=-\delta_F\nabla K_i-b\cdot\nabla K_i$.
As in Lemma~\ref{le:launch}, insert in \eqref{eq:adjoint}
a cutoff on the collar \eqref{eq:collar}, one when
$L_t\ge a_i$ and $K_i\le1-\eps$, with derivatives
$O(1/D)$ in $L_t$ and $O(1)$ in $K_i$.
For the upper tail multiply the cutoff by a smooth upper
bound for $e^{-2(L_t-a_{i+1})_+}$, comparable to that
weight, with derivative bounded by its constant multiple.
Using \eqref{eq:collar} and \eqref{eq:occupation} on the
band and on successive unit intervals above it shows that
the weighted square integral is $O((1+D)/d_i)$ for both
terms. Cauchy--Schwarz with \eqref{eq:collar} proves
\eqref{eq:pasttime}.

\subsection{Moving the selection to its first visit}\label{rec:transfer}
There is a small issue in using Lemma~\ref{le:launch} for
the running maximum. The first time a value was attained
can precede the selection by an arbitrary amount. We show
that the clipping condition persists at these earlier times.

Fix $L_0>0$ and omit selections with $L_Y<2\sqrt D$ or
$F_{l_0}\ge e^{-L_0}F_Y$, at a cost $O(\sqrt D+e^{L_0})$
in expected selected likelihood by Lemma~\ref{bg:weak}
and $\E F_{l_0}=1$. For $0\le v\le L_0$ take $Y_v$ to be
the first $t\ge l_0$ with $F_t=e^{-v}F_Y$, retaining the
same event. These times lie in $[l_0,Y]$ and are measurable
by continuity. They have $L_{Y_v}\ge\sqrt D$.
We claim that \eqref{eq:loss} holds at $Y_v$ uniformly
in $v$ for each fixed $\rho$.

Let $\mathcal K=\{H\le D+\sqrt D\}$.
We need a weighted version of \eqref{bg:exit}. If $K$ is
symmetric convex, $u$ is a bounded nonnegative Lipschitz
function and $f$ is smooth convex with derivatives of at
most exponential growth, then
\[
       -\int_K u\cL f\dd\gamma\le
             \int_K\|\nabla u\|\,\|\nabla f\|\dd\gamma .
\]
Indeed in the covariance proof of \eqref{bg:restricted} use
$(u\nabla f)(S)$ in place of $\nabla f(S)$. The additional
term is the pairing of $\nabla u$ and $\nabla f$ through a
matrix of operator norm at most one. The calculation holds
for derivatives of at most exponential growth by cutoff
and Gaussian integrability, since $S$ is Lipschitz.
Thus if $g_t$ is nonnegative even convex in space and
$(\partial_t+\cL)g_t\le A_t$ with $A_t\ge0$, the same
successive intersection proof on a dense grid gives
\begin{equation}\label{rec:weighted}
 h\int_\mathcal K u\ind_{\{\sup_{t\in I} g_t>h\}}\dd\gamma
 \le\int_\mathcal K u g_{\inf I}\dd\gamma+
 \int_I\int_\mathcal K(u A_t+
            \|\nabla u\|\,\|\nabla g_t\|)\dd\gamma\dd t .
\end{equation}
Here the functions used will be smooth in the interior
and continuous to the endpoints, with integrable right sides.
Between consecutive grid points one integrates against
the last intersection, still symmetric and convex.

Fix the grid band of $Y$ at $\rho/2$ with spacing $d$.
Only finitely many bands, bounded in number at fixed $\rho$,
are needed. Outside $o(D)$ cost, \eqref{eq:loss} at $\rho/2$
and monotonicity of the loss in the lag give
\[
 \beta(w):=\sup_{t\in\RR}\log\max\{1,
              P_d(F_t\wedge e^{(1+\rho/2)D})(w)\}
 \ \in\ [L_Y-\log 2,H]
\]
at the selection. Its Lipschitz constant is $O(\sqrt{D/d})$.
Indeed the log derivative of $P_d f$ equals the Gaussian
noise mean weighted proportionally to the kernel integrand
times $(e^{2d}-1)^{-1/2}$. If $0\le f\le e^{(1+\rho/2)D}$
and $P_d f\ge1$, the relative entropy of this weight is
at most $(1+\rho/2)D$, bounding the squared norm of that
mean by twice this quantity by the Gaussian exponential
moment. Truncation at zero and taking suprema preserve
the Lipschitz bound. Impose $H\le L_Y+B_0$ at cost
$O(e^{-B_0}D)$ by Lemma~\ref{bg:weak}. Thus
$|\beta-L_{Y_v}|\le C_0=B_0+L_0+1$.

Fix also the band of $Y_v$ at $\rho$. Its spacing
$\eta$ satisfies $\eta/d\le 2e^{-3\rho D}$ by the
definitions and $L_{Y_v}\le L_Y$. On each grid interval
$I_j=[s_j,s_{j+2}]$ from a grid point to its second
successor, starting with $s_0=l_0$ and including all
$s_j\le l_1$, set
\[
   A=(1+\rho)D,\qquad
   g(t,w)=P_{s_{j+2}-t}[(F_{s_{j+2}}-e^A)_+](w).
\]
Here $g$ depends on $j$. Both $g$ and $F=F_t$ solve the
backward equation and $(F-e^A)_+\le g\le F$. Write
$m_t=\int(F_t-e^A)_+\dd\gamma$, nondecreasing and at most
one by Jensen. On $\mathcal K$ the lower comparison is zero,
so $\int_\mathcal K g(t,w)\dd\gamma\le m_{s_{j+2}}-m_t$.
Telescoping gives
\[
 \sum_j\int_\mathcal K g(s_j,w)\dd\gamma\le2,\qquad
 \sum_j\int_{I_j}\int_\mathcal K g\dd\gamma\dd t\le4\eta.
\]
We also have
\begin{equation}\label{rec:energy}
 \sum_j\int_{I_j}\int_\mathcal K
              \frac{\|\nabla g\|^2}{1+g}\dd\gamma\dd t=O(D).
\end{equation}
Use $f(x)=(1+x)\log(1+x)-x$ and a smooth squared cutoff
$0\le\xi\le1$, equal to one through $D+\sqrt D$, zero
from $A$, with $|\xi'|\lesssim\sqrt{\xi}/D$ and
$|\xi''|\lesssim D^{-2}$. Evaluate $\xi$ and its derivatives
at $\log F$. Applying $\partial_t+\cL$ to $\xi f(g)$ gives
\[
 \xi\frac{\|\nabla g\|^2}{1+g}
  +f(g)(\xi''-\xi')X
  +2\xi'f'(g)\nabla g\cdot b .
\]
On the support, $f(g)\lesssim Dg$ and
$|f'(g)|\lesssim D\sqrt{g/(1+g)}$. Absorb half the first
term. The remaining error is bounded by $CF X\ind_{\{L_t\le A\}}$,
which costs $O(D)$ over the entire time axis.
The cutoff product is zero at the right endpoint and
nonnegative at the left. Integrate in time and space, using
overlap at most two almost everywhere. Endpoint passage uses
dominated convergence for the values and Fatou's lemma for
the nonnegative energy. Specifically the cost bound follows
by differentiating $\int\Psi(F_t)\dd\gamma$ with $\Psi(x)=x\log x$
through $e^A$ and affine continuation above. The derivative
is $\E_t X\ind_{\{L_t<A\}}$ by integration by parts and
the backward equation, also by smoothing at the join.
The integral lies in $[0,A+1]$ by Jensen and the unit mean.
This proves \eqref{rec:energy}.

Take a smooth convex $\psi$ vanishing at zero with derivative
increasing from zero to one as $\log x$ goes from $D^{1/4}$
to $2D^{1/4}$, constant outside, and
$\psi''(x)\le C D^{-1/4}\ind_{\{x\ge1\}}/x$ for $x>0$.
Apply \eqref{rec:weighted} to $\psi(g(w))+\psi(g(-w))$.
The sum of integrated sources
$\psi''(g)\|\nabla g\|^2$ and their reflections costs
$O(D^{3/4})$ by \eqref{rec:energy}. Fix $c_0>0$.
If $g(Y_v,W)\ge c_0F_{Y_v}$ using the specified second
successor, then $\psi(g)\ge g/2$ there for large $D$.
For $i=0,1,\ldots$ use a weight $u_i$ equal to one on
$\beta\in[i,i+1]$, decreasing linearly to zero within one
unit on either side. Use threshold $h=c_0e^{i-C_0}/4$.
On the indicated range of $\beta$, the threshold is
exceeded and $F_{Y_v}\le e^{i+1+C_0}$.
Summing \eqref{rec:weighted} over $i,j$, the expected
likelihood on these selections costs at most a constant
depending on $c_0,C_0$ times
\[
 1+D^{3/4}+\sqrt{D/d}\sum_j\int_{I_j}\int_\mathcal K
             \ind_{\{g\ge1\}}\|\nabla g\|\dd\gamma\dd t
 \ \lesssim\ 1+D^{3/4}+D\sqrt{\eta/d}=o(D).
\]
Here we used bounded overlap of the weights,
symmetry of $\mathcal K$ and Cauchy--Schwarz with
\eqref{rec:energy} and the integrated mass bound.
Since $g\le F$, sum over the finitely many band pairs,
then let $c_0\downarrow0$ and $B_0\uparrow\infty$.
This establishes \eqref{eq:loss} for the first visits.

\subsection{The weighted record identity}

For $l_0\le t\le l_1$ use
\[
  V_t(w)=\max(1,\sup_{l_0\le s\le t}F_s(w)),\qquad
        u=F_t/V_t,\qquad e=\nabla\log V_t .
\]
The functions $V_t,\log V_t,u$ are locally Lipschitz
in time and space for fixed data. Take a measurable
version of the almost everywhere spatial gradient $e$.
The argument uses no derivatives of $e$.
We have $\partial_t V_t\ge0$, supported on $u=1$.
Set
\[
        {\cal M}_i=\int_{l_0}^{l_1}
             \int k_i f_i(\log V_t)\partial_t V_t\dd\gamma\dd t .
\]
Then
\begin{equation}\label{eq:Mrecord}
                  D^{-1}\sum_i{\cal M}_i\ \ge\ M_D-o_*(1).
\end{equation}
In fact fix $L_0>0$ and use first visits to the levels
$F_Y e^{-v}$ for $0\le v\le L_0$ at selected observations.
By Section~\ref{rec:transfer}, except for initial omissions of
$o(D)$ cost, the first visits exist and satisfy \eqref{eq:loss}
uniformly for fixed $L_0$. On these visits
Lemma~\ref{le:launch} gives $k_i=1$ for the band containing
the visited height outside negligible cost, for every
fixed $\eps$. At fixed $w$ the measure $\partial_t V_t\dd t$
pays $F_Y e^{-v}\dd v$ at the indicated first visits by
change of variables for a nondecreasing absolutely
continuous function. This use is pathwise in $w$ and
permits extra randomness in $Y$. The expected measure of
record increments in a log-height interval above zero
is at most twice its length by the weak bound. Hence
the removed collars and the first band cost
$O(\delta D+D/n)$, and levels above $D$ through $D+\sqrt D$
cost $O(\sqrt D)$ on the selection. First apply the
argument for fixed $L_0$, then let $L_0\to\infty$.
This proves \eqref{eq:Mrecord}.

For bounded, piecewise continuous $G$ on $[0,1]$ with
finitely many jumps and $G(u)=O(u)$ at zero, we have
\begin{equation}\label{eq:record}
 \int_{l_0}^{l_1}\E_t k_i f_i(L_t)G(u)b\cdot(b-e)\dd t
            ={\cal M}_i\int_0^1G(x)\dd x+o(D).
\end{equation}
Prescribe arbitrary bounded values at jumps.
Let $J(u)=\int_0^u G(s)\dd s/s$ and consider
$\int k_i f_i(L_t)J(u)\partial_t F_t\dd\gamma\dd t$.
Spatial integration by parts using
$\partial_t F_t=-\cL F_t$ gives the left side of
\eqref{eq:record} up to $O(1+\sqrt D)$, by the occupation
estimate, \eqref{eq:pastspace} and Cauchy--Schwarz.
The derivatives of $u$ vanish almost everywhere on each
of its level sets, so the chain rule gives the asserted
integrand also for these tests.

For the time integration use
\[
        B_i(F,V)=\int_0^F f_i(\log y)J(y/V)\dd y.
\]
Extend $J$ constantly above one. This primitive is continuously
differentiable on positive arguments by dominated
convergence. It is bounded in absolute value at $F_t,V_t$ by
$C F_t\ind_{\{L_t\ge a_i\}}e^{-2(L_t-a_{i+1})_+}$,
using $J(x)=O(x)$ and $F_t\le V_t$. Thus endpoint terms
are $O(1)$ and the derivative on $k_i$ costs $o(D)$
by \eqref{eq:pasttime}. On a changing record, the negative
of the $V$ derivative is
\[
             \int_0^1 f_i(\log V_t+\log s)G(s)\dd s.
\]
Replacing the cutoff by $f_i(\log V_t)$ gives an error
$O(1/D)$ below $a_{i+1}$, zero below $a_i$, and
$O(D^{-1}e^{-2(\log V_t-a_{i+1})})$ above $a_{i+1}$.
For the last assertion use the derivative bound relative
to the upper endpoint, where the cutoff is zero.
Integrating against record increments costs $O(1)$
by the same weak bound. This proves \eqref{eq:record}.

We also use two uniform spatial bounds on the band,
\begin{equation}\label{eq:negative}
 \int\E_t\ind_{\{a_i\le L_t\le a_{i+1}\}}\dd t=O(1),\qquad
 \int_{l_0}^{l_1}\E_t\ind_{\{a_i\le L_t\le a_{i+1}\}}
                        \avg{(v\cdot e)_-}\dd t=O(1).
\end{equation}
For the first, take $\xi(L_t)=1$ on the band, supported
in $[a_i/2,2D]$ with derivative $O(1/D)$.
The function $g=\sqrt{F_t}\xi(L_t)$ has support of
Gaussian probability at most $e^{-a_i/2}$. Therefore
\[
    (a_i/2)\int g^2\dd\gamma\le\Ent_\gamma(g^2)
                    \le2\int\|\nabla g\|^2\dd\gamma .
\]
The first inequality is Jensen's on the support.
The second is \eqref{bg:ls}.
Here $\Ent_\gamma(f)=\int f\log f\dd\gamma-
(\int f\dd\gamma)\log\int f\dd\gamma$.
Integration over $t$ proves the first estimate by occupation.
The same proof works on any fixed positive fractional
height range.

Convexity of $\log V_t$ gives
$(v\cdot e)_-\le H(w-v)$ for every label. For a standard
Gaussian $G$ and each fixed $v$ the entropy inequality gives
\[
 \E H(G)\xi(L_t(G+v))^2
 \lesssim \E\{\xi^2+|\xi'|^2 X\}(G+v),
\]
since $\E e^{H(G)/2}\lesssim1$ by the weak bound.
Indeed apply Jensen under the normalized weight $\xi^2$
to the exponential divided by that weight and use the
same logarithmic Sobolev inequality. Integrate over the
drawn label and over $t$. Occupation and the first estimate
give the second part of \eqref{eq:negative}. This
argument controls the negative part for each posterior
label before averaging, which will be needed for the
record term in the quadratic estimate.

\section{Localization for the quadratic problem}\label{sec:local}

\subsection{Signed overlaps}

For a double posterior draw write
$R_{ij}=v_i\cdot v_j$ and $N_{ij}=(-R_{ij})_+$, resetting
$i$ and $j$ to label indices where appropriate. Define
\[
 \epsilon_D=e^{-a_1/20},\quad
 \mathcal N=\avg{N+N^2+N^4},\quad
 w_i^*=v_i\cdot b,
\]
\[
 \cR=(1+X)\avg{N+N^2}
            +\avg{(N_{ij}+N_{ij}^2)(1+N_{ij}+|w_i^*|)} .
\]
All powers of entries inside the averages are scalar.
Use the path between $t_1^-$ and $t_n$ if it starts,
stopping early if $L_t\le a_1/2$ or
$\mathcal N\ge\epsilon_D^2$, including at the start.
Denote the retained path interval by $\mathcal I$,
empty if there is no start or an initial failure.
Early failure has probability $o(1)$. The drawdown
bound handles the first condition. For the second let
$F_t^\Sigma$ be the likelihood for a sum of two
independent labels. For each fixed positive integer $k$,
\[
             F_t^2\avg{N^k}\le C_k F_t^\Sigma,
\]
since $(-x)_+^k e^x$ is bounded. The ratio
$F_t^\Sigma(W_t)/F_t(W_t)$ is a nonnegative martingale
under the tilted observation law, of mean one.
Its maximal inequality on $L_t\ge a_1/2$ proves the claim.
The endpoints of any nonempty stopped interval have
$\mathcal N\le\epsilon_D^2$ by continuity.

The expected integrals over $\mathcal I$ of $1$ and $X$
are respectively $O(1)$ and $O(D)$ by
\eqref{eq:negative} and \eqref{eq:occupation}.
Moreover
\begin{equation}\label{eq:smallR}
                   \E\int_{\mathcal I}\cR\dd t=o(1).
\end{equation}
For a label index $i$ write $p_i$ for its posterior
probability. We have
\[
             \cA p_i=0,\qquad
             \nabla p_i=p_i(v_i-b).
\]
The first identity follows from applying the backward
equation to $F_t p_i$. At $k=1,2$ the product rule gives
\[
 \cA\avg{N^k}=2\avg{N_{ij}^k(k-N_{ij}-w_i^*-w_j^*+X)} .
\]
The negative part of $w_i^*$ is at most the posterior
average of $N_{ij}$ over $j$, so its term with $N^k$
is bounded by $\avg{N^{k+1}}$ by Young's inequality.
Integrating the last generator identity and using the
endpoint bounds gives \eqref{eq:smallR}. Stopped generator
arguments here and below may first be used with a
deterministic finite right endpoint and then exhausted.
The time $t_n$ is almost surely finite.

\subsection{Switches and weights}

For $1\le i\le n$ let $\sigma_i$ be the first time from
$t_i^-$ through $t_i$ at which
\[
             X_t\le e^{(1+11\rho)D-a_i},
\]
taking $t_i$ if no such time occurs and infinity if
$t_i^-$ is missing. These stopping times are ordered.
Let $\chi_i(t,w)$ be the conditional probability given
$W_t=w$ of membership at $t$ in the interval
$\mathcal I\cap[\sigma_i,\sigma_{i+1})$.
Endpoint conventions are immaterial in the integrals.
These are past events, so
\begin{equation}\label{eq:chi}
                  \int\E_t\|\nabla\chi_i\|^2\dd t\le1 .
\end{equation}
For a proof, approximate entrance and exit by delaying
them to a discrete time grid on a compact interval.
Between grid points the conditional probability evolves by
the forward centered semigroup, so
$\partial_t\E_t\chi^2=-2\E_t\|\nabla\chi\|^2$ by the
backward equation for $F_t$. At jumps the increases in
this integral sum to at most twice the total entrance
probability by $0\le\chi\le1$ and conditional expectation.
Include the initial mass as an entrance. The delayed
indicators converge in space-time $L^2$ on compact
intervals by dominated convergence, hence so do their
conditional probabilities. Weak lower semicontinuity
and exhaustion give \eqref{eq:chi} for the weak
spatial gradients.

For fields $Y_i$ put
\[
 \psi_i=\sqrt{k_i f_i(L_t)}\,\chi_i,\qquad
 [Y]=\frac1D\sum_{i=1}^{n-1}
               \int_{l_0}^{l_1}\E_t\psi_i^2 Y_i\dd t.
\]
Thus the bracket is positive, and any estimate for the
integral of a nonnegative field over each stopped interval
also holds after this weighting. We have
\begin{equation}\label{eq:small}
      [1]=o(1),\qquad
      D^{-1}\sum_i\int_{l_0}^{l_1}
                     \E_t\|\nabla\psi_i\|^2\dd t=o(1),
      \qquad [\avg{(v\cdot e)_-}]=o(1).
\end{equation}
Indeed use \eqref{eq:negative}, \eqref{eq:chi},
\eqref{eq:pastspace} and the derivative bound on
$\sqrt{f_i}$. Any field defined only on an open
neighborhood of the signed cutoff can be extended by a
smooth cutoff there, constant one near
$\mathcal N\le\epsilon_D^2$, since $\psi_i$ vanishes
outside that region almost everywhere.

We claim
\begin{align}
 [X]&\le I_D+o_*(1),\label{eq:X}\\
 [G(u)b\cdot(b-e)]&\ge
                 M_D\int_0^1G(x)\dd x-o_*(1)
                           \qquad (G\ge0), \label{eq:recordlow}\\
 [X\ind_{\{X>\Lambda_i e^{-\rho D}\}}]&=o_*(1),\qquad
                  \Lambda_i=e^{(1+13\rho)D-a_i} .
                                               \label{eq:high}
\end{align}
The second assertion uses the class of fixed tests of
\eqref{eq:record}. For \eqref{eq:X}, replace $k_i$ in
the upper bound by $(1+3\eps)K_i$ and omit $\chi_i^2$.
After returning to the tilted path,
\eqref{eq:trigger} restricts to $A_i$ up to exceptional
cost $o(D)$ per band by the second moment of
\eqref{eq:occupation}. That event is known at $t_i$,
so the remaining integral in the band costs at most
$B\Prob(A_i)$ in expectation before the factor
$1+3\eps$. This proves \eqref{eq:X} when $\eps$
is sent to zero.

Inserting $\chi_i^2$ in the weighted record identity
loses at most $o(D)$ per band in any bounded multiple
of $X$. Indeed $1-\chi_i^2\le2(1-\chi_i)$, so the loss
is bounded by twice the unweighted band occupation
outside the assigned stopped interval. Before $\sigma_i$
the band has not been reached, and after $\sigma_{i+1}$
a drop by at least $\delta B/2$ is needed to reach the
support of $f_i$. The remaining exceptions are the
early failures. Again use the second moment bound.
The omitted negative part of $b\cdot e$ costs $O(1)$
by \eqref{eq:negative}. Since $G$ is nonnegative this
proves \eqref{eq:recordlow} by \eqref{eq:Mrecord}.
In particular $[u|b\cdot e|]=O(1)$.

For \eqref{eq:high} use the same path restriction as
in \eqref{eq:X}. On the gap $[t_i,t_{i+1}^-]$ consider
the integrated $X$ where $X>J_*=e^{(1+12\rho)D-a_i}$.
If this integral exceeds $\xi D$ for fixed $\xi>0$,
\eqref{eq:highpersist} gives $X\ge J_*/4$ thereafter
outside negligible exceptions. This precludes every
later activation $A_j$, since
$J_* d_j\ge e^{2\rho D}$ whereas the integrated $X$
on the corresponding gap is at most $2D$ by
\eqref{eq:gap}. Therefore among the active indices at
most one costs more than $\xi D$. That index costs
at most $2B$ by \eqref{eq:gap}. The exceptional costs
are negligible as before. Let $\xi\downarrow0$ at fixed
$n$ and then remove the mesh. The same conclusion for
the displayed strict inequality follows from
\eqref{eq:highpersist} with the strict indicator.

\section{A bounded posterior potential}\label{sec:clock}

\subsection{The minimizer}

For label indices $i$ and $j$ continue to use $R_{ij},N_{ij}$
of Section~\ref{sec:local}. In computations with the
bracket, $\Lambda$ denotes the cap $\Lambda_i$ of the
current band. Use a parameter $1\le\lambda\le\Lambda$
and write a dot for $\lambda\partial_\lambda$.
Consider the quadratic minimization over nonnegative
real coordinates $c_i$,
\begin{equation}\label{eq:min}
 h=\min_{c_i\ge0}
        \left\{\avg{(1-c_i)^2}+
        \lambda^{-1}\avg{c_i c_j(R_{ij}+N_{ij})}\right\}.
\end{equation}
Here $R+N$ is the entrywise positive part of the Gram
matrix. As an operator on posterior $L^2$, with
$(R c)_i=\sum_j p_j R_{ij}c_j$, $R$ is positive
semidefinite and the operator norm of $N$ is at most
$\avg{N^2}^{1/2}$. Thus the objective is strongly
convex on the open set $\avg{N^2}<1/100$, which
contains the stopped support for large $D$.
Write
\[
 z=\lambda^{-1}\avg{c_i v_i},\qquad
 \rho_i=\lambda^{-1}\sum_j p_j N_{ij}c_j,\qquad
 S_i=v_i\cdot z+\rho_i .
\]
The first order conditions give
\[
      x_i=\min(S_i,1),\qquad c_i=1-x_i,\qquad
                          0\le x_i,c_i\le1.
\]
In the unsigned case $N=0$ these are also the first
order conditions for the vector minimization in
Section~\ref{sec:location}. In general $\avg{\rho_i^2}\le\epsilon_D^2/\lambda^2$
on the stopped support.

Define
\[
 \ell=\avg{x c},\quad m_j=\avg{x^j},\quad
 A=\avg{c^2},\quad\theta=\avg{S},\qquad q_1=\avg{(S-1)_+}.
\]
The letter $A$ in this and the next section is a posterior
moment. Complementarity and the first envelope formula
give
\begin{align}
 h&=\avg{x},\quad \ell=-\dot h
       =\lambda\|z\|^2+\lambda^{-1}\avg{c_i c_j N_{ij}},
       \quad h\le\min(1,(X+\epsilon_D)/\lambda), \label{eq:basic}\\
 m_2&=h-\ell=\partial_\lambda(\lambda h),\qquad
 A=1-h-\ell,\quad \theta=h+q_1,\quad
                 \eta=\ell-\dot\ell=\dot A.                 \label{eq:basic2}
\end{align}
The upper bounds on $h$ use the trials $c=0$ and $c=1$.
Also, holding $\lambda$ fixed,
\begin{equation}\label{eq:grad}
  \nabla h=A b-\avg{c_i^2 v_i},\qquad
  z\cdot\nabla h=L_*+O(\epsilon_D/\lambda),\qquad
        L_*=A\theta-\ell+m_2-m_3 .
\end{equation}
For the first formula the derivative of the minimized
objective with respect to a weight is
$x_i^2+2c_i x_i=1-c_i^2$.
For the second use
$\avg{c^2 x}=\ell-m_2+m_3$.

We give regularity details for the differential identities.
Discard zero prior weights. On compact subsets the weights
are then bounded below for each fixed instance and the
objective Hessian is uniformly positive definite.
Subtract the two variational inequalities at nearby
arguments and use this lower bound to see that the
minimizer is locally Lipschitz. The first derivative of
the value is the partial derivative of the objective at
fixed minimizer, as follows by using the two minimizers
as trials. Thus the value has locally Lipschitz first
derivatives. First derivatives of individual vanishing
coefficients are zero almost everywhere on their zero sets.
We can use the first order conditions on the positive
indices and zero derivatives elsewhere. These statements
justify the almost everywhere second envelope identities,
also for mixed parameter derivatives. For stopped generator
identities smooth locally by convolution and first stop on
compact subsets. The bounded local second derivatives and
absolute continuity of the one-time laws permit passage
in the time integrals, and the values converge uniformly
at stopped endpoints. On a fixed bounded time range spatial
exhaustion is legitimate as well. In posterior norm the
inverse restricted Hessian with the factor two removed
is bounded by $10/9$, and the coefficients are at most one.
The first derivatives of $c$ in this norm are bounded for
fixed finite prior and time range on the open set, by
differentiating the restricted conditions using
$\nabla p_j=p_j(v_j-b)$. In particular the bound does
not require a uniform positive lower bound on all weights
on the whole space. The same arguments apply using a cutoff
supported in the open set.

\subsection{The generator of the potential}

Write $Dz$ for the spatial derivative matrix,
$M_0=\avg{v_i v_i^\top\ind_{\{c_i>0\}}}$, and put
\[
          T=\lambda\|Dz\|_{\HS}^2+\tr(Dz^\top M_0 Dz).
\]
On the stopped interval we claim
\begin{align}
 \avg{\|\nabla\rho_i\|^2}
       &\lesssim\lambda^{-2}(\cR+\epsilon_D^2 T),
                                                     \label{eq:rhosmall}\\
 \left|\tfrac12\cA h-\ell-T\right|
       &\lesssim \lambda^{-1}(\cR+\epsilon_D T).      \label{eq:Ah}
\end{align}
For the first relation, differentiation gives
\[
 \lambda\nabla\rho_i=\sum_j p_j N_{ij}c_j(v_j-b)
                            +\sum_j p_jN_{ij}\nabla c_j .
\]
The posterior mean square of the second sum is at most
$\epsilon_D^2\avg{\|\nabla c\|^2}$, and
\[
       \nabla c_i=-\ind_{\{c_i>0\}}(Dz^\top v_i+\nabla\rho_i).
\]
For the first sum the contribution from $b$ is bounded
in mean square by $X\avg{N^2}$. For the remaining
part expand the square, discard negative inner products,
and use $2N_{ij}N_{ik}\le N_{ij}^2+N_{ik}^2$. This gives
the upper bound
\[
   \avg{N_{ij}^2(R_{jk})_+}
       \le \avg{N_{ij}^2|w_j^*|}+\avg{N_{ij}^2N_{jk}}
          \lesssim \cR .
\]
Absorb the term with $\epsilon_D^2\avg{\|\nabla\rho_i\|^2}$
to get \eqref{eq:rhosmall}.

For \eqref{eq:Ah} put
$B_c=\avg{v_i\nabla c_i^\top}$ and
$C=\avg{c_i v_i v_i^\top}$. The exact identity is
\begin{align*}
 \tfrac12\cA h
   ={}&\ell+\lambda^{-1}\{
           \|C-\lambda z b^\top\|_{\HS}^2-\|B_c\|_{\HS}^2\}
                    -\avg{\|\nabla c_i\|^2}\\
    &+\lambda^{-1}\avg{N_{ij}\{
       c_i c_j(v_i-b)\cdot(v_j-b)-\nabla c_i\cdot\nabla c_j\}}.
\end{align*}
Indeed the generator at fixed $c$ uses $\cA p_i=0$, the
product term $2\nabla p_i\cdot\nabla p_j$, and the growth
rate two of $R+N$. The extra second derivative terms
from the envelope are minus the $c$ Hessian applied to the
spatial derivatives of $c$. To see the sign, on the positive
indices the differentiated first order equations identify
the mixed term with minus this quadratic form, leaving
one negative copy after the chain rule. Equivalently,
differentiate the first envelope identity once and apply
the same equations. The term with $N$ is
$O((\cR+\epsilon_D T)/\lambda)$ by the preceding bounds
and $R_{ij}=-N_{ij}$ on its support.
Substitute $C-\lambda z b^\top=\lambda Dz-B_c$.
The remaining terms after $\ell$ then give
\[
   \lambda\|Dz\|_{\HS}^2-2\tr(Dz^\top B_c)
         -\avg{\|\nabla c_i\|^2}
       = T-\avg{\ind_{\{c_i>0\}}\|\nabla\rho_i\|^2}.
\]
This proves \eqref{eq:Ah}.

\subsection{The integrated clock}

By \eqref{eq:Ah} we have
\begin{equation}\label{eq:clock}
        \left[\int_1^\Lambda(\ell+T)\frac{\dd\lambda}{\lambda}\right]
                 \le (1-I_D)/2+o_*(1).
\end{equation}
Indeed on $\mathcal I\cap[\sigma_i,\sigma_{i+1})$ use
the potential $\int_1^{\Lambda_i} h\dd\lambda/\lambda$.
It is between zero and $\log\Lambda_i$. Sum the expected endpoint differences over these
intervals. The last cap contributes at most
$\log\Lambda_{n-1}$. Each intermediate switch $i$,
$2\le i\le n-1$, costs at most $B$ because $h\le1$.
More precisely, an empty path contributes zero. Otherwise
replace each $\sigma_i$ by $\sigma_i\wedge\sup\mathcal I$.
After an early stop the remaining intervals have length
zero, and the potential differences at their switches
are all evaluated at the same stopped endpoint, each
bounded by $B$.

On $A_i$ the low-$X$ switch succeeds except with probability
$o(1)$, since otherwise the integrated $X$ in its gap is
at least $c_\delta e^{\rho D}$, contradicting
\eqref{eq:gap}. When it succeeds before the global stop,
\eqref{eq:basic} bounds its cost by $O(e^{-2\rho D})$.
The missing savings for early failures and the first
band are $o(D)+O(B)$. Thus the summed expectation is
at most $(1+13\rho-I_D)D+O(B)+o(D)$.
The term in $\cR$ in \eqref{eq:Ah} costs $o(1)$ before
normalization by \eqref{eq:smallR}, and the term in
$\epsilon_D T$ can be absorbed. This proves
\eqref{eq:clock} because the bracket weights are bounded
by the conditional stopped probabilities. All optional
stopping arguments can first be taken over truncated time
ranges. The bounded potentials give endpoint convergence,
and the nonnegative integrals pass by monotone convergence.

At the single cap $\lambda=\Lambda_i$ on each stopped
interval also apply
$\cA(h^2/2)=h\cA h+\|\nabla h\|^2$. The negative part
of $h\cA h$ is bounded by $C\cR/\lambda$ for large $D$.
The endpoint cost per interval is at most one, so
\begin{equation}\label{eq:caph}
                       [\|\nabla h(\Lambda)\|^2]=o(1).
\end{equation}

\subsection{Endpoint and adjoint bounds}

In an equality between fields we write an error
$o_{[\,]}(1)$ when its absolute value has bracket
$o_*(1)$. At the cap,
\begin{equation}\label{eq:cap}
        \Lambda h=X+o_{[\,]}(1),\qquad
        \Lambda(m_2+q_1)=o_{[\,]}(1).
\end{equation}
In fact write $B_z=\lambda z$. Then
$b-B_z=\avg{x_i v_i}$, so
\[
 \|b-B_z\|^2\le b\cdot(b-B_z)+\epsilon_D,\qquad
 b\cdot(b-B_z)\le b\cdot\nabla h+(h+\ell)X+\epsilon_D.
\]
For the first inequality use nonnegativity of $x,c$
and the bound on $N$. For the second use
$\nabla h=\avg{(2x_i-x_i^2)v_i}-(h+\ell)b$
and $2x_i-x_i^2\ge x_i$.
By \eqref{eq:basic} and \eqref{eq:high} we have
$[h(\Lambda)X]=o_*(1)$. Thus \eqref{eq:caph} and
Cauchy--Schwarz give $[\|b-B_z(\Lambda)\|^2]=o_*(1)$.
Now $\lambda\ell=\|B_z\|^2+O(\epsilon_D)$ and
$\lambda\theta=b\cdot B_z+O(\epsilon_D)$.
Use $\ell\le h\le\theta$ to obtain \eqref{eq:cap}.

We will also use the estimates
\begin{align}
 \int_1^\Lambda m_2\dd\lambda&=X+o_{[\,]}(1),
                                                    \label{eq:m2}\\
 \int_1^\Lambda\|z\|^2\dd\lambda&\le1,\qquad
 \int_1^\Lambda\theta^2\dd\lambda\le 2X+2\epsilon_D^2 .
                                                    \label{eq:zt}
\end{align}
The first follows from $m_2=\partial_\lambda(\lambda h)$,
\eqref{eq:cap} and $[1]=o(1)$. The others use
$\|z\|^2\le\ell/\lambda=-\partial_\lambda h$
and $\theta=b\cdot z+O(\epsilon_D/\lambda)$.

Put $J_*=\lambda^{-1}\tr(Dz^\top M_0 Dz)$, and write
$\Var(S)$ for the posterior variance of $S_i$. We have
\begin{equation}\label{eq:field}
 \left[\int_1^\Lambda
          \{(\delta_F z)^2+\Var(S)+J_*\}\dd\lambda\right]
                    \le(1-I_D)/2+o_*(1).
\end{equation}
Apply the adjoint square formula of Section~\ref{sec:first}
to $\psi_i z$ for each band. For almost every fixed $t$ the
weak gradient estimate \eqref{eq:chi}, the cutoff on the open
set in Section~\ref{sec:clock}, and boundedness of $z,Dz$
at fixed data give exactly the square integrability required
there. The zero order term costs
$o(1)$ by \eqref{eq:small} and \eqref{eq:zt}.
The squared derivative cost from $\nabla\psi_i$ is
also $o(1)$ by the same estimates. The remaining
derivative terms are bounded using
$\tr((Dz)^2)\le\|Dz\|_{\HS}^2$, \eqref{eq:clock}
and Cauchy--Schwarz. In particular the left side with
$\Var(v\cdot z)$ is bounded, so replacing
$\delta_F(\psi_i z)$ by $\psi_i\delta_F z$ inside the
squared integrals costs $o_*(1)$ by the triangle
inequality. Replacing $\Var(v\cdot z)$ by $\Var(S)$
also costs $o_*(1)$ by
$\avg{\rho_i^2}\le\epsilon_D^2/\lambda^2$.
The unused derivative term from $T/\lambda$ is precisely
$J_*$. This proves \eqref{eq:field}.

\section{Tests against the running maximum}\label{sec:tests}

Take a polynomial $c_*(h)$ vanishing at zero and a function
$f(h,u)$ polynomial in $h$ and continuous piecewise polynomial
in $u$. A single finite partition of $[0,1]$ suffices for
all the functions used below. Set
\[
  g=c_*(h)+\ell f,\qquad \Gamma=u f_u,\qquad
                   K(u)=\int_0^1\Gamma(s,u)_+\dd s .
\]
At breakpoints we take the derivative from either adjacent
piece, consistently for all the functions.
Since $g^2\lesssim m_2$, we can use the square test
$(\delta_F z)^2\ge2g\delta_F z-g^2$ in \eqref{eq:field}.
Spatial adjointness gives
\begin{align}
 \frac{1-I_D}2 \ \ge\
 \bigg[ \int_1^\Lambda \big\{
   &\Var(S)+J_*+2c_*'(h)L_*+
             2z\cdot\nabla(\ell f)\big|_u \notag\\
   &{}+2\Gamma\ell\theta-g^2\big\}\dd\lambda
                    -2K(u)b\cdot e\bigg]+o_*(1).
                                                    \label{eq:testall}
\end{align}
The vertical bar holds $u$ fixed when taking the gradient.
Indeed the derivative on a bracket weight has negligible
integral by \eqref{eq:small}, \eqref{eq:m2} and
\eqref{eq:zt}, using $\int|g|\|z\|\dd\lambda$
with Cauchy--Schwarz. In the term with
$\nabla u=u(b-e)$ replace $z\cdot b$ by $\theta$,
using $\int\ell\dd\lambda/\lambda\le1$.
For the record term, at each point we have
\[
       \Gamma\lambda z\cdot e
          \le\Gamma_+\,b\cdot e+
                         |\Gamma|\avg{(v_i\cdot e)_-}
\]
since $0\le c_i\le1$. Integrate against
$\ell\dd\lambda/\lambda=-\dd h$, extending the
integral of $\Gamma_+$ to the full interval $[0,1]$
in $h$. The additional error if $b\cdot e<0$ is bounded
by a constant times the same posterior negative part.
Use \eqref{eq:small}. Finally
$\epsilon_D\int_1^\Lambda\dd\lambda/\lambda=o(1)$
handles the error in \eqref{eq:grad}. This proves
\eqref{eq:testall}. In particular we impose no
monotonicity of $f$ in $u$.

\subsection{Integration in the penalty parameter}

Write $f=F_0+E$, with both pieces polynomial in $h$,
piecewise polynomial in $u$. They can jump in $u$ individually
since $u$ is fixed throughout this calculation. Define
\begin{align}
 C_0&=-2h\ell+\ell^2+m_2/2-2m_3/3-\eta q_1, \notag\\
 C_1&=\ell\{h(1-h)-\ell/2+m_2/2-m_3/3+Aq_1\}.
                                                     \label{eq:Cs}
\end{align}
We claim that
\begin{align}
 \int_1^\Lambda z\cdot\nabla(\ell F_0)\big|_u\dd\lambda
   =\int_1^\Lambda\{&
       F_0(0,u)m_2/2+C_0 F_0+C_1 F_{0,h}\}\dd\lambda
                                    +o_{[\,]}(1).          \label{eq:rotate}
\end{align}

To prove this take a primitive in $h$ with derivative $F_0$.
Its negative dot derivative is $\ell F_0$. Commuting
with the spatial derivative at fixed $u$ gives
\[
 \int_1^\Lambda z\cdot\nabla(\ell F_0)\big|_u\dd\lambda
 = -\left.\lambda F_0 z\cdot\nabla h\right|_1^\Lambda
         +\int_1^\Lambda F_0(\lambda z)'\cdot\nabla h\dd\lambda ,
\]
where prime means $\partial_\lambda$. The boundary at
one is negligible in brackets by \eqref{eq:grad},
$\theta(1)\le\sqrt X+\epsilon_D$ and $[1]=o(1)$.
The upper boundary is negligible by \eqref{eq:cap}
and $|L_*|\lesssim m_2+q_1$.
On the positive coordinates the differentiated normal
equations give
\[
       (\mathrm{Id}+(R+N)/\lambda)_{\rm act}
                    \dot c_{\rm act}=x_{\rm act}.
\]
Here the subscript restricts to those coordinates in
posterior norm, so $\avg{\dot c^2}\le4$. Use
$\rho_i+\dot\rho_i=\lambda^{-1}\sum_j p_jN_{ij}\dot c_j$.
Consequently
\[
 (\lambda z)'\cdot\nabla h
    =A(\lambda\theta)'-\avg{c^2(x+\dot x)}
                         +O(\epsilon_D/\lambda).
\]
In the second term
$\avg{c^2(x+\dot x)}=-m_2+m_3-\dot m_2+\dot m_3/3$.
Integrate by parts using $\dot A=\eta$,
$\dot F_0=-\ell F_{0,h}$ and
$\dot m_2=\lambda\partial_\lambda m_2$. The result,
up to $o_{[\,]}(1)$, is
\begin{align*}
 F_0(0,u)X+\int_1^\Lambda
 \{(-\eta\theta-2m_3/3)F_0+
       \ell(A\theta+m_2-m_3/3) F_{0,h}\}\dd\lambda .
\end{align*}
Indeed the boundary is $\lambda F_0(A\theta+m_2-m_3/3)$
evaluated at the two ends, to which \eqref{eq:cap}
applies. At the cap $[hX]=o_*(1)$, so
$F_0(h,u)$ can be replaced by $F_0(0,u)$ there.
In $-\eta\theta$ integrate
$-\eta h=-\ell h+\dot\ell h$ once more, gaining the
integrand $(-2\ell h+\ell^2)F_0+\ell^2 h F_{0,h}$
in place of $-\eta h F_0$, since the boundary
$\lambda\ell h F_0$ is negligible. Finally
$\partial_\lambda(\lambda h F_0)=m_2F_0-\ell h F_{0,h}$
has integral $F_0(0,u)X+o_{[\,]}(1)$.
Use this for half of the boundary term and
\eqref{eq:m2} for the other half to obtain
\eqref{eq:rotate}. All identities follow from weak
derivatives and one-dimensional integration by parts,
or by integrating over the finitely many active-set
intervals for each fixed posterior.

\subsection{The remaining square}

For the second part $E$ put
$r=m_2-h^2$ and $d=m_2-m_3-\ell\theta$.
We will use
\begin{equation}\label{eq:extra}
      J_*+2E\,z\cdot\nabla\ell
            \ \ge\ 4(1-h)d E-4\ell r E^2-\mathcal E_*,
 \qquad \left[\int_1^\Lambda|\mathcal E_*|\dd\lambda\right]=o_*(1).
\end{equation}
Here and below $E$ without expectation brackets denotes
the polynomial part of the test. Write
$y_i=\ind_{\{c_i>0\}}v_i\cdot(Dz)z$.
Then $\avg{y^2}\le\ell J_*$ by \eqref{eq:basic}.
The two relations needed, up to errors of the same type
as in \eqref{eq:extra}, are
\[
                \tfrac12 z\cdot\nabla\ell=\avg{c y},
                 \qquad \avg{y}=d .
\]
For the first differentiate
$\ell=\lambda\|z\|^2+\lambda^{-1}\avg{N_{ij}c_i c_j}$.
Since $\lambda z=\avg{c_i v_i}$, the first term gives
the desired expression. In the second term differentiate
the weights and the two multipliers. Cauchy--Schwarz
gives an error bounded by
\[
 C\epsilon_D\lambda^{-1}
 \left(\avg{S^2}^{1/2}+|\theta|+\epsilon_D/\lambda+
                              \|z\|\avg{\|\nabla c\|^2}^{1/2}\right).
\]
For the other relation, since $x_i=v_i\cdot z+\rho_i$
on $\{c_i>0\}$,
\begin{align*}
 \avg{y}&=z^\top(\lambda\mathrm{Id}+M_0)(Dz)z+\avg{\rho_i y_i}\\
 &=\avg{c_i(v_i\cdot z)^2}-\lambda\|z\|^2 b\cdot z
   -\avg{\ind_{\{c_i>0\}}(v_i\cdot z)(z\cdot\nabla\rho_i)}
   +\avg{\rho_i y_i}.
\end{align*}
Here we used $\lambda Dz=C-\lambda z b^\top+B_c$
and the formula for $\nabla c_i$. On positive coordinates
replace $v_i\cdot z$ by $x_i-\rho_i$, and use
\eqref{eq:basic}. The deviation from $d$ is bounded by
\[
 C\epsilon_D\lambda^{-1}(1+|\theta|+\avg{y^2}^{1/2})
       +C\|z\|\avg{\|\nabla\rho\|^2}^{1/2}.
\]
The stated error estimates are integrable with negligible
cost. Indeed
$\int\avg{S^2}\dd\lambda$ and $\int\avg{y^2}\dd\lambda$
have bounded brackets by \eqref{eq:zt} and
\eqref{eq:field}, and so does
$\int\avg{\|\nabla c\|^2}\dd\lambda/\lambda$ by
\eqref{eq:rhosmall} and \eqref{eq:clock}.
Moreover the bracket of
$\int\avg{\|\nabla\rho\|^2}\dd\lambda$ is negligible by
\eqref{eq:smallR}, \eqref{eq:rhosmall} and \eqref{eq:clock}.
Use these facts and \eqref{eq:zt} with Cauchy--Schwarz.
Now $\avg c=1-h$ and $\Var(c)=r$, so
\[
 J_*+4E\avg{c y}
       \ge 4E(1-h)\avg y-4\ell r E^2
\]
by Cauchy--Schwarz and $\avg{y^2}\le\ell J_*$.
This proves \eqref{eq:extra} without division by
a potentially small $\ell$.

\subsection{A scalar criterion}

For $0<h<1$ use the variables $s,a,w\in[0,1]$ and
$q_1\ge0$. These letters now denote scalar
parameters, distinct from the labels and observations. Define
\begin{align}
 &\ell=h(1-h)s,\qquad m_2=h-\ell,\qquad
             r=h(1-h)(1-s),\qquad
  m_3=m_2^2/h+a\ell(1-s),\notag\\
 &\eta=2\ell\big((1-w)(1-h)s+w(1-hs)\big),\qquad
                     A=1-h-\ell,\qquad\theta=h+q_1,\notag\\
 &L_*=A\theta-\ell+m_2-m_3,\qquad d=m_2-m_3-\ell\theta,
      \qquad R_*=r+2(1-h)q_1+(1-h)^2q_1^2/r .                  \label{eq:scalar}
\end{align}
At $r=0$ require $q_1=0$ and set $R_*=0$.
Use $C_0,C_1$ of \eqref{eq:Cs}.

These ranges cover our moments and give
$R_*\le\Var(S)$, with only a negligible correction to
$\eta$. First, $0\le\ell\le h(1-h)$ by
$m_2\ge h^2$, and Cauchy--Schwarz gives
\[
             m_2^2/h\le m_3\le m_2-\ell^2/(1-h).
\]
The upper bound uses $\avg{x^2(1-x)}\avg{1-x}\ge\ell^2$.
The range length is $\ell(1-s)$. Also
$S=x+(S-1)_+$ and the covariance of the two terms
is $(1-h)q_1$, giving the variance claim. The value
$h=1$ would require $c=0$, impossible by the normal
equations. At $h=0$ we have $S=x=0$ and all the scalar
terms below vanish.

For $\eta$, on the positive coordinates write
$P=(R+N)_{\rm act}/\lambda$ in posterior norm.
Then $x_{\rm act}=P c$, $\dot c_{\rm act}=
(\mathrm{Id}+P)^{-1} x_{\rm act}$ and
\[
 \eta/2=\ell-\langle x_{\rm act},
            (\mathrm{Id}+P)^{-1}x_{\rm act}\rangle_p ,
\]
where the subscript $p$ denotes the posterior inner
product. Indeed $\eta/2=\avg{c\dot c}$ and
$\avg{\dot c}=\ell$. The subtracted term is at least
$\ell^2/(1-h)$ by testing $c$ since
$(\mathrm{Id}+P)c=1$ on the positive coordinates.
For the other bound replace $P$ by
$\widetilde P=P+\epsilon_D\mathrm{Id}/\lambda\succeq0$
and $x_{\rm act}$ by $\widetilde x=\widetilde P c$,
at cost $O(\epsilon_D/\lambda)$ by the inverse
difference identity. With
$\widetilde\ell=\langle c,\widetilde x\rangle_p$
we have
$\widetilde P\succeq\widetilde x\otimes\widetilde x/
\widetilde\ell$ if $\widetilde\ell>0$. Thus the
subtracted term is at most
\[
 \frac{\widetilde\ell\,\|\widetilde x\|_p^2}
      {\widetilde\ell+\|\widetilde x\|_p^2}
    +O(\epsilon_D/\lambda)
 \le \frac{\ell m_2}{\ell+m_2}+O(\epsilon_D/\lambda).
\]
Here $xy/(x+y)$ on the nonnegative quadrant, extended
by zero at the origin, is increasing and Lipschitz in
each argument. The inequality also holds at
$\widetilde\ell=0$, when $\widetilde x=0$. This yields
the range for $\eta$ in \eqref{eq:scalar}, up to the
stated error. Each multiplier of the error is at most
$C(1+q_1)$, harmless after integration by \eqref{eq:zt}.

We allow an additional polynomial $P_*(h,\ell,u)$ in
$h,\ell$ whose monomials have total degree at least
two and whose coefficients are bounded piecewise
polynomials in $u$. We have
\begin{equation}\label{eq:zero}
  \int_1^\Lambda
     \{P_*-\ell P_{*,h}+(\ell-\eta)P_{*,\ell}\}\dd\lambda
       =\left.\lambda P_*\right|_1^\Lambda=o_{[\,]}(1),
\end{equation}
by $\ell\le h$, $h^2\le m_2$ and \eqref{eq:cap}.
This freedom helps the pointwise comparison.

\begin{prop}\label{pr:cert}
Suppose $\alpha(u)$ is bounded piecewise polynomial,
$\tau\le0$, $\alpha(u)-2K(u)\ge\tau$ and for every
choice in \eqref{eq:scalar} and every $u$ we have
\begin{align}
 R_*+2c_*'(h)L_*+2\Gamma\ell\theta-g^2
     &+ F_0(0,u)m_2+2C_0F_0+2C_1 F_{0,h}\notag\\
     &+4(1-h)d E-4\ell r E^2+2\ell L_* E_h\notag\\
     &+P_*-\ell P_{*,h}+(\ell-\eta)P_{*,\ell}
                               \ \ge\ \alpha(u)m_2 .             \label{eq:poly}
\end{align}
Here $F_0=f-E$. Then
\[
         (1-I)/2\ \ge\
                \tau I+M\left(\int_0^1\alpha(u)\dd u-\tau\right)
\]
in the same successive limits as \eqref{eq:proj}.
\end{prop}

\begin{proof}
Combine \eqref{eq:testall}, \eqref{eq:rotate},
\eqref{eq:extra}, \eqref{eq:zero}, and use
\eqref{eq:grad} for the derivative $E_h$ in
$z\cdot\nabla(\ell E)|_u$. The bound \eqref{eq:poly}
with \eqref{eq:m2} gives
\[
          (1-I_D)/2
             \ge[\alpha(u)X-2K(u)b\cdot e]+o_*(1).
\]
For fixed $d_0>0$ take
\[
      G(u)=2K(u)+(\alpha(u)-\tau-2K(u))\min(1,u/d_0).
\]
Then $2K\le G\le\alpha-\tau$ and $G(u)=O(u)$ near zero.
The right side is at least
$\tau[X]+[G(u)b\cdot(b-e)]+o_*(1)$ by the negligible
negative part of $b\cdot e$. Apply \eqref{eq:X}
and \eqref{eq:recordlow}, then send $d_0\downarrow0$.
\end{proof}

\section{Rational verification}\label{sec:certificate}

The second part of \texttt{verify\_upper.py} checks
Proposition~\ref{pr:cert} using the integer arrays
\texttt{POSTERIOR}, with Python integers and exact fractions.
The arrays supply a witness. Finding them is unnecessary for
verification. We give the full test here.

\subsection{The test functions}
In the data, all coefficients, mesh points and values
of $\alpha$ are integers divided by the designated
denominator $10^9$. The field \texttt{ij} instead gives
integer exponents $(i,j)$ for $h^i\ell^j$.
There are 33 consecutive $u$ intervals. On each take
the degree-two Bernstein basis
\[
            (1-v)^2,\quad 2v(1-v),\quad v^2,\qquad
          v=(u-u_0)/(u_1-u_0)
\]
for the two endpoints $u_0,u_1$. We call the three
coefficients the controls of a function of $u$.
Read the arrays as follows.
\begin{itemize}
\item The row \texttt{c} gives $c_*$ in ascending powers
of $h$, beginning with its zero constant term.
\item The rows \texttt{f} give the controls of $f$,
each in ascending powers of $h$ through degree five.
The last control in one interval is the first in the
next, giving 67 rows and a continuous $f$.
\item The arrays \texttt{E}, \texttt{p}, \texttt{alpha}
give respectively the controls of $E$ in ascending
powers of $h$, of $P_*$ in the order of \texttt{ij},
and of $\alpha$. Each has 99 rows, with the two
controls at an internal knot permitted to differ.
Use $F_0=f-E$.
\end{itemize}
For the controls $f_j$ in an interval, the jth control
of $\Gamma$ is
\[
     \frac{(2-j)u_0(f_{j+1}-f_j)
                  +j u_1(f_j-f_{j-1})}{u_1-u_0},
                 \qquad 0\le j\le2,
\]
with zero-coefficient terms omitted. The left side
minus the right side of \eqref{eq:poly} is concave
in the interpolated coefficients. Indeed the only
nonlinearities are the two negative squares with
nonnegative weights. Thus it suffices to test the
controls separately. The pressure $K(u)$ is convex
in $\Gamma$ and an upper bound at the controls likewise
suffices. For each control the code subdivides the
univariate Bernstein polynomial for $\Gamma$ in $h$ to
depth nine, stopping earlier when signs agree. On each
subinterval the mean of the positive parts of its
Bernstein coefficients bounds the integral of its
positive part divided by the subinterval length.
The pressure estimate follows by summation.
For the integral $\bar\alpha$ use the mean of the three
controls times the length of the interval.

\subsection{The scalar polynomial}

For each control it suffices to test $a,w\in\{0,1\}$
independently by affinity in \eqref{eq:scalar}.
Substitute $q_1=h(1-s)z$ with $z\ge0$, giving
$R_*=r(1+z)^2$. This covers the full range, including
$s=1$ with $q_1=0$. Subtract the right side of
\eqref{eq:poly} and divide by $h$. The result is a
polynomial in $h$ and $s$ with coefficients quadratic
in $z$. The checker constructs it from the formulas,
including the divisibility by $h$.

The Bernstein coefficient at $(i,j)$ of a monomial
$h^a s^b$ in degrees $(m,n)$ is
$\binom{i}{a}\binom{j}{b}/(\binom{m}{a}\binom{n}{b})$,
zero when $i<a$ or $j<b$. Apply this conversion and
multiply by a common positive denominator. A rectangle
passes when every resulting quadratic
$A+Bz+Cz^2$ has
\[
          A\ge0,\qquad C\ge0,\qquad
                   B\ge0\quad\text{or}\quad B^2\le4AC ,
\]
where the last two alternatives form a single
condition. This ensures nonnegativity for all
$z\ge0$ by the nonnegative Bernstein basis.
Otherwise bisect the rectangle, alternating axes.
The checker performs the usual de Casteljau subdivision
at the midpoint by successive sums of neighbors,
multiplying each boundary control by the corresponding
power of two so that the omitted factor is common to
the whole child. Thus every passing test uses only
exact signs. A negative corner or exceeding the fixed
depth bound would terminate verification with an error.

Running \texttt{python3 verify\_upper.py} verifies all
$5\,640$ final rectangles and gives
\[
            \bar\alpha>2.22345,\qquad
            \alpha-2K\ge-5.72597.
\]
This proves \eqref{eq:target} by
Proposition~\ref{pr:cert}.

\begin{proof}[Proof of Theorem~\ref{th:location}]
Take a subsequence giving the upper limit $M$ and the
successive limits of Section~\ref{sec:activation}.
Since $\tau+1/2<0$, insert
$I\le1+r_*^{-2}-2M/(C_*r_*)$ from \eqref{eq:proj}
in \eqref{eq:target}. This gives
\[
 M\le\frac{1/2-(\tau+1/2)(1+r_*^{-2})}
            {2.22345-\tau-2(\tau+1/2)/(C_*r_*)}
     =\frac{8005824920361}{32092432583096}<\Coeff .
\]
The last strict numerical inequality for the ratio is
also checked by the rational script.
\end{proof}

\part{Small and intermediate rejection thresholds}

\section{Small rejection thresholds}\label{ey:sec}
\begingroup
\providecommand{\cC}{\mathcal C}
\providecommand{\cD}{\mathcal D}
\providecommand{\cG}{\mathcal G}
\providecommand{\cH}{\mathcal H}
\providecommand{\cI}{\mathcal I}
\providecommand{\cJ}{\mathcal J}
\providecommand{\cP}{\mathcal P}
\providecommand{\cS}{\mathcal S}
\providecommand{\cV}{\mathcal V}
\providecommand{\cL}{\mathcal L}
\providecommand{\cov}{\operatorname{Cov}}
\providecommand{\dist}{\operatorname{dist}}
\providecommand{\avg}[1]{\left\langle#1\right\rangle}
\providecommand{\eybr}[1]{\left[#1\right]}

Return to the signed model of Section~\ref{main:result}.
Put $u=Q^{-1}(q/c_{\rm t})$.

\begin{prop}\label{ey:main}
Uniformly in the number of tests, means and covariance matrices,
for $c_*=1/500000$ we have
\[
        \E[\FDP\,\ind_{\{{\widehat x}\le\exp(D^{c_*})\}}]=o(qD).
\]
\end{prop}

This section proves Proposition~\ref{ey:main}. Use \eqref{main:rank}
and $x\le-(\log K)'(x)\le x+1/x$ for $x>0$ by \eqref{bg:mills}.
The case of no true rows is immediate. Otherwise use
$M_*,M_y,H$ of Section~\ref{main:result}, indexing signed true
rows by $a$. By \eqref{main:price}, $\FDP\le q|M_{\widehat x}|$ at finite ${\widehat x}$.
Fix $0<\eps<.01$ and work on
\[
 \cC=\{M_*\le e^{2D},\ H\le(1-\eps)D\},\qquad
                 \E[\ind_\cC M_*]\lesssim D .
\]
The complement costs $O(q(1+\eps D))$ in expected proportion, with
absolute constant. Indeed integrate the smaller of
$C e^{-(1-\eps)D}$ and $Cq/v$ over $0<v<1$. Below we may let constants
depend on $\eps$, and at the end send $\eps$ to zero.

Set
\begin{equation}\label{ey:para}
   P=D^{1/100000},\quad S=\exp(P^{1/5}),\qquad r=P^{-5}.
\end{equation}
Mark a label $a$ at $y$ if $X_a\ge y$ and
$M_y\{v:v\cdot a\ge r\}\ge r$. Let $I(y)$ be the unmarked
labels with $X_a\ge y$ and $J(y)$ the marked ones. We will show
\begin{align}
 \E\ind_\cC\sup_{u\le y\le S} M_y(I(y))&=o(D),\label{ey:diff}\\
 \E[\ind_{\cC,\,u\le {\widehat x}\le S} M_{\widehat x}(J({\widehat x}))]&=o(D).\label{ey:mark}
\end{align}
For \eqref{ey:diff} we compare counts with smooth densities by moving
several almost orthogonal labels together. For \eqref{ey:mark} we
first find two points on a common line through the selection at which
the thresholds are substantially higher. Their upper count bounds
then preclude frequent selections, by a translation chosen from noisy
observations of $W$. All estimates use finite lists in finite dimension.
Existence tests may use the completed Gaussian spaces.

\subsection{A maximal bound on one dyadic interval}\label{ey:dyad}

We first show for $d\ge2$ that
\begin{equation}\label{ey:max}
    \E\ind_{\{H\le 2D\}}\sup_{d\le t\le2d}\mathcal F_t
                       \lesssim\sqrt D(1+\log d).
\end{equation}
Put $\cD=\{H\le 2D\}$, a closed convex set. Write $t=e^s$, $u_a=ta$,
$z_a=W-u_a$, and $\omega_a=\pi_a r_t(a,W)$. Thus
$\omega_a\dd\gamma(W)=\pi_a\dd\gamma(z_a)$. We will group the weighted
shifts by how far one can extend them while staying near $\cD$.

Use radii $h=2^{-j}/8$, $0\le j\le J$, stopping at the first
$h_{\min}\le d^{-1}$. At $W\in\cD$ omit terms with
$W+(e^{3h_{\min}}-1)u_a\notin\cD$. The expected supremum of their sum
is $O(1)$. Indeed on each line parallel to $a$ they require $W$
within bounded distance of the right endpoint of the interval in
$\cD$. Even after maximizing, the shifted density in that coordinate
is at most $\pi_a/\sqrt{2\pi}$. Integrate and sum over $a$.

Take a decreasing Lipschitz cutoff $\psi$ with values in $[0,1]$,
one through $.8$ and zero from one. With $z$ held fixed put
\[
 c_h(s,z)=\int_2^3
 \psi\left(\frac{\dist(z,\cD-[te^{vh},\infty)a)}{\sqrt{Dh}}\right)\dd v,
 \qquad g_h=c_h(1-c_{2h}),\qquad p_h=g_h^2 ,
\]
using $c_{2h}=0$ at the largest radius. These functions depend on $a$.
Every retained term at $z_a$ has $c_{h_{\min}}=1$, so at the first
$c_h\ge1/2$ we have $p_h\ge1/16$. For fixed $a,z$ the times with
$g_h>0$ in our interval have length $O(h)$. Indeed positivity implies
\begin{equation}\label{ey:reach}
 z+\tau a+e\in\cD\quad\text{for some }\tau\ge t e^{2h},\
                       \|e\|\le\sqrt{Dh}.
\end{equation}
At the smaller radii $c_{2h}<1$ also implies that the distance at
$te^{6h}$ exceeds $.8\sqrt{2Dh}>\sqrt{Dh}$. Use nesting of the sets
to compare any two such times. At the largest radius the interval
itself has bounded length. Moreover
\[
  h|\partial_s g_h|+\sqrt{Dh}\|\nabla_z g_h\|\lesssim1
\]
almost everywhere, by the moving average over an interval of
length $h$ in $s$ and the Lipschitz bound for distance.

\paragraph{Transport at one radius.}
Suppress $h$ and evaluate $g_a,p_a$ at $(s,z_a)$. Write
$B=1+\sum_a\omega_a p_a$, and let $\avg{\cdot}$ denote the average
with weights $\omega_a p_a/B$, including a dummy term of weight
$1/B$ and direction zero. Define
\[
 b=\avg{u_a},\qquad Q_0=\avg{(u_a-b)(u_a-b)^\top},\qquad K_0=D/h .
\]
Uniformly in $W$,
\begin{equation}\label{ey:Gram}
    \|b\|^2+\|Q_0\|_{\rm op}\lesssim K_0.
\end{equation}
In fact take any subset of posterior mass $\alpha>0$ and let $b'$
be its conditional mean. For each supported nondummy $a$,
\eqref{ey:reach} gives $W+\delta u_a+e\in\cD$ with $\delta\ge 2h$.
Evaluate $1+\mathcal F_t$ there, retaining this subset with its old multipliers
$p_a\le1$. By Jensen,
$\log(B\alpha)+(\delta u_a+e)\cdot b'\le3D$.
Thus $2h(u_a\cdot b')_+\le 3D+\log(1/\alpha)+\sqrt{Dh}\|b'\|$,
also valid for the dummy. Averaging in the subset shows
$h\|b'\|^2\lesssim D+\log(1/\alpha)$. This proves the mean bound.
Taking the subsets $v\cdot u_a>l$ for unit $v$, and their analogues
for $-v$, gives posterior tails $\le2e^{-c h l^2}$ for
$l>C\sqrt{K_0}$ and proves the covariance bound.

Write $\eybr f=\int B f\dd\gamma$, $\delta V=W\cdot V-\operatorname{div}V$
with the convention of acting on matrices row by row, and put
\[
 \Delta=B^{-1}\delta(Bb),\quad
 \xi_a=\nabla\log p_a,\quad \xi=\avg{\xi_a},\quad
 M=\avg{\|\xi_a\|^2},\quad n=B^{-1}\sum_{a:p_a>0}\omega_a.
\]
In $n$ omit the dummy. Set $\xi_a=0$ there and at zeros of $p_a$.
By the derivative and time bounds above,
\begin{equation}\label{ey:h}
 M\lesssim n/(Dh),\qquad \int\eybr n\dd s\lesssim h .
\end{equation}
Differentiating spatially gives $\nabla\log B=b+\xi$ and
$J_b=\nabla b=Q_0+U$ (outputs in rows), with
$U=\avg{(u_a-b)\xi_a^\top}$.
By \eqref{ey:Gram} and Cauchy--Schwarz,
$\|U\|_{\HS}^2\lesssim K_0 M$ and
$|b^\top U b|\lesssim\sqrt{K_0 M\,b^\top Q_0 b}$.

Let a dot denote the $s$ derivative at fixed $W$ and a starred dot
omit only the explicit changes of the $p_a$ at fixed $z_a$. Then
\[
 \dot B^*=\delta(Bb),\qquad
 (Bb)^{\displaystyle\cdot *}=Bb+\delta(B(Q_0+bb^\top)).
\]
This follows by transporting each residual with velocity $u_a$.
For $I_0=\eybr{\|b\|^2}$, differentiating $\|Bb\|^2/B$ and integrating
by parts cancels the $bb^\top$ term, giving
\[
 \dot I_0^*=2I_0+2\eybr{\tr(Q_0J_b)}
      \ge 2I_0+\eybr{\|Q_0\|_{\HS}^2}-C K_0\eybr M .
\]
Put $L=b^\top Q_0 b$. Gaussian integration by parts gives
\[
 \eybr{\Delta^2}=\eybr{\|b\|^2+\tr(J_b^2)-b^\top J_b b
                       -\Delta\, b\cdot\xi+\xi\cdot J_b b}.
\]
Indeed differentiate $\Delta$ and integrate by parts to get
\[
 \eybr{\Delta^2}=\eybr{b\cdot\nabla\Delta}
    =\eybr{\|b\|^2+\tr(J_b^2)-b^\top\nabla^2\log B\,b}.
\]
Use $\nabla\log B=b+\xi$ and integrate the derivative of $\xi$
once. The last three terms in the resulting formula are bounded above by
$-L/2+\Delta^2/2+C(\|J_b\|_{\HS}^2+K_0 M)$ by the estimates on $U$.
Thus $\eybr{\Delta^2+L}\lesssim I_0+\eybr{\|Q_0\|_{\HS}^2+K_0 M}$.
These integral identities apply by smooth approximation. Only first
derivatives of $B,b$ remain, $B\ge1$, and for fixed lists, dimension
and parameter ranges the functions and their first derivatives are
bounded by $C e^{C\|W\|}$, also after local convolution with a smooth
kernel of bounded support.

The omitted derivative of $I_0$ is the integral of
$\sum_a\omega_a(\partial_s p_a)(\|b\|^2+2(u_a-b)\cdot b)$.
Using $|\partial_s p_a|\lesssim \sqrt{p_a}/h$ on the support
and $\avg{((u_a-b)\cdot b)^2}=L$, its absolute value is
at most $C\eybr{K_0 n+\sqrt{nL}}/h$. Use
$C\sqrt{nL}/h\le c L+C_c n/h^2$ with $c>0$ small and absorb
the $L$ term by the two derivative estimates above.
Since $I_0\lesssim K_0$ at the endpoints, integration and
\eqref{ey:h} now give $\int\eybr{\Delta^2}\dd s\lesssim K_0$.

Bound $\sup_s(B-2)_+$ by its initial value and total variation.
The explicit weight changes cost $O(1)$ in expectation by
\eqref{ey:h}. For the other term use
\[
 \int\eybr{|\Delta|\ind_{\{B>2\}}}\dd s
 \le\left(\int\eybr{\Delta^2}\dd s\right)^{1/2}
       \left(2\int\eybr n\dd s\right)^{1/2}\lesssim\sqrt D .
\]
This uses $B\le2(B-1)$ on $B>2$. The initial value has bounded mean.
Summation over the $O(1+\log d)$ radii using $p_h\ge1/16$ at one
radius for each retained term proves \eqref{ey:max}.

\subsection{Narrow Gaussian densities}

For $0<\lambda\le1$ put
\[
 g_{\lambda,t}(z)=\lambda^{-1}
      \exp\!\left(\tfrac12 z^2-(z-t)^2/(2\lambda^2)\right),
 \qquad G_\lambda(t)=\sum_a\pi_a g_{\lambda,t}(X_a).
\]
Under $G_\lambda(t)\dd\gamma$, component $a$ changes just $X_a$ to
$N(t,\lambda^2)$. In particular $G_1(t)=\mathcal F_t$. For $t\ge1$
and $t\lambda\ge1$ we have
\begin{equation}\label{ey:dens}
 G_\lambda(t)\le C(1+M_*),\qquad
 g_{\lambda,t}(z)\le\lambda^{-1} e^{tz-t^2/2}.
\end{equation}
The second bound follows by completing the square. For the first,
the kernel is at most one for $z\le0$. Integrate its positive
derivative against the empirical upper tail, bounded by $M_* Q(z)$
for $z\ge0$. By $Q(z)e^{z^2/2}\lesssim1/(1+z)$ the integral divided by
$M_*$ is at most
\[
 C\int_{v\ge-t/\lambda}e^{-v^2/2}
        \left(1+\frac{|v|}{\lambda(1+t+\lambda v)}\right)\dd v
 \lesssim1
\]
after splitting at $-t/(2\lambda)$ and using $t\lambda\ge1$.

Use powers of two $d$ with $[d,2d]$ meeting $[u,S]$.
There are $O(P^{1/5})$ such values and
$d\gtrsim\sqrt D$, $\log d\le2P^{1/5}$. We show
\begin{equation}\label{ey:smooth}
 \E\ind_\cC\max_d\sup_{d\le t\le2d}G_{P^2/d}(t)\lesssim DP^{-1/4}.
\end{equation}
Fix a dyad and take $P^2/d\le\lambda\le1$, $d/2\le t\le3d$.
Write $\E_t$ for integration against $G_\lambda(t)\dd\gamma$ and
$\avg{\cdot}$ for conditional expectation of the label given $W$.
Let $f$ be a smooth truncation of the identity, unchanged through
absolute value $20\sqrt{\log d}$, with $|f|\le 21\sqrt{\log d}$,
$|f'|\le1$. Put
\[
 v_a=(X_a-t)/\lambda,\quad T=\avg{v_a},\quad U=\avg{f(v_a)},
 \quad m_1=\avg a,\quad Z=\cov(a,f(v_a)\mid W).
\]
Then for $b=\nabla\log G_\lambda(t)$ we have $\partial_t\log G_\lambda(t)=T/\lambda$,
$\E_t|T-U|^2\le d^{-100}$ by the component laws, and
\begin{align*}
 b-tm_1&=-(1-\lambda^2)\lambda^{-1}\avg{v_a a},\\
 E_0:=\nabla U-tZ&=\lambda^{-1}
 \avg{(f'(v_a)-(1-\lambda^2)(f(v_a)-U)v_a)a}.
\end{align*}
For two independent posterior labels set $\rho=a\cdot a'$ and
$\eta=\avg{(-\rho)_+}$. Then
$\avg{|\rho|}=\|m_1\|^2+2\eta$ and $\E_t\eta\lesssim(\log d)/d^2$.
Indeed discard $G_\lambda(t)<d^{-12}$ at cost $d^{-12}$,
then for $\rho<-40\log d/t^2$ use \eqref{ey:dens} on the product
of kernels. Its $\gamma$-expectation is at most
$\lambda^{-2} e^{t^2\rho}$, so this part costs at most
$d^{12}\lambda^{-2}d^{-40}$.
Truncating $v_a$ at $20\sqrt{\log d}$ in the two derivative errors
and expanding their squares therefore gives
\begin{equation}\label{ey:der}
 \|b-tm_1\|^2+\|E_0\|^2
 \le C\lambda^{-2}(\log d)^2(\|m_1\|^2+2\eta)+R_0,
       \qquad \E_t R_0\lesssim d^{-12}.
\end{equation}
For each discarded tail use conditional Jensen, the normal law of
$v_a$ in its component and $\lambda^{-1}\le d$.

\paragraph{An integrated derivative estimate.}
Use a smooth positive decreasing cutoff $\chi$ equal to one through
$3D$ with integral $O(D)$ on $[0,\infty)$ and
$|\chi^{(j)}|\lesssim \chi/D^j$ for $j=1,2$.
For example exponentiate the negative of a positive part of
$x/D-3$ smoothed to the right. Evaluate it at $\log G_\lambda(t)$.
Translation at velocity $a$ leaves $v_a$ unchanged within its own
component. Thus for a fixed spatial test $h$,
\[
  \lambda^{-1}\E_t T h=\E_t m_1\cdot\nabla h,\qquad
  \frac{\dd}{\dd t}\E_t U h=\E_t (Um_1+Z)\cdot\nabla h .
\]
Consequently
\begin{align}
 \frac{\dd}{\dd t}\E_t\chi U^2
   &=2\E_t\chi\nabla U\cdot Z+\E_t(\chi'+\chi'')U^2 m_1\cdot b
        +2\E_t\chi'U(m_1\cdot\nabla U+Z\cdot b).
                                                    \label{ey:flow}
\end{align}
Indeed test the derivatives of $G_\lambda U$ and $G_\lambda$ against
$2\chi U$ and $-\chi U^2$, respectively, and include the additional
$\chi' U^2$ test on the derivative of $G_\lambda$.
All differentiations here have polynomially bounded tests and
derivatives for fixed finite lists and parameter ranges.

Write $\eybr V=\int_{d/2}^{3d}\E_t V\dd t$ and set
\[
 A=\eybr{\chi t\|m_1\|^2},\quad
 B=\eybr{\chi(\|b-tm_1\|^2+\|E_0\|^2)/t},\quad
 I_0=\eybr{\chi\|\nabla U\|^2/t},\quad
 \zeta=\frac{(\log d)^2}{d\lambda}.
\]
By \eqref{ey:der}, $B\lesssim\zeta^2(A+1)+d^{-12}$. With
$\Phi'=\chi$, $\Phi(0)=0$ the translation identity gives
$\frac{\dd}{\dd t}\E_t\Phi(\log G_\lambda)=\E_t(\chi+\chi')m_1\cdot b$.
Both endpoint values are $O(D)$ by the cutoff and
$-x\log x\le1/e$ on $0<x\le1$. Thus $A\lesssim D+\sqrt{AB}$,
so $A\lesssim D$ and $B\lesssim D\zeta^2+d^{-12}$ since $\zeta=o(1)$.
Substitute $tZ=\nabla U-E_0$ in \eqref{ey:flow}. Its integrated
first term is at least $I_0-B$, the endpoints cost $O(\log d)$
and the two other terms together cost at most
\[
 \frac CD\left((\log d)(A+B)+
       \sqrt{\log d}\,(\sqrt{I_0}+\sqrt B)\sqrt{A+B}\right).
\]
This gives $I_0\lesssim\log d+B$. Testing against $\chi U$ now gives
\[
 \eybr{\chi T^2}\le\eybr{\chi T U}+O(d^{-40})
 \lesssim\lambda\left(\sqrt{A I_0}+\sqrt{\log d}\right)+d^{-40}
 \lesssim\lambda\left(\sqrt{D\log d}+D\zeta\right).
\]

On $\cC$ throughout the dyad $\chi=1$ by \eqref{ey:dens}.
Use $|\partial_t G_\lambda|^2\lesssim
\lambda^{-2}(1+M_*)G_\lambda T^2$, Cauchy--Schwarz on intervals
of length $p\lambda$ and then Cauchy--Schwarz in $W$. This yields
\[
 \E\ind_\cC\sup_{\substack{d/2\le t,t'\le3d\\ |t-t'|\le p\lambda}}
 |G_\lambda(t)-G_\lambda(t')|
 \lesssim\sqrt p\left(D^{3/4}(\log d)^{1/4}+D\sqrt\zeta\right).
\]
Double $\lambda$ successively from $P^2/d$ up to one, shortening the
last step. The density at the larger bandwidth is the convolution in
$t$ with a centered Gaussian of variance at most $3\lambda^2$.
For losses on $[d,2d]$ use the last display with $p=P^{1/16}$.
Larger displacements cost $O(D e^{-c p^2})$ by \eqref{ey:dens}
at the old point and positivity. There are $O(P^{1/5})$ steps per dyad
and $\sum_\lambda\sqrt\zeta\lesssim(\log d)/P\lesssim P^{-4/5}$.
Adding over all dyads and applying \eqref{ey:max} at bandwidth one
proves \eqref{ey:smooth}.

\subsection{From empirical counts to narrow densities}

Fix a dyad and $\lambda=P^2/d$. On $[d,2d]$ use a mesh of
spacing at most $(2d)^{-10}$ and $O(d^{11})$ points. At its left
endpoints $z$ write $l=\log z$, $k=\lceil l^2\rceil$.
Use only labels with $0\le X_a-z\le l^2/z$ satisfying
\begin{equation}\label{ey:safe}
 \sum_{v:v\cdot a<-r}\pi_v
          \exp(zX_v-z^2/2-z^2v\cdot a/2)\le z^{-100}.
\end{equation}
The expectation of the left side given $X_a=t$ for any $t\ge z$
is at most $e^{-z^2 r/2}$ by Gaussian regression. The expected
$M_z$ mass deleted is at most $z^{100}e^{-z^2r/2}+e^{-l^2}$,
summable to $o(1)$ over all meshes. A retained label has
$M_z$ mass at correlations below $-r$ at most $Cz^{-99}$ since
$1/Q(z)\le Cz\exp(z X_v-z^2/2)$ for $X_v\ge z$.

Form ordered $k$-tuples of the retained labels with
$|a_i\cdot a_j|\le r$ for $i\ne j$. Put
\[
 V_z=\sum_{\rm tuples}\prod_i M_z(a_i),\qquad
 B_z=1+G_\lambda(z)+|M_z|/(z\lambda)+e^{-l^2}G_{2\lambda}(z).
\]
We claim
\begin{equation}\label{ey:tuples}
                      \E\big[V_z/B_z^{k-1}\big]\le C^k .
\end{equation}
Fix the labels with the pairwise restrictions, writing $U$ for
their column matrix and $\Gamma=U^\top U$. Weight $\gamma$ by the
product of the likelihoods $\exp(zX_{a_i}-z^2/2)$. After normalization
this gives a Gaussian with mean $zU\mathbf1$ and identity covariance.
Conditionally on the coordinates orthogonal to the columns,
$\xi=U^\top W-z\mathbf1$ has law $N(z(\Gamma-\mathrm{Id})\mathbf1,\Gamma)$.
On the two boxes
\[
          [0,l^2/z]^k,\qquad[-\lambda,-\lambda/2]^k
\]
its density is its value at zero times $1+o(1)$. The log variation
from zero is at most $C(k\lambda^2+k^2zr\lambda)=o(1)$ since
$\|\Gamma^{-1}-\mathrm{Id}\|_{\infty\to\infty}\le2kr$,
$k=O(P^{2/5})$ and $l^2\le z\lambda\le2P^2$.

Relative to this tilt, apart from the common normalization and
prior, the old weight in each coordinate is
$\sqrt{2\pi}\phi(z)e^{-z\xi_i}/Q(z)$ on the first box. Its integral on
the interval is bounded. On the second box the new density factor is
$\lambda^{-1}\exp(-(1-\lambda^2)(\xi_i')^2/(2\lambda^2))$,
whose integral is bounded below by a positive constant. For every
contributing old point and every new point in this section we have
$W'=W+Uc$, where $c=\Gamma^{-1}(\xi'-\xi)$ has all entries negative
and $\|c\|_1\le3k\lambda$ by the inverse estimate. We claim that
the part $G_\lambda^-$ from scores at most $z$ satisfies
\[
                   G_\lambda^-(z,W')\le C B_z(W).
\]
Indeed for labels whose most negative inner product with a column
is below $-r$, use \eqref{ey:safe} for a minimizing column and
$\|c\|_1\le z/2$. By \eqref{ey:dens} the total for these labels
is at most $k\lambda^{-1}z^{-100}$. Otherwise $X_v$ increases
by at most $3k\lambda r$. The kernel increases through $z$.
From $z-l^2\lambda\le X_v\le z$ the ratio at a new point below
$z$ is at most $\exp(3k\lambda r(z+l^2/\lambda))\le2$.
From $X_v<z-l^2\lambda$, division of the kernels bounds the new
one by $e^{-l^2}$ times the old one at bandwidth $2\lambda$,
since the possible increase in units of $\lambda$ is $o(1)$.
Finally a crossing from above contributes at most
$\pi_v\lambda^{-1}e^{z^2/2}\le C\pi_v/(z\lambda Q(z))$.

Thus for fixed orthogonal coordinates the old tuple integral with
denominator $B_z^{k-1}$ is bounded by $C^k$ times the new one
with denominator $(G_\lambda^-)^{k-1}$. Indeed the denominator
comparison holds across the entire pair of boxes on the contributing
sets, and the common tilt cancels. Summing over tuples bounds the
latter integral by $\E G_\lambda^-=1/2$, proving \eqref{ey:tuples}.

In the mesh interval starting at $z$, write $f=M_y(I(y))$.
Multiplication by $Q(y)/Q(z)=1-O(z^{-9})$ gives a submeasure
of $M_z$. If the deletions above cost more than $f/4$, bound $f$
by four times the deleted mass. Otherwise for $f\ge1$ at least
$f/2$ remains. Normalize to a probability. Each supported label
has probability of a positive conflict (inner product above $r$) at most $2r$ by the definition
of $I(y)$, and negative conflict probability at most $Cz^{-99}$
by \eqref{ey:safe}. Thus $k$ independent draws give a compatible
tuple with probability at least $1/2$ since $k^2r=o(1)$, whence
$V_z\ge(f/2)^k/2$. For $f>C_1 B_z$ bound it by
$2^{k+1}V_z/(C_1 B_z)^{k-1}$, of mean at most $O(e^{-k})$ for a
large absolute $C_1$. This is summable over the meshes. The
expected supremum of $B_z$ on $\cC$ is $O(DP^{-1/4}+D/P^2+1)$
by \eqref{ey:smooth}, \eqref{ey:dens} and $z\lambda\ge P^2$.
This proves \eqref{ey:diff}.

\subsection{Two endpoints for a marked observation}\label{ey:ends}

We turn to \eqref{ey:mark}. Write $y={\widehat x}(W)\in[u,S]$.
Call the observation bracketed when
\begin{equation}\label{ey:bracket}
 W=\frac{W_++\vartheta W_-}{1+\vartheta},\qquad
 0<\vartheta\le D P^{-2100}/y^2,\qquad
 {\widehat x}(W_\pm)>y+300(\log y)/y
\end{equation}
for some $W_\pm,\vartheta$. These are semialgebraic existence tests
at fixed ranks. By affinity and \eqref{main:rank} this implies
\begin{equation}\label{ey:envelope}
       N_W(y+v/y)\le2K(y)e^{-v}\qquad(0\le v\le300\log y)
\end{equation}
since every passer must pass at one of the endpoints. Impose on
every marked label, here and in the bracketed case,
\begin{equation}\label{ey:over}
                         0\le (X_a^2-y^2)/2\le\log D .
\end{equation}
The deleted mass is at most $M_*/D$ by the upper tail ratio, hence
costs $O(1)$ on $\cC$.

\paragraph{Reporting on a mesh.}
For now consider only marks satisfying \eqref{ey:over} on $\cC$
at unbracketed observations. Use $t_j=\sqrt j$ for integers $j\ge1$,
$N_0(z)=\#\{j:|t_j-z|\le1\}$. For every $|t_j-X_a|\le1$ assign weight
\[
                A_j(W,a)=\frac1{N_0(X_a)Q(y)r_{t_j}(a,W)}.
\]
Set it to zero otherwise, including all exclusions. Positive weights
lie between $c/D$ and $C$ by \eqref{bg:mills} and
$\log r_{t_j}(a,W)=(X_a^2-(X_a-t_j)^2)/2$. The expected mass under
consideration is exactly $\sum_j\int \E A_j(G+t_j a,a)\pi(\dd a)$
for $G\sim\gamma$, by translation. Only $u-1\le t_j\le 2S$ occur,
so there are $e^{o(D)}$ reports per label.

Put $\delta=\eps/1000$, $\eta=\delta^2$. Split the possible $t_j$
into logarithmic bins of width $\eta$ with upper endpoints $T$ in
physical units. For the rest of this argument work within one bin,
writing $V=T a$, $s_j=t_j/T\in[1-\eta,1]$. Impose
\begin{equation}\label{ey:close}
 H(W-t_j a)\le2D,\qquad
 \pi\{v:v\cdot a>1-10\delta\}\le e^{-.3\eps T^2}.
\end{equation}
The total cost of these restrictions over all bins is $o(1)$.
For the first use Lemma~\ref{bg:weak}. For the second let $\bar v$
be the prior mean within the cap if nonempty. At $W=G+t_j a$,
by Jensen,
\[
 H(W)\ge\log\pi(\text{cap})+t_j\bar v\cdot G+(1/2-10\delta)t_j^2.
\]
Except with probability $e^{-c_\eps D}$ we have
$\bar v\cdot G\ge-10\delta t_j$. Since $t_j^2/2\ge D-o(D)$ and
$H(W)\le(1-\eps)D$, this proves the second test. This angular
separation will be used even for strengths close to $u$.

Let $p_0$ be the remaining translated sum in this bin. If the total
over the $O_\eps(P^{1/5})$ bins is at least $D/P$, one bin has
$p_0\gtrsim_\eps D/P^{6/5}$. We derive a contradiction for such a bin.

\paragraph{Pairing two lists.}
Independently draw $a,a'$ from $\pi$, $G\sim\gamma$, and two
uniforms $\alpha,\beta$ on $[\delta,2\delta]$. Put
\[
 B(x)=1+\int_{\delta/2}^{4\delta}\int r_e(V,x)\pi(\dd a)
                                                \,\dd e/\delta .
\]
Then $\E B(G)\le5$ and $1\le B(x)\le5e^{H(x)}$. Use $V'=T a'$ and
\[
 \begin{gathered}
 c_0=(1-\alpha)/(1-\beta),\qquad e'_j=\alpha+c_0(1-s_j),
                \qquad e_k=\beta+c_0^{-1}(1-s_k),\\
 W_j=G+s_j V+e'_j V',\qquad W'_k=G+e_k V+s_k V',\qquad
 Z_{jk}=G+e_k V+e'_j V'.
 \end{gathered}
\]
Both lists $W_j,W'_k$ lie on one line of direction $V-c_0 V'$.
Let $U_j=A_j(W_j,a)$, $U'_k=A_k(W'_k,a')$ and
$U=\sum_j U_j$, $U'=\sum_k U'_k$. Define
\[
 Z^*=\sum_{j,k} Z^*_{jk},\qquad
 Z^*_{jk}=\frac{U_j U'_k\exp(e_k e'_j V\cdot V')}{B(Z_{jk})}.
\]
We claim
\begin{equation}\label{ey:line}
 \E Z^*\gtrsim p_0^2,\qquad
 \E[Z^*\ind_{\{\min(U,U')\le b\}}]\lesssim b\sqrt D\,p_0
                                      \quad(b>0).
\end{equation}
For the first, at fixed $j,k$ change variables to
$e=e_k$, $e'=e'_j$, $x=Z_{jk}$. The density in $e,e'$ is bounded by
$2/\delta^2$ and at least $1/(2\delta^2)$ on $I^2$,
$I=[1.2\delta,1.8\delta]$. Indeed the perturbation of
$(\beta,\alpha)$ and each first derivative of the perturbation are
bounded by $3\eta$, so the inverse on the inner square exists by
contraction and the Jacobian is bounded in both directions.
The exponential cancels the Gaussian cross term. This gives
$\E Z^*\gtrsim\E[g(G)^2/B(G)]$, where
\[
 g(x)=\int\int_I r_e(V,x)\sum_j A_j(x+(s_j-e)V,a)
                                  \frac{\dd e}{|I|}\,\pi(\dd a).
\]
Translation gives $\E g(G)=p_0$. Use Cauchy--Schwarz.

For the second, fix $j,\beta$ and use $e=e'_j$, $z=G+e V'$.
The density of $e$ is bounded by $2/\delta$ within the interval
in $B$. For fixed $z,V$, the expression $W_j=z+s_jV$ uses neither $e$ nor $V'$.
The Gaussian multiplier together with the exponential and denominator
is now
\[
                     r_e(V',z+e_k V)/B(z+e_k V).
\]
When $U'\le b$, take the supremum of this ratio over
$e_k\in[\delta,3\delta]$ and sum the opposite weights at cost $b$.
Its integral in $e,a'$ against $\dd e\,\pi(\dd a')/\delta$ is
$O(\sqrt D)$ at a positive first report. Indeed view the ratios with
$e_k$ replaced by $t$ as probability densities, including one atom
for the constant in $B$. They are normalized exponentials of affine
functions of $t$, with convex log normalizer $A(t)=\log B(z+tV)$
between zero and $3D$ on $[0,s_j]$ by the endpoint cuts.
The integral of their absolute derivative is the mean absolute
deviation of the slopes, at most $\sqrt{A''(t)}$. Thus the integral
of the supremum is at most $1+\sqrt{2\delta\int_\delta^{3\delta}
 A''(t)\dd t}\lesssim\sqrt D$ by the bounds on interior slopes.
Integrate the first weights and use symmetry to obtain \eqref{ey:line}.

\paragraph{Restricting the line.}
At cost $o(1)$ in $\E Z^*$ we may require
\begin{equation}\label{ey:cross}
        a\cdot a'\le1-10\delta,\qquad |V\cdot V'|\le C_1 D
\end{equation}
for a large constant $C_1$. For the first, use the small prior
mass in \eqref{ey:close} and the bound $e^{9\delta^2 T^2}$ on the
exponential, dropping the denominator. For a negative violation of
the second, the exponential is at most $e^{-\delta^2 C_1D}$.
For a positive violation double the exponent at this same cost.
In the single change of variables of \eqref{ey:line} this gives
$r_e(V',z+2e_k V)$ in the numerator. Bound it by the sum at $z$
and $z+s_j V$ by convexity since $2e_k<s_j$. Drop the denominator
and bound opposite weights by a constant each. Integration in $e,a'$
costs at most $C e^{2D}$ at a positive report, which suffices since
there are only $e^{o(D)}$ indices.

For all positive pairs also require, in both orders,
\begin{equation}\label{ey:partners}
 M_{{\widehat x}(W_j)}(W_j)\{v:|v\cdot V'|>C_3\sqrt D\}\le r/2 .
\end{equation}
Here the measure is evaluated at the displayed observation.
We show this costs $o(1)$ even when removing a whole line for a
single offending pair. In the variables $e,e',x$ of the first
change of variables, consider $r_{e'}(V',x)\pi(\dd a')$ restricted by
$H(x+(s_k-e')V')\le2D$. For any fixed unit $v$, its mass on
$|v\cdot V'|>w$ is at most $C T^2\exp(2D-c_\eps w^2)$ for $w\ge1$.
Indeed, on either cap with positive mass two independent normalized
draws have expected inner product at least $w^2$ by the squared mean.
For some first draw at least a fraction $w^2/(2T^2)$ of the others
therefore have inner product at least $w^2/2$ with it. At the
observation $x+(s_k-e')V'$ of this first draw their weights increase
by a factor at least $e^{c_\eps w^2}$, whereas their total is bounded
by $\mathcal F_{e'T}\le e^{2D}$ there.

In these variables $W_j=x+(s_j-e)V$ is fixed before integration
over $V'$, and its empirical mass is at most $e^{2D}$. Also $H(x)\le2D$
for positive pairs, by convexity on the segment from $W_j-t_j a$ to
$W_j$. The first likelihood thus integrates to at most $e^{2D}$ in
$a$. Drop the denominator and use Markov's inequality with the cap
bound. Summing over pairs, the total weight of offending pairs is
at most $\exp((7-c_\eps C_3^2)D)$ in expectation. On \eqref{ey:cross}
each positive $Z^*_{jk}$ is at least $e^{-C_2D}$ and $Z^*\le e^{C_2D}$
for a fixed $C_2$, using the report lower bound and $H(Z_{jk})\le2D$.
So removing the entire lines costs $o(1)$ by choosing $C_3$
sufficiently large after $C_2$.

\paragraph{Choosing the endpoints.}
By \eqref{ey:line} some retained line has
$\min(U,U')\gtrsim p_0/\sqrt D$, so each side has at least
$c\sqrt D/P^2$ positive reports. The centered score $X_a(W_j)=a\cdot W_j$
is affine in $t_j$ with slope $1-c_0a\cdot a'$, bounded below by
$c_\eps>0$ by \eqref{ey:cross}. The same holds for the other side.

Choose the side with smaller maximum selected height, interchanging
the sides if necessary. On this side let $y_1$ be the selection at
the first positive report in order of $s_j$. Every selected height
there is comparable with $T$ by \eqref{ey:over} and
$|X_a-t_j|\le1$. Let $L$ be the span of the positive $s_j$.
If $T\le\sqrt D P^{40}$ use $L\le1$. Otherwise
\[
                            L\lesssim D/(T^2 r).
\]
Indeed by marking and \eqref{ey:partners}, at the first positive
report there is $M_{y_1}$ mass at least $r/2$ on $v$ with
$v\cdot a\ge r$ and $|v\cdot V'|\le C_3\sqrt D$. Each satisfies
$v\cdot(V-c_0 V')\ge c T r$. Their total likelihood at strength
$y_1$ is at least $c r/y_1$ at this first point by \eqref{bg:mills},
and at the last positive report it has grown by at least
$\exp(c L T^2 r)$ but is at most $e^{2D}$. This proves the bound.

Group consecutive positive reports into groups of $\lceil P\rceil$,
dropping a final incomplete group. Some full group has span at most
$C L P^3/\sqrt D$. Let $j,l$ be the first and last indices of that
group, and $k$ a report at the opposite maximum. At $y={\widehat x}(W_j)$
we have
\[
        {\widehat x}(W'_k)\ge {\widehat x}(W_l)> y+300(\log y)/y .
\]
Indeed the mesh spacing in $t_j$ is at least $c/T$ and
$P\gg\log D+\log y$ handles \eqref{ey:over} and the required
separation. Now $W_l-W_j=(s_l-s_j)(V-c_0V')$ and
$W'_k-W_j=-(s_j-e_k)(V-c_0V')$.
Thus $\vartheta=(s_l-s_j)/(s_j-e_k)$ gives \eqref{ey:bracket},
since $\vartheta\lesssim LP^3/\sqrt D\ll DP^{-2100}/y^2$ by
the two cases for $L$ and \eqref{ey:para}. This contradicts
the unbracketed condition. The unbracketed mass is therefore
$O_\eps(D/P)$ in expectation.

\subsection{Lists of directions near a bracketed selection}\label{ey:cell}

It remains to consider bracketed observations on $\cC$ with a
specified mark $a$ satisfying \eqref{ey:over}. Write $t=X_a$.
For dyads $d\le t<2d$ use deterministic grids on $[d/2,3d]$ with
spacing comparable to $P^{-62}/d$. Choose nearest points $t_0,x$
to $t,y$, respectively, taking the mesh sufficiently fine that
\begin{equation}\label{ey:grid}
     |x(t-t_0)|,\ |x(y-x)|\le P^{-62}.
\end{equation}
We use only cells meeting the stated restrictions. Thus
$x\sim t\sim t_0\sim y$, $x\ge\sqrt D$ and $\log x\le 2P^{1/5}$.
In the cell put
\[
 K=K(x),\quad k=K(y)\sim K,\quad z_i=x(f_i(W)-x),\qquad
                    \kappa=D/(100x^2) .
\]
The total number of signed rows is
\begin{equation}\label{ey:card}
                 c_{\rm t}m\le C K x e^{x^2/2-D}.
\end{equation}
Uniformly in the cell
\begin{equation}\label{ey:count}
 \#\{i:z_i\ge-6\}\le C K,\qquad
 \#\{i:z_i\ge v\}\le C K e^{-v}\quad(2\le v\le200\log x).
\end{equation}
Use \eqref{main:rank} at $x-8/x$ and \eqref{ey:envelope} at
$y+(v-1)/y$, respectively. Also require
\begin{equation}\label{ey:regular}
                   \sum_i (|b_i\cdot W|-5x)_+\le K x^{-110}.
\end{equation}
Its failure probability under the original law is at most $e^{-5D}$
per grid point by \eqref{ey:card}. Such exceptions cost $o(1)$ in
expected marked mass, even summing grids, since $M_*\le e^{2D}$ and
every fixed power of $S$ is $e^{o(D)}$.

\paragraph{Two deterministic lists.}
Use all dyadic intervals $[\tau,2\tau]$, $\tau\le1$, meeting
$[\sqrt D P^{-2000}/x,1]$. Put
\[
 A_\tau=x^2\tau P^{4100}/D,\qquad L_\tau=C_0 A_\tau(\log x)/x
\]
for a large fixed $C_0$. Consider pairs of nonnegative linear
combinations of the functions $f_i-x$ with $|\mu_i|\le10x$.
In each combination require coefficient sum at most $A_\tau$
and each coefficient at most $A_\tau x^5/K$. Require the first
slope to have norm one and the two slopes to sum to a vector of norm
at most $P^{-30}$. Both functions are bounded above by $L_\tau$
on \eqref{ey:count}--\eqref{ey:regular}. Through $z_i=120\log x$
use the coefficient sum. Above this use the individual bound,
\eqref{ey:count} at $120\log x$, and \eqref{ey:regular} for excess
above score $15x$. Call a pair supported on $|z_i|\le2$ a witness.
Its sum is at least $-L_\tau$.

Apply Lemma~\ref{sg:cover} to this compact family, first in the
original space with $B=5D$. If \eqref{ey:count}--\eqref{ey:regular}
hold with probability below $e^{-B}$ discard the event. Otherwise
the expected maxima of the two families are at most
$L_\tau+C\sqrt B$ by Gaussian concentration
(Lemma~\ref{bg:concentration}), since the slopes have norms at most
two. With lower test $-L_\tau$ and radius $.1$ this gives a deterministic
list $\cD_{x,\tau}$ of unit directions of log size $O(D+L_\tau^2)$
approximating every witnessed first slope within $.1$, except on
probability $e^{-5D}$. Empty families require no directions.

For each dyad let $\cP_d$ consist of the true labels $v$ satisfying
\begin{equation}\label{ey:global}
  |v\cdot\xi|\le C_1(\sqrt D+L_\tau)/x
                    \qquad(\xi\in\cD_{x,\tau})
\end{equation}
for all these $x,\tau$. Except at expected cost $o(1)$ we may require
$M_y(\cP_d^c)\le x^{-100}$ throughout. Indeed first require
$|\xi\cdot W|\le C_2(\sqrt D+L_\tau)$ for all these lists by a
Gaussian union bound at cost $e^{-5D}$ per list. For a violating
$v$ choose one violating $\xi$. Conditional on $X_v=l$ for any $l\ge d/2$
the absolute conditional mean of $\xi\cdot W$ is at least
$C_1(\sqrt D+L_\tau)/6$, and its variance is at most one.
For $C_1$ large after $C_2$ the probability of the required bound
is at most $e^{-12D}$. Integrate against $M_z$ at each threshold
of a mesh of width $d^{-3}$ and use Markov's inequality, noting that
rounding down changes the weight by a factor $1+o(1)$.
Thus we can discard marks outside $\cP_d$ and every remaining mark
has partner mass at least $r/2$ on
$\cP_{d,a}=\{v\in\cP_d:v\cdot a\ge r\}$.

Fix such a label $a$ and a cell. From now on use the translated law
\begin{equation}\label{ey:translated}
 W=t_0a+G,\qquad G\sim\gamma,\qquad
                   g=G-(a\cdot G)a\sim\gamma_\perp .
\end{equation}
The full Gaussian vector $G$ is retained. Apply the same covering
argument to the translated functions with $B=130\log x$.
This gives another list of log size $O(\log x+L_\tau^2)$, up to
error $x^{-130}$, including the case of discarding an event of
smaller probability. Replace each local direction by a member of
$\cD_{x,\tau}$ within $.21$ when one exists, discarding it otherwise.
A witness covered twice still has an approximant within $.31$,
since its original approximants are within $.2$ of each other.
Include negatives and zero and denote the resulting list by
$\cL_\tau$. It satisfies \eqref{ey:global} for $v\in\cP_d$ and
\begin{equation}\label{ey:local}
  \sqrt{\log(2+|\cL_\tau|)}
            \lesssim L_\tau+\sqrt{\log x}\ll x\tau P^{-25000}
\end{equation}
since $x\tau\ge\sqrt D P^{-2000}/2$ and $D=P^{100000}$.

\paragraph{Removing rows with large projections.}
Use the function
\[
 B_a(g,t_0)=\log\sup_{d/2\le l\le3d}
           \sum_{v\in\cP_{d,a}}\pi_v r_l(v,g+t_0a)
\]
for nonempty partner lists. It is $3d$-Lipschitz in its combined
argument, increases at rate at least $dr/2$ in $t_0$, and is common
to all $x$ in the dyad. At the actual $t$ it lies between
$\log(c r/y)$ and $2D$ by the partner mass at $y$ and the cutoff.
Consequently $g$ belongs to $\cH=\{g:|B_a(g,t_0)|\le4D\}$.
Write $\cH_*$ for the set with bound $8D$. For
$\bar\xi=\xi-(\xi\cdot a)a$, $\xi\in\cL_\tau$, the directional
derivative in $g$ along $\bar\xi$ is bounded in absolute value by
$C(\sqrt D+L_\tau)$ where it exists, by \eqref{ey:global} applied to
$v$ and $a$.

Call row $i$ aligned if
$\alpha_{i,\tau}=\max_{\xi\in\cL_\tau}b_i\cdot\bar\xi\ge\tau/4$
at some scale. Except on a set of residuals of $\gamma_\perp$
probability at most
\begin{equation}\label{ey:localerr}
                    C P^{-500}\gamma_\perp(\cH_*)+C x^{-110},
\end{equation}
at most $K x^{-3}$ aligned rows satisfy $z_i\ge-2$ at any tested
point. To see this fix a scale and group the rows by
$\alpha_{i,\tau}\in[b',2b']$ on dyadic ranges with $b'\ge\tau/8$.
For each row in this group choose a maximizing $\bar\xi_i$.
Use the ramp $\psi$ increasing linearly from zero at $-4$ to one
at $160\log x$, constant outside. Put
\[
 w_i=\psi(x(f_i(g+t_0a)-x)),\qquad
 V(g)=\frac{\sum_i w_i\bar\xi_i}{A+\sum_i w_i},
\]
summing in this group and using dyadic multiples $A$ of $Kx^{-4}$
through $CK$. The divergence in the residual space is nonnegative.
Indeed $b_i\cdot V\le\alpha_{i,\tau}\sum_jw_j/(A+\sum_jw_j)$, so
almost everywhere
\[
 \operatorname{div} V\ge
 x\frac{A\sum_i\alpha_{i,\tau}\psi'(x(f_i(g+t_0a)-x))}
                    {(A+\sum_i w_i)^2}.
\]
Each row here has nonzero residual slope. At any tested point
the number $n_0$ in the open ramp is at most $C K$ and at most
$Kx^{-150}$ are at or above the top, by \eqref{ey:grid} and
\eqref{ey:count}. When $A\le n_0\le2A$ the lower bound is
$cxb'/\log x$.

Integrate the divergence against a Lipschitz cutoff in $B_a$
equal to one on $\cH$, supported in $\cH_*$, with derivative bounded
by $1/D$. Gaussian integration by parts bounds the integral above by
\[
 C\left(x\tau P^{-24000}+(\sqrt D+L_\tau)/D\right)
                          \gamma_\perp(\cH_*)+C x^{-120}.
\]
For the drift use $|g\cdot V|\le\max_{\xi\in\cL_\tau}|g\cdot\bar\xi|$
and the Gaussian tail above $x\tau P^{-24000}$ with \eqref{ey:local}.
For the cutoff term use the directional derivative bound.
Divide by the lower bound and sum over $O((1+\log x)^3)$ choices
of $\tau,b',A$ to get \eqref{ey:localerr}. Off that exception
each such open ramp contains at most $Kx^{-4}$ rows. Every aligned
row with $z_i\ge-2$ lies in a ramp or above its top at $t_0$,
proving the assertion after summation.

\paragraph{A later visit at small heights.}
Choose a sufficiently large absolute $A_0$ so that for $x>A_0\sqrt D$
every $\xi\in\cL_\tau$ has $|a\cdot\xi|\le .01$ by
\eqref{ey:global}, using $L_\tau/x=o(1)$.
At $x\le A_0\sqrt D$ we instead require a later visit.
For fixed $a,g$, call a height $l$ a visit if
$u\le {\widehat x}(g+la)\le S$, $l\ge {\widehat x}(g+la)$ and
$(l^2-{\widehat x}(g+la)^2)/2\le\log D$.
Require a visit at $\widehat t$ with
$(\widehat t^2-t^2)/2\ge P^{5000}$. This costs
$O(P^{5000})=o(D)$ in total expected mass in the original law.
Indeed the discarded visits are within the last $P^{5000}$ units
of squared height divided by two, and $\phi(t)/Q(y)\le Ct$ there.
Integrate along the line and then over $g,a$.

At a retained small height,
\[
       \#\{i:z_i\ge-2,\ b_i\cdot a\ge P^{-4000}\}
                                          \le K x^{-200}.
\]
In fact $x(\widehat t-t)\gtrsim P^{5000}$, directly if
$\widehat t>2t$ and by the squared gap otherwise. These rows all
pass at $x+200(\log x)/x$ at the later point. Its selected height
exceeds that parameter by the visit conditions, so use \eqref{main:rank}.
This argument allows the list of slopes to have large projections
onto $a$ at these heights.

\subsection{A common translation chosen from noisy observations}

In the law \eqref{ey:translated} impose
\begin{equation}\label{ey:tail}
 \frac1K\sum_i\big[(b_i\cdot G/x-1+4\kappa)_+
                  +( |b_i\cdot G|/x-1.8)_+\big]\le x^{-120}.
\end{equation}
Failure has probability at most $e^{-D/2}$ by \eqref{ey:card} and
$4\kappa x^2=D/25$. Put
\[
   m_i=1-(\mu_i+t_0 b_i\cdot a)/x,\qquad z_i=x b_i\cdot G-x^2m_i .
\]
Let $\cI$ be the deterministic list of unaligned rows with
$|\mu_i|\le10x$, $-2\le m_i\le1-2\kappa$, and additionally
$b_i\cdot a<P^{-4000}$ when $x\le A_0\sqrt D$. Write
$\Delta_i=\min(.9,1-m_i)$ there, so $\Delta_i\ge2\kappa$ and
$1-m_i\le4\Delta_i$. At tested points with the restrictions so far
\begin{equation}\label{ey:omit}
                  \#\{i\notin\cI:z_i\ge-2\}\lesssim Kx^{-3}.
\end{equation}
Indeed above $100\log x$ use \eqref{ey:count}. Up to that level
large means cost at most $K x^{-110}$ by \eqref{ey:regular}.
A violation of the $m_i$ bounds requires $b_i\cdot G/x\ge1-3\kappa$
or $b_i\cdot G/x\le-1.9$, since $\log x=o(D)$.
Use \eqref{ey:tail} and the two preceding exclusions.

\paragraph{Successive observations.}
Set
\begin{equation}\label{ey:power}
 \begin{gathered}
 s=P^{-2000},\qquad N=\lfloor P^{200}\rfloor,\qquad H_*=P^{1715},\\
 \theta_j=P^{-10-j},\qquad B_j=G+\theta_j Z_j/x\qquad(1\le j\le50),
 \end{gathered}
\end{equation}
with independent standard Gaussian $Z_j$ independent of $G$.
Given the observations through stage $j$, $G$ has mean
$\widehat G_j$ and covariance $(\sigma_j/x)^2\,\mathrm{Id}$, with
\[
 \sigma_j^{-2}=x^{-2}+\sum_{l\le j}\theta_l^{-2},\qquad
 \widehat G_j=\sigma_j^2\sum_{l\le j}\theta_l^{-2} B_l,\qquad
 \sigma_j=(1+O(P^{-2}))\theta_j .
\]
Write $\widehat z_{ji}=x b_i\cdot\widehat G_j-x^2m_i$.
At stage $j$ form the group $\cJ_j$ of rows of $\cI$ not previously
removed that satisfy
\begin{equation}\label{ey:core}
                    |\widehat z_{ji}|\le32\sigma_j\sqrt{\log P}.
\end{equation}
For weights $0\le r_{ji}\le1$ on this group set
\begin{equation}\label{ey:pilot}
 C_j=K^{-1}\sum_{i\in\cJ_j}r_{ji}b_i b_i^\top,\quad
 L_j=\sqrt{\|C_j\|_{\HS}^2+x^{-100}},\quad
             \beta_{ji}=P^{1660}b_i^\top C_j b_i/L_j .
\end{equation}
Minimize $K P^{1660}L_j+\sum_i(r_{ji}^2/40-r_{ji}/10)$ on the cube,
choosing a minimizer in advance for each possible group.
Its partial derivative $\beta_{ji}+r_{ji}/20-1/10$ shows
$r_{ji}=1$ if $\beta_{ji}\le.05$ and $r_{ji}=0$ if $\beta_{ji}\ge.1$.
Remove each member with $r_{ji}<1$ permanently from subsequent groups,
assigning it the value $3$ at this stage. Other members receive
$\beta_{ji}$, nonmembers zero. The largest assigned value $d_i$
through all stages satisfies
\begin{equation}\label{ey:price}
 0\le d_i\le3,\qquad
 d_i\le60P^{1660}b_i^\top\left(\sum_j C_j/L_j\right)b_i.
\end{equation}

Use the list $\cV=\{i\in\cI:|\widehat z_{50,i}|\le1\}$.
Outside an event of probability $O(x^{-100})$ in the joint law,
at tested points all the groups and $\cV$ have at most $CK$ members
and both inclusions
\begin{equation}\label{ey:inclusions}
      \{i\in\cI:|z_i|\le.5\}\subseteq\cV
                            \subseteq\{i\in\cI:|z_i|\le2\}
\end{equation}
hold up to $Kx^{-100}$ exceptions. Indeed given the observations
through any stage each group member has probability at most
$e^{-P^{10}}$ of falling outside $|z_i|\le2$. The same holds
for $\cV$. Apply Markov's inequality at $x^{-110}$ times the
size of each observed list and use \eqref{ey:count}. For the first
inclusion condition instead on $G$. The mean of $\widehat z_{50,i}-z_i$
has absolute value at most $3\sigma_{50}^2$ there since
$|b_i\cdot G|\le3x$, and its standard deviation is at most
$\sigma_{50}$. Apply the same tail and Markov bounds.

\paragraph{Testing for a translation.}
Using only the observations, seek $h$ with
\begin{equation}\label{ey:seek}
 \|h\|\le H_*,\qquad
       \sum_{i\in\cV}(2d_i-\Delta_i/100-b_i\cdot h)_+
                              \le K s\kappa^2 P^{-10}.
\end{equation}
Choose a minimum norm solution and zero on failure. This depends
only on finite list choices. We show that \eqref{ey:seek} holds
at retained points apart from probability $O(x^{-100})$.

On failure, the compact convex set of vectors inside the positive
parts for $\|h\|\le H_*$ is strictly separated from the closed
convex set where the sum of positive parts is at most the budget.
A separating functional, larger on the former set, has nonnegative
weights, since the latter contains all negative rays. Normalize
the maximum weight to one. The weighted sum of $2d_i-\Delta_i/100$
minus $H_*$ times the norm of the weighted sum of $b_i$ exceeds
the budget. Drop members with $|z_i|>2$ at cost at most
$(6+H_*)Kx^{-100}$ by \eqref{ey:inclusions}, smaller than half the
budget. Normalize the remaining weights to a probability $p$ and set
\[
 f=\sum_i p_i d_i,\quad B_p=\sum_i p_i b_i,\quad
 N_p=\sum_i p_i b_i b_i^\top,\quad Z_p=\|N_p\|_{\HS}.
\]
Then
\begin{equation}\label{ey:dual}
 \begin{gathered}
 p_i\le12P^{2010}/(\kappa^2 K)\le x^5/K,\qquad
                 c\kappa\le f\le P^{1661}Z_p,\\
         H_*\|B_p\|+\sum_i p_i\Delta_i/100<2f .
 \end{gathered}
\end{equation}
The cap follows from $2d_i\le6$ and the remaining budget gap.
The upper bound on $f$ follows from \eqref{ey:price} by
Hilbert--Schmidt Cauchy--Schwarz.

\paragraph{The spectrum under a failed test.}
Outside one event of probability $O(x^{-100})$ the following holds
for all such $p$ on $|z_i|\le2$ and all integers $2\le n\le x^6$,
where $\lambda_l$ are the eigenvalues of $N_p$,
\begin{equation}\label{ey:spec}
     \sum_l\lambda_l\min(1,n\lambda_l)\lesssim
                            f+n\|B_p\|^2+x^{-2}.
\end{equation}
Use Lemma~\ref{bg:tuples} with the loadings $b_i$,
caps $x^5/K$, $s=x$ and $\delta=x^{-60}$. The parameter $r$
there is $O(x^7e^{-D})$ by \eqref{ey:card}, sufficient since
$\log x=o(D)$. On the support $|b_i\cdot G|\le3x$. Also
$B_p\cdot G/x\ge1-C f-O(x^{-2})$ by \eqref{ey:dual},
$1-m_i\le4\Delta_i$ and $b_i\cdot G/x=m_i+z_i/x^2$.
Thus \eqref{bg:tuple} gives \eqref{ey:spec}.

Take $n=\lceil P^{1665}/Z_p\rceil$, within the specified range.
Then $n\|B_p\|^2=o(f)$ by \eqref{ey:dual}. Eigenvalues below
$1/n$ contribute $O(f/n)=O(P^{-4}Z_p^2)$ to $Z_p^2$.
The others have trace $O(f)$ and rank $O(P^{3326})$. They lie in
$O(\log P)$ dyadic intervals since $\lambda_l\le Z_p$. Thus a
spectral band of rank $R'$ and trace $e$ has
$e/\sqrt{R'}\gtrsim Z_p/\sqrt{\log P}$.

Split the lengths of the projections of $b_i$ on this band dyadically
down to $x^{-5}$. The ignored second moment is at most $x^{-10}=o(e)$.
Some interval $[a',2a']$ carries second moment at least $ce/\log x$.
A uniform unit vector in this band has probability bounded below of
a dot product at least $c a'/\sqrt{R'}$ with each such row, by
symmetry and the second and fourth moments $1/R'$,
$3/(R'(R'+2))$ of a direction coordinate. Thus for some vector
the satisfying subset $J_0$ in that interval has $p$-mass $F$ with
$F(a')^2\gtrsim e/\log x$. Let $t_*$ be the norm of the conditional
mean loading on $J_0$. Then
\begin{equation}\label{ey:direction}
                  F t_*\ge Z_p/P,\qquad F t_*^2\ge fP^{-3330}.
\end{equation}
For the first use $t_*\gtrsim a'/\sqrt{R'}$, $a'\le1$ and
$\sqrt{\log P}\log x=o(P)$. For the second use
$F t_*^2\gtrsim e/(R'\log x)$, $R'\lesssim P^{3326}$
and $Z_p\ge fP^{-1661}$.

\paragraph{A contradiction from the two lists.}
By \eqref{ey:direction}, $t_*\ge\sqrt D P^{-2000}/x$.
Choose a dyadic $[\tau,2\tau]$ containing $t_*$.
Use coefficients $p_i/(F t_*)$ on $J_0$ and on its complement
to form the two combinations of $f_i-x$ in
Subsection~\ref{ey:cell}. The first slope $b_*$ has norm one.
The sum of slopes has norm at most
$2P f/(H_* Z_p)\le P^{-30}$. Their total coefficient sum is
$1/(Ft_*)\le A_\tau$ by the second bound in \eqref{ey:direction},
and their individual bounds follow from \eqref{ey:dual}.
All positive coefficients have $|z_i|\le2$, giving a witness.

The list $\cL_\tau$ thus contains a $\xi$ within $.31$ of $b_*$.
For $x>A_0\sqrt D$, $|a\cdot\xi|\le .01$ by choice of $A_0$.
For $x\le A_0\sqrt D$ every row in the support has
$b_i\cdot a<P^{-4000}$ by the later visit restriction, so
\[
 |a\cdot b_*|\le\frac{P^{-4000}+\|B_p\|}{F t_*}=o(1).
\]
Indeed apply the upper bound to $J_0$ and its complement and use
$\kappa\ge1/(100 A_0^2)$, \eqref{ey:dual} and \eqref{ey:direction}.
In either case $b_*\cdot\bar\xi\ge .8$. The conditional mean of
$b_i\cdot\bar\xi$ on $J_0$ is at least $.8t_*$, whereas each such
row is unaligned, with dot product below $\tau/4$.
This contradiction proves feasibility of \eqref{ey:seek}.

\subsection{Occupancies of short intervals}

We control how many passers can be lost when translating by $vh/x$
and raising the threshold by $v/x$, for $v=s,2s,\ldots,Ns$.
Round $y$ down to a deterministic mesh of spacing $x^{-3}$ and
subtract one further mesh unit, obtaining a common origin
$\widehat y$ for these steps. Put $z_i'=x(f_i(W)-\widehat y)$.
Then
\begin{equation}\label{ey:origin}
 x^{-2}\le x(y-\widehat y)\le2x^{-2},\qquad
       k\le\#\{i:z_i'>0\}\le k(1+C x^{-2})
\end{equation}
by \eqref{main:rank}, and every passer has $z_i'>0$.
We have $x^{-2}=o(s\kappa)$ by \eqref{ey:para}.
For $i\in\cI$ set
\[
 a_i=1-\Delta_i/2,\qquad w_i=v(1+\Delta_i/100+\kappa/1000),
 \qquad \cS(v)=\{i\in\cI:0<z_i'<w_i\}.
\]
A row of this strip is saved if it was removed at some stage of
\eqref{ey:pilot} or belongs to some $\cJ_j$ with $r_{ji}>0$ and
\begin{equation}\label{ey:save}
              w_i-v\beta_{ji}/2\le z_i'\le w_i-v\beta_{ji}/4 .
\end{equation}
Write $n(v)$ for the number of other strip rows. We claim that
outside the exceptions detailed below, at each tested point for
all but $O(1+\log x)$ choices of $v$,
\begin{equation}\label{ey:strip}
         n(v)< k(1-e^{-v})- k v\kappa/50.
\end{equation}

\paragraph{Estimates conditional on the observations.}
With probability $1-O(x^{-100})$ we have simultaneously over all
stages $j$, rounded origins allowed by \eqref{ey:grid} and steps $v$,
whenever $|\cJ_j|\le CK$ and $L_j\ge x^{-5}$,
\begin{align}
 \frac1{vK}\sum_{i\in\cJ_j}r_{ji}\ind_{\eqref{ey:save}}
                 &\ge P^{1125}L_j,\label{ey:occ}\\
 M_j^0=\frac1{vK}\sum_{i\in\cJ_j\cap\cS(v)}r_{ji} b_i b_i^\top,
     \qquad \|M_j^0\|_{\HS}&\le P^{1032}L_j .\label{ey:occ2}
\end{align}
For positive weights \eqref{ey:save} lies in the strip up to null
sets. For $L_j<x^{-5}$ simply use
$\|M_j^0\|_{\HS}\le x^{-5}/s$ by $v M_j^0\preceq C_j$.

Condition on the observations through stage $j$. For group members
$z_i'$ has standard deviation $\sigma_j$ and absolute mean at most
$32\sigma_j\sqrt{\log P}+2P^{-62}$ by \eqref{ey:core} and
\eqref{ey:origin}. Let $\Pi$ project onto eigenvalues of $C_j$
above $\lambda=P^{-950}L_j$. For $r_{ji}>0$,
$\|\Pi b_i\|^2\le .1 P^{-710}$ by \eqref{ey:pilot}.
Reveal this projection of the remaining standard Gaussian noise.
Except with probability at most $e^{-P^4}$ at least half the weight
$\sum_i r_{ji}\beta_{ji}$ lies on rows where the revealed displacement
in units of $\sigma_j$ has absolute value at most one. Use a scalar
Gaussian tail and Markov's inequality.

On these rows the remaining standard deviation is
$(1-O(P^{-710}))\sigma_j$. The conditional probability of
\eqref{ey:save} is at least $P^{-530}v\beta_{ji}$, since the
density cost in the exponent is at most $(512+o(1))\log P$.
For every row of positive weight the strip probability is at most
$C P^{60}v$. The residual unit directions
$(\mathrm{Id}-\Pi)b_i/\|(\mathrm{Id}-\Pi)b_i\|$ satisfy
\eqref{ey:bl} with weights $r_{ji}/K$ and $A=2\lambda$.
Since $K^{-1}\sum_i r_{ji}\beta_{ji}
=P^{1660}\|C_j\|_{\HS}^2/L_j$ and $\|C_j\|_{\HS}\sim L_j$,
the conditional mean of the weighted count in \eqref{ey:occ}
before division by $v$ is at least $c P^{1130}v L_j$.
Its ratio to $A$ exceeds $P^{75}$ even at $v=s$.
Use \eqref{ey:bl} at $t=-1$ and Markov's inequality to obtain
\eqref{ey:occ}.

For \eqref{ey:occ2} take weights $r_{ji} b_i^\top C_j b_i/K$,
for which one may take $A=2P^{-2610}L_j^2$.
The mean of the corresponding strip count is at most
$C P^{60}v L_j^2$. Use \eqref{ey:bl} at $t=1$ to get
$\tr(M_j^0 C_j)\le P^{62}L_j^2$, except with probability
at most $e^{-P^4}$. Since $v M_j^0\preceq C_j$ this gives
\eqref{ey:occ2}. The exponential errors absorb any polynomial
number of tests in $x$ since $\log x\le2P^{1/5}$.

\paragraph{Estimates conditional on the point.}
Fix $G$ and the actual height $y$ before drawing the independent
noises. For a given $v$ let $\mathsf A_j$ be the sum of
$b_i b_i^\top/(vK)$ over strip rows not removed through stage $j$,
with $\mathsf A_0$ the full strip matrix. On the original count
conditions, except with probability $O(P^{-180})$ conditional on
$G$, summed over $j,v$, we have
\begin{equation}\label{ey:reverse}
 \|\mathsf A_j\|_{\HS}\le\|M_j^0\|_{\HS}
               +P^{-50}\|\mathsf A_{j-1}\|_{\HS}+x^{-30}.
\end{equation}
In fact given $G$, on a strip row
$x b_i\cdot(\widehat G_j-B_j)$ has variance $O(\theta_j^2/P^2)$
and mean $O(\theta_j^2)$ by the posterior formula and
$|b_i\cdot G|\le3x$. The union of strips has at most $C K$ rows.
Except with probability $O(x^{-100})$ per stage at most $Kx^{-100}$
of them violate $|x b_i\cdot(\widehat G_j-B_j)|\le\theta_j$,
by Markov and the Gaussian tail. Their normalized matrices cost
at most $x^{-30}$. For the rest, since $|z_i|\le 2P^{-62}$,
an unremoved row missing \eqref{ey:core} must have
$|b_i\cdot Z_j|>31\sqrt{\log P}$.

Conditional on $G$ and the first $j-1$ observations, the row list
of $\mathsf A_{j-1}$ is fixed. This last large-noise event has
probability at most $P^{-480}$ for each row. Its submatrix has
expected squared Hilbert--Schmidt norm at most
$P^{-480}\|\mathsf A_{j-1}\|_{\HS}^2$, by expansion into
nonnegative terms $(b_i\cdot b_l)^2$. No conditioning on the comparison
with $\widehat G_j$ was used. Markov at relative norm $P^{-50}$
costs $P^{-380}$ and the union over $v$ costs at most $P^{200}$.
All surviving members within $\cJ_j$ have $r_{ji}=1$, hence are
covered by $M_j^0$. This proves \eqref{ey:reverse}.

Set
\[
 L_*=\max(\{L_j:L_j\ge x^{-5}\}\cup\{0\}),\qquad
 R_p(v)=K^{-1}\#\{i\in\cS(v): i\text{ removed at some stage}\}.
\]
Iteration using \eqref{ey:occ2} gives
$\|\mathsf A_{50}\|_{\HS}\le 2P^{1032}L_*+
P^{-2500}\|\mathsf A_0\|_{\HS}+O(x^{-4})$.
Since $\mathsf A_0-\mathsf A_{50}$ is positive semidefinite
of trace $R_p(v)/v$,
\begin{equation}\label{ey:A}
 \|\mathsf A_{50}\|_{\HS}\le
                3P^{1032}L_*+2P^{-500}R_p(v)+O(x^{-4}).
\end{equation}
The removed rows and rounded origin are common to all steps, so
$R_p(v)$ is nondecreasing and bounded by a constant.
With $R_p(0)=0$ call a step exceptional if
\[
              R_p(v)>\kappa,\qquad R_p(v-s)<R_p(v)/2.
\]
By doubling there are $O(1+\log x)$ exceptional steps.
At any other step with $R_p(v)>\kappa$ at least half of the
removed strip rows have $w_i-z_i'\ge s$, by the earlier endpoint.

\subsection{A change of Gaussian volume}

To finish \eqref{ey:strip} we need a comparison allowing an
arbitrary part of the derivative matrix. Fix a rounded origin
and $v$ and define
\[
 c_v=1-e^{-v},\quad
 R_i(z)=e^{-a_iw_i}\frac{\exp(a_i\min(w_i,z_+))-1}{a_i c_v},
 \qquad V(G)=\frac1{xK}\sum_{i\in\cI}R_i(z_i')b_i .
\]
This field depends only on the fixed cell, label, origin and step,
independently of all choices based on the noisy observations.
It is Lipschitz and monotone, with derivative
$DV=K^{-1}\sum_{\cI}R_i'(z_i')b_i b_i^\top\succeq0$.
All joins are null in the full Gaussian space for the finite grids.
We have $0\le R_i\le2$ and
\begin{equation}\label{ey:green}
 R_i'(z)-a_i R_i(z)=
 \frac{\ind_{\{0<z<w_i\}}-(1-e^{-a_i w_i})\ind_{\{z>0\}}}{c_v}.
\end{equation}
Use the shorthand $R_i=R_i(z_i')$ and define
\[
 J=K^{-1}\sum_{i\in\cI:z_i'>0}\Delta_i,\qquad
 \Xi=K^{-1}\sum_{i\in\cI}(1-b_i\cdot G/x)R_i .
\]
At the tested points $J\ge(2-o(1))\kappa k/K$ by
\eqref{ey:origin} and \eqref{ey:omit}. Also $\Xi\le C J$ since
$1-m_i\le4\Delta_i$ and $z_i\ge-2P^{-62}$ where $R_i>0$.
Both $J$ and $\|V\|$ are bounded and
$\|DV\|_{\HS}\lesssim1/s$ by \eqref{ey:count}.

For any fixed $c_0>0$, except with probability $O(x^{-100})$
under \eqref{ey:translated}, at these points there is no symmetric
matrix $M$ satisfying
\begin{equation}\label{ey:gain}
    0\preceq M\preceq DV,\qquad
       \tr M-G\cdot V\ge c_0(J+P^4\|M\|_{\HS}).
\end{equation}
We may test all origins and steps at once. Indeed for $t>0$
the map $G\mapsto G'=G+tV(G)$ is injective by monotonicity.
On \eqref{ey:gain} the log ratio of Gaussian volume at image to
source, including the Jacobian, is at least
\[
 t c_0(J+P^4\|M\|_{\HS})
                    -\tfrac12 t^2(\|M\|_{\HS}^2+\|V\|^2).
\]
Use $\det(\mathrm{Id}+tDV)\ge\det(\mathrm{Id}+tM)$
and $\log(1+z)\ge z-z^2/2$ for $z\ge0$. Change variables on
the finitely many open regions with fixed ramp pieces.

If $\|V\|\le P^{-1}J$ or $\|V\|\le P^2\|M\|_{\HS}$ take a dyadic
$t$ between one half and one times
\[
             \frac{c_0(J+P^4\|M\|_{\HS})}
                  {\|M\|_{\HS}^2+\|V\|^2+x^{-10}} .
\]
The log gain is at least $cP^2$ since $x^{-10}=o(P^{-2}\kappa^2)$.
Otherwise take $2C'P\le t\|V\|\le4C'P$ dyadically for a large
fixed $C'$. The log loss is at most $C''P^2$ and
\[
 K^{-1}\sum_{i\in\cI}(b_i\cdot G'/x-1)R_i
                       =-\Xi+t\|V\|^2\ge J .
\]
Every such image violates \eqref{ey:tail} because $R_i\in[0,2]$
and $J\gtrsim\kappa$. Its probability is at most $e^{-D/2}$.
In both cases the values of $t$ lie between fixed powers of $x$
and their reciprocals by the preceding bounds on $J,V,DV$.
Thus summing $e^{-cP^2}+e^{-D/2+C''P^2}$ over dyadic choices and
the finite grids proves the assertion since $\log x\le2P^{1/5}$.
The selected matrix does not enter the map, so no union over
matrices is needed.

\paragraph{Selecting the derivative terms.}
At a nonexceptional step form $M$ from $DV$ by multiplying each
strip term by a number in $[0,1]$. Use one for never removed rows,
and on a removed row use the largest $r_{ji}$ over its groups,
including the stage of removal. By $R_i'\le C/v$ the contribution
of never removed rows is bounded in positive semidefinite order
by $C\mathsf A_{50}$ and that of the others by $C\sum_j M_j^0$.
Thus \eqref{ey:occ2} and \eqref{ey:A} give
\begin{equation}\label{ey:HS}
 \|M\|_{\HS}\le C\left(P^{1032}L_*+P^{-500}R_p(v)+x^{-4}\right),
\end{equation}
using $x^{-5}/s\lesssim x^{-4}$. We have
\begin{align}
 \tr M-G\cdot V
 &\ge \frac{n(v)}{Kc_v}
    -\frac1K\sum_{i\in\cI:z_i'>0}\frac{1-e^{-a_i w_i}}{c_v}
    +\frac1K\sum_{i\in\cI}(a_i-b_i\cdot G/x)R_i \notag\\
 &\quad +cP^{1125}L_*+
               cP^{-200}R_p(v)\ind_{\{R_p(v)>\kappa\}} .
                                                     \label{ey:trace}
\end{align}
Indeed apply \eqref{ey:green} with every derivative. At an unsaved
row the full derivative remains. At a saved row its count is excluded
from $n(v)$, leaving beyond the first line, in units of $1/K$,
\[
       (1/c_v-R_i')+(\text{retained fraction})R_i'.
\]
Here $1/c_v-R_i'=(1-e^{-a_i(w_i-z_i')})/c_v\ge0$.
When $R_p(v)>\kappa$ this is at least $c s/v\ge c P^{-200}$ on
at least half the removed strip rows. For the second term take
the stage attaining $L_*$ in \eqref{ey:occ} if $L_*>0$.
Its counted rows are saved and have retained fractions at least
$r_{ji}$. Use $R_i'\ge c/v$ on the strip. This proves \eqref{ey:trace}.

Since $a_i w_i/v\le1-.48\Delta_i$ and $v=o(1)$, the subtracted
sum including $1/K$ is at most $k/K-.3 J+O(x^{-2})$ by
\eqref{ey:origin} and the derivative of $1-e^{-z}$ on $[0,v]$.
The third term is bounded below by $-O(x^{-90})$.
Indeed on its support at $z_i\le100\log x$ we have
$a_i-b_i\cdot G/x\ge\Delta_i/3$ since $(\log x)/x^2=o(\kappa)$.
For the remaining rows use \eqref{ey:count} and \eqref{ey:tail}.

If \eqref{ey:strip} fails, the first term in \eqref{ey:trace}
is at least $k/K-(k/K)\kappa v/(50c_v)$.
Since $v/c_v\to1$, $J\ge(2-o(1))\kappa k/K$ and $x^{-2}=o(\kappa)$,
the first line gains at least $c J$. Combined with the other gains
and \eqref{ey:HS}, this implies \eqref{ey:gain} with a fixed positive
$c_0$, absorbing $P^{-496}R_p(v)$ into $o(J)$ if $R_p(v)\le\kappa$.
This is impossible off the volume exceptions, proving \eqref{ey:strip}.

\subsection{Counting translated observations}

In the fixed cell condition on the observations through stage $50$.
Thus $h$ is fixed and
$G=\widehat G_{50}+\sigma_{50}Z/x$ with $Z$ an independent standard
Gaussian. From every retained point obeying \eqref{ey:strip} at
nonexceptional steps consider the translations
\begin{equation}\label{ey:translate}
       Z\longmapsto Z+j's h/\sigma_{50},\qquad 1\le j'\le N.
\end{equation}
Require also $|Z\cdot h|\le P\|h\|$, with conditional error at
most $2e^{-P^2/2}$ before any source restrictions. The density at
the image divided by that at the source is $1+o(1)$ uniformly,
since $NsH_*/\sigma_{50}\le2P^{-25}$. The change in $W$ is
$j's h/x$. In the new coordinates each image satisfies
\begin{equation}\label{ey:enlarge}
               |a\cdot G|\le2P^{-62}/x,\qquad g\in\cH_* ,
\end{equation}
by $NsH_*\le P^{-85}$, \eqref{ey:grid} and the Lipschitz bound
on $B_a$.

Suppose two different steps have the same image. Write $W$ for
the source of the larger step, $y={\widehat x}(W)$ and
$\widetilde W=W+v h/x$ for the other source, with $v>0$ the
difference of step sizes. Suppose $v$ is nonexceptional for $W$.
An original passer failing at $y+v/x$ at $\widetilde W$ must have
$|z_i|\le.5$ by \eqref{ey:grid} and $v\|h\|\le P^{-85}$.
Discard the omissions in \eqref{ey:omit}, \eqref{ey:inclusions}
and the rows with deficits in \eqref{ey:seek} exceeding
$\kappa/4000$. Together they cost at most
\[
 CKx^{-3}+Kx^{-100}+4000 K s\kappa P^{-10}=o(kv\kappa).
\]
Every other lost passer satisfies
\[
 0< z_i'< v(1-b_i\cdot h)+2x^{-2}\le w_i-2v d_i
\]
by \eqref{ey:origin}, \eqref{ey:seek} and $x^{-2}=o(s\kappa)$.
This rules out removed rows, which have $d_i=3$. It also rules
out \eqref{ey:save} for members of every group, since
$d_i\ge\beta_{ji}$ on never removed rows. Thus each such loss
is counted in $n(v)$ and \eqref{ey:strip} gives
\[
     N_{\widetilde W}(y+v/x)\ge k(e^{-v}+.015v\kappa).
\]

Now use the bracket \eqref{ey:bracket} of $\widetilde W$.
By affinity every passer in this last count passes at one of
its endpoints at the respective parameters
\[
 z_+=y+(v-200\vartheta\log x)/x,\qquad
 z_-=y+(v+150\log x)/x ,
\]
since their weighted average with weights $1,\vartheta$ is below
$y+v/x$. Both are positive and strictly below the respective
selections by \eqref{ey:grid} and \eqref{ey:bracket}. By
\eqref{main:rank} and the hazard bounds the count is at most
\[
            K(z_+)+K(z_-)\le k(e^{-v}+o(v\kappa)).
\]
Indeed $v/x^2=o(v\kappa)$,
$\vartheta\log x=O(\kappa P^{-2100}\log x)=o(s\kappa)$ and
$K(z_-)/k\le x^{-145}=o(s\kappa)$.
This contradiction shows that the difference must be exceptional
for the source of the larger step.

At a common image take the largest step giving that image.
Its source is unique for that step, and every other step gives
a distinct exceptional difference for this same source.
The multiplicity is $O(1+\log x)$, also if $h=0$.
Integrating \eqref{ey:translate} and removing the conditioning
bounds the source probability by $C(1+\log x)/N$ times the
probability of \eqref{ey:enlarge}. In the unconditioned translated
law the scalar and residual coordinates in \eqref{ey:enlarge}
are independent.

For clarity, the local list exclusions under \eqref{ey:translated},
the Gaussian tails, list sizes, tuple bounds, conditional occupancies,
volume and final density exceptions cost $O(x^{-100})$ together.
The residual exception \eqref{ey:localerr} can be intersected with
the independent original scalar restriction \eqref{ey:grid}.
The reverse bound \eqref{ey:reverse} has failure probability
$O(P^{-180})$ conditional on $G$ at the actual height.
Its cost can thus be multiplied by the probability of the original
scalar and residual restrictions without conditioning on any other
event involving the extra noises. Consequently after the original
exclusions the translated probability of a bracketed mark in this
cell is at most
\begin{equation}\label{ey:total}
         C P^{-175}\frac{P^{-62}}x\,\gamma_\perp(\cH_*)+C x^{-95}.
\end{equation}
The extra observations integrate out since the event bounded here
is an event of $W$.

Finally the weight per unit prior times the ratio of scalar densities
is $\phi(t)/(Q(y)\phi(t-t_0))\le Cx$ by $t\ge y$ and \eqref{ey:grid}.
Multiply \eqref{ey:total} by $Cx$ and sum. At fixed $t_0$ there
are $O(P^{62}(1+\log D))$ possible $x$ by \eqref{ey:over}.
For fixed $a,g$ at most $C(1+D P^{62}/r)$ values of $t_0$ in this
dyad can satisfy $\cH_*$, since $B_a$ increases at rate at least
$dr/2$ and the mesh has spacing comparable to $P^{-62}/d$.
This same function works for every $x$ in the dyad. Hence the
first term after integration costs at most
$C P^{-175}(1+\log D)(1+D P^{62}/r)$ per dyad. The absolute errors
sum to $o(1)$ even using all $O(d^4 P^{124})$ grid pairs per dyad.
There are $O(P^{1/5})$ dyads and $r=P^{-5}$. Including the original
exclusions and the unbracketed bound proves \eqref{ey:mark}.
Together with \eqref{ey:diff} and the $O(q(1+\eps D))$ tail cost,
letting $\eps$ decrease to zero proves Proposition~\ref{ey:main}.
\hfill$\square$
\endgroup

\section{Clusters of true labels at exponential thresholds}\label{sg:sec}

Use the signed model and notation of Section~\ref{main:result}.
Index the signed true rows by $a$, retaining multiplicities.
The same proof allows a fixed nonempty subset with its own
uniform prior and corresponding $M_y,M_*,H$. Set
$\mathcal C=\{M_*\le e^{2D},\ H(W)\le2D\}$ and
\begin{equation}\label{sg:power}
 \begin{gathered}
 \epsilon=10^{-12},\quad P=D^\epsilon,\quad r_*=P^{-5},\qquad
 c_*=1/500000,\quad C_*=10^{16},\\
 \mathcal Y=[\exp(D^{c_*}),\exp(C_*D)] .
 \end{gathered}
\end{equation}
At $y>0$ mark a true label $a$ when
\begin{equation}\label{sg:mark}
               X_a\ge y,\qquad M_y\{U:U\cdot a\ge r_*\}\ge r_* .
\end{equation}
A label may count itself. Write $J(y)$ for this set of marked labels.

\begin{thm}\label{sg:main}
Uniformly in the number of tests, their means and correlations,
\begin{equation}\label{sg:claim}
             \E[\ind_{\mathcal C,\,{\widehat x}\in\mathcal Y}M_{\widehat x}(J({\widehat x}))]
                                                   \lesssim D/P .
\end{equation}
\end{thm}

A true rejection requires $X_a\ge {\widehat x}$. Thus on the indicated
event the expected contribution to the false discovery proportion
from marked labels is $O(qD/P)$, since there are at most
$c_{\rm t}m$ true signed rows.

We prove Theorem~\ref{sg:main} in the rest of this section.
Integrate along a marked direction $a$ using $W=G+t a$.
The mark bounds the relevant length in $t$. We gain a further
factor by constructing disjoint translates of the selected
points within a comparable length. Each translation changes
both $t$ and $G$, using a common motion for many nearby
values of $t$ and ${\widehat x}$. We choose this motion from noisy
observations of $G$. An obstruction to its existence produces
two positive combinations of rows with nearly opposite slopes.
We cover their directions twice, first in the original space
and then after conditioning on the mark.

A collision of translates would force a large increase in the
selected threshold. This would require many original passers to
fall into a short interval. To exclude such counts we use two
changes of Gaussian volume, one to reduce the number of lower
endpoints considered and one to obtain a saving at the coarser
resolution. The second map is compared with an auxiliary map
independent of the marked label to preserve the bound on the
length in $t$.

All powers of $P$ below have fixed exponents, and any fixed
power of $D$ is negligible compared with any fixed positive
power of a height in $\mathcal Y$. Matrix subscripts
$\mathrm{op},\HS,\mathrm{nuc}$ denote the operator,
Hilbert--Schmidt and nuclear norms. Derivative matrices have
outputs in the rows. We use $c,C$ for positive absolute
constants, allowing dependence on the two fixed endpoints
$c_*,C_*$. All sets and integrals may use completed
finite-dimensional probability spaces.

\subsection{Coordinates and localization}\label{sg:local}

We use the exact count and earlier exclusion in \eqref{main:rank}.
We use the normal hazard bounds $x\le\phi(x)/Q(x)\le x+1/x$
for $x>0$ from \eqref{bg:mills}. Lemma~\ref{bg:weak}, using both signs
to majorize the empirical count if necessary, gives
\begin{equation}\label{sg:weak}
  \Prob(M_*>v)\lesssim1/v,\qquad
  \Prob(H>\log v)\le2/v\qquad(v>1).
\end{equation}
In particular $\E[\ind_{\mathcal C} M_*]\lesssim D$. In computing
\eqref{sg:claim} drop the marked labels with
$X_a^2-{\widehat x}^2>10\log D$. At any finite ${\widehat x}$ their weight is at
most $D^{-5}M_*$, by the hazard bound.

\subsubsection{A bounded number of ranges per label}
Use dyadic ranges $d\le X_a<2d$. On the remaining
observations $y={\widehat x}$ satisfies
\begin{equation}\label{sg:eq:dyad}
   d/2\le y<2d,\qquad 0\le X_a-y\le 10(\log D)/d .
\end{equation}
In particular there are $O(D)$ possible $d$ over the
whole experiment. Put $\mathcal K=\{H\le D^2\}$ and choose $m_a>0$
so $\gamma(\mathcal K-m_a a)=1/2$. This is possible since $H$ is
convex and even, $\gamma(\mathcal K)$ is close to one, and the
single atom $a$ bounds the projection of $\mathcal K$ along $a$.
Also $m_a>1$ for large $D$ by Cauchy--Schwarz under
translation of the Gaussian measure through length one.

Except for total cost $o(1)$ on the left of
\eqref{sg:claim}, we can impose
\begin{equation}\label{sg:eq:median}
                       m_a/4< y<3m_a .
\end{equation}
With $\Phi$ the standard normal distribution function,
the quantile $\Phi^{-1}(\gamma(\mathcal K-t a))$ is concave in
$t$ by Lemma~\ref{bg:ehrhard}. Its value
at zero is at least $cD$ by \eqref{sg:weak}. Its values
at $m_a/2,\,2m_a$ are therefore at least $cD/2$ and at
most $-cD$, respectively. On writing $W=g+X_a a$ with
$g\perp a$, we may assume
\[
 g,\,g+(m_a/2)a\in\mathcal K,\qquad g+2m_a a\notin\mathcal K ,
\]
outside residual probability $O(e^{-c'D^2})$. For the
first two inclusions add a standard scalar multiple of
$a$ in each of $[-1,0]$ and $[0,1]$ and use convexity
between the endpoints. For the last, if $g\in\mathcal K$ and
$g+2m_a a\in\mathcal K$, the inclusion persists on adding
a scalar in $[-1,0]$ to the second point. These exceptional
probabilities suffice since $\phi(X_a)/Q(y)\le C d$
by \eqref{sg:eq:dyad}, and the scalar interval has length $d$.

Now $y\ge3m_a$ would force $g+2m_a a\in\mathcal K$ by the
segment to $W$. In the other direction the partners
in \eqref{sg:mark} contribute at least $c r_*/y$ to
$\mathcal F_y(W)$ by Mills' bounds. On moving forward from $W$
by $3D^2/(yr_*)$ along $a$, this contribution increases
by a factor at least $e^{3D^2}$. Thus the ray exits
$\mathcal K$ within $o(y)$ and $y\le m_a/4$ is impossible by
\eqref{sg:eq:dyad}. This proves \eqref{sg:eq:median}. Henceforth
each $a$ uses only a bounded number of dyads, even before
sampling, by keeping only those compatible with
\eqref{sg:eq:dyad} and \eqref{sg:eq:median}.

\subsubsection{Integrating the marked coordinate}
We use the full standard Gaussian vector $G=g+e a$, where
$g$ has standard Gaussian law $\gamma_\perp$ on $a^\perp$ and
$e$ is an independent standard scalar. Make the substitution
\begin{equation}\label{sg:eq:coord}
        W=G+t a,\qquad e=a\cdot G,\quad |e|\le1/(1000d).
\end{equation}
Integral bounds for marks may use
\begin{equation}\label{sg:eq:price}
      C\sum_a\pi_a\sum_{d}
      d^2\int_{d/2}^{3d}\int \ind_{\{\text{tested point}\}}
                                  \,\gamma(\dd G)\dd t .
\end{equation}
Here the tested points obey all retained mark conditions
including \eqref{sg:eq:coord}. Indeed insert $e$ conditioned
on the indicated interval, with density ratio $O(d)$,
use $\phi(X_a)/Q(y)\le Cd$ and change $X_a$ to $t=X_a-e$.
Additional independent random variables may be integrated
as well. We refer to contributions measured in
\eqref{sg:eq:price} as costs. Before making this substitution
an event in the original sample may instead be charged
using the ceiling $M_*\le e^{2D}$ on $\mathcal C$.

Set
\begin{equation}\label{sg:eq:bign}
                    \mathfrak b=10^4(1+C_*).
\end{equation}
An absolute error will mean a probability bound
$O(e^{-\mathfrak b D})$ in the original law, or in the law
of $G$ at fixed $a,d,t$, possibly including independent
noises. Such errors cost $o(1)$ even with the full lengths
in \eqref{sg:eq:price}. We allow sums over the grids detailed
below. Indeed $d\le 2e^{C_*D}$, and in each use the number
of tests for such an error is at most
$\exp(100(1+C_*)D)$, or a larger family will have its
own estimate. We also use prior exclusions at fixed
$d,G$ of mass $\le e^{-\mathfrak b D}$, with the same convention.
Exceptional events in the original law will be used on
the same $W$ before \eqref{sg:eq:price}, or first discarded
by the original ceiling.

Divide the $t$ interval into deterministic blocks of length
$P^{60}/d$, allowing the last one to be shorter. Denote
the left endpoint by $t_0$. Use cells $p=(t_p,x_p)$
on grids of spacing $P^{-62}/(10d)$ for the block and the
possible $y$ within $20(\log D)/d$ of $t_p$. Keep $t_p$
inside the block, starting at its left endpoint, and allow
the height grid one extra step at each end. For a tested point
fix one \emph{actual cell} with
\begin{equation}\label{sg:eq:cell}
       |t-t_p|+|y-x_p|\le P^{-62}/d .
\end{equation}
We can omit cells with $K(x_p)<1/2$. Indeed $K(x_p)/R=
1+O(P^{-62})$ in the actual cell. There are at most
$P^{190}$ cells per block, since $\log D=o(P)$. In a cell put
\[
  x=x_p,\quad K=K_p=K(x_p),\qquad
    \kappa=\kappa_p=D/(100x^2),\quad \kappa_{\!d}=D/(100d^2).
\]
Thus $d/3\le x\le3d$ and $\kappa\asymp\kappa_{\!d}$. The same
notation without a subscript always refers to the cell
under consideration.

\subsubsection{Relative probability estimates}
We will make one deterministic restriction $\mathcal U_d$ on
the true labels in each dyad, specified in
Subsection~\ref{sg:sec:lists}. We will be able to require
$a\in\mathcal U_d$ and
\begin{equation}\label{sg:eq:partners}
 M_y\{U\in\mathcal U_d:U\cdot a\ge r_*,\ X_U\le3d\}\ge r_*/2.
\end{equation}
We first explain the estimates available for any
such restriction. Define
\begin{equation}\label{sg:eq:B}
 B_a(g,t)=\log\sup_{d/3\le s\le3d}
       \sum_{\substack{U\in\mathcal U_d\\ U\cdot a\ge r_*}}
       \pi_U\exp\{s U\cdot(g+t a)-s^2/2\}.
\end{equation}
Ignore $a,d$ with empty sum. As a function of $t$ this
increases at rate at least $d r_*/3$, and as a function
of $g+t a$ it is $3d$-Lipschitz. At a tested point
\begin{equation}\label{sg:eq:soft}
  |B_a(g,t_0)|\lesssim D,\qquad
  \chi(g)=\exp(-|B_a(g,t_0)|/D)\gtrsim1 .
\end{equation}
For the upper bound use $H(W)\le2D$ and for the lower
bound take $s=y$ and use \eqref{sg:eq:partners} and
$Q(y)e^{y^2/2}\gtrsim 1/y$. The change in the logarithm
from $t+e$ to $t_0$ is $O(P^{60})$.

For a block use also $\chi_0(G)=\chi(g)e^{-d|e|}$,
with
\begin{equation}\label{sg:eq:softmass}
  p_\chi=\int\chi\dd\gamma_\perp,\qquad
  p_0=\int\chi_0\dd\gamma\asymp p_\chi/d .
\end{equation}
At fixed $g$ the sum of $\chi(g)$ over the blocks is
$O(1+D/(P^{60}r_*))$, by a geometric series on either
side of zero in \eqref{sg:eq:B}. Thus a failure of mass at
most $\eta p_0$ under $\chi_0\gamma$ at each $t$ costs
\begin{equation}\label{sg:eq:relcost}
                 O(\eta(P^{60}+D/r_*))
\end{equation}
in \eqref{sg:eq:price}. The same applies to mass at most
$\eta p_\chi$ under $\chi\gamma_\perp$ for each $t,e$ in
\eqref{sg:eq:coord}. We call these relative errors.
Usually $\eta\le P^{-500}$ per cell suffices. If
$p_\chi<e^{-\mathfrak b D}$ the block itself can be omitted
at absolute error cost by \eqref{sg:eq:soft}.
The bound on the sum over blocks also shows that at fixed
$a,d,g$, the total length of $t$ with \eqref{sg:eq:soft}
is $O((P^{60}+D/r_*)/d)$.

We will often condition on a noisy observation of $G$
for which the posterior law is Gaussian with covariance
bounded by $C d^{-2}I$. If a conditional event has
probability at most $\eta$, its conditional integral with
weight $\chi_0(G)$ is bounded by $C\sqrt\eta$ times the
conditional integral of $\chi_0(G)$. Indeed
$\log\chi_0$ is $O(d)$-Lipschitz, so Gaussian concentration
in exponential moment form (Lemma~\ref{bg:concentration}) and
Jensen bound the ratio of conditional $L^2$ to $L^1$ norms
by a constant. Then apply Cauchy--Schwarz. Conditional
estimates made instead with $G$ fixed do not need this loss.
In these estimates no event depending on unrevealed
Gaussian coordinates is included in the conditioning.

\subsection{Comparison with a later selection}\label{sg:sec:velocity}

For later use we control the negative effect of increasing
$t$ on a row that is near or above a threshold. The control
is uniform over weight vectors chosen at the observed
point. It allows a common correction of small norm.

\subsubsection{A deterministic covariance bound}
Let $A_d$ be the set of true labels $a$ such that
\[
 \Prob_G\{\text{there exists }s\in[d/3,4d]
                \text{ with }H(G+s a)\le 3D\}\ge e^{-\mathfrak b D}.
\]
At absolute error cost require $a\in A_d$, by using
$s=t$ in \eqref{sg:eq:coord}. For a set $E\subseteq A_d$
of prior mass at least $e^{-\mathfrak b D}$ write $\pi_E$
for its normalized restriction.

\begin{lem}\label{sg:le:prior}
For every such $E$ and for any positive semidefinite $M$,
\begin{align}
    \left\|\E_{\pi_E}a a^\top\right\|_{\HS}
                                   &\le C D/d^2, \label{sg:eq:prior}\\
    \pi\{a\in A_d:a^\top M a>C(D/d^2)\|M\|_{\HS}\}
                                   &<e^{-\mathfrak b D} .\label{sg:eq:priorbad}
\end{align}
\end{lem}
\begin{proof}
Sample $a$ according to $\pi_E$. Given $a$ sample a
standard Gaussian $G$ conditioned on the event in the
definition of $A_d$ and on $H(G)\le C_1D$, with $C_1$
large enough that the intersection has probability at
least $e^{-\mathfrak b D}/2$. Convexity gives $H(W')\le C_1D$
for $W'=G+(d/3)a$. Relative to $\gamma$, the density of
$G$ is bounded by $2e^{\mathfrak b D}$ and that of $W'$ by
\[
           2e^{2\mathfrak b D}\mathcal F_{d/3}(W')
                 \ind_{\{H(W')\le C_1D\}}\le e^{CD}.
\]
Thus both uncentered second moments differ from $I$
in Hilbert--Schmidt norm by $O(D)$. To see this, for
any symmetric $N$ of Hilbert--Schmidt norm one, the
Gaussian exponential moments at $\pm1/4$ of
$G^\top N G-\tr N$ are bounded by an absolute constant
under the original Gaussian law, by diagonalization.
Use the density bound and Jensen. A linear test similarly
gives $\|\E[G\mid a]\|\lesssim\sqrt D$.

Put $C_E=\E_{\pi_E}a a^\top$, $Z=\|C_E\|_{\HS}$, and
test the difference of the two moments against $N=C_E/Z$.
Cauchy--Schwarz gives
\[
   d^2Z/9\le C D+C d\sqrt{D\tr(N^2 C_E)}
                         \le C D+C d\sqrt{D Z}.
\]
This proves \eqref{sg:eq:prior}. Applying it to the bad
set in \eqref{sg:eq:priorbad} proves the second assertion.
\end{proof}

In \eqref{sg:eq:priorbad} one may fix $G$ first and specify
$M=M(G)$ before integrating in $a$. We will use this
with one matrix per deterministic cell.

\subsubsection{A common change in the row slopes}
Put $L_0=D^{3/5}$ and let $y_+$ be the largest nominal
height $x_p$ in a block plus $5/d$. At $G$ consider
the set $E\subseteq A_d$ of all labels $a'$ for which
there is a $t'=t'(a')\in[d/3,4d]$ with
\begin{equation}\label{sg:eq:later}
                 {\widehat x}(G+t'a')>y_++2L_0/d .
\end{equation}
It is enough to use a countable dense set of $t'$,
since this condition is a finite intersection of strict
rank failures. We choose a witness measurably on $E$.

If the marked $a$ is outside $E$, consider all $t$ with
a tested point for this same $G,a,d$, over all the blocks.
Each selection is finite and every such later ${\widehat x}$ is at
most $y_++2L_0/d$, using the block of the current point.
As $P^{60}+\log D=o(L_0)$, \eqref{sg:eq:dyad} and
\eqref{sg:eq:coord} place the current $t$ within $C L_0/d$
of the supremum of these $t$ values. The total cost of
all these points is $O(L_0)$ by \eqref{sg:eq:price}, since
the scalar $e$ has probability $O(1/d)$ in its interval
and each $a$ is used on boundedly many dyads. For $a\in E$
we can omit the case $\pi(E)<e^{-\mathfrak b D}$ by integrating
in $a$ at fixed $G$. We now assume $E$ has at least this
mass and put
\[
          w=\frac1{t_0}\E_{\pi_E}t'(a')a',\qquad
                        \|w\|\lesssim\sqrt D/d ,
\]
using Cauchy--Schwarz and Lemma~\ref{sg:le:prior}.

\begin{lem}\label{sg:le:velocity}
Outside a prior exclusion of mass at most $e^{-\mathfrak b D}$
per cell, the following holds at fixed $G$ for $a\in A_d$.
For all $t$ in the block, and all rows with
$f_i(G+t a)\ge x_p-L_0/d$, one has
\begin{equation}\label{sg:eq:velocity}
        b_i\cdot(a-w)\ge-C L_0/d^2-\epsilon_{pi}.
\end{equation}
The $\epsilon_{pi}$ are nonnegative. For all weights $l_i$
on these rows with $0\le l_i\le h/K_p$, $h\ge1$, write
$Z_l=\|\sum_i l_i b_i b_i^\top\|_{\HS}$. Then
\begin{equation}\label{sg:eq:ve}
       \sum_i l_i\epsilon_{pi}
              \le C e^{-cL_0}\sqrt{h Z_l D/d^2}.
\end{equation}
\end{lem}
\begin{proof}
Fix a cell. Let $q_i$ be the probability under $\pi_E$
of row $i$ passing at $x_p+L_0/d$ in \eqref{sg:eq:later},
that is, at $G+t'(a')a'$. By \eqref{main:rank} and the
normal hazard bound,
\[
                         \sum_i q_i\le e^{-c L_0}K_p.
\]
On failure of that row at the later point, comparison
of the two scores gives
\[
          (t'(a')/t_0)b_i\cdot a'-b_i\cdot a\le C L_0/d^2 ,
\]
using $|t-t_0|\le P^{60}/d$. Thus we may take
\[
  \epsilon_{pi}=q_i |b_i\cdot a|+
            C\sqrt{q_i\, b_i^\top C_E b_i}.
\]
The second term gives \eqref{sg:eq:ve} by Cauchy--Schwarz
with \eqref{sg:eq:prior}.

For the first term keep the rows with $q_i>0$. If
nonempty, maximize $\sum_i q_i\log m_i$ over $m_i\ge0$
with $\|M\|_{\HS}\le1$, where $M=\sum_i m_i b_i b_i^\top$.
There is a positive maximizer since $m_i\le1$ on this
compact set and positive feasible points exist. The matrix is fixed at $G$ before the choice of
$a$. The possible vectors $(q_i)$ form a finite set,
since they are sums of masses from a finite prior
restricted to a subset. The maximizer for each vector
can thus be fixed in advance. For
$Z_l>0$ the first-order inequality towards
$(l_i/Z_l)_i$, feasible by positive semidefinite order,
gives $\sum_i q_i l_i/m_i\le Z_l\sum_i q_i$. Hence
\[
 \sum_i l_i q_i |b_i\cdot a|
 \le \left(\frac h{K_p}\sum_i q_i l_i/m_i\right)^{1/2}
                          (a^\top M a)^{1/2}.
\]
Apply \eqref{sg:eq:priorbad}. The case $Z_l=0$ has all
weights zero. This proves both claims, reducing $c$
in the error exponent if needed.
\end{proof}

The vector $w$ may depend on $G$. We use it in a proof
of feasibility, so it need not be available when choosing
the common translation.

\subsection{Row bounds and excesses above the threshold}\label{sg:sec:rows}

At a nominal height $x$ write
\[
    z_i(W)=x(f_i(W)-x),\qquad
    A=P^{10^7},\qquad
    \mathcal I_p=\{i:-10x\le\mu_i\le x+x A^{-4}\}.
\]
In particular $A^3=o(D)$. Here and below a statement for
the actual cell uses \eqref{sg:eq:cell} but has no restriction
on which cell is selected. Write $z_i=z_i(W)$ in that
cell, and put $k=R$. We have
\begin{align}
 \#\{\text{all rows}\}
       &\le C K x e^{x^2/2-D},\label{sg:eq:card}\\
 \#\{i:z_i\ge-u\}
       &\le C K e^{u}\qquad(1\le u\le x^2/3).
                                             \label{sg:eq:envelope}
\end{align}
The first follows from $c_{\rm t}m=qK/Q(x)$. In the second,
each row passes at $x-(u+4)/x<y$.
Use \eqref{main:rank} there and the hazard bounds.

We record two consequences for centered projections.
If $Z$ is standard Gaussian on any subspace, the
variables $b_i\cdot Z$ have variance at most one. At
absolute error cost in its law, simultaneously for the
nominal heights, we have
\begin{align}
 \frac1K\sum_i (|b_i\cdot Z|/x-3)_+ &\le x^{-200},
                                                      \label{sg:eq:hightail}\\
 \frac1K\sum_i (b_i\cdot Z/x-1-C_1\kappa)_+
                         &\le\kappa .                 \label{sg:eq:tail}
\end{align}
Here $C_1$ may be chosen sufficiently large. Indeed for
$a\ge0$ the expectation of the second sum divided by $K$
with $a/x^2$ in place of $C_1\kappa$ is at most
$C e^{-D-a}/x^2$, by integrating the normal upper tail
and using \eqref{sg:eq:card}. This and the same tail at
$3x$ give the claims. In particular the sum of any
$O(K)$ terms of $(b_i\cdot Z/x-1)_+$ is $O(K\kappa)$.

At the residual $g$ of \eqref{sg:eq:coord} we need
a more precise bound with a smaller failure exponent.
For each $a$, except on an event of residual probability
$O(e^{-D/4})$, simultaneously for all heights in use,
\begin{equation}\label{sg:eq:drift}
 \frac1K\sum_i(b_i\cdot G/x-1+4\kappa)_+
                               \le C e^{-D/2}/x^2
              \qquad (|e|\le 1/(1000d)).
\end{equation}
In fact \eqref{sg:weak} for the empirical counts of the
centered projections on $a^\perp$ bounds their count
above $s>0$ by $2m e^{D/4}Q(s)$. Standardizing the nonzero
projections can only increase this count. Integrate
with $s=x-D/(4x)+v/x$, $v\ge0$. The ratio
$Q(s)/Q(x)$ is at most $C e^{D/4-v/2}$, and the extra
scalar changes the threshold by $O(1/d)$. This proves
\eqref{sg:eq:drift}. The exceptional event costs $o(1)$
in \eqref{sg:eq:price} by the length bound after
\eqref{sg:eq:relcost}, used at each fixed $g$.
This is the only place where we use this weaker error
exponent on the residual space.

\subsubsection{A deterministic list at each height}
In the original sample $W$, outside absolute errors,
on the actual cell
\begin{align}
 \#\{i\notin\mathcal I_p:|z_i|\le 2\}&\le K x^{-100},
                                                    \label{sg:eq:omit}\\
 \frac1K\sum_{i\in\mathcal I_p:\, z_i>4 x^2 A^{-4}}
                  (1+ z_i/x^2)&\le C x^{-100}.
                                                    \label{sg:eq:large}
\end{align}
For \eqref{sg:eq:omit}, the lower limit on the means follows
from \eqref{sg:eq:hightail}. Among the rows above the upper
limit, membership in $|z_i|\le2$ requires
$b_i\cdot W\le-x A^{-4}/2$. If this deterministic list
has at most $C_2 K$ rows, its Gaussian tail and Markov
suffice. For a longer list the bound
\eqref{sg:eq:envelope} at $u=1$ would require at least
half the list to have this small projection, taking
$C_2$ sufficiently large. The same estimate applies.

Here are details for \eqref{sg:eq:large}. Up to the tail
in \eqref{sg:eq:hightail} it is enough to show that at
most $K x^{-150}$ rows in $\mathcal I_p$ have $f_i(W)\ge
x+3xA^{-4}$. Suppose there are more. Divide
$[x+2xA^{-4},x+3xA^{-4}]$ into $\lceil1000\log x\rceil$
equal intervals. At some interval $[l,h]$ the count
in $\mathcal I_p$ above $l$ is at most twice the count above
$h$, by telescoping from the $O(K)$ bound at the left
endpoint. Use dyadic brackets $[n,2n)$ for the latter
count starting at $Kx^{-150}$.
Let $\psi$ rise linearly from zero to one on $[l,h]$,
constant elsewhere. On this set of observations,
\[
 V(W)=\frac1n\sum_{i\in\mathcal I_p}\psi(f_i(W))b_i
\]
has norm at most four, $W\cdot V\ge x A^{-4}$, and
positive semidefinite derivative of trace at most
$4/(h-l)$ almost everywhere. Its Lipschitz constant
restricted to the set is at most $8/(h-l)$ since a
contributing row at either endpoint must lie above $l$
there. The map $W\mapsto W-c(h-l)V(W)$ for an absolute
small $c>0$ is injective there. Its log Gaussian volume
ratio, including its determinant, is at least
\[
 c(h-l)x A^{-4}-8c-8c^2(h-l)^2
                                  \gtrsim x^2 A^{-8}/\log x .
\]
For the determinant use $\log(1-v)\ge-2v$ on
$[0,1/2]$. The change of variables bounds the probability
by the exponential of the negative of this lower bound,
which pays for the intervals and brackets. This proves
\eqref{sg:eq:large}. Here and below we use the area formula for
Lipschitz maps on measurable sets (Lemma~\ref{bg:area}).

Equations \eqref{sg:eq:omit}--\eqref{sg:eq:large} allow
$\mathcal I_p$ to be fixed without the mark. Passers omitted
from the list can still be numerous. We will use their
absence from a sum with negative sign. In the actual
cell define the positive quantity
\begin{equation}\label{sg:eq:L}
          L=\kappa+\frac A{x^2 K}\sum_{i\in\mathcal I_p}(z_i)_+ .
\end{equation}
By \eqref{sg:eq:envelope} and \eqref{sg:eq:large} it is at most
$\kappa+C A^{-3}$. Its second term will permit a uniform
bound on certain positive affine combinations. We will
pay for it in the volume argument by reducing an
otherwise constant function above a thin interval.

\subsection{Noisy observations and the comparison to be made}\label{sg:sec:observations}

Fix $a,d$ and a block. At each of its cells $p$ define
for $i\in\mathcal I_p$
\begin{align}
 m_{pi}&=1-(\mu_i+t_p b_i\cdot a)/x ,
   &\Delta_{pi}&=\min(.9,\max(2\kappa,1-m_{pi})),\label{sg:eq:margin}\\
 z_i^p&=z_i(G+t_p a)=x b_i\cdot G-x^2m_{pi}.
\end{align}
We drop the subscript $p$ on $\Delta_{pi}$ and $m_{pi}$
when working with one cell. Thus $|m_i|\le 20$ for
large $D$ and $1-m_i\le C\Delta_i$. At the actual cell
\begin{equation}\label{sg:eq:raw}
 z_i=z_i^p+O(P^{-62}),\qquad
          b_i\cdot G/x=m_i+ z_i/x^2+O(P^{-62}/x^2).
\end{equation}
Round $y={\widehat x}(W)$ down on a mesh of spacing $x^{-3}$
and subtract one further mesh unit to obtain $\widehat y$.
Use the origin
\begin{equation}\label{sg:eq:origin}
 r=x(\widehat y-x),\qquad x^{-2}\le x(y-\widehat y)
                                      \le2x^{-2}.
\end{equation}
Thus $|r|\le4P^{-62}$. Every passer at $y$ has
$z_i>r$, and a row with $z_i\ge r$
passes at $y-4x^{-3}$. By \eqref{main:rank},
\begin{equation}\label{sg:eq:rounded}
   k\le\#\{i:z_i>r\}\le k(1+C x^{-2}) .
\end{equation}
Here and below joins on deterministic grids for full
Gaussian scores can be ignored on null sets. Write
\begin{equation}\label{sg:eq:J}
       J=L+K^{-1}\sum_{i\in\mathcal I_p:\,z_i>r}\Delta_i.
\end{equation}
The scalar $J$ in \eqref{sg:eq:J} is local to this cell.
We always write the set of marked labels with its
argument $J(y)$.

\subsubsection{Preparing the observations}
Use the following choices throughout the rest of the proof.
\begin{equation}\label{sg:eq:motion}
 \begin{gathered}
 s=P^{-2000},\quad N=\lfloor P^{40}\rfloor,\quad H_*=P^{1800},
      \qquad A_*=P^{2010},\\
 m_*=\lceil100/\epsilon\rceil,\qquad
 B_j=G+\sigma Z_j/d,\quad \sigma=P^{-11},\quad 1\le j\le m_* .
 \end{gathered}
\end{equation}
Here $m_*$ is a fixed integer and the $Z_j$ are independent
standard Gaussians independent of $G$. Use the same
observations $B_j$ for all the cells of the block. When
forming group $j$ use only the conditional mean
$\widehat G_j=\E[G\mid B_j]=B_j/(1+\sigma^2/d^2)$.
Write
\[
 z_{ji}^p=x b_i\cdot\widehat G_j-x^2m_i,\qquad
 \sigma_p=x\sigma/\sqrt{d^2+\sigma^2}\asymp P^{-11}.
\]
Conditionally on $B_j$, the standard deviation of $z_i^p$
is $\sigma_p$. Conversely, given $G$ the error
$z_{ji}^p-z_i^p$ is Gaussian of standard deviation at most
$\sigma_p$ and mean $O(P^{-22})$ if $|b_i\cdot G|\le4x$.
At the end we use the full conditional representation
\begin{equation}\label{sg:eq:post}
 G=\E[G\mid B_1,\ldots,B_{m_*}]+\sigma_f Z/d,
   \qquad \sigma_f=(d^{-2}+m_*\sigma^{-2})^{-1/2}
\end{equation}
where $Z$ is standard Gaussian independent of the
observations. These formulas follow by completing
the square.

\subsubsection{Admitting cells and rows}
Put $\widehat z_i=z_{1i}^p$ in each cell and compute
\begin{equation}\label{sg:eq:gate}
 \begin{aligned}
 S_p&=K^{-1}\sum_{i\in\mathcal I_p}\min(1,e^{2\widehat z_i}),\\
 \widehat L_p&=\kappa+\frac A{x^2K}\sum_{i\in\mathcal I_p}
                                      (\widehat z_i)_+,\\
 \widehat J_p&=\widehat L_p+\frac1K\sum_{i\in\mathcal I_p:\,\widehat z_i\ge1}
                                               \Delta_i .
 \end{aligned}
\end{equation}
Admit the cell when
$S_p\le P^{10},\ \widehat L_p\le1,\ \widehat J_p\le P^{11}$,
and take its list of rows for the translation problem to be
\[
                \mathcal V_p=\{i\in\mathcal I_p:|\widehat z_i|\le\sqrt D\}.
\]

\begin{lem}\label{sg:le:gates}
At fixed $t$ the following assertions hold up to
absolute errors and relative errors $O(P^{-1000})$ per
cell, with one further error of conditional probability
$O(P^{-9})$ given $G$ at an actual point.
For every admitted cell we have
\begin{align}
  &|z_i^p|\le 3\sqrt D\text{ on }\mathcal V_p
              \text{ up to at most }Kx^{-100}\text{ rows},\label{sg:eq:far}\\
  &\left|\widehat L_p-\kappa-\frac A{x^2K}
                  \sum_{i\in\mathcal I_p}(z_i^p)_+\right|
                                           =o(\kappa).\label{sg:eq:area}
\end{align}
The actual cell is admitted, its list contains
$\{i\in\mathcal I_p:|z_i|\le .5\}$ up to at most $Kx^{-100}$
rows, and
\begin{equation}\label{sg:eq:costcompare}
   \widehat L_p\asymp L,\qquad
   L+\frac1K\sum_{i\in\mathcal I_p:\,z_i>2}\Delta_i
                            \lesssim\widehat J_p\lesssim J .
\end{equation}
\end{lem}
\begin{proof}
Given $B_1$ with $S_p\le P^{10}$ the list has size at
most $KP^{10}e^{2\sqrt D}$. The posterior Gaussian tail
for \eqref{sg:eq:far} on each row is $O(e^{-cDP^{22}})$,
so Markov gives the absolute error. The expected sum
of $|(z_i^p)_+-(\widehat z_i)_+|$ is at most $C KP^{10}$
conditionally under the same bound on $S_p$. Indeed
for a Gaussian displacement $\zeta$ use
\[
     |(z+\zeta)_+-z_+|
             \le|\zeta|\ind_{\{z\ge-|\zeta|\}},
\]
whose expectation at $z=\widehat z_i$ is at most
$C\min(1,e^{2\widehat z_i})$ here. Use Markov at
$KP^{3000}$ and the weighted comparison after
\eqref{sg:eq:relcost}. Since $AP^{3000}=o(D)$, this proves
\eqref{sg:eq:area} whenever $S_p\le P^{10}$.

In the actual cell, condition instead on $G$. Discard
$|b_i\cdot G|>4x$ at a cost of at most $Kx^{-200}$ rows
by \eqref{sg:eq:hightail}. The conditional expectation in
$S_p$ per remaining row, before dividing by $K$, is
bounded by $C\min(1,e^{2z_i})$ from the reverse Gaussian
law and \eqref{sg:eq:raw}. These bounds sum to $O(K)$ by
\eqref{sg:eq:envelope} in unit intervals, and \eqref{sg:eq:card}
below $-x^2/3$. Thus the first admission test fails with
conditional probability $O(P^{-10})$. The list inclusion
uses the reverse tail $O(e^{-cDP^{22}})$ and Markov on
the $O(K)$ rows in the specified interval. In
\eqref{sg:eq:area} replacing $z_i^p$ by $z_i$ then costs
$o(\kappa)$ by \eqref{sg:eq:raw} and \eqref{sg:eq:envelope}.
Since $L\le\kappa+C A^{-3}$, the other admission tests
hold as well.

To compare the sums with $\Delta_i$, condition on $B_1$
for the sum in $\widehat J_p$. Each of its terms has
posterior probability $O(e^{-cP^{22}})$ of having
$z_i^p\le .5$. Thus except with this order of probability
at most half the weight fails that test, by Markov.
At the actual cell the other terms all have $z_i>r$.
In the opposite direction condition on $G$ for the
sum on $z_i>2$, omitting $|b_i\cdot G|>4x$ at a cost
$o(\kappa)$ in normalized weight. The same estimate
and Markov apply to failure of $\widehat z_i\ge1$.
The conditional sums in the two applications were
each fixed in advance given the respective variable.
The soft weights cost at most the square root of the
failure probability. This proves \eqref{sg:eq:costcompare}.
\end{proof}

Group the admitted cells by the ratio
$\rho_p=\widehat J_p/\widehat L_p\ge1$. Use classes
\begin{equation}\label{sg:eq:classes}
  [1,2),\quad [n,n^2)\quad (n=2,4,16,256,\ldots).
\end{equation}
Use $n=1$ for the first class. The number of classes is
$O(1+\log D)$ since $\rho_p\le P^{11}/\kappa_p$. In
particular the logarithm of this upper limit is $O(D)$.
The actual ratio is $O(1/\kappa_{\!d})$ by
\eqref{sg:eq:costcompare}, \eqref{sg:eq:rounded} and
\eqref{sg:eq:L}. We only need classes with $n\le C/\kappa_{\!d}$
for a sufficiently large constant. For every cell in
the class,
\begin{equation}\label{sg:eq:classmin}
         \widehat J_p\ge n\kappa_p,\qquad
              \widehat L_p\le\widehat J_p/n .
\end{equation}

\subsubsection{Groups used in the translation}
In each cell, with the cell index suppressed, form
\[
       \mathcal J_j=\{i\in\mathcal I_p:|z_{ji}^p|
                         \le32\sigma_p\sqrt{\log P}\}.
\]
Form every group separately, before applying any
of the admission tests. On group $j$ choose weights
$0\le r_{ji}\le1$ using
\begin{equation}\label{sg:eq:core}
 C_j=K^{-1}\sum_{i\in\mathcal J_j} r_{ji} b_i b_i^\top,
 \qquad L_j=\|C_j\|_{\HS}+x^{-50},
 \qquad \beta_{ji}=P^{1660} b_i^\top C_j b_i/L_j.
\end{equation}
Require $r_{ji}=1$ for $\beta_{ji}\le.05$ and $r_{ji}=0$
for $\beta_{ji}\ge .1$, with linear interpolation between
these values. To see existence, put $\lambda=x^{-50}$ and
minimize over the weight cube
\[
 KP^{1660}\big(\|C_j\|_{\HS}
           -\lambda\log(1+\|C_j\|_{\HS}/\lambda)\big)
 +\sum_{i\in\mathcal J_j}(r_{ji}^2/40-r_{ji}/10).
\]
Its partial derivative is $\beta_{ji}+r_{ji}/20-1/10$,
also at $C_j=0$. The one-coordinate optimality conditions
give precisely the rule. Fix a minimizer in advance for
each possible group. In particular
\begin{equation}\label{sg:eq:beta}
     K^{-1}\sum_{i\in\mathcal J_j}r_{ji}\beta_{ji}
                      =P^{1660}\|C_j\|_{\HS}^2/L_j .
\end{equation}
Call row $i$ protected if $r_{ji}<1$ in any group
containing it. Set $d_{pi}=3$ on these rows and on the
other rows take the largest $\beta_{ji}$ in groups
containing $i$, or zero for the empty maximum. Thus
\begin{equation}\label{sg:eq:d}
      0\le d_{pi}\le3,\qquad
      d_{pi}\le60P^{1660} b_i^\top
                       \left(\sum_j C_j/L_j\right)b_i .
\end{equation}

\subsubsection{Required motion}
We seek one vector $h$, of norm at most $H_*$, for
each class in each block. It may depend on the
observations and $a,d$, but must be the same for
all points with the same observations in this block
and class, without using $t$ or ${\widehat x}$. For nonnegative
allowances $\eta_{pi}$ specified below, define
\begin{align}
  e_{pi}(h)&=\big(2d_{pi}-\Delta_{pi}/100-\eta_{pi}
         -P^{-4000}\widehat J_p-b_i\cdot(h+A_*a)\big)_+,\notag\\
    &\sum_{p\text{ in class}}\frac{1}{K_p\widehat J_p}
                \sum_{i\in\mathcal V_p} e_{pi}(h)
                                  \le P^{-4000} .\label{sg:eq:seek}
\end{align}
All quantities in this test, including the allowances,
will be fixed by the observations. The proof will need
at the actual point only
\begin{equation}\label{sg:eq:allow}
     \frac1K\sum_{i\in\mathcal I_p:\,r-2v\le z_i\le 2}\eta_{pi}
                              \le P^{-4000}\widehat J_p,
          \qquad s/3\le v\le 3Ns .
\end{equation}
The actual translations use $t\mapsto t+j s A_*/d$
and $G\mapsto G+j s h/d$, $1\le j\le N$. Their
step differences in units of $1/x$ have sizes $v$
as in \eqref{sg:eq:allow}. The next subsections justify
\eqref{sg:eq:seek} and \eqref{sg:eq:allow}.

\subsection{Consequences of a failed translation test}\label{sg:sec:spectrum}

Fix an admitted class containing the actual cell.
We first derive necessary conditions for failure of
\eqref{sg:eq:seek} with arbitrary nonnegative allowances.
These conditions use the true $G$ as well as the
observations. All ensuing bounds use the restrictions
already given, including Lemma~\ref{sg:le:gates} on
every admitted cell in the class.

\subsubsection{Weights from separation}
If there is no solution, the affine vectors inside the
positive parts in \eqref{sg:eq:seek}, for $\|h\|\le H_*$,
form a compact convex set disjoint from the closed convex set
$\{u:\sum_{p,i}(u_{pi})_+/(K_p\widehat J_p)\le P^{-4000}\}$.
A strictly separating functional with larger values on the
first set has nonnegative weights $w_{pi}$ since the second
set contains all negative rays. Normalize
$\max_{p,i}w_{pi}K_p\widehat J_p=1$, so its supremum on
the second set is $P^{-4000}$. Minimizing over $h$ gives
\[
 \sum_{p,i} w_{pi}(2d_{pi}-\Delta_{pi}/100-\eta_{pi}
              -P^{-4000}\widehat J_p-A_* b_i\cdot a)
       - H_*\left\|\sum_{p,i} w_{pi} b_i\right\|>P^{-4000}.
\]
All terms here are on the class lists $\mathcal V_p$.
Drop the exceptions of \eqref{sg:eq:far}, at cost at most
$\sum_p (6+A_*+H_*)x_p^{-100}/\widehat J_p=o(P^{-4000})$.
Write $\mathcal R>0$ for the remaining weight and
$l_{pi}=w_{pi}/\mathcal R$. Put
\[
 B=\sum_{p,i} l_{pi}b_i,\qquad
 C_l=\sum_{p,i} l_{pi}b_i b_i^\top,\qquad Z_l=\|C_l\|_{\HS}.
\]
For this subsection write $Z_*=Z_l$. Write $C_{lp}$ for
the contribution of a single cell to $C_l$. Since the
cross terms in $\tr(C_l^2)$ are nonnegative, the cell
count and \eqref{sg:eq:d} give
\[
 \sum_p\|C_{lp}\|_{\HS}\le P^{95} Z_*,
 \qquad \sum_{p,i} l_{pi}d_{pi}\le60m_*P^{1755}Z_*\le P^{1756}Z_* .
\]
The last inequality uses that $m_*$ is fixed.

Apply \eqref{sg:eq:velocity} at $t_p$ using
$|z_i^p|\le 3\sqrt D$. The common $A_* w$ costs at most
$o(H_*)\|B\|$. The deterministic error $C A_* L_0/d^2$
is $o(P^{-4000}\kappa_{\!d})$. For the other error, use
\eqref{sg:eq:ve} with $h=1+1/(\mathcal R\kappa_p)$, so
\[
   A_*\sum_{p,i} l_{pi}\epsilon_{pi}
       \le C P^{2200} e^{-c L_0}
                  \sqrt{Z_*(\kappa_{\!d}+1/\mathcal R)} .
\]
Here $A_*=P^{2010}$ and there are at most $P^{190}$
cells. Use the arithmetic-geometric mean inequality,
\eqref{sg:eq:classmin} and absorb the resulting small terms.
It follows that
\begin{equation}\label{sg:eq:dual}
 H_*\|B\|+\sum_{p,i} l_{pi}(\Delta_{pi}+\eta_{pi}
     +P^{-4000}\widehat J_p)+P^{-4000}/\mathcal R
                                     \le P^{1757} Z_* .
\end{equation}
In particular
\begin{equation}\label{sg:eq:dualcap}
 \begin{aligned}
    \|B\|&\le P^{-42} Z_*,&
    Z_*&\ge P^{-5800} n\kappa_{\!d},\\
    l_{pi}&\le\frac{P^{5800} Z_*}{K_p\widehat J_p},&
        \sum_{p,i} l_{pi}\widehat J_p&\le P^{5800} Z_* .
 \end{aligned}
\end{equation}
The individual slack in \eqref{sg:eq:seek} gives the last
bound without any assumption of $O(K_p)$ rows in
the observed list.

\subsubsection{A projection test on tuples}
Write $\lambda_j$ for the eigenvalues of $C_l$. Except
for an absolute error we have, for all weights in
\eqref{sg:eq:dual}--\eqref{sg:eq:dualcap} on the support
$|z_i^p|\le3\sqrt D$ and all integers $2\le k'\le d^6$,
\begin{equation}\label{sg:eq:spectrum}
     \sum_j\lambda_j\min(1,k'\lambda_j)
              \lesssim P^{1757} Z_*+k'\|B\|^2+\kappa_{\!d} .
\end{equation}
Here cells are allowed to vary throughout the block.

The cap in \eqref{sg:eq:dualcap} is at most $d^5/K_p$.
Apply Lemma~\ref{bg:tuples} to the list of all pairs $(p,i)$
in the block with these caps, loadings $b_i$, $\delta=d^{-50}$
and $s=(t_0^2+C_2 D)^{1/2}$. By \eqref{sg:eq:card},
$|x_p^2-t_0^2|\lesssim P^{60}+\log D$ and the bound on
the number of cells, its parameter $r$ is at most
$e^{-10\mathfrak bD}$ for large enough $C_2$. On our support
$|b_i\cdot G|\lesssim d$ and
\[
  B\cdot G/s\ge 1-C\sum_{p,i} l_{pi}\Delta_{pi}-C\kappa_{\!d}.
\]
Indeed $x_p/s=1+O(D/d^2)$ and
$b_i\cdot G/x_p=m_{pi}+O(\sqrt D/d^2)$ with
$1-m_{pi}\le C\Delta_{pi}$. Use \eqref{bg:tuple} with
$n=k'$ and \eqref{sg:eq:dual} to get \eqref{sg:eq:spectrum}.

Take $k'=\lceil P^{1762}/Z_*\rceil$, allowed by
\eqref{sg:eq:dualcap}. Then $k'\|B\|^2\lesssim P^{1678}Z_*$,
and $\kappa_{\!d}\lesssim P^{1757}Z_*$ by \eqref{sg:eq:dual} and
$\Delta_{pi}\ge2\kappa_p$. Thus
\begin{equation}\label{sg:eq:tailcut}
        \sum_{\lambda_j\ge P^{-1763}Z_*}\lambda_j^2
                                                   \ge Z_*^2/2 ,
\end{equation}
since the eigenvalues below $1/k'$ contribute at most
$C P^{1757}Z_*/k'$ to the squared norm.

\subsubsection{Two combinations of the rows}
The next step avoids a factor $\log d$ when splitting
the lengths of projections. We give details with explicit
slack for use in the covering argument.

\begin{lem}\label{sg:le:opposed}
Under \eqref{sg:eq:dual}--\eqref{sg:eq:tailcut} there are two
nonnegative coefficient arrays $c_{pi},c'_{pi}$ on
the support of $l_{pi}$ and a dyadic $\tau$ satisfying
\begin{align}
  P^{-4000}\sqrt{n\kappa_{\!d}}\le\tau\le1,\qquad&
        \sum_{p,i}(c_{pi}+c'_{pi})\le P^{8000}\tau/(n\kappa_{\!d}),
                                                     \label{sg:eq:caps}\\
   c_{pi}+c'_{pi}&\le P^{8000}\tau/(K_p\widehat J_p).
                                                     \label{sg:eq:icap}
\end{align}
Write $u=\sum_{p,i} c_{pi} b_i,\ u'=\sum_{p,i} c'_{pi}b_i$.
We have $\|u\|=1$ and one of the following two cases.
\begin{enumerate}
 \item \emph{Large scale.} $\tau\ge P^{-1010000}$,
 $\|u+u'\|\le P^{-30}$. Use accuracy $a_*=.1$.
 \item \emph{Small sum.} $\|u+u'\|\le P^{-900000}$.
 Use accuracy $a_*=P^{-10000}$.
\end{enumerate}
For every $\xi$ with $\|\xi-u\|\le a_*$,
\begin{equation}\label{sg:eq:capture}
   \sum_{p,i} l_{pi}(b_i\cdot\xi)^2
    \ind_{\{|b_i\cdot\xi|\ge P^{-11000}
                         \max(\tau,\sqrt{\widehat J_p})\}}
                                  \ge P^{-15000}Z_* .
\end{equation}
\end{lem}
\begin{proof}
For the duration of this proof suppress the cell index
on $b_i,l_i$, using separate copies for multiple cells.
There is an eigenvalue interval $[\lambda_*,2\lambda_*)$
of multiplicity $r'$ with
\[
   \lambda_*\ge P^{-1763}Z_*,\qquad
        \lambda_*\sqrt{r'}\gtrsim Z_*/\sqrt{\log P}.
\]
Indeed dyadic intervals starting at the cutoff in
\eqref{sg:eq:tailcut} use only $O(\log P)$ intervals up to
$Z_*$. Choose a spectral projection $\Pi$ onto large
eigenvalues by a cut in $[\lambda_*/2,\lambda_*]$,
including all eigenvalues at least $\lambda_*$. We can
ensure, with $R'$ the rank, that
\begin{equation}\label{sg:eq:gap}
 \begin{gathered}
 r'\le R'\le4Z_*^2/\lambda_*^2\le P^{3527},
       \qquad \lambda_+\ge\lambda_*/2,\\
 \lambda_+-\lambda_-\gtrsim\lambda_*^3/Z_*^2
                                      \ge P^{-5289} Z_*.
 \end{gathered}
\end{equation}
Here $\lambda_+$ is the smallest retained eigenvalue,
$\lambda_-$ the largest other one or zero if none.
Take a longest empty subinterval, using the rank bound
for the number of eigenvalues above $\lambda_*/2$.

Order the rows by increasing $\|\Pi b_i\|$ and consider
initial segments $I_1$ with fractional inclusion allowed
at one row. Write $I_2$ for the rest, $C_1,C_2$ for
their contributions to $C_l$. Use the first segment
at which
\[
            \Pi C_l^{-1/2} C_1 C_l^{-1/2}\Pi
\]
has largest eigenvalue $1/2$, with the inverse on the
support. Such a segment exists by continuity. Write
$M$ for the length $\|\Pi b_i\|$ at the split. Lengths
in $I_1$ are at most $M$, and lengths in $I_2$ at least
$M$. We have
\begin{equation}\label{sg:eq:split}
      M^2\ge\lambda_+/2,\qquad
      \sum_{I_2}l_i\|\Pi b_i\|^2\ge\lambda_+ R'/2 .
\end{equation}
For the first bound, the norm of the displayed
matrix is at most $M^2/\lambda_+$ by summing the
squared projected lengths against the weights.
The second follows by
$\Pi C_2\Pi\succeq\Pi C_l\Pi/2$.

We choose weights $0\le q_i\le l_i$ with
$S=\sum q_i b_i\ne0$ and take
\[
             c_i=q_i/\|S\|,\qquad c_i'=(l_i-q_i)/\|S\|.
\]
It will suffice for \eqref{sg:eq:caps}--\eqref{sg:eq:icap}
to have $1/\|S\|\le P^{1800}\tau/Z_*$ by
\eqref{sg:eq:dualcap}. The sum of the slopes has norm
$\|B\|/\|S\|$.

Suppose first $M\ge P^{-1000000}$. Split $I_2$ into
$O(\log P)$ dyadic length classes. By \eqref{sg:eq:split}
one class with lengths in $[h,2h]$ carries second
moment at least $c\lambda_* R'/\log P$. In this class
one can select a fixed fraction of its mass with
projection at least $c h/\sqrt{R'}$ in the same unit
direction in $\Pi$. Indeed a uniform direction in this
space has this probability bounded below on each row,
by the second and fourth moments and symmetry, also in
dimension one. Take $q_i$ to be the weights of that
selection, respecting any fractional inclusion.
If $F=\sum q_i$ and $t_*=\|S\|/F$, then
\[
 Ft_*\gtrsim\lambda_*\sqrt{R'}/\log P\ge Z_*/P^2,\qquad
 Ft_*^2\gtrsim\lambda_*/\log P\ge Z_* P^{-1770}.
\]
Choose $\tau$ dyadic with $t_*/2<\tau\le t_*$.
Now $t_*\gtrsim M/\sqrt{R'}$, and $t_*^2\ge Ft_*^2$.
This proves the scale and coefficient requirements
and the bound on the slope sum in the large scale case.
Under the stated approximation, the dot product of
$\xi$ with the mean of the selection is at least $.9t_*$.
Restricting to dot products at least $\tau/4$ leaves
at least $.6 F t_*$ of the unnormalized sum. Cauchy
gives a remaining squared sum at least $c Ft_*^2$.

Suppose now $M<P^{-1000000}$. Take a unit eigenvector
$v$ in the range of $\Pi$ for the eigenvalue $1/2$
at the split. Put $h=\sqrt{\lambda_+}\, C_l^{-1/2}v$,
so $\|h\|\le1$. Write $T=C_l^{-1/2}C_1 C_l^{-1/2}$.
As $0\preceq T\preceq I$,
\[
 Tv=v/2+w',\qquad \Pi w'=0,\qquad \|w'\|\le1/2 ,
\]
the last inequality by $T^2\preceq T$. Consequently
\[
  \|C_1 h\|\ge\lambda_+/2,\qquad
  C_1 h\cdot C_2 h=\lambda_+
      (v^\top C_l v/4-(w')^\top C_l w')
            \ge \lambda_+(\lambda_+-\lambda_-)/4
            \ge P^{-7080}Z_*^2 .
\]

Take $q_i=l_i(1+\ind_{I_1}(i)\, b_i\cdot h/M)/2$,
with the indicator interpreted fractionally. These lie
between zero and $l_i$ since $h$ lies in the range of
$\Pi$. Thus
\[
          S=B/2+C_1 h/(2M),\qquad
                    \|S\|\ge P^{-1766} Z_*/M .
\]
Choose dyadic $M/2<\tau\le M$. By \eqref{sg:eq:split}
and \eqref{sg:eq:dualcap} we obtain \eqref{sg:eq:caps}
and \eqref{sg:eq:icap}. Both $\|B\|/\|S\|$ and the distance
of $u$ to $C_1h/\|C_1h\|$ are at most $P^{-900000}$.
Since $\|C_1\|_{\operatorname{op}},\|C_2\|_{\operatorname{op}}\le Z_*$, we obtain
\[
    \xi\cdot C_2 h\ge P^{-7081} Z_*,\qquad
         \sum_{I_2} l_i (b_i\cdot\xi)^2\ge P^{-14162} Z_*,
\]
by Cauchy in $C_2$. The total mass of $I_2$ is at most
$R' Z_*/M^2$ by its lower length bound. Hence restricting
to $|b_i\cdot\xi|\ge P^{-11000}\tau$ costs at most
$P^{-22000}R' Z_*$ in the second sum.

In either case, imposing the other threshold
$P^{-11000}\sqrt{\widehat J_p}$ costs at most
$P^{-16200}Z_*$ by \eqref{sg:eq:dualcap}. This proves
\eqref{sg:eq:capture}.
\end{proof}

\subsection{Two coverings for the directions}\label{sg:sec:lists}

The pair of coefficient arrays in Lemma~\ref{sg:le:opposed}
yields a pair of affine functions. We will approximate
the first slope by a deterministic list. A list made in
the original sample allows projection away from the
marked label. For the smaller scales we then make a
second, shorter list, using the distribution of the
residual under \eqref{sg:eq:soft}.

For both lists use Lemma~\ref{sg:cover} at a fixed threshold.
Its confidence parameter enters the bound on log cardinality
only through the norm of the sum of the slopes.

\subsubsection{A change of measure for the second list}
We give a comparison for a weight $\chi\le1$ with
Lipschitz logarithm and $p_\chi=\int\chi\dd\gamma\ge
e^{-\mathfrak b D}$. Write $\nu=\chi\gamma/p_\chi$.
Let $F$ be 2-Lipschitz and suppose that almost everywhere
its gradient lies within $\alpha\le1$ of a member of a
finite set $\mathcal D$ with
\[
                |\partial_\xi\log\chi|\le L_1
                         \qquad(\xi\in\mathcal D)
\]
almost everywhere. Then
\begin{equation}\label{sg:eq:interp}
 \log\E_\nu \exp(h(F-\E_\gamma F))
        \le C h^2+|h|(L_1+C\alpha\sqrt D)\qquad(h\in\RR).
\end{equation}
Here the constants may depend on $\mathfrak b$. For a maximum
of a compact family of affine functions the hypothesis
on gradients follows from the same hypothesis on
every slope.

For the proof write $F_0=F-\E_\gamma F$. Take standard
Gaussian $X,Y'$ with cross covariance $\rho I$,
$0\le\rho<1$. Differentiate
$\log\E[e^{h F_0(X)}\chi(Y')]$ in $\rho$. The derivative is
\[
        h\,\E_\rho \nabla F(X)\cdot\nabla\log\chi(Y'),
\]
with expectation under the law tilted by the product
in the preceding logarithm. This follows by differentiating
the Gaussian density, whose derivative in $\rho$ is the
sum of the mixed spatial derivatives, and integrating by
parts in both variables. Lipschitz regularity suffices by
truncation and approximation, since the first derivatives
of the integrands are bounded by constants times the
exponential of a linear growth bound. The constants in
this justification can depend on the fixed problem.
The value at $\rho=1$ is obtained by dominated convergence
using $Y'=\rho X+\sqrt{1-\rho^2}\,Z'$.

In the derivative replace $\nabla F(X)$ by a closest
member of $\mathcal D$, giving a term bounded by $|h|L_1$.
Conditionally on $X$ under the tilt, the mean of
$\nabla\log\chi(Y')$ is the mean of the noise $Z'$
divided by $\sqrt{1-\rho^2}$, by Gaussian integration
by parts. The expected squared length of the conditional
mean of $Z'$ is bounded by twice the relative entropy
of the joint tilt against the original law. Indeed
the entropy of any tilt of a standard Gaussian is at
least half the squared norm of its mean by the exponential
moment of a linear form, and one uses the chain rule.
The joint entropy here is $O(D+h^2)$. To check, the
numerator of the normalized density has second moment
at most $e^{8h^2}$ by Gaussian concentration. Its
expectation is at least $p_\chi e^{-C|h|\sqrt D}$ by
Jensen, since the mean of $F_0(X)$ under the tilt by
$\chi(Y')$ alone is $O(\sqrt D)$ by the same exponential
moment bound and $p_\chi\ge e^{-\mathfrak b D}$. Jensen
under the full tilt bounds the entropy by the logarithm
of the second moment of the normalized density.
Consequently the derivative error is at most
$C|h|\alpha \sqrt{D+h^2}/\sqrt{1-\rho^2}$. Integrating
from zero to one and applying ordinary Gaussian
concentration at zero proves \eqref{sg:eq:interp}.

\subsubsection{Deterministic specifications}
For the fixed dyad and block, specify a class $n$, a
subset of the cells in the block, and dyadic upper
brackets $J_p^+\in[\widehat J_p,2\widehat J_p)$ on
the selected cells. In forming the specifications we
include every possible such choice in the ranges
\eqref{sg:eq:gate} and \eqref{sg:eq:classmin}, independently
of $a$ and the observations. Also specify the case
and dyadic $\tau$ from Lemma~\ref{sg:le:opposed}.
The logarithm of the number of specifications is
$O(P^{190}\log D)$ since the number of dyadic brackets
for a cell or for $\tau$ is $O(D)$.

Set
\begin{equation}\label{sg:eq:family}
    f_{pi}^0(W)=f_i(W)-x_p-10 L_0/d,\qquad
    L_\tau=P^{-9000000} d\tau/n .
\end{equation}
For each specification form the compact family of
pairs
\begin{equation}\label{sg:eq:pairs}
             f=\sum_{p,i} c_{pi} f_{pi}^0,\qquad
             f'=\sum_{p,i} c'_{pi} f_{pi}^0 ,
\end{equation}
on the specified cells and $i\in\mathcal I_p$, using all
nonnegative coefficients satisfying the total bound in
\eqref{sg:eq:caps} and the individual bound
$2 P^{8000}\tau/(K_p J_p^+)$, requiring also a unit
first slope and the specified bound on the sum of the
slopes. Empty families can be ignored. There is no
restriction to the random lists $\mathcal V_p$ in this definition.

Use the specification corresponding to a failure in
Subsection~\ref{sg:sec:spectrum}, taking all admitted cells of
the class. At the original $W$ and also at $W_0=g+t_0 a$
we have
\begin{align}
 \max f,\ \max f' &\le L_\tau,\label{sg:eq:upper}\\
        f+f'&\ge -2 L_\tau
         \quad\text{for the pair of Lemma~\ref{sg:le:opposed}} .
                                                   \label{sg:eq:lower}
\end{align}
Indeed the raised offset $10L_0/d$ dominates the change
from $G+t_p a$ to either point even across the entire
block. Therefore, by \eqref{sg:eq:area} and
\eqref{sg:eq:classmin},
\[
     \sum_{i\in\mathcal I_p}(f_{pi}^0)_+
          \le C x_p K_p\widehat L_p/A
          \le C x_p K_p J_p^+/(n A) .
\]
The individual caps and at most $P^{190}$ cells give
\eqref{sg:eq:upper}. For \eqref{sg:eq:lower} the supported
rows have $f_{pi}^0\ge-20L_0/d$ by \eqref{sg:eq:far}.
Their total coefficient bound gives a loss at most
$C P^{8000}D^{-2/5}d\tau/n\le L_\tau$.
This comparison works even if the $K_p$ differ
substantially within a block.

\subsubsection{First list and the retained labels}
For a specification, if the simultaneous upper event
\eqref{sg:eq:upper} in the original Gaussian law has
probability below $e^{-\mathfrak b D}$, omit that event.
Otherwise both maxima are 2-Lipschitz and have means
at most $L_\tau+C\sqrt D$ by Gaussian concentration.
Apply \eqref{sg:opp} with $B=\mathfrak b D$, $b=-2L_\tau$,
and accuracy $.01$ in the large scale case,
$P^{-500000}$ in the small sum case. The bound on
the joint slope suffices in each case for large $P$.
This yields a list $\mathcal D^0$ of unit directions with
\begin{equation}\label{sg:eq:globalnet}
             \log|\mathcal D^0|
                 \le P^{1000002}(\sqrt D+L_\tau)^2 .
\end{equation}
Outside another absolute error the first slope of every
pair meeting \eqref{sg:eq:lower} at $W$ is approximated
with the stated accuracy. These are all original-law
tests at deterministic specifications.

In the dyad retain in $\mathcal U_d$ precisely the true labels
$U$ with
\begin{equation}\label{sg:eq:good}
     |U\cdot\xi_0|\le P^{510000}(\sqrt D+L_\tau)/d
             \quad\text{for every }\xi_0\in\mathcal D^0
\end{equation}
over all the specifications and blocks of that dyad.
This is the deterministic restriction used in
\eqref{sg:eq:partners}. To justify it, require first that
$|W\cdot\xi_0|\le P^{505000}(\sqrt D+L_\tau)$ throughout
these lists. This costs only an absolute error by
\eqref{sg:eq:globalnet} and the normal tail. For a fixed
$U$ make the same requirement on $W-X_U U$. Its failure
has probability at most $e^{-2\mathfrak b D}$ in this residual
law. Thus for $d/2\le y\le2d$ with $y\le X_U\le3d$,
the expected total $M_y$ mass of failures for this
residual test, even at a selected $y$, is at most
$C d^2 e^{-2\mathfrak b D}$. Indeed integrate the scalar
$X_U$ with density ratio $\phi(X_U)/Q(y)\le C d$
before averaging over $U$. The expected mass with
$X_U>3d$ is at most $Q(3d)/Q(2d)$. For all other
passing $U$, subtraction gives \eqref{sg:eq:good}.
Use these bounds for the marked label itself, and
Markov at $r_*/2$ with the original ceiling for its
partners. Summing over dyads costs $o(1)$. The same
argument lets us require \eqref{sg:eq:tail} on $W-X_U U$
for the retained partners in \eqref{sg:eq:partners},
at all nominal heights, increasing $C_1$ in that
estimate if needed. Thus \eqref{sg:eq:partners} holds
with this extra restriction.

\subsubsection{Second list on the residual space}
Fix a retained $a$. Write $\Pi_a$ for orthogonal
projection onto $a^\perp$. By \eqref{sg:eq:good} every
$\xi=\Pi_a\xi_0$ from the current list satisfies
\[
     \|\xi-\xi_0\|\le P^{510000}(\sqrt D+L_\tau)/d
                                 =o(P^{-10000}),
\]
using $\tau\le1$, \eqref{sg:eq:family} and the lower
bound on $d$. Moreover, almost everywhere
\begin{equation}\label{sg:eq:loggrad}
      |\partial_\xi\log\chi|
        \le P^{510002}(\sqrt D+L_\tau)/D=:L_1 .
\end{equation}
Indeed the inner products with all $U$ in
\eqref{sg:eq:B} are bounded by twice the right side of
\eqref{sg:eq:good}, and $s\le3d$ there. Taking a supremum,
an absolute value and dividing by $D$ preserves the
stated directional Lipschitz bound.

For the large scale case take the entire projected
list. In the small sum case restrict the family
\eqref{sg:eq:pairs} to pairs whose first slopes are
within $P^{-500000}$ of some member of $\mathcal D^0$.
This still includes the witness except on the
original-law exclusions. Regard both functions
as functions of $g$ at $W_0$. Their gradients are
within $2P^{-500000}$ of members of the projected
list or its negative, by the bound on the sum
of the slopes. We assume $p_\chi\ge e^{-\mathfrak b D}$.

Test the upper event in \eqref{sg:eq:upper} at $W_0$,
now for the restricted family. If its probability
under $\chi\gamma_\perp/p_\chi$ is less than
$\exp(-P^{1000})$, omit it as a relative error.
Otherwise \eqref{sg:eq:interp}, used on both maxima
with the negative tail, gives ordinary residual
Gaussian means at most
\[
      L_\tau+C(P^{500}+L_1+P^{-500000}\sqrt D)
                          \le 2 L_\tau+P^{-499000}\sqrt D.
\]
Use \eqref{sg:opp} again in this space, with
$B=\mathfrak b D$, $b=-2 L_\tau$ and accuracy $P^{-13000}$.
Then replace each center by a projected member of
$\mathcal D^0$ within $P^{-500000}$, possible by the
restriction of the family. The log cardinality of
the resulting list is at most
\begin{equation}\label{sg:eq:localnet}
       P^{26002}(L_\tau+P^{-499000}\sqrt D)^2 .
\end{equation}
The ordinary residual error is at most $e^{-\mathfrak b D}$.
The number of specifications has logarithm
$O(P^{190}\log D)=o(P^{1000})$, so both the absolute
and the relative exclusions here are allowed.
In both cases the final list includes a member within
the required accuracy $a_*$ of the \emph{unprojected}
unit slope $u$ in Lemma~\ref{sg:le:opposed}. In the
small sum case the component of $u$ along $a$ is at
most $P^{-500000}+P^{510000}(\sqrt D+L_\tau)/d$
in magnitude by its first approximation, and the
error on $a^\perp$ is at most
$P^{-13000}+P^{-500000}$. In the large scale case
use the first approximation and projection directly. Every member has norm
between $1/2$ and one.

\subsubsection{Nested lists}
For a class $n$ take the union of its final lists over
all specifications in the block, including signs,
keeping the scale $\tau$ with each vector. Call this
deterministic family $\mathcal D_n'$. In \eqref{sg:eq:seek}
use for the class the allowance
\begin{equation}\label{sg:eq:eta}
 \eta_{pi}=P^{20000}
    \max_{\substack{(\xi,\tau)\in\mathcal D_n'\\
        b_i\cdot\xi\ge P^{-11000}\max(\tau,\sqrt{\widehat J_p})}}
                                  (b_i\cdot\xi)^2 ,
\end{equation}
with empty maximum zero. For the estimates of these
allowances introduce ordinary dyadic indices $\ell\ge1$
up to $C/\kappa_{\!d}$, enough that the actual ratio is covered.
Take the pairs
\[
       (\xi,\theta),\qquad
       \theta=\max(\tau,P^{-4}\sqrt{\ell\kappa_{\!d}}),\qquad
       (\xi,\tau)\in\mathcal D_n',\qquad  \ell\le 2 n^2 .
\]
Let $\mathcal D_\ell$ include these and also the pairs so
formed for every larger ordinary index. These symmetric
lists are nested and have $\theta\ge P^{-4}\sqrt{\ell\kappa_{\!d}}$.

For $\nu=\chi\gamma_\perp/p_\chi$ we have
\begin{equation}\label{sg:eq:smallwidth}
 \E_\nu\max_{(\xi,\theta)\in\mathcal D_\ell}
       \frac{|g\cdot\xi|+|\partial_\xi\log\chi|}{x\theta}
                         \le P^{-120000}\ell^{-1/4}.
\end{equation}
To verify this, first use one specification and
denominator $d\tau$. Apply \eqref{sg:eq:interp} with
$\alpha=0$ to the individual linear functions,
using \eqref{sg:eq:loggrad}. Except under $\nu$ probability
at most $2\exp(-P^{1000}-z^2)$, $z\ge0$, their maximum
absolute value is at most
\[
       L_1+C(P^{500}+z+\sqrt{\log(2+\mathcal N)})
\]
where $\mathcal N$ is the cardinality for that
specification. The same $L_1$ bounds the derivative
term. Sum these probability bounds over specifications.
Taking a maximum over scaled bounds and integrating
in $z$ costs at most another constant in place of $z$.
For the small sum case, use \eqref{sg:eq:localnet},
$d\tau\ge c P^{-4000}\sqrt{nD}$, and
$L_\tau/(d\tau)=P^{-9000000}/n$. The resulting
bound is at most $P^{-400000}/\sqrt n$. For the large
scale case, the $\sqrt D$ term of \eqref{sg:eq:globalnet}
costs at most $P^{510000}\sqrt D/(d\tau)$.
Here $\tau\ge P^{-1010000}$ and $\ell^{1/4}\lesssim
\sqrt d$, giving any fixed power saving in $P$ times
$\ell^{-1/4}$. Its $L_\tau$ term still gives
$P^{-8000000}/n$ or less. Since $\ell\le2n^2$ for
each contributing specification and $x\asymp d$,
these estimates prove \eqref{sg:eq:smallwidth}.

\subsection{Controlling the angular allowances}\label{sg:sec:direction}

The lists already imply feasibility. Indeed suppose
\eqref{sg:eq:seek} fails. Subsections~\ref{sg:sec:spectrum}
and \ref{sg:sec:lists} give a direction of $\mathcal D_n'$
satisfying \eqref{sg:eq:capture}. Thus
$\sum_{p,i} l_{pi}\eta_{pi}\ge P^{5000}Z_*$ by using
both signs. This contradicts \eqref{sg:eq:dual}.
Take a minimum norm solution of \eqref{sg:eq:seek}, and
zero if infeasible. This choice uses only the
observations and the fixed parameters of the block
and class. It is measurable, for example by continuity
of the finite objective in $h$ and approximation on
finite nets of the ball. We must still prove
\eqref{sg:eq:allow}. Its proof needs no conditioning
on the observations.

\subsubsection{A bound above a fixed height}
At each nominal cell and fixed $t,e$ in the block
with \eqref{sg:eq:coord}, regard $z_i$ as an affine
function on $a^\perp$ of slope $x\Pi_a b_i$.
All sums below use $i\in\mathcal I_p$. For the nested lists
put
\begin{align}
  \alpha_i(\ell)
      &=\max\{b_i\cdot\xi:(\xi,\theta)\in\mathcal D_\ell,\
                        b_i\cdot\xi\ge P^{-12000}\theta\},\notag\\
  \rho_i(\ell)
      &=\max_{(\xi,\theta)\in\mathcal D_\ell} b_i\cdot\xi/\theta ,
                                                           \label{sg:eq:alpha}\\
  W_s(\ell)&=K^{-1}\sum_{z_i>s}\alpha_i(\ell)^2 .\notag
\end{align}
Use zero for empty maxima and choose $d_i(\ell)=\xi/\theta$
attaining the second maximum, or zero for the empty
list. These vectors are in $a^\perp$. The scalar
$\rho_i(\ell)$ in \eqref{sg:eq:alpha} is distinct from the
ratio $\rho_p$ used to choose the class. At the actual cell
take the ordinary dyadic $\ell\le\rho_p<2\ell$. Then
\begin{equation}\label{sg:eq:etadom}
       \eta_{pi}\le P^{20000}\alpha_i(\ell)^2 .
\end{equation}
Indeed $\ell\le 2n^2$ and
$\widehat J_p\ge\ell\kappa_p\ge\ell\kappa_{\!d}/9$.
Thus each direction in \eqref{sg:eq:eta} qualifies for
\eqref{sg:eq:alpha} with its new scale.

Outside absolute and relative errors we have, at this
actual cell and index,
\begin{equation}\label{sg:eq:deep}
                 W_2(\ell)\le C\widehat J_p\le C'\ell L.
\end{equation}
To see this, use \eqref{sg:eq:smallwidth} and Markov to
impose $|g\cdot\xi|\le P^{-30000}x\theta$ simultaneously
over every list, with relative error $O(P^{-89000})$
after summing the geometric series in $\ell$. For
$\alpha=\alpha_i(\ell)>0$ take a deterministic
maximizing pair $(\xi,\theta)$ for the row. If
$z_i>2$ and $\Delta_i\le c_0\alpha^2$ for a small
absolute $c_0>0$, \eqref{sg:eq:raw} gives
\[
    (\Pi_a b_i-\alpha\xi/\|\xi\|^2)\cdot g
       \ge x(1-c_0\alpha^2)-4 P^{-18000} x\alpha^2-O(1/x).
\]
Indeed $m_i\ge1-c_0\alpha^2$ and
$\alpha\ge P^{-12000}\theta$. The coefficient of $g$
has squared norm at most $1-\alpha^2$. Hence for
$\alpha^2\ge C_3\kappa$ the ordinary Gaussian probability
of this last inequality is at most
$C\exp(-x^2/2-c x^2\alpha^2)$, by taking $c_0$ small.
For coefficient zero the event is empty. Use
\eqref{sg:eq:card} and Markov, with $C_3$ large after
$\mathfrak b$, to omit at most $K x^{-100}$ such rows at
absolute error, simultaneously in the indices $\ell$.
No factor for list size is needed because the maximizing
pair for each row is deterministic. The other rows have
$\alpha_i(\ell)^2\lesssim\kappa+\Delta_i$. Now use
\eqref{sg:eq:envelope}, \eqref{sg:eq:costcompare} and
$\ell\le\rho_p<2\ell$ to get \eqref{sg:eq:deep}.

\subsubsection{An integral over the ordered scores}
The bound for the remaining heights must hold at a
random lower endpoint. For $-3\le s'\le3$ define
\[
 \cL_{s'}=\kappa+\frac{A}{x^2 K}
       \max_{\substack{0\le l_i\le1\\\sum_i l_i\le C_4 K}}
                        \sum_i l_i(z_i-s')_+ .
\]
Take $C_4$ large enough that \eqref{sg:eq:envelope} at
$u=3$ gives the unrestricted sum at tested points.
In particular $\cL_0=L$ on those points by
\eqref{sg:eq:L}. The cap on the number of terms ensures
\begin{equation}\label{sg:eq:Lclose}
    |\cL_{s'}-\cL_{s''}|\le C_4 A |s'-s''|/x^2=o(\kappa)
\end{equation}
throughout the interval at every point of the space.

Fix an ordinary $\ell$ and suppress it from the
notation in \eqref{sg:eq:alpha}. Use a constant $C_5$
more than ten times the constant $C'$ from
\eqref{sg:eq:deep}, with $C_5\ge100$. Define
\begin{align}
 \psi_{s'}(w)&=\min(1,\sqrt{w/(C_5\ell \cL_{s'})}),\\
 U_{s'}&=\psi_{s'}(W_{s'})
           \frac{\sum_{z_i>s'}\alpha_i^2 d_i}{K W_{s'}},
 \qquad
 U(\ell)=\int_{-3}^3 U_{s'}\dd s' .
                                                   \label{sg:eq:sorted}
\end{align}
Use zero at zero weight. For each fixed finite problem
$U(\ell)$ is bounded and Lipschitz. The set of active rows
changes on intervals whose total length is at most
$\sum_i|\Delta z_i|$ between two points, and for a
fixed set the dependence on $\cL_{s'}\ge\kappa$ is
Lipschitz.

At a moving boundary $s'=z_i$ the contribution to
$\operatorname{div} U(\ell)$ is the dot product of $x\Pi_a b_i$
with the change of $U_{s'}$ when adding row $i$ in
descending order. If $w$ is the preceding weight and
$\omega=\alpha_i^2/K$, this contribution is at least
\begin{equation}\label{sg:eq:jump}
           x\rho_i(\ell)
                    \big(\psi_{s'}(w+\omega)-\psi_{s'}(w)\big)
                                             \ge0.
\end{equation}
Indeed the new term uses the maximizing $d_i$,
every old term has $b_i\cdot d_j\le\rho_i(\ell)$,
and $\psi_{s'}(w)/w$ is nonincreasing. The argument
uses $\cL_{s'}$ at its continuous boundary value.
This divergence computation follows by differentiating
on the intervals of constant order. Ties on a set of
positive measure involve identical affine functions,
which may be added separately since their slopes
are identical on the subspace. Constant affine
functions at the endpoints have zero slope. Thus
the computation holds almost everywhere. In
particular \eqref{sg:eq:jump} also holds for such
functions, with $\rho_i=0$.

At a witness of \eqref{sg:eq:deep}, add the rows below
or at 2 down to any lower endpoint $r'\in[-1,1]$.
By \eqref{sg:eq:Lclose}, throughout the first additional
$\ell L$ of weight we are in the square-root part
of $\psi_{s'}$. A last addition may be split
fractionally for this estimate, since the lower
bound \eqref{sg:eq:jump} uses a nonnegative increment.
If $\alpha_i>0$, then $\rho_i(\ell)\ge P^{-12000}$.
Each such addition of weight $\omega$ contributes
at least $c x P^{-12000}\omega/(\ell L)$.
Thus if at any such endpoint
\[
             K^{-1}\sum_{r'<z_i\le2}\alpha_i^2
                                    >P^{-30000}\ell L ,
\]
the total boundary contribution for this $\ell$
is at least $c x P^{-42000}$. This implication
holds without an upper bound on the weight between
$r'$ and 2.

The rest of the divergence is due to the variation
of $\cL_{s'}$ at fixed active set, on
$W_{s'}\le C_5\ell \cL_{s'}$. Almost everywhere, before
integration in $s'$, it is bounded in absolute value by
\[
  \frac{A\,\psi_{s'}(W_{s'})}{2x K \cL_{s'}}
           \sum_{z_i>s'} l_i\rho_i(\ell),
\]
using a maximizing $l$ in $\cL_{s'}$. This uses symmetry
of the list to bound the absolute dot product with each
$d_j$. For $\rho_i(\ell)<P^{-12000}$ the sum is bounded
by $C_4 K P^{-12000}$. For the other terms use
\[
          \rho_i(\ell)\le
              P^4\alpha_i(\ell)/\sqrt{\ell\kappa_{\!d}} .
\]
Indeed the maximizing pair for $\rho_i$ qualifies in
the definition of $\alpha_i$. Cauchy now bounds the
sum divided by $K$ by $C P^4\sqrt{\cL_{s'}/\kappa}$.
The divergence error divided by $x$ is therefore
at most
\[
                C P^4(A/D)\,\psi_{s'}(W_{s'}).
\]
Pointwise in $s',g$, the sum of the last factors over
indices $\ell$ with $W_{s'}(\ell)\le C_5\ell \cL_{s'}$
is bounded by an absolute constant. Indeed the weights
are nonincreasing in $\ell$ by nesting, and $\ell$
doubles. This gives a total error $O(x P^4 A/D)$
without a factor for the number of dyadic indices.

Integrate the divergence against $\chi\gamma_\perp/p_\chi$.
By Gaussian integration by parts and
\eqref{sg:eq:smallwidth}, the sum over $\ell$ of the
absolute values of the resulting integrals is at most
$C x P^{-120000}$. Indeed \eqref{sg:eq:sorted} averages
multiples of vectors $\xi/\theta$ with nonnegative
weights of sum at most one at each $s'$. The same
bound applies to the term with the derivative of
$\log\chi$. One may first use smooth cutoffs of compact
support and then pass to the limit. Since $P^4 A/D=
o(P^{-120000})$, Markov on the nonnegative boundary
terms gives, except for relative error $O(P^{-70000})$,
\begin{equation}\label{sg:eq:angular}
        K^{-1}\sum_{r'<z_i\le2}\alpha_i(\ell)^2
                         \le P^{-30000}\ell L
\end{equation}
simultaneously for the indicated endpoints and
every $\ell$ satisfying \eqref{sg:eq:deep}. At the actual
cell take $r'=r-4v$. Then \eqref{sg:eq:etadom} and
$\ell L\lesssim\widehat J_p$ give \eqref{sg:eq:allow}
for every required $v$. The estimates were at fixed
$t,e$, so no union over these coordinates or over the
selected height within a cell occurs.

\subsection{Occupancy and a comparison of two selections}\label{sg:sec:strip}

Fix a tested point, with the notation of its actual
cell and the chosen $h$ of \eqref{sg:eq:seek}. For this
and the following subsections use
\begin{equation}\label{sg:eq:v}
              v=j s x/d,\qquad 1\le j\le N .
\end{equation}
The endpoint $r$ in \eqref{sg:eq:origin} needs resolution
of order $x^{-2}$. First use a preliminary endpoint
$r_0$ obtained by rounding $r$ down on a grid of spacing
$vP^{-10000}$. Thus
\begin{equation}\label{sg:eq:pre}
        0\le r-r_0\le vP^{-10000},\qquad |r_0|\le5P^{-62}.
\end{equation}
This grid has at most $P^{12100}$ possible values.
The second point to be compared to the first is
\begin{equation}\label{sg:eq:moved}
        \widetilde W=W+(v/x)(h+A_* a).
\end{equation}
We will rule out ${\widehat x}(\widetilde W)> y+2v/x$ at all
retained points. The comparison uses an average over
an interval of intermediate thresholds.

\subsubsection{Widths and row sets}
Use an integration variable $w$ with probability density
\begin{equation}\label{sg:eq:density}
 f_v(w)=\frac{c_D}{v}
 \begin{cases}
  1,&.9v\le w\le v,\\
  \exp(-D^2(w-v)/v),& v<w\le1.1v,\\
  0,&\text{otherwise},
 \end{cases}
 \qquad c_D\asymp1 .
\end{equation}
The constant normalizes the density. Write
\begin{equation}\label{sg:eq:width}
   u=r_0+w-r,\qquad c_u=1-e^{-u},\qquad
   T_i(w)=r_0+w+v(\Delta_i/100+\kappa/1000).
\end{equation}
Thus $.89v\le u\le1.1v$. All sums and row sets for this
comparison use $\mathcal I_p$ unless otherwise indicated.
The strip at $w$ consists of rows with $r<z_i<T_i(w)$.
A strip row is \emph{saved} if protected or if in some
group $\mathcal J_j$ with $r_{ji}>0$ it satisfies
\begin{equation}\label{sg:eq:save}
             v\beta_{ji}/4\le T_i(w)-z_i\le v\beta_{ji}/2 .
\end{equation}
Use $n(w)$ for the number of unsaved strip rows. Put
\begin{equation}\label{sg:eq:rawmass}
 \begin{aligned}
 \rho_i(z)&=\Prob_w\{T_i(w)>z\},\\
 E_+&=K^{-1}\sum_{\substack{\text{protected }i\\ z_i>r}}
                         \rho_i(z_i),
   & E_-&=K^{-1}\#\{\text{protected }i:r-2v\le z_i\le r\}.
 \end{aligned}
\end{equation}
Each $\rho_i$ decreases from one to zero, equalling
one below $r_0+v/2$ and zero above $r_0+2v$. In this
and the following subsections $\rho_i(z)$ always refers
to \eqref{sg:eq:rawmass}, unrelated to \eqref{sg:eq:alpha}.

\begin{lem}\label{sg:le:loss}
If ${\widehat x}(\widetilde W)>y+2v/x$, then
\begin{equation}\label{sg:eq:loss}
    \E_w\frac{n(w)}{K c_u}
       \ge k/K+c E_-/v-O(P^{-1800}J+x^{-2})
\end{equation}
for an absolute constant $c>0$.
\end{lem}
\begin{proof}
First consider all original passers with $z_i>.5$.
If lost at $y+u/x$ in \eqref{sg:eq:moved} for any $w$,
a row of this kind must have $b_i\cdot a<-cP^{-50}$,
since $vH_*\le3P^{-160}$ and $v A_*\le3P^{50}$.
Apply
Lemma~\ref{sg:le:velocity} to the rows with $z_i>.5$
and this negative projection, with weights $1/K$.
Writing $m'$ for their normalized count, we have
$Z_l\le m'$ and
\[
     cP^{-50}m'\lesssim (L_0/d^2+\sqrt D/d)m'
                         +e^{-c' L_0}\sqrt{m'\kappa_{\!d}}.
\]
Hence $m'\le P^{-5000}\kappa$ for large $D$. The argument
did not require that the row be in $\mathcal I_p$.

The remaining original passers have $r<z_i\le.5$.
Use \eqref{sg:eq:omit} and Lemma~\ref{sg:le:gates} to
discard at most $C K x^{-100}$ rows in reducing this
comparison and the arrivals on $[r-2v,r]$ to the list
$\mathcal V_p$. For its members put
\[
      \xi_i=e_{pi}(h)+\eta_{pi}+P^{-4000}\widehat J_p .
\]
By \eqref{sg:eq:seek}, \eqref{sg:eq:allow},
\eqref{sg:eq:envelope} and \eqref{sg:eq:costcompare},
\[
        K^{-1}\sum_{r-2v\le z_i\le.5}\xi_i
                                           \lesssim P^{-4000}J .
\]
Failure to pass at $y+u/x$ in the moved sample requires
\begin{equation}\label{sg:eq:miss}
                 z_i<T_i(w)-2v d_{pi}+v\xi_i .
\end{equation}
Indeed before using the translation test it requires
$z_i<r+u-v b_i\cdot(h+A_*a)+3x^{-2}$, by \eqref{sg:eq:origin}. Now $3x^{-2}<v\kappa/1000$ for
large $D$.

On protected rows with $z_i\ge r-2v$, \eqref{sg:eq:miss}
requires $\xi_i>1$ since $d_{pi}=3$. In particular the
protected rows in \eqref{sg:eq:rawmass} defining $E_-$
give at least $K E_--O(KP^{-4000}J+Kx^{-100})$
arrivals. None was an original passer by
\eqref{sg:eq:origin}. For an unprotected original passer
lost outside the strip we must have $T_i(w)\in
(z_i-v\xi_i,z_i]$, of probability $O(\xi_i)$ by
\eqref{sg:eq:density}. If lost while saved, then
\eqref{sg:eq:save} and $d_{pi}\ge\beta_{ji}$ imply
$T_i(w)-z_i\le v d_{pi}/2$ and $\xi_i\ge 3d_{pi}/2$.
This too has probability $O(\xi_i)$ by the interval
bound. All other losses are counted in $n(w)$.

By \eqref{main:rank} at $\widetilde W$ the new count is
less than $K(y+u/x)=k(e^{-u}+O(v/x^2))$ by the hazard
bounds and \eqref{sg:eq:cell}. Compare this with $k$
minus the losses plus arrivals. Divide by $Kc_u$,
then average in $w$. The error from extra losses and
missing arrivals is $O(P^{-4000}J/v+x^{-100}/v)$.
Since $v\ge P^{-2000}/3$, this proves \eqref{sg:eq:loss}.
\end{proof}

\subsubsection{Conditional counts in short intervals}
In \eqref{sg:eq:core} write
$L_*=\max(\{L_j:L_j\ge x^{-5}\}\cup\{0\})$.
For each row let $l_i=1$ on unprotected rows and
$l_i=\max_{j:\,i\in\mathcal J_j}r_{ji}$ on protected rows.
Weights in this definition are taken over all groups
containing a row, including those in which $r_{ji}=1$.
Put
\begin{equation}\label{sg:eq:Jstar}
           \mathcal J_*=J+P^{1120} L_*+D^{-2}E_++E_-/v .
\end{equation}

\begin{lem}\label{sg:le:occ}
Up to relative error $O(P^{-1000})$ per actual cell
at fixed $t$ and absolute errors, simultaneously for
all \eqref{sg:eq:v} we have
\begin{align}
 \frac1{vK}\E_w\sum_{i\ {\rm saved}}l_i
                   &\ge P^{1125} L_* ,                 \label{sg:eq:saved}\\
 \frac1{vK}\left\|\sum_i l_i
    \big(\ind_{\{z_i>r\}}\rho_i(z_i)+
               \ind_{\{r-2v\le z_i\le r\}}\big)b_i b_i^\top
                              \right\|_{\HS}
                   &\le P^{-50}\mathcal J_* .                   \label{sg:eq:rawHS}
\end{align}
Also $\kappa\le\mathcal J_*\le D^2$.
\end{lem}
\begin{proof}
We use both directions of conditioning in
Subsection~\ref{sg:sec:observations}. At fixed $t$ test only
cells with $|t-t_p|\le P^{-62}/d$, necessary by \eqref{sg:eq:cell}.
Thus $z_i-z_i^p=x(t-t_p)b_i\cdot a$ is a deterministic
offset of size $O(P^{-62})$. Fix $r_0,v$ on their preliminary
grids and condition only on $B_j$, before imposing the actual
cell or rejection rank. The group
$\mathcal J_j$ is fixed. Define $I_i$ to test the interval
\[
  .92v\le z_i-r_0-v(\Delta_i/100+\kappa/1000)\le.93v .
\]
For $r_{ji}>0$ the conditional mean of $z_i$ before
any further observations has absolute value at most
$32\sigma_p\sqrt{\log P}+C P^{-62}$, by
\eqref{sg:eq:raw}. Assume $L_j\ge x^{-5}$ and project
the remaining standard Gaussian noise onto the
eigenspaces of $C_j$ with eigenvalues greater than
$\lambda=P^{-950} L_j$. Denote the projection by $\Pi$.
For $r_{ji}>0$ we have
\[
             \|\Pi b_i\|^2\le .1 P^{-710}
\]
since $\beta_{ji}\le .1$. Reveal the projected noise.
Except with probability $e^{-P^4}$ at least half of
$\sum r_{ji}\beta_{ji}$ is on rows where the revealed
displacement, in units of $\sigma_p$, has magnitude
at most one. This is the single row Gaussian tail and
Markov applied to fixed weights.

On the latter rows the remaining conditional probability
of $I_i=1$ is at least $P^{-530}v$. Indeed the remaining
standard deviation is $(1-O(P^{-710}))\sigma_p$,
and the normal density cost in the exponent on this
interval is at most $(512+o(1))\log P$. On every
row with $r_{ji}>0$ the probability of
$z_i\in[r_0-3v,r_0+2v]$ is at most $C P^{11}v$,
regardless of the revealed values. The standardized
residual directions $(I-\Pi)b_i/\|(I-\Pi)b_i\|$ on
these rows have matrix bound $2\lambda I$ with
weights $r_{ji}/K$, directly from \eqref{sg:eq:core}.

With weights $r_{ji}\beta_{ji}/K$ the same matrix
bound applies. By \eqref{sg:eq:beta} the conditional mean
of their sum on $I_i=1$ is at least
$cP^{1130} v L_j$. This exceeds $P^{75}\lambda$ for
large $D$, since $v\ge s/3$. Use \eqref{ey:bl} with
$t=-1$ to obtain
\[
       K^{-1}\sum_{i\in\mathcal J_j}r_{ji}\beta_{ji}I_i
                         \ge c'P^{1130} v L_j
\]
except with probability $e^{-P^4}$. On this interval
an integration set of $w$ of probability at least
$c\beta_{ji}$ yields \eqref{sg:eq:save}, since the
corresponding interval lies inside $[.9v,v]$. All
these rows have $z_i>r$ by \eqref{sg:eq:pre}. Use
$l_i\ge r_{ji}$ and the group attaining $L_*$
to deduce \eqref{sg:eq:saved}.

For the upper bound put
\[
   M_j^0=\frac1{vK}\sum_{\substack{i\in\mathcal J_j\\
                    r_0-3v\le z_i\le r_0+2v}}
                               r_{ji} b_i b_i^\top .
\]
With weights $r_{ji} b_i^\top C_j b_i/K$ the matrix
bound is $2P^{-2610}L_j^2 I$, using
\eqref{sg:eq:core}. The mean of their sum on this
interval, conditionally after the projection, is at
most $C P^{11} v L_j^2$. Use \eqref{ey:bl} with $t=1$
to conclude $\tr(M_j^0 C_j)\le P^{62} L_j^2$
except with probability $e^{-P^4}$. Since
$v M_j^0\preceq C_j$,
\begin{equation}\label{sg:eq:stageHS}
   \|M_j^0\|_{\HS}\le P^{1032} L_j .
\end{equation}
For $L_j<x^{-5}$ use instead the deterministic bound
$x^{-5}/v\le x^{-4}$. The estimates made conditionally
on $B_j$ allow a union over all $j,v,r_0$ before using
the soft weights of Subsection~\ref{sg:local}. The
exponential bounds in $P$ more than suffice, since
only fixed powers of $P$ occur in this union.

For the other conditioning direction fix $G$. The
actual $r,r_0$ are then determined for each $v$.
The two weights in parentheses in \eqref{sg:eq:rawHS}
are supported on $[r_0-3v,r_0+2v]$. Apart from at
most $Kx^{-200}$ rows by \eqref{sg:eq:hightail}, each
such row fails to belong to $\mathcal J_j$ with probability
at most $P^{-480}$ given $G$, by \eqref{sg:eq:pre},
\eqref{sg:eq:raw} and the reverse Gaussian law of
$z_{ji}^p$. The groups are formed independently
conditional on $G$. Thus the probability of missing
every group is at most $P^{-480m_*}$ per row.

In the matrix on the left of \eqref{sg:eq:rawHS}, temporarily
replace every $l_i$ by one and call the result $M_0$,
including the factor $1/(vK)$. Conditional on $G$
this is a fixed matrix. The expected squared
Hilbert--Schmidt norm of the submatrix on rows missing
all groups, apart from the exceptional rows, is at
most $P^{-480m_*}\|M_0\|_{\HS}^2$ by expanding in
the nonnegative terms $(b_i\cdot b_j)^2$. Markov
at relative norm $D^{-100}$ gives failure probability
$O(D^{-1000})$ including all $v$. The exceptional
rows cost $O(x^{-100})$ in norm. Denote the left
side of \eqref{sg:eq:rawHS} by $Z'$. Each protected row
and each other row belonging to a group has $l_i$
bounded by the sum of its group weights, so
\[
 Z'\le P^{1033} L_*+D^{-100}\|M_0\|_{\HS}+O(x^{-4}),
 \qquad \|M_0\|_{\HS}\le Z'+(E_++E_-)/v .
\]
These inequalities and \eqref{sg:eq:Jstar} imply
\eqref{sg:eq:rawHS} since $v^{-1}\le3P^{2000}$.
Finally \eqref{sg:eq:saved}, \eqref{sg:eq:envelope} and
\eqref{sg:eq:rounded} bound $\mathcal J_*$ by $C/v\le D^2$.
This proves the lemma. No conditioning on the
protected status of the rows was used.
\end{proof}

\subsection{A field with positive Gaussian divergence}\label{sg:sec:pressure}

We show that the lower bound \eqref{sg:eq:loss} forces
a gain in Gaussian volume. First we derive the
differential inequality at its exact lower endpoint.
The width integration in \eqref{sg:eq:density} will
leave room for the second-order error in a determinant.

At fixed $a,d,t,p,r_0,v$ use $z_i=z_i(G+t a)$ as a
function of the full $G$. The slopes are $x b_i$.
For a candidate lower endpoint $r$ satisfying
\eqref{sg:eq:pre}, put $a_i=1-\Delta_i/2$ and for each $w$
write $u,T_i$ as in \eqref{sg:eq:width}. Use the functions
\begin{align}
    \lambda_i(r,w)&=\frac{1-e^{-a_i(T_i-r)}}{a_i c_u},
                                                  \label{sg:eq:plat}\\
    R_i^0(r,z,w)&=\lambda_i(r,w)
           \min\left(1,\frac{e^{a_i(z-r)_+}-1}
                                    {e^{a_i(T_i-r)}-1}\right).
                                                  \label{sg:eq:Green}
\end{align}
The plateau $\lambda_i$ lies between $1/2$ and $2$.
With the prime denoting derivative in $z$ we have
\begin{equation}\label{sg:eq:identity}
    (R_i^0)'-a_i R_i^0=
        \frac{\ind_{\{r<z<T_i\}}-
             (1-e^{-a_i(T_i-r)})\ind_{\{z>r\}}}{c_u}.
\end{equation}
On $r<z<T_i$ the derivative is
$e^{-a_i(T_i-z)}/c_u\asymp1/v$, and it vanishes
elsewhere. All differential statements will be used
almost everywhere for the fixed finite parameter grids.

We make two changes. First, keep the plateau at
$\lambda_i(r_0,w)$ when varying the lower endpoint.
For $r_0\le r'\le r$ set
\begin{equation}\label{sg:eq:frozen}
       R_i(r',z)=\E_w\left[\frac{\lambda_i(r_0,w)}
                   {\lambda_i(r',w)} R_i^0(r',z,w)\right] .
\end{equation}
Here $R_i^0(r',z,w)$ also uses $u=r_0+w-r'$.
Second, subtract the common function
\begin{equation}\label{sg:eq:taper}
        T(z)=100 A\min\{(z-1)_+/x^2,6 A^{-4}\}.
\end{equation}
We use the field and selected part of its positive
derivative
\begin{align}
 V_r(G)&=\frac1{xK}\sum_{i\in\mathcal I_p}
                      (R_i(r,z_i)-T(z_i))b_i,\label{sg:eq:V}\\
 M_f(G)&=\frac1K\sum_{i\in\mathcal I_p}
                  l_i R_i'(r,z_i)b_i b_i^\top.
                                                    \label{sg:eq:Mf}
\end{align}
The field is deterministic given $a,d,t,p,r,r_0,v$
and does not use the observations. The matrix $M_f$,
unlike the field, can depend on the observations.
The coefficients $R_i(r,z)-T(z)$ are nonnegative
and bounded by two since $T$ begins above all the
strip endpoints and is $O(A^{-3})$.

\begin{lem}\label{sg:le:pressure}
On the retained points obeying \eqref{sg:eq:loss},
\begin{align}
   \|M_f\|_{\HS}&\le P^{-40}\mathcal J_*,&
           \tr M_f-G\cdot V_r &\ge c\mathcal J_* ,            \label{sg:eq:gain}\\
   \Xi:=K^{-1}\sum_{i\in\mathcal I_p}
          (1-b_i\cdot G/x)(R_i(r,z_i)-T(z_i))
                    &\le C J .                      \label{sg:eq:Xi}
\end{align}
\end{lem}
\begin{proof}
The norm bound follows from \eqref{sg:eq:rawHS} since
$0\le R_i'(r,z)\le C\rho_i(z)/v$ for $z>r$. For
\eqref{sg:eq:Xi} use $1-b_i\cdot G/x\le C\Delta_i$ on
$z_i>r$ by \eqref{sg:eq:raw} and \eqref{sg:eq:margin}.

For the divergence estimate begin with $R_i^0$ before
freezing, and keep the subtraction in \eqref{sg:eq:V}.
Write $\gamma_i=b_i\cdot G/x$ and suppress arguments
$(r,z_i,w)$. For each $w$, by \eqref{sg:eq:identity},
\begin{align}
 &\frac1K\sum_i\big(l_i (R_i^0)'-\gamma_i(R_i^0-T(z_i))\big)
 \notag\\
 &\quad=\frac{n(w)}{Kc_u}
       -\frac1K\sum_{z_i>r}\frac{1-e^{-a_i(T_i-r)}}{c_u}
       +\frac1K\sum_i\big((a_i-\gamma_i)R_i^0+\gamma_i T(z_i)\big)
                                                     \notag\\
 &\qquad\quad
       +\frac1K\sum_{i\ {\rm saved}}
          \big(1/c_u-(R_i^0)'+l_i(R_i^0)'\big).
                                                     \label{sg:eq:trace}
\end{align}
All sums are on $\mathcal I_p$. An unsaved strip row was
unprotected, so has $l_i=1$. On a saved row the
first difference in the last line is nonnegative.
Averaging $l_i(R_i^0)'$ there gives a contribution
at least $cP^{1125}L_*$ by \eqref{sg:eq:saved}.

On protected rows the remaining difference in the
last line also gives a gain. For each $z>r$,
\begin{equation}\label{sg:eq:averaged}
  \E_w\frac{(T_i(w)-z)_+}{v}
                 \ge c D^{-2}\rho_i(z)-e^{-c'D^2}.
\end{equation}
Indeed for the upper endpoint distribution the tail
in \eqref{sg:eq:density} has decay length $v/D^2$.
Starting within this tail, before its last two decay
lengths, integrate over the next two lengths. The
contribution is at least a constant times $D^{-2}$
times the remaining probability. On the last two
lengths the latter probability is $O(e^{-c'D^2})$.
Starting in the flat part, if its remaining length is
at least $v/D^2$ use that interval and compare its
mass with that of the tail. Otherwise use the first
two lengths in the tail. Starting still lower only
increases the integral. On a strip row
\[
        1/c_u-(R_i^0)'=(1-e^{-a_i(T_i-z_i)})/c_u
                                \ge c(T_i-z_i)/v .
\]
Every protected strip row is saved. Thus
\eqref{sg:eq:averaged} gives a further $cD^{-2}E_+-o(\kappa)$
in the last line of \eqref{sg:eq:trace}, since there are
$O(K)$ positive rows and $\log x=O(D)$.

For the first two terms of \eqref{sg:eq:trace} use
\eqref{sg:eq:loss} and
\[
 a_i(T_i-r)\le(1-.46\Delta_i)u,\qquad
          (1-e^{-a_i(T_i-r)})/c_u\le1-.3\Delta_i .
\]
These follow from $u\ge.89v$, $\kappa\le\Delta_i/2$
and $v=o(1)$. By \eqref{sg:eq:rounded} their combined
contribution after averaging is at least
\begin{equation}\label{sg:eq:first}
   c\left(E_-/v+\kappa+
                 K^{-1}\sum_{z_i>r}\Delta_i\right)
                     -O(P^{-1800}J+x^{-2}).
\end{equation}
Indeed if at least $k/2$ terms remain in this sum,
half of the gain from their margins supplies the
$\kappa$ term. With fewer terms the difference in
counts supplies it directly.

We estimate the scalar sum in the second line of
\eqref{sg:eq:trace}. Only $z_i>r$ contribute. By
\eqref{sg:eq:raw} and the clipping of $1-m_i$,
\[
 a_i-\gamma_i\ge
          -(z_i)_+/x^2-O(x^{-2})-(\gamma_i-1+4\kappa)_+ .
\]
For the lower clip use $a_i=1-\kappa$, and otherwise
$a_i\ge m_i$. When $\gamma_i\ge .3$, adding
$\gamma_i T(z_i)$ thus leaves at least
\[
   A(z_i)_+/x^2-O(A/x^2)-2(\gamma_i-1+4\kappa)_+
\]
up to the tails at $z_i>4x^2 A^{-4}$. When
$\gamma_i<.3$ the scalar summand is nonnegative,
since $a_i\ge.55$ and $T\le R_i^0$. For $z_i>1$
in this case it is at least an absolute positive
constant by the plateau bound, and so also pays
$A(z_i)_+/x^2$ up to the same tails. By
\eqref{sg:eq:large}, \eqref{sg:eq:drift} and the row count,
all the errors cost $o(\kappa)$, including the
contribution to $L$ from $0<z_i\le r$. This proves
a lower bound $L-\kappa-o(\kappa)$ for the normalized
scalar sum.

Finally freezing the plateau changes \eqref{sg:eq:trace}
by $o(J)$. For clarity, on the range of $r'$ in
\eqref{sg:eq:frozen},
\begin{equation}\label{sg:eq:plateau}
           |\partial_{r'}\lambda_i(r',w)|
                               \le C\Delta_i/v .
\end{equation}
To see this divide numerator and denominator in
\eqref{sg:eq:plat} by $v$. With the variables $u/v$,
$a_i$, $(T_i-r'-u)/v$ and $v$, the quotient is
smooth with bounded derivatives down to $v=0$ on
the indicated compact ranges. When the second and
third variables are $1,0$ it equals one for every
$u/v$. The derivative in $u/v$ is therefore bounded
by $C(\Delta_i+\kappa)$. This proves
\eqref{sg:eq:plateau}. By \eqref{sg:eq:pre} the relative
change in the ramp and its $z$-derivative is at most
$C P^{-10000}\Delta_i$. With \eqref{sg:eq:hightail}
the error costs at most
$C P^{-10000}(1+1/v)J+O(x^{-100})$ after normalization.
Combining with \eqref{sg:eq:first} and both savings gives
\eqref{sg:eq:gain}.
\end{proof}

\subsection{Changing the lower endpoint}\label{sg:sec:fine}

For the Gaussian volume estimate at \eqref{sg:eq:gain}
there are too many possible values of $r$ if one uses
the same error bound separately for each. We compare
the exact endpoint with a coarser one, by a change of
variables using a small signed difference of fields.

Use a dyadic upper bound $\Lambda$ with
\begin{equation}\label{sg:eq:Lambda}
 \Psi\le\Lambda<2\Psi,\qquad
        \Psi=\max(\mathcal J_*,\|V_r\|),\qquad
       x^{-2}\le\Lambda\le D^3 .
\end{equation}
The last range follows from $\mathcal J_*\ge\kappa$, the upper
bound in Lemma~\ref{sg:le:occ} and \eqref{sg:eq:rounded}.
Take $\bar r$ by rounding $r$ down on a grid based at
$r_0$ with spacing $vD^{-50000}$. In particular
\begin{equation}\label{sg:eq:gapmesh}
      r_0\le\bar r\le r,\qquad \alpha=(r-\bar r)/v\le D^{-50000}.
\end{equation}
Write $V_c=V_{\bar r}$, formed as in \eqref{sg:eq:V} with
\eqref{sg:eq:frozen}, with the same upper endpoints
and taper.

\begin{lem}\label{sg:le:fine}
Except for absolute errors and relative errors
$O(D^{-100})$ at each actual cell and $t$, for
all $v$ on the retained points there is a matrix
$M_c$ with
\begin{align}
  \|V_c-V_r\|&\le D^{-5}\Lambda,\notag\\
  0\preceq M_c&\preceq K^{-1}\sum_{i\in\mathcal I_p}
                  R'_i(\bar r,z_i)b_i b_i^\top,
       \qquad \|M_c\|_{\HS}\le P^{-10}\Lambda,\label{sg:eq:minor}\\
    \tr M_c-G\cdot V_c&\ge
            \tr M_f-G\cdot V_r-D^{-1}\Lambda .\notag
\end{align}
The map using $V_c$ will only need the existence of
$M_c$ at the source point.
\end{lem}

\begin{proof}
Fix $t,p,v,r_0,\Lambda$, using all rows of $\mathcal I_p$.
Put $\nu=1/(vK)$ and
\[
    M=\nu\sum_{z_i\ge r_0-v}\rho_i(z_i)b_i b_i^\top .
\]
By \eqref{sg:eq:rawHS}, \eqref{sg:eq:Jstar} and
\eqref{sg:eq:pre} at every tested point we have
\begin{equation}\label{sg:eq:full}
 \begin{gathered}
  \|M\|_{\HS}\le D^{10}\Lambda,\qquad  \tr M\le D^{10},\\
  \nu\sum_{z_i>r}(1-l_i)\rho_i(z_i)\le D^{10}\Lambda .
 \end{gathered}
\end{equation}
For the first bound, rows in $[r_0-v,r]$ are in
$[r-2v,r]$. Use \eqref{sg:eq:rawHS} with the weights
$l_i$ and bound the additional trace by
$(E_++E_-)/v$. The second bound uses
\eqref{sg:eq:envelope}, and the last uses $E_+/v$.

Let $D_i(z)=R_i(r,z)-R_i(\bar r,z)$. Then
\begin{align}
 |D_i(z)|&\le C\alpha\rho_i(z)\ind_{\{z>\bar r\}},\notag\\
 |D_i'(z)|&\le
 \begin{cases}
 C\alpha\rho_i(z)/v,& z>r,\\
 C/v,& \bar r<z<r,\\
 0,&z<\bar r .
 \end{cases}                                               \label{sg:eq:diff}
\end{align}
Before averaging in $w$ the normalized ramp in
\eqref{sg:eq:frozen} has a constant plateau independent
of the lower endpoint. The difference and its
derivative vanish above $T_i(w)$. On the common
interior of the two ramps use their explicit quotients
in \eqref{sg:eq:Green}, with the distances divided by
$v$. The derivatives in the scaled variables are
bounded since $(T_i-r)/v\ge.89$, also at $v=0$ by
continuity. This gives \eqref{sg:eq:diff}, using just
the Lipschitz bound $C/v$ on the gap. In particular
\[
   \|V_r-V_c\|\le \frac{C\alpha v}x
        \sqrt{\tr M\,\|M\|_{\operatorname{op}}}=o(D^{-10}\Lambda)
\]
by Cauchy tested against unit vectors and
$\Lambda\ge x^{-2}$.

\subsubsection*{Small intervals after a further observation}
Independently of all observations so far draw a standard
Gaussian $Z_0$ and put
\[
      \widetilde G=G+\theta Z_0/x,\qquad
      \theta=vD^{-2},\qquad
      \widetilde z_i=z_i(\widetilde G+t a).
\]
Let $\psi$ equal one on $[-v/4,v/4]$, zero outside
$[-v/3,v/3]$ and be linear on the two remaining
intervals. Set
\begin{align}
  M_0&=\nu\sum_{|\widetilde z_i-r_0|\le v/3} b_i b_i^\top,
       &M_1&=\nu\sum_i\psi(\widetilde z_i-r_0)b_i b_i^\top,
                                                            \notag\\
  b_*&=\Lambda D^{-10000},&
       p_i&=(1-b_i^\top M_1 b_i/b_*)_+ .
                                                       \label{sg:eq:aux}
\end{align}
Given $G$ obeying the count bounds, outside probability
$e^{-cD^4}$ we have
\begin{equation}\label{sg:eq:cover}
 \begin{aligned}
 |\widetilde z_i-r_0|\le v/3&\ \Longrightarrow\
                           |z_i-r_0|\le v/2,\\
 |z_i-r_0|\le v/6&\ \Longrightarrow\
                          \psi(\widetilde z_i-r_0)=1
 \end{aligned}
\end{equation}
up to $\nu$ times the number of exceptions at most
$x^{-100}$. For $z_i\ge-1$ this follows by the Gaussian
tail and Markov on the $O(K)$ rows. Below $-1$ use
\eqref{sg:eq:envelope} in unit intervals down to $-x^2/3$,
with a Gaussian cost $\exp(-c z_i^2/\theta^2)$ per row.
Below that use \eqref{sg:eq:card}. Thus by
\eqref{sg:eq:full}, since $\rho_i=1$ on the first target
interval, $\|M_0\|_{\HS}\le 2D^{10}\Lambda$.

Condition instead on $\widetilde G$, ignoring the earlier
observations. On the event $\|M_0\|_{\HS}\le2D^{10}\Lambda$,
which is fixed by this conditioning, use the weights
and matrix
\[
  w_i=\nu\psi(\widetilde z_i-r_0)p_i,\quad
  M'=\sum_i w_i b_i b_i^\top,\qquad
                  c_i=w_i b_i^\top M'b_i .
\]
Then $0\le c_i\le b_* w_i$ since $M'\preceq M_1$ and
$p_i>0$ implies $b_i^\top M_1 b_i\le b_*$. Also
$\sum_i c_i=\|M'\|_{\HS}^2$. Any interval $I$ satisfies
$\|\sum_{z_i\in I} w_i b_i b_i^\top\|_{\HS}^2
\le\sum_{z_i\in I}c_i$ by positive semidefinite order.
For rows with $|b_i\cdot b_j|\le1/2$ the conditional
standard deviation of $z_i-z_j$ is at least $c\theta$.
For the remaining pairs use
$\sum_{|b_i\cdot b_j|>1/2}c_i c_j
       \le4 b_*^2\|M'\|_{\HS}^2$. Thus with
$u_0=vD^{-10000}$ we have
\begin{align*}
 \E\left[\sup_{|I|\le u_0}
       \left\|\sum_{z_i\in I}w_i b_i b_i^\top\right\|_{\HS}^4
                       \ \middle|\ \widetilde G\right]
 &\le\E\left[\sum_{ij}c_i c_j\ind_{\{|z_i-z_j|\le u_0\}}
                        \ \middle|\ \widetilde G\right]\\
 &\le C(u_0/\theta)\|M'\|_{\HS}^4+4 b_*^2\|M'\|_{\HS}^2 .
\end{align*}
Since $M'\preceq M_0$, Markov at norm $D^{-12}\Lambda$
costs $O(D^{-9800})$. Intersect with \eqref{sg:eq:cover}
and use the soft comparison of Subsection~\ref{sg:local}
for the new observation. Except for the resulting errors
we have, simultaneously for \emph{all} intervals $I$
of length at most $u_0$ within
$[r_0-v/6,r_0+v/6]$,
\begin{equation}\label{sg:eq:scan}
       \left\|\nu\sum_{z_i\in I}p_i b_i b_i^\top
                         \right\|_{\HS}\le 2D^{-12}\Lambda .
\end{equation}
There is no union over the fine positions in this step.

\subsubsection*{The signed comparison}
For a fixed $Z_0$ put
\begin{align*}
  U(G)&=\frac1{xK}\sum_i p_i D_i(z_i)b_i,\\
  M_c&=\frac1K\sum_{z_i>r}l_i R_i'(\bar r,z_i)b_i b_i^\top
       +\frac1K\sum_{\bar r<z_i\le r}p_i R_i'(\bar r,z_i)b_i b_i^\top.
\end{align*}
The second term of $M_c$ has norm $O(D^{-12}\Lambda)$
in Hilbert--Schmidt norm by \eqref{sg:eq:scan}. The first
differs from $M_f$ in this norm by
$O(\alpha\|M\|_{\HS})$ by \eqref{sg:eq:diff}. Thus
\eqref{sg:eq:gain} yields the matrix requirements of
\eqref{sg:eq:minor}. We also have
$\|U\|=o(D^{-10}\Lambda)$ by the norm estimate for
$V_r-V_c$, using $0\le p_i\le1$. In the following
estimates active means $z_i>\bar r$. Observe
\[
      \nu\sum_{\rm active} (1-p_i)\rho_i(z_i)
       \le\tr(M M_1)/b_*\le 2D^{10020}\Lambda .
\]
Consequently \eqref{sg:eq:diff} and \eqref{sg:eq:hightail}
imply
\begin{equation}\label{sg:eq:driftU}
          |G\cdot(U+V_c-V_r)|\le D^{-10}\Lambda .
\end{equation}

Differentiating $U$ with $Z_0$ fixed, the derivative
through the $p_i$ has nuclear norm at most
\begin{align}
 \frac{C\alpha}{b_*}\nu^2
     \sum_{\substack{i\ {\rm active}\\|\widetilde z_j-r_0|\le v/3}}
              \rho_i(z_i)(b_i\cdot b_j)^2
       &\le\frac{C\alpha}{b_*}\tr(M M_0)
                     =o(D^{-12}\Lambda) .               \label{sg:eq:NU}
\end{align}
Indeed $|\psi'|\le C/v$, the prefactor in $U$ is
$v\nu/x$, and the derivative is a sum of scalar
multiples of the matrices $b_i b_j^\top$ of nuclear
norm one. Holding $p_i$ fixed, the derivative in the
gap $\bar r<z_i<r$ is the negative of the second term
of $M_c$, and the derivative on $z_i>r$ has
Hilbert--Schmidt norm at most $C\alpha\|M\|_{\HS}$.
On this last set the error in the trace identity
using $l_i$ instead of $p_i$ is bounded by
\[
       C\alpha\nu\sum_{z_i>r}|p_i-l_i|\rho_i(z_i)
                                 =o(D^{-12}\Lambda)
\]
by \eqref{sg:eq:full} and the preceding bound on $1-p_i$.
Thus on the tested set
\begin{equation}\label{sg:eq:DU}
    \|\nabla U\|_{\HS}\le D^{-10}\Lambda,\qquad
        |\tr M_c+\operatorname{div} U-\tr M_f|\le D^{-10}\Lambda .
\end{equation}

For injectivity we need the Lipschitz bound between
two tested points, with the same $r,Z_0,\Lambda$ and the
other fixed parameters. Use a subscript $2$ for matrices
at the second point. In each product $p_iD_i$ first
consider the change in $D_i$, multiplied by $p_i$ at
one endpoint. If an endpoint is in
$(\bar r,r+u_0/2]$, take $p_i$ there and use the Lipschitz
bound $C/v$ for $D_i$. By \eqref{sg:eq:scan} at the two
points the sum of these terms in $U$ has Lipschitz
bound $C D^{-12}\Lambda$. Indeed the difference equals
a matrix times the displacement, with each scalar
slope bounded in absolute value by $C/v$ and the
two unsigned matrices controlled by \eqref{sg:eq:scan}.
Otherwise both endpoints are above $r$ or a transition
from at most $\bar r$ has length at least $u_0/2$, or
both values vanish. In the first case use
\eqref{sg:eq:diff} and monotonicity of $\rho_i$. In the
second use its amplitude bound at the active endpoint.
These terms have Lipschitz bound
\[
        C\alpha(v/u_0)\|M+M_2\|_{\operatorname{op}}=o(D^{-12}\Lambda) .
\]
The remaining difference in $p_i$, multiplied by
$D_i$ at the other endpoint, uses \eqref{sg:eq:NU} with
$M+M_2$ and $M_0+(M_0)_2$. Indeed a nonzero change
of $\psi$ requires one endpoint in its support,
and its Lipschitz bound is $C/v$. Thus $U$ on the
tested points has Lipschitz constant at most
$D^{-10}\Lambda$. This argument imposes no condition
on intermediate points.

Use the map $G\mapsto G+D^4 U(G)/\Lambda$. It is
injective on the indicated set. Where
$\operatorname{div} U-G\cdot U>D^{-2}\Lambda$, its log Gaussian
volume ratio is at least $D^2-o(1)$ by \eqref{sg:eq:DU}
and the norm bound for $U$. Indeed
$\log\det(I+E)\ge\tr E-C\|E\|_{\HS}^2$ whenever
$\|E\|_{\operatorname{op}}\le1/2$, also for nonsymmetric $E$
by the power series and the trace norm bound on
$E^2$. Thus the probability of this exception in the
ordinary law is at most $e^{-D^2/2}$. This estimate
can be summed over the exact fine grid, of cardinality
$O(x^2+1)$, and all the preceding grids.
Outside it \eqref{sg:eq:DU} and \eqref{sg:eq:driftU} give
the last inequality in \eqref{sg:eq:minor}.

Integrate out $Z_0$. The conclusion only asks for the
existence of $M_c$ at a point. A failure of that
conclusion therefore fails for every $Z_0$ and is
bounded by the joint errors. In the change of variables
we used the deterministic bounds \eqref{sg:eq:full},
\eqref{sg:eq:cover}, \eqref{sg:eq:scan} and the count and
projection bounds. The map did not use any earlier noisy
observation. In particular its exception can be charged
in the ordinary law even if $l_i$ and $\mathcal J_*$ depend on
those observations. The relative error from
\eqref{sg:eq:scan} is $O(D^{-4900})$ per preliminary
choice after changing the weight. The number of such
choices, including $v,r_0$ and the dyadic $\Lambda$,
is at most $D^3$ for large $D$. This proves
Lemma~\ref{sg:le:fine}.
\end{proof}

\subsection{Gaussian volume at the coarser endpoint}\label{sg:sec:volume}

At a candidate violation of the desired upper bound
on ${\widehat x}(\widetilde W)$ we now have \eqref{sg:eq:gain}
and \eqref{sg:eq:minor}. Use
\[
                   G'=G+\mathsf t V_c(G)
\]
for a positive time $\mathsf t$. The time will depend
only on $\Lambda$ and fixed constants. In particular
this map does not use the exact endpoint $r$. For the
fixed coarse parameters $a,d,t,p,v,r_0,\bar r,\Lambda$
its definition uses only the ordinary scores in
the cell, the deterministic margins \eqref{sg:eq:margin}
and the averaged functions of Subsection~\ref{sg:sec:pressure}.

We will take $\mathsf t\Lambda=O(P^2)$. On points with
at most $C K$ rows in $\mathcal I_p$ above $z_i=-1$, the map
is injective. Indeed the part of the field without
$T$ is monotone as a sum of increasing functions
times their loading vectors. The Lipschitz constant
of the subtracted part on these points is $O(A/x^2)$,
since a contributing row is counted at one endpoint.
Now $\mathsf t A/x^2\lesssim P^2 A/D=o(1)$. The negative
derivative has nuclear norm at most $C A/x^2$ there
and $I+\mathsf t\nabla V_c\succeq I/2$. In particular,
letting $\operatorname{Jac}_\gamma$ denote determinant times the
ratio of image and source Gaussian densities,
\begin{equation}\label{sg:eq:logjac}
 \begin{aligned}
  \log\operatorname{Jac}_\gamma(G\mapsto G')\ge{}&
  \mathsf t\left(c\mathcal J_*-D^{-1}\Lambda-C A/x^2\right)\\
   &-\tfrac12\mathsf t^2
                    \left(P^{-20}\Lambda^2+\|V_c\|^2\right).
 \end{aligned}
\end{equation}
For this, omitting the subtraction in the derivative
costs at most $C\mathsf t A/x^2$ in log determinant
by integrating its differential with the inverse
bounded by two. The remaining derivative dominates
$M_c$, so use $\log(1+u)\ge u-u^2/2$ for $u\ge0$
and \eqref{sg:eq:minor}. The count restriction follows
from \eqref{sg:eq:envelope} at all tested points.

\subsubsection{Large field}
Suppose $\|V_r\|\ge\Lambda/P$ and take
$\mathsf t=C_6 P^2/\Lambda$ for a sufficiently large
fixed $C_6$. Equation \eqref{sg:eq:logjac} gives
a lower bound $-O(P^4)$. At the image, with the
nonnegative coefficients $R_i^*=R_i(r,z_i)-T(z_i)$
still evaluated at the original point,
\[
 \frac1K\sum_i R_i^*(b_i\cdot G'/x-1)
   =-\Xi+\mathsf t V_r\cdot V_c\ge C_6\Lambda/4
\]
by \eqref{sg:eq:Xi}, \eqref{sg:eq:minor} and
\eqref{sg:eq:Lambda}. The coefficients are at most two
and supported on $O(K)$ rows. Hence this contradicts
\eqref{sg:eq:tail} at $G'$ since $\Lambda\ge\kappa$,
taking $C_6$ large after $C_1$. We can use the
estimate \eqref{sg:eq:tail} with failure probability
$e^{-2\mathfrak b D}$ by the initial choice of $C_1$.
Thus the large field case has absolute error cost.
No restriction on the marked coordinate at the image
was needed.

\subsubsection{An estimate just below the actual endpoint}
For $\|V_r\|<\Lambda/P$ we have
$\Lambda/2<\mathcal J_*\le\Lambda$. We will take
\begin{equation}\label{sg:eq:time}
            \mathsf t=(\log D)^2/\Lambda,\qquad
       \log\operatorname{Jac}_\gamma(G\mapsto G')\ge c(\log D)^2
\end{equation}
by \eqref{sg:eq:logjac} and \eqref{sg:eq:minor}. This suffices
for the number of coarse choices per cell. To preserve
the localization in $t$ across the blocks we first
establish
\begin{equation}\label{sg:eq:gapweight}
       K^{-1}\sum_{\bar r<z_i\le r}\Delta_i
                                         \le P^{1000}\Lambda
\end{equation}
outside relative errors $O(P^{-1000})$ per actual
cell and absolute errors.

Here is a proof uniform in the position of the gap.
Fix $p,t,v,r_0,\Lambda$ and put $b=r_0+vP^{-10000}$,
so the gap is within $[r_0,b]$. On a violation the
weights $l_i\Delta_i/K$ in this gap, restricted to
$|b_i\cdot G|\le4x$, have sum at least
$P^{1000}\Lambda/2$ by \eqref{sg:eq:hightail} and
$E_-\le v\mathcal J_*$. Their matrix $\sum_i(l_i\Delta_i/K)
b_i b_i^\top$ on the gap has operator norm at most
$\Lambda$ by \eqref{sg:eq:rawHS}, since the gap is
contained in $[r-2v,r]$.

Independently make one more observation
$G+\theta Z_1'/x$ with $\theta=vP^{-4}$ and $Z_1'$
standard Gaussian. Compute the posterior means of
the actual $z_i$ from this observation alone.
Given $G$ and the previous observations, each of
the indicated rows has probability at least an
absolute $c>0$ of posterior mean $\ge b+\theta/4$.
Indeed the error has standard deviation asymptotic
to $\theta$, mean $O(\theta^2)$ and initial distance
from $b$ at most $vP^{-10000}$. Thus with probability
at least $c/2$ at least a fraction $c/2$ of the
weight meets this test, by its first moment and the
bound by the total. The operator bound is preserved.

Condition now on the new observation alone. If possible
choose any weights $0\le w_i\le\Delta_i/K$ supported
on the resulting posterior means $\ge b+\theta/4$
with sum at least $c P^{1000}\Lambda/4$ and matrix
of operator norm at most $\Lambda$. They can be
chosen in advance for each possible support set.
Each supported row then has conditional probability
at least $1/2$ of $z_i>b$. The residual noise has
scalar covariance matrix, so \eqref{ey:bl} implies
that the weighted count above $b$ exceeds $\Lambda$
except with probability $O(e^{-c'P^{1000}})$.
But on the original violation its value is bounded
by $K^{-1}\sum_{z_i>r}\Delta_i\le J\le\Lambda$.
The soft conditional estimate of
Subsection~\ref{sg:local}, followed by the reverse
probability bound $c/2$, proves \eqref{sg:eq:gapweight}.
Only the preliminary choices and the dyadic scale
need to be summed, and we used no union over fine
or coarse positions inside $[r_0,b]$.

\subsubsection{A map independent of the true label}
At $W=G+t a$ use the field
\[
     V_0(W)=\frac1{xK}\sum_{i\in\mathcal I_p}
                  (R_{i0}(\bar r,z_i)-T(z_i))b_i .
\]
Here $R_{i0}$ uses \eqref{sg:eq:frozen} with
$\Delta_i$ replaced by zero, so $a_i$ is replaced
by one and the common shift $v\kappa/1000$ stays
in the upper endpoint. Thus the field depends on
$x,v,r_0,\bar r$ and the original affine scores. It
is independent of $a,t$ and of the observations. The
list $\mathcal I_p$ also depends only on $x$. Use
\begin{equation}\label{sg:eq:ordinary}
            W'=W+\mathsf t V_0(W),\qquad
            W_c=W+\mathsf t V_c(G)=G'+t a .
\end{equation}
The first map has the same injectivity and lower
derivative bound as at the start of this subsection.

From the averaging over $w$,
\begin{equation}\label{sg:eq:diff0}
   |R_i(\bar r,z)-R_{i0}(\bar r,z)|+
           v|R_i'(\bar r,z)-R_{i0}'(\bar r,z)|
                   \le C\Delta_i\ind_{\{z>\bar r\}}
\end{equation}
almost everywhere. In fact the scaled ramps and
their scaled derivatives on each common smooth
piece have bounded derivatives in $\Delta_i$ by
\eqref{sg:eq:plat}--\eqref{sg:eq:frozen}, with distances
measured in units of $v$. If $z$ lies between
the two upper endpoints use the uniform bounds on
both ramps and scaled derivatives. This happens
on a set of widths of probability at most
$C\Delta_i$ since the width density is $O(1/v)$.
The lower endpoint is the same in both ramps.

Equations \eqref{sg:eq:J}, \eqref{sg:eq:gapweight} and
\eqref{sg:eq:diff0} give
\begin{equation}\label{sg:eq:auxjac}
 x\|V_c-V_0\|+v\|\nabla V_c-\nabla V_0\|_{\mathrm{nuc}}
       +|W\cdot(V_c-V_0)|\le C P^{1000}\Lambda .
\end{equation}
The difference is evaluated at $G,W$, respectively.
For the drift use \eqref{sg:eq:hightail} in the original
sample. Put
$R_{ic}=R_i(\bar r,z_i)-T(z_i)$, nonnegative and supported
on $O(K)$ rows. Then
\begin{align}
   G\cdot V_c &\ge K^{-1}\sum_i R_{ic}-C P^{1000}\Lambda,
                                                        \label{sg:eq:lowG}\\
   W\cdot V_c &\le K^{-1}\sum_i R_{ic}+C\kappa .
                                                        \label{sg:eq:highW}
\end{align}
For the first inequality, $1-b_i\cdot G/x\le C\Delta_i$
on $z_i>\bar r$ by \eqref{sg:eq:raw}, and the new part of
the sum is covered by \eqref{sg:eq:gapweight}. For the
second use \eqref{sg:eq:tail} in the original law.
In particular $t\,a\cdot V_c\le C P^{1000}\Lambda$.

We compare the two log volume ratios. By
\eqref{sg:eq:auxjac} the difference between the log
determinants is bounded in absolute value by
$C\mathsf t P^{1000}\Lambda/v=o(D)$. Integrate
along the matrix segment, on which the inverses
have norm at most two. The squared displacement
terms differ by $o(1)$ since $\|V_c\|\le2\Lambda$
and $x$ exceeds every fixed power of $D$. Thus
\begin{equation}\label{sg:eq:both}
  \log\operatorname{Jac}_\gamma(W\mapsto W')
       \ge \log\operatorname{Jac}_\gamma(G\mapsto G')
                         -\mathsf t t\,a\cdot V_c-o(D)
       \ge -\mathsf t t\,a\cdot V_c-o(D)\ge -o(D)
\end{equation}
by \eqref{sg:eq:time} and \eqref{sg:eq:auxjac}. All errors
are uniform on the indicated points.

For each original map in \eqref{sg:eq:ordinary}, outside
absolute errors in the original law, we can require
on the count restriction
\[
      \log\operatorname{Jac}_\gamma(W\mapsto W')\le 2\mathfrak b D,\qquad
      H(W')\le 3\mathfrak b D
         \quad\text{if }\log\operatorname{Jac}_\gamma(W\mapsto W')\ge-D .
\]
Indeed the first exception has probability at most
$e^{-2\mathfrak b D}$ by injectivity. For the second use
\eqref{sg:weak} and multiply the image probability by
$e^D$. The number of maps has logarithm at most
$10(1+C_*)D$ for large $D$. There are $O(D)$ dyads,
$O(d^2)$ blocks per dyad, at most $P^{190}$ cells per
block, the choices in \eqref{sg:eq:v}, \eqref{sg:eq:pre},
$O(D^{50000})$ coarse endpoints per preliminary value
and $O(D)$ dyadic times. In particular no count of
the possible $a$ or continuum of possible $t$ enters
these tests. By \eqref{sg:eq:both} the upper Jacobian test gives
$-\mathsf t t\,a\cdot V_c\le2\mathfrak b D+o(D)$.
In the other direction \eqref{sg:eq:lowG}--\eqref{sg:eq:highW}
give $\mathsf t t\,a\cdot V_c\le C(\log D)^2P^{1000}$.
Thus, also using the test on $H(W')$,
\begin{equation}\label{sg:eq:shift}
      |\mathsf t t\,a\cdot V_c|\lesssim D,\qquad
      \log\sup_{d/3\le s'\le3d} \mathcal F_{s'}(W_c)\lesssim D .
\end{equation}
For the second assertion the logarithm has Lipschitz
constant at most $3d$, and
\eqref{sg:eq:auxjac} gives $d\|W'-W_c\|=o(D)$.

\subsubsection{The image still meets the localization bounds}
For every partner $U$ retained in \eqref{sg:eq:partners},
use \eqref{sg:eq:tail} at $W-X_U U$ as arranged in
Subsection~\ref{sg:sec:lists}. It gives
\[
        (W-X_U U)\cdot V_c
                    \le K^{-1}\sum_i R_{ic}+C\kappa .
\]
Combining with \eqref{sg:eq:lowG} and \eqref{sg:eq:shift}
shows
\[
 \mathsf t X_U U\cdot V_c
   =\mathsf t\left(G\cdot V_c+t a\cdot V_c
                        -(W-X_U U)\cdot V_c\right)\ge-CD .
\]
As $0<y\le X_U$, the contribution of this partner to
$\mathcal F_y$ at $W_c$ is at least $e^{-CD}$ times its
contribution at $W$. The old total contribution of
the retained partners is at least $c r_*/y$ by
\eqref{sg:eq:partners}. Thus the logarithm of the
restricted supremum in \eqref{sg:eq:B}, now evaluated
at $W_c$, is also bounded below by $-C'D$.
By \eqref{sg:eq:shift} and \eqref{sg:eq:coord} the scalar
$e'=a\cdot G'$ obeys $|e'|\le CD/d$. Writing
$g'=G'-e'a$ and using the Lipschitz bound in
\eqref{sg:eq:B} to replace $t+e'$ by the block endpoint
$t_0$ gives
\begin{equation}\label{sg:eq:image}
          |e'|\le C D/d,\qquad |B_a(g',t_0)|\le C D .
\end{equation}

At fixed $a,d,t$ and coarse parameters, the Gaussian
probability of the set on the right of the map, namely
\eqref{sg:eq:image}, is at most $C D p_\chi/d$, using
independence of the standard scalar and the residual.
This is a bound in the target Gaussian measure,
without assuming the transformed sample is standard.
Thus by \eqref{sg:eq:time} its preimages on the tested
points have probability at most
\[
                C e^{-c(\log D)^2}D p_\chi/d .
\]
The map is fixed even though the minor matrix,
the fine origin and the observations can vary
throughout this set. The number of coarse choices
per cell, including $v$ and the dyadic $\Lambda$, is
bounded by a fixed power of $D$. After summation the
result is less than $P^{-1000}p_\chi/d$ per cell
for sufficiently large $D$.

This proves that both sizes of field in
\eqref{sg:eq:Lambda} are excluded up to the stated costs.
Together with Lemma~\ref{sg:le:loss} it gives, at each
remaining point,
\begin{equation}\label{sg:eq:nocollision}
      {\widehat x}\big(W+(v/x)(h+A_*a)\big)\le y+2v/x
                          \qquad(v\text{ in }\eqref{sg:eq:v}).
\end{equation}

\subsection{Disjointness and summation}\label{sg:sec:packing}

We return to the measure in \eqref{sg:eq:price}.
Fix $a,d$ and a block, condition on all observations
\eqref{sg:eq:motion} and use \eqref{sg:eq:post}. Within one
class \eqref{sg:eq:classes} the vector $h$ is now fixed,
including the choice of a solution in
Subsection~\ref{sg:sec:direction}. In the remaining variables
$(t,Z)$ we use the $N$ translations
\begin{equation}\label{sg:eq:translations}
       (t,Z)\longmapsto
          (t+j s A_*/d,\ Z+j s h/\sigma_f)
                             \qquad (1\le j\le N).
\end{equation}
The images in $(t,G)$ coordinates use the same change
of $t$ and the displacement $j s h/d$ in $G$.
Require $|Z\cdot h|\le P\|h\|$ at the source, with
conditional failure probability at most $2e^{-P^2/2}$
before any further conditioning. Changing to the
weight $\chi_0$ by Subsection~\ref{sg:local} and summing
over the classes gives a relative error smaller than
$P^{-1000}$. On the retained points the ratio of image
to source density in $\dd t\,\gamma(\dd Z)$ is $1+o(1)$
uniformly in $j$. Indeed $Ns H_*/\sigma_f=O(P^{-149})$
by \eqref{sg:eq:motion}--\eqref{sg:eq:post}.

We claim the images for these $N$ choices of $j$ are
disjoint on the retained points of this block and class.
If two meet, take the source of the larger step and
use its actual cell. The other source has Gaussian
sample
\[
          \widetilde W=W+(v/x)(h+A_*a),\qquad
                  v=(j-j')s x/d,\quad j>j'.
\]
By the scalar restrictions on both sources and
\eqref{sg:eq:dyad},
\[
 {\widehat x}(\widetilde W)-{\widehat x}(W)
        \ge (j-j')s A_*/d-C(1+\log D)/d>2v/x .
\]
The last inequality holds since $s A_*=P^{10}$.
This contradicts \eqref{sg:eq:nocollision}. The use of
one motion for the entire class is essential here
because the actual cells may be different.

All these images have $t$ within $P^{50}/d$ of the
block. In their new $G$ coordinate they satisfy
\[
       |a\cdot G|\le2/d,\qquad
       |B_a(G-(a\cdot G)a,t_0)|\le C D .
\]
Indeed the change in $G$ is at most $P^{-160}/d$
and \eqref{sg:eq:soft} held at the source. For each
class the integrated source measure is therefore
bounded by $C/N$ times the measure of this enlarged
set. On integrating out the observations, the
Gaussian measure in its $G$ variable is at most
$C p_\chi/d$. The enlarged block has length at most
$C P^{60}/d$. Thus after the factor $d^2$ in
\eqref{sg:eq:price}, summing over classes and blocks costs
\[
       C\frac{1+\log D}{N}(P^{60}+D/r_*)
\]
for each used $a,d$, by the series estimate following
\eqref{sg:eq:softmass}. Summation over $\pi$ preserves
this bound up to a constant by \eqref{sg:eq:median}.

For clarity we collect the exceptional terms. We used
the original ceiling before \eqref{sg:eq:price}, including
for the deterministic label restrictions, the bounds
on very high rows and the tests on the ordinary maps
in \eqref{sg:eq:ordinary}. The dyad and terminal length
exclusions cost $o(1)+O(D^{3/5})$. The absolute errors
with the convention \eqref{sg:eq:bign} have total cost
$o(1)$. Their largest fine grid, in
Subsection~\ref{sg:sec:fine}, was paid with $e^{-D^2/2}$
before its union. The exceptional residual set in
\eqref{sg:eq:drift} was paid once using the length bound
at fixed $g$. The relative errors, summed within a
block over at most $P^{190}$ cells, are bounded by
$O(P^{-300})$ in the convention \eqref{sg:eq:relcost}.
The last bound in Subsection~\ref{sg:sec:volume} is of
the same integrated size by \eqref{sg:eq:softmass}.
The additional conditional error in
Lemma~\ref{sg:le:gates} can be handled first. At each
original tested $(t,G)$ use only the observations
satisfying this test, which have conditional
probability at least $1/2$. Thus an upper bound in
the enlarged space including these observations
only needs to be multiplied by two. All other exclusions
in that space were estimated before intersecting with
this test.

Altogether the expectation in \eqref{sg:claim} is
at most
\[
 C\left(1+D^{3/5}
   +\left(P^{-300}+\frac{1+\log D}{N}\right)
                                 (P^{60}+D/r_*)\right).
\]
With \eqref{sg:power} and \eqref{sg:eq:motion} this is
$O(D/P)$, proving Theorem~\ref{sg:main}.
\hfill$\square$

\section{Smoothing the counts at intermediate thresholds}\label{md:sec}
\begingroup
\providecommand{\mdbr}[1]{\left[#1\right]}
\providecommand{\cC}{\mathcal C}
\providecommand{\cI}{\mathcal I}
\providecommand{\cB}{\mathcal B}
\providecommand{\cJ}{\mathcal J}
\providecommand{\cA}{\mathcal A}

Assume at least one true label. Use the centered measures and
absolute maximum of Section~\ref{main:result}, so that
$\FDP\le q\pi_0|M_{\widehat x}|$ at finite ${\widehat x}$,
and write $M_{\rm all}$ for the same maximum on all signed rows
with their uniform probabilities and centered projections.
Put $M=1+M_*+M_{\rm all}+e^H$ and $\cC=\{M\le e^{2D}\}$.
By Lemma~\ref{bg:weak} applied to both signs,
\begin{equation}\label{md:weak}
           \Prob(M>v)\le C/v\quad(v>0),\qquad \E[\ind_\cC M]\le CD .
\end{equation}
Let $c_*=1/500000$, $C_*=10^{16}$,
$A=D^{c_*}$ and $\mathcal Y=[e^A,e^{C_*D}]$.

Use the following family of densities with respect to $\gamma$,
where $k$ is a width parameter unrelated to a testing rank,
\begin{equation}\label{md:kernel}
 \begin{gathered}
 \psi(u)=\tfrac14(1+|u|)e^{-|u|},\qquad
 \lambda=k/t,\qquad u_U=(X_U-t)/\lambda,\\
 L_k(t)=\sum_U L_{k,U}(t),\qquad
 L_{k,U}(t)=\pi_U\frac{\sqrt{2\pi}}{\lambda}e^{X_U^2/2}\psi(u_U),
 \qquad L(t)=L_{D^{50}}(t).
 \end{gathered}
\end{equation}
The kernel changes just one coordinate in each component, to the
law of $t+\lambda u$ with $u$ of density $\psi$.
For every fixed integer $j\ge0$, uniformly on $\mathcal Y$
and for $1\le k\le2D^{50}$,
\begin{equation}\label{md:mom}
              \sum_U L_{k,U}(t)(1+|u_U|^j)\le C_j M_* .
\end{equation}
This holds also on enlarging the strength range by factors $1/4,4$.
Indeed, on each half-axis use the scalar kernel with moment factor
at zero plus the integral of its absolute derivative against the
empirical tail $M_*Q(|x|)$. The term at zero is bounded.
Using $Q(|x|)e^{x^2/2}\lesssim 1/(1+|x|)$, the integral divided
by $M_*$ is bounded by
\[
 C_j\int_\RR (1+|u|^{j+2})e^{-|u|/2}
          \left(1+\frac{1}{\lambda(1+|t+\lambda u|)}\right)\dd u
 \lesssim_j1 .
\]
Split at $|u|=t/(2\lambda)$ and use $t\lambda\ge1$.

\begin{prop}\label{md:main}
Uniformly along sequences with $D\to\infty$, for any $b_D=o(D)$,
\[
             \E[\FDP\,\ind_{\{{\widehat x}\le e^{b_D}\}}]=o(qD).
\]
\end{prop}

\begin{prop}\label{md:levels}
Suppose $E\subseteq\{{\widehat x}\in\mathcal Y\}$ has
$\E[\FDP\,\ind_E]\ge a_* qD$ with $a_*>0$ fixed.
For all sufficiently large $D$ there are disjoint subsets $E_a$ of $E$,
indexed by integers $a$, with constants $c_1,c_2>0$, $C<\infty$
depending only on $a_*$, such that
\begin{equation}\label{md:shells}
 \begin{gathered}
   c_1D\le a\le(1-c_1)D,\qquad
                       \sum_a e^a\gamma(E_a)\ge c_2D ,\\
   M\le C e^a,\qquad L({\widehat x})\ge e^a/C\qquad\text{on }E_a .
 \end{gathered}
\end{equation}
The lower bound on $L({\widehat x})$ holds also if its bandwidth is multiplied
by any factor in $[1/2,2]$, with an enlarged constant.
\end{prop}

We first obtain a positive fraction of the level at a fixed width.
An integrated derivative bound allows successive convolutions up to
$k=D^{50}$. A maximal inequality on shorter ranges then proves
Proposition~\ref{md:main}.

\subsection{Comparing the empirical mass with a fixed width}

Let $r_*=D^{-5\cdot10^{-12}}$ as in \eqref{sg:power}. For
$y\in\mathcal Y$ retain the part $\nu_y$ of $M_y$ on labels with
\[
             M_y\{V: U\cdot V\ge r_*\}<r_* .
\]
By Theorem~\ref{sg:main}, on $\cC$ the expected discarded mass
at the selected height in $\mathcal Y$ is $o(D)$. Under the
hypothesis of Proposition~\ref{md:levels}, $\pi_0$ is bounded
below by a positive constant, since integrating \eqref{md:weak}
bounds $\E\min(1,q\pi_0M)$ by
$C q\pi_0(1+D+\log(1/\pi_0))$. Off $\cC$ the cost in expected
proportion is $O(q^2)$. Hence
\[
 \E[\ind_{E\cap\cC}\min(1,q|\nu_{\widehat x}|)]\ge (a_*-o(1))qD .
\]
Assign the integer $a=\lfloor\log|\nu_{\widehat x}|\rfloor$ where the
mass is positive. By \eqref{md:weak} the cost outside
$c_1D\le a\le(1-c_1)D$ is $O(q(1+c_1D))$, integrating the tail
on the two omitted ranges and using $|\nu_{\widehat x}|\le M$.
On these levels requiring $M\le C_0 e^a$ costs $O(qD/C_0)$
by the same bound separately at each integer. Thus choosing
$c_1$ small and $C_0$ large leaves disjoint sets $E_a^0$ with
\[
 \sum_a e^a\gamma(E_a^0)\ge cD,\qquad
 e^a\le|\nu_{\widehat x}|\le e^{a+1},\quad M\le C_0 e^a\quad\text{on }E_a^0
\]
for some $c>0$.

\paragraph{A dimension bound from the unmarked labels.}
For each unit vector $v$, the mass $p$ under $\nu_y$ of
$U\cdot v>2\sqrt{r_*}$ satisfies $4r_* p^2\le r_*p^2+r_*p$.
Indeed square the vector integral over the cap, using the inner
product bound $r_*$ except on pairs of total mass at most $r_*p$.
Consequently, for every orthogonal projection $\Pi$ of rank at
most $C'D$ for any fixed $C'$,
\begin{equation}\label{md:rank}
              \nu_y\{U:\|\Pi U\|>1/2\}\le e^{o(D)}.
\end{equation}
If the rank is positive, a uniform unit $v$ in its range hits
the displayed cap test for each such $U$ with probability at least
$c\exp(-C(1+r_*\operatorname{rank}\Pi))=e^{-o(D)}$. To see this
normalize a standard Gaussian in that space, taking the component
along $\Pi U$ above $1+10\sqrt{r_*\operatorname{rank}\Pi}$ and the
squared perpendicular length at most twice the rank. Average the
cap bound. This deduction is deterministic and permits arbitrary
selection of $\Pi$.

\paragraph{Conditioning on a noisy observation.}
For all sufficiently large fixed $k$, there is an absolute
$c_2'>0$, independent of $k$, such that
\begin{equation}\label{md:fixed}
       \sum_a e^a\gamma\{W\in E_a^0:L_k({\widehat x})<c_2' e^a\}=o(1).
\end{equation}
Use deterministic cells $z\le y\le z+z^{-20}$ covering $\mathcal Y$
with endpoints in its factor-two enlargement. Starting at $e^A$
and taking successive intervals of this length uses $e^{O(D)}$ cells.
It suffices to obtain any prescribed exponential error $e^{-C_3D}$
per cell and level before weighting. In a cell put
\[
 B=e^a,\qquad t_U=z(X_U-z),\qquad w_U=\pi_U/Q(z).
\]
The weights in $\nu_y$ are $(1+O(z^{-19}))w_U$ on the support.
With a fixed sufficiently large $H_0$ after $C_0$, labels on this
support with $0\le t_U\le H_0$ have total $w_U$ at least $.8B$.
Indeed the upper tail costs at most $C_0B e^{-H_0}$ in these units
by \eqref{bg:mills}.

Take $k>2H_0$ fixed and represent $W$ using independent standard
Gaussian vectors $G,Z$ as
\[
 W=\sqrt{1-k^2/z^2}\,G+(k/z) Z,\qquad
 h_U=z(\sqrt{1-k^2/z^2}\,U\cdot G-z),\qquad t_U=h_U+k U\cdot Z .
\]
Given $W$, $h_U$ has mean $t_U-k^2 X_U/z$ and standard deviation
at most $k$. For large fixed $H_1$ after $k$ form the list
$\cJ=\{U:|h_U|\le H_1\}$ from $G$ alone.
Conditionally at each $W\in E_a^0$ in this cell, with probability
at least $1/2$ the list retains at least $.6B$ of the preceding
weight and $\sum_{\cJ}w_U\le C_4 B$ for a fixed $C_4$.
For retention use normal tails and Markov. For the size bound,
the conditional first moment is $O_{k,H_1}(M_*)$. Positive $t_U$
cost at most $M_*$. For $-j\le t_U<-j+1$ down to $-z^2/2$ pay
$C e^{2j} M_*$ in total weights and multiply by
$O_{k,H_1}(e^{-c_k j^2})$. Below $-z^2/2$ the full weight $1/Q(z)$
is absorbed by $e^{-c_k z^4}$. Apply Markov again.

Given $G$ with the list size bound, let $\Pi$ project onto
eigenvalues greater than $\eta/D$ of
$\sum_{\cJ}(w_U/B)UU^\top$ for a small fixed $\eta>0$ chosen last.
Its rank is at most $C_4 D/\eta$. Keep
$\cJ'=\{U\in\cJ:\|\Pi U\|\le1/2\}$.
Only $o(B)$ of the original retained mass is removed, by
\eqref{md:rank} and $a\ge c_1D$.
Condition further on $\Pi Z$. The conditional densities $p_U$
of $t_U$ on $\cJ'$ are normal with variances in $[3k^2/4,k^2]$.
For any fixed bounded Borel function $l$, the sum
\[
                   \sum_{\cJ'} (w_U/B) l(t_U)
\]
is within $.01$ of its conditional mean except with probability
$2\exp(-cD/(\eta C_4\|l\|_\infty^2))$. Indeed the remaining
standardized directions
$(\mathrm{Id}-\Pi)U/\|(\mathrm{Id}-\Pi)U\|$ satisfy the matrix
bound of \eqref{ey:bl} with weights $w_U/B$ and $A=2\eta/D$.
The proof of \eqref{ey:bl} bounds exponential moments also for
bounded functions by the product of their one-dimensional moments
with exponents $w_U/(BA)$, using the same normalization by $A$
in the sum. For each centered variable the log moment at argument
$t$ is at most $C t^2\|l\|_\infty^2$, by bounding the tilted variance
in its second derivative. Optimize the exponential bound for
both signs. The error can beat any prescribed exponential rate for
our two fixed functions by choosing $\eta$ sufficiently small.

\paragraph{One side of the conditional density.}
Define
\[
                 h(t)=\sum_{\cJ'}(w_U/B)e^t p_U(t).
\]
On the retention event use the preceding comparison first with
$l=\ind_{[0,H_0]}$. It gives
$\int_0^{H_0} e^{-t}h(t)\dd t\ge .5$ for large $D$, so there
is $t_0\in[0,H_0]$ with $h(t_0)\ge .5$.
By the variance bounds $\log h(t)+(t-t_0)^2/k^2$ is convex.
Indeed the corresponding statement holds for each summand and
positive sums preserve log convexity. On one side of $t_0$ this
function stays at least its value at $t_0$. Hence $h\ge1/(2e)$
on an interval of length $k$ within $[-2k,2k]$.
The second comparison, with $l(t)=e^t\ind_{\{|t|\le 2k\}}/k$,
gives
\[
 \sum_{\cJ'}(w_U/B)e^{t_U}\ind_{\{|t_U|\le 2k\}}/k\ge .1 .
\]
On this interval of possible $t_U$, the summand $L_{k,U}(z)$
is $(1+o(1))w_U e^{t_U}\psi(t_U/k)/k$ by \eqref{bg:mills}.
Thus $L_k(z)\ge c B$ with $c>0$ absolute.
Replacing $z$ by ${\widehat x}$ costs $o(B)$ by \eqref{md:mom},
since $|(\log\psi)'|\le1$ and each log bandwidth derivative
multiplies the kernel by at most $1+|u_U|$ in absolute value.
Any failure at $W$ retains the required conditions on $G$ with
conditional probability at least $1/2$, and then one of the two
comparisons must fail. Their unconditional bounds, with the
rate chosen to sum the meshes, prove \eqref{md:fixed}.

\subsection{Increasing the width}\label{md:smooth}

Let $t$ range over $\mathcal Y$ enlarged by factors $1/4,4$,
$s=\log t$, and let $k_0\le k\le D^{50}$ with $k_0$ a large
constant. Write $R_s=L_k(e^s)$, $\E_s$ for expectation against
$R_s\dd\gamma$, $\avg{\cdot}$ for posterior label average and
$\mdbr V=\int \E_s V\dd s$ on this range.
For independent posterior labels put $\eta=\avg{(-U\cdot V)_+}$.
We will use
\begin{equation}\label{md:neg}
                              \E_s\eta\lesssim1/t^2 .
\end{equation}
The part with either score below $t/2$ costs $O(e^{-ct/\lambda})$
by the component law. If $U\cdot V=-d<0$ and both scores
$x,x'\ge t/2$, the joint normal density divided by the product is
\[
  (1-d^2)^{-1/2}\exp\left(-\frac{2dxx'+d^2(x^2+x'^2)}
                                  {2(1-d^2)}\right)
                                         \le C e^{-c t^2 d}
\]
for $d<1$, with no such points when $d=1$. Hence the integral of
the product of the two component likelihoods on this region is
at most $C e^{-ct^2 d}$ before multiplying by prior masses.
For $d>w/t^2$, omit $R_s<e^{-cw/2}$ at cost $e^{-cw/2}$
under $\E_s$. In the remaining posterior pair integral the
denominator costs at most $e^{cw/2}$, giving $C e^{-cw/2}$ in all.
Integrate over $w$ to obtain \eqref{md:neg}.

\paragraph{A derivative bound.}
Put
\[
 \begin{gathered}
 f(u)=-\psi'(u)/\psi(u)=u/(1+|u|),\quad X=\avg{f(u_U)},\quad
 m_1=\avg U,\quad b=\nabla\log R_s ,\\
 v_U=(t-\lambda u_U)U,\qquad v=\avg{v_U},\qquad
               Z=\avg{(f(u_U)-X)v_U}.
 \end{gathered}
\]
Use the cutoff $\chi$ of \eqref{ey:flow} evaluated at $\log R_s$.
Define
\[
 \cA=\mdbr{\chi\|v\|^2},\qquad
 \cB=\mdbr{\chi(\|b-v\|^2+\|\nabla X-Z\|^2+\|v-tm_1\|^2)} .
\]
Spatial differentiation gives
\begin{align*}
 b-v&=\avg{(2\lambda u_U-f(u_U)/\lambda)U},\\
 \nabla X-Z&=\avg{\big(f'(u_U)/\lambda+
          (f(u_U)-X)(2\lambda u_U-f(u_U)/\lambda)\big)U}.
\end{align*}
All terms involving $\lambda u_U$, including in $v-tm_1$,
have squared integrals $o(D^{-100})$ by the component law and
$t\ge e^A/4$. For bounded $c_U$ we have
$\|\avg{c_U U}\|^2\le\max |c_U|^2(\|m_1\|^2+2\eta)$
by expansion. Since $1/\lambda=t/k$, \eqref{md:neg} and
$\mdbr{\chi t^2\|m_1\|^2}\le 2\cA+o(D^{-100})$ give
\begin{equation}\label{md:small}
                  \cB\lesssim(\cA+D)/k^2+o(D^{-100}).
\end{equation}

Motion at velocity $v_U$ in $s$ leaves $u_U$ unchanged in its
component. For a fixed spatial test $h$, the derivatives of
$\E_s h,\E_s Xh$ are therefore
$\E_s v\cdot\nabla h,\E_s(Xv+Z)\cdot\nabla h$, respectively.
As in \eqref{ey:flow}, with $\Phi'=\chi$, $\Phi(0)=0$, we obtain
\begin{align*}
 \frac{\dd}{\dd s}\E_s\Phi(\log R_s)&=\E_s(\chi+\chi')v\cdot b,\\
 \frac{\dd}{\dd s}\E_s\chi X^2&=
  2\E_s\chi\nabla X\cdot Z+\E_s(\chi'+\chi'')X^2 v\cdot b
                 +2\E_s\chi' X(v\cdot\nabla X+Z\cdot b).
\end{align*}
The tests and first derivatives here grow at most polynomially
for fixed lists and parameter ranges. The component tails are
exponentially decreasing, so the identities hold by truncation.

The first identity has endpoint values $O(D)$ by the integral
bound on $\chi$ and $-x\log x\le1/e$ through one. Replacing $b$ by
$v+(b-v)$ gives $\cA\lesssim D+\cB$. Absorb \eqref{md:small}
for large $k_0$ to obtain
\begin{equation}\label{md:action}
              \cA\lesssim D,\qquad \cB\lesssim D/k^2 .
\end{equation}
For $\cI=\mdbr{\chi\|\nabla X\|^2}$, the first term of the second
identity integrates to at least $\cI-\cB$. The remaining terms cost
at most
$C D^{-1}(\cA+\cB+\sqrt{(\cA+\cB)(\cI+\cB)})$
by $|X|\le1$. With bounded endpoints this gives
$\cI\lesssim1+D/k^2$.
At each $t$, varying the center with bandwidth frozen gives
$\lambda^{-1}\E_s Xh=\E_s m_1\cdot\nabla h$ by translation.
Use $h=\chi X$ and integrate with $\dd t=t\dd s$ to get
\[
 \int\E_s\chi X^2\,\frac{\dd t}{\lambda}
 \lesssim\sqrt{\cA+\cB}
       \left(\sqrt{\cI}+D^{-1}\sqrt{\cA+\cB}\right)
 \lesssim\sqrt D+D/k .
\]

\paragraph{Successive convolutions.}
By \eqref{md:mom}, $|\partial_t L_k(t)|\le L_k(t)|X|/\lambda+
C M_*/t$, including the change in width. On $\cC$ we have $\chi=1$.
For $t,t'$ in the strength range enlarged by factors $1/2,2$
with $|t-t'|\le pk/t$, $0\le p\le D$, the integral of the first
term between them is at most
\[
         C\sqrt{p M_*}\left(\int R_s\chi X^2
                                      \,\frac{\dd t}{\lambda}\right)^{1/2}
\]
using the full enlarged range on the right.
Cauchy--Schwarz in $W$ gives
\begin{equation}\label{md:osc}
 \E\ind_\cC\sup_{t,t'}|L_k(t)-L_k(t')|
          \lesssim\sqrt p\,(D^{3/4}+D/\sqrt k)+o(D^{-10}).
\end{equation}
Here the width term costs $O(D^2 k e^{-2A})$.

The density $\psi$ is the convolution of two densities $e^{-|u|}/2$.
For $1\le a'\le2$ the scale-$a'$ version of this latter law is the
convolution of the original with a residual law of characteristic
function
$(a')^{-2}+(1-(a')^{-2})(1+(a')^2 x^2)^{-1}$,
as is seen by multiplying by $(1+x^2)^{-1}$.
Consequently $L_{a' k}(t)$ is the average of the kernels at shifted
centers $t+u k/t$ with bandwidth frozen at $k/t$, where $u$ is a sum
of two independent such residuals. For $|u|\le D$ the correction
to moving width costs at most $C M_* |u|k/t^2$ by \eqref{md:mom}
applied along the change in log bandwidth. For $|u|>D$ omit the
shifted kernel in bounding the loss. Integrate \eqref{md:osc}
with $p=|u|$, using the uniform exponential tail of $u$.
Successive doublings with a possibly shorter last step then give
\begin{equation}\label{md:wide}
 \E\ind_\cC\sup_{t\in\mathcal Y}(L_k(t)-L(t))_+
                  \lesssim D^{3/4}\log D+D/\sqrt k .
\end{equation}

Take $k$ fixed sufficiently large in \eqref{md:fixed} and
\eqref{md:wide}. Because the $E_a^0$ are disjoint we may require
$L({\widehat x})\ge c_2'e^a/2$ while retaining at least half their original
weighted sum for large $D$. On this subset the part of $L({\widehat x})$ with
$|u_U|>C'$ at width $D^{50}/{\widehat x}$ costs at most $C C_0 e^a/C'$
by \eqref{md:mom}. Choose $C'$ large and compare the kernels on the
remaining compact interval to obtain the same conclusion up to a
constant for every width factor in $[1/2,2]$.
This proves Proposition~\ref{md:levels}.

\subsection{A maximal bound for shorter ranges}\label{md:maximal}

We prove directly that for $A\le B\le C_*D$,
\begin{equation}\label{md:max}
          \E\ind_\cC\sup_{A\le s\le B} L(e^s)\lesssim\sqrt{DB}.
\end{equation}
Now fix $k=D^{50}$, so $R_s=L(e^s)$.
We use the Ornstein--Uhlenbeck semigroup $P_h$ and generator $\cL$
of Section~\ref{bg:tools}. First we record two elementary maximal
estimates for a fixed $f\ge0$ with $m=\int f\dd\gamma$ and
$\int f^2\dd\gamma\le e^{C D}$. Put $\delta=e^{-40B}$.
For every finite grid of the indicated lags, with constants
independent of the grid,
\begin{align}
 \int\max_{\delta\le h\le B+2}P_h f\dd\gamma
       &\lesssim m\sqrt{DB}+e^{-D},\label{md:proj}\\
 \int\max_{h\ge0}P_h f\dd\gamma&\lesssim Dm+e^{-D}.\label{md:doob}
\end{align}

For \eqref{md:proj} the claim is immediate when $m=0$.
Otherwise \eqref{pc:var} with zero threshold gives
\[
 m+2\left(m\log((B+2)/\delta)\int f\log(f/m)\dd\gamma\right)^{1/2}
\]
as an upper bound. One can first truncate $f$ and then
pass to the limit on finite grids, by monotone convergence
for the maximum and integrability of $f\log f$ for entropy.
By Jensen the entropy is at most
$m\log(\int f^2\dd\gamma/m^2)$. Split at $m=e^{-3D}$,
using $\log((B+2)/\delta)\lesssim B$, to prove \eqref{md:proj}.

For \eqref{md:doob}, under a stationary Gaussian
Ornstein--Uhlenbeck process condition $f(W_0)$ on the future
from $h/2$, then back on $W_0$ to get $P_h f(W_0)$ by the Markov
property and symmetry. On the finite grid the reverse martingale
maximal inequality and conditional Jensen therefore give
$\|\max_h P_h f\|_p\le p\|f\|_p/(p-1)$ for $p>1$.
For the inequality, run the nonnegative martingale in filtration
order and stop at the first value above $\lambda$. Its maximum
$N^*$ and terminal value $N$ satisfy
$\lambda\Prob(N^*>\lambda)\le\E[N\ind_{\{N^*>\lambda\}}]$.
Integrate against $p\lambda^{p-2}\dd\lambda$ and use H\"older.
Use $p=1+1/D$ and
$\|f\|_p\le m^{(2-p)/p}(\int f^2\dd\gamma)^{(p-1)/p}$, again
splitting at $e^{-3D}$.

\paragraph{The capped density.}
For $A\le r\le s\le B+1$ we have
\begin{equation}\label{md:conv}
 P_{s-r}\sum_U L_{k,U}(e^s)(1+u_U^2)\le C M_* .
\end{equation}
Indeed by reversibility this projection adds a Gaussian to the
contracted component. With $\rho=e^{r-s}$ the new scalar center
is $e^r$ and its displacement is the convolution of
$(1+u^2)\psi(u)$ scaled by $\rho\lambda$ with the centered normal
of standard deviation $\sqrt{1-\rho^2}$. In units of
$\lambda'=\max(\rho\lambda,\sqrt{1-\rho^2})$ the density and its
first derivative are bounded by $C e^{-c|u|}$. Differentiate the
factor of unit scale and use the uniform exponential moment of
the other, allowing a point mass at zero. Since $\lambda'\le1$ and
$e^r\lambda'\ge1$ (use $\rho^2 k$ for $s-r\le1$), the proof of
\eqref{md:mom} applies.

Write $\delta_\gamma V=W\cdot V-\operatorname{div}V$.
The translation identity $\partial_s R_s=\delta_\gamma(R_s v)$
gives
\[
       (\partial_s+\cL)R_s=\delta_\gamma(R_s\xi_s),\qquad
                       \xi_s=v-b.
\]
Take a smooth concave nondecreasing function $J_0$ equal to the
identity through one and constant from two onwards, let $T=e^{4D}$
and $J_T(x)=T J_0(x/T)$. Define $B_s=J_T(R_s)$.
Using $J_T',J_T''$ evaluated at $R_s$, set
\[
 \mu_s=-J_T''\|\nabla R_s\|^2,\qquad
 V_s=J_T' R_s\xi_s,\qquad e_s=J_T'' R_s\xi_s\cdot\nabla R_s .
\]
Then $\mu_s\ge0$ and differentiation gives
$(\partial_s+\cL)B_s=-\mu_s+\delta_\gamma V_s+e_s$.
With $z=B+1$ this yields
\begin{equation}\label{md:positive}
 B_r=P_{z-r}B_z+\int_r^z P_{s-r}\mu_s\dd s
                 -\int_r^z P_{s-r}(\delta_\gamma V_s+e_s)\dd s
\end{equation}
by differentiating $P_{s-r}B_s$. All capped functions and fields
in these identities have at most polynomial growth with the
required derivatives for each fixed dimension, list and interval.
Indeed on the support of a cap derivative $R_s\le2T$, and the
log derivatives of the component densities have polynomial growth.
The formulas follow by Gaussian integration by parts and limits
at zero lag.

Let $f_s=J_T' R_s\|\xi_s\|^2$. By \eqref{md:action} (taking
the cutoff one through $5D$ in that proof) and $|R_s J_T''|\le C$,
\begin{equation}\label{md:cost}
 \int_A^z\E f_s\dd s\lesssim D^{-99},\qquad
 \int_A^z\E|e_s|\dd s\lesssim D^{-49},\qquad
                \E B_z+\int_A^z\E\mu_s\dd s\le1+O(D^{-49}).
\end{equation}
The second uses Cauchy--Schwarz and
$\mdbr{\chi\|b\|^2}\lesssim D$. The last follows by integrating
the capped equation and using $\E B_A\le1$.
Moreover at every fixed $s$,
\[
              \E(f_s^2+e_s^2+\mu_s^2)\le e^{C D}.
\]
When squaring a summand, use $R_s\le2T$ on one power of $R_s$
and integrate the other against posterior fourth moments of $v,b$.
These moments cost at most $C e^{4s}$ by \eqref{md:kernel} and
the derivative formulas, since $\lambda^{-1}\le e^s$.
Likewise $\E\|V_s\|\lesssim e^s$.

\paragraph{Taking the maximum.}
On $\cC$, $B_s=R_s$ by \eqref{md:mom}. A mesh in $[A,B]$ of
spacing at most $e^{-5B}$ and at most $e^{7B}$ points suffices,
since $|\partial_s R_s|\lesssim e^{2s}M_*$ by the same bound and
the expected loss on $\cC$ is $O(De^{-3B})$. In \eqref{md:positive}
let $r$ run over that mesh. For the first two terms with lags at
least $\delta$ apply \eqref{md:proj} to $B_z$ and each fixed
$\mu_s$, taking the maximum separately for each nonnegative input.
Their cost is $O(\sqrt{DB})$ by \eqref{md:cost}. For $0\le s-r<\delta$
use
\[
           \mu_s\le C R_s\|b\|^2
             \le C e^{2s}\sum_U L_{k,U}(e^s)(1+u_U^2).
\]
By \eqref{md:conv} the cost of these lags on $\cC$ is at most
$C D\delta e^{2B}$. For the scalar errors $e_s$ use
\eqref{md:doob} at each $s$ and \eqref{md:cost}, giving $o(1)$.

For the divergence let $h=s-r>0$, $\rho=e^{-h}$ and
$H_1(h)=\rho/\sqrt{1-\rho^2}$. Gaussian integration by parts gives
\[
 P_h\delta_\gamma V_s(w)
    =H_1(h)\,\E\left[\frac{w-\rho W'}{\sqrt{1-\rho^2}}\cdot V_s(W')
                                                \,\middle|\, W=w\right]
\]
for a standard Gaussian pair $W,W'$ of correlation $\rho$.
Conditional on $W'$ the vector multiplying $V_s(W')$ in the scalar
product is standard Gaussian. Thus the $\gamma$-integral of the
absolute value is at most $C H_1(h)\E\|V_s\|$. Lags below $\delta$
cost $O(e^{8B}\sqrt\delta)$ even summing the mesh, since
$\int_0^\delta H_1(h)\dd h\lesssim\sqrt\delta$.
For larger lags restrict the projection of this standardized vector
onto the direction of $V_s(W')$ to absolute value at most
$10\sqrt B$. The omitted part costs $o(1)$ by the same conditioning,
the normal tail and $\int_0^\infty H_1(h)\dd h<\infty$.

For each $w,r$, use Cauchy--Schwarz over $s$ and the kernel variable
together with $\|V_s\|^2\le R_s f_s$. The retained integral of
absolute errors is at most
\[
 C\sqrt B
 \left(\int_A^z\max_{r'\le s} P_{s-r'}f_s(w)\dd s\right)^{1/2}
 \left(\int_{r+\delta}^z H_1(s-r)^2 P_{s-r}R_s(w)\dd s\right)^{1/2},
\]
where $r'$ runs over the mesh. The first integral has expectation
$O(D^{-98})$ by \eqref{md:doob} and \eqref{md:cost}. The second is
bounded by $CB M_*$ uniformly in $r$, using \eqref{md:conv} and
$\int_\delta^\infty H_1(h)^2\dd h\lesssim B$. Use \eqref{md:weak}
and Cauchy--Schwarz to obtain $o(1)$ on $\cC$. This proves
\eqref{md:max}.

Finally, if Proposition~\ref{md:main} fails along a sequence, by
Proposition~\ref{ey:main} there is positive contribution on
$e^A\le {\widehat x}\le e^{b_D}$ along a subsequence. Apply
Proposition~\ref{md:levels} there. The sets $E_a$ lie in $\cC$
for large $D$, so their weighted sum in \eqref{md:shells} forces
the left side of \eqref{md:max} with $B=b_D$ to be at least $cD$.
This contradicts $b_D=o(D)$ and proves Proposition~\ref{md:main}.
\hfill$\square$
\endgroup

\section{Grouping true labels at intermediate thresholds}\label{ct:sec:groups}
Suppose, along a sequence, that for some fixed $0<c_*<C_*=10^{16}$,
the event
\begin{equation}\label{ct:range}
              e^{c_*D}\le y=\widehat x\le e^{C_*D}
\end{equation}
contributes at least $c qD$ to the false discovery rate,
where $c>0$ is fixed. In this and the next sections we
will derive the geometric consequences of this assumption.
Proposition~\ref{md:levels} gives disjoint sets $E_a$ in
this range with \eqref{md:shells}. Write $b=e^a$ and
measure cost by $\sum_a b\gamma(E_a)$, which is between
two positive constants times $D$ by \eqref{md:weak}
and \eqref{md:mom}. We can spend small fixed multiples of
$D$ by successively choosing constants. Throughout we use
$L(t)$ and the component weights $L_U(t)=L_{D^{50},U}(t)$
of \eqref{md:kernel}. Bound \eqref{md:mom} holds also
for $1\le k\le 4D^{50}$ by the very same integral.
In particular a fixed constant multiple of the bandwidth
is allowed in the upper estimates.

\subsection{A maximal bound at a positive lag}
\begin{lem}\label{ct:lag}
Put $f_t=F_t\wedge e^{2D}$, with $t$ logarithmic.
For $\eta=e^{-4\epsilon D}$, $0<\epsilon<1/10$ fixed, on
any compact interval of length $O(D)$ we have
\[
             \E\sup_t P_\eta f_{t+\eta}
                         \lesssim\sqrt\epsilon D+o(D)
\]
with leading constant independent of $\epsilon$.
\end{lem}
\begin{proof}
By Jensen, $P_s f_{t+s}\le f_t$. Use a grid $t_j$ with
spacing $\eta/2$ from the left endpoint to just beyond the
right endpoint plus $\eta$. Put $g_j=f_{t_j}-P_{\eta/2} f_{t_{j+1}}$
except at the last point, where $g_j=f_{t_j}$. Then
$0\le g_j\le e^{2D}$ and $\sum_j\E g_j\le1$. For
$t_i\le t<t_{i+1}$,
\[
 P_\eta f_{t+\eta}\le P_{t_{i+2}-t} f_{t_{i+2}}
                    =\sum_{j\ge i+2}P_{t_j-t}g_j .
\]
Each lag lies between $\eta/2$ and $C D$. The proof of
\eqref{md:proj}, with $\log(2CD/\eta)$ in place of
$\log((B+2)/\delta)$ in the variation bound, gives
\[
 \E\sup_{\eta/2\le h\le CD}P_h g_j
   \lesssim (\E g_j)\sqrt{D(4\epsilon D+\log(2CD))}+e^{-D}.
\]
Take finite grids then use continuity for positive lags.
Summing $O(D/\eta)$ such bounds proves the lemma.
\end{proof}

\subsection{Finding nearby directions}\label{ct:sec:diffuse}

Here the width in $L(t)$
can also be $2D^{50}/t$. The following argument is useful
because it holds at every $t$ in the enlarged range
$[e^{c_*D}/2,2e^{C_*D}]$, independently of the rule for
choosing a later threshold.

\begin{lem}\label{ct:near}
Fix $c_2>0$. For sufficiently small fixed $\epsilon>0$
we can require the following at arbitrarily small fixed
cost divided by $D$. At every such $t$, any submeasure of
the terms of $L(t)$ of mass at least $c_2b$ has normalized
pair probability at least $D^{-50}$ of
\begin{equation}\label{ct:eq:pair}
                 U\cdot U'> e^{\epsilon D}/t^2 .
\end{equation}
Here pairs are drawn independently with replacement.
\end{lem}

\begin{proof}
Take $0<\epsilon<c_*/10$ and a mesh with lower points
$z$ and steps $z^{-20}$. Round $t$ down and use
\[
       w=z e^{-3\epsilon D},\quad
       \tau=2e^{\epsilon D}/z^2,\qquad k=\lceil D^2\rceil .
\]
By \eqref{md:mom} the mass beyond
$|X_U-z|\le D^{60}/z$ is $o(b)$, and on this box
the relative change of each summand in rounding is $o(1)$.
We can also discard the labels failing
\begin{equation}\label{ct:eq:safe}
  \sum_{\substack{V:\,U\cdot V<-\tau\\z/2\le X_V\le2z}}
      \pi_V\exp(X_V^2/2+.05 z^2|U\cdot V|)
                               \le e^{-D^{10}}
\end{equation}
at negligible cost simultaneously on the mesh. In fact,
conditional on $X_U$ in its box, the density of $X_V$ at
$x\in[z/2,2z]$, times $e^{x^2/2}$, is at most
$C e^{-.3 z^2 r}$ for $r=-U\cdot V>0$. This follows
by expanding the square in the conditional normal of
mean $-rX_U$ and variance $1-r^2$. At $r=1$ the box
is impossible. Markov's inequality and integration
against the $U$-term give expected discarded mass
at most $e^{-c e^{\epsilon D}}$ at each mesh point.
There are only $e^{O(D)}$ points.

At a violation the truncated submeasure still has
mass at least $c_2 b/2$ and positive pair probability at
most $2D^{-50}$ for the larger cutoff $\tau$. Negative
exceptions on the new box have negligible pair probability
by \eqref{ct:eq:safe}. Let $V_z$ sum the products of the component weights at $z$
on all ordered $k$-tuples of safe labels in the box with
all absolute off-diagonal inner products at most $\tau$.
By the union bound, $V_z\ge(c_2 b/3)^k$ at the violation.
This test involves only the entire list.

Put $g_U=\sqrt{2\pi}\pi_U e^{X_U^2/2}/w$ and
\begin{align*}
  T_0&=\sum_{z-w\le X_U\le z-D^{-10}w}g_U,&
  \widetilde T&=\sum_{z-(1+D^{-8})w\le X_U\le z}g_U,\\
  M_z&=\sum_U\pi_U\one_{\{X_U\ge z\}}/Q(z),&
  B_*&=1+\widetilde T+C M_z/(zw).
\end{align*}
We compare integrals on two boxes of projected coordinates. For a tuple with column matrix
$P$ and Gram matrix $G=P^\top P$, hold perpendicular
coordinates fixed and replace $x=P^\top W-z\one$ by any
$x'\in[-w,-D^{-10}w]^k$. Thus
$W'=W+PG^{-1}(x'-x)$. Every coefficient is negative
with magnitude at most $2w$ since the maximum absolute
row sum of $G^{-1}-\Id$ is $O(k\tau)$. After removing
independent normal densities the joint factor, up to a
constant, is
\[
 \exp\{-\tfrac12(z\one+x)^\top(G^{-1}-\Id)(z\one+x)\}.
\]
Its log oscillation on both boxes together is
$O(k^2\tau zw)=o(1)$. In the independent integrals
each old term has integral at most $\pi_U$ and the new
$g_U$ on its box has integral $(1-D^{-10})\pi_U$.
Thus we can bound the old integral by $1+o(1)$ times
the target integral, including any multiplier bounded
by the new multiplier on all such pairs of points.

For every generating preimage $W$, even one from a
different tuple, $T_0(W')\le(1+o(1/k))B_*(W)$.
Indeed, apart from negative exceptions, a target label
has $X_V(W')\le X_V(W)+2kw\tau$. The preimage scalar
lies in $[z/2,2z]$, and when it is below $z$ it belongs
to the padded interval in $\widetilde T$. The upward
weight ratio is at most $e^{Ckw\tau z}=1+o(1/k)$.
Above $z$ use the term $CM_z/(zw)$ by the normal tail
bound. If some generating inner product is below
$-\tau$, use \eqref{ct:eq:safe} for a most negative one.
The increase in the exponent is at most $4kwz$ times
its magnitude and $4kwz\le .05z^2$. This gives negligible
total weight. We may therefore multiply the old
integrand by $B_*^{1-k}$ and the new one by
$(1+o(1))T_0^{1-k}$ on images. Summing the target
products, bounded before multiplication by $T_0^k$,
gives
\[
          \E V_z B_*^{1-k}\le(1+o(1))\E T_0\le1+o(1).
\]
Thus except with probability $e^{-c D^2}$ per mesh
point, a violation forces $B_*\ge c_2 b/6$.
Since $M_z\le M_*\le Cb$ this implies $\widetilde T\gtrsim b$.

Finally, integrating $\mathcal F_v$ on $|v-X_U|\le1$ for each
term gives
\[
 \widetilde T\le\frac Cw\int_{z-2w}^{z+w} \mathcal F_v\dd v.
\]
The expected supremum of the right side on
$H\le D+\sqrt D$ (as holds on the assigned sets) is $O(\sqrt\epsilon D)+o(D)$.
To see this, write $f_t=\mathcal F_{e^t}\wedge e^{2D}$
and $\eta=e^{-4\epsilon D}$. Replace $f_t$ by
$P_\eta f_{t+\eta}$ at $t=\log v$ and use
Lemma~\ref{ct:lag} on an enclosing interval of length $O(D)$. The nonnegative
error integrated over all relevant log times has
expectation at most $\eta$ by telescoping the masses
$\E f_t\in[0,1]$ on one enclosing interval. The density
in log time of each average is at most $C e^{3\epsilon D}$.
This proves the bound. Since the sets in \eqref{md:shells}
are disjoint, we can choose $\epsilon$ small after $c_2$.
\end{proof}

In particular we can work in any sublist and any
truncated box. Apart from mass $c_2 b$ each label has
at least $bD^{-100}$ of neighbors satisfying
\eqref{ct:eq:pair} in that same sublist and box. Otherwise
the exceptional labels by themselves contradict the lemma.
We may use this consequence for weights dominated by
twice the weights of the lemma, adjusting $c_2$ by a
constant factor. In particular this covers the fixed
width $D^{50}/d$ at $t=sd$ with $1\le s=1+o(1)$ by using
the larger width in that lemma.

\subsection{Comparable thresholds}

Put $h=D^{-200}$ and let $\mathcal I=[1+h,1+12h]=[l_0,r_0]$.
We divide the labels deterministically into groups $J$
with representative $d=d_J$ and mass $p_J=\sum_{U\in J}\pi_U$.
Write $V=dU$ and retain the original labels. We will
assign each remaining observation to one group with
\begin{equation}\label{ct:levels}
 y_*=y/d\in[1+2h,1+11h],\qquad B_{y_*}^J(W)\ge B=\zeta b ,
\end{equation}
where $\zeta>0$ is fixed and the profiles $B_s^J$ are
given below. Use $\ell=\log d$ in each group. Always
$\ell\asymp D$ in the groups used.
Constants may depend on $c_*$ and $C_*$. We omit the
superscript $J$ when the group is fixed.

Take the symmetric convex body, possibly an unbounded
cylinder, $\mathcal K=\{H\le D^{1000}\}$. For each $U$ let
$m(U)>0$ satisfy $\gamma(\mathcal K-m(U)U)=1/2$. Such a
number exists by continuity, \eqref{md:weak} and the
finite support bound along $U$ from its own term in $\mathcal F_x$.
Lemma~\ref{bg:ehrhard} gives
\begin{equation}\label{ct:eq:median}
 \Prob\{G+(1-h)m(U)U\notin\mathcal K\}
  +\Prob\{G+(1+h)m(U)U\in\mathcal K\}\le 2e^{-c h^2D^{1000}}
\end{equation}
for standard Gaussian $G$. Indeed, the normal quantile
of the translated probability is concave and starts
at least at $cD^{500}$.

Use Lemma~\ref{ct:near} first at $y$. Apart from an
arbitrarily small fixed multiple of $b$ in the terms of
$L(y)$, we can restrict to $|X_U-y|\le D^{60}/y$ and
labels with neighbors there of mass at least $bD^{-100}$
satisfying \eqref{ct:eq:pair}. Such a label has
\begin{equation}\label{ct:eq:partner}
              W+e^{-\epsilon D/2} yU\notin\mathcal K .
\end{equation}
Indeed the neighbors contribute at least $b e^{-C D}$
to $\mathcal F_y(W)$ by \eqref{md:kernel}, since
$\mathcal F_y$ contains the exponential
$e^{X_U^2/2-(X_U-y)^2/2}$ and $\log y=O(D)$. Each term gains
at least $\exp(e^{\epsilon D/2})$ in the translation.

It follows that $|m(U)/y-1|\le3h$ except for a further
$o(b)$ mass outside negligible events. To check this on
the preceding mesh at $z$, under the component density
$L_U(z)/\pi_U$, writing $\lambda_z=D^{50}/z$, the law of $G=W-zU$ on the box is
bounded by $C z$ times standard Gaussian measure.
This follows by taking the scalar density ratio
$\psi((X_U-z)/\lambda_z)/(\lambda_z\phi(X_U-z))$.
Thus we can impose $G\in\mathcal K$ and the two typical
outcomes in \eqref{ct:eq:median}, summing over the mesh
and averaging in $U$. Since $W\in\mathcal K$, convexity
and \eqref{ct:eq:partner} place the positive exit between
$z$ and $z+e^{-\epsilon D/2}y$ on this line.
This proves the stated approximation.

Group $m(U)/(1+6h)$ by rounding down on the geometric
mesh of ratio $1+h$, with rounded value $d$. At most
a fixed numerical number of these groups meet the
approximation at $y$, and all meet the interval in
\eqref{ct:levels}. On $\mathcal I$ put $\lambda=D^{50}/d$,
let $A_d(x)$ equal $x^2/2$ on $[d/2,2d]$ continued
by the two tangent lines outside, and set
\begin{equation}\label{ct:eq:radial}
 \mu_s(V,w)=\pi_U\frac{\sqrt{2\pi}}{\lambda}
           e^{A_d(X_U)}\psi((X_U-sd)/\lambda),
                 \qquad B_s^J=\sum_{U\in J}\mu_s(V,\cdot).
\end{equation}
Here and below $X_U=U\cdot w$ at the evaluation point.
The change of width on the box at $y$ is a relative
$O(h D^{10})$ in each weight, using $|(\log\psi)'|\le1$.
Consequently \eqref{md:shells} gives \eqref{ct:levels}
with fixed $\zeta$. Choose $c_2$ in
Lemma~\ref{ct:near} sufficiently small for this step
and below $\zeta/10^5$, and only then choose $\epsilon$.
This is possible since a fixed fraction of the initial
lower bound suffices in the construction of $\zeta$.

Use $B_s^{(2)}$ for twice the width in \eqref{ct:eq:radial}
and $\mathfrak H_J=\log(1+\sup_{s\in\mathcal I}B_s^{(2)})$.
We have $B_s^J\le2B_s^{(2)}$ and $\exp(\mathfrak H_J)\le C M$
with $M$ from \eqref{md:weak}, by \eqref{md:mom}. The $X_U$ derivative of $\log\mu_s$
lies between $.4d$ and $3d$ and the second derivative
is at least $-\lambda^{-2}$ almost everywhere.
Thus all the terms are convex as functions of $w$,
also for twice the width, and $\mathfrak H_J$ has convex
sublevel sets. Further,
\begin{equation}\label{ct:eq:time}
                   |\partial_s\log B_s^J|\le d^2/D^{50}.
\end{equation}

We assign any qualifying group, resolving ties in a fixed order.
There are $O(D/h)$ relevant groups since $\ell$ lies in an
interval of length $O(D)$. We have
\begin{equation}\label{ct:cost}
 \sum_Jp_J\le1,\qquad
 \sum_{a,J} B\gamma(E_{a,J})\gtrsim D,\qquad
  M\le C B\quad\text{on }E_{a,J}.
\end{equation}
Each integral of $B_s^J$ or $B_s^{(2)}$ is at most $p_J$.
Also,
\begin{equation}\label{ct:cap}
 \gamma\{\mathfrak H_J>u\}\le C p_J e^{-u}\qquad (u\ge1).
\end{equation}
Indeed apply \eqref{md:mom} to the sublist with weights
normalized, then Lemma~\ref{bg:weak}.

\subsection{A reference set for the intermediate range}\label{ct:reference}
There is a deterministic $y_0$ such that we can keep $y\le y_0$
at cost $\gtrsim D$ and use a separate set at
$y\ge y_0+(\log y_0)^{30}/y_0$ of the same order of cost.
Take a median in \eqref{ct:cost}. An interval
$[t,t+(\log t)^{30}/t]$ costs $O(1)$. Indeed on it
$L(t)\gtrsim B$ by \eqref{md:shells} and \eqref{md:mom}.
First discard $|(X_U-y)/\lambda_y|>D^3$ at cost $o(B)$
pointwise. Compare the rest using $|(\log\psi)'|\le1$,
$(\log t)^{30}/D^{50}=o(1)$ and the negligible relative
change in bandwidth. Now $\E L(t)=1$.

The upper set has Gaussian probability at least $e^{-2D}$.
Put
\[
 \ell_0=\log y_0,\qquad z=y_0+\ell_0^{30}/(2y_0),\qquad
 x_{\max}=y_0+\ell_0^{24}/y_0 .
\]
The positive ranks in the upper set and \eqref{bg:mills}
give $K(y_0)\ge e^{\ell_0^{30}/2}$ and $K(x_{\max})\ge1$.
Use the exact affine height
\[
 z_i(x,w)=H_x(f_i(w)-x),\qquad H_x=\phi(x)/Q(x)=x+O(1/x).
\]
There is a compact convex set $\mathcal C$ of Gaussian mass
at least $e^{-3D}$ with $H,\mathfrak H_J\le2D$ for every
relevant $J$, on which for $e^{c_*D}/2\le x\le x_{\max}$
and $s\le 2(\log x)^{20}$ we have
\begin{equation}\label{ct:eq:ref}
 \sum_{\mu_i\le 10z}(z_i(x,w)-s)_+
     \le K(x)e^{-s}(1+e^{-(\log x)^{22}}).
\end{equation}
In particular this covers all working sublists with
$|\mu_i|\le7d$ at $x\in d\mathcal I$ in this range.

In fact more than $2K(z)$ means above $10z$ would require at least
half those rows to miss at $z$ throughout the upper set by
\eqref{main:rank}, impossible by the normal tail and Markov.
On this set impose $\sum_{\mu_i\le10z}(f_i(W)-30z)_+\le K(z)$,
losing probability $o(e^{-2D})$ by the expected bound
$C m e^{-100z^2}$ and \eqref{bg:mills}. Take the convex hull
of a compact subset of probability at least $e^{-3D}$.
The log bounds hold there by convex sublevels and
\eqref{ct:cost}. At a generating point, $z_i(x,W)\ge v$
implies $Q(f_i(W))\le Q(x)e^{-v}$ by concavity of $\log Q$.
Thus through $v=\log(K(x)/K(z))$ the count is at most
$K(x)e^{-v}$ by \eqref{main:rank} whenever the implied
threshold is positive. Otherwise the same bound follows
from the total length $c_{\rm t}m$ since $q<1/2$.
Above that endpoint, a passing row exceeds $z$, so the
remaining integrated tail on the specified rows is
$O(z^2K(z))$ by the count at $z$ and the imposed bound.
Since $K(z)/K(x)\le\exp(-\ell_0^{30}/3)$ this is smaller
than the error in \eqref{ct:eq:ref}. Integrating and
using convexity of the hinge sums proves the assertion.

\section{Ordering observations on a line}\label{tr:projection}
We need to compare observations assigned to different levels
of one group $J$. A projection of the whole assignment onto
lines must have sufficient mass, and two projected points
on the same line must occur in the right order. We prove
the comparison simultaneously for the profiles in
\eqref{ct:eq:radial} and the likelihoods needed later.

\subsection{Two families of densities and lines}
Abbreviate $p=p_J$, $B_s=B_s^J$, $V=dU$ for $U\in J$,
$\mathcal I=[l_0,r_0]$. Use $B$ for a positive level
tending to infinity with $\log B\le2D$. There are two cases.

\paragraph{Narrow densities.}
Use \eqref{ct:eq:radial} with $h=D^{-200}$,
$\mathcal H=\mathfrak H_J$, and the reference set
$\mathcal C$ in Section~\ref{ct:reference}. Intersect
$\mathcal C$ separately for each label with
$\mathcal K-V/4$, where $\mathcal K=\{H\le D^{1000}\}$
as in \eqref{ct:eq:median}. By that inequality, convexity
and the measure of $\mathcal K$, this costs $o(e^{-3D})$
in probability, since $d/4\le(1-h)m(U)$. Choose a slice
of the intersection at $U\cdot w=a_U$, $|a_U|\le10\sqrt D$,
of perpendicular Gaussian probability at least $e^{-4D}$,
by integration. Use the perpendicular coordinates for this slice.
Let $S$ be the contraction of Lemma~\ref{bg:contraction}
onto the restricted law on the slice, $G$ standard in that
space, $e=I-S$, and $Z$ an independent scalar of density
$\psi$. Define
\begin{equation}\label{ct:eq:rayI}
 \begin{split}
 z_0&=a_U U+S(G),\qquad s_*=(a_U-\lambda Z)/d,\qquad
       r_s=(sd+\lambda Z-a_U)/(d-a_U),\\
 W_s&=z_0+r_s\big((d-a_U)U+e(G)\big)
       =(sd+\lambda Z)U+G+(r_s-1)e(G).
 \end{split}
\end{equation}
Use only $|Z|\le D^3$. Then $|s_*|=o(h)$ and
$h/2\le r_s-1\le16h$ for $s\in\mathcal I$.

\paragraph{Likelihoods.}
Here $h=D^{-3}$ and $\mathcal I=[1+h,1+8h]$. Consider
any finite collection of groups with total prior mass at
most one and arbitrary positive $d=d_J$. Set
\begin{equation}\label{ct:like}
 \begin{gathered}
 \mu_s(V,w)=\pi_U r_s(V,w),\qquad B_s^J(w)=\sum_{U\in J}\mu_s(V,w),\\
 \mathcal H(w)=\log\max\{1,\sup_{1/2\le |s|\le2}\sum_JB_s^J(w)\}.
 \end{gathered}
\end{equation}
Here $r_s(V,w)$ denotes the Gaussian density ratio of
Lemma~\ref{bg:weak}. Thus $\mathcal H$ is even, convex
and Lipschitz in each problem, with upper tail at most
$2e^{-u}$ at $u>0$. Take any closed convex reference set
$\mathcal C$ of mass at least $e^{-3D}$ with
$\mathcal H\le2D$. Use $S,G,e$ for the same construction
as above on this set in the full space. There is no $Z$.
Take $s_*=0$ and use the line
\begin{equation}\label{ct:liner}
 W_s=S(G)+s(V+e(G))=G+sV+(s-1)e(G),\qquad z_0=S(G).
\end{equation}

\paragraph{The change of variables.}
Write $\nu_U$ for the auxiliary law of $(G,Z)$ or $G$.
On either line $W_s=z_0+(s-s_*)d_1$ with $z_0\in\mathcal C$,
$d_1=V+\alpha e(G)$ and $|\alpha|\le2$.
At every fixed $s$ the identity on the indicated range is
\begin{equation}\label{ct:eq:area}
 \mu_s(V,w)\gamma(\dd w)=\pi_U J^*_s(G)\nu_U(\dd G,\dd Z),
                   \qquad w=W_s,
\end{equation}
where $J^*_s=J_\gamma(I+\lambda_s e)$ and
$\lambda_s=r_s-1$ in \eqref{ct:eq:rayI}, $s-1$ in
\eqref{ct:liner}. We suppress possible dependence on $Z$.
In \eqref{ct:eq:rayI} first change $X_U=sd+\lambda Z$
in the scalar density. The factor $\sqrt{2\pi}e^{A_d(X_U)}$
cancels the normal density since $X_U\in[d/2,2d]$.
Then apply Lemma~\ref{bg:area} to the perpendicular
bijection. The lost mass for $|Z|>D^3$ is $o(B)$
uniformly in $s$ on the assigned sets by \eqref{md:mom}
and \eqref{ct:cost}. In \eqref{ct:liner} simply translate
the Gaussian first. By \eqref{tr:taylor}--\eqref{tr:tail}
with $R_e=\|De\|_{\HS}^2+\|e\|^2$ we have
\begin{align}
 \Prob\{R_e+|\Div_\gamma e|>x\}&\le C e^{C D-c x},
                                                \label{ct:eq:transport}\\
 \log J^*_s&\le C hD-c h\|e\|^2 .                 \label{ct:eq:jac}
\end{align}

\subsection{The projection inequality}
\begin{lem}\label{tr:project}
Let $E'$ be any Borel subset of $E_{a,J}$ for the narrow
densities, with $y_*$ and $B$ as in \eqref{ct:levels}.
For likelihoods let $E'$ be any Borel set with a Borel
choice $y_*(w)\in\mathcal I$ satisfying $B_{y_*}(w)\ge B$.
Assume in either case that on $E'$
\[
                 \mathcal H(w)\le L_0=\log B+C_0
\]
with fixed $C_0$. For each $w\in E'$ and $s\in\mathcal I$
allow a jointly Borel deletion of labels of $\mu_s$-mass at
most $.01B$, specified before projection.

For fixed $\delta_1>0$
there is a measurable set of auxiliary points $\mathcal R(E')$ with
\begin{equation}\label{tr:projectineq}
 B\gamma(E')\le \delta_1 p+
     C B\gamma(E'\cap\{B_{r_0}\ge .3B\})+
        C_{\delta_1}\sum_{U\in J}\pi_U\nu_U\{\mathcal R(E')\}.
\end{equation}
At each such auxiliary point there is a $t\in\mathcal I$ with
$W_t\in E'$ at which $U$ is undeleted and
\begin{equation}\label{ct:eq:contact}
 t>y_*(W_t),\quad .3B\le B_t(W_t)\le .401B,\quad
 R_e+|\Div_\gamma e|\le C_{\delta_1} D .
\end{equation}
Here $t$ can be taken from a Borel set of witnesses of
positive Lebesgue length on each such line. In particular $J^*_s=1+O_{\delta_1}(hD)$ for all
$s\in\mathcal I$. For every $x$ joined to $y_*(W_t)$ inside
$\{s:B_s(W_t)\ge .49B\}$ one has $x<t$.

For the same auxiliary point at two levels $B,B'$ in this
group, with $\log(B'/B)$ larger than a fixed constant,
all these contacts, using the corresponding nominations, satisfy
\begin{equation}\label{tr:order}
                t<t',\qquad y_*(W_{t'})>t.
\end{equation}
Finally, the expected number of disjoint successive
passages of $B_s$ from below $c_1B$ to above $c_2B$
on $\mathcal I$ is at most $C_{c_1,c_2}p/B$ for any fixed
$0<c_1<c_2$.
\end{lem}

\subsection{One-sided interpolation and passages}
For any points $w,Q'$,
\begin{equation}\label{ct:eq:interp}
 \sum_{V'}\mu_s(V',w)[V'\cdot(Q'-w)]_+
    \le C B_s(w)\log(1+B_s(Q')/B_s(w)).
\end{equation}
In both families the gradient of $\log\mu_s(V',w)$ is
a multiple of $V'$ between $.4$ and $3$.
For a positive projection use the lower bound along the
segment, then average $\log(1+\mu_s(V',Q')/\mu_s(V',w))$
by Jensen. The same inequality
holds on a sublist with its own sums and for the narrow densities
also at twice the width. The upper log derivative therefore
bounds the upper directional derivative of
$\log(1+B_s)$ towards $Q'$ by $C(1+\mathcal H(Q'))$, and
similarly for $\mathcal H$ itself by maxima. For likelihoods use convexity of the full log maximum directly. These bounds imply that a movement of
fraction $\alpha\le1/2$ towards $Q'$ increases each log
by at most $C\alpha(1+\mathcal H(Q'))$, by integration along
the segment. They apply to $\log B_s$ bounded below
by a floor of zero, and hence to increasing Lipschitz
ramps in these variables, maxima and minima.

For the passage bound take two increasing ramps $R_-,R_+$
from zero to one whose disjoint transition intervals
lie strictly between $c_1B$ and $c_2B$ in that order.
Take the width of each interval and the gap between them
equal to $(c_2-c_1)B/5$, using linear ramps. Define
\[
 C_t(w)=\max_{l_0\le s\le t}
       \min\left\{R_+(B_s(w)),\min_{s\le x\le t}R_-(B_x(w))\right\}.
\]
This locally Lipschitz function increases only on the
upper ramp and decreases only on the lower ramp, up to
null sets. Indeed earlier candidates are capped by the
new lower minimum, and new candidates are bounded by
the new upper maximum. If $V_+$ is upward variation
including the initial value, then
\[
 c B V_+\le B_{l_0} C_{l_0}
          +\int_{l_0}^{r_0} B_t\partial_t C_t\dd t .
\]
The gap of the ramps pays for the rises since the
downward variation is at most $V_+$. Each passage costs
one unit of upward variation.

For this calculation alone use the simple translation
$w=G+tV$ for likelihoods and $w=G+(td+\lambda Z)U$ with
$G$ perpendicular for the narrow densities. Use the entire
scalar law, so the latter density
includes the correction
$e^{A_d(X_U)-X_U^2/2}\le1$, of variation at most two
in $t$. Thus the initial term and integral of the total
derivative on each line are bounded above by three by
integration by parts. The spatial correction requires
a bound on $(-V\cdot\nabla C_t)_+$. It is at most
$C(1+\mathcal H(G))$ by interpolation towards $G$, since the
coefficient of $V$ is at least $1/2$ for likelihoods or when
$|Z|\le d^2/(4D^{50})$. For the rest use the global
$C d^2$ bound and the $\psi$ tail. The expectation of
$\mathcal H(G)$ is bounded, including in the perpendicular case.
Indeed outside a convex sublevel at such a $G$, at least
half the scalar normal translations along $U$ stay outside
it, and the full probability is bounded by
\eqref{ct:cap} or Lemma~\ref{bg:weak}. This proves the passage
estimate. The same argument with a unit Lipschitz ramp
of $\mathcal H$ controls the negative spatial derivative used below.

\subsection{Truncation and a positive projection estimate}
Put $A_*=D^{10}$ for the narrow densities and $A_*=3D$
for likelihoods, so $h A_*=o(1)$ in both cases.
Take a nonincreasing cutoff $k$ equal to one through $A_*$
and zero from $A_*+1$, with Lipschitz constant at most two.
Define
\[
 g_{s,V}(w)=4\int_{1/4}^{1/2} k(\mathcal H(w-\theta sV))\dd\theta,
 \qquad \widehat B_s(w)=\sum_V\mu_s(V,w)g_{s,V}(w).
\]
At fixed $w$ the partial derivative of the gate in $s$
is continuous by substituting $u=\theta s$.
On $\mathcal H\le L_0$ we have, outside a set of probability
$o(p/B)$, simultaneously in $s$,
\begin{equation}\label{ct:eq:close}
                       B_s-\widehat B_s\le .001 B .
\end{equation}
Indeed the gate is one if also $\mathcal H(w-sV)\le A_*$
by the convex sublevels. For likelihoods, apply
\eqref{tr:weighted} to the sublist with weights
$R_V(G)=e^{\mathcal H(G)/8}$, log convex with bounded
second moment by Lemma~\ref{bg:weak}. At failure the
weighted sum exceeds $.001B e^{3D/8}$. Clipping at twice
this level bounds the failure probability by
$O(pD e^{-3D/8}/B)$. For narrow densities use the simple translation
above. On $|Z|\le D^3$, $G+\lambda Z U$ has in its
scalar coordinate a point of magnitude less than one.
If it lies outside a convex sublevel, the full scalar
normal has probability at least $Q(1)$ of being outside
that sublevel for this $G$. Thus at each fixed $s$ the
expected mass with $\mathcal H(w-sV)>D^{10}-1$ is at most
$Cp(e^{-D^{10}}+e^{-D^3/2})$. Use a mesh of spacing
$d^{-4}$ and the $3d$ spatial Lipschitz bound for $\mathcal H$,
together with \eqref{ct:eq:time} for each term. The mesh
has $e^{O(D)}$ points here.

Use the field
\[
 J(w)=\int_{\mathcal I}\sum_V V\mu_s(V,w)\dd s=\nabla P(w)
\]
where $J(w)$ denotes a vector only in this proof.
For the narrow densities a potential is obtained by integrating each summand
$\mu_s$ from $-\infty$ to $X_U$ in its scalar variable,
multiplying by $d$ and integrating in $s$. For likelihoods use
$\int_{\mathcal I} B_s\dd s/s$. In both cases $P$ is convex and
$0\le P\le C\int_{\mathcal I} B_s\dd s$. Directly
\begin{equation}\label{ct:eq:div}
 \Div_\gamma J=B_{l_0}-B_{r_0}+E_d,\qquad
            |E_d|\le e^{-c d^2/D^{50}}e^{\mathcal H} .
\end{equation}
The error is zero for likelihoods. For narrow densities its integrand is
$\sum_U d(A'_d(X_U)-X_U)\mu_s(V,w)$.
It vanishes on $[d/2,2d]$ termwise, and outside that
interval the ratio of the absolute summand to the term
at twice the width is at most $e^{-c d^2/D^{50}}$.

Run $\dot Z_u=J(Z_u)$ from $Z_0=w$ until exit at
$\mathcal H=L_0+1$ or time $2\delta_2/B$. Here $\delta_2>0$ is
small and the flow is bounded on the cap for fixed data.
The probability of such an exit starting at $\mathcal H\le L_0$
is $O(\delta_2 e^{C\delta_2}p/B)$. To see this, let $\chi$
increase from zero at $L_0$ to one at $L_0+1$ with bounded
slope. By integration by parts,
\[
 \E J\cdot\nabla\chi(\mathcal H)
      =\E\chi(\mathcal H)(B_{r_0}-B_{l_0}-E_d)\le C p .
\]
Indeed $\E|E_d|\le C p$ by the componentwise bound above
and $\E B_s^{(2)}\le p$ for the narrow densities. The expected negative part
is at most $C p$ by the spatial bound in the passage proof.
All these calculations are integrable in fixed dimension
by exponential growth bounds and Lipschitz continuity of $\mathcal H$.
An exit pays at least one in the integral of the positive
part, and before exit the flow is injective with Gaussian
Jacobian at least $e^{-C\delta_2}$ by \eqref{ct:eq:div}.
Indeed the variational equation for the derivative of this
$C^1$ flow gives log Gaussian Jacobian derivative
$\Div_\gamma J(Z_u)$, and uniqueness gives injectivity.
The exceptional nondifferentiability set of the ramp is null
for almost every time along almost every surviving trajectory
by the change of variables and Fubini.

On survivors set $X_u=Z_u-w$. The derivative
$\|J(Z_u)\|^2$ of $P(Z_u)$ is nondecreasing. Hence up to
$u=\delta_2/B$,
\begin{equation}\label{ct:eq:aux}
       \|J(Z_u)\|\le C_{\delta_2} B\sqrt h,\qquad
                   \|X_u\|\le C_{\delta_2}\sqrt h
\end{equation}
by $P(Z_u)\le C hB$ through twice this time. Omit
from the insertion of labels below those with
$V\cdot X_{\delta_2/B}>C_1$. At each $s$ the loss in
$\mu_s(V,w)$ is at most $C B e^{-.4C_1}$ by the lower
log derivative and the cap on $Z_{\delta_2/B}$.

Fix an auxiliary point and $r\in\mathcal I$ such that $w=W_r$
survives, with its $V$ passing this last test. Set
$M_1=1+\sqrt h\|e(G)\|$. Let $\mathcal V_s$ be the labels
$V'$ such that $\mathcal H(W_x-\theta s V')\le A_*+1$ for some
$x\in\mathcal I$, $x\le r$ and $\theta\in[1/4,1/2]$. We claim
\begin{equation}\label{ct:eq:exposure}
 \int_{\mathcal I}\sum_{V'\in\mathcal V_s}(d_1\cdot V')_+
                          \mu_s(V',W_r)\dd s
                    \le C B e^{C M_1}.
\end{equation}
The constants here can depend on $\delta_2,C_1$.

For any $Q'$ with $\mathcal H(Q')\le A_*+1$,
\eqref{ct:eq:interp} yields
\[
            (Q'-Z_u)\cdot J(Z_u)\le C h B(1+A_*),
\]
also on arbitrary sublists in the field, since
$x\log(1+c/x)$ is increasing for $x>0$.
Write $a_u=d_1\cdot X_u$. Using $Q'=z_0$ gives
$a'_u\ge-C B$ by \eqref{ct:eq:aux} and $r-s_*\ge1/2$.
The last test on $V$ and \eqref{ct:eq:aux} give
$a_{\delta_2/B}\le C M_1$. Thus
$\int_0^{\delta_2/B}(a'_u)_+\dd u\le C M_1$.
For $V'\in\mathcal V_s$ instead use
$Q'=W_r-(r-x)d_1-\theta sV'$. We obtain
\[
 sV'\cdot J(Z_u)\ge-C(B+(a'_u)_+),\qquad
            \mu_s(V',Z_u)\ge e^{-C M_1}\mu_s(V',W_r).
\]
The second inequality follows by integration using the
upper log derivative when the projection is negative.
To bound negative contributions to $a'_u$, use $Q'=z_0$
on $d_1\cdot V'<0$ and note
\[
 \int_{\mathcal I}\sum_{V'} |V'\cdot X_u|\mu_s(V',Z_u)\dd s
          \le J(Z_u)\cdot X_u+C\int_{\mathcal I} B_s(w)\dd s\le C B .
\]
Indeed the negative projections times the new weight are
bounded by a constant times the initial weight by the
lower log derivative. Thus $a'_u$ bounds from below the
left side of \eqref{ct:eq:exposure} times $e^{-C M_1}$,
minus $C B$. Integrate through $\delta_2/B$ to prove
\eqref{ct:eq:exposure}.

It follows that for a nonnegative $A_r(s)$ with
$\int_{\mathcal I} A_r(s)\dd s\le C B e^{C M_1}$ we have
\begin{equation}\label{ct:eq:space}
   \widehat B_s(W_{x'})-\widehat B_s(W_x)
          \le (x'-x) A_r(s)\quad(l_0\le x\le x'\le r).
\end{equation}
Indeed $\mathcal H(W_x)\le L_0+O(hD)$ by interpolation towards
$z_0$. The increasing components multiplied by their
gates cost at most a constant times the integrand of
\eqref{ct:eq:exposure}, by monotonicity and the upper log
derivative. To control the gate write
$q_0(x,\theta)=\mathcal H(W_x-\theta sV')$. The directional bound
towards $z_0$ gives almost everywhere on this plane
\[
  (x-s_*)\partial_x q_0+\theta\partial_\theta q_0\ge-C D.
\]
Multiply by $k'(q_0)\le0$ and integrate in $\theta$.
Integration by parts on $\theta\partial_\theta k(q_0)$
shows that $\partial_x g_{s,V'}(W_x)\le C D$.
This costs $C D B$ in $A_r(s)$, sufficient since
$|\mathcal I|D=O(1)$.

\subsection{Projecting the maximizing points}

Discard failures of \eqref{ct:eq:close}, exits of the auxiliary
flow and observations with more than $N$ passages from
below $.7B$ to above $.9B$. By taking $\delta_2$ small,
$N$ large and then $D$ large, this costs at most
$\delta_1 p/2$ in units of $B$. Set aside also the endpoint
term of \eqref{tr:projectineq}. For each remaining $w$ and
$.3B\le\beta\le.4B$, maximize
\begin{equation}\label{ct:eq:max}
          \int_{y_*(w)}^t(\widehat B_s(w)-\beta)\dd s,
                            \qquad y_*(w)\le t\le r_0 .
\end{equation}
The endpoint derivatives show that each maximum is
interior, with $\widehat B_t(w)=\beta$ and
$\partial_t\widehat B_t(w)\le0$. We call these points
contacts. The one-dimensional area formula gives the next bound,
since the image of the contacts contains the entire
interval of $\beta$. Apply Lemma~\ref{bg:area} on the
countably many open components of strictly negative
derivative and use the null image of the critical set.
\[
       .1 B\le \int_{\{t:\ {\rm contact}\}}
                         (-\partial_t\widehat B_t)(w)\dd t .
\]
The integral starts with $w$ fixed. At each contact the
mass in $\mu_t$ after the allowed deletion, the restriction
on $Z$ when present and the label test of \eqref{ct:eq:aux} is at least $.25B$
for large $C_1$. Insert this retained mass divided by
$.25B$ on the right and use \eqref{ct:eq:area}.

We verify that on each line, over the contacts $\mathcal J$
which retain its label and meet the surviving conditions,
\begin{equation}\label{ct:eq:drops}
 \int_{\mathcal J}(-\partial_t\widehat B_t)(W_t)\dd t\le C B e^{CM_1}.
\end{equation}
Fix $r\in\mathcal J$ and consider $t\le r$. The function
$\beta(t)=\widehat B_t(W_t)$ is Lipschitz there.
By \eqref{ct:eq:space}, at almost every such contact
\[
             -\partial_t\widehat B_t(W_t)
                       \le-\beta'(t)+A_r(t).
\]
To see this, in a forward difference first vary the point
on the line at fixed strength, then the strength, using
continuity of the partial derivative. For $t<t'$ in
$\mathcal J$ with $y_*(W_{t'})\le t$, use both maximizing
conditions in \eqref{ct:eq:max} to obtain
\[
 \beta(t')-\beta(t)
    \le\frac1{t'-t}\int_t^{t'}
          (\widehat B_s(W_{t'})-\widehat B_s(W_t))\dd s
    \le\int_t^{t'} A_r(s)\dd s .
\]
Thus on each class whose intervals $[y_*(W_t),t]$
have a common point, $\beta(t)-\int_{l_0}^t A_r$
is nonincreasing, with range at most $C B e^{CM_1}$.
The integral of its negative derivative there is bounded
by this range, by extending monotonically across gaps
and using equality of derivatives almost everywhere
on the class.

It suffices to meet all these intervals with $C e^{CM_1}$
points. By compactness of the corresponding power of
$\mathcal I$, it suffices to do this on finite families.
Taking the earliest right endpoint successively reduces
the question to bounding a disjoint family
$y_i\le t_i<y_{i+1}$, $y_i=y_*(W_{t_i})$. For $x\ge t_i$
up to $r$,
\[
 B_{y_i}(W_x)\ge B e^{-ChD}>.95 B
\]
by interpolation through $z_0$ and $\mathcal H(z_0)\le2D$.
Also $B_{t_i}(W_{t_i})\le .401 B$. Group the positive
distances $r-t_i$ into geometric intervals of ratio
$1+\epsilon_1$ close enough to one depending on $C_0$.
At the point $W_x$ of the last contact in a bin, convexity
between $W_{t_i}$ and $W_r$ gives $B_{t_i}(W_x)\le .52B$
for every member. Thus at most $N+1$ members are in
each bin, by the passage bound at $W_x$.

Take one representative per bin and split them into a
bounded number of classes in which successive distances
decrease by a factor at least four. In each class
$[t_i,m_i]$ with $m_i=(t_i+r)/2$ are disjoint.
The average of $\widehat B_s(W_{t_i})$ on this interval
is at most $.4B$ by \eqref{ct:eq:max}. If $B_s(W_r)\ge .7B$
throughout, \eqref{ct:eq:close} and \eqref{ct:eq:space} imply
$\int_{t_i}^{m_i} A_r\ge .14 B$. There are at most
$C e^{CM_1}$ such intervals. Otherwise a value below $.7B$
at $W_r$ is followed, when available, by a value above
$.95B$ at $y_{i+2}>t_{i+1}>m_i$ there. Counting every
third position gives at most $3(N+1)$ such intervals
apart from endpoints. A contact at $r$ adds at most one.
This proves the claimed bound on classes. Exhausting
$\mathcal J$ by its portions through $r$ proves \eqref{ct:eq:drops},
enlarging $C$ in the exponential.

The product of \eqref{ct:eq:drops} with $\sup_t J^*_t$
is at most $C B$ by \eqref{ct:eq:jac}, since
$M_1=1+\sqrt h\|e(G)\|$. Thus we may exclude
$R_e+|\Div_\gamma e|>C_{\delta_1}D$ at additional cost
$\delta_1 p/2$ by \eqref{ct:eq:transport}. Take $\mathcal R(E')$
to consist of the remaining auxiliary points with strictly
positive integral in \eqref{ct:eq:drops}. The contact condition
is Borel, since the maximum is tested by continuity on
a compact interval. Hence the integral test is measurable
and the contacts on each resulting line have positive length. This proves
\eqref{tr:projectineq}. The claim about the additional
point $x$ follows since the integral in \eqref{ct:eq:max}
increases throughout that interval if $x>y_*$.

\subsection{The order on a line}

For two contacts as in Lemma~\ref{tr:project}, $t'\le t$
would imply $\mathcal H(W_{t'})\le\log B+C_0+O(hD)$ by interpolation
through $z_0$, contradicting $B'\le2 e^{\mathcal H(W_{t'})}$.
Let $a'_*=\log(B'/B)$ and $y'=y_*(W_{t'})$.
For every $s$ the labels with
$(t'-t)d_1\cdot V'\le a'_*/6$ have $\mu_s$-mass
at $W_{t'}$ at most $2B'e^{C_0-a'_*/2}$ by the upper log derivative and the cap at
$W_t$. On $[y',t']$ the average of $\widehat B_s(W_{t'})$
is at least $.3B'$ by \eqref{ct:eq:max} for the higher level.
Every label contributing to it is in $\mathcal V_s$
for $r=t'$ at that level. From \eqref{ct:eq:exposure}
with $M_1\le2$ for large $D$,
\[
                         t'-y'\le C(t'-t)/a'_* .
\]
This proves \eqref{tr:order} and finishes
Lemma~\ref{tr:project}. \hfill$\square$

\section{A later threshold near the assigned point}\label{ct:move}
Return to \eqref{ct:range} and the narrow densities.
In group $J$ a probability of arbitrary precision means
$O(d^{-M_0})$ for any prescribed fixed $M_0$ by choosing
the input precision and test constants sufficiently large.
Since $\ell=\log d\asymp D$, this allows unions over
polynomially many tests in $d$ and all relevant assignments.

\begin{prop}\label{ct:later}
After restriction preserving \eqref{ct:cost}, each
$W\in E_{a,J}$ has the representation $W=W_t$ of
\eqref{ct:eq:rayI} with \eqref{ct:eq:contact}, $|Z|\le D^3$,
and a further point on the same line, also in the retained
pool used to find the representations,
\begin{equation}\label{ct:eq:later}
 W^+=W_{t_+}=(1+\theta)W-\theta z_0,\qquad
 0<\theta\le e^{-\epsilon D/4},\qquad y(W^+)>dt .
\end{equation}
If $s\in\mathcal I$ is at most $y_*(W)$, or if $B_x(W)\ge .49 B$
throughout $[y_*(W),s]$, then
\begin{equation}\label{ct:eq:buffer}
                         d(t-s)\ge 10\ell^{30}/d .
\end{equation}
We can remove any ordinary exceptional observations of
negligible cost from the pool before choosing either point.

For the first point fix a mesh of spacing at most $d^{-6}$
and size $O(d^6)$, and let $t_0$ be the mesh value obtained
by a fixed rounding rule within $d^{-6}$ of $t$. Prescribe
tests indexed by $U,t_0$ with failure of arbitrary precision
under $W\sim N(t_0V,I)$ with the usual conditional law of
any additional observations given $W$. The choice of $U,t$
can ensure conditional failure probability at most $d^{-M_0}$
at the first point, for any prescribed precision, before
drawing the additional observations.
\end{prop}

\begin{proof}
In \eqref{ct:eq:radial} restrict to $|X_U-sd|\le D^{60}/(sd)$.
By \eqref{md:mom} and Lemma~\ref{ct:near} we can delete
at most $.003 B$ so that every remaining label has
neighbors in the box of radial mass at least $bD^{-100}$
with $d^2 U\cdot U'\ge e^{\epsilon D}/2$. Use the lemma on
the sublist $J$ itself. In particular, at any first contact
$W_t$ with surviving $U$, the proof of \eqref{ct:eq:partner}
gives
\begin{equation}\label{ct:eq:exitI}
                   W_t+e^{-3\epsilon D/4}V\notin\mathcal K ,
\end{equation}
since the gain is at least $\exp(e^{\epsilon D/4}/2)$.
If $t'>t$ is another contact on this line, then
$W_{t'}\in\mathcal K$ by \eqref{md:shells}. Also $z_0+V/4\in\mathcal K$
by construction. Interpolating these two points gives
\[
                   W_t+\frac{t'-t}{4(t'-s_*)}V\in\mathcal K .
\]
This and $W_t\in\mathcal K$ imply $t'-t\le e^{-\epsilon D/2}$
for large $D$.

To enforce the tests, omit $|X_U-sd|>\lambda D^3$ at an
additional loss $o(B)$ uniformly in $s$ on the assignments
by \eqref{md:mom}. On this smaller box, writing $s_0$ for
the rounded value of $s$,
\[
 \mu_s(V,w)\gamma(\dd w)
             \le C d\pi_U N(s_0 V,I)(\dd w)
\]
by the scalar density ratio since $|X_U-s_0d|=o(1)$.
For each $U,s_0$ mark observations where conditional failure
exceeds $d^{-M_0}$. By Markov these sets have arbitrarily
high precision under the respective shifted laws.
The bound on densities controls every $s$ rounding to
that $s_0$ by the same envelope. Sum over the mesh and in
$U$ with weights $\pi_U$. Markov now shows that, off a set
of arbitrary precision under $\gamma$, the marked labels
cost less than $.001 B$ simultaneously in $s$ on the boxes.
Delete them before applying Lemma~\ref{tr:project}.
This argument applies to the union of the prescribed tests
provided the input error after union still has arbitrary
precision.

For the buffer, $t>y_*$ by \eqref{ct:eq:contact}.
Any $s\ge y_*$ as stated is also below $t$, and
\eqref{ct:eq:time} gives \eqref{ct:eq:buffer} by the drop
from at least $.49B$ to at most $.401B$, since $D^{50}\gg
\ell^{30}$. The same bound follows at all $s<y_*$.

For completeness we carry out the selection measurably.
At each $w$ test possible witnesses $U,t,t_+$ for all the
preceding requirements including $W^+$ in the pool. The
auxiliary variables are recovered from $w,U,t$ by inverting
\eqref{ct:eq:rayI}, with a Borel dependence by iteration
of the inverse equation. The tests are Borel, using the
buffer only on the closed connected interval from $y_*$,
whose right endpoint can be computed by continuity. For
each label use ordinary two-dimensional Lebesgue measure
in $(t,t_+)$. On points with positive measure of witnesses
for some label, we may select one measurably up to null
sets. Indeed independent uniform trials on the finite
label list and both time intervals succeed almost surely
eventually at each such point. By Fubini we can fix a
sequence of trials succeeding almost everywhere there.

If the remaining points with zero measure of witnesses
had cost at least a prescribed small fixed multiple of $D$,
apply Lemma~\ref{tr:project} to those subsets of the
assignments. Choose $\delta_1$ sufficiently small for
that multiple, using the corresponding contact constant
in the witness tests. The cap $L_0$ is available by
\eqref{ct:cost} and \eqref{md:mom}. The first term of
\eqref{tr:projectineq} sums to $O(\delta_1 D)$ and the
endpoint term to $O(1)$, since for each $J$ the levels
$B\le B_{r_0}/.3$ sum to $O(B_{r_0})$ and $\E B_{r_0}\le p_J$.
Thus the projected masses sum to at least $cD$.
Under the single law $\sum_U\pi_U\nu_U$ of mass at most
one, a set of positive measure has contacts at two
sufficiently separated levels, since a bounded number per
point could contribute only $O(1)$. Choose the indices in
a fixed order. The two contact sets on each such line
have positive lengths. Every pair from them works by
\eqref{tr:order} and the bound just proved on $t_+-t$,
since $\theta=(t_+-t)/(t-s_*)$. This gives a positive
integral in the auxiliary law and the two times. Change
variables at fixed $t$ by \eqref{ct:eq:area}, with positive
Jacobian, and apply Fubini. This contradicts zero measure
of witnesses at the first points and proves the assertion.
\end{proof}

\subsection{Estimating the reference point}\label{ct:rotation}
With $P$ the perpendicular projection onto $U^\perp$, put
\[
 B_r^0=I+(r-1)e,\qquad \bar r=(t_0 d-a_U)/(d-a_U),\qquad
 \bar z(w)=a_U U+S((B_{\bar r}^0)^{-1}P w)\in\mathcal C.
\]
In the prior test $w\sim N(t_0V,I)$ take
$w_*=\nu w+\sigma N_*$ with independent standard noise,
$\nu^2+\sigma^2=1$, $\nu>0$, $d\sigma\le C\sqrt\ell$.
Then, up to errors of arbitrary precision,
\begin{equation}\label{ct:anchor}
 d\|(w-\bar z(w))-\nu(w_*-\bar z(w_*))\|\le C'\ell^2 .
\end{equation}
For standard Gaussian $G,G'$ jointly Gaussian with correlation
$\cos\varphi$ times the identity, and a Lipschitz vector
function $f$, we use for $p\ge2$
\[
 \|\,\|f(G)-f(G')\|\,\|_{L^p}
 \le C\sqrt p\,|\varphi|\,
               \|\,\|Df\|_{\HS}\,\|_{L^p}.
\]
Integrate the derivative on the circular arc from $G$ to
$G'$ in a pair of independent standard vectors. The velocity
at each angle is standard normal independent of the point,
so the bound follows by the scalar Gaussian moment estimate
row by row and Minkowski. The chain rule along the arcs
holds by Fubini and Lemma~\ref{bg:area}.
Take $f=e\circ(B_{\bar r}^0)^{-1}$. The inverse is
$2$-Lipschitz and the Jacobian of $B_{\bar r}^0$ is bounded
above in Gaussian units by \eqref{tr:tail}. Thus the
$L^p$ norms of $\|f\|$ and $\|Df\|_{\HS}$ are
$O(\sqrt{D+p})$ by change of variables and \eqref{ct:eq:transport}.
In perpendicular coordinates
$u-S((B_{\bar r}^0)^{-1}u)=\bar r f(u)$.
Apply the rotation estimate to $Pw,Pw_*$ with $p$ a
sufficiently large multiple of $\ell$ and use Markov.
For the remaining scalar coordinate use normal tails and
$d^2(1-\nu)=O(\ell)$. This proves \eqref{ct:anchor}.
At $w=W_t$ and the rounded $t_0$,
\[
                 d\|\bar z(w)-z_0\|\le \ell^{C'}
\]
deterministically by the inverse Lipschitz bound,
\eqref{ct:eq:contact} and
$|r_t-\bar r|\le C(d^{-6}+D^{53}/d^2)$.

\subsection{Adding noise after selection}\label{ct:noise}
Let $W_{\rm n}=r_B W+\sigma_B N$ with independent standard
noise, $r_B=\sqrt{1-\sigma_B^2}$ and $d\sigma_B=o(1)$.
Parameters are fixed by the group. At a witness from
Proposition~\ref{ct:later} we can require, losing an
arbitrarily small fixed multiple of $D$ in cost,
\[
 B_{y_*}(W_{\rm n})\ge .94B,\qquad
 B_t(W_{\rm n})\le .43B,\qquad
 \mathfrak H_J(W_{\rm n})\le\log B+C_1.
\]
We can also bound the number of successive passages from
below $.84B$ to above $.90B$ by a fixed $N_0$ at both
observations. For the cap and passage cutoffs use
\eqref{ct:cap} and Lemma~\ref{tr:project} at each standard
marginal. Summing weighted errors costs
$O(D(e^{-C_1}+1/N_0))$.

For the first two tests, given $W$ before drawing noise,
use just the specified strengths. On $|X_U|\le3d$ the
scalar change has conditional mean of magnitude at most
$3d\sigma_B^2$ and standard deviation $\sigma_B$.
The bound $3d$ on the log derivative gives expected
absolute change at most $O(d\sigma_B)$ times the old
mass by the normal exponential moment. Outside this box
the expected new weight is at most a multiple
$C\exp(Cd\sigma_B^2|X_U|)$ of the old one. The tangent
correction $\exp(A_d(X_U)-X_U^2/2)$ absorbs this
multiplier with a factor $e^{-c d^2}$. Using
\eqref{md:mom} and \eqref{ct:cost} gives conditional error
$o(1)$ for the two tests. The whole weighted cost is
$O(D)$, so this suffices. The same argument as for
\eqref{ct:eq:buffer} shows that this buffer also holds
for $s\ge y_*$ when $B_v(W_{\rm n})\ge .55B$ throughout
$[y_*,s]$.

\part{Local estimates for Gaussian rejection counts}

\section{Recovering projections after successive restrictions}\label{rf:sec}
Throughout this section $T$ is the maximum word length.
We construct the fields that will keep many near-threshold
projections controlled as the conditioning set is subdivided.
Suppose a standard Gaussian vector $G$ is conditioned to
lie in a convex set $E$. For each partition of $E$, imagine
recording a few directions $v$ for which $v\cdot G$ is
large, and the approximate projection of $G$ on their
span. We seek a short vector that recovers these projections
after division by a large scale $S$. We also want to refine
this choice repeatedly. At each step the new vector should
retain the earlier projections and avoid a significant
decrease when tested against certain supporting slopes at
$G$. Merely choosing a new conditional mean at every step
does not supply the required sign estimate.

Here is a precise formulation. All spaces are finite
dimensional, with no restriction on their dimensions as
$S\to\infty$. Use $S^{o(1)}$ for positive bounds that
are at most $S^\eta$ eventually for each fixed $\eta>0$.
Constants in the hypotheses below are fixed and can be
enlarged from line to line. Let $\gamma$ be standard
Gaussian measure on $\RR^n$ and let $E$ be a convex Borel
set with
\[
                       \gamma(E)\ge e^{-S^{.2}} .
\]
Write $\mu=\gamma(\cdot\mid E)$ and $G\sim\mu$.

\paragraph{Lists and partitions.}
A finite list consists of functions
\begin{equation}\label{rf:rows}
       z_j(y)=S v_j\cdot y-S^2 b_j,\qquad
       |v_j|\le C,\qquad |b_j|\le C.
\end{equation}
For a given normalizing constant $K\ge1$ assume
\begin{equation}\label{rf:counts}
 \#\{j:z_j(y)\ge-l\}\le K\exp(S^{.2}+Cl)
       \quad (y\in\overline E,\ l\ge0),\qquad
                 \#\{j\}\le K e^{CS^2}.
\end{equation}
We allow $\exp(S^{o(1)})$ prescribed lists. Call a row
active at $G$ if $z_j(G)\ge-S^{.2}$. The number $K$
may vary among lists.

Fix at most $\exp(S^{o(1)})$ finite Borel partitions of
$E$ into convex cells. In each partition the cell index
can be specified by at most $r$ active row indices from
the lists with $K=1$, together with a symbol from a set
of size at most $\exp(S^{.2})$. Here $1\le r\le S^{o(1)}$.
The rows specified by a cell must be active throughout
the cell. These rules concern the cell index itself.
They impose no restriction on how the partition is
later chosen from the family. A cell may also specify a
linear subspace $D$, determined by its index, for which
\begin{equation}\label{rf:record}
                 \operatorname{diam}(P_D\,\mathrm{cell})\le S^{.3}.
\end{equation}
Here $P_D$ denotes orthogonal projection. No such
requirement is imposed if no subspace is recorded.

\paragraph{Words and tests.}
A word $\omega$ is an ordered sequence of the prescribed
partitions, with repetitions allowed. Use all lengths up to
\[
                  T=\lfloor 10^{-5}\log S\rfloor .
\]
At $G$ the word determines a string of realized cell
indices. It records the subspaces specified by those cells.
Fix also a family $\mathcal F$ of at most $\exp(S^{o(1)})$
convex $1$-Lipschitz functions on $\RR^n$.
An approximate subgradient of $f$ at $G$ means a vector
$V$ of norm at most one satisfying
\begin{equation}\label{rf:slope}
    V\cdot(G-y)\ge f(G)-f(y)-1\quad(y\in\RR^n).
\end{equation}

\begin{thm}\label{rf:main}
There exist measurable fields $h_\omega(G)$ with
$h_\varnothing=0$. For any extension $\omega i$ by one
partition, write $d_{\omega i}=h_{\omega i}-h_\omega$.
They have the following properties for all sufficiently
large $S$.

\begin{enumerate}
\item On each fixed string of positive probability,
$d_{\omega i}$ has an extension to $\RR^n$ of norm
at most $C_1\sqrt r$ and with derivative of
Hilbert--Schmidt norm at most $S^{.05}$. The derivative
bound also holds for the whole sum $h_\omega$ with
the string fixed.
\item Outside $\mu$-probability at most $\exp(-S^{.1})$,
simultaneously for all words, extensions and test
functions, every $V$ as in \eqref{rf:slope} satisfies
\begin{equation}\label{rf:weak}
                  V\cdot d_{\omega i}(G)\ge -S^{-.003}.
\end{equation}
On the same event for each increment $d$ there is
a vector $\widetilde d$ with
\begin{equation}\label{rf:precise}
  |d-\widetilde d|\le S^{-.003},\qquad
  \widetilde d=\lambda (G-y)/S,\quad
         y\in\overline E,\qquad 0\le\lambda\le S^{.0001}.
\end{equation}
\item On that event at every nonempty word, for every
recorded $D$,
\begin{equation}\label{rf:recover}
                     |P_D(h_\omega-G/S)|\le S^{-.003}.
\end{equation}
For each list we have
\begin{equation}\label{rf:tube}
 \frac1K\sum_{j\ {\rm active}}
 \left(|v_j\cdot(h_\omega-G/S)|
      -C_2\dist(v_j,D)^2-S^{-.003}\right)_+
                                \le e^{-S^{.1}}.
\end{equation}
\end{enumerate}
\end{thm}

The fields can be chosen independently of $\mathcal F$.
Thus one may condition on independent information when
prescribing that family. The exceptional set may depend
on the family.

\begin{cor}\label{rf:hinge}
Suppose also for one or more lists that
\begin{equation}\label{rf:hingeupper}
     \frac1K\sum_j (z_j(y)-A_0)_+\le S^{-D_0}
                       \quad (y\in\overline E)
\end{equation}
where $A_0\ge1$ is $S^{o(1)}$ and $D_0>0$ is fixed.
For the rows with $|z_j(G)|\le A_0$, on the same event,
\begin{align}
 \frac1K\sum_j\left(-v_j\cdot\widetilde d
                           -S^{-2+.0002}\right)_+
                                  &\le S^{-D_0},\label{rf:sign}\\
 \frac1K\sum_j\left(v_j\cdot(h_\omega-G/S)-S^{-.003}\right)_+
                                  &\le S^{-D_0} . \label{rf:ceiling}
\end{align}
The first assertion applies to every increment. The second
applies to every nonempty word, including those without a
recorded subspace.
\end{cor}

The first estimate follows immediately from
\eqref{rf:precise} and \eqref{rf:hingeupper}. The second will
follow from the formula for $h_\omega$ below. The distinction
between the two estimates matters for a large number of
rows with tiny weights. The error $S^{-.003}$ in norm
in \eqref{rf:precise} is useful against a single direction,
while \eqref{rf:sign} allows much finer control of negative
parts.

\paragraph{Outline.}
We couple two stochastic localization processes and bound
their entropies under Gaussian restrictions.
At each step we follow the conditional law before and
after a cell index is revealed. The comparison of means
at the end of an observation interval gives the sign
in \eqref{rf:weak}. To pass to the next step we instead
stop at a random time in that interval. The relation
between these two operations, proved in
Section~\ref{rf:inter}, is a conditional expectation identity.
It makes the earlier information available at the next
step. A reduced list of possible cell indices then bounds
the cost of the new observation. The time bound is needed
because a cumulative exponential factor multiplies the
remaining posterior error.

\subsection{Preliminaries on Gaussian restrictions}

Write $H(\nu\mid q)$ for relative entropy, $u_q$ for
the mean of a law and $K_q$ for its covariance. Use
$|z|_R^2=z^\top Rz$ and the positive semidefinite order
on symmetric matrices. In this section a restriction is
always normalized. If $q$ is a restriction of
$N(m,R^{-1})$ to a convex set of positive probability,
$R$ positive definite, then
\begin{align}
 K_q&\preceq R^{-1},\qquad
 H(\nu\mid q)\ge |u_\nu-u_q|_R^2/2, \label{rf:cov}\\
   \inf\E|X-Y|_R^2&\le 2H(\nu\mid q),\qquad X\sim\nu,\ Y\sim q .
                                             \label{rf:transport}
\end{align}
Here is a short proof. First let $q=\gamma$. In one dimension
let $Y\sim\gamma$ and let $X=t(Y)$ be the increasing quantile
map to a smooth density relative to $\gamma$ bounded between
two positive constants. Then
\[
 H(\nu\mid\gamma)=\E[(t(Y)^2-Y^2)/2-\log t'(Y)]
  =\tfrac12\E|X-Y|^2+\E[t'(Y)-1-\log t'(Y)].
\]
Indeed comparable tail probabilities imply $|t(y)|=O(1+|y|)$,
so integration by parts on finite intervals and passage to
the limit justify the second equality. The last term is
nonnegative. In finite dimension produce $X_i$ from $Y_i$
by the quantile map to the conditional law given $X_{<i}$.
For smooth positive likelihoods bounded above and below with
bounded derivatives, the same bounds hold for these conditional
likelihoods for each fixed past. Summing the scalar inequalities
gives \eqref{rf:transport} by the factorization of densities.
For finite entropy truncate the likelihood above and below
at $j,1/j$, normalize and apply $P_s$ for $s\downarrow0$.
The laws converge in total variation and the entropies
converge, first by bounded convergence in measure and then
by integrability of the original entropy. Joint laws are
tight and squared cost is lower semicontinuous. This proves
the Gaussian case.

In general take $L$ pushing $\gamma$ to $q$ by applying
Lemma~\ref{bg:contraction} in whitened coordinates and
undoing the whitening. Then $|L(u)-L(v)|_R\le |u-v|$.
Pull back $\dd\nu/\dd q$ along $L$. This gives a density
relative to $\gamma$ with the same entropy. Apply the Gaussian
case and map both coordinates by $L$ to prove
\eqref{rf:transport}. Jensen gives the mean inequality.
The covariance bound follows by applying
Lemma~\ref{bg:concentration} to each linear functional of
$R^{1/2}L$ and comparing second derivatives at zero.

Here are useful consequences when $R\succeq a I$, $a>0$.
For a $1$-Lipschitz function $f$, the probability of either
one-sided deviation by $v$ from its mean is at most
$\exp(-a v^2/2)$. Apply \eqref{rf:transport} with $\nu$
the restriction to the deviation event and bound the
difference of means by the root mean square distance.
For polynomials of degree at most two,
\begin{equation}\label{rf:poincare}
                \operatorname{Var}_q f\le a^{-1}
                                  \E_q|\nabla f|^2 .
\end{equation}
Indeed take $\dd\nu=(1+t\varphi)\dd q$ with $\varphi$
bounded and centered. Twice the entropy is
$t^2\E_q\varphi^2+o(t^2)$. Taylor expansion at $Y$ for
a coupling as in \eqref{rf:transport} bounds
$|t\E_q f\varphi|$ by the product of the root mean
square gradient and the root mean square distance,
plus a constant times the mean squared distance.
Divide by $t>0$ and let $t\downarrow0$. Taking bounded
centered approximations to $f-\E_q f$ proves the claim.

We use repeatedly the Gaussian maximum entropy bound.
If the covariance $K$ of a law $\nu$ is positive definite,
then
\begin{equation}\label{rf:gaussH}
 H(\nu\mid N(m,P))\ge
     \tfrac12 |u_\nu-m|_{P^{-1}}^2+\mathcal J(P^{-1/2}KP^{-1/2}),
 \qquad
 \mathcal J(A)=\tfrac12\tr(A-I-\log A).
\end{equation}
Subtract the nonnegative entropy relative to
$N(u_\nu,K)$ to obtain the right side.
For $0\prec A\preceq I$, $\|I-A\|_{\HS}^2\le4\mathcal J(A)$
by applying the scalar inequality to its eigenvalues.

\subsection{One step and the accumulated precision}\label{rf:step}

Fix a word for now. The construction is consistent over
common initial segments. At the start of each step let $s$
be the time already used. The history consists of the
earlier cell indices, stopping times and observations.
We will maintain the conditional description
\[
 G\ \text{has law } N(m,P)\ \text{restricted to the earlier cells
 and } E,\qquad P\preceq e^{-s} I .
\]
Initially $s=0$, $m=0$, $P=I$. In the local coordinates
\[
              x=e^{s/2}(G-m),\qquad P_0=e^s P\preceq I ,
\]
write $q_0$ for this conditional law of $x$ and $p_0$ for
its restriction to the new cell after its index is observed.
Both are Gaussian restrictions with the same unrestricted
law $N(0,P_0)$. All statements about realized cell strings
may omit those of probability zero.

Use the parameters
\begin{equation}\label{rf:params}
 s_* = .02\log S,\quad b_* = .008\log S,\quad
 b=\min(b_*,s_*-s),\quad \delta=S^{-.06} .
\end{equation}
We run a paired process for $0\le a\le b$. Suppress $a$
in means and covariances. With $R(0)=P_0^{-1}$ set
\begin{equation}\label{rf:ctrl}
 A=(1+\delta)^{1/2}(K_q+\delta e^{-a}I)^{-1/2},
          \qquad \dot R=A^2.
\end{equation}
For $j=p,q$, use tilt vectors $\theta_j(0)=0$ and
\begin{equation}\label{rf:proc}
 \begin{split}
       \dd\theta_j&=A\dd B +A^2 u_j\dd a,\\
       j_a(\dd y)&\propto
          \exp\left(\theta_j\cdot y-\tfrac12|y|_{R-P_0^{-1}}^2\right)
                                               j_0(\dd y).
 \end{split}
\end{equation}
The same innovation Brownian motion $B$ is used for both.
We give the interpretation with the actual sample below.

\paragraph{Bounds and well-posedness.}
By \eqref{rf:cov}, $K_q\preceq R^{-1}$, and consequently
\begin{equation}\label{rf:R}
           R\succeq e^a I,\qquad
        e^a I\preceq A^2\preceq 2\delta^{-1}e^a I.
\end{equation}
For the first assertion use
$\dot R\succeq(1+\delta)(R^{-1}+\delta e^{-a}I)^{-1}$.
The least eigenvalue, locally absolutely continuous,
satisfies the corresponding scalar differential inequality
almost everywhere. At a multiple eigenvalue one can use
the least quadratic form on its eigenspace. Scalar
comparison with $e^a$ proves the claim. This argument
uses the rescaled coordinates at the start of each step,
without whitening by the whole initial matrix.

The coefficients in \eqref{rf:proc} are locally Lipschitz
in the tilt vectors and $R$ where $R$ is positive
definite. This follows by differentiating the normalizers
under the integral and using the regularization in
\eqref{rf:ctrl}. On the fixed interval $R$ stays in a
compact range of positive definite matrices, and the
mean maps have at most linear growth in their tilt vectors
since the derivatives are covariances bounded by $R^{-1}$.
Local existence with stopping and the linear growth
bound give existence and uniqueness for the whole interval.
The conditions hold also for the process with a fixed
signal $x$ described next.

\paragraph{Using the sample.}
With $x$ drawn from its true law $p_0$, observe
\begin{equation}\label{rf:obs}
       \dd O=A x\dd a+\dd W,\qquad
       \dd B=\dd O-A u_p\dd a ,
\end{equation}
with a new independent Brownian motion $W$.
The conditional law of $x$ given the observations is
$p_a$. In fact the predictable Gaussian likelihood for a
fixed possible signal $y$ is proportional to
\[
    \exp\left(y\cdot\int_0^a A\dd O-\tfrac12
                       y^\top\left(\int_0^a A^2\dd v\right)y\right).
\]
For fixed $y$ the exponential change of measure is
justified by the deterministic upper bound in
\eqref{rf:R}. Indeed, starting with Brownian $O$ the exponential
is a true martingale by stopping and the bounded second
moment (square it and factor off the exponential for twice
the integrand). Under this change of law $O-\int A y\,\dd a$
is Brownian. The product rule gives the local martingale
property and the quadratic variation is unchanged. Here and
below a continuous local martingale with identity rate of
quadratic variation starting at zero is Brownian, by applying
It\^o's formula to its complex exponentials and taking
conditional characteristic functions. Integrating the resulting identity over the
prior gives the posterior formula. The coefficients are
functions of the observations since \eqref{rf:proc} can be
solved using \eqref{rf:obs}. The innovation $B$ is a
Brownian motion in the observation filtration by the
conditional mean formula, its quadratic variation and
the characterization of Brownian motion. Thus we may use
\eqref{rf:proc} in that filtration. The law $q_a$ is an
auxiliary process and has its own linear tilt.

Draw $\sigma=\min(b,\mathcal E)$ for an independent
mean-one exponential variable $\mathcal E$. Retain only the
observations through $\sigma$ for the next step. Unused
observations of the full run are discarded. They are used
only to define the increment as a conditional expectation.
The new time is $s+\sigma$ and the new Gaussian reference
in physical coordinates has precision $e^s R(\sigma)$.
When $b=0$ the index is still revealed, with no further
observation. This proves the asserted form of the history
by induction.

The accumulated precision along the retained path, or along
such a path ending with one full run, satisfies
\begin{equation}\label{rf:phys}
     e^{s+a} I\preceq e^s R(a)\preceq
         (1+2\delta^{-1}(e^{s+a}-1)) I\preceq 2S^{.08}I .
\end{equation}
This follows by integrating \eqref{rf:R} in physical
coordinates across the steps, since the upper rate is
$2\delta^{-1}e^{s+a}$. We may fix all the independent times
in advance whenever reasoning about the retained path.

\subsection{The information cost of a cell index}\label{rf:info}

Let $k$ be the number of indices already observed. Given
the earlier history and the new index, put
\[
 H_0=H(q_0\mid N(0,P_0)),\quad H_1=H(p_0\mid q_0),
                 \qquad L_s=r e^{-s}S^2 .
\]
Here $H_0$ is the negative log mass of the earlier region
in the current Gaussian reference. The second quantity is
minus the log of the new cell probability under the old
conditional law.
\begin{lem}\label{rf:labels}
At the beginning of each step, except on an event of
probability at most $\exp(-S^{.4})$,
\begin{equation}\label{rf:H}
         H_0\le C_3(k+1)L_s,\qquad H_1\le C_3 L_s.
\end{equation}
Also $\E(H_0+H_1)\le C_4(k+1)r S^2$. These estimates hold
uniformly in any fixed values of the independent times.
\end{lem}

\begin{proof}
There is an observation with law
\begin{equation}\label{rf:scalar}
             G_*=\sqrt{1-e^{-s}}G+e^{-s/2}N ,
\end{equation}
where $N$ is standard Gaussian independent of $G$, that
can be read from the history and extra independent
randomness. To see this, the physical observation on each
piece, after adding the known offset, has differential
$\dd O'=\mathcal A G\dd v+\dd W$ with
$\mathcal A=e^{s_{\rm old}/2} A$ at cumulative time
$v=s_{\rm old}+a$. Take an additional independent Brownian
motion $W'$ and form
\[
    \dd Z=e^{v/2}\mathcal A^{-1}\dd O'
                +(I-e^v\mathcal A^{-2})^{1/2}\dd W' .
\]
The root exists by \eqref{rf:R}. Given $G$ the noise in
$Z$ is Brownian, by its quadratic variation, and the
drift is $e^{v/2}G$. Thus
$\int_0^s e^{v/2}\dd Z_v/(e^s-1)^{1/2}$ gives
\eqref{rf:scalar} for $s>0$. For $s=0$ use an independent
standard Gaussian. The extra randomness conveys no
information about $G$ given the original history.

Let $y_*$ be the nearest point of $\overline E$ to $G_*$.
Apart from probability $\le\exp(-S^{.6})$,
\[
        |G_*-y_*|\le S^{.35},\qquad |v_j\cdot N|\le S^{.35}
\]
for all the indices specifying the earlier and the next
cells, with a change of the constant on the right if needed.
For the first estimate under unconditioned input $G_*$
is standard. Its distance to $\overline E$ has mean at
most $\sqrt{2S^{.2}}$, by applying \eqref{rf:transport} to
the original Gaussian and its restriction to $E$. Use
Lipschitz concentration and then divide by $\gamma(E)$.
For the other estimates the relevant identities of the
rows in the fixed word are already determined by $G$.

On this event every one of these indices satisfies
\[
    z_j(y_*)\ge -S^{.2}-C S^2 e^{-s}-C S^{1.35}
                        \ge -C' S^2 e^{-s}.
\]
Indeed compare the row at $G_*$ to its value at $G$ using
\eqref{rf:scalar}, the bound on $b_j$ and
$1-\sqrt{1-e^{-s}}\le e^{-s}$. By \eqref{rf:counts} the
number of possibilities for the next cell index at this
$G_*$ is at most $\exp(C_5 L_s)$. Only lists with $K=1$
enter this count. We used $S^2 e^{-s}\ge S^{1.98}$ to
absorb the side symbols and the number of lists.
Condition on the earlier history and the extra randomness
and sum the conditional masses below $\exp(-C_3 L_s)$
over these possibilities. This proves the second bound
of \eqref{rf:H} for large enough $C_3$.

To control $H_0$, freeze a string $\iota$ of $k$ indices
of positive joint probability. Use those indices as inputs
to the algorithm regardless of the value of $G$, with
$G$ now an unconditioned standard Gaussian. All the
prescribed restrictions exist on every history because
the unrestricted Gaussian laws have everywhere positive
densities. With the string fixed, the conditional law of
$G$ given the observations (and the independent randomness)
is $N(m,P)$. This follows inductively from the likelihood
in Section~\ref{rf:step}, with no restrictions on the
prior. The conditional probability of agreement with
$\iota$ and membership in $E$ is therefore $\exp(-H_0)$.
Also $G_*$ is measurable in this enlarged history. Its
marginal law is standard for every frozen string.

Let the string be eligible if it passes the displayed
row bound at $y_*$ in each of its $k$ positions.
For a frozen string, conditioning first on the enlarged
history gives
\begin{align*}
 &\Prob\{\text{agreement},\ G\in E,\ H_0>h,\
                              \iota\text{ eligible}\}\\
 &\hspace{28mm}\le e^{-h}\int
       \ind\{\iota\text{ eligible at }g_*\}\dd\gamma(g_*).
\end{align*}
On agreement this experiment coincides with the actual
one before conditioning on $E$. Summing over strings
under the common integral and dividing by $\gamma(E)$
bounds the required tail, on eligibility, by
$\exp(S^{.2}+C_5 k L_s-h)$. The probability of failure of
eligibility was already bounded under the true law.
This proves the first bound in \eqref{rf:H}.

Finally, without eligibility the total number of strings
is at most $\exp(C_6 k r S^2)$ by the second count in
\eqref{rf:counts}. The same summation and integration of
the resulting tail bound prove the expectation bound
for $H_0$. For $H_1$ one can use directly the entropy
bound by the log of the number of cells.
\end{proof}

\subsection{Entropy estimates along a full run}\label{rf:entropy}

We give the stochastic estimates in detail since taking
a separate unfavorable event in every coordinate would
give a dimension dependence here. Work conditionally on
the starting history and the new index, using
\eqref{rf:proc}. Define
\begin{align*}
 X_j&=e^a K_j\quad(j=p,q),\qquad
 D_a=e^{-a}A^2=(1+\delta)(X_q+\delta I)^{-1},\\
 J_a&=I-X_qD_a,\qquad
 \Delta=u_p-u_q,\qquad
 Z=\|R^{1/2}(K_p-K_q)A\|_{\HS}.
\end{align*}
In this section write $D=D_a$ and $J=J_a$, unrelated
to a recorded subspace. We have $X_j\preceq I$, $D\succeq I$
and $0\preceq J\preceq I$. Put
\[
 \begin{split}
     H&=H(p_a\mid q_a),\qquad
     \mathcal B=H-\tfrac12|\Delta|_R^2,\qquad
     m_*=R^{-1}\theta_q,\\
     H_*&=H(q_a\mid N(m_*,R^{-1})),\qquad
     \Phi=H(q_a\mid N(u_q,e^{-a}I)).
 \end{split}
\]
All these entropy quantities, including $\mathcal B$, are
nonnegative by \eqref{rf:cov}.

\begin{lem}\label{rf:drift}
With stochastic differentials in the innovation filtration,
\begin{align}
 \dd\Delta&=(K_p-K_q)A\dd B,\label{rf:delta}\\
 \dd H&=\tfrac12 |A\Delta|^2\dd a+
                   \avg{A(K_p c-\Delta),\dd B},
       \qquad c=\theta_p-\theta_q=\int_0^a A^2\Delta\dd v,
                                                       \label{rf:pair}\\
 \dd\mathcal B&=-\tfrac12 Z^2\dd a+
       \avg{A(K_p c-\Delta-(K_p-K_q)R\Delta),\dd B},
                                                       \label{rf:def}\\
 \dd H_*&=-\tfrac12|A(u_q-m_*)|^2\dd a
                       -\avg{A(u_q-m_*),\dd B},\label{rf:star}\\
 \dd\Phi&=-\tfrac12\tr(J(I-X_q))\dd a+
               \avg{A\cov_{q_a}(x,F_a(x)),\dd B},\label{rf:phi}\\
 F_a(x)&=\log\frac{\dd q_a}{\dd N(u_q,e^{-a}I)}(x).
                                                   \nonumber
\end{align}
The last stochastic coefficient satisfies
\begin{equation}\label{rf:phinoise}
   |A\cov_{q_a}(x,F_a(x))|
          \le C\|A\|_{\op}\|R\|_{\op}
                          (\sqrt{H_*}+\sqrt{\Phi}).
\end{equation}
\end{lem}

\begin{proof}
Normalization of \eqref{rf:proc} by It\^o's formula
gives the density differential
$\dd j_a(x)=j_a(x)\avg{A(x-u_j),\dd B}$
for $j=p,q$, using densities on their fixed supports.
This proves \eqref{rf:delta} and gives
$\dd u_q=K_q A\dd B$.
On the support of $p$ the log density ratio of $p$ to
$q$ is linear with slope $c$, up to a random constant.
Its noise coefficient is $-A\Delta$ and its drift is
$\avg{A\Delta,A(x-(u_p+u_q)/2)}$. Integrating against $p$
with the product rule, the cross term has zero integral
by centering. This gives \eqref{rf:pair}. Subtracting
the differential of $|\Delta|_R^2/2$ gives
\eqref{rf:def}. All these differentiations can be made
with the parameters stopped on compact sets. The
Gaussian tails then dominate all polynomial moments
needed under each fixed restriction.

For \eqref{rf:star}, $H_*$ is the log of the quotient
of two integrals of $\exp(\theta_q\cdot x-|x|_R^2/2)$,
the first over the whole space and the second over
the support of $q_0$. For either integral with normalized
mean $u$, the log differential has noise $Au$ and drift
$\avg{Au,Au_q}-|Au|^2/2$. Take their difference.
To obtain \eqref{rf:phi}, use
\[
 \Phi=\int q_a\log q_a\dd x+
           \tfrac12 e^a\tr K_q+\tfrac n2(\log(2\pi)-a).
\]
The first drift is $\tr(A^2 K_q)/2$ and the drift of
$K_q$ is $-K_q A^2 K_q$. This gives exactly
$\tr((X_qD-I)(I-X_q))/2$. The stochastic integrands
combine to give the stated covariance with $F_a$ because
the first variation in the centering mean has zero
integral.

On the support, as a polynomial in $x-u_q$, $F_a$
has linear coefficient $R(m_*-u_q)$ and quadratic
coefficient $(e^a I-R)/2$. The squared norm of the
first is at most $2\|R\|_{\op}H_*$ by \eqref{rf:gaussH}.
For the second use
\[
 \|R-e^a I\|_{\HS}
 \le\|R\|_{\op}\|I-e^a R^{-1}\|_{\HS}
 \le\|R\|_{\op}\|I-X_q\|_{\HS}
 \le2\|R\|_{\op}\sqrt\Phi .
\]
The middle comparison uses $0\preceq X_q\preceq e^a R^{-1}
\preceq I$. Now \eqref{rf:poincare} bounds the variance
of the polynomial, using $K_q\preceq I$. Cauchy--Schwarz
against each unit linear functional gives
\eqref{rf:phinoise}.
\end{proof}

\paragraph{Passing the covariance estimate between steps.}
The new reference is generally anisotropic. The step
starts with
\begin{align}
 \Phi(0)
 &=H_0-\tfrac12|u_q(0)|^2_{P_0^{-1}}+\mathcal J(P_0)
   +\tfrac12\tr((P_0^{-1}-I)(P_0-K_q(0)))\nonumber\\
 &\le\left(\sqrt{H_0}+\sqrt{\mathcal J(P_0)}\right)^2 .
                                                    \label{rf:pass}
\end{align}
The equality follows by subtracting log Gaussian densities.
The trace uses the factors $I-P_0$ and
$I-P_0^{-1/2}K_q(0)P_0^{-1/2}$. Apply \eqref{rf:gaussH}
to bound their Hilbert--Schmidt norms.
At the following step $P_0'=e^\sigma R(\sigma)^{-1}$, so
\begin{equation}\label{rf:new}
            \mathcal J(P_0')\le\mathcal J(X_q(\sigma))
                          \le\Phi(\sigma).
\end{equation}
The first comparison holds by eigenvalue monotonicity
since $X_q(\sigma)\preceq P_0'\preceq I$ and the scalar
function decreases on $(0,1]$. It does not require
the new conditional law to equal $q_\sigma$.

\begin{lem}\label{rf:hprob}
For any fixed word, on every full run along its retained
history except on a joint event of probability at most
$\exp(-S^{.35})$,
\begin{align}
 \sup_a|\Delta(a)|^2+\sup_a\mathcal B(a)
                       +\int_0^b Z^2\dd a&\le C_7 L_s ,
                                                  \label{rf:hhp}\\
 \sup_a (H_*(a)+\Phi(a))&\le S^{2+o(1)}.          \label{rf:hhq}
\end{align}
Uniformly for a step of the word and fixed times,
\begin{equation}\label{rf:l2}
 \E|\Delta(b)|^2+\E\int_0^b Z^2\dd a+
                     \sup_{0\le a\le b}\E\Phi(a)\le S^{2+o(1)}.
\end{equation}
\end{lem}

\begin{proof}
For expectations, the nonnegative processes
$\mathcal B+\tfrac12\int Z^2\dd a$ and $\Phi$ have
nonpositive drift, so stopping and Fatou's lemma suffice.
In particular
$\E\int_0^b Z^2\dd a\le2\E\mathcal B(0)$.
The drift of $|\Delta|^2$ is
$\|(K_p-K_q)A\|_{\HS}^2\le Z^2$. Consequently
$\E|\Delta(b)|^2\le 2\E H_1$ by
$\mathcal B(0)\le H_1-|\Delta(0)|^2/2$.
Equations \eqref{rf:pass}--\eqref{rf:new} and the triangle
inequality in $L^2$ show that $\sqrt{\E\Phi(0)}$
increases by at most $\sqrt{\E H_0}$ at each new step.
Initially $\mathcal J(I)=0$. Lemma~\ref{rf:labels} and
$T=O(\log S)$ give \eqref{rf:l2}.

For the probability estimates apply Lemma~\ref{rf:labels}
at every step. We describe the conditional estimate at
one step with \eqref{rf:H} and the preceding estimates
available. Stop if the running left side in \eqref{rf:hhp}
reaches $C_7 L_s$, or if either $H_*$ or $\Phi$ increases
above its initial value by $2S^{1.6}$. With these
thresholds the bounds in \eqref{rf:hhq} are deterministic
on the stopped interval. Indeed $H_*(0)=H_0$ and
\eqref{rf:pass}--\eqref{rf:new} give a bound on
$\sqrt{\Phi}$ by a sum over at most $T$ terms of the form
$\sqrt{C_3(k+1)r S^2}+\sqrt{2}S^{.8}$.

Before stopping the noise coefficients of $\mathcal B$,
$|\Delta|^2$, $H_*$ and $\Phi$ have norm $\le S^{1.15}$.
To check this, use $\|A\|_{\op}\le2 S^{.04}$,
$\|R\|_{\op}\le2 S^{.08}$,
$|c|\le S^{1.08+o(1)}$ and $K_j\preceq I$ in
\eqref{rf:delta}--\eqref{rf:phinoise}. The noise in
$|\Delta|^2$ has coefficient $2A(K_p-K_q)\Delta$.
The scalar exponential martingale inequality therefore
bounds the probability of any of these martingale terms
exceeding $S^{1.6}$ in absolute value anywhere before
stopping by
\[
            8\exp\left(-\frac{S^{3.2}}{2(1+b_*)S^{2.3}}\right).
\]
Off this event no stopping threshold can be reached.
In fact \eqref{rf:def} and nonnegativity of $\mathcal B$
bound $\int Z^2$ by $2(H_1+S^{1.6})$, which in turn
controls the entire positive drift of $|\Delta|^2$.
Use $|\Delta(0)|^2\le 2H_1$, $L_s\ge S^{1.98}$
and a sufficiently large constant $C_7$. The other two
drifts are nonpositive. This induction is valid on
the retained histories since the necessary incoming
bound on $\mathcal J(P_0)$ can be tested there. One need
not condition on the success of any discarded portion
of a run. A union bound over the steps proves the lemma.
\end{proof}

\subsection{A conditional mean identity}\label{rf:inter}

Keep the starting history and the newly revealed index
fixed. Define, with conditional expectations in the
observation model \eqref{rf:obs},
\begin{equation}\label{rf:F}
 U(x)=\E\left[u_p(b)-u_q(0)-
                      \int_0^b(x-u_p(a))\dd a\ \biggm|\ x\right].
\end{equation}
Two representations give the result. First,
\begin{equation}\label{rf:rep1}
 U(x)=\E\left[\Delta(b)-\int_0^b
                   J_a(x-u_p(a))\dd a\ \biggm|\ x\right].
\end{equation}
Indeed the differential of $u_q$ in the observation
model given $x$ is
$K_qA\dd W+K_q A^2(x-u_p)\dd a$ and $K_qA^2=I-J_a$.
The stochastic integral has zero conditional mean.
Second,
\begin{equation}\label{rf:rep2}
             u_q(0)+U(x)=
                  x-\E[e^\sigma(x-u_p(\sigma))\mid x].
\end{equation}
Integrate the exponential density over $[0,b)$, remembering
the point mass $e^{-b}$ at $b$. These formulas include
$b=0$.

In physical coordinates let $\bar m$ be the actual
posterior mean of $G$ just before the new index and
$\bar m'$ the posterior mean at the next retained history.
Then $G-\bar m=e^{-s/2}(x-u_q(0))$ and
$G-\bar m'=e^{-s/2}(x-u_p(\sigma))$.
Define an auxiliary increment $d^0_{\omega i}$ by
averaging $e^{s/2}U(x)/S$ given $G$ over the histories
at that step, with $\omega$ the preceding word. By
\eqref{rf:rep2} this is the conditional mean of
\[
        \left(e^s(G-\bar m)-e^{s+\sigma}(G-\bar m')\right)/S.
\]
The sum of the auxiliary increments along a word therefore
equals
\begin{equation}\label{rf:tel}
 h^0_\omega(G)=\frac{G-\E_\mu G}{S}
       -\frac1S\E\left[e^{s_{\rm end}}(G-\bar m_{\rm end})\mid G\right].
\end{equation}
Here the subscript denotes the final retained history,
without any discarded observations. The sum telescopes
because only the same initial segments of the algorithm
are used by the successive increments.

\paragraph{The bounded field.}
Let $\Pi_t$ denote the nearest point projection to the
closed ball of radius $t$ about zero. Set
\begin{equation}\label{rf:d}
           d_{\omega i}(G)=\frac1S\E\left[
                e^{s/2}\Pi_{\sqrt{C_7 L_s}}\Delta(b)\mid G\right],
     \qquad h_{\omega i}=h_\omega+d_{\omega i},
     \qquad h_\varnothing=0 .
\end{equation}
The norm bound for an increment is $\sqrt{C_7 r}$.
The fields use the prescribed partitions only and are
independent of the tests $\mathcal F$.

\begin{lem}\label{rf:smooth}
For every string of positive probability the conditional
averages in \eqref{rf:d} with that string fixed extend to
smooth maps of $G$ on $\RR^n$. Each increment and the
sum along the word have derivatives of Hilbert--Schmidt
norm at most $S^{.05}$.
\end{lem}

\begin{proof}
Run the observation law with a prescribed signal $g\in\RR^n$
and the string as fixed input, just as in the proof of
Lemma~\ref{rf:labels}. All filter outputs, in particular
the bounded random vector $Y=e^{s/2}\Pi_{\sqrt{C_7 L_s}}
\Delta(b)/S$, are functions of the clocks and physical
observations. Use only the retained intervals followed by
the final full interval. Under a change of signal from $g$
to $g+y$ the likelihood on this path is
\[
 \exp(y\cdot Z_*-\tfrac12y^\top Q_* y),\qquad
 Z_*=\int\mathcal A\dd W,\qquad Q_*=\int\mathcal A^2\dd v
                                     \preceq2S^{.08}I
\]
by \eqref{rf:phys}. This is the predictable change of
drift for the physical observations including their known
offsets. The controls are the same functions of the path
under both laws. The exponential is a true martingale
at a fixed shift by the deterministic quadratic variation
bound. Since $Z_*$ has all linear exponential moments,
one may differentiate the expectation at $y=0$ to every
order in the fixed finite dimension. For each scalar
component $Y_j$ of $Y$ the gradient is $\E[Y_j Z_*]$,
of squared norm at most $2S^{.08}\E Y_j^2$ by testing
against a unit vector. Summation gives the derivative
bound $\sqrt{2C_7 r}S^{.04}$. Multiplication by $T$
still gives at most $S^{.05}$ eventually.
\end{proof}

\begin{lem}\label{rf:reg}
For a fixed word,
\[
       |h_\omega(G)-h^0_\omega(G)|\le S^{-.0044}
\]
outside $\mu$-probability at most $\exp(-S^{.25})$.
\end{lem}

\begin{proof}
We first estimate the integral in \eqref{rf:rep1}.
At each $a$, given the observation history of that full
run, $x$ has law $p_a$. The conditional mean square
of $|J_a(x-u_p)|$ is
\[
             M_a^2=e^{-a}\tr(J_a^2 X_p).
\]
Suppress $a$ on $J,D$. We have
\begin{align}
 \tr(J^2 X_p)
 &\le\tr(J^2 X_q)+
   \|J\|_{\HS}\|J D^{-1/2}\|_{\op}
                \|(X_p-X_q)D^{1/2}\|_{\HS} \nonumber\\
 &\le C\delta\|I-X_q\|_{\HS}^2+
         C\sqrt\delta\,\|I-X_q\|_{\HS} Z .             \label{rf:j}
\end{align}
For the first line take the Hilbert--Schmidt inner product
after inserting powers of $D$ and using commutation with
$J$. For the second diagonalize $X_q$ and use
$J=\delta(I-X_q)(X_q+\delta I)^{-1}$, together with
$Z\ge\|(X_p-X_q)D^{1/2}\|_{\HS}$ from $R\succeq e^a I$.
Thus on \eqref{rf:hhp}--\eqref{rf:hhq},
\[
     \int_0^b M_a\dd a\le S^{1+o(1)}\delta^{1/4}
\]
by $\|I-X_q\|_{\HS}\le2\sqrt{\Phi}$ and
Cauchy--Schwarz in time. Equations \eqref{rf:j}
and \eqref{rf:l2} also give
$\E\int_0^b M_a^2\dd a\le S^{2+o(1)}$
without any exceptional set.

The norm $|J_a(x-u_p)|$ is $1$-Lipschitz in $x$
with the observations fixed. By concentration its
positive excess above $M_a$ has conditional upper tail
at $v>0$ at most $e^{-v^2/2}$. The unconditional $L^p$
norm of the integral of the positive excess is at most
$C(1+b_*)\sqrt p$ for $p\ge2$ by integrating the tail
and using Minkowski's inequality. Taking $p=S^{.5}$ bounds
that integral by $S^{.4}$ except on probability
$\le e^{-S^{.45}}$. All estimates can first be made for
fixed independent times.

It follows that before averaging given $G$, the difference
between the integrands for $d$ and $d^0$ using
\eqref{rf:d} and \eqref{rf:rep1} is at most
\[
       S^{-.99}(S^{1+o(1)}\delta^{1/4}+S^{.4})
                                    \le S^{-.005+o(1)}
\]
off probability $\le e^{-S^{.34}}$. The projection has
no effect there by \eqref{rf:hhp}. The difference has
second moment at most $S^{O(1)}$ by \eqref{rf:l2} and
the unconditional integral bound. Cauchy--Schwarz on
the exceptional set and then Markov's inequality given
the conditional average show that its exceptional
contribution exceeds $S^{-1}$ for a set of $G$ of
probability at most $e^{-S^{.3}}$. Summing over the
steps proves the lemma.
\end{proof}

\subsection{Signs from the last pair of distributions}\label{rf:signs}

\begin{lem}\label{rf:positive}
For a fixed extension, \eqref{rf:weak} and
\eqref{rf:precise} hold for all the prescribed tests and
slopes off $\mu$-probability at most $\exp(-S^{.25})$.
\end{lem}

\begin{proof}
First consider histories on which $b=b_*$. Denote by
$\nu_0$ the image of $q_0$ in physical coordinates, the
conditional law of $G$ just before the new index. For each
test put $a_f=\int f\dd\nu_0$. Define the closed convex set
\[
       U=\overline E\cap\bigcap_{f\in\mathcal F}
                          \{y:f(y)\le a_f+S^{.4}\}.
\]
By concentration and a union bound
$\nu_0(U)\ge 1-e^{-S^{.7}}$. Also
\begin{equation}\label{rf:tests}
                    f(G)\ge a_f-S^{.4}\quad(f\in\mathcal F)
\end{equation}
except with probability at most $e^{-S^{.7}}$ given
the history \emph{before} the new index. These assertions
use $P\preceq I$ and the bound on the size of $\mathcal F$.

Let $U_x=e^{s/2}(U-m)$ denote the set in local coordinates.
Given the starting history and even given the new index,
the expectation of the random probability measure $q_b$
is $q_0$. Indeed the common innovation is Brownian under
this conditioning and integration of each bounded test
against $q_a$ gives a bounded local martingale by
\eqref{rf:proc}. Thus
$q_b(U_x)\ge .99$ except on probability at most
$100e^{-S^{.7}}$ by Markov's inequality.
This use of the auxiliary process differs from conditioning
the actual endpoint on the new index in \eqref{rf:tests}.

Given the full observations, couple $X\sim p_b$ and
$Y\sim q_b$ by \eqref{rf:transport} with metric $R(b)$.
The minimum is attained by tightness and lower
semicontinuity of cost. Subtracting the squared distance
between means gives
\begin{equation}\label{rf:center}
 \E|X-Y-\Delta(b)|^2\le
              2e^{-b}\mathcal B(b) .
\end{equation}
On \eqref{rf:hhp} and $q_b(U_x)\ge .99$, it follows
that the distance from $X-\Delta(b)$ to $U_x$ is at most
$C\sqrt{e^{-b} L_s}$ with probability at least $.9$.
This distance is $1$-Lipschitz in $X$. Its conditional
mean under $p_b$ is thus at most the same bound plus a
constant, by the lower tail concentration estimate.
The upper tail estimate now yields
\[
       \dist(x-\Delta(b),U_x)
               \le C'\sqrt{e^{-b} L_s}+S^{.4}
\]
except on probability at most $e^{-S^{.7}}$ for the
true endpoint $x$ under that conditional law. This
argument needs no choice of coupling as a function of
the observations.

When the estimates above and \eqref{rf:hhp} hold and
$b=b_*$, project $x-\Delta(b)$ to $U_x$ and call the
result $y_x$. Write $y'=m+e^{-s/2}y_x$. The projection
can be chosen measurably. For example, $U$ has nonempty
interior by its positive probability under $\nu_0$,
so one can approximate the projection by rational points
in $U$ selected in a fixed enumeration with distance
within $1/j$ of the infimum, then take a limit as
$j\to\infty$. At such histories the random vector
$e^s(G-y')/S$ differs from the integrand in
\eqref{rf:d} by at most
\begin{equation}\label{rf:approxd}
 C'\sqrt r\,e^{-b_*/2}+S^{-.59}\le S^{-.004+o(1)}.
\end{equation}
At all other histories use the zero vector in place of
$e^s(G-y')/S$. The failure probability for histories of
full length $b_*$ is at most $e^{-S^{.34}}$ by the
preceding estimates. For the remaining histories, if
there are $k$ earlier steps, independence of the clocks
gives for every $G$
\begin{equation}\label{rf:short}
  \Prob\{b<b_*\mid G\}
   \le 2^k e^{-(s_*-b_*)/2}\le S^{-.0059}.
\end{equation}
Use the exponential moment of order $1/2$ of the sum
of $k$ independent mean-one exponentials, which dominates
$s$.

Let $\widetilde d$ be the conditional expectation given
$G$ of this replacement. By \eqref{rf:approxd},
\eqref{rf:short}, the uniform bound $\sqrt{C_7 r}$
on the original integrand and Markov's inequality
on the conditional probability of other failures,
\[
                       |d-\widetilde d|\le S^{-.0037}
\]
except on a set of $G$ of probability at most
$e^{-S^{.25}}$. Since $U\subset\overline E$, the positive
average has the representation in \eqref{rf:precise}
with $\lambda\le\E[e^s\mid G]$, by convexity of
$\overline E$. If the weight is zero we may take $y=G$.
For the bound on the weight, for $k\ge1$ let $Y_k$
be the above sum of exponentials. Then
\begin{align}
 \E[e^s\mid G]
 &\le \E e^{\min(Y_k,s_*)}
   = \sum_{j=0}^k\frac{s_*^j}{j!}
                    \le S^{.0001}.                   \label{rf:weight}
\end{align}
Integrate the gamma density and include the atom of
the capped sum. The last inequality follows by bounding
the sum by $(T+1)(e s_*/T)^T$ for $T\ge1$ and using
$10^{-5}(1+\log 2000)<.0001$. The case $k=0$
has weight at most one.

Finally for every retained nonzero term of this average,
\eqref{rf:slope}, \eqref{rf:tests} and $y'\in U$ give
$V\cdot(G-y')\ge -2S^{.4}-1$ simultaneously for every
test and every one of its allowed slopes. Averaging with
the nonnegative weights, using \eqref{rf:weight}, and
adding the error $S^{-.0037}$ proves \eqref{rf:weak}.
\end{proof}

\subsection{Recovery of earlier projections}\label{rf:final}

Fix a nonempty word. In \eqref{rf:tel} write $s$ for the
final time and $\bar m$ for the final posterior mean.
The posterior law is supported in the closures of all
the realized cells and of $E$. By convexity its mean
belongs to each of these closed sets. Thus for every
recorded subspace $D$,
\begin{equation}\label{rf:proj}
            |P_D(G-\bar m)|\le S^{.3}.
\end{equation}
Also $|\E_\mu G|\le\sqrt{2} S^{.1}$ by \eqref{rf:cov}.
Since $e^s\le S^{.02}$, combining \eqref{rf:tel},
\eqref{rf:proj} and Lemma~\ref{rf:reg} gives
\eqref{rf:recover}.

We verify the row estimate \eqref{rf:tube}. The
subspace $D$ is known given the final history.
For a fixed list set
\[
       \beta_j=|(I-P_D)v_j|,\qquad
       t_j=e^s |(I-P_D)v_j\cdot(G-\bar m)|/S .
\]
Conditional on this history the deviations are
subgaussian, with
\begin{equation}\label{rf:sub}
      \Prob\{t_j\ge w\mid\text{history}\}
      \le 2\exp\left(-\frac{w^2 e^{-s} S^2}{2\beta_j^2}\right)
                           \quad(\beta_j>0).
\end{equation}
For $\beta_j=0$ the left side is zero at positive $w$.
Use dyadic upper endpoints $\beta=2^i S^{-.002}$,
$i\ge0$, grouping $\beta_j\le S^{-.002}$ at the
first endpoint and $\beta/2<\beta_j\le\beta$ thereafter.
For each group take dyadic lower endpoints
$w=2^l C_8\beta^2$, $l\ge0$. If $j$ is active and
$w\le t_j<2w$, then
\begin{align*}
 z_j(\bar m)
 &\ge -S^{.2}-C S^{1.3}-2w e^{-s} S^2
               \ge -3w e^{-s}S^2
\end{align*}
by \eqref{rf:proj}. Thus at most $K\exp(C_9 w e^{-s}S^2)$
indices can contribute, by applying \eqref{rf:counts} at
$\bar m$. Here $C_9$ is independent of $C_8\ge1$.
Choosing $C_8\ge 4C_9+4$, the conditional expectation of
the sum of $t_j/K$ over the active indices in this
pair of groups is at most
\[
    4w\exp\left(-\frac{w^2 e^{-s} S^2}{4\beta^2}\right).
\]
The sum over the dyadic scales is $\le e^{-S^{1.8}}$
for large $S$ because $e^{-s} S^2\ge S^{1.98}$ and
$\beta^2\ge S^{-.004}$. Below the first $w$ in each
group, $t_j\le 4C_8\beta_j^2+C_8 S^{-.004}$. Therefore
\begin{equation}\label{rf:sum}
 \E\left[\frac1K\sum_{j\ {\rm active}}
           (t_j-4C_8\beta_j^2-C_8 S^{-.004})_+\right]
                             \le e^{-S^{1.8}} .
\end{equation}
Given $G$, both activity and $\beta_j$ are fixed. Apply
Jensen's inequality to \eqref{rf:sum} given $G$ and use
Markov's inequality. In \eqref{rf:tel} the contribution
of the recorded projection on each row is at most
$C S^{-.68}$ by \eqref{rf:proj}. The initial mean
contributes at most $C\sqrt2 S^{-.9}$, and the change
of field at most $C S^{-.0044}$ by Lemma~\ref{rf:reg}.
All additive terms together are at most $S^{-.003}$
eventually. This proves \eqref{rf:tube} with $C_2=4C_8$,
even with an upper bound $e^{-S^{.2}}$ on the sum
outside the resulting exceptional set.

There are at most $\exp(S^{o(1)})$ words since their
lengths are logarithmic. The same bound holds after
counting lists and choices of recorded positions.
Lemmas~\ref{rf:smooth}--\ref{rf:positive} and the
preceding union bound prove Theorem~\ref{rf:main}.

\begin{proof}[Proof of Corollary~\ref{rf:hinge}]
Restrict each sum to $|z_j(G)|\le A_0$. For
\eqref{rf:sign} use
\[
       -v_j\cdot\widetilde d
       \le \lambda S^{-2}(2A_0+(z_j(y)-A_0)_+).
\]
The deterministic term is absorbed by $S^{-2+.0002}$.
The other coefficient is at most one. For
\eqref{rf:ceiling}, the final posterior mean satisfies
$\bar m\in\overline E$ even if no subspace was recorded.
By \eqref{rf:tel},
\[
 v_j\cdot(h^0_\omega-G/S)
 \le C\sqrt2 S^{-.9}+
       S^{-2}\E[e^s(2A_0+(z_j(\bar m)-A_0)_+)\mid G].
\]
Absorb the deterministic bounds and the error of
Lemma~\ref{rf:reg} into $S^{-.003}$. Averaging the
hinge assumption proves the result, since
$e^s S^{-2}\le 1$.
\end{proof}

\section{Comparing counts in narrow Gaussian strips}\label{st:main}
We need signed estimates on rows selected near a threshold.
All the comparisons in this section are conditional implications.
A successful estimate on a prescribed list need only hold on
the event where the observed counts pass two tests. The
subsequent application will enforce these tests separately.

Let $G$ be a standard Gaussian vector in an arbitrary
finite-dimensional Euclidean space. Consider a finite
family
\begin{equation}\label{st:heights}
        z_i=b_i+\sigma v_i\cdot G,\qquad
        .9\le |v_i|\le1,\qquad \sigma>0
\end{equation}
with real offsets $b_i$, weights $p_i\ge0$, $\sum p_i\le C$
and marks $0\le d_i\le1$. All data are fixed before drawing
$G$. In particular we may work conditionally on previous
observations if $G$ is independent of them. Set
\begin{equation}\label{st:q}
 q_i^t=\frac{p_i}{2t}\ind_{\{|z_i|\le t\}},
 \quad A_c(a)=\sum_i c_i a_i,\quad D(a)=A_d(a),\;
 M(a)=\sum_i a_i v_i v_i^\top,\; Z(a)=\|M(a)\|_{\HS}.
\end{equation}
Use $D_t,M_t,Z_t$ for evaluation at $q^t$.
Here $\HS$ denotes the Hilbert--Schmidt norm. Scalar
tests use fixed $0\le c_i\le1$.

Take $u\to\infty$. We spell out one choice of powers to
allow for later unions over many comparisons. Fix
\begin{equation}\label{st:powers}
 0<\rho\le10^{-9},\quad d=\rho/10^4,\quad
 m=\rho/10^5,\quad \ell=\rho/10^6,\quad
                         0<\zeta\le\rho/10^{12}.
\end{equation}
The power $d$ without index is distinct from the marks
$d_i$. For a scale $k$ in the estimates, smallest width
$s$ and largest comparison width $R$ assume
\begin{equation}\label{st:range}
 e^{-u^\zeta}\le k\le 1,\qquad e^{-u^\zeta}\le s\le R,\qquad
                    R u^{3\rho}\le\min(1,\sigma).
\end{equation}

\paragraph{Two tests on the observed counts.}
Let $\mathcal Q$ be the event that, for every
$s\le t\le R u^{1.02\rho}$, writing $\theta=u^{-d}$, we have
\begin{align}
 \sup_{\operatorname{rank} P\le u^{10^6\rho}}
        \sum_{|(I-P)v_i|\le\theta}q_i^t
           &\le k u^{-9\cdot 10^6\rho},              \label{st:tube}\\
 \sup_{|y|=1}\sum_i q_i^t
             ((y\cdot v_i)^2-u^{-.05\rho})_+
           &\le k u^{.005\rho}.                     \label{st:spec}
\end{align}
Projections are orthogonal. In \eqref{st:spec} it suffices
that either $\|M_t\|_{\op}\le k u^{.005\rho}$ or the
mass projecting above $u^{-.025\rho}$ in absolute value
on any one axis is at most $k u^{.005\rho}$.
At a fixed point only finitely many distinct sets of rows
can enter \eqref{st:tube}. The supremum in \eqref{st:spec}
uses a continuous function of $y$. For both conditions
one may test the left endpoint and all entry widths of
individual rows, so these are measurable events.

\paragraph{Additional assumption for matrices.}
We use the following deterministic bound on the raw
weights for some $u^{-d/4}\le\xi\le .1$
\begin{equation}\label{st:price}
 \sup_y\sum_{\substack{|v_i-y|\le\xi\\ d_i\le x}}p_i
               \le s k u^{-10^7\rho} x
                            \qquad(0<x\le1).
\end{equation}
In particular a weight with $d_i=0$ vanishes if this
assumption is imposed. Marks allow many small weights in
the same neighborhood, with a cost measured by $D$.

\begin{thm}\label{st:comparison}
Let $q=q^s$ or let
\[
                q_i=(p_i/s)e^{-z_i/s}\ind_{\{z_i\ge0\}}.
\]
One may truncate the exponential at $s u^{2\ell}$ and
may normalize either starting profile to integral one
against $e^{-z}\dd z$ in place of Lebesgue measure.
Fix $s\le r\le R$. For each $i$ prescribe a real
function $f_i$ supported on $[-r,r]$, with Lebesgue
integral zero and total variation at most $1/r$ on the
whole line. Write $a_i=p_i f_i(z_i)$ and
$\eps=u^{-.1\rho}$. Outside an event of probability at
most $\exp(-u^{2\zeta})$, on $\mathcal Q$ we have
\begin{align}
 |A_c(q^r)-A_c(q)|+|A_c(a)|
            &\le\eps(k+A_c(q)),                      \label{st:scalar}\\
 \|M_r-M(q)\|_{\HS}+Z(a)
            &\le\eps(k+D(q)+Z(q))                  \label{st:matrix}
\end{align}
where \eqref{st:matrix} requires \eqref{st:price}.
These conclusions hold simultaneously for up to
$\exp(u^\zeta)$ prescribed choices of the data and tests,
each with its own event $\mathcal Q$.
\end{thm}

In particular one may set $c_i=d_i$ in \eqref{st:scalar}.
The exceptional probability bounds the intersection
of a failure and $\mathcal Q$. Conditioning $G$ on $\mathcal Q$ could
change its law and is unnecessary. The distinction is
useful when the right choice among many lists depends on
the observation.

\subsection{A small ball estimate by revealing a random subset}

The lemma below gives an explicit range for a Fourier
bound in terms of a directional probability and a lower
bound on typical lengths. The same method applies
without the Gaussian step to sums in a fixed ball.

\begin{lem}\label{st:entropy}
Let $n\ge1$ be an integer, $K\ge20$, $0<\beta\le1$,
$\delta=\beta^2/(20n)$ and $X$ a finitely supported
random vector in the unit ball. Suppose $V$ is an
orthogonal projection of $X$ satisfying
\begin{equation}\label{st:assume}
 \Prob\{|V|\le\beta\}\le e^{-K},\qquad
       \sup_{|y|\le1}\Prob\{|y\cdot V|>\delta\}\le e^{-K}.
\end{equation}
Independent copies of $V$ obey
\begin{equation}\label{st:sb}
 \sup_z\Prob\left\{\left|\sum_{j=1}^n V_j-z\right|
                      \le\beta^2/100\right\}\le e^{-.05nK}.
\end{equation}
If $\phi(y)=\E e^{\mathrm i y\cdot X}$ and $N$ is
standard Gaussian, then
\begin{equation}\label{st:char}
          \|\phi(tN)\|_{2n}\le e^{-.01K}
                       \qquad(t^2\beta^4\ge 2000 nK).
\end{equation}
In particular \eqref{st:assume} holds for some such
projection if
\begin{equation}\label{st:sufficient}
 \sup_{\operatorname{rank} P\le e^K/\delta^2}
               \Prob\{|(I-P)X|\le\beta\}\le e^{-K}.
\end{equation}
\end{lem}

\begin{proof}
Fix a ball as in \eqref{st:sb} of positive probability.
Let $\nu$ be the law of the tuple conditioned on it,
and $H$ its relative entropy from the product law with
common marginal $\pi=\mathcal L(V)$. Thus $H$ is minus the log
of the ball probability and $|z|\le n+1$.
Independently draw a uniform $I\in\{1,\ldots,n\}$ and
then include each index other than $I$ in a set $B$
by independent fair coins.

Consider the joint law under $\nu$ of $(I,B,V_B,V_I)$
and compare it with the law where only the last entry
is replaced by a fresh sample from $\pi$. Their relative
entropy is at most $2H/n$. In fact, for fixed $B$, the
sum over $j\notin B$ of the expected relative entropies
of the conditional laws of $V_j$ given $V_B$ from $\pi$
is at most $H$. This follows from the chain rule, since
conditioning on additional entries can only increase
the mean relative entropy by convexity. Given $B$, the
index $I$ is uniform on its complement and
$\E[1/(n-|B|)]=2(1-2^{-n})/n$ by binomial expansion.

Test the two laws on the event
\[
 |V_I|\le\beta\quad\text{or}\quad
       V_I\cdot\left(\sum_{j\in B} V_j-z/2\right)
                                               \le-\beta^2/4.
\]
Under $\nu$ it has probability at least $1/2$. Indeed
for $|V_I|>\beta$ the dot products at complementary
subsets of the other indices sum to at most
$\beta^2/100-|V_I|^2$. Under replacement its probability
is at most $2e^{-K}$ since the vector tested against
$V_I$ has length at most $2n$. Applying the log-sum
inequality to the event and its complement gives
\[
             2H/n\ge\tfrac12(K-\log 2)-\log 2>.1K.
\]
This proves \eqref{st:sb}.

The $2n$-th moment in \eqref{st:char} is
$\E\exp(-t^2|\sum_j(X_j-X'_j)|^2/2)$ with an independent
second tuple. Project and condition on the second tuple.
The last expectation is at most
$e^{-.05nK}+e^{-t^2\beta^4/20000}\le e^{-.02nK}$.
Finally, under \eqref{st:sufficient} remove the
eigenvectors of $\E XX^\top$ with eigenvalues greater
than $e^{-K}\delta^2$. There are at most $e^K/\delta^2$
of them by the trace. The remaining projection gives
\eqref{st:assume} by \eqref{st:sufficient} and the
second moment inequality.
\end{proof}

For independent $X_j$ of possibly different laws as in
the lemma, each with its own allowed projection, it follows
that
\begin{equation}\label{st:kernel}
 \sup_z\E\exp\left(-\tfrac12\left|
             \sum_{j=1}^{2n} t_j X_j-z\right|^2\right)
      \le e^{-.02 nK}\quad\text{if }\min_j t_j^2\beta^4\ge2000 nK .
\end{equation}
Use the Gaussian characteristic function to express the
expectation as an integral of a product of $2n$
characteristic functions with a phase of modulus one.
Apply H\"older's inequality and \eqref{st:char}. The
projections need not agree.

\subsection{The comparison at a wider interval}\label{st:wider}

Take any
\[
   s\le r\le R u^{2\ell},\qquad
       U=r u^\rho,\qquad \widehat r=U u^\ell.
\]
We allow this slight enlargement of $R$ for the
exponential profile. All widths through $\widehat r$
appear in the range of $\mathcal Q$. We will prove that with
$a_i=p_i f_i(z_i)$ as in Theorem~\ref{st:comparison},
on $\mathcal Q$ except for probability at most $e^{-u^{\ell/2}}$,
\begin{align}
       |A_c(a)|&\le u^{-.3\rho}(k+A_c(q^{\widehat r})),
                                                 \label{st:wideA}\\
       Z(a)&\le u^{-.3\rho}(k+D_{\widehat r}+Z_{\widehat r}).
                                                 \label{st:wideZ}
\end{align}
Only the matrix assertion uses \eqref{st:price}.

\paragraph{A list independent of the final noise.}
Write the joint heights in law as
\[
        z_i=m_i+U v_i\cdot N,\qquad
        m_i=b_i+\sqrt{\sigma^2-U^2}\,v_i\cdot N_0
\]
for independent standard Gaussians $N_0,N$. Let
\[
       \mathcal I=\{i:|m_i|\le\widehat r/2\},\qquad
       w_i=(p_i/U)\ind_{\{i\in\mathcal I\}}.
\]
Except for probability $\le e^{-2u^\ell}$, the total
$p$-weight of rows where $|z_i-m_i|>\widehat r/4$
is at most $e^{-2u^\ell}$ by individual Gaussian
tails and Markov's inequality. On all other rows every
nonzero contribution to $a$ lies in $\mathcal I$, and
$w_i\le 2u^\ell q_i^{\widehat r}$. The error from
the omitted rows in sums of absolute weights is less
than $e^{-u^\ell}$ even after division by $s$.
In particular \eqref{st:tube} implies the following
bound depending only on $N_0$, off the exception,
\begin{equation}\label{st:gate}
 \sup_{\operatorname{rank} P\le u^{10^6\rho}}\sum_{|(I-P)v_i|\le\theta}
                 w_i\le k u^{-8\cdot10^6\rho}.
\end{equation}
We work conditionally on any $N_0$
satisfying \eqref{st:gate}. No condition is imposed on $N$.

\paragraph{Two laws of random directions.}
Put
\[
   B_c=k+A_c(w),\qquad B_M=k+D(w)+Z(w).
\]
Use the two subprobabilities
\begin{equation}\label{st:laws}
     \lambda_i=c_iw_i/B_c,\qquad
     \lambda_{ij}=w_iw_j(v_i\cdot v_j)^2/B_M^2 .
\end{equation}
Indeed $\sum_{ij}\lambda_{ij}=Z(w)^2/B_M^2$.
The marginal in either slot of the second law is at
most $w_i/B_M$ by $\|M(w)\|_{\op}\le Z(w)$.
If either total mass is below $u^{-10\rho}$, the
corresponding sum restricted to $\mathcal I$ is bounded
deterministically by $u^{-4\rho}$ times its normalizer.
Use $\sup|U f_i|\le u^\rho$, expanding the squared norm
and taking absolute values for the matrix. Otherwise
normalize that law to a probability.

For the first normalized law take $X=v_i$. For the
second take, for arbitrary real $t,t'$ with
$b=\max(|t|,|t'|)>0$,
\begin{equation}\label{st:phase}
                     X=\frac{t v_i+t'v_j}{2b}.
\end{equation}
We verify \eqref{st:sufficient} for both choices with
\begin{equation}\label{st:nK}
     n=\lceil u^m\rceil,\quad K=10^5\rho\log u,\quad
                         \beta=u^{-3d}.
\end{equation}
With $\delta=\beta^2/(20n)$ we have
$e^K/\delta^2< u^{10^6\rho}/2$ eventually.
For $X=v_i$ the conclusion follows directly from
\eqref{st:gate}. For \eqref{st:phase} fix such a projection
$P$, put $P^\perp=I-P$ and suppose without loss
of generality $|t|=b$. If $|t'|/b\le\sqrt\beta$ and
$|P^\perp X|\le\beta$, then
$|P^\perp v_i|\le 3\sqrt\beta\le\theta$.
Use the marginal estimate and \eqref{st:gate}.

In the remaining case both $v_i$ and $v_j$ are within
$2\sqrt\beta$ of the space spanned by $\operatorname{im}P$
and the other vector. If $|Pv_i|\ge\xi/100$, sum first
in $j$ using \eqref{st:gate} for this enlarged space.
The sum of $w_i$ over the possible first members is at
most
\[
       10^4\xi^{-2}\tr(PM(w))
                \le10^4\xi^{-2}\sqrt{\operatorname{rank} P}\,Z(w).
\]
The analogous bound applies to $|Pv_j|\ge\xi/100$.
If both projected lengths are smaller, then
$|v_i+(t'/t)v_j|\le 2\beta+2\xi/100$. Consequently
either vector is within $\xi/4$ of the line through
the other, using $|v_i|,|v_j|\in[.9,1]$. Cover the
portion of the unit ball within $\xi/4$ of this line
by $C/\xi$ balls of radius $\xi$. In a pair with
$d_j\le d_i$ the sum of the partner weights $w_j$
is at most $C\xi^{-1} k u^{-10^7\rho} d_i$ by
\eqref{st:price}, since $U\ge s$. Sum over $i$ and also
take the other ordering. Altogether the probability is
at most
\[
 C u^{10\rho}\left[
  (1+\xi^{-2}\sqrt{\operatorname{rank} P})u^{-8\cdot10^6\rho}
  +\xi^{-1} u^{-10^7\rho}\frac{kD(w)}{B_M^2}\right]
               \le e^{-K}.
\]
Here the first factor pays for normalization of
\eqref{st:laws}. Ordering the marks in the last
case avoids any factor involving the ratio $\sum w_i/k$.

\paragraph{Fourier estimate.}
For each row put $\psi_i(x)=U f_i(m_i+Ux)$.
This function has integral zero, variation at most
$u^\rho$, support in an interval of length $2u^{-\rho}$
and $L^1$ norm at most two. Smooth by convolution with
a fixed smooth probability density of compact support
rescaled to radius $\Delta=e^{-4u^\ell}$.
The expected absolute change at $v_i\cdot N$ is
$O(\Delta u^\rho)$ by its bounded density and the
translation inequality for a function of bounded
variation. The latter follows by integrating its
variation measure over the intervening intervals.
Since $\sum w_i\le C/s$, outside probability
$\le e^{-u^\ell}$, the total weighted absolute change
is at most $e^{-u^\ell}$.

For the smoothed functions a common absolute bound on
the Fourier transforms, with phase $e^{-\mathrm i tx}$,
is
\begin{equation}\label{st:env}
 B(t)=C\min(u^{-\rho}|t|,1,u^\rho/|t|)
                    \min(1,\Delta^{-2}t^{-2}).
\end{equation}
For the first factor subtract the phase at the interval
center, use the $L^1$ bound, or integrate by parts against
the variation measure. For the second integrate the
smoothing density twice by parts. In particular, for
$T_0=u^{8d}$,
\begin{equation}\label{st:freq}
       \int_\RR B(t)\dd t\le u^{1.01\rho},\qquad
       \int_{-T_0}^{T_0} B(t)\dd t\le u^{-.997\rho}.
\end{equation}
The first estimate uses $u^\rho(1+\log(1/\Delta))$
up to an absolute factor and the second uses
$C u^{-\rho}T_0^2$. Also
$T_0^2\beta^4=u^{4d}\ge 2000 nK$ eventually.

Take the $20n$-th moment of the smoothed scalar sum
on $\mathcal I$ divided by $B_c$, or the $40n$-th moment of
the smoothed Hilbert--Schmidt norm divided by $B_M$.
For the latter expand the $20n$-th power of the squared
norm. Each factor of the expansion uses a pair with
weight \eqref{st:laws}. Use Fourier inversion before
taking absolute values. The expectation of the product
of phases gives a kernel
\[
       \exp\left(-\tfrac12\left|
                      \sum_{j=1}^{20n} t_j^* X_j\right|^2\right).
\]
The scalar case uses $t_j^*=t_j$ with one frequency per
slot. The matrix case uses two frequencies per slot,
$t_j^*=2\max(|t_j|,|t'_j|)$ and \eqref{st:phase}, with
an arbitrary convention at a zero pair. Bound the
Fourier coefficients by the product of \eqref{st:env}
and drop the total mass factors at most one. The sum
over indices now averages the kernel over independent
copies of the normalized laws with the specified
frequency ratios. All integrals are absolutely convergent.

If at least $2n$ slots have a frequency at least $T_0$
in absolute value, apply \eqref{st:kernel} to any $2n$
such slots for the given frequencies, conditioning on
the remaining indices. This part of either moment is at
most $e^{-.02nK}u^{41n\rho}$. Otherwise there are at
least $18n$ small frequencies in the scalar case and
$36n$ in the matrix case. By \eqref{st:freq} the
contributions are at most $u^{-15n\rho}$ and
$u^{-30n\rho}$ respectively, including the at most
$2^{40n}$ choices of positions. By Markov's inequality
the smoothed normalized quantities are at most
$u^{-.32\rho}$ except on probability $\le e^{-u^\ell}$
for large $u$.

Removing the smoothing and restoring the excluded rows
costs $O(e^{-u^\ell})$ in absolute units off the
exceptions already counted. Also $B_c,B_M$ are at most
$3u^\ell$ times the corresponding wider scales in
\eqref{st:wideA}--\eqref{st:wideZ}. For the matrix
use positive semidefinite order and monotonicity of the
Hilbert--Schmidt norm on positive semidefinite matrices.
All exceptional probabilities were either unconditional
or uniform given an admissible $N_0$. Since the resulting
implications depend on the original heights only, this
proves \eqref{st:wideA}--\eqref{st:wideZ}.

\subsection{Returning to the original width}\label{st:return}

We give the argument for $A_t=A_c(q^t)$ with any
fixed $0\le c_i\le1$ and for $A_t=Z_t$. In either
case we claim
\begin{equation}\label{st:growth}
 \Prob\{\mathcal Q,\ k+A_{\widehat r}>u^{.1\rho}(k+A_r)\}
                                       \le e^{-u^{\ell/2}} .
\end{equation}
Let $\alpha=u^{-(\rho+\ell)/1000}$ and take the
successive widths $r_j=r\alpha^{-j}$ for $0\le j\le1000$.
If the growth bound fails, after the last index for which
$k+A_{r_j}\le u^{.05\rho}(k+A_r)$, one of the ratios,
including the first one after that index, must exceed
$u^{.00005\rho}$. Thus at some prescribed $t=r_j$,
$j\ge1$,
\begin{equation}\label{st:jump}
             A_t\ge k u^{.04\rho},\qquad
             A_{\alpha t}\le u^{-.00004\rho} A_t .
\end{equation}

At such a point put
\[
    \nu_i=c_i q_i^t/A_t\quad\text{or}\quad
    \nu_i=q_i^t v_i^\top M_t v_i/Z_t^2
\]
respectively. These are probability weights and satisfy
$\nu_i\le q_i^t/A_t$. Thus \eqref{st:spec} gives
\begin{equation}\label{st:nu}
 \left\|\sum_i\nu_i v_iv_i^\top\right\|_{\op}
       \le u^{-.05\rho}+k u^{.005\rho}/A_t
       \le u^{-.03\rho}.
\end{equation}
We may also assume the mass in $\nu$ with
$|v_i\cdot G|>u^\ell$ is at most $e^{-u^\ell}$.
The exception has probability $\le e^{-u^\ell}$ by
summing the individual Gaussian tail estimates with
weights $p_i/(2sk)$ and using Markov's inequality.
For any new point $G_1$,
\begin{equation}\label{st:restore}
        A_{\alpha t}(G_1)
         \ge \alpha^{-1}A_t(G)
                        \sum_{|z_i(G_1)|\le\alpha t}\nu_i .
\end{equation}
In the scalar case retain the rows present at both
points, and in the matrix case pair the new matrix with
$M_t(G)/Z_t(G)$ in the Hilbert--Schmidt inner product.

\paragraph{Filling an interval by rotation.}
Let $p=\lceil u^{2\ell}\rceil$, $a_*=t/\sigma$ and
$B_*=32$. Draw independent standard Gaussian vectors
$N_1,\ldots,N_p$. For each fixed $G$ just described,
with conditional probability at least $.99$ one has
\begin{equation}\label{st:fill}
 A_{\alpha t}\left(G\cos v+\sin v
                      \sum_{j=1}^p x_j N_j\right)\ge c_* A_t(G)
 \qquad\left(\frac{a_*}{B_*}\le v\le a_*,\
                         x\in\mathbb S^{p-1}\right)
\end{equation}
with absolute $c_*>0$. In fact take a Lipschitz function
$\chi$ supported in $[-\alpha/2,\alpha/2]$, between
zero and one, equal to one on the middle half and with
Lipschitz constant $4/\alpha$. For each
$1/(2B_*)\le b\le1$ and unit $x$, form
\[
       \sum_{|v_i\cdot G|\le u^\ell}\nu_i\,
       \chi\left(z_i(G)/t+b\,v_i\cdot\sum_j x_jN_j\right).
\]
Its mean is at least $c_1\alpha$ for absolute $c_1>0$,
since the means inside the bump are in $[-1,1]$ and
their standard deviations in $[.9/(2B_*),1]$ on the
retained support. By Cauchy--Schwarz and \eqref{st:nu}
the Lipschitz constant in the array of Gaussian vectors
is at most $4\alpha^{-1} u^{-.015\rho}$.
Lemma~\ref{bg:concentration} bounds the lower tail below
half this mean by $\exp(-c_2\alpha^4 u^{.03\rho})$.

A net in $(b,x)$ of mesh $c_3\alpha^2/\sqrt p$ has log
cardinality $O(p(\log p+\rho\log u))$, absorbed by the
tail exponent. With probability at least $.999$,
$\sum_i\nu_i\sum_j |v_i\cdot N_j|^2\le 10^3 p$
by Markov's inequality. This bound and Cauchy--Schwarz
extend the net estimate to all parameters for small
enough $c_3$. Put $b=\sin v/a_*$. On the retained rows
the cosine correction to the normalized argument is
at most $C u^\ell t/\sigma=o(\alpha)$ by
\eqref{st:range}. Thus at least $c_*\alpha$ of the
$\nu$-mass enters the new strip. Use \eqref{st:restore}
to conclude \eqref{st:fill}.

\paragraph{Probability of a jump.}
Use a Gaussian linear map from $\RR^{p+1}$ with independent
standard columns. At each point $e$ on the unit sphere
take $G$ as the image of $e$ and the $N_j$ as the
images of an orthonormal tangent frame there. These
vectors have the joint law above. Condition \eqref{st:fill}
is independent of the frame and is measurable, since
$A_{\alpha t}$ is upper semicontinuous by the closed
intervals and positive order. In particular a countable
dense set suffices in \eqref{st:fill}. Two points
satisfying \eqref{st:jump} and \eqref{st:fill} cannot
have angular distance between $a_*/B_*$ and $a_*$.
Otherwise apply \eqref{st:fill} in both orders and use
$u^{-.00004\rho}<c_*$ in \eqref{st:jump}.

Take a maximal $a_*/2$-separated net in the sphere.
Its caps of radius $a_*/4$ have disjoint interiors
and those of radius $a_*/2$ cover. In each of the
larger caps our set has diameter at most $a_*/B_*$,
so it lies in a cap of that radius if nonempty.
Its total relative area is therefore at most
\[
 \frac{\int_0^{a_*/B_*}\sin^{p-1}v\dd v}
      {\int_0^{a_*/4}\sin^{p-1}v\dd v}\le(8/B_*)^p .
\]
Here $a_*<1$. Integrating over the Gaussian map,
using the conditional probability lower bound $.99$
and summing over the intermediate widths proves
\eqref{st:growth}.

\begin{proof}[Completion of the proof of Theorem~\ref{st:comparison}]
Apply \eqref{st:growth} with the required scalar test,
with $d_i$ in place of $c_i$ and with the matrix norm
as needed. Equations \eqref{st:wideA}--\eqref{st:wideZ}
now hold with $r$ replacing $\widehat r$ on the right
and $u^{-.19\rho}$ replacing $u^{-.3\rho}$.
For two widths of ratio at most two the difference of
the normalized rectangles, divided by four, is an
allowed test at the larger width. Hence the scales
$k+A_c(q^t)$ and $k+D_t+Z_t$ change by relative
$O(u^{-.19\rho})$ on each prescribed such step. The
matrix scale uses the scalar conclusion for $D$ as well.
A chain from $s$ to $r$ of at most $C(1+u^\zeta)$
steps suffices by \eqref{st:range}. Summing the
differences gives the result with room in the exponent.

For the exponential profile first compare rectangles out
to width $s u^{2\ell}$. Compare the last rectangle with
the exponential truncated there and normalized to unit
Lebesgue integral. Their difference has integral zero and
variation $O(1/s)$, costing a factor $O(u^{2\ell})$ in
the test. Restoring the tail costs $O(s^{-1}e^{-u^{2\ell}})$
in absolute units. Normalization against $e^{-z}\dd z$
changes a starting profile by a relative
$O(s u^{2\ell}+e^{-u^{2\ell}})$, using the explicit
integral for the untruncated exponential. This error
is absorbed since $s\le u^{-3\rho}$. Finally the union
of the stated tests and all intermediate widths costs
at most $\exp(2u^\zeta)$ times the individual failure
bound $\exp(-u^{\ell/2})$ up to fixed factors.
\end{proof}

\subsection{Positive sums and the spectral condition}\label{st:positive}

These estimates concern nonnegative weights and permit
choosing sublists after drawing $G$. They use only
\eqref{st:heights}, \eqref{st:powers} and $k>0$.
They are useful when one large covariance bound for
the whole list would lose too much under rescaling.
Call a pair near if the sine of the angle between its
members is less than $\theta=u^{-d}$ and far otherwise.
For $a_i\ge0$ put
\[
 J(a)=\max_i\sum_{j:\,(i,j)\ {\rm near}} a_j,\qquad
 Z_f(a)^2=\sum_{(i,j)\ {\rm far}}a_i a_j(v_i\cdot v_j)^2 .
\]
The maximum over an empty list is zero.

\begin{lem}\label{st:ky}
For every rank-$q$ orthogonal projection $P$ we have
\begin{align}
  \|M(a)\|_{\op}&\le Z_f(a)+J(a),\label{st:schur}\\
  \|P M(a)P\|_{\HS}&\le Z_f(a)+\sqrt q\,J(a),\qquad
  \tr(PM(a))\le \sqrt q\,Z_f(a)+q J(a),            \label{st:trace}
\end{align}
\end{lem}

\begin{proof}
Let $H$ have entries $\sqrt{a_i a_j}\,v_i\cdot v_j$.
Its nonzero eigenvalues are those of $M(a)$. The part
of $H$ on near entries has operator norm at most $J(a)$
by the weighted row sum bound with test vector
$(\sqrt{a_i})$, omitting zero weights. The far part
has Hilbert--Schmidt norm $Z_f(a)$. For any rank-$q$
projection in index space the left projection of $H$
has Hilbert--Schmidt norm at most $Z_f(a)+\sqrt q\,J(a)$.
Maximizing the square gives the sum of the $q$ largest
squared eigenvalues, padding with zeros if necessary.
This bounds $\|PM(a)\|_{\HS}^2$ by the same variational
principle. It proves \eqref{st:schur}--\eqref{st:trace}.

\end{proof}

\begin{prop}\label{st:positivebound}
Fix a width $r>0$, $B\ge1$ and a prescribed nonnegative
multiplier $c_i\le1$. Take $n=\lceil u^m\rceil$.
Except on probability at most $\exp(-u^{\ell/2})$, for
\emph{every} choice satisfying
\begin{equation}\label{st:dom}
 \begin{gathered}
 0\le a_i\le (p_i/r)\ind_{\{|z_i|\le Br\}},\qquad
                       J(a)\le k u^{-10d},\\
 \sup_{\operatorname{rank} P\le3n}\sum_{|(I-P)v_i|\le\theta}a_i\le k u^{-10d},
 \end{gathered}
\end{equation}
we have
\begin{align}
 Z_f(a)&\le k+u^{4d}(B/\sigma) Z_f(p),              \label{st:Zf}\\
 A_c(a)&\le k u^{-d}+u^{4d}(B/\sigma) A_c(p).
                                                     \label{st:Ac}
\end{align}
For the scalar conclusion the hypothesis on $J$ may be
omitted.
\end{prop}

\begin{proof}
Draw an ordered tuple of $n$ far pairs with unnormalized
weights $a_i a_j(v_i\cdot v_j)^2$. In forming the sum
of product weights retain a pair only if each of its two
successive distances to the span of preceding vectors,
including the first vector when testing the second,
is at least $\theta^3$.
Let $P$ project onto the preceding span at the start
of a slot. The excluded weight where either distance to
$\operatorname{im}P$ is at most $\theta$ is bounded by
$2k u^{-10d}(Z_f(a)+J(a))$ by \eqref{st:schur} and
\eqref{st:dom}. Otherwise an excluded pair has sine
at most $\theta^2$ between its two projected vectors
in $\operatorname{im}(I-P)$. Each member is within
$\theta$ of the span of the other and $\operatorname{im}P$.
At least one has $|P v_i|\ge\theta/10$, with the index
interchanged if needed. Indeed, if both projected lengths
on $\operatorname{im}P$ are smaller, normalization of
the vectors changes each direction by angle at most
$\arcsin(\theta/9)$ on removing its projection. The
original sine would be below $\theta$ for large $u$.

Sum first in the partner of the member with the large
projection using \eqref{st:dom} on the enlarged space.
The cost of this second exclusion is at most
\[
     C k u^{-10d}\theta^{-2}\sqrt{2n}\,
                    (Z_f(a)+\sqrt{2n}J(a))
\]
by \eqref{st:trace}. If $Z_f(a)>k$ the two exclusions
together cost less than half of $Z_f(a)^2$. The retained
product sum is then at least $(Z_f(a)^2/2)^n$.

For an upper bound replace every weight by its envelope
in \eqref{st:dom}, retaining only the deterministic
distance and far tests. For any retained tuple successive
conditional Gaussian densities of the heights are
bounded by $C/(\sigma\theta^3)$ since the next vector
has distance at least $\theta^3$ from the preceding
span. Integrating over the intervals and summing bounds
the expected product sum by
\[
                 (C B/(\sigma\theta^3))^{2n} Z_f(p)^{2n}.
\]
Markov's inequality proves \eqref{st:Zf} with exception
at most $(C u^{-d})^{2n}$, interpreting a zero raw
sum directly. The single random upper bound works for
all allowed $a$. For \eqref{st:Ac} take an ordered tuple
of $n$ single vectors with weights $c_i a_i$, retaining
distance greater than $\theta$ from the preceding span.
Each exclusion costs at most $k u^{-10d}$ and the
expected upper product sum is at most
$(C B/(\sigma\theta))^n A_c(p)^n$. This gives
\eqref{st:Ac} with the stated precision.
\end{proof}

\subsection{A local Gaussian divergence estimate}\label{st:heat}

An application to a centered count can also require a
bound for the Gaussian divergence of a vector field,
with the length of the field left on the right side.
We give one version with room to vary the heights within
a small neighborhood. All parameters in this section
are as in Theorem~\ref{st:comparison}, including
\eqref{st:price}. Fix
\begin{equation}\label{st:heatpowers}
  u^{-1}\le s\le w,\qquad u^{-1}\le\sigma\le2,\qquad
  100\zeta\le b\le \rho/10^4,\qquad
              w u^{2b}\le\min(R, s u^{.0004\rho}).
\end{equation}
Here $b$ is an exponent. Let $\mathcal Q_+$ be
\eqref{st:tube}--\eqref{st:spec} for
$s\le t\le R u^{1.03\rho}$ with the two right sides
decreased to $k u^{-10^7\rho}$ and $k u^{.002\rho}$.
For $q$ as in Theorem~\ref{st:comparison} set
\[
       L(G)=k+D(q)+Z(q).
\]
Consider prescribed absolutely continuous $T_i$ supported
on $[-w,w]$ with $\operatorname{TV}(T'_i)\le u^{.001\rho}/w$.
Use any versions of the derivatives meeting this bound.
Define
\begin{equation}\label{st:div}
   U(G)=\sigma^{-1}\sum_i p_i v_i T_i(z_i),\qquad
   \mathcal D U=G\cdot U-\operatorname{div}U .
\end{equation}

\begin{thm}\label{st:ibp}
With the above assumptions, outside probability
$\le e^{-u^{1.5\zeta}}$, on $\mathcal Q_+$ one has
\begin{equation}\label{st:out}
      |\mathcal D U|\le u^{-b/2}
                 \big(L(G)+(\sigma/w)|U(G)|\big).
\end{equation}
This gives the same conclusion with probability of
failure $\le e^{-u^\zeta}$ over $\exp(u^\zeta)$
prescribed choices.
\end{thm}

\begin{proof}
All estimates use the original Gaussian law. We give
details of the localization since $\mathcal Q_+$ need not be
stable under a fixed positive amount of Gaussian noise.

\paragraph{Smoothing.}
Convolve $T_i$ with a smooth probability density of
support radius $a=e^{-u^{3\zeta}}$, scaled from one
fixed density. The change in $T_i$ in uniform norm
and in $T'_i$ in $L^1(\RR)$ is at most
$C a u^{.001\rho}/w$. For the latter use the
variation bound. The change in $U$ is at most
$C u^4 a$ in uniform norm and that in $\mathcal D U$
is at most $C u^4 a$ in Gaussian $L^1$ by
one-dimensional densities and projection moments.
Thus we may prove \eqref{st:out} for the smoothed field
at half the stated threshold, using $L(G)\ge k$ and
Markov's inequality at the end. Keep the notation
$T_i,U$ for the smooth versions. They have support in
the height range $[-2w,2w]$ for the summands and
$\sup|T_i''|\le C u^2/a$. We have
\begin{equation}\label{st:glob}
 |U|+\|DU\|_{\HS}\le C u^4,\qquad
 \|\mathcal D U\|_{L^2}\le C u^4 .
\end{equation}
For the divergence use the sum of individual traces
and for $G\cdot U$ use only projections on the $v_i$.

Since the derivatives have integral zero, the matrix
part of Theorem~\ref{st:comparison} at $2w$ gives
\begin{equation}\label{st:loc}
           \|DU(G)\|_{\HS}\le u^{-.09\rho} L(G)
\end{equation}
on $\mathcal Q$ off probability $\le e^{-u^{2\zeta}}$.
Here $DU=\sum p_i T_i'(z_i)v_i v_i^\top$. The
variation loss at width $2w$ is at most $2u^{.001\rho}$.
We can include in this event the comparisons at $2w$
and $w u^{2b}$ for the rectangular $D_t,Z_t$. In
particular $k+D_t+Z_t$ at either of those widths lies
between $L(G)/2$ and $2 L(G)$.

\paragraph{Transfer along a short Gaussian path.}
For an independent standard $N$, let
$G(t)=e^{-t}G+\sqrt{1-e^{-2t}}N$. Write $P_t$ for
the associated averaging operator. Use
\[
        t_0=e^{-100u^{3\zeta}},\qquad
         \sigma\sqrt{1-e^{-2t_1}}=w u^b .
\]
Equation \eqref{st:range} and \eqref{st:heatpowers}
ensure $0<t_0<t_1=o(1)$. At each fixed $0\le t\le t_1$
the height differences are bounded by $w u^{3b/2}$
outside rows of total $p$-weight at most $e^{-u^{3\zeta}}$,
off joint probability at most $e^{-u^{3\zeta}}$.
Indeed the individual differences are centered Gaussian
of variance at most $2w^2 u^{2b}$, and $b\ge100\zeta$.
Use Markov's inequality on the total weight.

On this event $\mathcal Q_+$ at $G(t)$ implies $\mathcal Q$ at $G$.
For each width $v$ in the latter event use width
$v'=v+w u^{3b/2}$ at $G(t)$. The increase factor
$v'/v\le 1+u^{.0004\rho}$ and the omitted contribution
$\le e^{-u^{3\zeta}}/s$ are absorbed by the two margins
in $\mathcal Q_+$. The enlarged width is in its allowed range.
Also, using strip inclusion from $2w$ at $G$ to
$w u^{2b}$ at $G(t)$ and the two rectangular comparisons,
\begin{equation}\label{st:move}
   L(G)\le C u^{2b} L(G(t)),\qquad
       \|DU(G)\|_{\HS}\le C u^{-.09\rho+2b}L(G(t))
\end{equation}
whenever $\mathcal Q_+$ and the comparisons hold at $G(t)$,
except on an event of joint probability
$\le 2e^{-u^{2\zeta}}$. We used \eqref{st:loc} at $G$
and positive order, with the omitted mass absorbed by
$k$. This statement is for each fixed time under the
joint law. We will integrate estimates of expectations.

\paragraph{A bounded field on a dyadic range.}
Fix a dyadic interval
\[
 B\le L(G)+(\sigma/w)|U(G)|<2B
\]
starting at $k$. Let $I_0$ be the indicator of this
range, $\mathcal Q_+$, the successful rectangular comparisons,
and a failure of \eqref{st:out} at half threshold
of one specified sign. Suppose
$p_0=\E I_0\ge e^{-u^{1.8\zeta}}$. Put
$t_*=3w B/\sigma$ and let $\chi$ be a smooth cutoff
equal to one on $[0,1]$, zero on $[4,\infty)$ and
between zero and one. Set
\[
             U_*=\chi(|U|^2/t_*^2)U .
\]
This field and its derivative agree with $U,DU$ on
$I_0=1$, and everywhere $|U_*|\le 2t_*$ and
$\|DU_*\|_{\HS}\le C\|DU\|_{\HS}$.

The Gaussian integration identity we need is
\begin{align}
 \E[\mathcal D U_*\,P_{t_0}I_0]
    ={}& e^{t_1-t_0}\E[U_*\cdot\nabla P_{t_1}I_0]
       +\int_{t_0}^{t_1} e^{t-t_0}
                 \E\avg{DU_*,\nabla^2 P_t I_0}_{\HS}\dd t .
                                                       \label{st:OU}
\end{align}
Indeed the left side equals $\E[U_*\cdot\nabla P_{t_0}I_0]$.
Differentiate $e^t\E[U_*\cdot\nabla P_t I_0]$ using
the generator $\Delta-G\cdot\nabla$ and integrate by
parts to get the negative of the integrand times
$e^{t_0}$. The smoothed fields have bounded derivatives
in each fixed dimension and $t_0>0$, so differentiation
under the integrals is justified.

By symmetry of $(G,G(t_0))$, replacing $P_{t_0}I_0$
on the left by $I_0$ costs at most
$\E|\mathcal D U_*(G(t_0))-\mathcal D U_*(G)|$. This is at most
$e^{-2u^{3\zeta}}$ for large $u$. To see the estimate,
each projection changes in $L^4$ by $O(\sqrt{t_0})$.
Term by term the changes in $U,DU$ in $L^4$ and in
$\mathcal D U$ in $L^2$ are bounded after summation by
$C u^{10}a^{-1}\sqrt{t_0}$ using the second derivative
bound and Cauchy--Schwarz. Use \eqref{st:glob} and
\[
       \mathcal D U_*=\chi\mathcal D U
                -2\chi' t_*^{-2}\, U^\top (DU) U
\]
with the cutoff functions evaluated at $|U|^2/t_*^2$.
The product rule for differences gives a bound
$C u^{50}(1+t_*^{-4})a^{-1}\sqrt{t_0}$, sufficient
since $t_*^{-1}\le 2u/k$. The absolute value of the
left side of \eqref{st:OU} is consequently at least
$p_0 B u^{-b/2}/3$.

\paragraph{Bounds for the two terms.}
Differentiating the Gaussian kernel, the first term on
the right of \eqref{st:OU} has absolute value at most
\[
       C p_0 B u^{2\zeta-b} + O(e^{-u^{2\zeta}/4}).
\]
Indeed before multiplying by $I_0(G(t_1))$ truncate
$|N\cdot U_*(G)|$ at $2u^{2\zeta}t_*$ using the
conditional Gaussian tail. The kernel factor is at most
$1/\sqrt{1-e^{-2t_1}}=\sigma/(w u^b)$.

The integrand in the second term is
\[
    \frac{e^{-t-t_0}}{1-e^{-2t}}\,
       \E\left[\avg{DU_*(G),NN^\top-I}_{\HS} I_0(G(t))\right].
\]
Given $G$, the centered quadratic form is bounded in
absolute value by $C u^{2\zeta}\|DU_*(G)\|_{\HS}$
except on probability at most $e^{-2u^{2\zeta}}$.
Indeed take the symmetric part and normalize to unit
Hilbert--Schmidt norm if nonzero. Diagonalization
and the product of the normal square transforms bound
the exponential moments at $\pm1/4$ by an absolute
constant since the squared eigenvalues sum to one.
This truncation also precedes the restriction on $G(t)$.
Now use \eqref{st:move} on $I_0(G(t))=1$. The
exceptions cost $O(u^4 e^{-u^{2\zeta}/2})$ inside
the expectation by Cauchy--Schwarz and the conditional
second moment bound from \eqref{st:glob}. Finally
$\int_{t_0}^{t_1}(1-e^{-2t})^{-1}\dd t=O(u^{3\zeta})$.
The second term is thus bounded by
\[
  C p_0 B u^{5\zeta-.09\rho+2b} + O(e^{-u^{2\zeta}/4}).
\]
Together these estimates are $o(p_0 B u^{-b/2})$ by
\eqref{st:heatpowers}, a contradiction. There are
$O(u^\zeta+\log u)$ dyadic ranges by the deterministic
bounds and two possible signs. Summing, including the
comparison exceptions and removing the smoothing, proves
the stated probability bounds.
\end{proof}

\section{A probability estimate for returns under rotations}\label{fl:sec}
The next estimate will be applied conditionally on a noisy
observation. Several possible displacements can be chosen
after seeing the remaining Gaussian coordinates. We need a
probability bound with weak dependence on their number.

\begin{thm}\label{fl:tree}
Let $E_i$, $1\le i\le m$, be Borel sets in a standard Gaussian
space, $A=\bigcup_i E_i$. Attach to $i$ an affine velocity
$U_i(x)=B_i x+c_i$ with $B_i^\top=-B_i$. Put the indices
into at most $M$ groups of size at most $K$. Fix
$0<\eps\le\delta\le1/2$. For $i\ne j$ set $\delta_{ij}$ equal
to $\eps$ within groups and $\delta$ across groups.
From $E_i$ allow any finite concatenation of forward flows
of the fields
\begin{equation}\label{fl:path}
          Y_{ii}=U_i,\qquad Y_{ij}=U_i+(U_i-U_j)/\delta_{ij}.
\end{equation}
The first index stays fixed. If no such path of total time
in $[t,R]$, $0<t<R<\infty$, ends in $A$, then
\begin{equation}\label{fl:two}
 \gamma(A)\le 2t M^{2\delta}K^{2\eps}
       \left(\max_i\|c_i\|\sqrt{2\log(m+1)}+\frac1{R-t}\right).
\end{equation}
\end{thm}

\begin{proof}
We first reduce the problem to coefficients on subsets $I$
of indices. Consider $C_I=\sum_{j\in I}a_j(I)U_j$ with
$a_j(I)\ge0$, $b_I=\sum_j a_j(I)$, extending by zero
outside $I$. Let $\mathcal Y_i$ be the convex hull of the
fields \eqref{fl:path} for that $i$. Suppose
$1\le b_I\le B$ for nonempty $I$ and
\begin{equation}\label{fl:inc}
  \alpha_{I,i}=b_I-b_{I\setminus\{i\}}\ge0,\qquad
  C_I-C_{I\setminus\{i\}}\in\alpha_{I,i}\mathcal Y_i
                \quad (i\in I).
\end{equation}
We prove \eqref{fl:two} with $B$ in place of
$2M^{2\delta}K^{2\eps}$.
Take $t<l<R$ and $\beta>0$. Let $w$ rise linearly
from $\beta$ at time zero to $L_*=l+\beta$ at time $l$
and decrease linearly to zero over $[l,R]$. Extend it
by zero above $R$ and put $\lambda=L_* /(R-l)$.
Define $S_i(x)$ to be the supremum of $w(s)$ over paths
from $E_i$ ending at $x$ at time $s$, taking zero in the
absence of a path. Thus $\max_i S_i\ge\beta$ on $A$.

For measurability we may first replace every $E_i$ by a
compact subset and $A$ by their union. Then the sets
$\{S_i>a\}$ for $a>0$ are countable unions of compact
sets. Indeed use the finite strings of fields and the compact
sets of durations where $w\ge a+1/k$, $k\ge1$. The endpoint
map is continuous in the initial point and all durations.
The result for Borel sets follows by inner regularity since the compact unions can approach $A$ in
measure. In particular $0\le S_i\le L_*$.

For every admissible field $Y$ at $i$ we have, as
distributions with respect to Lebesgue measure, writing
$Y$ also for the directional derivative $Y\cdot\nabla$,
\begin{equation}\label{fl:weak}
      Y S_i \ \ge\
       \left(\ind_A-\lambda\ind_{A^c}\right)
                                   \ind_{\{S_i>0\}} .
\end{equation}
Indeed, a short continuation by $Y$ lowers the supremum
by at most $\lambda$ times its duration. At a point of $A$
with $S_i>0$ every path contributing a positive value has
time below $t$, so a continuation of duration less than
$l-t$ raises the supremum at unit rate or faster. At a zero
of $S_i$ the forward difference is nonnegative.
Integrate these difference quotients against a nonnegative
smooth compactly supported function. Change variables by
the inverse flow, whose Jacobian is one, and take the
limit. Linearity gives \eqref{fl:weak} throughout
$\mathcal Y_i$.

Convolve with a smooth nonnegative radial approximate
identity of compact support, denoting convolution by an
index $a$ tending to zero. Each field commutes with this
operation since its flow is an isometry preserving
Lebesgue measure. Consider
\begin{equation}\label{fl:field}
        V_a(x)=\int_0^{L_*} C_{I_a(x,z)}(x)\dd z,
       \qquad I_a(x,z)=\{i:S_{i,a}(x)>z\}.
\end{equation}
This is locally Lipschitz. For fixed $x$ the integral as a
function of the $m$ scores is continuous and linear on each
region with fixed order. Order the scores decreasingly, write
$i_j$ for the index at position $j$, and $I_j$ for the
first $j$ indices. Then
\[
         V_a=\sum_{j=1}^m S_{i_j,a}(C_{I_j}-C_{I_{j-1}}).
\]
This identity holds at ties in any order. Almost everywhere
the gradients of tied scores agree on the tie set, by
differentiability and the density theorem. Thus in taking
the divergence the same formula applies using any ordering.
All the fields have zero divergence. By \eqref{fl:inc}
and \eqref{fl:weak},
\[
 \operatorname{div}V_a\ge
   \sum_{j=1}^m \alpha_{I_j,i_j}
   \left[\big(\ind_A-\lambda\ind_{A^c}\big)
                    \ind_{\{S_{i_j}>0\}}\right]_a .
\]
The coefficients are nonnegative with sum at most $B$.
At almost every $x$ of $A$, all the indices with $S_i>0$
come first for sufficiently small $a$, and this nonempty
set contributes at least one in the limit inferior.
At almost every other point the lower limit is at least
$-\lambda B\ind_{A^c}$. Here it suffices to use
Lebesgue differentiation on the finite list of functions,
even when the order changes with $a$.

By Gaussian integration by parts,
\[
 \int\operatorname{div}V_a\dd\gamma
       =\int x\cdot V_a(x)\dd\gamma(x).
\]
One can first use smooth spatial cutoffs, since for fixed
$a$ the field and its weak derivatives have at most linear
growth. The inner product in the last integral is bounded by
$L_*B\max_i(x\cdot c_i)_+$ because the linear parts
are skew symmetric. The expectation of this maximum is
at most $\max_i\|c_i\|\sqrt{2\log(m+1)}$ by summing Gaussian
exponential moments including the constant one and optimizing.
Take the lower limit on the left by Fatou's lemma using
the uniform bound $-\lambda B$. Let $\beta\downarrow0$,
$l\downarrow t$ to obtain the claim.

\paragraph{Constructing the coefficients.}
Set $\delta_{ii}=0$, $c'_{ij}=1+\delta_{ij}$ and
$C'=(c'_{ij})$. We seek nonnegative $a_j(I)$, equal to
one on a singleton $\{j\}$, with, for $|I|\ge2$,
\begin{align}
 a_j(I)&\le a_j(I\setminus\{i\})\quad (i\ne j,\ i,j\in I),
                                      \label{fl:dec}\\
 (C'a(I))_i&=(C'a(I\setminus\{i\}))_i
                                    \quad(i\in I). \label{fl:eq}
\end{align}
These conditions give \eqref{fl:inc} with
$B=\sum_{i=1}^m a_i([m])$. For $|I|\ge2$ and $i\in I$,
\[
 \begin{split}
 C_I-C_{I\setminus\{i\}} &=
       \sum_{j\in I\setminus\{i\}}\delta_{ij}
             \big(a_j(I\setminus\{i\})-a_j(I)\big)Y_{ij},\\
 b_I-b_{I\setminus\{i\}} &=
       \sum_{j\in I\setminus\{i\}}\delta_{ij}
             \big(a_j(I\setminus\{i\})-a_j(I)\big).
 \end{split}
\]
The increments of $b$ are nonnegative, so $1\le b_I\le B$
for nonempty $I$. 

Use a parameter $x\ge0$ unrelated to the Gaussian point.
Within one group set
\[
 R_I=(1-e^{-x})^{|I|},\qquad
 w_{j,I}=e^{-x}(1-e^{-x})^{|I|-1}\quad(j\in I)
\]
and take $w_{j,I}=0$ otherwise. Then
\begin{equation}\label{fl:mon}
 R_I'=\sum_j w_{j,I},\quad
 R_I\le R_{I\setminus\{i\}},\quad
 w_{j,I}\le w_{j,I\setminus\{i\}} \quad(i\ne j).
\end{equation}
For $i\in I$ set $Q_i=R_{I\setminus\{i\}}-R_I$. Since
$Q_i=w_{i,I}$, on this group
\begin{equation}\label{fl:ode}
  \sum_j c'_{ij}(w_{j,I}-w_{j,I\setminus\{i\}})
                       =-(1+\eps) Q_i'-\eps Q_i .
\end{equation}
Convert the parameter on the right to $\delta$ without
changing $C'$. At equality do nothing. If $\eps<\delta$, put
\[
       a=\frac{\delta}{\delta-\eps},\qquad
       b=\frac{\eps}{\delta-\eps}.
\]
Take a Poisson random variable of mean $ax$ and let $Z_x$
be the sum of that many independent exponential variables
of rate $b$, independent of the count. Use two positive
operators
\[
    P f(x)=\E f(Z_x),\qquad
    T f(x)=a\int_0^\infty e^{-by}\E f(Z_x+y)\dd y .
\]
For a bounded differentiable function with bounded
continuous derivative,
\[
          (P f)'=T f',\qquad T f'=-a P f+b T f .
\]
The first identity follows by differentiating the Poisson
sum and integrating the change from one more exponential
jump. The second is integration by parts. Consequently
\[
   (1+\eps)T f'+\eps T f=(1+\delta)(P f)'+\delta P f .
\]
Replace every $R$ by $P R$ and every $w$ by $T w$ in the
group formulas. This preserves \eqref{fl:mon} and gives
\eqref{fl:ode} at the parameter $\delta$ with the same
coefficients. The conditions $R_I(0)=0$ and $R_I(\infty)=1$ for
nonempty $I$ follow from $Z_0=0$
and $Z_x\to\infty$ in probability. All singleton formulas
are unchanged since $a=1+b$ gives
$P(e^{-x})=T(e^{-x})=e^{-x}$.

Combine the converted functions over the groups $v$
by taking the product for $R$, and, for an index $j$ of
group $v$, taking
\[
         R_I=\prod_v R^v_{I_v},\qquad
         w_{j,I}=w^v_{j,I_v}\prod_{z\ne v}R^z_{I_z},
          \qquad I_v=I\cap\{\text{indices of }v\}.
\]
This gives \eqref{fl:mon} by differentiation and
nonnegativity. For $i\in I_v$, $Q_i$ is the product
of the corresponding group difference and the other
$R$ factors. In \eqref{fl:ode} the sum over that group
gives the terms from its difference and derivative.
All the other coefficients are $1+\delta$ and give
exactly the derivative of the other factors multiplied
by $-(1+\delta)$ times the group difference. This proves \eqref{fl:ode} with $\delta$ for all indices together.

Set $d=\delta/(1+\delta)$ and define
\begin{equation}\label{fl:int}
    a_j(I)=(1-d)\int_0^\infty e^{dx}w_{j,I}(x)\dd x .
\end{equation}
These are finite, as the weights are bounded by their
singleton values $e^{-x}$. They satisfy \eqref{fl:dec}
and the singleton condition. Since
$0\le Q_i(x)\le1-R_I(x)\le |I|e^{-x}$ for nonempty $I$,
integration of \eqref{fl:ode} gives \eqref{fl:eq}
when $|I|\ge2$, using $Q_i(0)=0$ in that case.

In each group before conversion the defect $1-R$ is bounded
by $\min(1,K e^{-x})$, hence by $K^z e^{-z x}$ with
$z=\eps/(\eps+\delta)$. Since
$P(e^{-z x})=\exp(-a z x/(b+z))=\exp(-x/2)$
(and the rate is already $1/2$ at equality), the final
product satisfies
\[
          1-R_{[m]}(x)\le \min(1,C e^{-x/2}),
          \qquad C=M K^{\eps/\delta}.
\]
Thus
\[
 B=(1-d)\left(1+d\int_0^\infty e^{dx}(1-R_{[m]}(x))\dd x\right)
     \le \frac{1-d}{1-2d}\, C^{2d}
     \le 2M^{2\delta}K^{2\eps}.
\]
Here we integrated \eqref{fl:int} by parts and split the
integral at $2\log C$. This proves \eqref{fl:two}.
\end{proof}

\subsection{A finite list of displacements}

Fix vectors $h_\omega\in\RR^n$ for every word $\omega$ of
length at most $T$ in $M$ letters, with $h_\varnothing=0$.
Appending a letter $i$ is denoted by $\omega i$.
Suppose a point has been assigned a required letter $i$
and a linear functional $f$. A comparison loss $\eta\ge0$
is allowed. Require for the indicated lengths that
\begin{equation}\label{fl:utility}
       f(h_\omega)\ge-\eta,\qquad
       f(h_{\omega i})\ge f(h_\omega)-\eta .
\end{equation}
There can also be requirements on vectors $v$ at the point.
For each of these, with its own $m_v>0$, suppose
\begin{equation}\label{fl:ceil}
 -\zeta\le v\cdot h_\omega\le m_v+\zeta,\qquad
                     v\cdot h_{\omega i}\ge m_v-\zeta
\end{equation}
with $\zeta\ge0$. All these conditions refer only to the point
in question.

Fix parameters
\begin{equation}\label{fl:r}
 0<\eps\le\delta\le 1/10,\qquad 0<\alpha\le\eps/100,\qquad
 r=1+\delta/16,\qquad r^{-(T-1)}\le\alpha\delta/16 .
\end{equation}
For each letter $j$, list every vector
\begin{equation}\label{fl:menu}
    h=\sum_{k=1}^T w_k h_{\omega_k j}+\alpha h_{\omega_*},
 \quad
 w_k=\frac{r^{-(k-1)}}{\sum_{l=1}^T r^{-(l-1)}},
 \quad |\omega_k|\le k-1,\quad |\omega_*|\le T .
\end{equation}
There are at most $K=(2M)^{(T+1)^2}$ choices per letter.
Use all of them as labels within its group.

\begin{prop}\label{fl:boost}
At the point with letter $i$, choose $h$ by maximizing
$f$ separately on each term of \eqref{fl:menu}, with that
letter. Let $\mathcal C(h)$ be the convex hull of $h$ and
\[
                h+(h-h')/s
\]
over all other choices $h'$, taking $s=\eps$ for the same
letter, $s=\delta$ otherwise. Then every $a\in\mathcal C(h)$
satisfies
\begin{align}
           f(a)&\ge (15/16) f(h)_+ -5\eta/\delta,
                                      \label{fl:ureg}\\
          v\cdot a&\ge (1-\alpha/\eps)m_v-5\zeta/\eps .
                                      \label{fl:usparse}
\end{align}
For any competitor $h'$, including the chosen $h$ itself,
the combination of $f(h_\omega)_+$ using its coefficients
in \eqref{fl:menu} is at most $2f(h)_++5\eta$.
\end{prop}

\begin{proof}
Let $m_*=\max_{|\omega|\le T} f(h_\omega)\ge0$. Write
$g_k$ for the chosen term with required last letter, before
multiplication by $w_k$, and $\bar h=\sum_k w_k g_k$.
Then $f(h)=f(\bar h)+\alpha m_*$. Every same-letter
competitor has value at most $f(h)$.
For any other letter append $i$ to each of the competitor's
first $T-1$ words, including its last letter in the prefix
to which $i$ is appended. By \eqref{fl:utility} their
values were at most $f(g_{k+1})+\eta$.
The last required word and the unrestricted word each
have value at most $m_*$. Thus
\[
 \begin{split}
 f(h') &\le r(f(\bar h)-w_1 f(g_1))+\eta+(w_T+\alpha)m_*\\
       &\le r f(h)+3\eta .
 \end{split}
\]
The last step uses $w_T\le(r-1)\alpha$. This is why
\eqref{fl:menu} includes the unrestricted term. No upper
bound on $m_*$ enters the comparison. Since $f(h)\ge-\eta$,
this proves \eqref{fl:ureg} at every vertex. Replacing each
word's value by its positive part costs at most
$(1+\alpha)\eta$, proving the assertion on the positive
parts.

For a required vector $v$,
\[
      v\cdot h\ge m_v-(1+\alpha)\zeta,\qquad
      v\cdot h'\le(1+\alpha)(m_v+\zeta).
\]
Subtract and use $s\ge\eps$ to obtain \eqref{fl:usparse}
at the vertices. Both estimates extend by convexity.
\end{proof}

\paragraph{Rotations with translations.}
For coordinates $(g,w)\in\RR^n\times\RR^n$ and
$U_h(g,w)=(w+h/V,-g)$, $V>0$, paths in
Theorem~\ref{fl:tree} using these choices have first
coordinate at time $s\le \pi/2$ of the form
\begin{equation}\label{fl:coords}
         g\cos s+w\sin s+(\sin s)a/V,\qquad a\in\mathcal C(h).
\end{equation}
In fact the additional term is
$V^{-1}\int_0^s\cos(s-u)a(u)\dd u$ by variation of constants,
where $a(u)$ is one of the listed vertices of the hull.
The weights are nonnegative and integrate to $\sin s$.
In the probability bound \eqref{fl:two} we need only
$\max_h\|h\|/V$ for the maximum norm of the constant terms.
The whole argument applies conditionally on earlier
information leaving these coordinates standard Gaussian,
provided the list is fixed given that information.

\section{Changes of volume and nearly opposite slopes}\label{lc:pl:sec:results}

Here and in the next two sections write $\Gamma$ for
standard Gaussian measure, reserving $\gamma$ for a small
positive exponent. The following steps will be used to
exclude thresholds in a fixed exponential range.
First a change of variables bounds mass near the threshold,
even for weights chosen after observing the scores. We then
show that nearly saturating this bound, while having a small
mean direction, would give two supporting affine functions
with almost opposite slopes. We use these functions to
handle all positions at once.

Let $W\sim\Gamma$. Work throughout with
\[
             T=\log S\asymp D,\qquad u=\exp(\sqrt D),
             \qquad \kappa=c_1D/S^2
\]
for fixed $c_1>0$ and $0<\gamma<10^{-10}$. Thus $u=S^{o(1)}$.
Estimates hold for sufficiently large parameters. Constants,
including exponents denoted by $C$, can depend on fixed bounds
in the hypotheses. They are independent of all dimensions.
We use $\lesssim$ for an inequality up to such a constant.
In particular $T^C=o(u^\gamma)$ for every fixed $C$.

\subsection{Local tests}
\subsubsection{Lists and notation}

There are at most $S^{C_*}$ deterministic positions, with
$C_*\ge1$ fixed. At each position $i$ take
$X_i/S=1+O(D^{-200})$ and $K_i\ge1$, which may be real.
Its finite list has at most $K_i S^{C_*}\exp(X_i^2/2)$
entries. At one position write $X=X_i$, $K=K_i$ and use
\begin{equation}\label{lc:pl:eq:rows}
 \begin{gathered}
     z_h(g)=X v_h\cdot g-X^2 m_h,\qquad z_h=z_h(W),\\
    \big|\|v_h\|-1\big|\le C_*/S^2,\qquad
                      -4\le m_h\le 1+C_* T/S^2,\\
 \widetilde m_h=\max\{.01,\min(1-\kappa,m_h)\},
         \qquad c'_h=1-\widetilde m_h .
 \end{gathered}
\end{equation}
In particular $\kappa\le c'_h\le1$ and
$|1-m_h|\lesssim T c'_h$. A function or a vector of
entries at a position can depend on that position, even
when we omit $i$. For nonnegative weights $q_h$ put
\begin{equation}\label{lc:pl:eq:wt}
 \begin{gathered}
   A(q)=\sum_h q_h,\quad A_m(q)=\sum_h q_h c'_h,
                      \quad b(q)=\sum_h q_hv_h,\\
   M(q)=\sum_h q_h v_hv_h^\top,\qquad Z(q)=\|M(q)\|_{\HS}.
 \end{gathered}
\end{equation}
Here $\HS$ denotes Hilbert--Schmidt norm and $\operatorname{op}$ will
denote operator norm. We omit $q$ in the arguments when
it is clear. Write $zq$ for componentwise multiplication
and use $b$ also for signed weights.

We say that a conclusion holds with \emph{arbitrary precision}
when, for each fixed $M_0$, it holds outside a set of
$\Gamma$-probability $O(S^{-M_0})$. Constants in the
estimates can then depend on $M_0$. Such statements allow
simultaneous use over prescribed families of polynomial size
in $S$ by taking higher precision. All assertions about
selected weights hold before conditioning on any success of
the selection.

\subsubsection{A Jacobian inequality}

For a prescribed width $S^{-C_*}\le s\le1$ use either
of the following ramps and the indicated number $\tau_s$,
\[
 F_s(y)=1-e^{-y_+/s},\quad \tau_s=s,\qquad\text{or}\qquad
 F_s(y)=\min(1,y_+/s),\quad \tau_s=0.
\]
We put $y_+=\max(y,0)$ and may take zero derivatives at
the finitely many corners, which occur on null sets.

\begin{thm}\label{lc:pl:th:jac}
Fix $c_0>0$ and prescribe $0\le\eta_0\le S^{-100}$.
Require at a tested position the following bounds, where
$0\le e_0\le .01$,
\begin{equation}\label{lc:pl:eq:tests}
 \begin{split}
   \#\{h:z_h>\eta_0\}&\le K(1+e_0),\\
   \#\{h:z_h>\eta_0,\ m_h>1-\kappa\}&\le K e^{-c_0D},\\
       K^{-1}\sum_h(z_h-l)_+&\le C_* e^{-l}
                                    \qquad(0\le l\le T^2).
 \end{split}
\end{equation}
With arbitrary precision, at every such position,
simultaneously for every choice
\[
           0\le q_h\le F_s'(z_h-\eta_0)/K,\qquad A\le u^{.001},
\]
one has
\begin{equation}\label{lc:pl:eq:jac}
        (1+\tau_s) A+.4 A_m
            \le 1+e_0+u^\gamma Z+.01\kappa .
\end{equation}
\end{thm}

The term $A_m$ measures the cost of scores whose Gaussian
projections are below $X$ near height zero. It has a positive
floor $\kappa A$. The second test in \eqref{lc:pl:eq:tests} makes
the cost of clipping at this floor sufficiently small.

\subsubsection{Prefix coverage}

Take the positions in increasing order of $X_i$
with $X_i/S\in\mathcal I=[1+h_*,1+12h_*]$, $h_*=D^{-200}$.
For $\sigma\in\mathcal I$ write
\begin{equation}\label{lc:pl:eq:local}
 B_\sigma(g)=\sum_{U\in J}\pi_U\,r_{\sigma,U}(U\cdot g),
 \qquad p_J=\sum_{U\in J}\pi_U\le1,
\end{equation}
where $J$ is a finite list of unit vectors with positive
weights. We use
$\lambda=D^{50}/S$, $\psi(z)=(1+|z|)e^{-|z|}/4$ and
\[
 r_{\sigma,U}(x)=\frac{\sqrt{2\pi}}{\lambda}
       e^{A_S(x)}\psi\left(\frac{x-\sigma S}{\lambda}\right),
\]
where $A_S=x^2/2$ on $[S/2,2S]$, extended by tangents.
Three elementary estimates will suffice,
\begin{equation}\label{lc:pl:eq:tilt}
 \begin{gathered}
  \int_{\RR} r_{\sigma,U}(x)\phi(x)\dd x\le C_*,
  \qquad \int_{x<S/2} r_{\sigma,U}(x)\phi(x)\dd x
                                     \le e^{-S^{3/2}},\\
  \operatorname{Lip}_x(\log r_{\sigma,U})\le C_* S .
 \end{gathered}
\end{equation}
Here $\operatorname{Lip}$ denotes a Lipschitz constant.
For $\sigma_1\le\sigma\le\sigma_2$ in $\mathcal I$ with
$\sigma_2-\sigma_1\le S^{-4}$,
\begin{equation}\label{lc:pl:eq:mesh}
       r_{\sigma,U}(x)\le C_*\max_{j=1,2} r_{\sigma_j,U}(x)
                                    \qquad (x\in\RR).
\end{equation}
Since $A_S\le x^2/2$, the tilted measure is dominated by
the law of $\sigma S+\lambda Z$, with $Z$ of density $\psi$.
This gives the integrals in \eqref{lc:pl:eq:tilt}.
The two derivative bounds $|A_S'|\le 2S$ and
$|(\log\psi)'|\le1$ give the remaining requirements in
\eqref{lc:pl:eq:tilt} and \eqref{lc:pl:eq:mesh}.
Fix a level $1\le B\le e^{C_*D}$, and assume
\begin{equation}\label{lc:pl:eq:weak}
       \Gamma\{\sup_{\sigma\in\mathcal I} B_\sigma\ge .85 B\}
                                      \le C_* p_J/B .
\end{equation}

We require at $g$ that $\sup_{\sigma\in\mathcal I}B_\sigma(g)
\le C_* B$, and that $B_\sigma(g)$ makes at most $N_0$
passages from below $.84B$ to above $.90B$ in increasing
order of $\sigma$. A passage uses a pair of times
$\sigma_1<\sigma_2$ with these strict inequalities, counting
disjoint ordered pairs. A nomination is a $y_*\in\mathcal I$ with
$B_{y_*}(g)\ge .94B$.
Call position $i$ covered at level $a$ if
\begin{equation}\label{lc:pl:eq:covered}
 X_i/S\le y_*\quad\text{or}\quad
       \min_{y_*\le\sigma\le X_i/S} B_\sigma(g)\ge aB .
\end{equation}
The positions covered at a given level form a prefix. The
nomination may depend on the observation.

\subsubsection{An exclusion using opposite supports}

At a position write $\mathcal U_i(g)$ for the following
condition on all rows of its list,
\begin{equation}\label{lc:pl:eq:hinge}
     K^{-1}\sum_h(z_h(g)-l)_+
                   \le e^{-l}(1+S^{-100})\qquad(|l|\le T^2).
\end{equation}
Fix at each position a prescribed nonnegative measurable
function $\psi_0$ supported on $[-.1,.1]$ such that
\[
    \int_{\RR} e^{-z}\psi_0(z)\dd z=1,\qquad
                               \sup_z\psi_0(z)\le 2u^{.9}.
\]
One may for instance use an exponential of width $\tau=u^{-.9}$,
namely $(1+\tau)e^{-z/\tau}/[\tau(1-e^{-(1+\tau)T^2})]$
on $[0,\tau T^2]$ and zero elsewhere.

\begin{thm}\label{lc:pl:th:pair}
Suppose there is a deterministic set $\mathcal C$ of Gaussian
probability at least $e^{-C_*D}$ on which \eqref{lc:pl:eq:hinge}
holds at every position. Use the hypotheses
\eqref{lc:pl:eq:local}--\eqref{lc:pl:eq:weak}. Consider $W$ satisfying
the bound on the supremum and the passage count above, with
some nomination such that
\begin{enumerate}
\item $\mathcal U_i(W)$ holds at every position covered at
$.55$,
\item at some position covered at $.70$ there are weights
$0\le q_h\le\psi_0(z_h)/K$ satisfying
\begin{equation}\label{lc:pl:eq:bad}
 \begin{gathered}
          1/2\le A\le u^{.001},\qquad
                   |A-1|+A_m+\kappa\le u^{5\gamma}Z,\\
           \|b(q)\|\le u^{-300\gamma}Z,\qquad
                   \|b(zq)\|\le u^{.0005} Z .
 \end{gathered}
\end{equation}
\end{enumerate}
For every fixed $M_0$, the probability of this event is at most
\begin{equation}\label{lc:pl:eq:cost}
          C(N_0+1)u^{-2}\frac{p_J}{B}
                   +e^{-10D}+O(S^{-M_0}).
\end{equation}
This estimate also covers the union over polynomially many
prescribed profiles at each position.
\end{thm}

Only the hinge test at a covered position is used to construct
its two supporting planes. The comparison with other positions
enters at the very end, to bound the multiplicity of a family
of translations. In particular Theorem~\ref{lc:pl:th:pair} requires
none of the tests in \eqref{lc:pl:eq:tests}.

\subsection{A change of variables at the lower count}\label{lc:pl:sec:jac}

\begin{proof}[Proof of Theorem~\ref{lc:pl:th:jac}]
Fix a list, width and shift. We use a field built from the
whole list. This will allow the multipliers in the test to
depend on the data. The coefficient in the field is chosen
so that the Gaussian density cost of the motion can be paid
even at the scale $S^2$ in the Jacobian.

\paragraph{Defining the field.}
Set
\[
 d_h=(1+c'_h/2)v_h,\qquad
 F_h(g)=F_s(z_h(g)-\eta_0),\qquad R=T^2,
 \qquad
 \alpha(x)=
 \begin{cases}
   1-x & x\le0,\\
   (1+x)^{-1} & x\ge0 .
 \end{cases}
\]
The function $\alpha$ is positive, continuously differentiable
and nonincreasing. We have $|\alpha'|\le1$,
$|\alpha(x)-1|\le|x|$ and
\begin{equation}\label{lc:pl:eq:alpha}
                         (1+x)\alpha(x)\le1.
\end{equation}
Let $\Psi(x)=-\int_0^x\alpha(y)\dd y$.
For each $g$ let $B'(g)$ be the unique minimizer over
vectors $b$ of
\[
             \tfrac12\|b\|^2+
            \frac1{R K}\sum_h F_h(g)\Psi(Rd_h\cdot b).
\]
Indeed the second term is convex, bounded below by its
tangent at zero, so the minimum exists and is unique. Writing
$B'=B'(g)$ and $\alpha_h=\alpha(Rd_h\cdot B')$ gives
\begin{equation}\label{lc:pl:eq:B}
             B'=\frac1K\sum_h F_h(g)\alpha_h d_h .
\end{equation}

The field $U(g)=B'(g)/X$ is locally Lipschitz. In fact
the derivative in $b$ of the optimality equation in gradient
form is
\[
         I+RC_0,\qquad
    C_0=K^{-1}\sum_h F_h(g)(-\alpha'(Rd_h\cdot B'))d_hd_h^\top
                                                  \succeq0 .
\]
One can apply the implicit function theorem in the variables
$(F_h)_h$ near each nonnegative input and then compose with
their Lipschitz functions of $g$. Away from the corners
\begin{equation}\label{lc:pl:eq:der}
    D U(g)=(I+R C_0)^{-1}K^{-1}
        \sum_h F_s'(z_h(g)-\eta_0)\alpha_h d_h v_h^\top .
\end{equation}
For every $t>0$, $g\mapsto g+tU(g)$ is injective.
Indeed at a collision between $g_1,g_2$,
$B'(g_2)-B'(g_1)=-(X/t)(g_2-g_1)$. Subtract
\eqref{lc:pl:eq:B} and take the inner product with $g_2-g_1$.
Each summand on the right has nonnegative inner product,
since $F_h$ and $\alpha_h$ both change weakly in the sign
of $v_h\cdot(g_2-g_1)$ at such a collision. The left side
is strictly negative unless $g_1=g_2$.

\paragraph{Gaussian density.}
From now on take $g$ satisfying \eqref{lc:pl:eq:tests} and write
$z_h=z_h(g)$. Equation \eqref{lc:pl:eq:alpha} gives
\begin{align}
   K^{-1}\sum_h F_h(g)\alpha_h+R\|B'\|^2
     &\le K^{-1}\sum_h F_h(g)\notag\\
     &\le 1+e_0-\tau_s A . \label{lc:pl:eq:mass}
\end{align}
The last inequality uses
$F_s+\tau_s F_s'\le\ind_{\{y>0\}}$ at every argument $y$
away from corners and the cap on $q_h$. In particular
$\alpha_h\le1+4\sqrt R$ and $\tr C_0\le C$.
For $m_h\le1-\kappa$ one has
\[
             m_h(1+c'_h/2)\le1,
\]
while on the other rows the excess is $O(T/S^2)$. Since
$g\cdot v_h/X=m_h+z_h/X^2$, the total cost of that excess
in $g\cdot U(g)$ is at most
$C(1+\sqrt R)T e^{-c_0D}/S^2=o(\kappa)$.
At $l=2\log(2+R)$, the last test in \eqref{lc:pl:eq:tests} and
\eqref{lc:pl:eq:mass} yield
\[
     K^{-1}\sum_h F_h(g)\alpha_h(z_h)_+
               \le 2l+C(1+\sqrt R)e^{-l}=o(D).
\]
Here both estimates use $\log T=o(D)$. We have proved
\begin{equation}\label{lc:pl:eq:drift}
     g\cdot U(g)
   \le 1+e_0-\tau_s A-R\|B'\|^2+o(\kappa).
\end{equation}

\paragraph{Volume.}
First assume $A\le3$. Let $H=(I+RC_0)^{-1/2}$, and put
\[
                      N=\sum_h q_h\alpha_h d_h v_h^\top .
\]
The derivative in \eqref{lc:pl:eq:der} is similar to the symmetric
matrix given by congruence of its last factor by $H$. This
matrix dominates $H N H$ in positive order by the cap on
$q_h$. In particular the Jacobian determinant of the
injective map is positive and
\[
        \log\det(I+t DU(g))
             \ge t\tr(HNH)-\tfrac12t^2\|HNH\|_{\HS}^2 .
\]
Indeed $\log(1+y)\ge y-y^2/2$ for $y\ge0$, applied after
the positive-order comparison. The squared Gram expansion gives
$\|N\|_{\HS}\le C(1+\sqrt R)Z$, hence also this bound for
$\|HNH\|_{\HS}$. Without $\alpha_h$, the trace of $N$ is at least
\[
              A+.5 A_m-O(A/S^2)\ge A+.48 A_m ,
\]
since $A_m\ge\kappa A$. The cost of the coefficients
$\alpha_h$ in the trace is at most
\[
 C R\sum_h q_h |v_h\cdot B'|
   \le C R\sqrt{A Z}\|B'\|
   \le (R/4)\|B'\|^2+C R Z.
\]
The middle inequality uses $\|M(q)\|_{\operatorname{op}}\le Z$.
The further loss from congruence is
$\tr((I-H^2)N)\le R\tr(C_0)\|N\|_{\operatorname{op}}$.
Consequently, for $0<t\le RX^2$, the logarithm of
the Gaussian volume ratio satisfies
\begin{align}
   &\log\det(I+t DU(g))-t\,g\cdot U(g)
                         -\tfrac12t^2\|U(g)\|^2 \notag\\
   &\qquad\ge t\left[(1+\tau_s)A+.48A_m
             -1-e_0-o(\kappa)-C T^3 Z\right]-C t^2 T^2 Z^2 .
                                                          \label{lc:pl:eq:gain}
\end{align}
Here \eqref{lc:pl:eq:drift} pays the trace loss involving
$\|B'\|^2$ as well as the quadratic density term.

\paragraph{Choice of time.}
Use dyadic upper bounds $Z_+$ for $Z\le 10$ starting at
$\kappa u^{-4\gamma}$ and doubling until reaching 10.
Use the smallest applicable bound, so that $Z>Z_+/2$
except possibly at the first one. For each bound choose
\[
                        t=\min(R X^2,T^2/Z_+).
\]
There are $O(T)$ choices. A violation of \eqref{lc:pl:eq:jac}
with $u^{\gamma/2}$ in place of $u^\gamma$ makes the right
side of \eqref{lc:pl:eq:gain} at least
\[
                  t\big(.005\kappa+\tfrac12 u^{\gamma/2} Z\big).
\]
In fact $tT^2 Z^2\le T^4 Z$. If the first time in the
minimum is used, the gain is at least a constant times
$T^2D$. If the second time is strictly smaller it is at
least a constant times $T^2u^{\gamma/2}$, since at the
smallest dyadic bound the first time is smaller for large
parameters. For each prescribed time the change of variables
on the injective map (Lemma~\ref{bg:area}) bounds the probability of such gains by
the reciprocal exponential. This argument needs only the
ratio at each point as a function of $g$, regardless of the
choice of $q$ that led to the lower bound. Summing proves
the desired precision for $A\le 3$.

If $A>3$, use the result just proved on $(3/A)q$.
It gives $u^{\gamma/2}Z\ge A/2$, and
\[
             (1+\tau_s)A+.4 A_m
                   \le (1+e_0+.01\kappa)A/3+u^{\gamma/2}Z
                   \le u^\gamma Z
\]
for large parameters. This proves \eqref{lc:pl:eq:jac}.
\end{proof}

\subsection{An empirical bound by sampling tuples}\label{lc:pl:sec:tuples}

We begin with a bound for transferring weights through
one Gaussian observation. The dimension, lengths of lists,
and even the expectations of individual envelopes may vary
freely, subject to finiteness of the displayed sum.

\begin{lem}\label{lc:pl:le:emp}
Let $W$ be standard Gaussian, $e_h$ unit vectors and
$t_h=e_h\cdot W$. Fix nonnegative measurable functions $p_h$
with $a=\sum_h\E p_h(t_h)<\infty$, and choose $\chi>0$,
$d\ge1$. Outside a set of probability $O(e^{-d})$,
simultaneously for all $0\le w_h\le p_h(t_h)$ satisfying
\[
 \left\|\sum_h w_h(1+t_h^2)e_he_h^\top\right\|_{\HS}\le\chi,
 \qquad
 \left\|\sum_h w_h t_h e_h\right\|\le\chi ,
\]
one has
\[
                        \sum_h w_h\le a+C d\chi .
\]
The constants are absolute.
\end{lem}

\begin{proof}
The claim is immediate if $a=0$. Otherwise fix a small
absolute $c_1>0$ and take
\[
               n=\lceil c_1 a/\chi\rceil+\lceil10d\rceil.
\]
Write $A=\sum w_h$. At a violation with a sufficiently
large absolute $C$, $n\chi/A$ is as small as needed
and $n\log(A/a)\ge 2d$. For the second assertion use
$\log(A/a)\ge(A-a)/A$ when $A\le2a$, and the lower bound
$\log 2$ otherwise.

At a fixed observation sample $n$ indices independently
from $w/A$, and let $G$ denote the Gram matrix of their
directions. Let $Y$ be the column of their observed scalar
coordinates $t_h$. Expectations and variances for these
draws, with the observation held fixed, obey
\begin{align*}
    \E\|G-I\|_{\HS}^2&\le n^2\chi^2/A^2,\\
    0\le\E Y^\top(G-I)Y&\le n^2\chi^2/A^2,\\
    \Var(Y^\top(G-I)Y)&\le C'\big(n^2\chi^2/A^2+n^3\chi^3/A^3\big).
\end{align*}
Indeed the first bound follows by summing squares of
inner products. The quadratic form is the sum over ordered
distinct slots of the inner products between independent
copies of $t_he_h$. Their common mean has norm at most
$\chi/A$, and their second moment matrix has
Hilbert--Schmidt norm at most $\chi/A$ by positive order.
In the variance the terms with identical or reversed pairs
are bounded by the square of this matrix norm. For terms
sharing one slot use the quadratic form of the matrix at
the mean. The other covariances vanish. With the stated
choice of constants at least half of the tuple law satisfies
\[
                \|G-I\|_{\HS}\le1/4,\qquad
                            |Y^\top(G-I)Y|\le1 .
\]

For a fixed tuple satisfying the Gram constraint, $Y$ has
unconditional Gaussian covariance $G$. On the region of
the quadratic constraint, the density relative to independent
standard normal coordinates is at most an absolute constant.
This follows from $G^{-1}\succeq2I-G$ and
$|\log\det G|\lesssim\|G-I\|_{\HS}^2$, since
$\tr(G-I)=0$. Consider the sum over all ordered tuples,
including repeated indices, of the products of $p_h(t_h)$
restricted to the two constraints. At a violation it is at
least $A^n/2$, by comparison to the sampled law. Its
expectation is at most $C'a^n$ by the density bound.
Singular matrices contribute zero. Markov's inequality
at $a^ne^{2d}/2$ proves the claim.
\end{proof}

\subsection{Transferring constraints to a Gaussian average}\label{lc:pl:tu:transfer}

We need estimates with separate tolerances. In particular
we will allow a smaller error in the vector test than in
total mass. A further adjustment will preserve part of a
vector whose components nearly cancel.

\subsubsection{A derivative estimate}

\begin{lem}\label{lc:pl:tu:rotate}
Let $G$ be standard Gaussian. For a continuously
differentiable function $f$ with values in a Euclidean
space and $a\ge2$,
\begin{equation}\label{lc:pl:tu:rotation}
  \big(\E\|f(G)-\E f(G)\|^a\big)^{1/a}
       \le C\sqrt a\,\big(\E\|Df(G)\|_{\HS}^a\big)^{1/a}
\end{equation}
when the moments are finite. For a scalar function with
Lipschitz constant one the left side is at most $C\sqrt a$.
\end{lem}
\begin{proof}
Let $G'$ be an independent copy. By Jensen's inequality
it suffices to bound the $L^a$ norm of $f(G)-f(G')$.
Integrate the derivative along $G_t=G\cos t+G'\sin t$ for
$0\le t\le\pi/2$. At each fixed $t$ the velocity is a
standard Gaussian independent of $G_t$. For a fixed matrix
$A$ and a standard Gaussian $N_0$,
\[
            \big(\E\|A N_0\|^a\big)^{1/a}
                             \le C\sqrt a\,\|A\|_{\HS},
\]
by the triangle inequality in $L^{a/2}$ applied to the
squared coordinates and the scalar normal moment bound.
Condition on $G_t$ and integrate to obtain \eqref{lc:pl:tu:rotation}.
For the Lipschitz assertion apply this to smooth convolutions
with gradient norm at most one and take a limit.
\end{proof}

\subsubsection{Several inequalities with different tolerances}

In the next two propositions allow any $1/2\le s_h\le2$
in the definitions of $v_h=s_he_h$, $b$ and $Z$.
For each index $a$ in a finite family let $\Phi_{ah}$
be prescribed positive semidefinite matrices, of any
common dimension for fixed $a$. Write
\[
        \mathcal Z_a^\Phi(w)=\left\|\sum_h w_h\Phi_{ah}\right\|_{\HS}.
\]
These norms, as well as $Z$, are increasing in the
coordinatewise order on nonnegative weights. This follows
by expanding the square, since the trace of a product of
two positive semidefinite matrices is nonnegative.
The family can be empty.

\begin{prop}\label{lc:pl:rf:dual}
Let $G$ be a standard Gaussian and $t_h=e_h\cdot G$.
For a finite list fix nonnegative measurable $p_h$ with
$\bar p_h=\E p_h(t_h)<\infty$. Take deterministic
multipliers and targets
\[
    0\le A_{jh}\le T^C,\qquad |B_{lh}|\le T^C,\qquad
       c'_h\ge0,\qquad M_j\in\RR,
\]
with finite families of indices $j,l$. Let $\mathcal D_0$ be
a nonempty compact convex set of tuples $\xi=(\xi_l)_l$ of
vectors in the space of the $v_h$. The usual choice is
$\mathcal D_0=\{0\}$. Fix $\delta\ge\eps>0$ and
$\delta_a>0$ for the extra matrices.
With arbitrary precision the following implication holds.
Suppose there are $\xi\in\mathcal D_0$
and $0\le w_h\le p_h(t_h)$ supported on $|t_h|\le T^C$ with
\begin{equation}\label{lc:pl:tu:dualinput}
 \begin{aligned}
     \sum_h w_h A_{jh}&\ge M_j-\delta,\qquad
     \left\|\sum_h w_h A_{jh}t_h e_h\right\|\le\delta
                                               &&\text{for all }j,\\
     \|b(B_l w)+\xi_l\|&\le\eps             &&\text{for all }l,\\
     Z(w)&\le\eps,\qquad \sum_h w_h c'_h\le\delta,
     \qquad \mathcal Z_a^\Phi(w)\le\delta_a          &&\text{for all }a .
 \end{aligned}
\end{equation}
Then there are deterministic $0\le w_h^*\le\bar p_h$
satisfying \eqref{lc:pl:tu:dualinput} without the tests involving
$t_h$, with some possibly different tuple in $\mathcal D_0$
and with $\delta,\eps,\delta_a$ each multiplied by $T^{C'}$.
Here $C'$ depends only
on the multiplier and support exponents and the required
precision. The assertion also holds conditionally if the
deterministic data are specified before an independent $G$.
\end{prop}

\begin{proof}
Suppose the deterministic feasibility conclusion fails and write $L=T^{C'}$.
Separate the compact set of scalar, vector and matrix
coordinates attained on the box and $\mathcal D_0$ from
the closed convex target given by the desired inequalities.
Use nonnegative multipliers $\lambda_j$ for lower bounds,
vectors $d_l$ for the vector tests, symmetric matrices $U,V_a$
and $\omega\ge0$ for the price upper bound. Set
\begin{align*}
 A_h&=\sum_j\lambda_j A_{jh},\\
 R&=\delta(\sum_j\lambda_j+\omega)
      +\eps(\sum_l\|d_l\|+\|U\|_{\HS})+\sum_a\delta_a\|V_a\|_{\HS},\\
 r_h&=\left(A_h-\sum_l B_{lh}\,d_l\cdot v_h
        -v_h^\top U v_h-\omega c'_h
        -\sum_a\tr(V_a\Phi_{ah})\right)_+ .
\end{align*}
The separating functional has, for every $\xi\in\mathcal D_0$,
\begin{equation}\label{lc:pl:tu:gap}
        \sum_h r_h\bar p_h-\sum_l d_l\cdot \xi_l+LR
                                  <\sum_j\lambda_j M_j .
\end{equation}
Indeed, maximize on the box and use the support functions
of the norm balls. Replacing $U,V_a$ by their positive
parts preserves the strict separation, since each
$\Phi_{ah}$ is positive semidefinite. Hence assume
$U,V_a\succeq0$. Strictness implies $R>0$. We have
$r_h\le C T^C R/\eps$ and on \eqref{lc:pl:tu:dualinput},
\[
        \sum_h r_h w_h-\sum_l d_l\cdot \xi_l
                       \ge \sum_j\lambda_j M_j-R .
\]
Apply Lemma~\ref{lc:pl:le:emp} with envelopes $r_hp_h$ and
weights $r_hw_h$. Its matrix bound holds with
$\chi=T^{C_1}R$ by $Z(w)\le\eps$, $s_h\ge1/2$, positive
order and the support condition. For its vector bound use
the tests in \eqref{lc:pl:tu:dualinput} with the coefficients
$A_h$. To bound the difference, use
\[
 |r_h-A_h|\le T^C\sum_l|d_l\cdot v_h|+v_h^\top U v_h
                +\omega c'_h+\sum_a\tr(V_a\Phi_{ah}) .
\]
For a unit vector $d'$,
\[
    \sum_h w_h |d'\cdot e_h|\,|d_l\cdot v_h|
                                 \le 2Z(w)\|d_l\|
\]
by Cauchy--Schwarz and the operator norm bound by $Z(w)$.
The other terms in the difference sum against $w$ to at
most
\[
  \eps\|U\|_{\HS}+\delta\omega+\sum_a\delta_a\|V_a\|_{\HS}.
\]
Thus $|t_h|\le T^C$ gives the vector estimate with the
same deterministic $\chi$, increasing $C_1$ if needed.
Taking the tail parameter a sufficiently large multiple
of $T$ contradicts \eqref{lc:pl:tu:gap} if
$C'>C_1+2$, apart from the stated exception.
The use of the separating functional requires no union
over possible multipliers or over the feature dimensions.
In conditional applications all feasibility events are
measurable. In particular, any variable correction set
used below is the linear image of a box subject to finitely
many further linear inequalities, so one can use the
compact minimization described in the next proof.
\end{proof}

\subsection{Integrated counts on the original sample}\label{lc:pl:tu:self}

We give the profile result in a form allowing extra matrix
constraints and vector tests. It transfers a short profile to
an integrated lower bound \emph{on the very same observation}.
The proof uses a separate Gaussian perturbation for each
unit interval. Its variance is chosen so that the scalar
density used in the reverse transfer is bounded away from
zero in standardized coordinates.

Use the notation of Proposition~\ref{lc:pl:rf:dual}. Take
$S/2\le X\le2S$ and
\begin{equation}\label{lc:pl:tu:selfheight}
       y_h(G)=X v_h\cdot G-X^2m_h-\theta_h,\qquad
       |\theta_h|\le CT,\qquad
       |1-m_h|+|1-s_h|\le T^C c'_h .
\end{equation}
Let $k>0$. Use deterministic nonnegative measurable functions
$\psi_h$ supported on $[-2,2]$ with
$\int e^{-y}\psi_h(y)\dd y\le1$. For $S^{-2}/C_*\le\delta\le1$
and $\delta_a>0$, say that $G$ admits a profile if there are
weights with
\begin{equation}\label{lc:pl:tu:selfinput}
 \begin{gathered}
       0\le w_h\le \psi_h(y_h(G))/k,\qquad
                 1-\delta\le A(w)\le2,\\
       \|b(w)\|+\|b(y(G)w)\|+\sum_h w_h c'_h\le\delta,\qquad
                    Z(w)\le\delta,\\
       \mathcal Z_a^\Phi(w)\le\delta_a\quad\text{for all }a .
 \end{gathered}
\end{equation}
Choose an integer $-4\le y_0\le0$, and a nonnegative
nondecreasing $C^3$ function $F$ vanishing on
$(-\infty,y_0]$ with uniformly bounded derivatives of orders
one through three. By integration by parts
\begin{equation}\label{lc:pl:tu:integral}
       I(F)=\int_{\RR} F(y)e^{-y}\dd y
                           =\int_{\RR}F'(y)e^{-y}\dd y .
\end{equation}
Allow any fixed finite number of additional $C^2$ functions
$J_l$, zero below $y_0$, with uniformly bounded values and
derivatives through order two.

We also give a variant with a correction to $b(w)$, for use
only to produce opposite slopes. Take $\Theta\in[S^{-4},1]$,
$S^{-4}\le\eps\le\delta$, no extra $J_l$, $y_0=-1$, $F$ fixed and
$F'$ strictly positive near zero. In addition to
\eqref{lc:pl:tu:selfinput} assume that $G$ admits
$0\le w^\circ\le w^1$ with
\begin{equation}\label{lc:pl:tu:extra}
\begin{gathered}
  w^1_h\le (2u^{.9}/k)\ind_{\{|y_h(G)|\le .1,\ |m_h|\le20\}},
  \qquad A(w^1)\le\delta,\qquad
  \|b(w^\circ)\|^2\ge\Theta A(w^\circ)>0,\\
  Z(w)+\sqrt{Z(w)\sum_h w_h c'_h}+\|b(w+w^1)\|\le\eps .
\end{gathered}
\end{equation}

Only in this variant require also
\begin{equation}\label{lc:pl:tu:count}
   k^{-1}\#\{h:y_h(G)\ge-j\}\le C e^j\qquad(0\le j\le T^2/2).
\end{equation}

\begin{prop}\label{lc:pl:rf:self}
Let $G$ be standard Gaussian. For any fixed $C_0\ge4$,
outside an exception of arbitrary polynomial precision the
following holds. If $G$ admits \eqref{lc:pl:tu:selfinput}, there
are weights $w_h^*$ on the same sample, writing $y_h=y_h(G)$,
with
\begin{equation}\label{lc:pl:tu:selfout}
 \begin{aligned}
   0\le w_h^*&\le k^{-1}\ind_{\{y_0\le y_h\le C_0 T\}},
                   \qquad A(w^*)\le T^{C'},\\
   \sum_h w_h^*F(y_h)&\ge I(F)-T^{C'}\delta,\qquad
   \sum_h w_h^*F'(y_h)\ge I(F)-T^{C'}\delta,\\
   Z(w^*)+\sum_h w_h^*c'_h&
       +\|b(w^*F'(y))\|+\sum_l\|b(w^*J_l(y))\|\le T^{C'}\delta,\\
            \mathcal Z_a^\Phi(w^*)&\le T^{C'}\delta_a\qquad\text{for all }a .
 \end{aligned}
\end{equation}
Here $C'$ depends on the fixed bounds and the required
precision. The output may be chosen using $G$ alone.

In the variant we obtain, in addition, weights $a,a^\circ$
satisfying for some fixed $c_F>0$
\begin{equation}\label{lc:pl:tu:extraout}
\begin{gathered}
  0\le a_h^\circ\le a_h\le(2 I(F)u^{.9}/k)
                              \ind_{\{|y_h|\le C'T\}},\quad
    A(a)\le I(F)\delta,\quad\|b(a^\circ)\|\ge c_F\Theta ,\\
              \|b(w^*F'(y))+b(a)\|\le T^{C'}\eps .
\end{gathered}
\end{equation}

\end{prop}

\begin{proof}
All weight feasibility tests in this proof involve compact
boxes and inequalities continuous in the weights and
measurable in the data. One may choose weights measurably
whenever they exist. For instance, rescale each box from a
unit cube. Test whether the minimum of the maximum positive
constraint violation is zero by taking an infimum on a
countable dense subset. Repeating on successive closed dyadic
subcubes, always taking the first feasible one, gives a
measurable limit. Values of the envelopes on null sets where
they might be infinite may be changed to zero.
In \eqref{lc:pl:tu:extra} the strict lower bound on the mass
may be replaced by $A(w^\circ)\ge\Theta/4$ since $\|v_h\|\le2$.

For the ordinary version take $w^1=0$, $\eps=\delta$.
The left side of the last inequality of \eqref{lc:pl:tu:extra}
is then at most $3\eps$. The same proof applies to both
versions, with the correction and its anchor omitted in
the ordinary case.

\paragraph{One interval and a correlated pair.}
Write $z_h=y_h(G)$ in this proof only. Given $G$ choose
weights for \eqref{lc:pl:tu:selfinput} when possible, using
only $G$. Set them to zero otherwise. In the chosen profile
discard the rows with $c'_h>T^{-C-4}$, where $C$ is from
\eqref{lc:pl:tu:selfheight}. This costs at most $T^{C+4}\delta$
in mass and a constant times that in the two vector moments,
since $|z_h|\le2$ on the support. The positive semidefinite
bounds with their original tolerances are retained. Denote
the restricted weights still by $w$.
The loss in $b(w)$ is even $O(T^{C+4}\eps)$.
Indeed its norm is bounded by the square root of the product of
the discarded mass and the original $Z(w)$, by testing against each unit vector and using
Cauchy--Schwarz.

Fix a nonnegative smooth function $\varphi$ supported on
$[-1,1]$ whose integer translates sum to one, obtained by
dividing a bump positive on $(-1,1)$ by the sum of its
integer translates. Fix an integer
$y_0\le j\le\lfloor C_0T\rfloor-1$. Set
\[
  a_j=\max(1,j),\qquad \lambda=\sqrt{1-2a_j/X^2},
  \qquad G'=\lambda G+\sqrt{1-\lambda^2}\,N_1
\]
with $N_1$ standard Gaussian independent of $G$. Write
\begin{equation}\label{lc:pl:tu:pair}
 \begin{aligned}
   Y_h=y_h(G')&=\lambda z_h-\Delta_h+b'_h g_h,\qquad
        g_h=e_h\cdot N_1,\\
   \Delta_h&=(1-\lambda)(X^2m_h+\theta_h),\qquad
        b'_h=\sqrt{2a_j}\,s_h,\qquad
        t_h=(z_h-\lambda Y_h+\Delta_h)/b'_h .
 \end{aligned}
\end{equation}
Given $G'$, the $t_h$ are the projections on $e_h$ of the
independent standard Gaussian $(G-\lambda G')/\sqrt{1-\lambda^2}$.
The conditional density of $z_h$ at its observed value is
$\phi(t_h)/b'_h$, where $\phi$ is the standard normal density.
Introduce the nonnegative multiplier
\begin{equation}\label{lc:pl:tu:multiplier}
    R_h=e^{j-z_h}\varphi(Y_h-j)b'_h/\phi(t_h),\qquad
                          \widetilde w_h=w_h R_h .
\end{equation}

\paragraph{Forward means.}
Given $G$, take expectation $\E_G$ over $N_1$.
For $J$ equal to $F,F'$ or one of the $J_l$ write
\[
    I_{j,J}=\int \varphi(y-j)J(y)e^{j-y}\dd y,\qquad
                          U_{h,J}=R_hJ(Y_h).
\]
Division of the two conditional scalar densities in
\eqref{lc:pl:tu:pair} gives
\begin{equation}\label{lc:pl:tu:ratio}
 \E_G U_{h,J}=\int e^{j-z_h}\varphi(y-j)J(y)
       \exp\left(-\frac{(m_h+\theta_h/X^2)(y-z_h)
                           +(y^2-z_h^2)/(2X^2)}{s_h^2}\right)\dd y .
\end{equation}
Indeed the difference of the squared numerators of the
forward and reverse standardized variables is
$(1-\lambda^2)(y-z_h)(y+z_h+2X^2m_h+2\theta_h)$.
On the retained support $|z_h|\le2$, $|y-j|\le1$,
$|1-m_h|+|1-s_h|\le T^{-4}$. The exponent in
\eqref{lc:pl:tu:ratio} differs from $z_h-y$ by
$O(T^{C_1}c'_h+T^2/X^2)$ and is within $o(1)$ of it.

To obtain the expectations with an additional factor $g_h$
or $t_h$ insert, respectively,
\[
        (y-\lambda z_h+\Delta_h)/b'_h,\qquad
        (z_h-\lambda y+\Delta_h)/b'_h
\]
in the integral. Replacing $m_h,s_h$ by one and $\theta_h$
by zero in these factors costs at most
$T^{C_2}(c'_h+X^{-2})$. They then depend on the row only
through an affine function of $z_h$. It follows that
\begin{equation}\label{lc:pl:tu:affine}
 \begin{aligned}
  \E_G U_{h,J}&= I_{j,J}+O(T^{C_3}(c'_h+X^{-2})),\\
  \E_G(U_{h,J}g_h)&=A_{j,J}+B_{j,J}z_h+O(T^{C_3}(c'_h+X^{-2})),\\
  \E_G(U_{h,J}t_h)&=A'_{j,J}+B'_{j,J}z_h+O(T^{C_3}(c'_h+X^{-2})),
 \end{aligned}
\end{equation}
with all coefficients bounded by $T^{C_3}$ for a fixed
$C_3$. In particular, retaining the full first moment
in \eqref{lc:pl:tu:selfinput} allows the error tolerance to be
far smaller than the width of the initial profile.

For $P_J=\sum_h w_h U_{h,J}$ and $J=F,F'$,
$\E_G P_J\ge I_{j,J}-T^{C_4}\delta$ when
\eqref{lc:pl:tu:selfinput} holds. Here we use $I_{j,J}\ge0$,
the lower mass bound after discarding rows, and
$X^{-2}\lesssim\delta$. For all the tests Gaussian
integration by parts gives
\[
       \E_G\nabla_{N_1} P_J
               =\sum_h w_h e_h\,\E_G(U_{h,J}g_h).
\]
Since $\|e_h-v_h\|\le T^C c'_h$, the two vector moments
and \eqref{lc:pl:tu:affine} give
\begin{equation}\label{lc:pl:tu:vector}
 \|\E_G\nabla_{N_1} P_J\|+
 \left\|\E_G\sum_h w_h U_{h,J} t_h e_h\right\|+
 \left\|\E_G\sum_h w_h U_{h,J} v_h\right\|\le T^{C_4}\delta .
\end{equation}

For the last vector with $J=F'$ we have the stronger
estimate
\begin{equation}\label{lc:pl:tu:precise}
 \left\|\E_G\sum_h w_h U_{h,F'}v_h+I_{j,F'}b(w^1)\right\|
                                                  \le T^{C_4}\eps .
\end{equation}
Indeed the mean vector without errors has this bound by
\eqref{lc:pl:tu:extra} and the estimate for discarded rows.
For $|\eta_h|\le c'_h+X^{-2}$ on the retained rows,
\[
 \left\|\sum_h w_h\eta_h v_h\right\|^2
 \le Z(w)\sum_h w_h\eta_h^2
 \le 2 Z(w)\sum_h w_h c'_h+4 Z(w)X^{-4}\lesssim\eps^2 ,
\]
using $c'_h\le1$ on these rows and $\eps\ge S^{-4}$.

\paragraph{Fluctuations.}
For $w_h>0$ one has $\Delta_h=a_j+O(1)$, since
$1-\lambda=2a_j/(X^2(1+\lambda))$.
On $|Y_h-j|\le1$ it follows that $|t_h|\le C_5$,
uniformly even at the upper end of the range of $j$.
As functions of $g_h$, the multipliers $R_h$, $U_{h,J}$
and $U_{h,J}t_h$ and their derivatives through order two
are bounded by $e^j T^{C_6}$ everywhere. This follows
from \eqref{lc:pl:tu:multiplier}, $b'_h\lesssim\sqrt T$,
$\dd t_h/\dd g_h=-\lambda$ and the support of $\varphi$.

For any $|\xi_h|\le1$, the squared norm
\[
 \left\|\sum_h w_h\xi_he_he_h^\top\right\|_{\HS}^2
       \le\sum_{h,l}w_hw_l(e_h\cdot e_l)^2\le16 Z(w)^2 .
\]
Consequently each vector inside an expectation in
\eqref{lc:pl:tu:vector} and \eqref{lc:pl:tu:precise} has Jacobian with Hilbert--Schmidt norm
bounded everywhere by $e^j T^{C_7}\eps$. Apply
Lemma~\ref{lc:pl:tu:rotate} to the vectors, and then to $P_J$
using the resulting bound on its gradient. For each test,
the $L^a$ norms of the centered vectors are at most
$C_8\sqrt a e^j T^{C_8}\eps$ for $a\ge2$.

By \eqref{lc:pl:tu:vector} those of $P_J-\E_G P_J$ are
at most $C_8 a e^j T^{C_8}\delta$.
Taking $a$ a sufficiently large multiple of $T$ and using
Markov's inequality at twice this bound gives errors at most
$e^j T^{C_9}\eps$ for the vectors and $e^j T^{C_9}\delta$
for the scalars with arbitrary precision.
The bound on $R_h$ and positive order give deterministically
\begin{equation}\label{lc:pl:tu:forward}
 \begin{aligned}
   Z(\widetilde w)&\le e^j T^{C_9}\eps,\qquad
   \sum_h\widetilde w_h(c'_h+\delta)\le e^j T^{C_9}\delta,\\
              \mathcal Z_a^\Phi(\widetilde w)&\le e^j T^{C_9}\delta_a
                                     \qquad\text{for every }a .
 \end{aligned}
\end{equation}

\paragraph{Reverse transfer.}
Condition now on $G'$ alone. For rows passing the price
cut, use the envelope
\[
    p_h(t)=\frac1k\psi_h(z)e^{j-z}\varphi(Y_h-j)b'_h/\phi(t),
          \qquad z=\lambda Y_h-\Delta_h+b'_h t.
\]
Use zero for omitted rows. These envelopes bound
$\widetilde w_h$ at $t=t_h$ regardless of the choice of
the original weights. The change of variable from $t$ to
$z$ gives
\[
      \bar p_h\le\frac{e^j}{k}\varphi(Y_h-j)
\]
by the integral bound on each $\psi_h$. Use
Proposition~\ref{lc:pl:rf:dual} with the two lower objectives
$J(Y_h)$ at $I_{j,J}$ for $J=F,F'$, the vector multipliers
$F'(Y_h),J_l(Y_h)$, and price $c'_h+\delta$.
The multipliers can be set to zero outside the band.

For the variant use a correction only at the multiplier
$F'(Y_h)$. Allow the vector $b(a)$ subject to
\begin{equation}\label{lc:pl:tu:adj}
 0\le a_h\le I_{j,F'}(2u^{.9}/k)\ind_{\{|Y_h|\le C_{11}T\}},
                    \qquad A(a)\le I_{j,F'}\delta .
\end{equation}
First ignore the extra anchor condition to be added below.
Take as input correction
\begin{equation}\label{lc:pl:tu:choice}
       a_h= I_{j,F'} w^1_h\ind_{\{|Y_h|\le C_{11}T\}} .
\end{equation}
The truncation costs at most $S^{-20}$ in mass with arbitrary
precision by the scalar normal tail and Markov's inequality,
for $C_{11}$ sufficiently large after the required precision.
Indeed $|z_h|\le .1$, $|\Delta_h|\le CT$ and $b'_h\le C\sqrt T$
on the support of $w^1$. Thus \eqref{lc:pl:tu:precise} and the
fluctuation bound give the required tolerance for this
vector constraint.

Equations \eqref{lc:pl:tu:vector}--\eqref{lc:pl:tu:forward} and the
scalar estimates supply the hypotheses with tolerances
$\delta,\eps,\delta_a$ all multiplied by $e^j T^{C_9}$,
increasing $C_9$ if necessary. For the ordinary case use
the zero correction. In the variant impose one further
condition at $j=0$ only. For some anchor $h_0$ with
$|Y_{h_0}|\le C_{11}T$ require a subweight $0\le a^\circ\le a$
such that
\begin{equation}\label{lc:pl:tu:anchor}
         v_{h_0}\cdot b(a^\circ)\ge I_{0,F'}\Theta/4 .
\end{equation}
Each fixed anchor keeps the allowed correction set compact
and convex. Empty correction sets are ignored.

\paragraph{Availability of the anchor.}
The set of indices with $v_h\cdot b(w^\circ)\ge\Theta/2$
has $w^\circ$-mass at least $\Theta/8$. Indeed the sum
of the scalar products weighted by $w^\circ$ is at least
$\Theta A(w^\circ)$, and each scalar product is at most
$4A(w^\circ)$. Up to loss of $S^{-20}$ these indices satisfy
$|Y_h|\le C_{11}T$. Every such index works in
\eqref{lc:pl:tu:anchor} with \eqref{lc:pl:tu:choice} and
$a_h^\circ=I_{0,F'}w_h^\circ\ind_{\{|Y_h|\le C_{11}T\}}$,
using the same tail bound. Here $I_{0,F'}$ is bounded below
by a positive constant depending on $F$.

Take the reverse exceptions before restricting to forward
success. We need only new samples $G'$ satisfying
\eqref{lc:pl:tu:count}, where at most $kS^{C_{11}+2}$ indices
have $|Y_h|\le C_{11}T$. Apply the conditional proposition
to each anchor with failure at most $O(S^{-M'})$.
With $M'$ sufficiently large after $C_{11}$, Markov's
inequality leaves at most $kS^{-10}$ failures with
arbitrary precision. They have total $w^\circ$-mass at
most $2u^{.9} S^{-10}=o(\Theta)$, leaving an anchor
for which the reverse transfer succeeds.

\paragraph{Returning to the same observation.}
Combine the two directions under the joint Gaussian law.
With arbitrary precision, when the inputs hold at $G$
and, in the variant, \eqref{lc:pl:tu:count} holds at $G'$,
there are weights $q_{j,h}$ at $G'$ with
\begin{equation}\label{lc:pl:tu:band}
 \begin{aligned}
       0\le q_{j,h}&\le\varphi(Y_h-j)/k,\\
       \sum_h q_{j,h}J(Y_h)&\ge e^{-j} I_{j,J}-T^{C_{10}}\delta
                                             \qquad(J=F,F'),\\
    Z(q_j)+\sum_h q_{j,h}(c'_h+\delta)&+
      \|b(q_jF'(Y))\|+\sum_l\|b(q_j J_l(Y))\|\le T^{C_{10}}\delta,\\
               \mathcal Z_a^\Phi(q_j)&\le T^{C_{10}}\delta_a
                                     \qquad\text{for every }a .
 \end{aligned}
\end{equation}
Here the output weights of the proposition were divided
by $e^j$. This division is important for the separate
matrix tolerances as well as for the ordinary moment error.
In the variant there are also $a=a_j^*$ as in
\eqref{lc:pl:tu:adj}, with \eqref{lc:pl:tu:anchor} in band zero,
such that
\[
              \|e^j b(q_j F'(Y))+b(a)\|\le e^j T^{C_{10}}\eps .
\]
Indeed the output bounds in \eqref{lc:pl:tu:band} follow on
using $A(a)\le I_{j,F'}\delta\le C\delta$ and increasing
$C_{10}$ if necessary.

Let $\cA_j$ be the event on one Gaussian vector that
the inputs hold but the above band conclusion fails
there (including the correction and anchor where required),
with all $Y_h$ evaluated at that vector. Because
$\lambda\ge0$, $G,G'$ can be realized as a common
standard Gaussian component with coefficient $\sqrt\lambda$
plus independent Gaussian remainders. Conditional
independence and Jensen's inequality give
\[
           \Prob(\cA_j)^2\le\Prob\{G,G'\in\cA_j\}.
\]
The last probability is bounded by the exceptional
probability for the joint implication. Taking the precision
sufficiently large and summing over $j$ proves the band
conclusions at $G$ itself whenever the profile exists,
up to the required exception.

Sum the weights and set them to zero for $y_h(G)<y_0$.
All the tests vanish there. The partition of unity gives
the stated cap, and the upper support is at most $C_0 T$.
For $F,F'$ the only loss of integral, apart from the errors
in \eqref{lc:pl:tu:band}, is a tail of size $O(T e^{-C_0T})$,
since $F$ grows at most linearly and the uppermost retained
center is within two of $C_0T$. This is $O(\delta)$.
Use the triangle inequality for the moment bounds and
the added price $\delta$ for the total mass.
In the variant sum the auxiliary weights with factors
$e^{-j}$, taking $a^\circ$ from band zero alone. Use
$\sum_j e^{-j} I_{j,F'}\le I(F)$ and \eqref{lc:pl:tu:anchor}
with $\|v_{h_0}\|\le2$. This proves all claims after
increasing $C'$.
\end{proof}

\subsection{The spectrum at a near crossing}

We return to
Theorem~\ref{lc:pl:th:pair}. All ordinary estimates can be used
at once over prescribed positions and profiles. Let
$\lambda_j$ denote the eigenvalues of $M(q)$. We shall
exploit \eqref{lc:pl:eq:bad} to capture nearly the whole squared
matrix norm in a subspace. The subspace may depend on the
selected weights.

\begin{lem}\label{lc:pl:le:spectrum}
With arbitrary precision, at every choice in the second
condition of Theorem~\ref{lc:pl:th:pair}, irrespective of coverage,
one has
\begin{equation}\label{lc:pl:eq:spectrum}
     \sum_j\lambda_j\min(1,u^{500\gamma}\lambda_j/Z)
                                      \le u^{7\gamma}Z.
\end{equation}
In particular the top eigenvalue is at least $u^{-9\gamma}Z$.
\end{lem}

\begin{proof}
Set $a=1+C_*/S^2$ and take $p=q/A$, a probability law
whose atoms are at most $4u^{.9}/K$. Apply Lemma~\ref{bg:tuples}
to the vectors $v_h/a$ with these caps, $\delta=S^{-30}$ and
$s=X+C_1 T/X$. By the list length bound its parameter $r$
is at most $C S^{C_*+2-C_1}$. Choosing $C_1$ large after the
desired precision thus suffices for all positions.
Under $p$ the mean and second moment matrix are
$\bar v=b(q)/(Aa)$ and $N=M(q)/(Aa^2)$.
On the support, $|z_h|\le .1$ and $1-m_h\le C c'_h$ by
\eqref{lc:pl:eq:rows}. Therefore $|v_h\cdot W|\le 5X$ and
$\bar v\cdot W/s\ge1-C(A_m/A+T/S^2)$. For $2\le n\le S^4$
equation \eqref{bg:tuple} gives
\[
     \tr N-2\tr((2I+(n-1)N)^{-1}N)
          \le C\left(\frac{A_m}A+\frac{T}{S^2}\right)+n\|\bar v\|^2 .
\]

Choose $n=1+\lceil u^{500\gamma} A/Z\rceil$, which is
at most $S^4$ since $Z\ge\kappa u^{-5\gamma}$ and
$A\le u^{.001}$. Also $Z\le a^2 A$. Multiply the
last display by $Aa^2$. The left side is
\[
       \sum_j\lambda_j
          \frac{(n-1)\lambda_j}{2Aa^2+(n-1)\lambda_j},
\]
at least a fixed multiple of the sum in \eqref{lc:pl:eq:spectrum}.
The right side is at most
\[
       C\left(T A_m+\frac{u^{500\gamma}\|b(q)\|^2}{Z}\right),
\]
by $A_m\ge\kappa A$. Now \eqref{lc:pl:eq:bad} gives
\eqref{lc:pl:eq:spectrum}. Below $u^{-500\gamma}Z$ the sum
of squares of the eigenvalues is at most $u^{-493\gamma}Z^2$.
Above or at this threshold the sum of eigenvalues is at most
$u^{7\gamma}Z$. The top eigenvalue assertion follows since
the full sum of squares equals $Z^2$.
\end{proof}

\subsection{Recovering a hinge and a balancing vector}\label{lc:pl:sec:hinge}

We will need lower bounds on a broad count at the same
sample where a narrow count is large. We fix one smooth
convex function $F$ for this purpose. Let $F''$ be a
smooth probability density supported on $[-1,1]$ and
positive on $(-1,1)$, with $F$ zero through $-1$. Then
$0\le F'\le1$, and $F,F',F''$ are bounded below by positive
constants on $[-.3,.3]$. Write
\[
     I_F=\int_{\RR}e^{-y}F(y)\dd y
         =\int_{\RR}e^{-y}F'(y)\dd y
         =\int_{\RR}e^{-y}F''(y)\dd y .
\]
The hinge test \eqref{lc:pl:eq:hinge} implies
\begin{equation}\label{lc:pl:eq:hingeF}
           K^{-1}\sum_h F(z_h(g))\le I_F(1+S^{-100}),
\end{equation}
by integrating against $F''$.

\begin{lem}\label{lc:pl:le:balance}
At one position fix a profile $\psi_0$ as in
Theorem~\ref{lc:pl:th:pair} and parameters
\[
 S^{-4}\le\eps\le\Delta\le .1,\qquad
                  \Theta\in\{0\}\cup[S^{-4},1],\quad \Delta\ge S^{-2}.
\]
Suppose $\mathcal U_i(W)$ holds and
$0\le q=q_0+q_1\le\psi_0(z)/K$ with both parts nonnegative
and satisfying
\begin{align}
  |A(q_0)-1|+A(q_1)+A_m(q_0)
      +\|b(q_0)\|+\|b(zq_0)\|&\le\Delta, \label{lc:pl:eq:large}\\
  Z(q_0)+\sqrt{Z(q_0)A_m(q_0)}
                   +\|b(q_0)+b(q_1)\|&\le\eps .    \label{lc:pl:eq:small}
\end{align}
If $\Theta=0$, require $q_1=0$ and $\eps=\Delta$. Otherwise require
some $0\le q^\circ\le q_1$ with
\begin{equation}\label{lc:pl:eq:distinguished}
                    \|b(q^\circ)\|^2\ge\Theta A(q^\circ)>0.
\end{equation}
With arbitrary precision, under these conditions there
exist weights $p,a,a^\circ$ such that
\begin{align}
  0\le p_h&\le K^{-1}\ind_{\{-1\le z_h\le 200T\}},\qquad
      \sum_h p_h F(z_h)\ge I_F-T^C\Delta , \label{lc:pl:eq:balcount}\\
  0\le a_h^\circ&\le a_h\le
           (2 I_F u^{.9}/K)\ind_{\{|z_h|\le C T\}},\qquad
                         A(a)\le I_F\Delta, \label{lc:pl:eq:balcap}
\\
   \|b(a^\circ)\|&\ge c_2\Theta,\qquad
         \|b(p F'(z))+b(a)\|\le T^C\eps .             \label{lc:pl:eq:balvec}
\end{align}
Here $c_2>0$ is fixed, and $a=0$ if $\Theta=0$.
\end{lem}

\begin{proof}
Apply Proposition~\ref{lc:pl:rf:self} with $w=q_0$,
$y_h=z_h$, $y_0=-1$, $C_0=200$, $k=K$,
$\psi_h=\psi_0$, $\delta=\Delta$ and take $p=w^*$.
The price assumptions hold by \eqref{lc:pl:eq:rows}. If
$\Theta>0$ use $w^1=q_1$, $w^\circ=q^\circ$ in the variant,
where \eqref{lc:pl:tu:count} follows from \eqref{lc:pl:eq:hinge}
at height $-j-1$. This gives the stated bounds.
\end{proof}

\subsection{Constructing the two supports}\label{lc:pl:sec:planes}

We now use the two preceding lemmas. To exhibit the upper bounds on the
supports, note that whenever $\mathcal U_i(g)$ holds, for
$0\le a_h\le C u^{.9}/K$ we have
\begin{equation}\label{lc:pl:eq:zero}
        \sum_h a_h z_h(g)\le 200T A(a)+S^{-190}.
\end{equation}
Indeed use \eqref{lc:pl:eq:hinge} at $l=200T$. Also, for weights
$0\le p_h\le 1/K$ and any tangent lines $L_h$ to $F$,
\begin{equation}\label{lc:pl:eq:tangent}
         \sum_h p_h L_h(z_h(g))-I_F\le I_F S^{-100}
\end{equation}
by \eqref{lc:pl:eq:hingeF}. The lines can depend on $h$, and
each may be negative on part of the real line.

\begin{lem}\label{lc:pl:le:planes}
Set
\[
                    a_0=u^6/S,\qquad \delta=u^{-30\gamma}.
\]
With arbitrary precision the following holds at every
position where $\mathcal U_i(W)$ holds and weights as in
the second condition of Theorem~\ref{lc:pl:th:pair} exist.
There are two affine functions $f_1,f_2$ on the underlying
Euclidean space such that
\begin{align}
  1/2\le\|\nabla f_k\|&\le2\quad(k=1,2),\qquad
                  \|\nabla f_1+\nabla f_2\|\le\delta,\label{lc:pl:eq:slopes}\\
              f_k(W)&\ge-a_0,\qquad
     f_k(g)\le a_0\quad\text{whenever }\mathcal U_i(g)
                            \quad(k=1,2).           \label{lc:pl:eq:height}
\end{align}
\end{lem}

\begin{proof}
Use Lemma~\ref{lc:pl:le:spectrum}. Write $d$ for a unit
eigenvector of the largest eigenvalue of $M(q)$.
At first suppose $Z>u^{-4}$. Up to the sign of $d$,
putting $q^\diamond_h=q_h\ind_{\{d\cdot v_h\ge0\}}$
we have
\[
          \beta=\|b(q^\diamond)\|\ge u^{-9\gamma} Z/4 .
\]
In fact the weighted sum of $|d\cdot v_h|$ is at least
half the top eigenvalue, since $\|v_h\|\le 2$.
Use the functions
\[
          \frac{1}{X\beta}\sum_h a_h z_h(g)
                  \qquad (a=q^\diamond,\ q-q^\diamond).
\]
The first slope has norm one, and the sum of the two
slopes has norm at most $4u^{-291\gamma}$ by \eqref{lc:pl:eq:bad}.
Use $|z_h|\le .1$ on the support of $q$ and
\eqref{lc:pl:eq:zero} for the upper bounds. Since
$A\le u^{.001}$ and $\beta\ge u^{-4-9\gamma}/4$,
both errors in \eqref{lc:pl:eq:height} are at most $u^5/S$.

\paragraph{Splitting by projected length.}
For the rest of the proof we have
$S^{-3}\le \kappa u^{-5\gamma}\le Z\le u^{-4}$.
Use deterministic dyadic lower bounds $Z_0$ so that
$Z_0\le Z\le 2Z_0$. All applications of
Lemma~\ref{lc:pl:le:balance} below are made simultaneously for
the resulting $O(T)$ prescribed sets of parameters.
Since $Z_0\ge\kappa u^{-5\gamma}/2$, both choices of
$\Delta$ below exceed $S^{-2}$ for large parameters.
Write $P$ for orthogonal projection onto the span of the
eigenvectors of $M(q)$ with eigenvalues at least
$u^{-500\gamma} Z$, and $P^\perp=I-P$. By
\eqref{lc:pl:eq:spectrum},
\begin{equation}\label{lc:pl:eq:project}
 \begin{gathered}
       \operatorname{rank}P\le u^{507\gamma},\qquad
             \tr(P M(q))\le u^{7\gamma} Z,\\
        \|P^\perp M(q)P^\perp\|_{\HS}^2
                       \le u^{-493\gamma} Z^2 .
 \end{gathered}
\end{equation}
In particular $Pd=d$. Split $q=q_s+q_r$ by taking $q_s$
on the indices with $\|P v_h\|>u^{-.96}$ and $q_r$ on
the remaining indices. The trace bound gives
\begin{equation}\label{lc:pl:eq:sweight}
               A(q_s)\le u^{1.92+7\gamma} Z\le u^{1.93}Z .
\end{equation}

\paragraph{Using small projections.}
First suppose $\tr(P M(q_r))\ge u^{-300\gamma} Z$.
Taking an orthonormal basis of the range of $P$ gives
some unit vector $d_1$ in that range with
\[
       \sum_h q_{rh}\ell_h^2\ge u^{-807\gamma} Z,
                            \qquad \ell_h=d_1\cdot v_h .
\]
Put $\mathcal J=\{h:|z_h|\le .1,\ |\ell_h|\le u^{-.96}\}$,
which contains the support of $q_r$. By the cap on $q$,
\begin{equation}\label{lc:pl:eq:uncap}
         K^{-1}\sum_{h\in\mathcal J}\ell_h^2
          \ge \tfrac12 u^{-.9-807\gamma} Z
          \ge u^{-.9005} Z .
\end{equation}
Use Lemma~\ref{lc:pl:le:balance} with
\[
      q_0=q,\qquad q_1=0,\qquad \Theta=0,\qquad
                             \eps=\Delta=u^{.001}Z_0 .
\]
Indeed \eqref{lc:pl:eq:large} holds by \eqref{lc:pl:eq:bad}, and
$\sqrt{Z A_m}\le u^{2.5\gamma} Z$ gives \eqref{lc:pl:eq:small}.
We obtain $p$ with
\[
             I_F-\sum_h p_h F(z_h)\le u^{.003}Z,
                      \qquad \|b(p F'(z))\|\le u^{.003}Z.
\]
The omitted mass $\sum_{h:|z_h|\le .1}(1/K-p_h)$
is at most $u^{.004}Z$, by \eqref{lc:pl:eq:hingeF} and the
positive lower bound on $F$ in that interval. Hence
\begin{equation}\label{lc:pl:eq:tangentmass}
      m_*=\sum_{h\in\mathcal J} p_h\ell_h^2\ge u^{-.901} Z ,
       \qquad H_*=\frac{u^{.039} Z}{m_*}\le u^{.94}.
\end{equation}
The loss in passing from \eqref{lc:pl:eq:uncap} to the first
sum is at most $u^{-1.92+.004}Z$.

On $\mathcal J$ take tangent lines $L_h^\pm$ to $F$ with slopes
$F'(z_h)\pm H_*\ell_h$. These slopes exist because
$H_*|\ell_h|\le u^{-.02}$, and $F''$ is bounded below
by a positive constant on $[-.3,.3]$. The points of
tangency are within $C H_*|\ell_h|$ of $z_h$, giving
\[
          0\le F(z_h)-L_h^\pm(z_h)\le C H_*^2\ell_h^2.
\]
Off $\mathcal J$ use the tangent at $z_h$ for both signs. Let
\[
        b_*=H_*\sum_{h\in\mathcal J}p_h\ell_h v_h,\qquad
          \beta=\|b_*\|\ge b_*\cdot d_1=H_*m_*=u^{.039} Z .
\]
Take the two functions
\[
           \frac{\sum_h p_h L_h^\pm(z_h(g))-I_F}{X\beta}.
\]
Their slopes are $(b(p F'(z))\pm b_*)/\beta$. Their sum
has slope norm at most $2u^{-.036}$, and both individual
slope norms tend to one. By \eqref{lc:pl:eq:tangent} the
upper bounds in \eqref{lc:pl:eq:height} hold, and the lower
bounds follow from
\[
       \frac{u^{.003}Z+C H_*^2m_*}{X\beta}
                           \lesssim \frac{u^{-.036}+H_*}{S}
                           \le u^{.95}/S .
\]

\paragraph{Using large projections.}
It remains that $\tr(P M(q_r))<u^{-300\gamma} Z$.
We claim
\begin{equation}\label{lc:pl:eq:regHS}
                        Z(q_r)\le u^{-210\gamma} Z .
\end{equation}
For the diagonal blocks use the trace just given and
\eqref{lc:pl:eq:project} by positive order. For the other block,
\[
 \|P M(q_r)P^\perp\|_{\HS}^2
 \le \|P^\perp M(q_r)P^\perp\|_{\operatorname{op}}\tr(P M(q_r))
 \le u^{-500\gamma} Z\,\tr(P M(q_r)).
\]
The first inequality follows by factoring $M(q_r)$ as
$L L^\top$ and using the Hilbert--Schmidt norm of $P L$
and operator norm of $P^\perp L$. Summing the squared
bounds proves \eqref{lc:pl:eq:regHS}.

The part $q_s$ contributes at least
$\frac12u^{-9\gamma}Z$ to the quadratic form of $M(q)$
at $d$. Its indices with $|d\cdot v_h|<u^{-1.1}$
contribute at most $u^{-2.2+1.93}Z$ by \eqref{lc:pl:eq:sweight}.
Split the rest by signs and dyadic intervals in
$|d\cdot v_h|$. The restriction $q^\circ$ to one such
class satisfies
\begin{equation}\label{lc:pl:eq:pick}
           \frac{\|b(q^\circ)\|^2}{A(q^\circ)}
                                      \ge u^{-11\gamma} Z .
\end{equation}
Indeed there are $O(\log u)$ classes and on each the
ratio is at least a quarter of its quadratic contribution,
by taking the component along $d$.

Now use Lemma~\ref{lc:pl:le:balance} with
\[
       q_0=q_r,\qquad q_1=q_s,\qquad
       \Delta=u^2 Z_0,\qquad
       \eps=u^{-100\gamma} Z_0,\qquad
       \Theta=u^{-13\gamma} Z_0 .
\]
The restrictions on the three parameters follow from
$S^{-3}/2\le Z_0\le u^{-4}$. For \eqref{lc:pl:eq:large} use
\eqref{lc:pl:eq:bad} and \eqref{lc:pl:eq:sweight}, noting that removing
$q_s$ changes the two vector sums in \eqref{lc:pl:eq:large}
by at most $2 A(q_s)$ each. For \eqref{lc:pl:eq:small} use
\eqref{lc:pl:eq:regHS} and
\[
      \sqrt{Z(q_r) A_m(q_r)}
             \le u^{(-210+5)\gamma/2} Z
             = u^{-102.5\gamma} Z,
\]
together with $\|b(q)\|\le u^{-300\gamma}Z$.
Condition \eqref{lc:pl:eq:distinguished} follows from
\eqref{lc:pl:eq:pick}. The resulting weights obey
\begin{align*}
      I_F-\sum_h p_h F(z_h)&\le u^{2.1}Z,\qquad
                    A(a)\le I_F u^2 Z,\\
       \|b(pF'(z))+b(a)\|&\le u^{-90\gamma}Z,\qquad
               \beta=\|b(a^\circ)\|\ge u^{-15\gamma} Z .
\end{align*}
Use the tangent $L_h$ of $F$ at $z_h$ and take
\[
 f_1(g)=\frac{\sum_h a_h^\circ z_h(g)}{X\beta},\qquad
 f_2(g)=\frac{\sum_h (a_h-a_h^\circ) z_h(g)
                         +\sum_h p_h L_h(z_h(g))-I_F}{X\beta}.
\]
The first slope has norm one and their sum has slope
norm at most $u^{-75\gamma}$. Both functions satisfy
\eqref{lc:pl:eq:height}. For the upper bounds apply
\eqref{lc:pl:eq:zero} and \eqref{lc:pl:eq:tangent}. For the lower
bounds use the cap $|z_h|\le CT$ on the support of $a$
and the lower bound on the broad count. The errors in
both bounds are at most
\[
            \frac{C T u^2 Z+u^{2.1} Z+C S^{-100}}{X\beta}
                         \le u^3/S .
\]
This completes the construction in every case.
\end{proof}

\subsection{One family of translations for all positions}\label{lc:pl:sec:translate}

\begin{lem}\label{lc:pl:le:move}
Use the hypotheses \eqref{lc:pl:eq:local}--\eqref{lc:pl:eq:weak}.
Let $\mathcal V$ be a finite ordered list of unit vectors with
\begin{equation}\label{lc:pl:eq:tails}
       \max_{e\in\mathcal V}|e\cdot W|\le M
\end{equation}
outside probability $e^{-3S}$, where $M\ge S^{.7}$.
Take $a_0>0$ and $r\ge20a_0$ with $rM=o(1)$.
For $i,e$ let $f_{i,e}$ be the maximum over a compact
family of affine functions, or $-\infty$ for the empty
family. Each slope $l$ in that family must satisfy
\begin{equation}\label{lc:pl:eq:scalar}
                  l\cdot e\ge .3,\qquad
                  l\cdot e\ge l\cdot e'\quad(e'\in\mathcal V).
\end{equation}
Put $f_i=\max_e f_{i,e}$. Consider $W$ satisfying
the bound on the supremum and passage count with a nomination
such that
\begin{equation}\label{lc:pl:eq:aff}
 \max_{i\text{ covered at } .55}f_i(W)\le a_0,\qquad
 \max_{i\text{ covered at } .70} f_i(W)\ge-a_0 .
\end{equation}
The probability of this event is at most
\[
               C (N_0+1)(a_0/r)p_J/B+e^{-2S}.
\]
\end{lem}

\begin{proof}
We may assume \eqref{lc:pl:eq:tails}. At observations satisfying
this and the cap $\sup_\sigma B_\sigma(W)\le C_*B$,
outside an additional set of probability at most $e^{-3S}$,
\begin{equation}\label{lc:pl:eq:stable}
       |B_\sigma(W+t e)-B_\sigma(W)|\le .005B
       \quad(\sigma\in\mathcal I,\ e\in\mathcal V,\ 0\le t\le r).
\end{equation}
To see this separate the
deterministic sublist
\[
       J_1=\{U\in J:\max_{e\in\mathcal V}|U\cdot e|>4M/S\}.
\]
At fixed $\sigma$ the expectation of its contribution to
$B_\sigma(W)$ times the indicator of \eqref{lc:pl:eq:tails}
is at most $e^{-c_3 S^{1.4}}$ for some fixed $c_3>0$.
Indeed for each such $U$, condition on $U\cdot W=x$.
The part $x<S/2$ is covered by \eqref{lc:pl:eq:tilt}. Otherwise
a direction certifying membership in $J_1$ has conditional
scalar mean of absolute value at least $2M$ and
conditional variance at most one. Use the Gaussian tail,
the first bound in \eqref{lc:pl:eq:tilt} and $\sum_U\pi_U\le1$.
By Markov's inequality on a mesh of spacing at most
$S^{-4}$ with $O(S^4)$ points, and \eqref{lc:pl:eq:mesh}, this
sublist contributes at most $e^{-4S}$ simultaneously in
$\sigma$ on \eqref{lc:pl:eq:tails} outside an exceptional set
of probability at most $e^{-3S}$.

In any of the translations each term changes by a factor
at most $\exp(C_*Sr)$ by \eqref{lc:pl:eq:tilt}. For the terms
outside $J_1$ the log change is at most
$4 C_*rM=o(1)$ in absolute value. Since $Sr=o(S)$ and
$B\ge1$, the cap proves \eqref{lc:pl:eq:stable}.

\paragraph{Multiplicity.}
For each source $w$ under consideration choose the first
position $i$ in the entire list with $f_i(w)\ge-a_0$.
By \eqref{lc:pl:eq:aff} and the prefix property it is covered
at $.70$. Take the first $e$ with $f_{i,e}(w)=f_i(w)$.
For each positive multiple $t$ of $20a_0$ up to $r$,
translate to
\[
                                w'=w+t e .
\]
The Gaussian density ratio between image and source
is bounded below by an absolute positive constant by
\eqref{lc:pl:eq:tails}, since $rM=o(1)$.
All images lie in $\{\sup_\sigma B_\sigma\ge .85B\}$ by
\eqref{lc:pl:eq:stable} at the nomination.

Fix an image $w'$, choose a valid nomination for each
source, and group them by connected components of
$\{\sigma:B_\sigma(w')\ge.8B\}$. At most $N_0+1$ components
are represented. Indeed the nominated points have values
at least $.935B$ there, with some value below $.8B$
between any two in different components. Comparing back
to any one source by \eqref{lc:pl:eq:stable}, one obtains at
least one passage per represented component after the first.
For two sources in the same component the winning position
of either is covered at $.55$ at the other. If the position
lies to the right of the other nomination, the interval
between them is contained in the union of the interval
joining the nominations and the interval from its own
nomination to the rightward winner, if any. The first
interval has height at least $.8B$ at the image, and the
second at least $.70B$ at the winning source. Apply
\eqref{lc:pl:eq:stable} to compare to the other source.

Suppose first that $w+t e=\widehat w+\widehat t\,\widehat e$
in the same component with $t>\widehat t$. By
\eqref{lc:pl:eq:scalar} a maximizing first function at $w$
increases, on passing to $\widehat w$, by at least
\[
                   .3(t-\widehat t)\ge6a_0 .
\]
This violates its upper bound there. At equal times the
same comparison gives a nonnegative increase in each
direction for the respective maximizing functions. Thus the
winning index at $\widehat w$ is no later than the one at
$w$, and conversely. At this same index the two maximum
values must be equal and both directions must maximize
at both sources. By choosing the first maximizing direction
we get $e=\widehat e$, hence $w=\widehat w$. The total
multiplicity over all times is therefore at most $N_0+1$.

There are $\gtrsim r/a_0$ times. For each, split the source
set by its finitely many chosen directions. These choices
are measurable by compactness and the deterministic order.
Existence of a nomination is measurable as well. For fixed
finite lists of qualifying positions one can use continuity
in the nomination, replacing any strict inequalities by
closed inequalities with countably many choices of positive
margin and testing feasibility on the compact interval.
No selection of a nomination is used to define the maps.
Sum the Gaussian image measures and apply \eqref{lc:pl:eq:weak}
and the multiplicity bound.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{lc:pl:th:pair}]
Restrict $W$ to a closed ball of sufficiently large radius
centered at zero, at cost at most $e^{-13D}$. The radius
can depend on the dimension. For each $i$ take the entire
deterministic family of pairs satisfying \eqref{lc:pl:eq:slopes},
the upper bounds of \eqref{lc:pl:eq:height} for $\mathcal U_i$,
and the lower bounds at some point in this ball. Such a
family is compact in the coefficients. In fact the slopes
are bounded, the ball bounds both intercepts from below,
and any one point of $\mathcal C$ bounds them from above.
Closedness of the lower conditions follows by compactness
of the ball. Take the union over all positions, remembering
the position of each pair. If the family is empty the
assertion follows from Lemma~\ref{lc:pl:le:planes}, so suppose
otherwise.

Let $F_1,F_2$ be the two separate maxima over this union.
Both are $2$-Lipschitz and bounded above by $a_0$ on
$\mathcal C$, a set of probability at least $e^{-C_*D}$.
Lemma~\ref{bg:concentration} gives
$\E F_k\le a_0+C\sqrt D$ for $k=1,2$.
By Lemma~\ref{sg:cover}
there is a deterministic set of first slopes $\mathcal S$
such that
\[
 \log|\mathcal S|\lesssim 1+
       \frac{((\E F_1+\E F_2+2a_0)_++\delta\sqrt{12D})^2}{(.01)^2}
       \lesssim D
\]
and outside a set of probability at most $e^{-12D}$,
simultaneously for all pairs,
\[
                 f_1(W)+f_2(W)\ge-2a_0
                    \quad\Longrightarrow\quad
                    \dist(\nabla f_1,\mathcal S)\le .01 .
\]
Indeed the cover radius $.01$ exceeds the required absolute
multiple of $\delta$ for all sufficiently large parameters.

Keep the pairs within that distance and normalize the
centers to unit vectors, forming a finite ordered list
$\mathcal V$. Every retained first slope has scalar product at
least $.3$ with some $e\in\mathcal V$, since
$\|\nabla f_1\|\ge1/2$ and all retained slopes are
within $.01$ of their centers. For each $i,e$ take the
maximum $f_{i,e}$ of the retained first functions at $i$
for which $e$ maximizes the scalar product with their
slope over $\mathcal V$. Allow ties, so these families are compact.
Use $-\infty$ for an empty family and write
$f_i=\max_{e\in\mathcal V} f_{i,e}$. 
All slopes satisfy \eqref{lc:pl:eq:scalar} and \eqref{lc:pl:eq:aff}
holds on the event in the theorem apart from the stated
exceptions and the errors of Lemma~\ref{lc:pl:le:planes}.
Take $M=S^{.7}$ in \eqref{lc:pl:eq:tails}, which holds outside
probability $e^{-3S}$ by the scalar Gaussian tail and
$\log|\mathcal V|=O(D)$. Applying Lemma~\ref{lc:pl:le:move} with
$r=u^8/S$ gives the first term of
\eqref{lc:pl:eq:cost}. The errors $e^{-13D}+e^{-12D}+e^{-2S}$
fit within $e^{-10D}$ for large $D$. The arbitrary
precision terms can cover polynomially many positions and
profiles. The family of pairs and its cover were taken only
once. This proves Theorem~\ref{lc:pl:th:pair}.
\end{proof}

\section{Concentration near subspaces and records of directions}\label{lc:tu:tu:design}

We use large even moments of inner products to remove
rows close to subspaces. The remaining list will be suitable
for narrow count comparisons. We will also need two kinds
of directions for the change of variables. For the removed
rows we record spans in families of convex partitions.
For the full active list we construct vectors increasing
the scores with many nearly parallel neighbors.

\subsection{The selection and recording statements}

Use the grids of Section~\ref{lc:pl:sec:results}, also
called positions, with the rows, prices and moments of
\eqref{lc:pl:eq:rows}--\eqref{lc:pl:eq:wt}.
In particular $T=\log S\asymp D$, $u=\exp(\sqrt D)$,
$u=S^{o(1)}$, $T=u^{o(1)}$. Fix the following exponents.
\begin{equation}\label{lc:tu:tu:powers}
 \begin{gathered}
 \rho=10^{-35},\qquad d=\rho/10^4,\qquad \ell=\rho/10^6,
 \qquad\eta=\ell/100,\qquad g_0=\eta/100,\qquad \gamma=10^{-72},\\
 a_0=10^{-18},\qquad p_*=10^{-4},\qquad
 \alpha=10^{-7},\qquad n=10^7,\\
 \tau=u^{-.9},\qquad \mu=u^{-p_*},\qquad c_{\rm ang}=u^{-\alpha},
 \qquad \xi=u^{-d/4},\qquad \beta=\xi^{1/3},\qquad
 r=\lceil u^{10^6\rho}\rceil .
 \end{gathered}
\end{equation}
For independent standard Gaussian vectors $W,N$ set
\begin{equation}\label{lc:tu:tu:narrow}
 \sigma_0=u^{-\gamma},\qquad
 r_B=\sqrt{1-\sigma_0^2/S^2},\qquad
 B=r_BW+(\sigma_0/S)N .
\end{equation}
All positions use this same pair $W,B$. Write
$s_h=\|v_h\|$, $e_h=v_h/s_h$. The prices satisfy
\begin{equation}\label{lc:tu:tu:prices}
            S^{-2}/C_*\le c_h'\le C_*,
         \qquad |1-m_h|\le T^{C_*}c_h' .
\end{equation}
All tests are specified in advance except as indicated.
We can repeat them for any prescribed polynomial number
of parameter choices with arbitrary precision, including
the choices of tolerance.

\subsubsection{A tensor moment and marks}

Use the additional norm
\begin{equation}\label{lc:tu:tu:moments}
 \begin{gathered}
 t_h^{(n)}=e_h^{\otimes n},\qquad
 \mathcal Z_n(a)=\left\|\sum_h a_h t_h^{(n)}(t_h^{(n)})^\top\right\|_{\HS},\qquad
 \mathcal Z_n(a)^2=\sum_{h,l}a_ha_l(e_h\cdot e_l)^{2n}.
 \end{gathered}
\end{equation}

Use a tolerance $S^{-2}/C_*\le k_b\le1$.
Define the active set $I_B$ and raw weights $p$ by
\begin{equation}\label{lc:tu:tu:active}
 {I_B}=\{h:|z_h(B)|\le1/2,\ m_h>u^{-100\gamma}\},
 \qquad p_h=K^{-1}\ind_{\{|z_h(B)|\le1\}} .
\end{equation}
One may restrict $I_B$ further by any deterministic set of
indices. The definition of $p$ does not change. Set
\begin{equation}\label{lc:tu:tu:marks}
 P_b=\mu k_b\tau u^{-a_0}/4,\qquad
 d_h=\mu\min\left\{1,\
       P_b^{-1}\sum_{l:\,|e_h\cdot e_l|\ge c_{\rm ang}}p_l(e_h\cdot e_l)^{2n}
                \right\}\quad(h\in{I_B}).
\end{equation}
Use $d_h=0$ off $I_B$. The marks include the contribution
of the row itself. No smoothing of the active set or of
the marks is needed.

Call the grid \emph{eligible} at this tolerance if
\begin{equation}\label{lc:tu:tu:eligible}
 \begin{gathered}
       \#\{h:|z_h(B)|\le2\}\le C_* K,\\
       p=p^0+p^1,\qquad p^0,p^1\ge0,\qquad
       A(p^1)\le k_b u^{.001},\qquad \mathcal Z_n(p^0)\le k_b u^{-.448}
         \quad\text{for some }p^0,p^1 .
 \end{gathered}
\end{equation}
This is a test using $B$ alone. At $k_b=1$ the count
suffices, by taking $p^1=p$. The accuracy in the second
line is intended for the selection problem. One can keep
sharper moment estimates separately on the original weights.

\subsubsection{A sufficient condition and the conclusions}

For a previous tolerance $k_b\le k_o\le\min(1,k_bu^{g_0})$
write $d_h^o$ for the marks \eqref{lc:tu:tu:marks} at $k_o$.
Use prescribed measurable functions $\psi_h\ge0$ with
\begin{equation}\label{lc:tu:tu:envelope}
 \operatorname{supp}\psi_h\subset[-2,2],\qquad
 \psi_h\le C_*u^\gamma,\qquad \int_{\RR}e^{-y}\psi_h(y)\dd y\le1 .
\end{equation}
The first hypothesis is an upper count at $W$
\begin{equation}\label{lc:tu:tu:upper}
 \frac1K\#\{h:z_h(W)\ge y\}\le e^{-y}+T^{C_*}k_o
                               \qquad(-4\le y\le-.5).
\end{equation}
The second is existence of weights supported on $I_B$ with
\begin{equation}\label{lc:tu:tu:prior}
 \begin{gathered}
  0\le w_h\le\psi_h(z_h(B))/K,\\
  |A(w)-1|+Z(w)+\|b(w)\|+\|b(z(B)w)\|
               +\sum_h w_h(c'_h+d_h^o)\le C_* k_o u^\eta .
 \end{gathered}
\end{equation}
There is no measurability restriction on how witnesses for
this existence statement are found.

\begin{thm}\label{lc:tu:tu:main}
In the setting above the following hold.
\begin{enumerate}
 \item Outside an exception of arbitrary polynomial precision,
 the count in \eqref{lc:tu:tu:eligible} together with
 \eqref{lc:tu:tu:upper} and \eqref{lc:tu:tu:prior} implies eligibility.
 \item At each eligible grid one can record a span $D_i$
 of fewer than $u^{.91}$ active directions and delete active
 rows within distance $\beta$ of $D_i$. Both $e_h$ and $v_h$
 of each deleted row are within this distance. For the set
 $\cR_i$ of remaining active rows,
 \begin{align}
  \sup_{\dim H\le r}\frac1K
   \#\{h\in\cR_i:\dist(e_h,H)\le4\xi\}
     &\le k_b\tau u^{-3p_*},                              \label{lc:tu:tu:tube}\\
  \sup_v\frac1K\#\{h\in\cR_i:\|e_h-v\|\le2\xi,\ d_h\le x\}
     &\le k_b\tau u^{-a_0}x
                   \qquad(0\le x\le1).                  \label{lc:tu:tu:ordered}
 \end{align}
 Here $H$ ranges over linear subspaces. The same estimates
 hold with $v_h$ in place of $e_h$.
 \item For each eligible grid $i$ one can choose a vector $W_i$
 with $\|W_i\|\le u^{.454}$. Outside an exception of arbitrary
 polynomial precision the following holds for every such $i$
 and every grid $j$, eligible or not. On the active rows at
 $j$, including those deleted, apart from at most $K_j S^{-J}$
 rows for each pair $i,j$,
 \begin{equation}\label{lc:tu:tu:menu}
 \begin{aligned}
       |v_{jh}\cdot W_i|&\le u^{-p_*/2},\\
       v_{jh}\cdot W_i&\ge\ind_{\{i=j\}}d_{jh}
                          -u^{-p_*/3}c'_{jh}-S^{-5}.
 \end{aligned}
 \end{equation}
 Here $J$ can be any prescribed fixed positive number.
\end{enumerate}
The spans, deletions and vectors are measurable functions
of $B$ alone, once the data and precision are fixed. The
second assertion is deterministic. The third uses no
assumption on $W$ or on the availability of a profile.
\end{thm}

The witness in \eqref{lc:tu:tu:prior} is used only for the
implication in part 1. Every eligibility test can be applied
before choosing a grid or testing any other observation.
In particular the constructions are unchanged if a grid
is selected after seeing $W$ as well as $B$.

\subsection{Records on convex domains}\label{lc:tu:tu:recording}

We will need a displacement with prescribed projections on
the recorded span, obtained by successive convex refinements.
The test for eligibility and the choices leading to a
deletion need not themselves give convex partitions.

Use at most $S^{C_*}$ prescribed collections of grid points,
for example all initial segments of a deterministic ordering.
For each collection fix a convex Borel set $E$ such that
for every grid in the collection
\begin{equation}\label{lc:tu:tu:domain}
    \#\{h:z_h(G)\ge-l\}\le K S^{C_*} e^{C_* l}
       \qquad(G\in\overline E,\ l\ge0).
\end{equation}
For example, bounds on $K^{-1}\sum_h(z_h(G)+j+1)_+$
by $C\exp(Cj)$ for integers $0\le j\le\lceil C S^2\rceil$
imply \eqref{lc:tu:tu:domain} with enlarged constants. Use the
next integer and then the list length for larger $l$.
Write $\Gamma$ for standard Gaussian measure.

\begin{thm}\label{lc:tu:tu:encode}
One can make the selections of Theorem~\ref{lc:tu:tu:main}
so that for each collection the following hold.
\begin{enumerate}
 \item There is a convex Borel set $E'\subset E$ with
 $\Gamma(E\setminus E')\le\exp(-S^{.4})$. On it one has at
 most $\exp(S^{o(1)})$ auxiliary lists of rows obtained by
 taking subsets of the given lists. Each has length at
 most $\exp(C S^2)$ and
 \begin{equation}\label{lc:tu:tu:thincount}
   \#\{h\text{ in the auxiliary list}:z_h(G)\ge-l\}
      \le S^C e^{Cl}\qquad (G\in\overline E',\ l\ge0).
 \end{equation}
 \item There are at most $\exp(S^{o(1)})$ prescribed finite
 partitions of $E'$ into convex Borel cells. In any
 partition the cell index is specified by at most
 $\lceil u^{.91}\rceil$ names from the auxiliary lists
 and one symbol from a set of size $\exp(S^{o(1)})$.
 Each named row satisfies $z_h(G)\ge-1$ throughout the cell.
 The named directions span a subspace $H$ for which
 \[
                     \operatorname{diam}(P_H\,\mathrm{cell})\le u^{.46},
 \]
 where $P_H$ is orthogonal projection. An empty record
 is allowed.
 \item Except on a set of $B$ of measure at most
 $\exp(-S^{.4})$, for $B\in E'$ and every eligible grid of
 the collection the span $D_i$ is the span recorded at $B$
 by one of these partitions. The partition may be chosen
 using $B$. The same $D_i$ is used in every collection
 containing that grid.
 \item For any fixed $C'>0$, within distance $C'/S$ of
 any one point there are at most $\exp(S^{o(1)})$ possible
 cell indices in $E'$ over all the partitions. This bound
 still holds for strings from any $O(T)$ successive
 choices of the partitions.
\end{enumerate}
All the domains, lists and partitions are fixed before
the Gaussian observations.
\end{thm}

If $\Gamma(E')\ge\exp(-S^{.2})$, the lists and partitions
in Theorem~\ref{lc:tu:tu:encode} meet the list, activity and
diameter conditions of Theorem~\ref{rf:main}, with
divisor one on the auxiliary lists. Indeed one can write
$z_h(G)=S a_h\cdot G-S^2 b_h$ with $\|a_h\|+|b_h|\le C$,
and $\lceil u^{.91}\rceil=S^{o(1)}$. The original lists
can also be kept with their given divisors. If the measure
condition fails one may discard $E'$ at unconditional cost
$\exp(-S^{.2})$. No choice of the vectors $W_i$ in
\eqref{lc:tu:tu:menu} needs to be encoded.

\subsection{From the narrow profile to the raw rows}\label{lc:tu:tu:raw}

We prove part 1 of Theorem~\ref{lc:tu:tu:main}. Fix a grid with
the count in \eqref{lc:tu:tu:eligible} and suppress its index.
In the argument all estimates of exceptional probability
are made for prescribed data, with the indicated tests
imposed only as conditions of implications.

\subsubsection{A separate tensor tolerance}

Suppose \eqref{lc:tu:tu:prior} holds. Discard from $w$ all rows
with $d_h^o=\mu$. The mass lost is at most
$C_* k_o u^\eta/\mu$ and the two vector moments change
by at most a constant times this amount. The original
bounds on $Z(w)$ and the price sum remain valid by
nonnegativity. With $w$ denoting the restricted weights,
write $R_{hl}=e_h\cdot e_l$. On this support
\[
       \sum_{l:\,|R_{hl}|\ge c_{\rm ang}}p_l R_{hl}^{2n}=P_o d_h^o/\mu,
       \qquad P_o=\mu k_o\tau u^{-a_0}/4 .
\]
The cap in \eqref{lc:tu:tu:prior} gives $w_l\le C u^\gamma p_l$,
since the support is active. For the
smaller correlations use
$R_{hl}^{2n}\le c_{\rm ang}^{2n-2} R_{hl}^2$. Thus
\begin{equation}\label{lc:tu:tu:tens}
 \begin{aligned}
  \mathcal Z_n(w)^2
    &\le C u^\gamma(P_o/\mu)\sum_h w_h d_h^o
                    +C c_{\rm ang}^{2n-2}Z(w)^2\\
    &\le C k_o^2\left(u^{\gamma+\eta-.9-a_0}
                                +u^{2\eta-(2n-2)\alpha}\right)
     \le k_b^2 u^{-.898}.
 \end{aligned}
\end{equation}
In the last line $(2n-2)\alpha>1.99$ and $k_o/k_b\le u^{g_0}$.
Using the original $Z(w)$ bound in the small correlation
term prevents any loss of a power of $k_b$.

Take a sufficiently large fixed $C_1$ and set
\[
         \delta=C_1 k_o u^{p_*+\eta},\qquad
         \delta_{\rm ten}=k_b u^{-.449}.
\]
If $\delta>1$, the total mass of $p$ is at most
$C_*\le k_b u^{.001}$ for large $u$, and the claim follows
with $p^0=0$. Otherwise \eqref{lc:pl:tu:selfinput} holds at $B$
with ordinary tolerance $\delta$ and one additional
feature, the matrix $t_h^{(n)}(t_h^{(n)})^\top$ with
tolerance $\delta_{\rm ten}$. Indeed
$|z_h(B)|\le.7$ on the support, and \eqref{lc:tu:tu:prices}
ensures \eqref{lc:pl:tu:selfheight} after increasing $C$.
This step is the reason for allowing the two tolerances
in Proposition~\ref{lc:pl:rf:self} to be independent.

\subsubsection{An integrated count below the threshold}

Choose a smooth nondecreasing function $F$ equal to zero
on $(-\infty,-3.6]$ and one on $[-3.2,\infty)$.
Let $\chi$ be a second such transition, from zero to one
on $[-4,-3.9]$. Set $\sigma=X\sigma_0/S$ and use the test
\begin{equation}\label{lc:tu:tu:smoothed}
  J(y)=\chi(y)\overline F(y),\qquad
  \overline F(y)=\E F(y-\sigma^2/2+\sigma N_0),
\end{equation}
where $N_0$ is scalar standard normal. This is a
nonnegative nondecreasing test vanishing through $-4$
with uniformly bounded derivatives of orders one through
three. Translation in the integral and
$\E\exp(-\sigma^2/2+\sigma N_0)=1$ give
$I(\overline F)=I(F)$. The integral removed by the cutoff
is $O(\exp(-c_1/\sigma^2))$ for an absolute $c_1>0$.
Indeed, for $y\le-3.9$, a nonzero summand requires
$\sigma N_0>.3$. Its integral is bounded above by
$e^{3.6}\exp(-\sigma^2/2+\sigma N_0)$ and one uses a
scalar Gaussian tail. In what follows errors of this
exponential form are smaller than every inverse power
of $S$, since $T=u^{o(1)}$ and $\sigma\asymp u^{-\gamma}$.

Apply Proposition~\ref{lc:pl:rf:self} at $B$ with the test
$J$ in place of $F$, $y_0=-4$, $C_0=5$. Outside an
exception of arbitrary polynomial precision, the
preceding profile gives weights $w^*$ supported on
$-4\le z_h(B)\le5T$, chosen using $B$ alone, with
\begin{equation}\label{lc:tu:tu:outB}
 \begin{aligned}
 0\le w_h^*&\le1/K,\qquad A(w^*)\le T^C,\qquad
             \mathcal Z_n(w^*)\le T^C\delta_{\rm ten},\\
        \sum_h w_h^* J(z_h(B))&\ge I(F)-T^C\delta,\\
 Z(w^*)+\sum_h w_h^* c'_h&+\|b(w^*J'(z(B)))\|\le T^C\delta .
 \end{aligned}
\end{equation}
Use zero weights when no such choice is available.

\paragraph{Regression to the original observation.}
Given $B$, with $N_2$ standard Gaussian independent of $B$,
\[
 z_h(W)=r_B z_h(B)-(1-r_B)X^2m_h
                                      +\sigma v_h\cdot N_2 .
\]
For $|z_h(B)|\le5T$ the conditional expectation of
$F(z_h(W))$ differs from $J(z_h(B))$ by at most
\begin{equation}\label{lc:tu:tu:regerr}
         T^C(c'_h+S^{-2})+O(\exp(-c_2/\sigma^2)).
\end{equation}
The same is true with $F',J'$. To see this, use
$1-r_B=\sigma^2/(X^2(1+r_B))$ and
$|1-m_h|\le T^{C_*}c'_h$ for the mean, and couple
the scalar Gaussian using $|1-s_h|\lesssim S^{-2}$.
The difference between $\overline F$ and $J$ and their
first derivatives is exponentially small by the fixed
gap to the left of the support of $F$.

For the function $U=\sum_h w_h^* F(z_h(W))$ of $N_2$,
on \eqref{lc:tu:tu:outB} we therefore have
\[
    \E(U\mid B)\ge I(F)-T^C\delta,\qquad
    \|\E(\nabla U\mid B)\|\le T^C\delta,\qquad
    \|D^2U\|_{\HS}\le C\sigma^2 Z(w^*)\le T^C\delta .
\]
The Hessian estimate holds everywhere, by expanding the
squared norm as a sum with factors $(v_h\cdot v_l)^2$.
Use Lemma~\ref{lc:pl:tu:rotate} on the gradient and then on
$U$, with moment order a sufficiently large multiple of
$T$. Outside an exception of arbitrary polynomial precision,
\begin{equation}\label{lc:tu:tu:weighted}
                  \sum_h w_h^* F(z_h(W))\ge I(F)-T^C\delta
\end{equation}
whenever \eqref{lc:tu:tu:outB} holds. This calculation conditions
only on $B$, without restricting the innovation by
\eqref{lc:tu:tu:upper}.

\paragraph{Using the full upper bound.}
Integrating \eqref{lc:tu:tu:upper} against $F'(y)\dd y$ gives
\[
             \frac1K\sum_h F(z_h(W))\le I(F)+T^{C_*}k_o.
\]
By the same regression, on $|z_h(B)|\le1$ the conditional probability that $F(z_h(W))<1$
is at most $C\exp(-c_3/\sigma^2)$. The count in
\eqref{lc:tu:tu:eligible} and Markov's inequality give
\[
          \frac1K\sum_{|z_h(B)|\le1}(1-F(z_h(W)))\le S^{-4}
\]
up to another exception of arbitrary polynomial precision.
Subtract \eqref{lc:tu:tu:weighted} from the full upper bound.
Every term of the difference is nonnegative. Consequently
\[
        \sum_{|z_h(B)|\le1}(1/K-w_h^*)\le T^C\delta .
\]
Set $p_h^0=w_h^*\ind_{\{|z_h(B)|\le1\}}$ and $p^1=p-p^0$.
These are nonnegative and satisfy
\[
        A(p^1)\le T^C\delta\le k_bu^{.001},\qquad
        \mathcal Z_n(p^0)\le T^C\delta_{\rm ten}\le k_b u^{-.448}.
\]
The last inequalities follow from $T=u^{o(1)}$ and
$p_*+\eta+g_0<.001$. This proves part 1.

\subsection{Deleting rows near subspaces}\label{lc:tu:tu:deletion}

Fix any $B$ and an eligible grid. For a set of rows
$U\subset{I_B}$ call $\#U/K$ its raw mass. This equals
$\sum_{h\in U}p_h$. Set
\[
                         m_*=k_b\tau u^{-3p_*} .
\]
We use an iterative deletion rule. The bounds below work
for \emph{every} choice of row from the indicated sets.
This freedom will be used for the convex records.

\paragraph{An iteration.}
Begin with all active rows remaining and with an empty
record. Whenever some linear subspace of dimension
at most $r$ has raw mass at least $m_*$ within distance
$8\xi$ among remaining unit directions, take a set $U$
of at least that mass in such a tube. This is a finite
choice. One can enumerate subsets and test the prescribed
geometry on each subset before using any fresh proposals
of names. The geometric condition is deterministic for a
fixed subset, by compactness of the set of orthogonal
projections of rank at most $r$.

Within this iteration start a span $H$ at zero. While
the rows of $U$ with $\dist(e_h,H)>\beta/2$ have raw mass
at least $m_*/2$, record one of them and adjoin its direction
to $H$. At stopping, delete the rows of $U$ within distance
$\beta/2$ of $H$. The deleted raw mass in $U$ is at least
$m_*/2$. All deleted $e_h$ and $v_h$ are within distance
$\beta$ of the final span of all recorded names.

Fewer than $2r$ names can be recorded in one iteration.
Otherwise the Gram determinant of the first $2r$ selected
unit directions would be larger than $(\beta/2)^{4r}$
by Gram--Schmidt. The trace of the Gram matrix is $2r$, and the sum of
the last $r$ eigenvalues in decreasing order is at most
$2r(8\xi)^2$ by projection onto the subspace certifying
$U$. For the latter inequality one may use the second
moment matrix of the $2r$ columns, whose nonzero eigenvalues
are those of the Gram matrix. Its trace on a rank $r$
projection is at most the sum of its largest $r$
eigenvalues. The arithmetic--geometric mean inequality
on each group of $r$ eigenvalues now bounds the determinant
by $(256\xi^2)^r$. Since $\beta=\xi^{1/3}$ this is
strictly smaller than $(\beta/2)^{4r}$ for all sufficiently
large $u$.

\paragraph{Total number of names.}
Fix any decomposition from \eqref{lc:tu:tu:eligible}. The deleted
sets from different iterations are disjoint. There are
at most $4k_bu^{.001}/m_*$ iterations for which the
deleted mass from $p^0$ is less than $m_*/4$, by the
bound on $A(p^1)$. For any other iteration restrict $p^0$
to its deleted set and divide by the mass to obtain a
probability vector $a$. The second moment matrix
$M=\sum_h a_h e_he_h^\top$ has trace at least $1-64\xi^2$
on the certifying subspace of dimension at most $r$.
Thus
\[
      \sum_{h,l} a_ha_l(e_h\cdot e_l)^2
                =\|M\|_{\HS}^2\ge (1-64\xi^2)^2/r .
\]
Jensen's inequality applied to the $n$th power gives
\[
     \sum_{h,l} a_ha_l(e_h\cdot e_l)^{2n}
             \ge (1-64\xi^2)^{2n}/r^n\ge 1/(2r^n)
\]
eventually, since $n$ is fixed. Each such iteration
therefore contributes at least $m_*^2/(32r^n)$ to
$\mathcal Z_n(p^0)^2$. All cross terms in that square are
nonnegative. The total number of names is at most
\begin{equation}\label{lc:tu:tu:rank}
  2r\left(\frac{4 k_bu^{.001}}{m_*}
            +\frac{32 r^n k_b^2 u^{-.896}}{m_*^2}\right)
                                      =o(u^{.91}).
\end{equation}
Indeed the respective exponents of $u$, up to constant
factors, are
\[
    .901+3p_*+10^6\rho,\qquad
    .904+6p_*+(n+1)10^6\rho ,
\]
both less than $.905$. Rounding $r$ costs only a fixed
factor since $n$ is fixed. No decomposition is needed to
make the choices in the algorithm.

\paragraph{Ordered marks.}
When the iterations stop the remaining raw mass in every
tube of radius $8\xi$ and dimension at most $r$ is below
$m_*$. This proves \eqref{lc:tu:tu:tube}. In particular the
same upper bound holds for balls of radius $3\xi$, since
the span of the center has dimension at most one. For
$x\ge\mu$ this implies \eqref{lc:tu:tu:ordered} because
$3p_*>a_0+p_*$. For $0\le x<\mu$, consider the remaining
rows of marks at most $x$ in a given ball of radius
$3\xi$. Any pair of their directions, including a row
paired with itself, has inner product at least $1-18\xi^2$.
This is greater than $c_{\rm ang}$, and its $2n$th power is at least
$1/2$ for large enough $u$. If the set is nonempty,
apply \eqref{lc:tu:tu:marks} to any one member. The minimum
there is unsaturated. The mass of the entire set is at most
\[
             2P_b x/\mu=\tfrac12 k_b\tau u^{-a_0}x .
\]
Finally $\|v_h-e_h\|\le C_*S^{-2}=o(\xi)$, so the same
arguments give the two stated bounds on the actual
slopes. This proves part 2 of Theorem~\ref{lc:tu:tu:main}.

\subsection{Vectors paying for the marks}\label{lc:tu:tu:vectors}

We now prove part 3 of Theorem~\ref{lc:tu:tu:main}. This construction
uses a different selection of directions from the one recorded
for deletion. No encoding by convex cells is needed here.
In particular the number of selected directions can depend
on the size of the mark.

\subsubsection{A rank bound at each size}

Fix an eligible grid $i$ and a dyadic interval $(a,2a]$
with
\[
       a=\mu 2^{-l-1}\ge S^{-6},\qquad l=0,1,\ldots .
\]
These $O(T)$ intervals cover all marks except possibly
those at most $2 S^{-6}$. Fix the omission exponent
$J$ in \eqref{lc:tu:tu:menu} and take $J_1=J+3$.
Start with $H=0$ and call an active row of this interval
deficient if
\[
                         \|P_H e_h\|<c_{\rm ang}/(200n).
\]
While there are at least $K_i S^{-J_1}$ deficient rows,
take one and adjoin its direction to $H$. All active rows,
including those deleted in Section~\ref{lc:tu:tu:deletion}, are
used here. On stopping the lower projection bound holds
on the interval apart from fewer than $K_i S^{-J_1}$ rows.

For a pivot $h$ in the construction let $f_h$ be its
normalized residual direction at selection. The $f_h$
are orthonormal and $\|f_h-e_h\|\le c_{\rm ang}/(100n)$. Whenever
$|e_h\cdot e_l|\ge c_{\rm ang}$, the reverse triangle inequality gives
\[
          |f_h\cdot e_l|^{2n}
                 \ge (1-1/(100n))^{2n}|e_h\cdot e_l|^{2n}
                 \ge .9 |e_h\cdot e_l|^{2n}.
\]
By \eqref{lc:tu:tu:marks}, even at saturation,
\begin{equation}\label{lc:tu:tu:eachpivot}
                \sum_l p_l |f_h\cdot e_l|^{2n}
                                      \ge .9 P_b a/\mu .
\end{equation}
The sum over pivots of the contributions of $p^1$ is
bounded by $A(p^1)$ using Bessel's inequality. The sum
of the \emph{squares} of the contributions of $p^0$ is
bounded by $\mathcal Z_n(p^0)^2$. Indeed the vectors
$f_h^{\otimes n}$ are orthonormal, and these contributions
are diagonal entries of the matrix defining $\mathcal Z_n(p^0)$
in a basis containing those vectors. Charging each pivot
to a term giving at least half of \eqref{lc:tu:tu:eachpivot}
shows that the number of choices is at most
\begin{equation}\label{lc:tu:tu:rankprice}
 C\left(\frac{\mu k_bu^{.001}}{P_b a}
           +\frac{\mu^2 k_b^2u^{-.896}}{P_b^2 a^2}\right)
         \le R_a,\qquad R_a=\left\lceil u^{.905}/a^2\right\rceil .
\end{equation}
The two powers before the factors $1/a$ and $1/a^2$ are
$.901+a_0$ and $.904+2a_0$, respectively.

\subsubsection{Choosing a span with a nearby point}

For a fixed span $H$ of dimension at most $R_a$ let
$\mathcal F_H\subset H^\perp$ consist of the vectors $Y$ satisfying
at every grid $j$ the inequalities
\begin{equation}\label{lc:tu:tu:nearest}
        |v_{jh}\cdot Y|\le
           \|(I-P_H)v_{jh}\|\,(X_j+C_1 T/X_j)
\end{equation}
apart from at most $K_j S^{-J_1}$ rows per grid.
All grids are used, whether eligible or not. This set is
a nonempty finite union of closed convex polyhedra.
A measurable nearest point to any $B$ exists, by taking
the nearest of the individual projections and breaking
ties by a fixed order.

For standard Gaussian $G$, the point $(I-P_H)G$ belongs
to $\mathcal F_H$ with probability at least $.99$ for a sufficiently
large fixed $C_1$. Indeed at each grid the expected number
of exceptions is at most
\[
    2 K_j S^{C_*}\exp\left(X_j^2/2-(X_j+C_1T/X_j)^2/2\right)
                   \le 2K_j S^{C_*-C_1}
\]
by the scalar Gaussian tail, with no exceptions when the
projected row vanishes. Use Markov's inequality and sum
over the grids. Also $\E\|P_H G\|^2\le R_a$. It follows
that $\dist(G,\mathcal F_H)\le10\sqrt{R_a}$ with probability at
least $.98$. The distance is $1$-Lipschitz. Lemma~\ref{lc:pl:tu:rotate}
first with moment two shows its expectation is at most
$C\sqrt{R_a}$. With larger moments it gives, for any fixed
$C_2$ and a sufficiently large $C_3$,
\begin{equation}\label{lc:tu:tu:far}
       \Prob\{\dist(B,\mathcal F_H)>C_3 S\sqrt{R_a}\}
                              \le \exp(-C_2 S^2 R_a).
\end{equation}
Here $B$ is standard Gaussian and $H$ is deterministic.

The following argument permits the earlier adaptive selection.
For the moment, at each step choose uniformly among the
deficient rows. Conditional on $B$, the probability of any
particular ordered tuple of $l$ rows as the complete sequence
of choices is at most $(S^{J_1}/K_i)^l$. This bound uses
only the threshold for continuing. Each tuple has its own
\emph{fixed} span $H$. The probability that the grid is
eligible and the final span violates the distance bound in
\eqref{lc:tu:tu:far} is therefore at most
\begin{align*}
   e^{-C_2 S^2 R_a}
        \sum_{l=0}^{R_a}
            \left(\frac{S^{J_1}}{K_i}\#\{\text{rows at } i\}\right)^l
    &\le e^{-C_2 S^2 R_a}
        \sum_{l=0}^{R_a}\big(S^{C_*+J_1}e^{X_i^2/2}\big)^l\\
    &\le e^{-S^2 R_a}
\end{align*}
for large enough $C_2$. Thus the possibly large divisor
$K_i$ cancels even for a sequence of adaptive choices.
If no successful sequence exists at an eligible $B$ then
the conditional failure probability is one. Outside the
same probability bound a successful sequence exists, so
we may select the first such sequence in a fixed ordering.
It is a measurable function of $B$. The bound survives a
union over all grids and dyadic intervals.

\subsubsection{Combining the intervals}

For each resulting span $H$ let $Y$ be the nearest point
of $\mathcal F_H$ to $B$, and put $V_{i,a}=(B-Y)/S$. On success
$\|V_{i,a}\|\le C_3\sqrt{R_a}$. For each active row at
grid $j$ satisfying \eqref{lc:tu:tu:nearest}, the activation
test and the two signs of that inequality give
\begin{equation}\label{lc:tu:tu:Vproj}
 \begin{aligned}
  |v_{jh}\cdot V_{i,a}|&\le C_4,\\
  v_{jh}\cdot V_{i,a}
   &\ge (X_j/S)(m_{jh}-\|(I-P_H)v_{jh}\|)-C_4 T/S^2\\
   &\ge c_4\|P_H e_{jh}\|^2-T^{C_5}c'_{jh}
 \end{aligned}
\end{equation}
for a fixed $c_4>0$. In the last step use
$\sqrt{1-t}\le1-t/2$ on $[0,1]$, the slope length bound
and \eqref{lc:tu:tu:prices}. In particular this estimate does
not require $m_{jh}$ to be close to one.

Choose a sufficiently large fixed $C_6$ and define
\begin{equation}\label{lc:tu:tu:sum}
                      W_i=C_6 c_{\rm ang}^{-2}\sum_a a V_{i,a}.
\end{equation}
Return zero if a needed sequence does not exist, or at an
ineligible grid. The norm bound follows from
\[
    C_6 C_3 c_{\rm ang}^{-2}\sum_a a\sqrt{R_a}
                 \le C T u^{.4525+2\alpha}\le u^{.454}.
\]
Except for the indicated deficient rows, a mark $d_{ih}$
in $(a,2a]$ has $\|P_H e_{ih}\|\ge c_{\rm ang}/(200n)$ for this
interval. Its positive term in \eqref{lc:tu:tu:Vproj}, after
multiplication by $C_6 c_{\rm ang}^{-2}a$, is at least $2a$
if $C_6 c_4\ge 2(200n)^2$. All other such positive
terms can be dropped. Also $\sum_a a\le\mu$. Thus the
absolute bound on the projections follows from
$C c_{\rm ang}^{-2}\mu\le u^{-p_*/2}$, and the total deduction
is at most $u^{-p_*/3}c'_{jh}$ since
$T^{C_5} C_6 c_{\rm ang}^{-2}\mu\le u^{-p_*/3}$.
The untested marks cost at most $2S^{-6}\le S^{-5}$.
The union of omissions in \eqref{lc:tu:tu:nearest} and of
deficient rows at the own grid has size at most
$O(T)K_j S^{-J_1}\le K_j S^{-J}$ per pair $i,j$.
This proves \eqref{lc:tu:tu:menu} and completes the proof of
Theorem~\ref{lc:tu:tu:main}. \hfill$\square$

\subsection{Encoding the selected subspaces}\label{lc:tu:tu:partitions}

We prove Theorem~\ref{lc:tu:tu:encode}. In the deletion rule of
Section~\ref{lc:tu:tu:deletion} choose the set $U$ at each
iteration in a fixed order, and use separate slots in
sequence for selecting individual names. The number of
slots needed per grid and tolerance is at most
$R=\lceil u^{.91}\rceil$. When a slot is reached, its target
is a subset of the active rows of cardinality at least
\[
            K m_*/2\ge K S^{-3}
\]
for large $S$, by $k_b\ge S^{-2}/C_*$ and $u=S^{o(1)}$.
It may depend on $B$ and all previous choices. Only the
winning names must be recorded.

\paragraph{Proposals with convex cells.}
For each slot prepare independent trials. In a trial keep
each index of the original list independently with
probability $1/K$ and order the kept names uniformly.
Return the first kept name with $z_h(B)\ge-1$, or a null
symbol if there is no such name. For fixed auxiliary choices
the output is a partition into convex Borel cells. For
a nonnull output impose $z_l<-1$ for all earlier names
in that trial and $z_h\ge-1$ for the output. For a null
output impose just the strict inequalities for all kept
names. The use of a one-sided threshold here is independent
of the two-sided definition of the active set.

If $B\in E$ and there are $N_*$ original names with
$z_h(B)\ge-1$, each such name has probability
\begin{equation}\label{lc:tu:tu:sampling}
             \frac{1-(1-1/K)^{N_*}}{N_*}\ge S^{-C_1}/K
\end{equation}
of being the output when $N_*>0$. This follows by symmetry,
$1-e^{-x}\gtrsim\min(1,x)$ for $x\ge0$ and \eqref{lc:tu:tu:domain}.
Use a common $C_1$ for the prescribed collections. Every
target name passes this one-sided test. Use the first trial
returning a target name, with $\lceil S^{C_1+5}\rceil$
trials in a slot. If none does so, choose the first target
name in the original list. This fallback keeps the deletion
rule valid at every $B$.

Conditional on $B\in E$ and the previous choices, the
probability of needing the fallback at a reached slot is
at most $\exp(-S^2)$, by \eqref{lc:tu:tu:sampling} and the target
size. More precisely this estimate holds at every fixed
$B\in E$, with probability over the unused proposals.
We use one set of trials per grid and tolerance, regardless
of the collections in which that grid occurs. No information
about a collection is needed by the rule. Union over
collections, grids, tolerances and slots costs only a
fixed power of $S$. There is no union over the possible
histories at a slot.

\paragraph{Reducing the domains.}
All auxiliary lists together number at most a fixed power
of $S$. Their lengths are at most $\exp(C_2S^2)$ outside
auxiliary probability $\exp(-S)$, by the original length
bound, expectation after thinning and Markov's inequality.
For any fixed $G\in E$, the expected count for one such
list at level $-j$ is at most $S^{C_*} e^{C_*j}$ by
\eqref{lc:tu:tu:domain}. For integers
$1\le j\le\lceil S^2\rceil+1$ these counts are at most
$S^{C_*+3}e^{C_*j}$ simultaneously outside probability
$\exp(-S)$, increasing the lower threshold for $S$ if
necessary. Indeed the exponential moment at one of any
Bernoulli sum is at most the exponential of twice its mean.
These estimates are for the original trials before
conditioning on success.

For fixed auxiliary choices satisfying the length bound,
impose the following closed convex constraints in each
collection. Write $z_h(G)=S a_h\cdot G-S^2 b_h$.
For every kept row require $|a_h\cdot G|\le C_3 S$.
For each auxiliary list of that collection and every
integer $1\le j\le\lceil S^2\rceil$ require
\begin{equation}\label{lc:tu:tu:hinges}
           \sum_{h\ {\rm kept}}(z_h(G)+j+1)_+
                                  \le S^{C_4} e^{C_4 j}.
\end{equation}
The first constraints lose at most $\exp(-S)$ in
Gaussian measure, by a scalar tail union for $C_3$
large enough. On them the count bound at $j+1$ in the
previous paragraph implies \eqref{lc:tu:tu:hinges}, since
each summand is $O(S^2)$. Conversely these hinges bound
the counts at $-j$ on the entire closed constraint set.
Taking the next integer for intermediate levels and using
the length bound above $S^2$ gives \eqref{lc:tu:tu:thincount}.
Integrating over $G\in E$ bounds the expected lost Gaussian
measure by $O(\exp(-S))$ on the length event.

\paragraph{Partitions and projection coordinates.}
For each grid take every sequence of winning trial positions
over the prescribed slots, allowing for a stop before any
slot. Each fixed sequence gives the common refinement of
the first-output partitions of its chosen trials. The cells
are convex. Neither the tests of target membership nor the
outcomes of unsuccessful trials enter their definition.
Thus an adaptive choice of the partition does not require
encoding the earlier failures. Across all grids and
tolerances the number of partitions is bounded by
$S^{C_5(R+1)}=\exp(S^{o(1)})$.

On each output cell take a fixed orthonormal basis of the
span of the nonnull output directions, with a deterministic
convention for dependent vectors. Impose in the reduced
domain the further constraints $|f\cdot G|\le S^2$ for
every basis vector $f$ that could arise in this way.
The total number of vectors is at most
$\exp(S^{2+o(1)})$, by the length bound, the number of
partitions and $R=S^{o(1)}$. A Gaussian tail union for fixed
lists loses at most $\exp(-S)$ in measure. Let $E'$ be
the intersection of $E$ with all the stated constraints.
Subdivide each output cell on $E'$ by intervals of length
at most one on the coordinates in its chosen basis, using
a fixed convention at endpoints. These cells are convex
and their projection diameters are at most
$\sqrt R\le u^{.46}$. The interval indices and the
positions of nulls can all be coded by one symbol with at
most $(C S^2)^R=\exp(S^{o(1)})$ values. Every nonnull
name satisfies $z_h\ge-1$ throughout the cell.

\paragraph{Fixing the auxiliary choices.}
Averaged over the original trials on the length event,
the sum over all collections of the lost Gaussian measures
and the measures of points in $E$ needing any fallback
is bounded by $S^C e^{-S}$ for large $S$. The length event
has probability tending to one. Hence we can fix the
auxiliary choices once and for all with that sum at most
$\exp(-S^{.4})$. The resulting selections are functions
of $B$ alone and retain the deterministic conclusions
of Section~\ref{lc:tu:tu:deletion}. At any successful point each
requested span is read from the partition corresponding to
the actual sequence of winning trial positions.

Finally, if there is a point of $E'$ within distance
$C'/S$ of a given center, use it as reference. The heights
of any two points of $E'$ in this ball differ rowwise by
at most a fixed constant. Thus \eqref{lc:tu:tu:thincount} gives
only $S^{O(1)}$ possible nonnull outputs per trial in the
ball. Taking products over the slots and including all
auxiliary symbols and choices of the partition gives
$\exp(S^{o(1)})$ possibilities, still with this bound
after forming strings of length $O(T)$. This proves
Theorem~\ref{lc:tu:tu:encode}.\nobreak\hfill$\square$

\section{Exclusion of the fixed exponential range}\label{lc:sec:contacts}

\begin{thm}\label{lc:main}
For each fixed $0<c_*<10^{16}$,
uniformly in the number
of tests, their means and correlations, under either
common testing convention,
\begin{equation}\label{lc:eq:local}
  \E\big[\FDP\,\ind_{\{\exp(c_*D)\le {\widehat x}\le\exp(10^{16}D)\}}\big]
                                                        =o(qD).
\end{equation}
\end{thm}

We use the contacts obtained under the contrary hypothesis.
A contact gives a later observation with upper bounds on
all the counts at and just beyond the original threshold.
The proof uses those bounds twice. First they force a
weighted count at the original observation to approximate
the exponential profile at increasingly fine accuracies.
We prove this by excluding a return of a Gaussian motion to
the set where the approximation fails. The motion can be
chosen using a slightly noisy observation, for which one
can study many competing grid points on the same conditional
space. Second, the bounds at the last accuracy contradict
the change of volume and opposite-slope estimates of
Section~\ref{lc:pl:sec:results}.

\subsection{Ordered observations}

\subsubsection{Scales, levels and costs}
Suppose \eqref{lc:eq:local} fails along a sequence with a
fixed positive lower bound after division by $qD$.
In particular the number of true labels is positive.
Write $g$ for the standard Gaussian observation with law
$\Gamma$, $f_h(g)=\mu_h+e_h\cdot g$ for the signed rows
and $e_h=b_h$ for their unit loadings. Use $c_{\rm t}$
for the number of signs per test. Thus the physical
threshold on positive rank and corresponding real count are
\[
 y={\widehat x}(g)=Q^{-1}(qR/(c_{\rm t}m)),\qquad
                         K(x)=c_{\rm t}m Q(x)/q .
\]
We use \eqref{main:rank} on this full signed list.

Use the disjoint assignments in \eqref{ct:levels} and \eqref{ct:cost}
indexed by levels $a$ and groups $J$ with the following
properties. Within one group write $S=d_J$ for its scale,
$\mathcal I=[1+h_D,1+12h_D]$, $h_D=D^{-200}$, and $p_J$ for
its prior mass with $\sum_Jp_J\le1$. Denote the smoothed
band \eqref{ct:eq:radial}, the same as \eqref{lc:pl:eq:local},
by $\mathcal B_s$, with $s$ the
strength divided by $S$. With a fixed $\zeta_0>0$ and
integer $a$, put $\mathfrak b=\zeta_0 e^a$. At an assignment
\begin{align}
 c_0D\le a\le (1-c_0)D,\quad&
 e^{c_*D}\le y\le \exp(10^{16}D),\quad
 y_*=y/S\in[1+2h_D,1+11h_D],\label{lc:eq:levels}\\
 &\mathcal B_{y_*}(g)\ge\mathfrak b,\qquad
                  M_{\rm all}(g)\le C\mathfrak b .\label{lc:eq:nom}
\end{align}
Here $c_0>0$ is fixed and $M_{\rm all}$ bounds the
empirical proportion of absolute centered scores at
least $x$, divided by $Q(x)$, simultaneously for $x\ge0$,
on the full signed list. For the assignment sets $E_{a,J}$
we have
\begin{equation}\label{lc:eq:cost}
                \sum_{a,J}\mathfrak b\,\Gamma(E_{a,J})\gtrsim D.
\end{equation}
We call the weighted measure on the left the cost.
Additional random variables are included with their
specified law. All finite-dimensional selections may
use the completed measures, or Borel restrictions of
arbitrarily close measure.

As before
\begin{equation}\label{lc:eq:range}
    T=\log S\asymp D,\qquad L=\sqrt D,\qquad
              u=e^L,\qquad T=u^{o(1)},\qquad u=S^{o(1)} .
\end{equation}
Here $T$ is the logarithm itself. Whenever the shorter
integer length of Section~\ref{rf:sec} is used, it is
$\lfloor10^{-5}T\rfloor$. The number of pairs $(a,J)$
is polynomial in $D$, thus
$u^{o(1)}$. We retain two precision conventions.
\begin{itemize}
\item A failure of arbitrary precision means a probability
at most $S^{-M}$ for any prescribed fixed $M$ by choosing
the test constants suitably. We may spend such errors on
polynomially many tests in $S$ before weighting, since
$T\gtrsim D$. A bound by a fixed inverse power of $S$ on
a \emph{fraction of rows} is separate from this probability.
\item A failure with probability $O(u^{-\epsilon}/\mathfrak b)$ for
any fixed $\epsilon>0$ can be summed over the groups, levels
and $u^{o(1)}$ further indices at negligible cost. We call
this a localized error. Summed errors $O(e^{-10D})$ per
pair also suffice.
\end{itemize}
The choices may depend on the contrary sequence through
the positive lower bounds and fixed constants above.

\subsubsection{Continuation and prior tests}
By Section~\ref{ct:reference}
we may retain $y\le y_0$, use grids up to
$x_{\max}=y_0+(\log y_0)^{24}/y_0$, and use a common
compact convex reference set $\mathcal C$ with
$\Gamma(\mathcal C)\ge e^{-3D}$. We have
$K(y_0)\ge\exp((\log y_0)^{30}/2)$.
By Proposition~\ref{ct:later}, after restriction preserving
\eqref{lc:eq:cost} each assigned $g$ has a continuation
\begin{equation}\label{lc:eq:later}
       g^+=(1+\theta)g-\theta z_0,\qquad z_0\in\mathcal C,\qquad
   0<\theta\le e^{-\epsilon_*D},\qquad {\widehat x}(g^+)>St
\end{equation}
for fixed $\epsilon_*>0$ and some contact time $t>y_*$ in
$\mathcal I$. At $g$ the value of $\mathcal B_t$ is at most $.401\mathfrak b$.
If $s\in\mathcal I$ and either $s\le y_*$ or $\mathcal B_v(g)\ge.49\mathfrak b$
throughout $[y_*,s]$, we have
\begin{equation}\label{lc:eq:gap}
                        S(t-s)\ge 10 T^{30}/S .
\end{equation}
The prior tests in Proposition~\ref{ct:later} permit the
following additional requirement. Round the contact time to
a deterministic $S^{-6}$ mesh value $t_0$. With the unit
label $U$ of the contact fixed, test under the prior
\[
                          g\sim N(t_0 S U,\mathrm{Id})
\]
with the usual conditional law of any observations given $g$.
If a specified test has failure of arbitrary precision there,
we can require its success at the selected contact up to
arbitrary precision. This means that we delete bad labels
before obtaining \eqref{lc:eq:later}, then select the contact
given $g$, then draw the observations given $g$. The quantity
used in the deletion is the conditional failure probability.
The only prior test here is in Section~\ref{lc:sec:velocity}.
In particular the same continuation works for the entire
collection of its prescribed rules.

\subsubsection{The extra observation and the intervals}
Use the following fixed exponents. They serve to specify
strict margins in the estimates below.
\begin{equation}\label{lc:in:powers}
 \begin{gathered}
 a_0=10^{-18},\quad \rho=10^{-35},\quad d=\rho/10^4,\quad
 \ell=\rho/10^6,\quad \chi=\ell/10^3,\quad c_2=\chi/10^6,\\
 \delta=c_2/10^{10},\qquad
 \gamma=\delta/10^{12},\qquad \zeta=\gamma/10^4,\qquad
 \eta=\ell/100,\qquad g_0=\eta/100 .
 \end{gathered}
\end{equation}
Here $d$ is a small exponent, separate from $d_J$.
With $N'$ independent standard Gaussian put
\begin{equation}\label{lc:in:scales}
 \begin{gathered}
  \tau=u^{-.9},\quad w=\tau u^\delta,\quad
  N=\lfloor u^{10\gamma}\rfloor,\quad V_0=u^{1000\gamma},
                  \quad J_s=u^{3000\gamma},\\
   \sigma_0=u^{-\gamma},\qquad r_B=\sqrt{1-\sigma_0^2/S^2},
        \qquad B=r_Bg+(\sigma_0/S)N'.
 \end{gathered}
\end{equation}
In particular $B$ is standard with the same regression in
the opposite direction. This letter denotes the noisy
observation throughout, while $\mathfrak b$ is the level.

For both $g$ and $B$ require the caps on the corresponding
log suprema in Section~\ref{ct:noise}, at
$\log\mathfrak b+C_1$, the nomination values at $y_*$ at least
$.94\mathfrak b$ and at most $N_0$ passages from below $.84\mathfrak b$
to above $.90\mathfrak b$. Also require $\mathcal B_t(B)\le.43\mathfrak b$.
This is possible preserving \eqref{lc:eq:cost}. Indeed the
weak bound and the passage estimate there give
\begin{equation}\label{lc:eq:weak}
       \Gamma\{\sup_{s\in\mathcal I}\mathcal B_s\ge .85\mathfrak b\}
                                      \lesssim p_J/\mathfrak b
\end{equation}
and the costs of the caps and passage cutoffs are at most
$C D(e^{-C_1}+1/N_0)$, using the appropriate local
supremum at $B$. The local tail at $B$ carries
the factor $p_J$, so it applies even when noisy observations
differ by group. The transfer at the two specified
strengths has conditional error $o(1)$ there.
Choose $C_1,N_0$ sufficiently large. We have
\eqref{lc:eq:gap} also for $s\le y_*$ or connected to $y_*$
through $\mathcal B_v(B)\ge.55\mathfrak b$ by the derivative bounds in
the same estimate.

For a given $B$ consider the components of
\[
                 \{s\in\mathcal I:\mathcal B_s(B)\ge .74\mathfrak b\}
\]
in which the maximum is at least $.94\mathfrak b$. There are
at most $N_0+1$, since between any two there is a point
below $.84\mathfrak b$. Fix an ordinal index, counting from the
left, and consider observations assigned to that component
by their nomination $y_*$. This is a bounded subdivision.
The entire component and the prefix through its right
endpoint are known given $B$. Every position of this prefix
satisfies \eqref{lc:eq:gap} at \emph{every} assigned observation
with this $B$ and ordinal index. This will permit the use
of the first point's threshold at a second point with the
same noisy observation.

\subsection{Heights and count bounds}\label{lc:sec:heights}

\subsubsection{Exact affine scores}
Use a grid $X_i$ in $S\mathcal I\cap(-\infty,x_{\max}]$,
starting at the left endpoint and spaced by $S^{-10001}$.
There are at most $S^{10003}$ positions. For each assignment
round $y$ down to $X_i$ on this grid and call $i$ the
candidate. It is in the chosen component, since the
profile at $B$ starts above $.94\mathfrak b$ at $y_*$ and the
derivative bounds used for \eqref{lc:eq:gap} apply also to
the left. Abbreviate $X=X_i$, $K=K_i=K(X_i)$ at any grid,
using the \emph{real} value of $K$. The median separation
gives $K\ge1$ and the normal tail gives
\[
                         2m/K\le CS e^{X^2/2}.
\]
At each position use the exact heights
\begin{equation}\label{lc:eq:height}
 \begin{split}
 H_X&=\phi(X)/Q(X),\qquad
 v_h=(H_X/X)e_h,\quad m_h=H_X(X-\mu_h)/X^2,\\
 z_h(g)&=H_X(f_h(g)-X)=Xv_h\cdot g-X^2m_h ,
 \end{split}
\end{equation}
where $\phi$ is the standard normal density. The grid
index on these quantities will often be omitted. We have
$\|v_h\|=1+O(S^{-2})$ by the normal hazard bound.
By concavity of $\log Q$,
\begin{equation}\label{lc:eq:hazard}
   z_h(g)\ge l\ \Longrightarrow\ Q(f_h(g))\le Q(X)e^{-l}.
\end{equation}
At the candidate, putting $\eta_0=3S^{-10000}$, we have
\begin{equation}\label{lc:eq:current}
 \begin{split}
   K^{-1}\#\{h:z_h(g)\ge0\}&\ge 1-\eta_0,\\
   K^{-1}\#\{h:z_h(g)>\eta_0\}&\le 1,\qquad
   K^{-1}\#\{h:z_h(g)\ge l\}\le e^{-l}\quad(-5\le l\le0).
 \end{split}
\end{equation}
Indeed $K(y)/K\ge 1-\eta_0$ by rounding, and all original
rejections pass. A height above $\eta_0$ still passes at
$y$ since $H_X\le 2S$
eventually. For $l\le0$ use \eqref{lc:eq:hazard} and the
count at the corresponding rank, at or before $y$ in
threshold order. This last bound at $l=0$ includes equality
if there is no rounding. The sign restrictions present no
problem since all these thresholds are positive.

We use the full signed list for the starting count and
the final upper bound. For the narrow comparisons take
the following deterministic sublist at each grid, called
the working list,
\begin{equation}\label{lc:eq:trim}
        -4\le m_h\le 1+C_A T/S^2 .
\end{equation}
The constant $C_A$ is sufficiently large. Put
\[
   \kappa=c_1D/S^2,\qquad
   \widetilde m_h=\max(.01,\min(1-\kappa,m_h)),\qquad
                          c'_h=1-\widetilde m_h ,
\]
where $0<c_1<c_0/100$. In particular
$\kappa\le c'_h\le1$ and
$|1-m_h|\lesssim T c'_h$ on this list. At $g$, on any
grid, the number of rows with $z_h(g)\ge-5$ and
$m_h\ge1-\kappa$ is at most
\begin{equation}\label{lc:eq:cap}
             C K q \mathfrak b\,Q((1-3\kappa)X)/Q(X)
                         \le K e^{-c_0D/2}.
\end{equation}
Use \eqref{lc:eq:nom} and the hazard bound, since such
rows have $e_h\cdot g\ge(1-3\kappa)X$.
This will be used to bound a drift error. Discarding this
whole fraction from the starting count would lose more
than the required precision.

The number of starting passers outside the upper cut of
\eqref{lc:eq:trim} is at most $KS^{-1000}$, to the required
ordinary precision. Indeed the expectation for rows of
height at least $-5$ is at most $CKS^{-C_A/2}$ by
\eqref{lc:eq:height} and the normal tail. Choose $C_A$ after
the required ordinary precision and grid count. For rows
below the lower cut, $z_h$ is greater than $S^2$ except
on at most $KS^{-1000}$ rows at each observation $g$
and at $g^+$. To see this, impose on all generating
observations, before selecting continuations, that at
most $KS^{-1000}$ rows have $|e_h\cdot g|>2S$ at each
grid. This costs arbitrary precision by the length bound.
It can be imposed for all relevant groups at once since
the number of groups is $u^{o(1)}$, and both points in
\eqref{lc:eq:later} are among the retained observations.
Here one applies the contrary-set argument in
the proof of Proposition~\ref{ct:later} after the preliminary deletions.
In particular we keep the contribution of very large
means to the count.

\subsubsection{Uniform upper bounds}
At $g$ or $B$ say a position is covered at level $a'$
if $X_i\le y$ or if the profile at that observation is
at least $a'\mathfrak b$ throughout $[y_*,X_i/S]$. In this
terminology \eqref{lc:eq:gap} applies on the union of the
positions covered at $.49$ at $g$ and those covered at
$.55$ at $B$. On that union,
\begin{equation}\label{lc:eq:upper}
       K^{-1}\#\{h:z_h(g^+)\ge l\}\le e^{-l}
                                  \qquad(|l|\le T^{23})
\end{equation}
on the full list. This follows from \eqref{lc:eq:gap},
\eqref{lc:eq:later} and \eqref{lc:eq:hazard} since the threshold
corresponding to $K e^{-l}$ is below $St$ and above 2.
On the working lists we have
\begin{equation}\label{lc:eq:hinge}
    K^{-1}\sum_h(z_h(x)-l)_+\le e^{-l}(1+e^{-T^{18}})
                              \qquad(|l|\le T^{16})
\end{equation}
at $x=g$ on this union and at every $x\in\mathcal C$ on the whole
grid. We also have at both kinds of points
\begin{equation}\label{lc:eq:coarse}
      K^{-1}\sum_h(z_h(x)+j)_+\le C e^j
                         \qquad(j\ge0).
\end{equation}

For $\mathcal C$ use \eqref{ct:eq:ref} directly,
since $|\mu_h|\le 7S$ on the working list. At $g^+$
integrate \eqref{lc:eq:upper} up to $T^{23}$. For the
remaining integral, the count at that endpoint suffices
up to height $40S^2$. Above this impose a bound $K e^{-S^2}$
on the sum of the excesses over $40S^2$ at every generating
observation, possible by the length bound and a scalar
Gaussian tail as above. This proves \eqref{lc:eq:hinge}
at $g^+$ with room. For \eqref{lc:eq:coarse}, the negative
level counts from \eqref{lc:eq:hazard} at $g^+$ hold down to
$K e^j=m$, beyond which $2m$ suffices. Finally
$g=(g^++\theta z_0)/(1+\theta)$ proves both estimates
at the starting point, with their given precisions.

In particular, applying \eqref{lc:eq:hinge} one unit lower
gives the count bound $C K e^{-l}$ for $|l|\le T^{15}$
on the working list. Also for every fixed $M$,
apart from $KS^{-M}$ rows,
\begin{equation}\label{lc:eq:loose}
 Xv_h\cdot(g-z_0)=z_h(g)-z_h(z_0)\ge -C_M T
                           \quad\text{if } z_h(g)\ge-2 .
\end{equation}
This uses just the bound at $z_0$, and thus also applies
to the continuation at a second observation, with the
grid point prescribed by the first.

\subsubsection{Bounds for the noisy observation}
Within each deterministic prefix define a closed convex
domain $E_B$ for $B$ by the following requirements on
the working lists throughout the prefix,
\begin{equation}\label{lc:in:convex}
 \begin{aligned}
  K^{-1}\sum_h (z_h(B)-10^6T)_+&\le S^{-300000},\\
  K^{-1}\sum_h(z_h(B)+j+1)_+&\le C_2 e^{C_2 j}
                         &&(j\in\mathbb Z,\ 0\le j\le 100 S^2).
 \end{aligned}
\end{equation}
With $C_2$ sufficiently large these hold up to arbitrary
precision everywhere covered at $.55$ at $B$. Indeed at
$g$ we have \eqref{lc:eq:hinge}--\eqref{lc:eq:coarse} there.
Given $g$, new heights have means $r_B z_h(g)+O(\sigma_0^2)$
and standard deviations at most $2\sigma_0$. For the second
test the rows above $-j-4$ contribute at most $C K e^{Cj}$
if all noises are clipped at one. The expected extra
contribution is $O(K e^{Cj-c/\sigma_0^2})$. Rows lower by
$l$ further units in bands of width one cost at most
$C K e^{C(j+l)-c(1+l)^2/\sigma_0^2}$ per band in expectation.
For the first test split at zero and use the excess bound
at $6\cdot10^5 T$ on positive rows. These implications are
tested for every deterministic grid position satisfying
the starting inequalities, before restricting to a prefix
selected using $B$. Markov's inequality suffices since
$T=u^{o(1)}$.

Call $|z_h(B)|\le2$ the enlarged band. On the union of
this band and $|z_h(g)|\le1.2$,
\begin{equation}\label{lc:an:close}
             |z_h(g)-z_h(B)|\le C\sigma_0\sqrt T
\end{equation}
apart from at most $K S^{-1000}$ rows, with the same
bound on the sum of the excesses, up to arbitrary
precision. Condition in either direction on the list in
that observation with length at most $CK$, then use the
marginal tail and first moment. No independence across
the rows is required. When both bands are needed we
impose both implications before restriction.

Up to localized error, simultaneously on all positions of
the chosen component, at most $KS^{-1000}$ enlarged rows
have $m_h\le u^{-100\gamma}$. To see this,
thin these deterministic lists of rows with small $m_h$ at
rate $\min(1,S^{1000}/K)$ independently across grids
and rows. At an offending point there is a retained
offender with probability at least $1-e^{-1}$. By
\eqref{lc:in:convex} with probability $1-o(1)$ no retained
row exceeds height $10^6 T+1$ at a position covered at
$.55$. On $\mathcal C$ at any fixed point the probability
that this upper bound fails anywhere is $o(1)$ by
\eqref{lc:eq:hinge} and a union bound over the grid.
Averaging against $\Gamma(\cdot\mid\mathcal C)$ shows that
for a fraction $1-o(1)$ of thinnings, it holds at every
position throughout a subset of $\mathcal C$ of Gaussian
measure at least $e^{-4D}$. Fix a thinning of this kind. On that
subset every retained $e_h$ satisfies
$e_h\cdot x\le 2S u^{-100\gamma}$. Gaussian concentration
and symmetry thus bound
\[
 \Prob\{\max_{\rm retained}|e_h\cdot B|>C S u^{-100\gamma}\}
                \le \exp(-c S^2 u^{-200\gamma}).
\]
Apply Lemma~\ref{lc:pl:le:move} to the observation $B$ in
place of $W$, with level $\mathfrak b$, $M=C S u^{-100\gamma}$,
$a_0=C' T/S$ and horizon $r=u^{40\gamma}/S$.
At each grid take the maximum of
$(z_h-10^6T-1)/(X\|v_h\|)$ over the retained rows, assigning
each function to its own unit slope among all these slopes.
This gives \eqref{lc:pl:eq:scalar}. The upper holds at
positions covered at $.55$ and a retained offender in the
component yields a position covered at $.70$ with maximum at
least $-a_0$, for $C'$ sufficiently large. The probability
bound in that lemma is
$O(Tu^{-40\gamma}p_J/\mathfrak b)+e^{-S}$ by the passage cutoff
and \eqref{lc:eq:weak}. Average over the thinning. The
nomination can use the full observation because the lemma
bounds the set where some nomination works.

In all subsequent constructions use the active list
\begin{equation}\label{lc:eq:active}
       I_B=\{h:|z_h(B)|\le.5,\ m_h>u^{-100\gamma}\}
\end{equation}
inside the working list. Thus at each position of the
chosen component all working rows with $|z_h(g)|\le.1$
are active apart from $O(K S^{-1000})$ omissions.

\subsection{A signed bound for the continuation}\label{lc:sec:velocity}

Use $A,A_m,b,M,Z$ as in \eqref{lc:pl:eq:wt} and $I$ as in
\eqref{lc:pl:tu:integral} for integrable profiles. In particular,
$|p'_h|\le p_h$ implies $Z(p')\le Z(p)$ by expanding the square.
Put
\[
  \varphi(z)=\tau^{-1}e^{-z/\tau}\ind_{\{z\ge0\}},\quad
  F_\tau(z)=1-e^{-z_+/\tau},\quad
  \psi_0(z)=\frac{(1+\tau)\varphi(z)\ind_{\{z\le\tau T^2\}}}
                          {1-e^{-(1+\tau)T^2}} .
\]
Thus $I(\varphi)=1/(1+\tau)$ and $I(\psi_0)=1$.
Call the numbers $q_h$ below weights, distinct from the
level $q$ of the testing procedure.

\begin{lem}\label{lc:le:velocity}
Prescribe polynomially many rules on the grids using $g,B$
and independent supplies, with
\[
 0\le q_h\le K^{-1}\varphi(z_h(g))\ind_{\{z_h(g)\le\tau T^2\}},
                        \qquad A=A(q)\le u^{.001}.
\]
At the chosen contact one may impose the following
simultaneously, with the prior convention of
Proposition~\ref{ct:later}. There are numbers $D_h^\flat$,
$|D_h^\flat|\le T^C$, with
\begin{equation}\label{lc:eq:clipped}
       Xv_h\cdot(g-z_0)\ge D_h^\flat\qquad(z_h(g)\ge-2)
\end{equation}
apart from $K S^{-1000}$ rows, such that
\begin{equation}\label{lc:co:velocity}
 \begin{split}
 \sum q_h D_h^\flat
  &\ge A-\frac1{1+\tau}+T^{-C}\sum q_h(D_h^\flat)^2\\
  &\qquad -T^C\left(\|b(q)\|+Z(q)+A_m(q)+(1+A)S^{-2}\right).
 \end{split}
\end{equation}
The exponent $C$ may be any sufficiently large fixed
constant. Use the deterministic working lists and range
over all positions, tolerances, prefix endpoints and
available letters, including those available to other
sources at the same $B$. Extend an unavailable rule or
one exceeding the mass cap by zero. No rule takes the
selected contact or the auxiliary noise $N_*$ below as
input. One clipped witness per grid works for all its
rules. Only its existence is required in the subsequent
path argument.
\end{lem}

The scale $\theta$ in \eqref{lc:eq:later} is smaller than
every fixed negative power of $u$, but can be much larger
than $\kappa$. A pointwise lower bound $-CT$ on the
velocity would give a cost too large for the last
comparison. The signed estimate and the positive square
in \eqref{lc:co:velocity} will control the change to second
order.

\begin{proof}
Fix $U,t_0$ in the prior experiment. Take an extra
observation
\[
 Z_*=\nu g+\varepsilon N_*,\qquad
       \varepsilon=\sqrt{C_B T}/S,\qquad
       \nu=\sqrt{1-\varepsilon^2}
\]
with independent standard $N_*$. The constant $C_B$ will
be chosen sufficiently large. Use
$z_*=\bar z(Z_*)\in\mathcal C$ from \eqref{ct:anchor}, where
the map uses $U,t_0$. Rotating the reference point
gives at the contact
\begin{equation}\label{lc:eq:anchor}
  Xv_h\cdot(g-z_0)=D_h^*+v_h\cdot E,\quad
 D_h^*=\nu Xv_h\cdot(Z_*-z_*),\quad \|E\|\le T^{C_3}
\end{equation}
for a common vector $E$ at this grid, to arbitrary
precision. More explicitly the probabilistic part is
tested with $\bar z(g)$ in place of $z_0$ under the prior,
and the replacement at the actual contact is deterministic
by the rounding estimate there. Choose a fixed
$J>C_3+4$. Write $\widehat D_h$ for $D_h^*$ clipped
at $\pm T^J$. Taking $D_h^\flat=\widehat D_h+v_h\cdot E$
gives \eqref{lc:eq:clipped} by \eqref{lc:eq:loose}, since the
lower clip is inactive on the specified rows. It suffices
to prove \eqref{lc:co:velocity} for $\widehat D_h$. Indeed
the linear error is at most $T^{C_3}\|b(q)\|$ and
$\sum q_h(v_h\cdot E)^2\le T^{2C_3}Z(q)$.

\paragraph{Conditioning on the extra observation.}
Put $\sigma_x=\varepsilon X$, $b_h'=\sigma_x\|v_h\|$,
$W=(g-\nu Z_*)/\varepsilon$, $t_h=e_h\cdot W$, and use
\begin{equation}\label{lc:eq:forward}
 \begin{split}
   w_h&=\nu Xv_h\cdot Z_*-X^2m_h,\qquad z_h=w_h+b_h't_h,\\
   w_{R,h}&=\nu z_h(z_*)-(1-\nu)X^2\\
           &=w_h-D_h^*-(1-\nu)X^2(1-m_h).
 \end{split}
\end{equation}
The unqualified $z_h$ denotes $z_h(g)$. Given $Z_*$,
$W$ has identity covariance and mean $\varepsilon t_0 S U$
under the prior. Its density ratio to the standard
Gaussian has second moment $\exp(O(C_B T))$. Thus we
can use implications of arbitrary precision under the
standard law of $W$, choosing that precision \emph{after}
$C_B$. In reverse conditioning, given $g,B$ and the
supplies, $N_*$ is an independent standard Gaussian,
without a loss of precision.

Let $\Psi_b(w)$ be $\Phi(w/b)$ for $w\le0$, continued by
its tangent line at zero. Take $b_+=\sigma_x(1+C/S^2)$
with $b_+\ge\max b_h'$. For $0\le y\le\tau T^2$,
\begin{equation}\label{lc:co:probe}
       K^{-1}\sum_h\Psi_{b_+}(w_{R,h}-y)
                         \le e^{-y}(1+O(T^2/S^2)).
\end{equation}
To see this set $d_*=(1-\nu)X^2+y$,
$P(z)=\Psi_{b_+}(\nu z-d_*)$. Integrate its nonnegative
second derivative against the reference hinges
\eqref{lc:eq:hinge}. The knots stop at $d_*/\nu=O(T)$
and the tail below $-T^2$ costs less than $S^{-100}$
by \eqref{lc:eq:coarse} and the Gaussian tail at scale
$O(\sqrt T)$. The integral against $e^{-z}$ is
\begin{align*}
 \int e^{-z}P''(z)\dd z
  &=\int e^{-z}P(z)\dd z\\
  &=\exp\{-d_*/\nu+b_+^2/(2\nu^2)\}+O((1+b_+)e^{-d_*/\nu})\\
  &= e^{-y}(1+O(T^2/S^2)).
\end{align*}
For the second line integrate the Gaussian distribution
function, then bound the tangent correction. In the last
line $1-\nu=\varepsilon^2/(1+\nu)$ and $C_B$ is large.

Write $f_h^0(x)=\phi(x/b_h')/b_h'$ and use the mark
\[
 P_h^\#(z)=\min\left(100 T^J,\,
       \frac{\Psi_{b_+}(w_{R,h}-z)}{f_h^0(w_h-z)}\right).
\]
Apply the signed empirical estimate of Lemma~\ref{lc:pl:le:emp}
conditionally, under the standard law of $W$, to the
envelope $K^{-1}P_h^\#(z_h)\varphi(z_h)
\ind_{\{z_h\le\tau T^2\}}$ as a function of $t_h$.
Its summed expectation is at most
$(1+O(T^2/S^2))/(1+\tau)$ by \eqref{lc:co:probe}, since
the scalar density cancels the denominator. For
$p_h=q_hP_h^\#(z_h)$ the lemma gives
\begin{equation}\label{lc:eq:emp}
 \begin{split}
  \sum p_h&\le \frac{1+O(T^2/S^2)}{1+\tau}+C T \Lambda,\\
  \Lambda&=S^{-5}
     +\left\|\sum p_h(1+t_h^2)e_he_h^\top\right\|_{\HS}
     +\left\|\sum p_h t_h e_h\right\|
 \end{split}
\end{equation}
to arbitrary precision. Here use dyadic upper bounds
from $S^{-5}$ to $S^{10}$, above which the inequality
follows by the cap and the mass assumption. The lemma
is simultaneous in the subweights, so this step does not
condition on $B$.

\paragraph{Conditioning in reverse.}
The weights $q_h$ are now fixed. We have
\begin{equation}\label{lc:co:reverse}
 x_h:=w_h-z_h=-b_h't_h
       =-\sigma_x^2 m_h-\varepsilon^2 z_h
                     +\nu b_h'e_h\cdot N_* .
\end{equation}
Except for $q$-weight at most $S^{-100}$ including scalar
moments through order four, $|e_h\cdot N_*|\le C_4\sqrt T$
by individual tails and Markov. Choose $C_B$ sufficiently
large after $C_4$. On these good scalars $|t_h|\lesssim\sqrt T$,
and for high rows $m_h\ge .95$,
\[
                        -C T\le x_h\le -.6(b_h')^2 .
\]
These assertions only concern rows of positive weight.
For high rows put
\[
 V_h(x)=\int_0^\infty
     \exp\left(\frac{\bar x\,s}{(b_h')^2}
                        -\frac{s^2}{2(b_h')^2}\right)\dd s ,
\]
where $\bar x/(b_h')^2$ is a smooth upper clipping of
$x/(b_h')^2$, equal to the input through $-.55$, at
most $-.49$, with bounded first two derivatives as a
function of that input. For a good high scalar
$V_h(x_h)=\Psi_{b_h'}(x_h)/f_h^0(x_h)$.
Put $e_h^\#=P_h^\#(z_h)-V_h(x_h)$ on these rows.

On good scalars
\begin{equation}\label{lc:co:tangent}
  \widehat D_h\ge V_h(x_h)-P_h^\#(z_h)
       + T^{-C}\big((e_h^\#)^2+\widehat D_h^2\big)
                              - T^C c'_h ,
\end{equation}
interpreting $V_h,e_h^\#$ as zero on low rows.
For the latter this follows from $c'_h\gtrsim1$.
For a high row put $d'=D_h^*+(1-\nu)X^2(1-m_h)$.
The convex function $\Psi_{b_h'}(x_h-d')/f_h^0(x_h)$
starts at $V_h(x_h)$, has derivative $-1$ at zero
and has second derivative bounded above and below by
positive constants on $|d'|\le1$, by differentiation.
Its surplus over the tangent is therefore at least
$c\min\{(d')^2,|d'|\}$. Up to value $200T^J$, this also
bounds a small constant times the squared change divided
by $T^{2J}$, by the local derivative bound and the fixed
gap outside $[-1,1]$. Changing $b_h'$ to $b_+$ in the
numerator can only increase its value below the knot,
and elsewhere can decrease it by at most a relative
$O(S^{-2})$, by the tangent formulas. Since
$p-T^{-C}(p-V_h(x_h))^2$ increases on $[0,200T^J]$
for large $C$, the cost is at most $O(T^J/S^2)$.
Above $200T^J$ the mark saturates, and at saturation the
claimed inequality is immediate even at the lower clip
of $\widehat D_h$. The shift $d'-D_h^*$ is $O(T^2 c'_h)$.
The other half of the surplus pays the indicated square
of $\widehat D_h$, using the Lipschitz property of
$\min(x^2,|x|)$. Clipping below only increases the left
side, and clipping above gives \eqref{lc:co:tangent}
directly. This proves the inequality.

\paragraph{Summing the inequalities.}
Write $E_0=A_m(q)$, $Z=Z(q)$ and
$E_1=\sum q_h(e_h^\#)^2$ on good high rows. In
\eqref{lc:eq:emp} the matrix term is at most $C T^C Z+S^{-10}$
by the squared Gram expansion and the discarded moment
bound. In the vector term the part from $e_h^\#$ has
norm at most $C\sqrt{T E_1 Z}$ by directional
Cauchy--Schwarz. Low rows cost at most $C T^C E_0$
apart from the discarded moments. It remains to bound
\[
                 \sum_{m_h\ge .95}q_h t_h V_h(-b_h't_h)e_h.
\]
Its mean over $N_*$ has norm at most
$C T^C(\|b(q)\|+E_0+A S^{-2})$. Indeed by
\eqref{lc:co:reverse} the mean of $t_h$ is
$\sigma_x m_h/\|v_h\|+O(T^{3/2}/S^2)$ and the variance is
$\nu^2$. Replacing $m_h,\|v_h\|$ by one and setting the
$z_h$ correction to zero gives a common scalar coefficient,
at cost $O(T^C(c'_h+S^{-2}))$ per unit weight. To justify
the replacement differentiate the integral above, with
the smooth cap, using the bound by a polynomial times
$e^{-.49s}$. One may smoothly clip $t_h$ beyond a
sufficiently large multiple of $\sqrt T$ first at
negligible weighted cost. Replace $e_h$ by $v_h$ in the
common term and restore the missing low rows at the
same accuracy.

The centered norm of this vector is at most $T^C Z+S^{-10}$
to arbitrary precision. Its derivative in $N_*$ after
the smooth clipping is a sum of $e_he_h^\top$ with
coefficients bounded by $q_h T^C$, hence has
Hilbert--Schmidt norm at most $C T^C Z$ everywhere.
Use \eqref{lc:pl:tu:rotation} with $p$ a sufficiently large
multiple of $T$ and Markov's inequality. The same argument
applies to the gradient of the scalar sum
$\sum_{m_h\ge .95}q_h V_h(x_h)$. Its mean gradient meets
the preceding mean bound by the same replacement of
parameters in the differentiated integral. Its Hessian has
Hilbert--Schmidt norm $O(T^C Z)$. Thus the centered gradient
has $L^p$ norm at most $C T^C\sqrt p\, Z$. Another application
of \eqref{lc:pl:tu:rotation} to the sum itself bounds its
difference from the mean by
$O(T^C(\|b(q)\|+E_0+Z+(1+A)S^{-2}))$ to arbitrary precision.

For the mean of each high term integrate only over
$0\le s\le C_5 T$. The exponential tilt of
\eqref{lc:co:reverse} in this integral increases the mean of
$x_h$ by $\nu^2 s$. Take $C_5$ large and $C_B$ sufficiently
large after $C_5$. Then the restriction $x_h\le-.55(b_h')^2$
costs at most $S^{-10}$ in relative mass under each such
tilt. Without restriction or clipping the expected
integrand is
\[
 \exp\left(-\frac{m_h s}{\|v_h\|^2}
    -\frac{\varepsilon^2 z_h s}{(b_h')^2}
    -\frac{\varepsilon^2 s^2}{2(b_h')^2}\right)
                       \ge e^{-s-O(T^2/S^2)} .
\]
Here the two leading quadratic terms cancel. We used
the upper cut \eqref{lc:eq:trim}. Thus the sum of the good
high $V_h$ terms with weights $q_h$ is at least
\[
         A-O\big(T^C(\|b(q)\|+E_0+Z+(1+A)S^{-2})\big).
\]
In \eqref{lc:eq:emp} the error is bounded by the same
expression in the $O$ term with an additional
$O(T^C\sqrt{E_1 Z})$. Sum \eqref{lc:co:tangent} and
absorb this mixed term with half of $T^{-C} E_1$ from
that inequality and another power of $T$ times $Z$.
The bad scalars have negligible weight even with the
caps and all these fixed powers of $T$.
This proves \eqref{lc:co:velocity}. All prior tests concern
prescribed rules. Upon transfer, we need only the existence
of the indicated values at a single observation. In
particular the extra $Z_*$ never enters the conditional
rotations used below.
\end{proof}

\subsection{Success at one accuracy and selection at the next}
\label{lc:in:recovery}

We will use the tolerances
\begin{equation}\label{lc:in:tol}
 k_b=u^{-\min\{b g_0,\,\log(1/\kappa)/L\}},
                         \qquad b=0,1,\ldots ,
\end{equation}
through the first occurrence of $\kappa$. There are
$O(1+T/L)$ steps. If there is a preceding value $k_o$,
it satisfies $k_b\le k_o\le u^{g_0}k_b$. In this section
we describe how accuracy is propagated. In the remaining
sections we will show why the required successful
comparisons must occur.

Use the marks \eqref{lc:tu:tu:marks} at tolerance $k_b$
with $p=p_*=10^{-4}$. The other parameters are exactly
those of \eqref{lc:tu:tu:powers}.
The sum uses the working list before any subspace deletion.
All these marks are known given $B$. We sometimes call
$d_h$ a price since we bound its integral against
different measures on the rows.

Call the candidate \emph{successful} at tolerance $k_b$
if there are weights on its active rows satisfying
\begin{equation}\label{lc:in:profile}
 \begin{gathered}
 0\le q_h^*\le\psi_0(z_h)/K,\qquad
 \sum_{z_h\le\eta_0}q_h^*+
  |A(q^*)-1|+\|b(q^*)\|+\|b(zq^*)\|\\
       {}+ Z(q^*)+\sum_h q_h^*(c'_h+d_h)\le k_b u^{-\gamma}.
 \end{gathered}
\end{equation}
Use zero on all other rows. Products such as $zq^*$ are
componentwise. At $k_b=\kappa$ success is impossible
because $c'_h\ge\kappa$.

\subsubsection{Broad moments}
Fix a smooth probability density on $[-.1,.1]$ and let
$Y_0$ have this density. Define
\begin{equation}\label{lc:in:broadhinge}
 \begin{split}
 Q_j(z)&=C_j\E(z-\alpha_j-Y_0)_+,\qquad j=0,1,\\
 \alpha_j&=I(z\varphi)/I(\varphi)-1-j-
              \E[Y_0e^{-Y_0}]/\E[e^{-Y_0}],\qquad
 C_j=I(\varphi)/\E[e^{-\alpha_j-Y_0}].
 \end{split}
\end{equation}
Both vanish through $-2.3$, and $Q_0'$ is a positive
constant above $-.5$. Integration from each knot gives
$I(Q_j')=I(\varphi)$ and
$I(zQ_j')=I(z\varphi)-j I(\varphi)$.
On the working list use $p_h=1/K$ and
$p_h^+=p_h\ind_{\{z_h\ge-3\}}$.

At the start of a step the following broad bound at
the candidate will be needed,
\begin{equation}\label{lc:in:broad}
    Z(p^+)+\sum p_h^+c'_h+
       \sum_{j=0}^1\|b(p Q_j'(z))\|\le k_b u^{\ell/2}.
\end{equation}
For $b=0$ this follows from \eqref{lc:eq:hinge}. On later
steps it follows to arbitrary precision from success at
$k_o$. Indeed apply the recovery of a short profile
from Proposition~\ref{lc:pl:rf:self} with error $k_o$, weight
bound $\psi_0(z_h)/K$, price $c'_h$, auxiliary functions
$Q_0',Q_1'$, and a smooth convex hinge $F$ vanishing
through $-4$ with $F''$ a probability density supported
in $[-4,-3.5]$. The input is \eqref{lc:in:profile} at the
old tolerance, omitting $d_h$. This is an implication on
deterministic lists with $|1-m_h|+|1-\|v_h\||\le C T c'_h$.
It gives weights $0\le w_h^*\le1/K$ with
\[
 \sum w_h^*F(z_h)\ge I(F)-T^C k_o,\qquad
 Z(w^*)+\sum w_h^*c'_h+
           \sum_{j=0}^1\|b(w^* Q_j'(z))\|\le T^C k_o .
\]
On the other hand $\sum p_h F(z_h)\le I(F)(1+e^{-T^{18}})$
by \eqref{lc:eq:hinge}. Since $F$ is bounded below by a
positive constant for $z\ge-3$, we obtain
\[
              \sum_{z_h\ge-3}(1/K-w_h^*)\le C T^C k_o.
\]
Restrict the positive matrix and price to $z_h\ge-3$
and then restore these missing weights, using the support
of $Q_j'$. This proves \eqref{lc:in:broad} since
$T^C u^{g_0}=o(u^{\ell/2})$. In particular by
\eqref{lc:an:close} the enlarged list at the candidate meets
\begin{equation}\label{lc:in:enlarged}
       Z(p^{\rm en})+\sum p_h^{\rm en} c'_h\le k_b u^\ell,
        \qquad p_h^{\rm en}=K^{-1}\ind_{\{|z_h(B)|\le2\}} .
\end{equation}
This can be tested using $B$ alone.

\subsubsection{Carrying a short profile to the noisy observation}
Write $z_{B,h}=z_h(B)$, $s_h=\|v_h\|$ and define, for
a standard normal $N_1$,
\begin{equation}\label{lc:an:env}
 \begin{split}
  \alpha_h&=(1-r_B)X^2 m_h,\qquad b_h'=\sigma_0 X s_h/S,\\
  \psi_h^0(z)&=\ind_{\{|z|\le2\}}
       \E\psi_0(r_B z-\alpha_h+b_h'N_1),\\
  \psi_h(z)&=\psi_h^0(z)/\max(1,I(\psi_h^0)).
 \end{split}
\end{equation}
Here $\alpha_h$ denotes a row offset. Then
\begin{equation}\label{lc:an:envbound}
             \sup_z\psi_h^0(z)\lesssim u^\gamma,\qquad
             I(\psi_h^0)\le1+C T c'_h .
\end{equation}
The density bound gives the first assertion. Extending
the integral in the second to all $z$ before the cutoff
and integrating the Gaussian gives
\[
 \frac1{r_B}\exp\left(-\frac{\alpha_h}{r_B}
                     +\frac{(b_h')^2}{2r_B^2}\right)
                           \int\psi_0(y)e^{-y/r_B}\dd y .
\]
The last integral is at most one. At $m_h=s_h=1$
the exponent cancels up to $O(S^{-2})$ by
$1-r_B^2=(1-r_B)(1+r_B)$. The remaining cost is
$O(T c'_h)$. An error of order $\sigma_0^2$ independent
of the row would be too large.

\begin{lem}\label{lc:an:narrow}
At the candidate, success at tolerance $k_b$ implies
to arbitrary precision that there are weights on the
active rows with
\begin{equation}\label{lc:an:eligible}
 \begin{gathered}
  0\le w_h\le\psi_h(z_{B,h})/K,\quad A(w)\le1,\\
  |1-A(w)|+Z(w)+\|b(w)\|+\|b(z_Bw)\|
                  +\sum w_h(c'_h+d_h)\le k_b u^\eta .
 \end{gathered}
\end{equation}
\end{lem}

\begin{proof}
At each position choose weights $q^0$ using $g$ alone,
subject to
\begin{equation}\label{lc:cp:canonical}
 \begin{gathered}
 0\le q_h^0\le \psi_0(z_h)\ind_{\{z_h>\eta_0\}}/K,\qquad
 |A(q^0)-1|+Z(q^0)+A_m(q^0)\le3 k_b u^{-\gamma}.
 \end{gathered}
\end{equation}
Use a measurable choice and zero if infeasible.
The restriction $q^1$ of $q^*$ to $z_h>\eta_0$ is
feasible at success. We have
\begin{equation}\label{lc:cp:stable}
                           \sum|q_h^*-q_h^0|\le C k_b.
\end{equation}
Indeed the pointwise maximum $q^\vee$ of $q^0,q^1$ has
the same cap, mass at most three and matrix norm at most
$6 k_b u^{-\gamma}$ by positive order. Apply the Jacobian
inequality of Theorem~\ref{lc:pl:th:jac} at width $\tau$ and
exponent $\gamma/2$ to the weights below. Here and at the
second application the exponent in the high-slope test
\eqref{lc:pl:eq:tests} is $c_0/2$ in our notation by
\eqref{lc:eq:cap}, with $\kappa=c_1D/S^2$ unchanged.
Use
\[
                    \frac{1-e^{-(1+\tau)T^2}}{1+\tau}\,q^\vee .
\]
Their cap is at most $\varphi(z_h-\eta_0)/K$ above
$\eta_0$. Use \eqref{lc:eq:current}, \eqref{lc:eq:cap} and
\eqref{lc:eq:hinge} with zero excess in the upper count.
This gives $A(q^\vee)\le1+C k_b$, since $\kappa\le k_b$
and $e^{-T^2}=o(k_b)$. Subtract both mass lower bounds
from twice this upper bound and restore the small omission.

Write $g=r_B B+\sigma_0 W_0/S$ so $W_0$ is standard
given $B$, and put $t_h=e_h\cdot W_0$. We claim
\[
       \left\|\sum q_h^*t_he_h\right\|+\|b(z_B q^*)\|
                                             \le T^C k_b .
\]
Use $B=r_B g+(\sigma_0/S)N'$,
$W_0=(\sigma_0/S)g-r_B N'$.
The part involving $g$ in the first sum is
\[
    \frac{\sigma_0 X}S\sum q_h^*
                   \frac{m_h+z_h/X^2}{s_h^2}v_h .
\]
The fraction differs from one by $O(T c'_h)$ here.
In the second sum use
$z_{B,h}=r_B z_h-\alpha_h+(\sigma_0 X/S)v_h\cdot N'$
and $\alpha_h=(1-r_B)X^2+O(T c'_h)$. The terms without
$N'$ thus meet the bound by \eqref{lc:in:profile}.

In the terms involving $N'$ replace $q^*$ by $q^0$.
The cost is $O(T k_b)$ by \eqref{lc:cp:stable} and the
scalar tails given $g$ on its $O(K)$ near rows, which
allow $|v_h\cdot N'|\le T$ up to negligible weighted
counts and moments. After replacement the two matrices
multiplying $N'$ are known given $g$ with Hilbert--Schmidt
norms at most $C Z(q^0)$. Apply the Gaussian norm bound
conditionally before the restriction to success. This
proves the claim. We may also discard $|t_h|>T^2$ at
negligible cost by the same tails.

Apply Proposition~\ref{lc:pl:rf:dual} given $B$, with mass
target one, vector tests with multipliers $1,z_{B,h}$,
and price $c'_h+d_h$. The conditions, including the
signed vector with multiplier $t_h$, hold with tolerance
$T^C k_b$. Use the active rows with envelopes
\[
        K^{-1}\psi_0(r_B z_{B,h}-\alpha_h+b_h't_h).
\]
Their conditional means are $\psi_h^0(z_{B,h})/K$.
Thus there are weights with these deterministic caps in
the conditioning, satisfying the required estimates with
$T^{C'} k_b$ in place of $k_b u^\eta$, reducing their
total mass to one if necessary. If that tolerance exceeds
one the zero choice suffices. Divide each weight by the
corresponding denominator in \eqref{lc:an:env}. The mass
loss and changes of bounded vector tests are at most
$T^{C''}k_b$ by \eqref{lc:an:envbound} and the price.
The matrix norm and price only decrease. Since
$T^{C''}=o(u^\eta)$ this proves \eqref{lc:an:eligible}.
\end{proof}

\subsubsection{The selection}
At each step select from the positions in the specified
component those satisfying \eqref{lc:in:enlarged} and the
eligibility test in Theorem~\ref{lc:tu:tu:main}. We require
\eqref{lc:in:convex} throughout the prefix. The eligibility
test uses only $B$ and deterministic data. At tolerance
one it follows from the length bound. At later steps it
holds at the candidate to arbitrary precision upon success
at $k_o$. Indeed use \eqref{lc:an:eligible} at $k_o$,
the envelopes \eqref{lc:an:env} with $I(\psi_h)\le1$,
and the negative count in \eqref{lc:eq:current} on
$[-4,-.5]$ in that theorem. Thus in each step the
actual candidate is selected and satisfies \eqref{lc:in:broad}
apart from the stated exceptions if it passed the preceding
step. The latter moment bound need not hold at competing
grid points. In particular we never define the selected
collection using success at $g$.

\subsection{Subspaces and directions at the noisy observation}
\label{lc:pi:section}

Fix a level, group, component index and tolerance. We
describe the data for each selected position. All are
determined before revealing $g$ given $B$. The number
of positions may grow like a fixed power of $S$. This
number would be too large as a factor in a localized
probability bound.

\subsubsection{Deletion and the auxiliary vectors}
Put $p=10^{-4}$ as in the marks, and
\[
        \xi=u^{-d/4},\qquad \beta=\xi^{1/3},
                \qquad r=\lceil u^{10^6\rho}\rceil .
\]
By Theorem~\ref{lc:tu:tu:main} we can record at each selected
position a subspace $D_i$ spanned by fewer than $u^{.91}$
active directions. Some active rows are deleted, all
satisfying $\dist(v_h,D_i)\le\beta$. Let $l_h$ be the
indicator of the remaining active rows and $p_h^*=l_h/K$,
extended by zero on the rest of the working list. We have
\begin{align}
  \sup_{\dim D'\le r}\sum_{\dist(v_h,D')\le4\xi}p_h^*
                    &\le k_b\tau u^{-3p},\label{lc:eq:tube}\\
  \sup_a\sum_{\|v_h-a\|\le2\xi,\ d_h\le x}p_h^*
                    &\le k_b\tau u^{-a_0}x
                        \qquad(0\le x\le1).\label{lc:in:price}
\end{align}
The same theorem supplies a list $\mathcal W$ of vectors,
one $W_i$ per selected grid point, together with zero,
of norms at most $u^{.454}$. At every selected position
$j$, on all its active rows, up to $K_j S^{-1000}$
omissions for each pair $i,j$,
\begin{equation}\label{lc:eq:menu}
  |v_{jh}\cdot W_i|\le u^{-p/2},\qquad
  v_{jh}\cdot W_i\ge\ind_{\{i=j\}}d_{jh}
                          -u^{-p/3}c'_{jh}-S^{-5}.
\end{equation}
These conclusions hold to arbitrary precision. Only
the subspaces enter the following refinement. The vectors
in $\mathcal W$ will be used with \emph{every} position.

\subsubsection{Words of partitions}
Use Theorem~\ref{lc:tu:tu:encode} for each deterministic
prefix and its convex domain \eqref{lc:in:convex}. The
needed count at $-l$ is bounded by $K S^C e^{Cl}$ there
by the second test and the length bound. In that theorem
take the common choices of spans for all prefixes. We
obtain a smaller convex domain $E'$ and at most
$\exp(S^{o(1)})$ fixed convex partitions, one of which
at $B$ records each requested span. This means the
realized cell determines the span, with diameter at most
$u^{.46}$ in projection onto it. The original and
auxiliary lists meet the count and activity requirements
of Theorem~\ref{rf:main} with
\[
          a_h=(X_i/S)v_h,\qquad b_h'=(X_i/S)^2m_h
\]
as slopes and offsets at scale $S$. At most
$\lceil u^{.91}\rceil$ recorded names are needed per cell.
Within distance $C/S$ of any point, at most
$\exp(S^{o(1)})$ strings of cell indices can occur over
all words of $O(T)$ choices of partitions. The discarded
measure and possible failure of recording cost
$O(e^{-S^{.4}})$ per prefix. We can discard domains with
$\Gamma(E')<e^{-S^{.2}}$ and cells and strings of measure
zero. These estimates are used before selecting a prefix
from $B$.

Apply Theorem~\ref{rf:main} and Corollary~\ref{rf:hinge} on $E'$
at $G=B$. Use the whole prescribed family of partitions,
including a trivial one for padding. A word $\omega$
is a sequence of partitions, with repetitions allowed,
of length at most
\[
                 {T_{\rm w}}=\lfloor10^{-5}T\rfloor .
\]
For each word we obtain a field $h_\omega(B)$,
$h_\varnothing=0$. For either a prefix sum $h_\omega$ or
a single increment $h_{\omega i}-h_\omega$ write
$d_\omega$ for the field being tested. On each fixed
string of positive probability the field has a smooth
extension by Lemma~\ref{rf:smooth}, satisfying
\begin{equation}\label{lc:pi:derivative}
  \|d_\omega\|\le H=u^{.46},\qquad
                      \|D_B d_\omega\|_{\HS}\le S^{.05}.
\end{equation}
Here the norm estimate uses ${T_{\rm w}}\sqrt{\lceil u^{.91}\rceil}
=o(H)$. The fields do not depend on the convex test
functions in Theorem~\ref{rf:main}. We shall specify those later
in Section~\ref{lc:cl:section}.

Outside conditional probability $e^{-S^{.1}}$ on $E'$,
each field has a correction $\widetilde d_\omega$
satisfying on $|z_h(B)|\le10^6 T$
\begin{equation}\label{lc:pi:correct}
 \begin{split}
 \|d_\omega-\widetilde d_\omega\|&\le {T_{\rm w}} S^{-.003},\\
 v_h\cdot\widetilde d_\omega&\ge-S^{-2+.000205},\qquad
 v_h\cdot h_\omega\le v_h\cdot B/S+O(S^{-.003})
 \end{split}
\end{equation}
apart from $KS^{-1000}$ omissions per list and field.
The last estimate is for nonempty words. These follow
from the summed inequalities of the corollary with
\eqref{lc:in:convex}, adding corrections for a prefix.
The factor $X_i/S$ is bounded above and below. When
$\omega$ records $D_i$ we have on the same band
\begin{equation}\label{lc:pi:sat}
     |v_h\cdot(h_\omega-B/S)|\le C\beta^2+O(S^{-.003})
                  \qquad(\dist(v_h,D_i)\le\beta)
\end{equation}
with the same omissions by the tube estimate there.
On the active rows
\[
                u^{-100\gamma}/2\le m_v:=v_h\cdot B/S\le2 .
\]
Thus the zero word also meets the upper bound there.

Call each selected grid position a letter, including
its chosen partition. A word of letters uses those
partitions in order. Once $B$ is given, only the words
of these realized letters are used. Padding if necessary,
their alphabet has a deterministic size
$2\le M_{\rm a}\le S^{C_M}$ with fixed $C_M$.
There are at most $\exp(O(T^2))$ such words. This is
a different bound from the number of locally possible
cell strings used when varying $B$. In pointwise bounds
on a convex combination of words we add the row
deficits with the absolute coefficients. This bounds
the omissions without a union over the words.

\subsection{Counts on the retained rows}\label{lc:in:strips}

\subsubsection{The remaining Gaussian variable}
Write
\begin{equation}\label{lc:in:post}
 \begin{gathered}
    g=r_B B+(\sigma_0/S)G_r,\qquad
       \sigma=(X_i/S)\sigma_0,\qquad
       \widetilde N=G_r-(\sigma/X_i)g .
 \end{gathered}
\end{equation}
Given $B$ and all the choices in Section~\ref{lc:pi:section},
$G_r$ is standard normal. This conditioning uses the choices
made from $B$ before imposing any tests on $g$.
The heights take the form
$b_h'+\sigma v_h\cdot G_r$ with prescribed $b_h'$.
In the opposite conditioning $\widetilde N$ is centered
Gaussian independent of $g$ with covariance at most the
identity. For a letter at its grid put
\begin{equation}\label{lc:in:moments}
 \begin{gathered}
    q_h=p_h^*\varphi(z_h),\quad
    q_h^t=p_h^*(2t)^{-1}\ind_{\{|z_h|\le t\}},\qquad
    A=A(q),\quad b_q=b(q),\quad Z=Z(q),\\
    A_m=A_m(q),\quad D_q=\sum q_h d_h,\quad
                 R_0=k_b+Z+D_q,\\
               R_1=R_0+A_m,\qquad R_2=R_1+\|b_q\|.
 \end{gathered}
\end{equation}
A superscript $t$ denotes evaluation at $q^t$. Different
evaluations of the heights use the same letter. Replacing
$q_h$ by zero for $z_h>\tau T^2$ costs less than every
fixed inverse power of $S$, even for its first height
moment, since $\sum p_h^*\le C$.

\subsubsection{Width comparisons}
For $\tau\le t\le R_{\rm s}=\tau u^{.0003\rho}$ and
a prescribed $0\le c_h^\circ\le1$ put
$A_c(q)=\sum c_h^\circ q_h$. Off conditional probability
$\exp(-u^\zeta)$ we have $A\le u^{.001}/2$ and
\begin{equation}\label{lc:in:width}
 \begin{split}
 |A_c(q^t)-A_c(q)|+\Big|\sum p_h^*c_h^\circ f_h(z_h)\Big|
           &\le u^{-c_2}(k_b+A_c(q)),\\
 \|M(q^t)-M(q)\|_{\HS}
       +\Big\|\sum p_h^* v_h v_h^\top f_h(z_h)\Big\|_{\HS}
           &\le u^{-c_2}R_0 .
 \end{split}
\end{equation}
Here $f_h$ are prescribed, supported on $[-t,t]$, with
Lebesgue integral zero and total variation at most
$u^{.001\rho}/t$. We use these estimates at prescribed
widths and functions, in particular for $c_h^\circ$
equal to $1,c'_h,d_h$. The failure rate holds also over
$\exp(O(T^4))$ such choices, including choices of words
from the realized letters.

Apply Theorem~\ref{st:comparison} with $s=\tau$,
$R=R_{\rm s}$, $k=k_b$, and $\rho,d,\ell,\zeta$ as
in \eqref{lc:in:powers}. If necessary divide all $v_h$
at the position by a common factor $1+O(S^{-2})$
so the lengths are at most one, and multiply $\sigma$
by this factor. The heights are identical. The doubled
radius in \eqref{lc:in:price} and the slack in the powers
cover this normalization. The variation adjustment costs
$u^{.001\rho}$ against the saving $u^{-.1\rho}$. The
mark assumption follows from \eqref{lc:in:price} since
$a_0>10^7\rho$. We have $k_b,\tau\ge e^{-u^\zeta}$ and
$R_{\rm s}u^{3\rho}\le\min(1,\sigma)$ eventually.

For the stronger tube and spectral bounds needed also
in Theorem~\ref{st:ibp}, take
$\tau\le t\le R_{\rm s}u^{1.03\rho}$. The mass under
$q^t$ within distance $u^{-d}$ of any subspace of
dimension at most $u^{10^6\rho}$ is bounded by
$k_bu^{-3p}$ by \eqref{lc:eq:tube}. In particular this
holds for rows making an angle of sine below $u^{-d}$
with any given direction. Thus Lemma~\ref{st:ky} and Proposition~\ref{st:positivebound}, at prescribed dyadic widths including
the endpoints and $\tau T^2$, give
\[
    \|M(q^t)\|_{\operatorname{op}}\le 2 k_b u^{5d},\qquad A(q^t)\le u^{6d}.
\]
Indeed the upper bound for the far-pair norm is
$k_b+u^{4d}Z(p^*)/\sigma$ up to a bounded factor.
We used $Z(p^*)\le k_b u^\ell$ by \eqref{lc:in:enlarged}.
The failure probability at each width is at most
$\exp(-u^{\ell/2})$. Positive order and the next dyadic
width give the operator bound $k_b u^{.002\rho}$
throughout. The mass estimate at $\tau T^2$ gives
$A\le 2T^2 u^{6d}+o(1)$ by the exponential cutoff.

\paragraph{Divergence.}
For the same reason, for
prescribed absolutely continuous $T_h$ supported on
$[-w,w]$ with total variation of $T_h'$ at most
$u^{.001\rho}/w$,
\begin{equation}\label{lc:in:ste}
 \begin{split}
 U&=\sigma^{-1}\sum p_h^* v_h T_h(z_h),\qquad
            \mathcal D U=G_r\cdot U-\operatorname{div}_{G_r} U,\\
 |\mathcal D U|&\le u^{-1000\delta}
              \big(R_0+(\sigma/w)\|U\|\big).
 \end{split}
\end{equation}
This is Theorem~\ref{st:ibp} with the exponent called
$b$ there taken equal to $c_2$. In particular
$w u^{2c_2}\le\min(R_{\rm s},\tau u^{.0004\rho})$,
$100\zeta<c_2<\rho/10^4$ and $c_2/2>1000\delta$.
Use the same conditional precision as in \eqref{lc:in:width}.

\subsubsection{Centering against the exponential density}

For a common function $f$ define
\[
 \begin{aligned}
 I(f)&=\int e^{-z}f(z)\dd z,&
 \mathcal Q[f]&=\frac1K\sum_h l_h f(z_h),\\
 \mathcal V[f]&=\frac1K\sum_h l_h v_h f(z_h),&
 \mathcal M[f]&=\frac1K\sum_h l_h v_hv_h^\top f(z_h).
 \end{aligned}
\]
For prescribed $f$ supported on $[-w,w]$ with $I(f)=0$
and total variation at most $u^{3\delta}/w$ we claim
\begin{equation}\label{lc:in:centered}
     \|\mathcal V[f]\|\le u^{-100\delta}R_1,\qquad
       |\mathcal Q[f]|\le u^{-100\delta}R_2
\end{equation}
for selected positions on $E_B$, off a set of arbitrary
polynomial precision on the joint law. Here $f$ is prescribed
independently of the observations. We may use polynomially
many such tests. The candidate and upper count conditions at $g$ are not used.

For the vector bound allow variation up to $u^{6\delta}/w$.
Take
\[
          \Pi_f(z)=e^z\int_{-\infty}^z e^{-y}f(y)\dd y .
\]
Then $\Pi_f'=\Pi_f+f$ almost everywhere, $\Pi_f$ is supported
on $[-w,w]$, $\|\Pi_f\|_\infty\lesssim u^{6\delta}$ and
$\Pi_f'$ has variation $O(u^{6\delta}/w)$. In the definition
of $U$ in \eqref{lc:in:ste} take
$T_h=a_h \Pi_f/\|v_h\|^2$ with multipliers $a_h$ of size at most ${T} $,
deterministic or depending only on independent auxiliary
noise. By \eqref{lc:in:post},
\begin{equation}\label{lc:in:reverse}
 \begin{split}
  \frac1K\sum_h l_h a_h f(z_h)
   ={}&-\mathcal D U+\widetilde N\cdot U\\
      &+\frac1K\sum_h l_h a_h \Pi_f(z_h)
                   \left(\frac{v_h\cdot g}{X_i\|v_h\|^2}-1\right).
 \end{split}
\end{equation}
The last term is $O(w u^{7\delta}R_1)$. Indeed on the
support we have
\[
 \left|\frac{v_h\cdot g}{X_i\|v_h\|^2}-1\right|
                    \lesssim T c'_h
\]
since $v_h\cdot g/X_i=m_h+z_h/X_i^2$.
Use \eqref{lc:in:width} at $w$ with $c'_h$ and
$X_i^{-2}\lesssim\kappa\le c'_h$.

\paragraph{A comparison made from $g$ alone.}
To estimate the middle term we need a replacement for
$l_h$ which does not use $B$. At each position the near
list $|z_h(g)|\le1.2$ has length $O(K)$ on
\eqref{lc:in:convex} off arbitrary precision even without
upper bounds at $g$. Indeed given $g$ all but a
negligible fraction of this list satisfy \eqref{lc:an:close}
by the scalar tail and Markov, hence are in the enlarged
band. Once the length is bounded we may use the absolute
omission bound. In this conditioning also require
$|v_h\cdot\widetilde N|\le T$ on the near list up to
negligible counts and first moments. Both tests use
the ordinary law before restriction.

Use the working list with $m_h>u^{-100\gamma}$ and
minimize the Hilbert--Schmidt norm of its remaining
strip matrix at width $w$ after deleting any subset
of rows within distance $\beta$ of some subspace of
dimension at most $u^{.91}$. Use the resulting indicators
$\bar l_h$, zero on rows below the $m_h$ cutoff.
This is a finite choice given $g$ since only the subset
matters. The actual subspace deletion is available as
a competitor. On the strip the active restriction
$|z_h(B)|\le.5$ costs at most $O(S^{-100})$ in normalized
mass after the $m_h$ cutoff, by \eqref{lc:an:close}. Thus the
minimum is at most $Z(q^w)+O(S^{-100})$. For either
remaining matrix its mass on either deletion set is
at most twice the trace against the corresponding
projection, hence bounded by $2u^{.455}$ times its
Hilbert--Schmidt norm. Outside these two deletion sets
the indicators coincide up to the negligible omissions.
Use \eqref{lc:in:width} to get
\begin{equation}\label{lc:in:canonical}
       \frac1{wK}\sum_{|z_h|\le w}|l_h-\bar l_h|
                                  \le u^{.46} R_1 .
\end{equation}

Replace $l_h$ by $\bar l_h$ in $U$, calling the result
$\bar U$. By the tails just proved,
\[
    \|U-\bar U\|+|\widetilde N\cdot(U-\bar U)|
       \lesssim (w/\sigma)u^{.46+7\delta}R_1 .
\]
Given $g$ and independent auxiliary noise, $\bar U$ is
fixed and $\widetilde N$ has covariance at most the
identity. Apply a scalar Gaussian tail and restore $U$
in the norm to obtain
\begin{equation}\label{lc:in:revbound}
          |\widetilde N\cdot U|
              \le {T}\|U\|+O(u^{-.4}R_1).
\end{equation}
Only this reverse estimate uses the replacement.

Take $a_h$ to be $v_h\cdot N_1$ clipped at $\pm {T} $
for an independent standard Gaussian $N_1$. Given all
original data and the history, up to negligible errors
the left side of \eqref{lc:in:reverse} is $N_1\cdot\mathcal V[f]$
and
\[
 U=\frac1{\sigma}\left(
       \frac1K\sum_h l_h \Pi_f(z_h)
                   \frac{v_h v_h^\top}{\|v_h\|^2}\right)N_1 .
\]
Indeed the clipping errors are negligible by summing
the individual projection tails over the bounded list.
By the pair expansion for the Hilbert--Schmidt norm,
the matrix in parentheses has norm $O(wu^{6\delta}Z(q^w))$
in that norm. For any fixed matrix $C'$ the norm of
$C'N_1$ is at most ${T} \|C'\|_{\HS}$ off probability
smaller than every fixed inverse power, by
\eqref{lc:pl:tu:rotation} at a sufficiently large multiple
of $T$ and Markov's inequality.
Thus $\|U\|\lesssim (w/\sigma)u^{7\delta}R_1$ by
\eqref{lc:in:width}. Equations \eqref{lc:in:ste},
\eqref{lc:in:reverse} and \eqref{lc:in:revbound} give
\[
               |N_1\cdot\mathcal V[f]|\le u^{-900\delta}R_1 .
\]
Conditionally on the original data and history the
absolute projection is at least half the vector norm
with fixed positive probability. This proves the vector
part of \eqref{lc:in:centered} with the increased variation
allowance.

For the scalar part use the original variation bound
and $a_h=1$. In $\sigma U$ dropping the denominators
$\|v_h\|^2$ costs $O(w u^{3\delta}R_1)$ by
\eqref{lc:in:width} for $c'_h$. Here $\Pi_f$ has variation
and supremum norm $O(u^{3\delta})$, and
$|I(\Pi_f/w)|\lesssim u^{3\delta}$. Apply the vector
estimate to
\[
                    \Pi_f/w-I(\Pi_f/w)\psi_0 ,
\]
whose variation is $O(u^{4\delta}/w)$. Since
$\mathcal V[\psi_0]=(1+\tau)b_q$ up to negligible errors,
this gives $\|U\|\lesssim(w/\sigma)u^{4\delta}R_2$.
Now \eqref{lc:in:ste}, \eqref{lc:in:reverse} and
\eqref{lc:in:revbound} prove the scalar estimate.

One consequence used below is
\begin{equation}\label{lc:in:height}
    \left\|\sum_h q_h z_h v_h\right\|
      \le \tau\big(\|b_q\|+2u^{-100\delta}R_1\big).
\end{equation}
Indeed $(z/\tau-1/(1+\tau))\varphi(z)$ has zero
integral against $e^{-z}$ and variation $O(1/\tau)$.
Truncate at $\tau {T} ^2$ and restore zero integral by
subtracting a negligible multiple of $\psi_0$ before
applying \eqref{lc:in:centered}.

The same scalar estimate applied to
$f=\varphi\ind_{[0,\eta_0]}-I(\varphi\ind_{[0,\eta_0]})\psi_0$
gives
\begin{equation}\label{lc:in:tiny}
             \sum_{0\le z_h\le\eta_0}q_h
               \le u^{-100\delta}R_2+O(S^{-100}).
\end{equation}
Here $I(\varphi\ind_{[0,\eta_0]})\le\eta_0/\tau$, and
$A\le u^{.001}$. This is where a small positive shift
in the upper count at a rounded candidate is handled.

\subsection{Clipped projections on the original list}\label{lc:cl:section}

The previous section concerns narrow counts on the retained
rows. For the shifts produced by the refinement we also
need lower bounds for their scalar products with $b_q$.
We will prove a stronger estimate for projections clipped
very close to zero. The clipping allows a change of variables
with a well controlled multiplicity. We work at the original
$g$ and an actual candidate meeting \eqref{lc:in:broad},
before any motion. The estimates hold to arbitrary precision
on the hypotheses already imposed, simultaneously over
the relevant prefixes and fields.

\subsubsection{Smooth comparison functions and broad bounds}

Write $F_\tau(z)=1-e^{-z_+/\tau}$. Fix a smooth
probability density on $[1/2,1]$. At scales $w/8,w/4,w/2$
take the cumulative distribution functions of the products
of these scales with a variable $Y_1$ of that density.
There is a signed linear combination $P$ of the three
functions, with bounded coefficients summing to one, for
which
\begin{equation}\label{lc:cl:match}
             I(P')=I(\varphi),\qquad I(zP')=I(z\varphi).
\end{equation}
Indeed the rows in the linear system are $1,\E e^{-sY_1},
\E sY_1 e^{-sY_1}$ at the three scales $s$. Subtract the
first row from the second and divide by $w$, and replace
the third by its sum with the original second minus the
first, divided by $w^2$. The limits are nonzero multiples
of the Vandermonde rows at the three ratios. The transformed
targets are bounded by the first two moments of the
exponential of mean $\tau\le w$. Thus $P$ has derivative
supported in $[w/16,w/2]$ with
$\|P^{(j)}\|_\infty+\operatorname{TV}(P^{(j)})\lesssim_j w^{-j}$
for $j\ge1$.

For a prefix or an increment $d_\omega$ put
\[
         t=S^{-.0003},\qquad r_h=v_h\cdot d_\omega,\qquad
                    \alpha_h=\max(-t,\min(t,r_h)).
\]
Use $p_h=1/K$ on the working
list. For $p^+$ in \eqref{lc:in:broad}, $\sum p_h^+(1+|z_h|)\le
C{T}$ by \eqref{lc:eq:hinge} and the tail bound. For $z_h\ge-3$
we may use \eqref{lc:pi:correct}, up to $O(KS^{-1000})$ rows.
Indeed above $6\cdot10^5{T}$ the count and first moment
are negligible by \eqref{lc:eq:hinge} and the tail integration.
On the remaining band use the regression given $g$
with marginal noise at most $2\sigma_0$ to put the
$B$-heights within $10^6{T}$, allowing the indicated
omissions. Thus $r_h\ge -t$ there, by the norm error of
\eqref{lc:pi:correct}. On $I_B$ also $r_h\le3$ with the
same omissions, subtracting the preceding lower estimate
for an increment.

In a band $|z_h|\le .1$ the normalized mass
$\sum p_h(1-l_h)$ restricted to that band is at most
$S^{o(1)}k_b$, for the candidate. Indeed the rows with
$m_h\le u^{-100\gamma}$ there cost $O(k_b u^{\ell/2})$
by \eqref{lc:in:broad}, and \eqref{lc:an:close} handles the
active height restriction. For $\dist(v_h,D_i)\le\beta$
test the matrix of $p^+$ on the projection onto $D_i$,
giving a bound $2u^{.455}Z(p^+)$. In particular
\begin{equation}\label{lc:cl:delete}
  \sum p_h(1-l_h)\big(\varphi(z_h)+|P'(z_h)|+|P''(z_h)|\big)
                                     \le S^{o(1)} k_b .
\end{equation}
For the exponential outside the band use the count on
$z_h\ge0$ and exponential decay. Each fixed power of $u$
is $S^{o(1)}$ here. In this section any such losses
multiply a strict power saving in $S$.

\subsubsection{Two changes of variables}

We show, for each
\[
 f\in\{\varphi-Q_0',\quad P'-Q_0',\quad P''-Q_1'\},
\]
simultaneously for all the increments and prefixes,
\begin{equation}\label{lc:cl:test}
       \left|\sum p_h\alpha_h f(z_h)\right|
                                     \le S^{-.00004} k_b .
\end{equation}
All these $f$ have $I(f)=I(zf)=0$ by \eqref{lc:in:broadhinge},
\eqref{lc:cl:match} and integration by parts. Define
\[
    H_f(z)=-\int_0^\infty e^{-s} f(z+s)\dd s,\qquad
    K_f(z)=-\int_0^\infty e^{-s} H_f(z+s)\dd s .
\]
Then $H_f'-H_f=f$ and $K_f'-K_f=H_f$ almost everywhere.
Also $I(H_f)=-I(zf)=0$. Thus both primitives vanish below
$-3$, and are bounded and Lipschitz with constants
$u^{O(1)}=S^{o(1)}$. The two moments ensure that the
support property persists through both integrations.

Use $B=r_B g+(\sigma_0/S)N'$ and hold $N'$ and the
independent supplies fixed. For a word of the prescribed
partitions and a fixed string of cell indices use the
extension in \eqref{lc:pi:derivative}. First adjoin an
independent standard Gaussian $W_1$ and let $L_h$ be
$v_h\cdot W_1$ clipped at $\pm{T}$. For the vector test set
\[
               U=\sum p_h L_h\alpha_h K_f(z_h)v_h .
\]
On the testing set
\begin{equation}\label{lc:cl:norm}
  \|U\|+\|D_g U/X_i\|_{\HS}
                 \le S^{o(1)}(t+S^{-.95})k_b ,
\end{equation}
where for the first term we impose an additional event
of probability at least $.99$ in $W_1$ at any chosen
point and field. Indeed without clipping $L_h$ the
matrix multiplying $W_1$ has Hilbert--Schmidt norm at
most $S^{o(1)}t k_b$, by \eqref{lc:in:broad} and the squared
Gram expansion. Apply the second moment bound. The sum
of the absolute clipping errors, with the same coefficients,
is at most $S^{-100}$ with probability tending to one,
by individual Gaussian tails and the mass bound.

For the derivative, the part from $K_f$ after dividing
by $X_i$ is a signed matrix with weights bounded by
$S^{o(1)}t p_h^+$. The remaining part is a product of
the matrix
\[
 \sum p_h L_h K_f(z_h)\ind_{\{|r_h|<t\}} v_h v_h^\top
\]
and $D_g d_\omega/X_i$. Its Hilbert--Schmidt norm
and the absolute value of its trace are at most
$S^{-.95+o(1)}k_b$ by the two Hilbert--Schmidt bounds.
We use almost everywhere derivatives of Lipschitz functions,
with the usual zero derivative on level sets of positive
measure. The same estimates as for the derivative give
the following two-point bound for points in the testing
set for a fixed string,
\[
       \|U(g_1)-U(g_2)\|\le
              X_i S^{o(1)}(t+S^{-.95}) k_b\|g_1-g_2\| .
\]
To check it, split the two factors in each summand.
For $K_f$ use its scalar secant times
$X_i v_h\cdot(g_1-g_2)$, and for the clipping use a
secant in $[0,1]$ times the projection of the field
difference. The supports are contained in the union
of the two endpoint bands $z_h\ge-3$. The field
extension has global Lipschitz constant at most $S^{.05}$
in $B$, and the two broad matrix bounds apply separately.
No derivative of the partition selector is taken.

For fixed $W_1,N'$ consider the maps
\[
             g\longmapsto g\pm\frac{t^{-5/6}}{X_i k_b}U(g).
\]
They are injective on the testing set for each string
by the two-point bound. By \eqref{lc:cl:norm} the displacements
are $o(1/S)$ and the squared Hilbert--Schmidt errors in
the logarithms of the determinants are $o(1)$.
Indeed, for $\|A\|_{\mathrm{op}}\le1/2$ use
$|\log\det(I+A)-\tr A|\le 2\|A\|_{\HS}^2$, obtained by
integrating $\tr((I+sA)^{-1}A)$ for $0\le s\le1$.
For any image point its possible source values of $B$
are within $o(1/S)$ of the corresponding affine transform
of that point. Thus even after allowing all strings and
all words, their multiplicity per sign is bounded by
$\exp(S^{o(1)})$ by the partition bound in
Subsection~\ref{lc:pi:section}. On a violation
of
\begin{equation}\label{lc:cl:div}
          |\operatorname{div}U-g\cdot U|/X_i
                                         \le t^{2/3} k_b
\end{equation}
one of the signs gives logarithmic Gaussian Jacobian at
least $t^{-1/6}-o(1)=S^{.00005}-o(1)$, using the linear
trace term and the Gaussian density ratio. By
Lemma~\ref{bg:area}, summing the image estimates with multiplicity,
the probability of any such violation on the testing
sets is smaller than every fixed inverse power of $S$.
This uses the original Gaussian density of $g$.
Conditioning that density on a selected cell would not
justify the calculation.

Expand \eqref{lc:cl:div}. In the trace term from $K_f'$
and in the scalar product, replacing respectively
$\|v_h\|^2$ and $v_h\cdot g/X_i=m_h+z_h/X_i^2$
by one costs $S^{o(1)}t k_b$ by \eqref{lc:in:broad} and the
first height moment. The other trace term was bounded
above. Thus $|\sum p_h L_h\alpha_h H_f(z_h)|\le
2t^{2/3}k_b$. Removing the clipping of $L_h$ costs at
most $S^{-100}$ under an extra condition of probability
at least $.99$ given an individual testing point and
field. If the norm below exceeded its bound, select such
a field before drawing $W_1$. Its Gaussian projection
exceeds half its norm in absolute value with probability
greater than $.5$, still with positive probability after
the additional conditions. Integration proves, off
arbitrary polynomial probability,
\[
              \left\|\sum p_h\alpha_h H_f(z_h)v_h\right\|
                                           \le t^{1/2}k_b
\]
simultaneously. For the scalar test take the vector in
this display as $U$. Its derivatives, trace correction
and secant have the previous bounds with $H_f$ in place
of $K_f$, allowing fixed powers of $u$. Use the new
norm bound and the factor $t^{-1/3}$ in place of
$t^{-5/6}$. The same argument gives \eqref{lc:cl:div} with
right side $t^{1/6}k_b$. Now $H_f'-H_f=f$ gives
\eqref{lc:cl:test}, since $2t^{1/6}\le S^{-.00004}$
eventually.

\subsubsection{Lower bounds for the clipped sums}

For $j=0,1$ write
\[
    \omega_h=\min(1,t/|r_h|),\qquad
       b_*=\sum p_h\omega_h Q_j'(z_h)v_h ,
\]
taking $\omega_h=1$ at zero. By \eqref{lc:in:broad},
\[
 \sum p_h^+(1-\omega_h)
       \le t^{-2}\sum p_h^+ r_h^2\le S^{.0006+o(1)} k_b.
\]
Thus $\|b_*\|\le S^{.00065}k_b$ and
$\sum p_h(1-\omega_h)Q_j(z_h)\le S^{.00065}k_b$ using
the first moment tail above $6\cdot10^5{T}$ for the
latter bound.

Use now the opposite conditioning, writing
$g=r_BB+(\sigma_0/S)N''$ with $N''$ independent of $B$.
For fixed $N''$ and at each prescribed candidate form
the convex function
\[
             F_{N''}(x)=\sum p_h
                      Q_j(z_h(r_B x+(\sigma_0/S)N'')).
\]
An affine minorant at the observed point $B$ is
\[
       \sum p_h\omega_h Q_j(z_h(g))
                         + X_i r_B b_*\cdot(x-B)
\]
by convexity and nonnegativity. Use as a test function
the supremum of all affine minorants of $F_{N''}$ of
slope norm at most $D_*=X_i r_B S^{.00065}k_b$, divided
by $D_*$. It is nonnegative, finite, convex and
one-Lipschitz. It equals the infimal convolution of
$F_{N''}/D_*$ with the norm, since the latter is convex,
one-Lipschitz and lies above all the normalized minorants,
and is the supremum of its supporting affine functions.
This representation also shows measurability, by a
countable dense infimum. The displayed minorant gives
an approximate subgradient $b_*/(S^{.00065}k_b)$ of this
test at $B$ with error at most $1/(X_i r_B)<1$.
The test functions are fixed given $N''$, the field
construction is independent of their choice, and $N''$
is independent of $B$.
Apply the weak inequality of Theorem~\ref{rf:main}
and integrate, to get
\[
           b_*\cdot d_\omega\ge -{T_{\rm w}} S^{-.00235}k_b .
\]
For a prefix use the same subgradient on every increment.
The upper bound follows from $\alpha_h\le r_h$ on the
relevant rows up to the indicated omissions and the
full vector bound in \eqref{lc:in:broad}. We have proved
\begin{equation}\label{lc:cl:bounds}
 -{T_{\rm w}} S^{-.00235} k_b
 \le\sum p_h\alpha_h Q_j'(z_h)
 \le C H u^{\ell/2} k_b .
\end{equation}

\paragraph{Consequences for the motion.}
Let $E_0=S^{-.00003}k_b$ and
$m_\omega=(b_q\cdot d_\omega)_+$. Set
$\rho_h=\min(4,(r_h-t)_+)$. On the active rows
$r_h=\alpha_h+\rho_h$ up to $O(K S^{-1000})$ omissions
for this field. The preceding bounds imply
\begin{equation}\label{lc:cl:out}
 \begin{aligned}
    b_q\cdot d_\omega&\ge -E_0,&
     \sum q_h\rho_h&\le m_\omega+E_0,\\
   \left|\sum p_h^*\alpha_h P'(z_h)-\sum q_h\alpha_h\right|
       &\le E_0,&
   \left|\sum p_h^*\alpha_h P''(z_h)\right|
       &\le C H u^{\ell/2} k_b,\\
             \sum_{z_h\ge-.2}p_h\alpha_h^2
       &\le S^{-.00009}k_b .
 \end{aligned}
\end{equation}
Indeed the clipped sum against $q_h$ is at least
$-E_0/2$ by \eqref{lc:cl:test}, \eqref{lc:cl:bounds} and
\eqref{lc:cl:delete}, giving the first line. Subtract
two tests for the second line and use the bounds for
$j=1$. For the last line first use the corrected vector
in \eqref{lc:pi:correct}, with $x_h=v_h\cdot\widetilde d_\omega$.
Because $Q_0'$ is bounded below on the band, the sum with
$\min(t^2,x_h^2)$ in place of $\alpha_h^2$ is bounded by
\[
 C t\sum p_h Q_0'(z_h)|x_h|
      \le C t\left((H+1)u^{\ell/2}k_b+
                                    S^{-2+.000205}\right).
\]
Here we used the full signed sum and twice the negative
part, allowing the negligible omissions and high tail.
The right side is $o(S^{-.00009} k_b)$ since $k_b\ge S^{-2}$.
Restoring $d_\omega$ costs $O(S^{-.003+o(1)}k_b)$ by
Cauchy--Schwarz for the matrix of $p^+$, using
$|\min(t^2,x^2)-\min(t^2,y^2)|\le|x^2-y^2|$.
This proves the remaining line. These conclusions apply
before selecting any of the words for a witness.

\subsection{Moving the conditional Gaussian sample}\label{lc:mv:section}

\begin{lem}\label{lc:in:pack}
At a fixed group, level, component index and tolerance,
the event that the candidate is selected and meets
\eqref{lc:in:broad} but fails \eqref{lc:in:profile}, on the
assignments with the restrictions through
Section~\ref{lc:sec:heights}, has probability
$O(u^{-6\gamma}/\mathfrak b)$ up to arbitrary precision.
\end{lem}

The proof occupies this and the next two subsections. Work
on the stated event, imposing all the estimates above
at the prescribed precisions. Use the candidate $i$
and its letter. Before drawing an independent standard
Gaussian $W'$ require all choices of candidate and letter
to have been made. Require the mark
\begin{equation}\label{lc:mv:mark}
                         W'\cdot b_q\ge\|b_q\|/2 .
\end{equation}
This costs only a fixed probability factor. We will
impose further ordinary tests and one more localized
exclusion. We show that none of a family of paths can
return to this remaining set of marked sources in a
prescribed interval of times.

\subsubsection{Displacements}
Condition on $B$. The pair $(G_r,W')$ is independent
standard Gaussian before the mark and the restrictions.
Use the construction of Proposition~\ref{fl:boost} with
one group per letter, using
\[
 \epsilon_{\rm i}=T^{-4},\quad \alpha=T^{-5},\quad
 \delta_{\rm o}=10^8(\log T)/T,\quad
 r_*=1+\delta_{\rm o}/16,\qquad
 a_j=\frac{r_*^{-(j-1)}}{\sum_{l=1}^{{T_{\rm w}}} r_*^{-(l-1)}} .
\]
For each letter $i$ take all choices
\begin{equation}\label{lc:eq:choice}
      h=\sum_{j=1}^{{T_{\rm w}}}a_j h_{\omega_j i}
              +\alpha h_{\omega_*}+W,\quad
       |\omega_j|\le j-1,\quad|\omega_*|\le{T_{\rm w}},\quad W\in\mathcal W .
\end{equation}
In particular $W$ can be any one of the auxiliary vectors,
independently of the required last letter. There are at
most $K_{\rm a}=(1+M_{\rm a})(2M_{\rm a})^{({T_{\rm w}}+1)^2}$
choices per group. Maximize $b_q\cdot h$ for the required
letter at the marked source, term by term, with fixed ties.
Write
\[
           m_*=(b_q\cdot h)_+,\qquad \mathcal U=J_s m_*,
             \qquad m_{\rm aux}=\max_{W\in\mathcal W} b_q\cdot W .
\]
Consider the convex hull of $h$ and $h+(h-h')/s$
over the other choices $h'$, using $s=\epsilon_{\rm i}$
for the same letter and $s=\delta_{\rm o}$ otherwise.

For every $d_*$ in this hull,
\begin{equation}\label{lc:mv:boost}
 \begin{gathered}
  b_q\cdot d_*\ge(15/16)m_*-C T^4 E_0,\qquad
             d_*=\sum_\omega c_\omega h_\omega,\qquad
             \sum |c_\omega|\le C T^4,\\
  \sum |c_\omega|(b_q\cdot h_\omega)_+
                                 \le C T^4(m_*+E_0).
 \end{gathered}
\end{equation}
In these sums include the auxiliary vectors as extra
terms indexed by $\omega$. Indeed by \eqref{lc:cl:out}
the functional $b_q\cdot h_\omega$ on words is bounded
below by $-E_0$ and decreases by at most $E_0$ upon
appending a letter. We have
$r_*^{-({T_{\rm w}}-1)}\le\alpha\delta_{\rm o}/16$ eventually.
Apply Proposition~\ref{fl:boost} to the word part,
including its positive-part bound for every competitor.
The auxiliary part has value at least $m_{\rm aux}\ge0$
even after extrapolation since the same choices are
available for every letter. In particular
$m_{\rm aux}\le m_*+2E_0$, and the positive part of the
selected word combination is at most $m_*$. Expanding
the hull gives \eqref{lc:mv:boost}. Also \eqref{lc:eq:menu}
at $i=j$ gives
\begin{equation}\label{lc:eq:pricegain}
          D_q\le m_*+2E_0+u^{-p/3}A_m+O(S^{-4}).
\end{equation}
Here $q_h\le1/(K\tau)$, $A\le u^{.001}$ and
$\|W_i\|\le u^{.454}$ pay for the omissions.

On the active rows, up to $K S^{-200}$ omissions per
$d_*$, we have
\begin{equation}\label{lc:mv:own}
  |v_h\cdot d_*|\le C T^4,\qquad
  v_h\cdot d_*\ge m_v/2\ge u^{-100\gamma}/4
                                     \quad\text{on deleted rows}.
\end{equation}
For the first use \eqref{lc:pi:correct} and \eqref{lc:eq:menu}.
For the second the required last letter gives
\eqref{lc:pi:sat}, while every competing word meets the
upper bound in \eqref{lc:pi:correct}. The unrestricted word
meets the weak lower bound. As in Proposition~\ref{fl:boost} the resulting lower bound on the hull is
\[
 (1-\alpha/\epsilon_{\rm i})m_v
         -C(\beta^2+S^{-.0029}+u^{-p/2})/\epsilon_{\rm i}.
\]
The error is $o(u^{-100\gamma})$. To justify the omissions
sum the deficits with the absolute coefficients of the
combination. Their normalized sum is at most
$C T^4 H S^{-1000}$. Discard $K S^{-200}$ rows to leave
an additional pointwise error at most $S^{-200}$.
This applies to each convex combination without a union
over words in the row count.

\subsubsection{Paths and endpoint tests}
Use velocities in the conditional coordinates
\begin{equation}\label{lc:mv:vel}
         U_h(G_r,W')=\left(W'+(J_s/V_0)h,\,-G_r\right).
\end{equation}
Take the paths of Theorem~\ref{fl:tree} with the
chosen label \eqref{lc:eq:choice}. These concatenate the
field $U_h$ and comparison fields $U_h+(U_h-U_{h'})/s$
with the two choices of $s$ above. Put
\[
 \begin{gathered}
     t_*=\tau V_0/\sigma_0,\qquad
       g_v=r_B B+(\sigma_0/S)G_v,\\
     G_v=G_r\cos v+W'\sin v,\qquad W_v=W'\cos v-G_r\sin v .
 \end{gathered}
\]
At time $v\in[0,Nt_*]$, the first coordinate is
$G_v+(J_s/V_0)\sin(v)d_*$ for some $d_*$ in the hull.
Indeed variation of constants uses weights
$\cos(v-l)$ for $0\le l\le v$, which are nonnegative
and integrate to $\sin v$ since $Nt_*=o(1)$.
At a return to a marked source at any time in
$[t_*,Nt_*]$ put
\begin{equation}\label{lc:mv:ends}
      n=v/t_*\in[1,N],\qquad
      y'=g_v,\qquad x'=g_v+\frac{\sigma_0 J_s}{S V_0}
                    \sin(v)d_*,\qquad
      s_*=\frac{n\tau J_s X_i}{S}\frac{\sin v}{v}.
\end{equation}
Here $n$ need not be integral. We have exactly
\begin{equation}\label{lc:mv:endheight}
 \begin{split}
  z_h(x')&=z_h(y')+s_*v_h\cdot d_*,\\
  z_h((x')^+)&=z_h(x')+\theta X_i v_h\cdot(x'-z_0),
 \end{split}
\end{equation}
where the continuation data $\theta,z_0$ now belong to
the second source $x'$. Both sources have the same $B$,
group, level and component index. The first candidate
is in the prefix at the second, so \eqref{lc:eq:upper}
holds at $(x')^+$ at the first grid point in this
comparison. All the letter data used below remain those
of the first candidate.

At all marked sources impose \eqref{lc:in:width} at $w,2w$,
the bound $A\le u^{.001}/2$ and \eqref{lc:in:centered}
for the tests below at all selected letters, regardless
of the candidate. Also impose Lemma~\ref{lc:le:velocity}
for each letter using the weights in \eqref{lc:in:moments}
cut off above $\tau T^2$ and the zero rule if the mass
exceeds $u^{.001}$. The components of the profile level sets, selection
tests, available letters, masks and fields are functions of
$B$ and prescribed parameters. The nominated letter and
maximizing field at a source may still depend on that
source. For this prior test one can use
every deterministic grid, on each deterministic prefix,
with the rule defined to be zero on failure of the
selection tests. There are polynomially many rules.
None require the actual assignment as input.

On the active rows given $B$ impose
$|v_h\cdot G_r|,|v_h\cdot W'|\le CT$ up to $K S^{-500}$
omissions by the length bound and scalar tails. On
working passers at $g$ the same holds to the same
accuracy by the count at $g$, the centered tail above
$2S$ imposed in Section~\ref{lc:sec:heights}, and the
reverse regression of \eqref{lc:in:post} given $g$.
At all times the change of these heights under the
pure rotation $g\mapsto g_v$ is at most $C N\tau V_0 T$.
On the active rows by \eqref{lc:mv:own},
\begin{equation}\label{lc:mv:band}
 |z_h(x')-z_h(g)|,\quad |z_h(g_v)-z_h(g)|
   \le C N\tau(V_0 T+J_s T^4)\le w u^{-.95\delta}
\end{equation}
off $O(K S^{-200})$ omissions.

Use superscript $x'$ on quantities evaluated at the
second source. From \eqref{lc:in:width}, positivity and strip
inclusion,
\begin{equation}\label{lc:mv:positive}
      R_0^{x'}\lesssim R_0,\qquad R_1^{x'}\lesssim R_1 .
\end{equation}
Indeed the $w$-strip at one point is contained in the
$2w$-strip at the other up to errors costing $O(S^{-100})$
in the normalized tests. The matrix comparison uses
positive order and the triangle inequality. These bounds
also apply at any $g_v$ satisfying the fixed-time tests.

\subsection{Estimates along the rotation and translation}\label{lc:sec:path}

\subsubsection{The pure rotation}

Use a subscript on $\mathcal Q,\mathcal V,\mathcal M$ to specify the physical
evaluation. At a point meeting the ordinary tests,
with moments evaluated there,
\begin{equation}\label{lc:mv:sm}
 \begin{aligned}
 \|\mathcal V[P']-b_q\|&\le C u^{-100\delta}R_1,&
 |\mathcal Q[P']-A|&\le C u^{-100\delta}R_2,\\
 \|\mathcal V[P''-P']\|&\le C w^{-1}u^{-100\delta}R_1,&
 |\mathcal Q[F_\tau-P]|&\le C w u^{-100\delta}R_2 .
 \end{aligned}
\end{equation}
To see this, apply \eqref{lc:in:centered} to $P'-\varphi$,
$w(P''-P')$ and $(F_\tau-P)/w$. Their $I$ integrals
vanish by \eqref{lc:cl:match} and integration by parts.
For the exponential tails truncate the differences
above $\tau{T}^2$ where needed, keeping $P'$ and
$1-P$ on their full supports above zero. More precisely
write $F_\tau-P$ as $\ind_{\{z\ge0\}}-P$ minus the
exponential tail on the positive half line, truncating
only this last term. Restore zero integral by subtracting
a negligible multiple of $\psi_0$. The resulting variations
are $O(1/\tau)$, and the corrections in the sums are
negligible by the active length bound.

On the pure path write
\[
 B_v=\mathcal V_{g_v}[P'],\qquad M_v=\mathcal M_{g_v}[P''],\qquad
                     A'_v=\mathcal Q_{g_v}[P'] .
\]
At fixed $v$ the ordinary law holds, with $G_v,W_v$
independent and standard given $B$ and the
supplies. Apply \eqref{lc:in:ste} with
$T_h=wP'$ and $G_v$ in place of $G_r$. In that formula
$U=(w/\sigma)B_v$ and $\operatorname{div}U=w\tr M_v$.
Multiplying by $\sigma/w$ and using \eqref{lc:mv:positive},
we obtain on the good fixed-time tests
\[
 |\sigma\tr M_v-G_v\cdot B_v|
         \lesssim u^{-1000\delta}(\sigma/w)(R_0+\|B_v\|).
\]
By \eqref{lc:mv:band}, $\|M_v\|_{\HS}\lesssim R_0/w$ from
the absolute bound on $P''$ and the initial $2w$-strip.
Differentiate to obtain
\[
 \begin{split}
  \dot B_v&=\sigma M_v W_v,\qquad
  \dot A'_v=\sigma W_v\cdot\mathcal V_{g_v}[P''],\\
  \partial_v(W_v\cdot B_v)&=\sigma W_v^\top M_v W_v-G_v\cdot B_v .
 \end{split}
\]
Apply the Gaussian norm, scalar and centered quadratic
tails with $CT$ times the respective norms, before
any restriction to the original source. In particular
\eqref{lc:pl:tu:rotation} applied to a scalar quadratic
form and to its vector gradient bounds its centered $L^p$
norm by $Cp$ times the Hilbert--Schmidt norm of its
matrix. Use $p$ a large multiple of $T$. The trace term
cancels by the divergence estimate, and \eqref{lc:mv:sm}
estimates the vector in the second identity. Hence
\[
 \|\dot B_v\|\lesssim {T}(\sigma/w)R_0,\qquad
 |\dot A'_v|+|\partial_v(W_v\cdot B_v)|
                    \lesssim {T}(\sigma/w)(R_1+\|B_v\|).
\]
Here and below unmarked moments on right sides are at $g$.

The fixed-time bounds give uniform integrated estimates.
Apply the estimates for the rotation first under the
unrestricted joint law of the residual and fresh velocity,
then intersect with source, prefix, letter and mark events.
Indeed, even on failures, the second moments of the
derivative magnitudes for a fixed letter are $u^{O(1)}$
by the bounded list length and individual first and
second powers of the projections of $G_v,W_v$ in the
formulas. Cauchy--Schwarz, Fubini and Markov therefore
bound the integral of each magnitude over failed times
by $Nt_* S^{-30}$ off any ordinary error, on starting
points with the stated hypotheses. One takes sufficient
fixed-time precision before the union over the polynomial
number of letters. First integrate the bound on $B_v$.
Since $\sigma Nt_*/w\lesssim u^{-\delta+1010\gamma}$,
uniformly on $0\le v\le Nt_*$ this yields
\begin{equation}\label{lc:mv:pure}
 \begin{split}
   \|B_v-B_0\|&\lesssim u^{-.9\delta}R_1,\\
   |A'_v-A'_0|+|W_v\cdot B_v-W'\cdot B_0|
                         &\lesssim u^{-.9\delta}R_2 .
 \end{split}
\end{equation}
At zero the ordinary projection tail before marking gives
$|W'\cdot(B_0-b_q)|\lesssim{T} u^{-100\delta}R_1$.
Integrating $\partial_v\mathcal Q_{g_v}[P]=\sigma W_v\cdot B_v$
now gives
\begin{equation}\label{lc:mv:pureramp}
   \frac{\mathcal Q_{g_v}[P]-\mathcal Q_g[P]}{\tau}
        =\frac{\sigma v}{\tau}W'\cdot b_q+O(u^{-.8\delta}R_2).
\end{equation}
Only the smooth estimates have been extended to all times.

\subsubsection{Translation at the end of a rotation}

We now keep track of the projections used in the Taylor
expansion. For one whole word $h_\omega$ use
$r_h,\alpha_h,\rho_h,m_\omega$ of Section~\ref{lc:cl:section}
with $d_\omega=h_\omega$. At all pure points $y'=g_v$
we claim
\begin{equation}\label{lc:mv:word}
 \begin{split}
 |\mathcal V_{y'}[P']\cdot h_\omega-b_q\cdot h_\omega|
        &\lesssim u^{-.9\delta}(R_1+m_\omega)+E_0,\\
 |\mathcal V_{y'}[P'']\cdot h_\omega|
        &\lesssim H u^{\ell/2} k_b+
                      w^{-1}(m_\omega+E_0+u^{-c_2}R_1),\\
 \sum_{|z_h(y')|\le w}p_h^* r_h^2
        &\lesssim w(m_\omega+E_0+u^{-c_2}R_1).
 \end{split}
\end{equation}
Here is why the estimates on the clipped terms persist.
The smooth sums $\sum p_h^*\alpha_h P^{(j)}(z_h(g_v))$,
$j=1,2$, have derivatives
\[
    \sigma W_v\cdot L_{v,\omega,j},\qquad
    L_{v,\omega,j}=\sum p_h^*\alpha_h
                            P^{(j+1)}(z_h(g_v))v_h .
\]
Using \eqref{lc:mv:band} restrict to $z_h(g)\ge-.2$ up to
negligible omissions. Testing on any unit direction and
using Cauchy--Schwarz with \eqref{lc:cl:out} and \eqref{lc:in:broad}
gives
\[
 \|L_{v,\omega,j}\|
       \lesssim w^{-3}(S^{-.00009}k_b)^{1/2}
                    (u^{\ell/2} k_b)^{1/2}+S^{-100}
                                 \le S^{-.00004}k_b .
\]
For fixed $v$ all these vectors are fixed given
$B,G_v$ and the supplies, independently of
$W_v$. Take the simultaneous scalar tail at ${T}^2$ times
the norm over the $\exp(O({T}^2))$ words on the letters,
before restricting to the original source conditions.
For integration over failed times, take the supremum of
the derivative magnitudes over words first. The common
bound $C\sigma w^{-3}\sum p_h^*|v_h\cdot W_v|$ at this
letter has second moment $u^{O(1)}$. The same integration
as in \eqref{lc:mv:pure} therefore gives changes $O(E_0)$
for both sums simultaneously at every time and word.

For the rest use the positive multipliers $\rho_h/4$
in \eqref{lc:in:width} at $g$ for all words. They depend
only on $B$ and the supplies. Since $P'$ has Lebesgue
integral one, use its difference from a normalized
rectangle of width $w$ for the zero integral test.
By \eqref{lc:cl:out},
\[
 \begin{split}
  \left|\sum p_h^*\rho_h P'(z_h)-\sum q_h\rho_h\right|
                &\lesssim u^{-c_2}(k_b+m_\omega+E_0),\\
     \sum_{|z_h|\le2w}p_h^*\rho_h
                &\lesssim w(m_\omega+E_0+u^{-c_2}k_b).
 \end{split}
\]
On the pure path the change of $P'$ is
$O(u^{-.95\delta}/w)$, supported in the original
$2w$-strip up to the omissions. For $P''$ use the absolute
bound $C/w^2$. The square is bounded by
$2\alpha_h^2+8\rho_h$ off negligible omissions,
and $S^{-.00009}=o(wu^{-c_2})$.
These estimates and \eqref{lc:cl:out} prove \eqref{lc:mv:word}.

\paragraph{The auxiliary vectors.}
The same estimates \eqref{lc:mv:word} hold for each vector
$W\in\mathcal W$ in place of $h_\omega$, with
$m_\omega=(b_q\cdot W)_+$ and $r_h=v_h\cdot W$.
To check this take the positive and negative parts of
$r_h$ clipped at one and use both as multipliers in
\eqref{lc:in:width}. On the active rows \eqref{lc:eq:menu}
gives, apart from $KS^{-1000}$ omissions, $|r_h|\le1$
and $(r_h)_-\le u^{-p/3} c'_h+S^{-5}$. Their total
$q$-integral is at most
\[
          m_\omega+2u^{-p/3}A_m+O(S^{-4}).
\]
The omissions cost less than $S^{-100}$ even with the
squared norm bound $H^2$ and the inverse widths.
Argue as for $\rho_h$ in the preceding paragraph
separately on each part. For the square use $r_h^2\le|r_h|$
off the omissions. Since $u^{-p/3}=o(u^{-c_2})$ the
error fits \eqref{lc:mv:word}, which uses $R_1$ including
$A_m$. No derivative of $B\mapsto W$ is used here.

\paragraph{All controls.}
Put $D_0'=m_*+E_0+u^{-c_2}R_1$. For $d_*$ of
\eqref{lc:mv:boost}, triangle and weighted Cauchy--Schwarz
give from \eqref{lc:mv:word}
\begin{equation}\label{lc:mv:hull}
 \begin{split}
 |\mathcal V_{y'}[P']\cdot d_*-b_q\cdot d_*|
             &\lesssim {T}^4[u^{-.9\delta}(R_1+m_*)+E_0],\\
 |\mathcal V_{y'}[P'']\cdot d_*|
             &\lesssim {T}^4[H u^{\ell/2} k_b+w^{-1}D_0'],\\
 \sum_{|z_h(y')|\le w}p_h^*(v_h\cdot d_*)^2
             &\lesssim w{T}^8 D_0' .
 \end{split}
\end{equation}
For the third inequality use the weights $|c_\omega|$
in \eqref{lc:mv:boost}, paying $\sum|c_\omega|$ once outside
the sum and once in the estimate of its terms.

Now use $x',y',s_*$ from \eqref{lc:mv:ends}. By
\eqref{lc:mv:own}, $|s_* v_h\cdot d_*|=o(w)$ on the relevant
rows except for the indicated omissions. All Taylor
remainders are supported in $|z_h(y')|\le w$ there.
The omission errors in the next estimates are
$O(S^{-15})$, even allowing powers of $w^{-1}$ through
the third derivative. By Taylor's formula and
\eqref{lc:mv:hull},
\begin{equation}\label{lc:mv:taylor}
 \begin{split}
 \tau^{-1}\left|\mathcal Q_{x'}[P]-\mathcal Q_{y'}[P]-s_*\mathcal V_{y'}[P']\cdot d_*\right|
        &\lesssim \frac{s_*^2{T}^8}{\tau w}D_0'+S^{-15},\\
 \left|\mathcal Q_{x'}[P']-\mathcal Q_{y'}[P']-s_*\mathcal V_{y'}[P'']\cdot d_*\right|
        &\lesssim \frac{s_*^2{T}^8}{w^2}D_0'+S^{-15},\\
 \|\mathcal V_{x'}[P']-\mathcal V_{y'}[P']\|
        &\lesssim \frac{s_*{T}^4}{w}(R_1D_0')^{1/2}+S^{-15}.
 \end{split}
\end{equation}
For the last line test on a unit vector and apply
Cauchy--Schwarz to its projections and the projections
of $d_*$. The other second moment in this inequality
is at most $Cw R_1$ by inclusion in the original
$2w$-strip and \eqref{lc:in:width}.

First restore the vector and then the scalar using
\eqref{lc:mv:sm} at $g,x'$ and \eqref{lc:mv:pure} between
$g,y'$. With \eqref{lc:mv:positive} this gives
\begin{equation}\label{lc:mv:restore}
 \begin{split}
 \|b_q^{x'}-b_q\|+|A^{x'}-A|&\lesssim u^{-.6\delta}(R_2+\mathcal U),\\
                    R_2^{x'}&\lesssim R_2+u^{-.6\delta}\mathcal U .
 \end{split}
\end{equation}
In detail, $N^2 J_s^2{T}^8\tau/w\le u^{-.95\delta}$
and $N\tau J_s{T}^4 H u^{\ell/2}\le u^{-.4}$.
Thus the linear and remainder terms for $P'$ in
\eqref{lc:mv:taylor} fit the claimed bound. The vector bound
at $x'$ uses only $R_1^{x'}$ in \eqref{lc:mv:sm}, giving
the second line before the scalar restoration. Finally,
by \eqref{lc:mv:pureramp}, \eqref{lc:mv:hull}, \eqref{lc:mv:taylor}
and the last restoration in \eqref{lc:mv:sm},
\begin{equation}\label{lc:mv:gain}
 \begin{split}
 \frac{\mathcal Q_{x'}[F_\tau]-\mathcal Q_g[F_\tau]}{\tau}
    &= n\frac{X_i}{S}\left(V_0 W'\cdot b_q+
            J_s\frac{\sin v}{v}\,b_q\cdot d_*\right)
                       +O\big(u^{-.6\delta}(R_2+\mathcal U)\big)\\
    &\ge c n V_0\|b_q\|+c n\mathcal U-O(u^{-.5\delta}R_2).
 \end{split}
\end{equation}
We used the mark \eqref{lc:mv:mark}, \eqref{lc:mv:boost} and
$w/\tau=u^\delta$ in the restoration. None of the
Taylor bounds required the norm of the extra displacement
in height units to be smaller than $w$.

\subsection{The return comparison and the iteration}\label{lc:mv:collision}

\subsubsection{Counting the old passers}
Suppose there is a return as in \eqref{lc:mv:ends}. On the
full signed list consider the loss
\begin{equation}\label{lc:eq:loss}
 \mathfrak L=
    \frac{\#\{h:z_h(g)\ge0\}-\sum_h F_\tau(z_h((x')^+))}
                                                       {K\tau}.
\end{equation}
We have
\begin{equation}\label{lc:mv:losslower}
                 \mathfrak L\ge\frac1{1+\tau}-O(S^{-10}).
\end{equation}
Use \eqref{lc:eq:current} and integrate \eqref{lc:eq:upper}
at the continuation of the second source against
$\varphi(l)\dd l$ on $l\ge0$, using the count at $T^{23}$
for the remaining tail. The integral of
$e^{-l}\varphi(l)$ is $(1+\tau)^{-1}$, and
$\eta_0/\tau=o(S^{-10})$.

The passers off the working list contribute at most
$O(S^{-100})$ to the loss by the two tails of
Section~\ref{lc:sec:heights} at $g$ and $(x')^+$. On the
working list all passers outside the active rows have
$z_h(g)>.1$ except for $O(K S^{-1000})$ rows. They lose
negligibly from one in the final ramp. Indeed on these
passers the pure rotation and translation in full norm
cost at most
\[
                   C N\tau(V_0 T+J_s T^4 H)=o(1)
\]
in height by the passer projections and \eqref{lc:mv:boost},
up to the indicated omissions. At $x'$ the loss in height
from the continuation is at most $C\theta T=o(1)$ by
\eqref{lc:eq:loose}. On deleted active rows the total gain
in height from $g$ to $(x')^+$ is at least
\[
    c n\tau J_s u^{-100\gamma}-C n\tau V_0 T-C\theta T
                       \ge c' n\tau J_s u^{-100\gamma}
\]
by \eqref{lc:mv:own}, \eqref{lc:mv:endheight}, \eqref{lc:mv:band}
and \eqref{lc:eq:loose}. The loss per deleted passer is
negligible since $\exp(-u^\gamma)$ is smaller than every
fixed inverse power of $S$. In each bound we allow the
previous omissions totaling $O(K S^{-200})$ rows and use
the bound one on their individual losses. Gains on
nonpassers off the retained list can be omitted for an
upper bound.

On retained rows use Lemma~\ref{lc:le:velocity} at $x'$
and put $\mu_*=\theta/\tau$. For every $z,r\in\RR$,
\[
 \ind_{\{z\ge0\}}-F_\tau(z)=\tau\varphi(z),\qquad
 F_\tau(z+\tau r)-F_\tau(z)\ge\tau\varphi(z)(1-e^{-r}).
\]
At $z=z_h(x')$ use $r=\mu_*D_h^\flat$ for a lower bound
on the ramp change to $(x')^+$ when $z\ge0$, up to
the omissions of \eqref{lc:eq:clipped}. At $z<0$ the
bound is zero and always valid. As $\mu_* T^C$ is
smaller than every fixed inverse power of $u$, this gives
\begin{equation}\label{lc:mv:loss}
 \begin{split}
 \mathfrak L\le{}& A-
    \frac{\mathcal Q_{x'}[F_\tau]-\mathcal Q_g[F_\tau]}{\tau}\\
  &-\mu_*\sum q_h^{x'} D_h^\flat
             +C\mu_*^2\sum q_h^{x'}(D_h^\flat)^2+O(S^{-10}).
 \end{split}
\end{equation}
Replacing the weights by their truncation above $\tau T^2$
costs negligibly even after these powers of $T$.

\subsubsection{Necessary conditions for a return}
The positive square in \eqref{lc:co:velocity} absorbs the
last quadratic term in \eqref{lc:mv:loss} after multiplication
by $\mu_*$. By \eqref{lc:mv:positive} and \eqref{lc:mv:restore}
the remaining errors in that estimate, after multiplication,
cost at most $u^{-10000\gamma}(R_2+\mathcal U)$, using
$(1+A^{x'})S^{-2}\le C u^{.001} k_b$. The same holds
for the mass replacement from $A^{x'}$ to $A$.
Using \eqref{lc:mv:gain} and \eqref{lc:mv:losslower} gives
\begin{equation}\label{lc:mv:necessary}
 0\le (1-\mu_*)\left(A-\frac{1}{1+\tau}\right)
       -c V_0\|b_q\|-c\mathcal U+O(u^{-9800\gamma}R_2).
\end{equation}
In particular $A\ge.8$, since $Z,A_m,D_q,\|b_q\|\le2A$
and $k_b\le1$.

At the starting point apply Theorem~\ref{lc:pl:th:jac}
with the exponential at width $\tau$, exponent $\gamma$,
zero count excess and the weights $q_h$ restricted to
$z_h>\eta_0$. They are dominated by
$\varphi(z_h-\eta_0)/K$ there. The count assumptions
follow from \eqref{lc:eq:current}, \eqref{lc:eq:cap} and
\eqref{lc:eq:hinge}. Restore the tiny interval using
\eqref{lc:in:tiny}, and absorb the term $.01\kappa$ with
$.1 A_m$ by $A_m\ge\kappa A$. This yields
\begin{equation}\label{lc:mv:jac}
        (1+\tau)A+.3 A_m\le 1+u^\gamma Z+O(u^{-99\delta}R_2).
\end{equation}
Further, \eqref{lc:eq:pricegain} implies
$D_q\le J_s^{-1}\mathcal U+u^{-p/3}A_m+O(E_0+S^{-4})$.
Insert \eqref{lc:mv:jac} into \eqref{lc:mv:necessary}, absorb
the terms containing $A_m,\|b_q\|,\mathcal U$ on the right, and
use \eqref{lc:mv:necessary} again for the lower bound on $A$.
We obtain
\begin{equation}\label{lc:mv:total}
   |(1+\tau)A-1|+A_m+D_q+V_0\|b_q\|+\mathcal U
              \lesssim u^\gamma Z+u^{-9700\gamma}k_b .
\end{equation}

For the opposite-slope test return to the full weights,
including the interval removed for the Jacobian. Put
$q_h^*=l_h\psi_0(z_h)/K$. Up to negligible errors
this rescales $q$ by $1+\tau$. For $Z<k_b u^{-1000\gamma}$
the estimates \eqref{lc:mv:total}, \eqref{lc:in:height} and
\eqref{lc:in:tiny} imply \eqref{lc:in:profile}, contrary to
the selected failure. Otherwise $R_1\lesssim u^{1001\gamma}Z$
and $\|b_q\|\lesssim u^{-999\gamma}Z$. Consequently
\begin{equation}\label{lc:eq:planes}
 \begin{gathered}
     \tfrac12\le A(q^*)\le u^{.001},\qquad
       |A(q^*)-1|+A_m(q^*)+\kappa\le u^{5\gamma} Z(q^*),\\
      \|b(q^*)\|\le u^{-300\gamma}Z(q^*),\qquad
             \|b(zq^*)\|\le u^{.0005} Z(q^*) .
 \end{gathered}
\end{equation}
Indeed $\kappa\le A_m/A$, \eqref{lc:in:height} gives the
last inequality and the width test gave $A\le u^{.001}/2$.
The negligible truncation in $Z$ is also negligible
relative to $Z$ in this case.

Exclude \eqref{lc:eq:planes} at the starting point by
Theorem~\ref{lc:pl:th:pair}. Its deterministic profile is
$\psi_0$ and the full working lists are fixed before
any observations. The likelihood and passage bounds
are those of Section~\ref{ct:noise}. The shared set
$\mathcal C$ has the required measure and \eqref{lc:eq:hinge} on
every grid. At $g$ we have \eqref{lc:eq:hinge} throughout
the prefix covered at $.55$, and the candidate is covered
at $.70$. The probability excluded for the entire grid is
$O(u^{-2}p_J/\mathfrak b)+e^{-10D}$ up to arbitrary precision.
The exclusion concerns the existence of weights, hence
is valid for the weights selected using $B$. After this
removal all returns in the indicated time interval have
been ruled out.

\subsubsection{Probability cost and conclusion}
\begin{proof}[Conclusion of Lemma~\ref{lc:in:pack}]
Apply Theorem~\ref{fl:tree}, using \eqref{fl:coords}, conditionally
on $B$ in the coordinates \eqref{lc:mv:vel}. The remaining
set of marked points has a measurable choice of labels.
We may use Borel subsets of full measure. All the paths
stay in the full conditional space. Use probability
upper bound one for this space and take the time
parameters $t_*,Nt_*$. The unscaled velocity translations
in \eqref{lc:eq:choice} have norms at most $3H$. Thus the
conditional probability of the marked set is at most
\[
  C M_{\rm a}^{2\delta_{\rm o}}K_{\rm a}^{2\epsilon_{\rm i}}
       \left(\frac{\tau J_s H}{\sigma_0}\sqrt{C' T^3}
                         +\frac1{N-1}\right).
\]
The factor before parentheses is a fixed power of $T$
up to a constant, since $\log K_{\rm a}=O(T^3)$.
The result is $O(u^{-9\gamma})$ by \eqref{lc:in:scales}
and \eqref{lc:eq:range}. The conditional set is empty
unless $\sup_s\mathcal B_s(B)\ge.94\mathfrak b$. Integrate using
\eqref{lc:eq:weak}. Restore the fixed positive probability
of \eqref{lc:mv:mark} before the removals. In detail, let
$F$ be the failure set before drawing $W'$, $F'$ its
surviving marked part and $E_j$ the exclusions. Then
\[
 Q(1/2)\Pr(F)\le \Pr(F')+\sum_j\Pr(E_j),
\]
since the mark has probability $Q(1/2)$ given the source,
or one if $b_q=0$. Add the localized costs of the plane
exclusion, the low-$m_h$ exception and the ordinary errors.
This gives the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{lc:main}]
On the assignments of \eqref{lc:eq:cost}
perform the tests from tolerance one through tolerance
$\kappa$ using the same $B$. The prior test of
Lemma~\ref{lc:le:velocity} includes all these steps, since
the rules are defined everywhere from prescribed data,
$g,B$, and the sublists selected from $B$. At the first
step the candidate is selected and meets \eqref{lc:in:broad}
up to the stated exceptions. Lemma~\ref{lc:in:pack} forces
success off the indicated error. At each further step
Section~\ref{lc:in:recovery} propagates the initial
requirements from success at the previous one,
and the lemma applies again. We use ordinary joint
probability estimates on the implications at each
step, without conditioning on earlier successes.
Summing the costs over $u^{o(1)}$ steps, group and
level pairs, and boundedly many components gives $o(D)$.
This contradicts \eqref{lc:eq:cost} since success at the
last step is impossible.
\end{proof}

\part{Transfer at high rejection thresholds}

\section{From high rejection thresholds to likelihoods}
\label{tr:transfer}

These estimates concern physical strengths at least
$x_*=\exp(10^{16}D)$, where $D=\log(1/q)$. On any dyadic
range $[d,2d]$ meeting this interval we can use
$2D\le 3\cdot10^{-16}\log d$ for all sufficiently large $D$.
All constants and error bounds are uniform in the
dimension, the number of tests, their means and their
correlations. Powers of the physical strength will allow us
to sum the errors without a bound on the largest strength.

Use \eqref{main:rank} for the full signed list, with the
hazard bounds from \eqref{bg:mills},
\begin{equation}\label{tr:haz}
              x\le-(\log K)'(x)\le x+1/x .
\end{equation}

Assume $\pi_0$ is bounded below by a positive constant.
We now use the \emph{actual} measure on the signed true
labels, with $w_U(x)=\pi_U/Q(x)$ and $Z_U=X_U-d_U$.
From \eqref{main:price},
\begin{equation}\label{tr:price}
  \FDP=q\pi_0|M_{\widehat x}^{\rm act}|,\qquad
  |M_{\widehat x}^{\rm act}|\le\min\{M_*,(q\pi_0)^{-1}\}.
\end{equation}
In particular $|M_{\widehat x}^{\rm act}|\le e^{2D}$ for large $D$,
and $\E|M_{\widehat x}^{\rm act}|=O(D)$ by Lemma~\ref{bg:weak}.
Write $\omega_x(U,w)=\pi_U r_x(U,w)$, so for $x>0$,
$\mathcal F_x=\sum_U\omega_x(U,\cdot)=F_{\log x}$.
We use $H_0=H$ of Section~\ref{main:result}. In this part
$Y$ always denotes a log strength.

\begin{prop}\label{tr:goal}
Fix $\eta>0$ small. Let $A=\{x_*\le\widehat x<\infty\}$.
There is an event $A_0\subseteq A$ on which
\[
  H_0(W)\le D+\sqrt D,\qquad \sqrt D\le L_Y(W)\le D-\sqrt D,
  \qquad Y=\log(\widehat x-\log\widehat x),
\]
such that
\begin{equation}\label{tr:transfer1}
 \E[\FDP\ind_A]\le q\pi_0\E[\ind_{A_0}F_Y(W)]
                                      +O(\eta qD)+o(qD).
\end{equation}
Moreover the selection $Y$ on $A_0$, moved outside the
interval elsewhere, satisfies \eqref{eq:loss} with
$l_0=\log Q^{-1}(q/c_{\rm t})$ and $l_1=\log Q^{-1}(q/(c_{\rm t}m))$
for every sufficiently small fixed $\rho$ as there.
If $A$ is empty the high range is simply omitted.
\end{prop}

Indeed $s(y)=y-\log y$ is increasing on this range, with
$s(x_*)>e^{l_0}$ for large $D$ and
$s(\widehat x)\le\widehat x\le e^{l_1}$ on $A$.
The shift by $\log\widehat x$ permits a one-sided
change of variables in the comparison with $\mathcal F$.
We first show that most of the counted mass has few
positively correlated partners. Next we use this property
to pass to a likelihood while preserving the leading
coefficient. For the projection loss we compare
selected points on lines through a common reference
set, allowing arbitrarily many possible strengths.

For $y=\widehat x<\infty$ set
\[
 \alpha=10^{-7},\quad \beta=\alpha/3,\quad \xi=10^{-14},
 \quad
 G_\lambda(y)=\{U: Z_U\ge y,\,
         M_y^{\rm act}\{V:U\cdot V>y^{-\lambda}\}\le y^{-\lambda}\}.
\]
Let $m_y$ be the restriction of $M_y^{\rm act}$ to $U\in G_\alpha(y)$
such that
\begin{equation}\label{tr:second}
 M_y^{\rm act}\{V\in G_\beta(y):U\cdot V>y^{-1-\xi}\}\le y^{-\xi}.
\end{equation}
The first task is to prove
\begin{equation}\label{tr:trim}
                 \E\ind_A |M_{\widehat x}^{\rm act}-m_{\widehat x}|=o(D).
\end{equation}
In particular the partner tests use actual passers, including
for right-sided nulls of negative mean. The signed list always
retains the other tests in the comparison \eqref{main:rank}.

\section{Eliminating large positive correlations}
\label{tr:large}

We prove
\begin{equation}\label{tr:largegoal}
 \E\ind_A M_y^{\rm act}(G_\alpha(y)^c)=O(1),\qquad y=\widehat x .
\end{equation}
Along a true direction giving a large contribution to
the left side one expects to see two selected points.
The first point has many passing rows with positive
slope along the line. At the second, the bound on all
earlier counts leaves little room for them. We will
perturb the points in the perpendicular space. A finite
deterministic list controls the obstruction to such a
perturbation.

\subsection{A deterministic list}

For large $d$ set $P=d^{10^{-6}}$ and fix $d/2\le x\le3d$.
In this subsection and the next write $K=K(x)$ and
$S(w)=\{i: |f_i(w)-x|\le 10/x\}$. Recall that
\begin{equation}\label{tr:card}
                  c_{\rm t}m/K\le C x e^{x^2/2}.
\end{equation}

\begin{lem}\label{tr:net}
There is a deterministic list $\mathcal D_x$ of unit
vectors and zero, of cardinality at most $\exp(P^{400})$,
with the following property outside a Gaussian set of
probability at most $e^{-P^{10}}$. Suppose that
$N_w(x-30/x)\le e^{100}K$, and that a probability $p$
supported on $S(w)$ with $p_i\le P^{70}/K$ admits
at most $P^{69}$ disjoint groups of positive mass
satisfying, with $F$ their total mass,
\[
 F\ge P^{-3},\qquad
 \Big\|\sum_i p_i b_i\Big\|\le F P^{-48},\qquad
 \Big\|\sum_{i\in J}p_i b_i\Big\|\ge P^{-4}p(J)
                      \quad\text{for each group }J .
\]
Then
\begin{equation}\label{tr:alignment}
          \sum_{i\in S(w)}\max_{\zeta\in\mathcal D_x}b_i\cdot\zeta
                  \ge K P^{-114}.
\end{equation}
\end{lem}

\begin{proof}
Assign independent uniform signs to the group sums. The
expected squared norm of the signed sum is at least
$P^{-8}\sum_J p(J)^2\ge F^2P^{-77}$. For a realization
attaining at least this norm squared, one of the two
unsigned subsums $u$ has norm at least $F P^{-38.5}/2$.
Divide $p$ by $\|u\|$, splitting it into this subsum
and everything else. The two nonnegative combinations
of $f_i-x$ so obtained have first slope $a=u/\|u\|$,
joint slope of norm at most $P^{-8}$, total mass at
most $P^{43}$ and individual weights at most $P^{113}/K$.

Thin the rows independently with retention probability
$\tau=\min(1/2,P^{240}/K)$ and write $I$ for the retained set.
For a given witness at $w$, with probability at least
$\exp(-P^{250})$, we have $w\in E_I=\{f_i\le x+20/x,\ i\in I\}$
and two nonnegative combinations on $I\cap S(w)$ of total
mass at most $2P^{43}$, with first slope within $P^{-9}$ of
$a$ and joint slope of norm at most $P^{-7}$. Indeed
forbidding retention above $x+20/x$ has inverse probability
at most $\exp(2e^{100}K\tau)$. For $\tau=1/2$ require
also that $S(w)$ be retained, at inverse cost at most
$2^{e^{100}K}$. Otherwise rescale the retained weights by
$1/\tau$. The mean squared errors for masses and vector sums
are at most $P^{113+43-240}$ by independence, since a sum of
squared weights is bounded by the largest weight times their
total. Markov's inequality suffices.

For fixed $I$ put $M=P^{300}$. If $\gamma(E_I)<e^{-M}$,
omit $E_I$. Otherwise consider all pairs of nonnegative
combinations of $f_i-x$ on $I$ of combined mass at most
$2P^{43}$, both slope norms at most two and joint slope norm
at most $P^{-7}$. Each maximum is $2$-Lipschitz and at most
$40P^{43}/x$ on $E_I$, so its mean is $O(\sqrt M)$ by
Lemma~\ref{bg:concentration}. A thinned witness belongs to this
compact family and its sum has value at least $-20P^{43}/x$.
Apply Lemma~\ref{sg:cover} with this lower bound, radius $1/8$
and $B=M$. Thus at most $\exp(P^{320})$ balls cover all
such first slopes off a Gaussian exception of measure at most
$e^{-M}$, also allowing the omission above.

By Fubini,
outside Gaussian measure $e^{-M/2}$ the probability in $I$ of
a cover exception is at most $e^{-M/2}$. Thus every original
first slope $a$ obtained above at such a point is within $1/6$
of a center with probability at least $e^{-2P^{250}}$.
A maximal $1/2$-separated set of all unit vectors with this
latter probability property has size at most
$\exp(P^{320}+2P^{250})$, by counting the expected number
covered within $1/6$. Use this set and zero for $\mathcal D_x$.
For the original subsum there is $\zeta\in\mathcal D_x$
with $a\cdot\zeta\ge1/2$. Its normalized coefficients
are bounded by $P^{113}/K$, proving \eqref{tr:alignment}.
As exceptional set take just the failures of the stated
implication. Membership then depends only on the two
finite sets of rows in the count and in the strip $S(w)$.
\end{proof}

\subsection{Two observations on a line}

Fix a true direction $a$ and write $w=g+ta$ with $g\perp a$.
Use the notation
\[
 c_i=b_i\cdot a,\qquad v_i=b_i-c_i a,\qquad
       f_i(g;t)=\mu_i+c_i t+v_i\cdot g .
\]
Denote standard Gaussian probability on $a^\perp$ by
$\gamma_\perp$. Let a deterministic list $\mathcal D$
of unit vectors and zero contain $\mathcal D_x$ and satisfy
\[
 \log(2+|\mathcal D|)\le P^{401},\qquad
 \max_{\zeta\in\mathcal D}|a\cdot\zeta|\le P^{-500}.
\]
Suppose $B(g)$ is $3d$-Lipschitz and its derivatives
along the projections $\bar\zeta$ of $\zeta\in\mathcal D$
onto $a^\perp$ have absolute value at most $6dP^{-500}$
almost everywhere. Put
$\mathcal B=\{|B|\le5\log d\}$ and
$\mathcal B_*=\{|B|\le10\log d\}$.

\begin{lem}\label{tr:pair}
Fix $t_0$. Consider $g\in\mathcal B$ admitting
$t,t'$ with selected finite cutoffs $y,y'$ at
$g+ta,g+t'a$ such that
\[
 |x(t-t_0)|,\, |x(y-x)|\le .1,\qquad
  2\le x(t'-t_0)\le P,\qquad x(y'-x)\ge1 .
\]
Exclude the exceptional set of Lemma~\ref{tr:net} at
$g+ta$. Among its $k=K(y)$ passing rows suppose
\begin{equation}\label{tr:movers}
  \#\{c_i\ge P^{-3}\}\ge kP^{-1},\qquad
  \#\{c_i<-P^{-100}\}\le kP^{-100}.
\end{equation}
The set of such $g$ has $\gamma_\perp$ measure at most
$C P^{-3}\gamma_\perp(\mathcal B_*)+C e^{-cP}$.
\end{lem}

\begin{proof}
By \eqref{main:rank} and \eqref{tr:haz}, $k\asymp K$ and
the count hypothesis in Lemma~\ref{tr:net} holds.
At $t_0$ the count above $x-29/x$ is $O(K)$.
The existence test is Borel. After fixing the row patterns
and ranks, one only needs feasibility of finitely many
weak or strict linear inequalities in $t,t'$, which can be
tested by comparing endpoints.
We use
\[
                  s=P^{-60},\quad n=\lfloor P^3\rfloor,
                  \quad H_*=P^{49}.
\]

\paragraph{Alignment.}
Put $\lambda_i=\max_{\zeta\in\mathcal D}v_i\cdot\bar\zeta$
and choose a maximizing $d_i'=\bar\zeta$.
If \eqref{tr:alignment} holds at $g+ta$, then
\begin{equation}\label{tr:aligned}
  \sum_{|f_i(g;t_0)-x|\le11/x}\lambda_i
                                 \ge \tfrac12 K P^{-114},
\end{equation}
since the loss per row on projection is at most $P^{-500}$.
Take the ramp $\psi$ from zero to one on $[-12/x,12/x]$,
linear inside and constant outside, and set
\[
 h_i=\psi(f_i(g;t_0)-x),\qquad
 V=\frac{\sum_i h_i d_i'}{K+\sum_i h_i}.
\]
As $v_i\cdot V\le\lambda_i\sum_j h_j/(K+\sum_j h_j)$,
\[
 \operatorname{div} V\ge
   \frac{K\sum_i\psi'(f_i(g;t_0)-x)\lambda_i}
        {(K+\sum_i h_i)^2}\ge0
\]
almost everywhere, with zero contribution for $v_i=0$.
This is at least $c x P^{-114}$ on \eqref{tr:aligned}
under the count bound. Multiply by a cutoff $\chi(B)$
equal to one on $\mathcal B$, supported on $\mathcal B_*$
and Lipschitz with constant one as a function of $B$.
Gaussian integration by parts bounds the integral by
\[
  (P^{220}+6d P^{-500})\gamma_\perp(\mathcal B_*)+
             e^{-P^{410}},
\]
since $V$ is a convex combination of projected directions
and zero, and the integral of the excess above $P^{220}$
of $\max_{\zeta\in\mathcal D}|g\cdot\bar\zeta|$ has the
displayed tail bound by a union bound.
Thus \eqref{tr:aligned} costs at most
$CP^{-300}\gamma_\perp(\mathcal B_*)+e^{-cP}$.

\paragraph{An upper count in a short interval.}
Call the rows with $-P^{-100}\le c_i\le P^{-55}$ ordinary.
A subset is called light if for each unit $b\in a^\perp$
\[
    \#\{i\text{ in the subset}:|v_i\cdot b|\ge P^{-4}\}
                                                  \le sP^{-8}K .
\]
Except on a set of $\gamma_\perp$ measure $O(e^{-cP})$,
every first observation as in the lemma, every light
subset of ordinary rows and every $s\le v\le ns$ satisfy
\begin{equation}\label{tr:light}
 \#\{i\text{ in the subset}:0\le x(f_i(g;t)-y)
                  \le v(1+3P^{-2})\}
                    \le k v(1-.5P^{-1}).
\end{equation}

Indeed round $t,y$ to $\bar t,\bar y$ on meshes of
step $P^{-100}/x$, and round $v(1+4P^{-2})$ up to
a multiple $w$ of $P^{-100}$. Set $k_0=K(\bar y)$.
For ordinary rows let $\psi_i$ be the ramp from zero
to one as $f_i(g;\bar t)$ runs from $\bar y-4P^{-100}/x$
through a width $w/x$. All rows counted on the left
are strictly inside their ramps. Positive ramps belong
to rows passing at $y-7P^{-100}/x$ at the first point.
Subtract the first group in \eqref{tr:movers} to obtain
\[
 \sum_{\rm ordinary}\psi_i\le k(1-P^{-1}+O(P^{-100})).
\]
Thus for $V=\sum_{\rm ordinary}\psi_i v_i/(x k_0)$ we have
$\|V\|\le C/x$ and $g\cdot V\le1-.95P^{-1}$ except on
a set of measure $O(e^{-cP})$. Indeed, by \eqref{tr:card}
the expected sum over all rows of
$(v_i\cdot g/x)\ind_{\{v_i\cdot g/x>1+P^{-3}\}}$
is at most $CKe^{-c x^2P^{-3}}$. Apply Markov's inequality
at $KP^{-100}$.

If the count in \eqref{tr:light} is $n'$, write
\[
       b_0=n'/(wk_0),\qquad
       B_0=\frac1{wk_0}\sum_{\text{counted rows}}v_i v_i^\top .
\]
Almost everywhere $DV\succeq B_0$,
$\tr B_0\ge(1-P^{-6})b_0$ and
$\|B_0\|_{\op}\le P^{-8}(b_0+C)$ by lightness.
Failure gives $b_0>1-.6P^{-1}$. Take
$\lambda\asymp P^3/(1+b_0)$, fixed on each dyadic
range of $1+b_0$. The map $g\mapsto g+\lambda V(g)$
is injective by monotonicity. By determinant monotonicity
and $\log(1+t)\ge t-t^2/2$ for $t\ge0$, the log ratio
of Gaussian volume elements after and before the move
is at least
\[
 \lambda(\tr B_0-g\cdot V)
       -\tfrac12\lambda^2(\|B_0\|_{\HS}^2+\|V\|^2)\ge c P^2.
\]
Here $\|B_0\|_{\HS}^2\le\|B_0\|_{\op}\tr B_0$.
The map uses all ordinary rows, independently of the subset.
Integration on its affine pieces and a sum over the polynomially
many mesh choices and $O(\log P)$ dyadic ranges prove
\eqref{tr:light}.

\paragraph{A common translation.}
Write
\[
 g=\sqrt{1-P^{-8}/x^2}\,G_0+P^{-4} Z/x
\]
with independent standard Gaussians on $a^\perp$. In addition
to ordinary rows consider those with $P^{-55}<c_i<P^{-3}$,
called intermediate rows. Form a list of these two kinds
using $|f_i(G_0;t_0)-x|\le3/x$.
Except at cost $O(e^{-cP})$, on the count conditions its
size is at most $e^{100}K$ and it lies between the corresponding
lists at $g,t_0$ of widths $2/x$ and $4/x$, with at most
$KP^{-150}$ exceptions to each inclusion. To check this,
condition on $g$ for the inner inclusion and on $G_0$ for the
outer. Absolute projections of the conditioning vector
above $5x$ cost $CKe^{-c x^2}$ in expected count by
\eqref{tr:card}. The other projections change by a conditional
normal of absolute mean at most $5P^{-8}/x$ and standard
deviation at most $P^{-4}/x$. Markov's inequality thus bounds
the errors, outside the stated exceptional probability,
by $P^{-180}$ times the starting size plus $KP^{-180}$.
Use the bound $e^{10}K$ on the size at $g$ of the list
of width $4/x$, first in the outer inclusion.

Partition the ordinary rows of the list at $G_0$.
While the remainder is not light, choose a violating
direction and take as a group the larger of the two
sets with projections of one sign and magnitude at
least $P^{-4}$. These groups, called heavy, number at most
$P^{69}$ since each removes at least $sP^{-8}K/2$ rows.
The remainder is light. Seek $h\in a^\perp$ of norm at most
$H_*$ with
\begin{equation}\label{tr:seek}
 \sum_{i\text{ on list}}(r_i-v_i\cdot h)_+\le KP^{-67},
 \qquad
 r_i=
 \begin{cases}
    2& \text{on heavy groups},\\
    -P^{-2}&\text{on the light remainder},\\
    -c_i/(4ns)&\text{on intermediate rows}.
 \end{cases}
\end{equation}
Use fixed choices for each possible list, taking $h=0$
if infeasible or too long.

If infeasible under the inclusions above, separation gives
weights $0\le w_i\le1$ on the list with
\[
          \sum w_i r_i>H_*\Big\|\sum w_i v_i\Big\|+K P^{-67}.
\]
Indeed separate the target from the image of the ball
plus the nonnegative error simplex of mass $KP^{-67}$
and the negative orthant, normalizing the largest weight
to one. Drop rows outside the $4/x$ list at $g$, costing
at most $(2+H_*)KP^{-150}$. For the remaining weights,
all supported on $S(g+ta)$, we have
\[
  2W_H-P^{-2}W_L-\sum_{\rm intermediate}w_i c_i/(4ns)
     > H_*\Big\|\sum w_i v_i\Big\|+KP^{-67}/2 ,
\]
where $W_H,W_L$ are the heavy and light totals.
Normalizing gives a probability $p$ with cap $P^{70}/K$
and heavy fraction $F\ge P^{-3}$, since the intermediate
penalty is at least $P^{-2}$. Moreover
\[
   \Big\|\sum p_i b_i\Big\|\le
          2F/H_*+P^{-55}+8nsF\le F P^{-48}.
\]
The defining projection of each group ensures that its
nonempty weighted average has norm at least $P^{-4}$.
Lemma~\ref{tr:net} therefore gives \eqref{tr:aligned},
already excluded.

\paragraph{Disjoint images.}
Require $|Z\cdot h|\le P\|h\|$, losing at most $2e^{-P^2/2}$
in probability. At fixed $G_0$ translate $Z$ by $jsP^4h$,
$1\le j\le n$. Density ratios are $1+o(1)$ since
$nsP^4 H_*\le P^{-4}$. Each resulting $g+js h/x$
belongs to $\mathcal B_*$ by the Lipschitz bound on $B$.

If two images meet, some two retained points have residuals
$g$ and $\tilde g=g+v h/x$ with $s\le v\le ns$.
Use the first observation at $g$ and the second at $\tilde g$,
writing $\tilde t',\tilde y'$ for the latter parameters.
Test at $y+v/x<\tilde y'$. The gain on row $i$ in units
of $1/x$ is
\[
       c_i x(\tilde t'-t)+v\,v_i\cdot h,
                 \qquad 1\le x(\tilde t'-t)\le2P .
\]
All passing rows with $c_i\ge P^{-3}$ persist because
$v H_*\le P^{-8}$. Drop the at most $kP^{-100}$ passers
with $c_i<-P^{-100}$. Every other possible loss is in the
$2/x$ list at $g,t_0$ by the same gain bound.
Drop its at most $KP^{-150}$ omissions from the fixed
list and the at most $KP^{-65}$ deficits exceeding
$P^{-2}$ in \eqref{tr:seek}. Heavy rows now gain at least
$v(2-P^{-2})-2P^{-99}\ge v$ and intermediate rows at
least $3c_i/4-vP^{-2}>v$. Light losses lie in the interval
in \eqref{tr:light}. This leaves a count at least
\[
          k[1-v(1-.5P^{-1})-CP^{-65}]>K(y+v/x),
\]
by $v\ge P^{-60}$ and $K(y+v/x)/k=1-v+O(v^2+v/x^2)$.
This contradicts \eqref{main:rank}. Thus the images are
disjoint. Integrating first in $Z$ and then in $G_0$
bounds the remaining probability by $2\gamma_\perp(\mathcal B_*)/n$.
Adding the exceptions proves the lemma.
\end{proof}

\subsection{Summing over observations}

We now prove \eqref{tr:largegoal}. Measure a deletion by
the expected $M_y^{\rm act}$-mass deleted. For a counted label $a$
put $t=X_a$, use dyads $d\le t<2d$, and keep
$P=d^{10^{-6}}$. Set $r=P^{-1/4}$. Require
\[
 H_0(W)\le20\log d,\qquad 0\le (t^2-y^2)/2\le10\log d .
\]
The first exception costs $o(1)$ by Lemma~\ref{bg:weak}
and the ceiling $e^{2D}$ in \eqref{tr:price}. For the second,
on each dyad the exceptional mass is bounded by
$\min(e^{2D},d^{-10}M_*)$ using \eqref{tr:haz} at
$(y^2+20\log d)^{1/2}$. This too sums to $o(1)$ by
integration. Now $d/2\le y\le3d$.

Use grids for $x,t_0$ of spacing $.01/d$ on $[d/2,3d]$,
including the endpoints, taking nearest points to $y,t$.
Remove all the full-space exceptions in Lemma~\ref{tr:net}
for these $x$ at cost $o(1)$ since there are $O(d^2)$ per
dyad. Write $\mathcal D$ for the union of the lists and
their negatives. It meets the size bound of Lemma~\ref{tr:pair}.
Define
\[
          \mathcal P=\{U:\max_{\zeta\in\mathcal D}
                                      |U\cdot\zeta|\le P^{-500}\}.
\]
At $o(1)$ cost impose $M_y^{\rm act}(\mathcal P^c)\le d^{-100}$.
Indeed $\max_{\zeta\in\mathcal D}|\zeta\cdot W|\le P^{220}$
except with probability $e^{-P^{410}}$. For each
$U\notin\mathcal P$ and $X_U\ge z\ge d/2$, a projection
on this list has mean given $X_U$ at least $dP^{-500}/2$
and variance at most one. The chance it stays below $P^{220}$
is at most $e^{-d^{1.9}}$. Average with weights $w_U(z)$,
use Markov and round $y$ down on a mesh of step $d^{-3}$,
with weight change $1+o(1)$. This proves the assertion
after applying \eqref{tr:price} and summing.
Discard $a\notin\mathcal P$. Each remaining $a$ in
\eqref{tr:largegoal} satisfies
\[
 M_y^{\rm act}(\mathcal P_a)\ge r/2,\qquad
       \mathcal P_a=\{U\in\mathcal P:U\cdot a\ge r\},
\]
since $y^{-\alpha}\ge r$. Thus the first inequality of
\eqref{tr:movers} holds by $q\pi_0 r/2\ge P^{-1}$, using
actual passing partners.

For the second inequality of \eqref{tr:movers}, draw $a$
from $\pi$ and independently a standard Gaussian $G$.
Put $g=G-(a\cdot G)a$ and integrate $t$ at $W=g+ta$
with weight
\begin{equation}\label{tr:pin}
            \phi(t)/Q(y)\le Ct\exp\{-(t^2-y^2)/2\}.
\end{equation}
Thus a failure uniform in $t$ costs at most $Cd^2$ times
its probability in $G,a$. We may assume $|a\cdot G|\le\log d$.
At fixed $G$ let $E_G$ consist of labels meeting this bound
and admitting some $t\in[d,2d]$ with $H_0(g+ta)\le20\log d$.
For any unit $b$, with $\delta=P^{-110}$,
\begin{equation}\label{tr:prior}
 \pi\{a\in E_G:|b\cdot a|>\delta\}\le e^{-d^{1.9}} .
\end{equation}
In fact two independent draws from the normalized restriction
to the positive side have expected inner product at least
$\delta^2$, by the squared norm of their mean. For some
first draw at least a $\delta^2/2$ fraction of second draws
have inner product at least $\delta^2/2$ with it. At its
witnessing point these second draws all have score $X$
at least $d\delta^2/4$. Testing $\mathcal F_{d\delta^2/4}$
there bounds their prior mass by
$\exp(20\log d-c' d^2\delta^4)$, proving \eqref{tr:prior}
for either sign.

Round $y$ to $z$ within $d^{-3}$. At $G$ list all rows
with $f_i(G)\ge z+d P^{-105}$. This contains every passer
at $g+ta$ with $c_i<-P^{-100}$, and every listed row
with $|c_i|\le\delta$ passes there. If list size exceeds
$2K(z)$, at least one third must have $|c_i|>\delta$
since $K(z)=(1+o(1))k$. Otherwise failure of the second
inequality requires at least a fraction $P^{-101}$
of this list with $|c_i|>\delta$. Apply \eqref{tr:prior}
averaged over each fixed nonempty list, Markov's inequality,
and sum over $z$. This gives prior mass at most $e^{-d^{1.8}}$
for possible failures at fixed $G$, proving the deletion.
The retained inequality itself only concerns $a,g,t$.

At fixed $a,g$ call each retained $t$ a visit. In each class
$h=\lfloor(t^2-y^2)/2\rfloor$, across all dyads, visits
with no later one in the class at $(t'^2-t^2)/2\ge20$
have range in $t^2/2$ of length at most 20.
Their cost by \eqref{tr:pin} is $O(e^{-h})$, summable
over $h\ge0$. At every other visit take such a later one,
with threshold $y'$ and dyad $d'$. At the first point
the $\mathcal P_a$ partners contribute at least $c' r/d$
to $\mathcal F_y$ by \eqref{bg:mills}. At the later
point their terms grow by a factor at least
$\exp(yr(t'-t))$ and their sum cannot exceed $(d')^{20}$.
Thus $d(t'-t)\le C r^{-1}\log d$, using
$\log d'\le\log(2d)+(t'-t)/d$ and absorbing the last term.
Now $t'/t=1+o(1)$, $(y'^2-y^2)/2\ge19$, and the grid
values $t_0,x$ satisfy the hypotheses in Lemma~\ref{tr:pair}
since $r^{-1}\log d=o(P)$.

Use that lemma with
\[
 B(g)=\tfrac15 B_a(g,t_0),\qquad
 B_a(g,z)=\log\sup_{d/2\le s\le3d}
              \sum_{U\in\mathcal P_a}\pi_U r_s(U,g+za)
\]
for nonempty partner lists. The log supremum is $3d$-Lipschitz
in $(g,z)$, increases in $z$ at rate at least $dr/2$,
and $|U\cdot\bar\zeta|\le2P^{-500}$ on the list. This
gives the required derivative bounds. At the visit
$\log(c' r/d)\le B_a(g,t)\le20\log d$, giving $g\in\mathcal B$.
For each $g$ at most $C(1+r^{-1}\log d)$ grid values
of $t_0$ can have $g\in\mathcal B_*$ by the lower rate.
Each $t_0$ has at most $C(1+\log d)$ possible $x$ by
the overshoot restriction. By \eqref{tr:pin} integration
in each cell costs at most a constant times the residual
probability of existence. The resulting bound per dyad is
\[
 C P^{-3}(1+\log d)(1+P^{1/4}\log d)+C d^4e^{-c'P}.
\]
These terms sum to $o(1)$, completing \eqref{tr:largegoal}.

\section{A reference set from larger selected cutoffs}
\label{tr:reference}

We give a construction used twice below. In \eqref{main:rank}
a bound on the number of rows above a level need not be
preserved by convex combinations of observations. We will
use bounds on the sum of their excesses to obtain a
slightly weaker estimate which is preserved.

\begin{lem}\label{tr:hull}
Suppose a Borel set of Gaussian measure at least $e^{-2.5D}$
has selected cutoff above $z\ge x_*$ throughout. There is a
compact convex set $C$ in its convex hull, of Gaussian
measure at least $e^{-3D}$, such that for $Z\in C$,
$y\ge x_*$, $1\le u\le y/10$ and
$z\ge y+(u+10\log^2 y)/y$,
\begin{equation}\label{tr:hinge}
       \#\{i:f_i(Z)>y+u/y\}\le C'K(y)e^{-u/3}.
\end{equation}
Thus if $w'=(1+\theta)w-\theta Z$,
$0\le\theta\le\theta_0$, at most $C'K(y)e^{-u/3}$
of the rows passing at $y$ at $w$ can fail at
$y-2u\theta_0/y$ at $w'$ when this cutoff is positive.
Successive moves of this form compose with $1+\theta$
the product of the factors and a reference point still
in $C$.
\end{lem}

\begin{proof}
At most $2K(z)$ rows have mean above $z+D+2$.
Otherwise at least half must miss $z$ throughout the
given set, an event of probability at most $2e^{-D^2/2}$
by Markov's inequality. Remove those rows temporarily.
For the others the expectation of $\sum_i(f_i(W)-4z)_+$
is at most $C' c_{\rm t}m e^{-3z^2}$ by direct integration.
Thus on the given set, except on probability $o(e^{-3D})$,
\[
               \sum_i (f_i(W)-z)_+\le 4z K(z)
\]
by \eqref{main:rank} and Markov's inequality. Pass to the
convex hull of a compact subset of the remaining points
of measure at least $e^{-3D}$. At the generating points,
integrating \eqref{main:rank} gives
\[
 \sum_i(f_i(W)-y-u/(2y))_+
 \le \int_{y+u/(2y)}^z K(x)\dd x +4z K(z)
 \le C' K(y)e^{-u/2}/y .
\]
For the last inequality use \eqref{tr:haz}, including that
$xK(x)$ decreases for $x>1$. The sum is convex in $W$.
Each counted row in \eqref{tr:hinge} contributes at least
$u/(2y)$ there, and $2K(z)$ is negligible on this scale.
This proves \eqref{tr:hinge}. The remaining assertions
follow by affinity and convexity.
\end{proof}

Use the contraction $S$ to the conditional Gaussian law on
$C$ from Lemma~\ref{bg:contraction} and $e=I-S$. We have
\eqref{tr:taylor}--\eqref{tr:tail} with $a=3$ for this choice.

\section{The remaining correlated partners}
\label{tr:moderate}

We finish \eqref{tr:trim}. It suffices to rule out a
contribution of order $D$ in expected mass from the labels
in $G_\alpha(y)$ failing \eqref{tr:second}. Suppose there is
such a contribution along a sequence. Use
\[
  \nu=10^{-11},\qquad \epsilon=10^{-13},\qquad
  \delta=10^{-15},\qquad L=\log z,\qquad k=\lceil L^2\rceil ,
\]
where $z$ is the twentieth root of an integer at or just below
$y=\widehat x$. Then $y-z=O(z^{-19})$ and
$w_U(y)/w_U(z)=1+O(z^{-18})$.
At each $z$ an exception of probability $O(e^{-c' L^2})$
can be dropped even with any fixed power of $z$ as a multiplier.
The sum over this mesh is $o(1)$, also with the ceiling in
\eqref{tr:price}. By Lemma~\ref{bg:weak} we can impose on $A$
\begin{equation}\label{tr:common}
             M_*\le x_*^\delta,\qquad H_0(W)\le 20\log y
\end{equation}
at cost $o(1)$ in expected mass. At a retained point,
the labels with $y(X_U-y)>10\log y$ have total mass at most
$y^{-10+\delta}$ in $M_y^{\rm act}$ by \eqref{tr:haz}.

\subsection{Changing a tuple of scores}

At $z$ call $U$ safe if for $s=z$ and $s=z-\log z$,
\begin{equation}\label{tr:safe}
 \sum_{U\cdot V<-z^{-1-\nu}}
       \omega_s(V,W)\exp\{-s L^{20} U\cdot V\}\le e^{-z^{.8}} .
\end{equation}
We can require that the sum of $w_U(z)$ on unsafe
labels with $X_U\ge z$ be at most $z^{-100}$. Indeed,
conditionally on $X_U\ge z$ at any fixed value,
the expected summand with $a=U\cdot V$ is
$\pi_V\exp\{s a(X_U-L^{20})-s^2 a^2/2\}$.
Apply Markov twice, averaging with $w_U(z)$ between
applications. Negative partners below this correlation
cutoff consequently have negligible mass among passers.
More generally, move $W$ by a nonpositive combination of
at most $k$ safe directions of total absolute coefficient
at most $L^{20}$. The $\omega_s$ mass at the image of
all labels having such a negative correlation with one
of the directions is at most $k e^{-z^{.8}}$. Use a
most negative correlation in the exponent. For labels
with image score at least $z-2/z$ this also bounds the
sum of $w_V(z)$ up to a factor $C z$, taking $s=z$
and using \eqref{bg:mills}.

Here and below an ordered tuple of $k$ labels is represented by
the matrix $A'$ of its columns, with Gram matrix $G=(A')^\top A'$.
For pairwise absolute correlations at most $\tau$ with
$k\tau=o(1)$ we have
$\|G^{-1}-I\|_{\infty\to\infty}\le2k\tau$ by the geometric series.
Condition on the perpendicular projection off the columns.
In these sections a change of their score vector $u$ into
$u'$ moves the full point by
\begin{equation}\label{tr:move}
                 W'=W+A' G^{-1}(u'-u).
\end{equation}
Under a translated standard Gaussian, $u$ has covariance $G$
and is independent of the perpendicular projection.
In a section with any contributing original point we may
integrate on the entire target box if every point there can
be used in \eqref{tr:move}. This bounds the integral on the
original subset by the ratio of the two box integrals times
the target integral. After summing over tuples, we will bound
the total product weight of all possible generating tuples
at an image by fixing any one generating point there.
These comparisons concern finite lists. Equivalently one
may first take compact subsets of the contributing events,
so that the projections used in section integrals are compact,
and then use inner regularity.

Except at $o(1)$ cost,
\begin{equation}\label{tr:thin}
 M_y^{\rm act}\{U\in G_\beta(y):0\le y(Z_U-y)\le y^{-\epsilon}\}
                                                \le y^{-\epsilon/3}.
\end{equation}
To prove this, remove also unsafe labels and the centered
overshoots above $10\log y$ just estimated. On failure the
remaining mass is at least $z^{-\epsilon/3}/2$. Draw $k$
labels independently from it after normalization. With
probability $1-o(1)$ their pairwise absolute correlations
are at most $2z^{-\beta}$, by $G_\beta$ and safety.
For each such tuple move its actual margins $u_i=Z_{U_i}-z$
from $[0,2z^{-1-\epsilon}]$ to $[-1/z,-1/(2z)]$.
All coefficients in \eqref{tr:move} belong to $[-2/z,0]$.
Using constant weights $w_U(z)$, the ratio of box integrals
is at most $(C z^{-\epsilon})^k$. Indeed the log density
gradient is $-G^{-1}(z\mathbf1+\mathbf d+u)$ for the
vector $\mathbf d$ of the $d_U$, with each $d_U\le20L/z$,
so its oscillation in log density is $O(k)$.

At the image all possible tuple labels have centered score
at least $z-1/z$. Except for negative partners of the chosen
generating tuple, they had centered score at least $z-2/z$
at its original point. Thus their sum of weights is at most
$C z^\delta$ by \eqref{tr:common} and \eqref{tr:safe}.
The original ordered product sum on failure is at least
$(z^{-\epsilon/3}/3)^k$. Hence the failure probability
at this mesh point is at most
$(C z^{-\epsilon+\delta+\epsilon/3})^k$,
proving \eqref{tr:thin}.

\subsection{A wider interval for the first score}

Let $M^\circ$ be $M_y^{\rm act}$ restricted to safe labels in
$G_\beta(y)$ with
\[
 y(Z_U-y)>y^{-\epsilon},\qquad y(X_U-y)\le10\log y .
\]
We lost at most $2y^{-\epsilon/3}$ from $M_y^{\rm act}|_{G_\beta(y)}$.
As $G_\alpha\subseteq G_\beta$, there remains an expected
mass at least $c'D$ of centers $a\in G_\alpha$ in $M^\circ$
with $M^\circ\{U:U\cdot a>z^{-1-\xi}/2\}>z^{-\epsilon/8}$.
To group the possible correlations put
\[
 r_0=z^{-1-\xi}/2,\qquad
 r_j=z^{-1+j\nu}\ (1\le j\le J=(1-\alpha)/\nu),
 \qquad r_{J+1}=2z^{-\alpha},\quad b_j=z^{-\epsilon/8}L^{-20j}.
\]
Here $J$ is a fixed integer. The tail beyond $r_{J+1}$
has mass at most $y^{-\alpha}$. At the first drop of
the tail below $b_{j+1}$ we have, writing $r=r_j$,
$\tau=r_{j+1}$ and $b=b_j$,
\begin{equation}\label{tr:band}
 M^\circ\{U:r<U\cdot a\le\tau\}\ge b/2,\qquad
 M^\circ\{U:U\cdot a>\tau\}\le b L^{-20}.
\end{equation}
Along a subsequence take one fixed index $j$ for which
the remaining mass $f=f(W)$ of these centers has expectation
at least $c''D$. Set it to zero off the retained observations,
and also when below one at cost at most one.

Define the width
\[
 w=w(z)=(z\tau z^{2\epsilon}L^{30})^{-1}.
\]
We have $b\ge z^{-\epsilon/6}$, $w=o(1)$, $zw\gg z^{.9\alpha}$,
$zwr\gg z^{-2\nu}$ and $kw\tau=o(z^{-1-\epsilon})$.
These follow from $\tau/r\le 2z^{\nu+\xi}$ and
$\xi+2\epsilon<\nu$. The width varies by bounded factors on
intervals of bounded ratio. Call $a$ eligible at a retained
point if $y-2w\le X_a\le y$ and there is a measure
$\lambda\le M_y^{\rm act}$ of mass $b/10$ on partners $U$ satisfying
\begin{align}
 r<U\cdot a\le\tau,\qquad& X_U-y\le L^2/y,\notag\\
 \lambda\{U':|U\cdot U'|>2z^{-\beta}\}&\le3z^{-\beta}
                    \quad(U\in\operatorname{supp}\lambda).
                                                \label{tr:internal}
\end{align}
Eligibility does not require $a$ itself to pass.
We claim that except at $o(1)$ cost
\begin{equation}\label{tr:widen}
             \omega_y\{a\text{ eligible}\}\ge c_0 w f
\end{equation}
for an absolute $c_0>0$.

Fix $f_0\le f<2f_0$, $f_0\ge1$ dyadic. In $k$ independent
draws from the normalized centers the pairwise absolute
correlations are at most $\tau$ with probability $1-o(1)$
by \eqref{tr:band} and safety. Move the centered coordinates
$u_i=X_{U_i}-z$ in \eqref{tr:move} from $[0,20L/z]$
to $[-.75w,-.25w]$. The coefficients are negative and
their absolute sum is at most $2kw$. Compare the product
of $w_U(z)$ on the original section with the product
of $\omega_z(U,W')$ on the target. After multiplying
Gaussian measure by all the likelihood factors at $z$,
the conditional law of $u$ is
$N(z(G-I)\mathbf1,G)$, by completing the square.
Its log density oscillates on these boxes by at most
$C(k^2z\tau w+kw^2)=o(1)$. On the original section
each additional factor $w_U(z)/\omega_z(U,W)$ equals
$e^{-zu_i-z^2/2}/Q(z)$, whose integral over $u_i\ge0$
is bounded. The box comparison therefore costs $(C/w)^k$.

At an image $W'$ from failure of \eqref{tr:widen} consider
each possible generating tuple. For each center of the tuple
take its original partners from \eqref{tr:band}, dropping
those with correlation above $\tau$ to any moved center
at cost at most $kbL^{-20}$, and the negligible negative
exceptions from \eqref{tr:safe}. The remaining partners move
by at most $2kw\tau$. Their actual scores at $W'$ exceed
$z+z^{-1-\epsilon}/2$, their total constant weight at $z$
is at least $b/3$, and their internal bound in
\eqref{tr:internal} is at most $2z^{-\beta}$ by
$G_\beta$ and safety at their generating point.

Choose now one common generating point $\bar W$ with cutoff
$\bar y$. Outside its negative exceptions every label obeys
\[
 X_U(\bar W)\ge X_U(W')-2kw z^{-1-\nu},
\]
also with $Z_U$ in place of $X_U$. The exceptions have
$\omega_z(W')$ mass at most $k e^{-z^{.8}}$, and their
constant weight among the partners is negligible by
\eqref{bg:mills}. As $kw z^{-\nu}=o(z^{-\epsilon})$,
the remaining partners pass at $\bar y$. Those with
centered overshoot above $L^2/\bar y$ cost negligible
mass by \eqref{tr:common}. Convert the weights to
$w_U(\bar y)$ and restrict to mass $b/10$. This verifies
the partner requirement at $\bar W$ for every generating
center.

The centers themselves outside the same exceptions have
$X_a(\bar W)\ge\bar y-2w$. Those with $X_a(\bar W)\ge\bar y$
have image mass at most $C M_*(\bar W)/z=o(w)$ in $\omega_z$
because their image scores are below $z$. All other such
centers are eligible at $\bar W$ and their image likelihood
weights are at most $1+o(1)$ times their $\omega_{\bar y}$
weights there, by the same score bound and rounding.
Consequently all possible centers at the image have total
$\omega_z$ mass at most $3c_0 w f_0$. The original product
weight on failure is at least $(f_0/2)^k$. The box comparison
bounds its probability by $(6C c_0)^k$. Choose $c_0$ sufficiently
small and sum on the mesh and the $O(1+D)$ dyadic ranges
to prove \eqref{tr:widen}.

\subsection{Lines through the reference set}

Distribute the mass $f$ in proportion to $\omega_y$ on the
eligible $a$, setting it to zero off the retained points.
The result is
\[
          \ell(W)\ind_{\{a\text{ eligible}\}}\omega_y(\dd a,W),
                 \qquad 0\le\ell(W)\le 1/(c_0 w).
\]
Its total is at most $e^{2D}$ and its expectation is at least
a fixed positive multiple of $D$. Split this expectation at a
median $y_0$ of the cutoff. The part with
\[
                  y_0\le y\le y_0+100\log^2(y_0)/y_0
\]
is $O(1)$. Indeed this interval has length $o(w(y_0))$.
Eligibility restricts $X_a$ to an interval of length
$O(w(y_0))$ there and $\phi(X_a)r_y(a,W)=\phi(X_a-y)$
is bounded, cancelling the factor $1/w$ after integration
in that coordinate. Thus the upper part with cutoff strictly
above $z_0=y_0+50\log^2(y_0)/y_0$ has Gaussian measure
at least $e^{-2.5D}$. Form $C,S,e$ as in
Section~\ref{tr:reference} using $z_0$ and keep only $y\le y_0$.
The expected remaining mass is still at least $c'D$.
For every such $y$ we can use \eqref{tr:hinge} with
$u=100\log y$, since $(u+10\log^2 y)/y$ added to $y$
is increasing for large $y$.

On each dyad $[d,2d)$ meeting $[x_*/4,\infty)$ take a
deterministic grid of midpoints of equal intervals of length
comparable to $w(d)$. For an eligible label $a$ use every
grid point $t$ with $|t-X_a|\le1$, called a report.
Their number $N_a$ is comparable to $1/w$ and $|t-y|\le3$.
Assign the report weight
\[
        A_t(W,a)=\frac{\ell(W) r_y(a,W)}{N_a r_t(a,W)}
\]
there and zero otherwise. It is bounded by an absolute
constant by the ratio of the individual likelihoods.
Integrated in $\gamma(\dd W)r_t(a,W)\pi(\dd a)$ and
summed over $t$, these weights reproduce the retained
expectation.

Partition the positive axis into intervals $[d',d'(1+1/D))$
with consecutive endpoints. For a report $t$ in such an
interval write
\begin{equation}\label{tr:anchored}
 W_t(G)=G+t a+(t/d'-1)e(G)=S(G)+t(a+e(G)/d').
\end{equation}
For fixed $a,t$ this gives a bijection. Write $E_t(W)$
for $e(G)$ at its inverse, suppressing $a$.
It is $4$-Lipschitz. By \eqref{tr:tail},
\begin{equation}\label{tr:reportjac}
  r_t(a,W)\gamma(\dd W)
       =J_\gamma(I+(t/d'-1)e)(G)\,\gamma(\dd G)
       \le e^3\gamma(\dd G)
\end{equation}
under this change of variables. Require $\|E_t(W)\|\le L$
at each used report, losing $o(1)$ in the integrated weights
by \eqref{tr:tail}. Indeed for each mesh cell $z$
there are at most polynomially many candidate $t$,
and the bound for each under $N(ta,I)$ is
$\exp(C'D-c'L^2)$.

\subsection{Additional rows just below the cutoff}

Put $\sigma=z^{-3\nu}$, $\chi=z^{-\beta/10}$.
At cost $o(1)$ we can require at each used report
\begin{equation}\label{tr:arrivals}
  \sum_{\substack{r<U\cdot a\le\tau,\ |U\cdot E_t(W)|\le\chi\\
                              y-2\sigma/y<Z_U<y}} w_U(y)
                                      \ge c_1 b\sigma
\end{equation}
for some fixed $c_1>0$. Indeed let
$T=\sum_U \lambda_U UU^\top$ for the partner measure in
\eqref{tr:internal}. Expanding the squared norm gives
$\|T\|_{\HS}\le C z^{-\beta/2}$. Thus
$\lambda\{|U\cdot E_t(W)|>\chi/2\}\le C L^2 z^{-\beta/2}/\chi^2=o(b)$.
Also, with $\chi'=\sigma L^{-20}$,
\[
 (\lambda\otimes M_y^{\rm act})\{|U\cdot V|>\chi'\}
        \le (\chi')^{-2}\|T\|_{\HS}|M_y^{\rm act}|\le z^{-.4\beta}
\]
by \eqref{tr:common}. Drop partners with
$M_y^{\rm act}\{V:|U\cdot V|>\chi'\}>z^{-.1\beta}$ and unsafe ones.
Together with the projection restriction at $\chi/2$
this leaves mass at least $b/20$, since $b\ge z^{-\epsilon/6}$
and $.1\beta>3\nu+\epsilon/6$.

At fixed $a,t,z$ work under $N(ta,I)$.
With probability $1-o(1)$ in $k$ independent draws
from the remaining normalized mass, all pairwise
absolute correlations are at most $\chi'$. Move
their actual margins $u_i=Z_{U_i}-z\in[0,2L^2/z]$
to $[-.7\sigma/z,-.3\sigma/z]$ by \eqref{tr:move}.
The coefficients are negative, of total absolute value
at most $4kL^2/z$, since $k\chi'L^2=o(\sigma)$.
With constant weights $w_U(z)$ the box cost is at most
$(C/\sigma)^k$. Indeed the entries of
$G^{-1}(z\mathbf1+\mathbf d-t(A')^\top a)$
lie in $[z/2,2z]$ since $t\tau=o(z)$ and
$d_U\le2L^2/z$ on the tuple. Thus the integral on the
positive box is at most $(2/z)^k$ times the density at
zero, while the target density is at least $e^{-C k}$
times that at zero.

At an image of a failure fix one generating point.
Any other such preimage is within $8kL^2/z$ of this
one. Thus all possible tuple labels meet the projection
test at $\chi$ at the chosen point by Lipschitz continuity
of $E_t$. All have $r<U\cdot a\le\tau$.
Negative exceptions for the chosen tuple have image weight
at most $Ck z e^{-z^{.8}}$ by \eqref{tr:safe}.
Each other possible label which did not pass at the
chosen generating point belonged there to the open
interval in \eqref{tr:arrivals}, since its score could
increase by at most $4k L^2z^{-2-\nu}=o(\sigma/z)$.
Any that did pass must have absolute correlation above
$\chi'$ with a member of the chosen tuple, or its score
could have moved by only $o(\sigma/z)$. Their weight is
at most $k z^{-.1\beta}=o(b\sigma)$ by the deletion above.
Thus the total possible weight is at most $2c_1 b\sigma$
while the original product weight was at least $(b/30)^k$.
This bounds the failure probability per report and cell by
$(60C c_1)^k$. Taking $c_1$ small, summing and integrating
in the prior proves \eqref{tr:arrivals}.

\subsection{Comparing two reports}

By \eqref{tr:reportjac} there are $a,G$ with total retained
report weight at $W_t(G)$ at least $c'D$. We show that
all such reports are in at most two consecutive intervals
of the relative partition. Indeed take any two $t<t'$,
and write $y$ for the cutoff of the first and $y'$ for
that of the second. If $t'-t\ge t/D$, then
\[
 W_{t'}(G)-W_t(G)=(t'-t)a+\theta e(G),\qquad |\theta|\le1/D .
\]
At the first point a partner mass at least $b/20$ has
$|U\cdot e(G)|\le\chi$, as above. Each gains at least
$(t'-t)r/2$ since $\chi=o(tr)$. Their contribution to
$\mathcal F_y$ was at least $c'b/y$ by \eqref{bg:mills}.
Hence $y(t'-t)r\le C(\log y+\log y')$ by \eqref{tr:common}
at the second point. As $|y-t|,|y'-t'|\le3$, this gives
$t'-t\le C(\log y)/(yr)=o(t/D)$, a contradiction.
Here one uses $\log y'\le\log(2y)+(t'-t)/y$ and
$y^2r\gtrsim y^{1-\xi}$. The interval claim follows.

Within one of these intervals there are at least $c''D$
distinct reports since weights are bounded. Choose the
first and last, $t<t'$, now with $t'-t\ge c''' D w$ by
the grid spacing. On this interval $X_a(W_t(G))$ is
affine in $t$ with slope $1+a\cdot e(G)/d'=1+o(1)$
since $\|e(G)\|\le L$. As each cutoff lies within $2w$
of the corresponding scalar score, with comparable widths,
\[
       y'-y\ge (t'-t)/2,\qquad
       W_{t'}=(1+\theta)W_t-\theta S(G),\qquad
       \theta=(t'-t)/t.
\]
The same growth test on partners, now with displacement
$(t'-t)(a+e(G)/d')$, gives
$\theta\le C(\log y)/(y^2 r)$. Every row in
\eqref{tr:arrivals} gains at least $(t'-t)r/2>2\sigma/y$
because $y w r\gg z^{-2\nu}$. It therefore passes at $y$
at the second point. Its original score was strictly between
zero and $y$, so neither sign of its test had passed there
at the first point. These are at least
$c_1 q\pi_0 b\sigma K(y)$ distinct additional tests.

Use Lemma~\ref{tr:hull} with $u=100\log y$. At
$y_-=y-2u\theta/y$ the number of old passers lost at
the second point is at most $C K(y)e^{-u/3}$.
The count must be below $K(y_-)\le K(y)(1+C u\theta)$
by \eqref{main:rank} and \eqref{tr:haz} since $y_-<y'$.
This would require
\[
 q\pi_0 b\sigma\lesssim u\theta+e^{-u/3}
       \lesssim (\log y)^2/y^{1-\xi}=o(q\pi_0 b\sigma),
\]
using $b\ge z^{-\epsilon/6}$ and $y\ge x_*$. The contradiction
proves \eqref{tr:trim} together with \eqref{tr:largegoal}.

\section{Recovering the likelihood and preserving actual margins}
\label{tr:density}

Use $s(x)=x-\log x$, and retain the preceding mesh $z$, $L$,
$k$ and safety test \eqref{tr:safe}. In addition to
\eqref{tr:common} impose $H_0\le D+\sqrt D$. The cost is $o(1)$
by Lemma~\ref{bg:weak} and the exact ceiling $(q\pi_0)^{-1}$
in \eqref{tr:price}. We prove that up to $o(1)$ further cost,
for $y=\widehat x$ on $A$,
\begin{align}
 |m_y| &\le (1+o(1))(1+\mathcal F_{s(y)}(W)), \label{tr:mass}\\
 m_y\{U:0\le y(Z_U-y)\le 4/(\log y)^2\}
        &\le C L^{-2}(1+\mathcal F_{s(y)}(W)). \label{tr:margin}
\end{align}
Using the likelihood at $s(y)$ allows a move entirely
towards lower scores while covering asymptotically the
full Gaussian mass in each moved coordinate.

At each $z$ use ordered $k$-tuples with all pairwise
absolute correlations at most $\tau=2z^{-1-\xi}$. At
the original point require safety and
$u_i=X_{U_i}-z\in[0,20L/z]$ for each tuple member.
For \eqref{tr:margin} require also
$u_i\in[d_{U_i},d_{U_i}+5/(zL^2)]$. Write $V$ for
the sum of $\prod_i w_{U_i}(z)$ over these tuples in
each calculation. For $s=s(z)$ put $B=1+\mathcal F_s$.
We claim
\begin{equation}\label{tr:tuple}
 \E\frac{V}{B^{k-1}}\le
 \begin{cases}
   1+o(1) &\text{for the first test},\\
   (C/L^2)^k &\text{for the second}.
 \end{cases}
\end{equation}
Use \eqref{tr:move} with target box $u'_i\in[-2L,-1/z]$.
All coefficients are negative since
$k\tau L=o(1/z)$, and their absolute sum is at most
$4kL$. Thus for every original point and every target
on the same section
\[
          \mathcal F_s(W')\le(1+o(1/k))B(W).
\]
Indeed outside the negative exceptions in \eqref{tr:safe},
the exponent gain is at most $4skL z^{-1-\nu}=o(1/k)$,
and the exceptional mass is at most $k e^{-z^{.8}}$.

After multiplying the Gaussian law by the product of the
likelihood factors at $s$, the conditional law of the
tuple is $N(-L\mathbf1+s(G-I)\mathbf1,G)$, using the Gram
matrix of \eqref{tr:move}. On both boxes its log density
differs from that for $k$ independent $N(-L,1)$ variables
by at most
\[
      C(k^2\tau L^2+k^2 z\tau L+k^3z^2\tau^2)=o(1).
\]
This follows by expanding the quadratic form with
$\|G^{-1}-I\|_{\op}\le2k\tau$ and using
$|\log\det G|\le 2k^2\tau$. The target thus has
conditional probability $1-o(1)$ by the scalar normal tail.
For an original coordinate, multiplication by the factor
converting its likelihood weight to $w_U(z)$ gives exactly
\[
       \phi(u+L)\,\frac{\exp(-s(z+u)+s^2/2)}{Q(z)}
                      =\frac{\phi(z+u)}{Q(z)} .
\]
Its integral over $u\ge0$ is one, and the restricted
integral in the second test is at most $C/L^2$ since
$d_U\ge0$. Thus each summand in \eqref{tr:tuple} is
bounded, up to the stated factor, by the target integral of
$\prod_i\omega_s(U_i,W')/\mathcal F_s(W')^{k-1}$.
The conditional normalization from completing the square
is the same on both sides. Summation costs at most
$\E\mathcal F_s=1$, proving \eqref{tr:tuple}.

By Markov's inequality we have $V^{1/k}\le(1+L^{-1/2})B$
in the first case and $V^{1/k}\le C B/L^2$ in the second,
except on a set of probability $O(e^{-c'L^{3/2}})$ per
mesh point, still summable with \eqref{tr:price}.
For either mass on the left in \eqref{tr:mass}--\eqref{tr:margin},
discard unsafe labels and large centered overshoots as in
Section~\ref{tr:moderate}. If the remaining mass exceeds
$L^{-3}$, a tuple drawn independently from it after
normalization is counted by $V$ with probability $1-o(1)$.
In fact the positive exclusions per label have mass at most
$y^{-\xi}$ by \eqref{tr:second} and $G_\alpha\subseteq G_\beta$,
and the negative exclusions have negligible mass by
\eqref{tr:safe}. Sum over at most $k^2$ pairs.
The weights at $z,y$ differ by a factor $1+O(z^{-18})$.
Finally $|\partial_v\mathcal F_v|\le C e^{H_0}$ by the
individual ratios at $v\pm1$, giving a negligible change
from $s(z)$ to $s(y)$ on our cap. This proves both estimates.

For later use let $m'$ be $m_y$ restricted to labels
safe at $z$ and satisfying
\begin{equation}\label{tr:margins}
      y(Z_U-y)>4/(\log y)^2,\qquad y(X_U-y)\le10\log y .
\end{equation}
Set $m'=0$ off the retained observations. By
\eqref{tr:trim}, \eqref{tr:margin} and the integrated
weak bound on $e^{H_0}$ up to our cap, the expected loss
relative to $\ind_A M_y^{\rm act}$ is $o(D)$.
In \eqref{tr:mass} replacing $1+o(1)$ by one and deleting
the additive term costs $o(D)$ in expectation. The part
where $\log\mathcal F_{s(y)}<\sqrt D$ has integral
$O(1+\sqrt D)$ in likelihood units. The part above
$D-\sqrt D$ also costs $O(1+\sqrt D)$ by integration
of the weak tail through $D+\sqrt D$.
Omit $|m'|<\eta\mathcal F_{s(y)}$ at cost $O(\eta D)$
in expected mass. Thus the remaining event $A_0$ satisfies
\eqref{tr:transfer1} and the cutoffs of Proposition~\ref{tr:goal}.
On it we have, uniformly,
\begin{equation}\label{tr:nomination}
        \eta\mathcal F_{s(y)}\le |m'|\le 2\mathcal F_{s(y)}.
\end{equation}
Its definition has made no use of $\rho$. We proceed
to verify \eqref{eq:loss}.

\section{A common range of strengths}
\label{tr:calendar}

\subsection{Assuming a positive loss}

Suppose \eqref{eq:loss} fails on $A_0$ for a fixed
$0<\rho<10^{-12}$ with integer reciprocal. Use the physical
$x=s(y)$, $Y=\log x$, and write
\[
 \ell_0=\rho D\left\lfloor L_Y/(\rho D)\right\rfloor,\qquad
 d_Y=\lceil e^{\ell_0}\rceil e^{-(1+8\rho)D},\qquad
 g(W)=P_{b(Y)-Y}[(F_{b(Y)}-e^{(1+\rho)D})_+](W).
\]
The projection identity gives $0\le g\le \mathcal F_x$.
Along a subsequence we can retain observations in a single
band of fixed $\ell_0$ at each $D$, with
\begin{equation}\label{tr:contrary}
       g\ge c_1\mathcal F_x,\qquad
       H_0\le\log\mathcal F_x+C,\qquad
       a=\lfloor\log\mathcal F_x\rfloor\ge c_2D,\qquad b=e^a ,
\end{equation}
whose $\mathcal F_x$ integral is at least $c_3D$ for fixed
positive $c_1,c_2,c_3$. Indeed the first deletion costs
$O(c_1D)$ in the loss by Lemma~\ref{bg:weak}.
The next two cost at most $O(e^{-C}D)$ and $O(1+c_2D)$
by integrating the same bound up to the cap. Then there
are only a fixed number of bands. The number $b$ denotes
a level, distinct from the successor function $b(Y)$.
Write $\Delta=d_Y$ throughout this band. We call $a$
the shell index and measure cost by the sum over shells
of $b$ times probability. Thus the retained cost is bounded
below by a fixed positive multiple of $D$. In subsequent
deletions we can spend $o(D)$ and arbitrarily small fixed
multiples of $D$ by taking fixed cutoffs successively.

\subsection{Identifying a short range for each label}

Set $h=D^{-3}$ and
\[
 J_0=\log\sup_{0\le r\le1}T_r e^{H_0/2},\qquad
 a_0=(1+\rho/2)/2,\qquad \mathcal K=\{J_0\le a_0D\}.
\]
The function $J_0$ is even, convex and finite, of at
most quadratic growth by $H_0(w)\le\|w\|^2/2$ and the
Gaussian integral. By Jensen's inequality and
Lemma~\ref{bg:weak} with $f=e^{(1-\delta)H_0}$,
$\Prob(J_0>u)\le C_\delta e^{-2(1-\delta)u}$ for
$0<\delta<1/2$. Thus imposing $J_0(W)\le(a_0-\rho/32)D$
costs $o(1)$ by choosing $\delta$ sufficiently small.

Let $x'=\exp b(Y)$, $r=x/x'$. Tilting the kernel of $T_r$
by a term of $\mathcal F_{x'}$ gives a Gaussian of mean
$r(W+(x'^2/x-x)U)$ and covariance $(1-r^2)I$, the integral
of the term equal to $\omega_x(U,W)$. Since
$0<x'^2/x-x\le6\Delta x$, if $W+6\Delta x U\in\mathcal K$
then by convexity the tilted probability of
$\mathcal F_{x'}>e^{(1+\rho)D}$ is at most $e^{-\rho D/4}$,
using $J_0$ and Markov's inequality. Therefore at least
$c_1\mathcal F_x/2$ of the mass in $\omega_x$ has
\begin{equation}\label{tr:exit}
                     W+6\Delta x U\notin\mathcal K .
\end{equation}

Choose $m(U)>0$ with $\gamma(\mathcal K-m(U)U)=\delta_0$,
for a small fixed $\delta_0>0$. Existence follows from
continuity, the tail estimate on $J_0$ and boundedness of
the projection of $\mathcal K$ on $U$ by its own likelihood
term. The expected selected $\omega_x$ mass with
$x\ge m(U)$ is $O(\delta_0D)+o(1)$. Indeed replace each
shift $x$ by $\max(x,m(U))$ and add its reflection.
Apply \eqref{bg:exit} starting with $\mathcal K$ to get
a weak bound there with numerator $2\delta_0$ by
Corollary~\ref{bg:anderson}. Integrate to $e^{2D}$.

For the other end of the range use the weights
\[
 R_U(G)=\exp\{c_0 h
        (J_0(G+(1-h)m(U)U)-a_0D)_+\}.
\]
They are log convex with uniformly bounded second moment
for small enough fixed $c_0>0$. Indeed interpolate
$\mathcal K-m(U)U$ and $\{J_0\le a_0 D+u/h\}$
with weights $1-h,h$ in Lemma~\ref{bg:ehrhard}.
The first Gaussian quantile is fixed and the second at
least $c\sqrt{u/h}$ for large $u$, by the tail estimate.
The interpolated set lies in
$\{G:J_0(G+(1-h)m(U)U)\le a_0D+u\}$.
Thus the complement of this last set has probability
at most $C e^{-chu}$, enlarging $C$ for small $u$.

If $x\le(1-2h)m(U)$ and \eqref{tr:exit} holds,
convexity on this line and the strict interior bound at
$W$ give
\[
         \log R_U(W-xU)\ge c_\rho D h^2 m(U)/(\Delta x).
\]
Indeed the distance forward to the test point is at least
$h m(U)$, and $J_0$ gains at least $\rho D/32$ by distance
$6\Delta x$. Separate $2^k\le m(U)/x<2^{k+1}$, $k\ge0$,
and group $m(U)$ in dyadic intervals. For each group
$x$ lies in an interval of ratio four, and these intervals
overlap at most three times at fixed $k$. Apply
\eqref{tr:weighted} at clipping level $2D+B_k$ with
$B_k=c_\rho D h^2 2^k/\Delta$. The original selected mass
is at most $e^{2D}$, so the expected mass of these labels
is bounded by $C\sum_{k\ge0} e^{-B_k}(1+2D+B_k)=o(1)$.
Here the unit floors cost at most three per $k$ before
multiplication by $e^{-B_k}$ and the group masses sum
to one.

Hence after the allowed deletions a fixed fraction of
$\mathcal F_x$ comes from $(1-2h)m(U)<x<m(U)$, by
\eqref{tr:contrary} and Markov's inequality in the cost
measure. Partition the labels into groups $J$ with
$d\le m(U)<d e^h$, $d=e^{jh}$, $j\in\mathbb Z$.
Write $p_J=\pi(J)$, $d_J=d/(1+5h)$ and $V=d_J U$,
keeping the index. Define
\[
 \mu_t(V,w)=\pi_U r_t(V,w),\quad
 B_t^J(w)=\sum_{U\in J}\mu_t(V,w),\quad
 H_1(w)=\log\max\left\{1,\sup_{1/2\le |t|\le2}\sum_J B_t^J(w)\right\}.
\]
Only boundedly many groups can contribute to the fraction
at any $x$. Assign one measurably so that, with fixed $\zeta>0$,
\begin{equation}\label{tr:group}
       v_*(W)=x/d_J\in I=[1+h,1+8h],\qquad
                        B_{v_*}^J(W)\ge\zeta b .
\end{equation}
The list in $m'$ need not belong to this group. The same
even convex function $H_1$ is used throughout the band.
It has a finite Lipschitz constant in each fixed problem
and weak tail $2e^{-u}$ by Lemma~\ref{bg:weak}. Thus we may
impose $H_1\le a+C$ at arbitrarily small cost divided by
$D$, by increasing $C$ and summing over the shells.

Finally split the retained observations at a median $y_0$
of the physical cutoff $y$ in the cost measure.
The cost on any interval of $y$ of length one is bounded
by an absolute constant. Indeed $x=s(y)$ ranges over
length at most one, and for each component
$\E\sup_x r_x(U,W)$ on such an interval is at most
$1+1/\sqrt{2\pi}$ by integrating the largest translated
normal density. Thus we can keep $y\le y_0$ at cost still
bounded below by a positive multiple of $D$, and use
the part $y\ge y_0+1$ to form $C,S,e$ in
Section~\ref{tr:reference}, with $z=y_0+1/2$.
That part has Gaussian measure at least $e^{-2.5D}$
and on the hull $H_0,H_1\le2D$ by convexity.
Formula \eqref{tr:hinge} is now available for all
$1\le u\le y/10$ on the retained range.
This is precisely the likelihood setting of
Lemma~\ref{tr:project}, with $\mathcal H=H_1$,
$d=d_J$ for each group, level $B=\zeta b$ and
$y_*=v_*$. Use \eqref{ct:liner} through this reference
set. The constant $C_\delta$ for a retained line will
denote a bound on $\|e(G)\|/\sqrt D$ from
\eqref{ct:eq:contact}, enlarged if needed.

\section{Smoothing at a large loss}
\label{tr:smoothing}

Recall the fixed band and the cost in \eqref{tr:contrary}.
For the rest of the proof set
\begin{equation}\label{tr:parameters}
\begin{gathered}
 \nu_1=\rho/1000,\qquad \varepsilon_0=\nu_1/1000,\qquad
 p>10^8/(\rho\nu_1),\qquad 0<\vartheta<10^{-8}/p,\\
 T_0=(1+6\rho)D-\ell_0,\quad T_j=(1+\varepsilon_0)^j T_0,
                  \quad s_j=e^{-T_j}\quad (j\ge0).
\end{gathered}
\end{equation}
Here $p$ is a moment order. We have $T_0\ge6\rho D$ and
$\Delta/s_0=o(1)$. Put
\[
 f=e^{\vartheta H_1},\qquad p_s=P_s f,\qquad l_s=\log p_s,
                 \qquad B=b^\vartheta .
\]
The symbol $B$ now denotes this smoothed scale.
Require simultaneously
\begin{equation}\label{tr:smoothcap}
       \sup_{s\ge0} P_s f^4\le C_* B^4,\qquad
       \sup_{s\ge0} P_s e^{H_1/2}\le e^{4D}.
\end{equation}
The second costs $o(1)$ by Lemma~\ref{bg:weak}.
For the first use that lemma on $(f^4-C_* B^4/2)_+$,
whose integral is bounded by integrating the weak tail
of $H_1$. Failure has probability at most
$C_\vartheta C_*^{-1/(4\vartheta)}/b$ per shell, so by
increasing $C_*$ the total cost divided by $D$ is
arbitrarily small.

\subsection{A Lipschitz estimate for the loss}

We first prove that if $u\ge0$ has Lipschitz constant at
most $C\sqrt{D/s_0}$, common to this entire band, then
the cost of
\begin{equation}\label{tr:lipschitz}
                        |u(W)-L_Y(W)|\le C_1
\end{equation}
is $o(D)$ for fixed $C_1$.

Put $K_0=\{H_0\le D+\sqrt D\}$ and $A'=(1+\rho)D$.
On each interval $I_i=[t_i,t_{i+2}]$ of the log grid with
step $\Delta$, use $F=F_t$ and
$g_t=P_{t_{i+2}-t}[(F_{t_{i+2}}-e^{A'})_+]$. Both solve
$(\partial_t+\cL)g_t=0$ in the interior, and $0\le g_t\le F$.
Use the finitely many consecutive intervals needed through
$l_1$, including the two extra grid steps. By Jensen's
inequality $g_t\ge(F_t-e^{A'})_+$, which vanishes on
$K_0$. The integral $m(t)=\int(F_t-e^{A'})_+\dd\gamma$
is nondecreasing and at most one. Hence
$\int_{K_0}g_t\dd\gamma\le m(t_{i+2})-m(t)$ and
\begin{equation}\label{tr:gmass}
 \sum_i\int_{K_0} g_{t_i}\dd\gamma\le2,\qquad
 \sum_i\int_{I_i}\int_{K_0}g_t\dd\gamma\dd t\le4\Delta .
\end{equation}

We also have
\begin{equation}\label{tr:genergy}
     \sum_i\int_{I_i}\int_{K_0}
                 \frac{\|\nabla g_t\|^2}{1+g_t}\dd\gamma\dd t=O(D).
\end{equation}
Take a smooth squared cutoff $\chi$ equal to one through
$D+\sqrt D$, zero from $A'$, with
$|\chi'|\le C\sqrt\chi/D$ and $|\chi''|\le C/D^2$.
For $h_0(x)=(1+x)\log(1+x)-x$ the action of
$\partial_t+\cL$ on $\chi(\log F) h_0(g_t)$ is
\[
 \chi\frac{\|\nabla g_t\|^2}{1+g_t}
 +h_0(g_t)(\chi''-\chi')\|\nabla\log F\|^2
 +2\chi' h_0'(g_t)\nabla g_t\cdot\nabla\log F .
\]
On the support $h_0(g_t)\le CDg_t$ and
$|h_0'(g_t)|\le CD\sqrt{g_t/(1+g_t)}$.
Absorb half of the first term, leaving errors at most
$C\ind_{\{F\le e^{A'}\}}F\|\nabla\log F\|^2$.
The cutoff product is nonnegative at the left endpoint
and zero at the right. Integrate in $\gamma$ and time.
Each time belongs to at most two intervals up to endpoints,
and
\[
        \int_{\RR}\int_{\{F_t\le e^{A'}\}}
             F_t\|\nabla\log F_t\|^2\dd\gamma\dd t\le A'+1 .
\]
Indeed this is bounded by the increase of
$\int\Phi(F_t)\dd\gamma$ for $\Phi(x)=x\log x$ through
$e^{A'}$, continued affinely, by the chain rule and
$\int\cL\Phi(F_t)\dd\gamma=0$. The integral is between zero
and $A'+1$ by convexity and $\int F_t\dd\gamma=1$. One can
smooth the join before taking limits. All differentiations
on compact interior intervals use Gaussian smoothing of
finite sums of exponentials or of their clipped versions.
The values pass to the endpoints by dominated convergence
and the energy by Fatou's lemma. This proves \eqref{tr:genergy}.

For symmetric convex $K$ and bounded nonnegative Lipschitz
weight $v$, the proof of \eqref{bg:restricted} gives for
smooth convex $G$ with first two derivatives growing at most
exponentially in $\|w\|$ at fixed dimension
\[
          -\int_K v\,\cL G\dd\gamma
              \le \int_K\|\nabla v\|\|\nabla G\|\dd\gamma .
\]
Indeed pair $S$ with $(v\nabla G)(S)$ in the covariance
formula, using the contraction and the product rule.
The formula extends by smooth cutoffs to these square
integrable functions and their square integrable derivatives.

Choose a smooth convex function $\psi_0$ vanishing at zero
with derivative increasing from zero to one as $\log x$
runs from $D^{1/4}$ to $2D^{1/4}$, constant elsewhere,
and $\psi_0''(x)\le C D^{-1/4}\ind_{\{x\ge1\}}/x$
for $x>0$. Use
$G_t(w)=\psi_0(g_t(w))+\psi_0(g_t(-w))$.
A weighted version of \eqref{bg:exit} gives, for $a'>0$,
\begin{align*}
 a'\int_{K_0}v\ind_{\{\sup_{I_i}G_t>a'\}}\dd\gamma
 &\le\int_{K_0}vG_{t_i}\dd\gamma\\
 &\quad+\int_{I_i}\int_{K_0}
     \left(\|\nabla v\|\|\nabla G_t\|+
              v(\partial_t+\cL)G_t\right)\dd\gamma\dd t .
\end{align*}
In fact on successive intersections of $K_0$ with the
earlier sublevels, the preceding weighted inequality bounds
the increase of the integral between consecutive grid values.
Both error terms are nonnegative by the chain rule, so one
can enlarge the intersections to $K_0$. Use finite grids
of interior times, then continuity. The integral of the
source $(\partial_t+\cL)G_t$ on $K_0$ summed over intervals
is $O(D^{3/4})$ by \eqref{tr:genergy} and symmetry.

For integers $j\ge0$ take $v_j$ equal to one on
$u\in[j,j+1]$, supported within one further unit on either
side with linear transitions in $u$. Use threshold
$a'=c_1 e^{j-C_1}/4$. On the selected event in this
range satisfying \eqref{tr:lipschitz}, the threshold is
exceeded in its corresponding grid interval, by
\eqref{tr:contrary} and $\psi_0(x)\ge x/2$ for
$x\ge c_1 e^{\sqrt D}$. There $F_Y\le e^{j+1+C_1}$.
Sum the weighted inequality over $i,j$. We have
$\sum v_j\le4$ and $\sum\|\nabla v_j\|\lesssim\sqrt{D/s_0}$.
By Cauchy--Schwarz and \eqref{tr:gmass}--\eqref{tr:genergy},
using $1+g_t\le2g_t$ where $\psi_0'\ne0$, the cost is
\[
 O\left(1+D^{3/4}+\sqrt{D/s_0}\sqrt{D\Delta}\right)=o(D).
\]
This proves the asserted bound for \eqref{tr:lipschitz}.

\subsection{Bounding the gap from a later observation}

It follows that, for any fixed $C>0$,
\begin{equation}\label{tr:barrier}
             \{p_{s_0}(W)\ge e^{-C}B\}\quad\text{has cost }o(D).
\end{equation}
Indeed $u=\vartheta^{-1}l_{s_0}$ is nonnegative and within
a fixed constant of $L_Y$ on that event by \eqref{tr:smoothcap}.
It is $O_\vartheta(\sqrt{D/s_0})$-Lipschitz on
$\{P_{s_0} f^2\le e^{40D}\}$, which includes the retained
points. Differentiate the Gaussian kernel to see that
$\nabla l_s$ is the mean innovation under the density
$f/p_s$ on the kernel, multiplied by
$e^{-s}/\sqrt{1-e^{-2s}}$. For any density $g$ on
standard Gaussian space the squared norm of the mean
is at most $2\int g\log g\dd\gamma\le2\log\int g^2\dd\gamma$.
The first bound follows from nonnegativity of the entropy
relative to any translated Gaussian, optimizing the shift,
and the second from Jensen's inequality. Apply this with
$p_s\ge1$ and use convexity of $l_s$ by H\"older's inequality
to get the two point bound from the endpoint gradients.
Extend $u$ with the same constant by taking the infimum
of the value at each such point plus the constant times
distance. Now use \eqref{tr:lipschitz}.

For a sufficiently small fixed $c_*>0$ with
$c_*<\zeta^\vartheta/2$ let
\[
     i_*=\min\{i\ge0:\min_{0\le s\le s_i}p_s(W)\ge c_* B\}.
\]
This exists by continuity and $f(W)\ge(\zeta b)^\vartheta$
from \eqref{tr:group}. We can assume $i_*>0$ by
\eqref{tr:barrier}. For each $t\in I$ delete from group
$J$ any label $V$ admitting a point
\begin{equation}\label{tr:continue}
 W'=W+\theta(tV+E'),\qquad \|E'\|\le C_e\sqrt D,\qquad
                     \theta\ge D^2s_{i_*-1},
\end{equation}
satisfying the second bound in \eqref{tr:smoothcap}.
Here $C_e$ is any fixed constant. This test is Borel,
by fixing $i_*$ and imposing an integer upper bound on
$\theta$, projecting with the remaining witness parameters
in a compact set and taking a countable union. The smoothing
cap is closed by continuity at each time.

The deleted mass in $\mu_t$ is at most $.01\zeta b$,
with $c_*$ chosen independently of $C_e$.
To prove this take $v\in(0,s_{i_*-1}]$ with $p_v(W)<c_* B$,
$r'=e^{-v}$, $\lambda=(r')^{-2}-1\le3s_{i_*-1}$,
$r_c=(1+D\lambda)^{-1/2}$ and
$W_c=r_c W+\sqrt{1-r_c^2}\,N$ with $N$ standard Gaussian.
For an indicated label, tilting $N$ by $\sqrt{D\lambda}\,tV$
makes the mean of $W_c$ equal to $r_c(W+D\lambda tV)$.
Adding $r_cD\lambda E'$ gives $r_c$ times a convex
combination of $W,W'$. Log convexity bounds
$T_{r_c}e^{H_1/2}$ at that combination by $e^{4D}$.
The added shift has size in standard deviation units
at most $C_e D\sqrt\lambda=o(1)$. By Markov and then
Cauchy--Schwarz with the Gaussian density ratio,
\[
                  \Prob_{\rm tilt}\{H_1(W_c)>24D\}\le e^{-D}.
\]

If the mass $M$ of indicated labels is at least $.01\zeta b$,
their normalized density on $N$ is
\[
    L_c(N)=\frac1M\sum_{V\ {\rm indicated}}
               \mu_t(V,W)r_{\sqrt{D\lambda}}(tV,N).
\]
The numerator is the same submixture at $t/r_c,W_c$,
hence at most $e^{H_1(W_c)}$ since $t/r_c\in[1/2,2]$.
Thus $L_c\ind_{\{H_1(W_c)\le24D\}}$ has integral $1-o(1)$
and is bounded by $e^{24D}$. By Lemma~\ref{bg:hyper}
its image under $T_{1/\sqrt D}$ has $L^2$ norm bounded by
its $L^{1+1/D}$ norm, at most $e^{24}$.
Consequently $T_{1/\sqrt D}L_c\ge1/2$ with probability
bounded below, by Cauchy--Schwarz. But its numerator is
the same submixture at $t/r',r'W+\sqrt{1-(r')^2}\,N$.
We deduce $p_v(W)\ge c(M/2)^\vartheta$, contradicting
the choice of $v$ for sufficiently small $c_*$.

We can therefore use \eqref{tr:continue} as the allowed
deletion in Lemma~\ref{tr:project} at level $\zeta b$.
Taking $C_e\ge2C_\delta$, any subsequent witness $t'>t$
on the same line that satisfies the second smoothing
cap has
\begin{equation}\label{tr:gap}
                    t'/t-1<D^2s_{i_*-1}
\end{equation}
by \eqref{ct:liner}, since its displacement is
$(t'/t-1)(tV+t e(G))$. This bound uses only the
index at the earlier witness.

\section{Directions with a reference point in the hull}
\label{tr:correction}

We will move an observation along $\vartheta^{-1}\nabla l_s$
plus a correction, so that the sum points away from a point
of $C$. Derivative estimates must be uniform in the norms
of the rescaled loadings $V$. We first control the residual
when the strength and the label are selected using the
smoothed observation.

\subsection{A small exceptional set at a random strength}

Use $r=e^{-s}$, $\sigma=\sqrt{1-r^2}$ for $0<s\le s_0$.
The sums over $V$ in this section use the entire rescaled
prior. If $\gamma(A')\le e^{C'D-c'z}$ and
$z\ge C_1(1+D+\log(1/\sigma))$, set $k=T_r\ind_{A'}$.
For sufficiently large $C_1$ and sufficiently small $c_2>0$
depending only on $C',c'$,
\begin{equation}\label{tr:rare}
 \gamma\left\{\sup_{1/2\le |t|\le2}
         \sum_V\mu_t(V,w) k(w-tV)> e^{-c_2 z}\right\}
                                            \le C' e^{-c_2 z}.
\end{equation}
We prove this for $1/2\le t\le2$, then reflect the loadings.

Take $g=(k+e^{-c'z/2})/2$, $m=\E g\le e^{-c'z/3}$
and $u=\log g$. Differentiating the kernel as for
\eqref{tr:barrier} gives $\|\nabla u\|\le C\sqrt z/\sigma$
since the normalized kernel weight is at most $1/g$.
Factoring out the Gaussian quadratic gives
$\nabla^2u\succeq-r^2\sigma^{-2} I$ by log convexity
of the remaining Laplace integral. Put $A_1=C_3\sqrt z/\sigma$
larger than the gradient bound and use
\[
 \Phi_t(V,w)=\min_x
       \{u(x-tV)+A_1^2\|x-w\|^2/2+H_1(x)/z\}.
\]
The objective is strongly convex and coercive, with a
unique minimizer $x$ continuous in the parameters.
Comparing the two optimizers under a parameter change shows
that the minimum is continuously differentiable in $w,t$
with $\nabla_w\Phi_t=A_1^2(w-x)=:B_V$. On $H_1(w)\le2z$,
comparison with $x=w$ and completing the square give
\begin{equation}\label{tr:penalty}
 u(w-tV)-1/2\le\Phi_t\le u(w-tV)+2,\qquad
                     H_1(w-B_V/A_1^2)\le3z .
\end{equation}

Put $\lambda=e^{-c_2 z}/2$ and
\[
 C_t(w)=\min\left\{1,
  \left(\max_{1/2\le v\le t}\log\sum_V\mu_v(V,w)e^{\Phi_v(V,w)}
                                            -\log\lambda+2\right)_+\right\}.
\]
On $H_1\le2z$ the event in \eqref{tr:rare} gives $C_2(w)=1$
for the positive strengths. Where $\partial_t C_t>0$
on this cap, $m_t(w)=\sum_V\mu_t(V,w)g(w-tV)\ge c\lambda$
by \eqref{tr:penalty}. The same holds initially when
$C_{1/2}>0$. Integrate the nonnegative time derivative,
inserting this mass, and translate to $w=G+tU'$ for the
inserted label $U'$. The cap cuts each line in an interval
on which the total derivative integrates to at most one.
The same local Lipschitz chain rule as in
Section~\ref{tr:projection} bounds $\lambda$ times the
probability on the cap by
\[
 C m+C\sum_{U'}\pi_{U'}\E_G\left[g(G)
       \int_{\{1/2\le t\le2:\ H_1(G+tU')\le2z\}}
                (-U'\cdot\nabla C_t(G+tU'))_+\dd t\right].
\]
The weight $\pi_{U'}$ is that of the original label.

In the interior of the clamp the spatial derivative
almost everywhere is a weighted average of $vV+B_V$
at a winning strength $v$, with weights proportional to
$\mu_v e^{\Phi_v}$. This follows by tangency, holding the
winning strength fixed at a differentiability point.
For the $vV$ term Jensen applied to $e^{-tU'\cdot vV}$
bounds the negative part of the averaged projection by
$C(1+H_1(G)+|\log\lambda|)$. Indeed the likelihood
sum after this multiplication is at most $e^{2+H_1(G)}$
by \eqref{tr:penalty}, while the denominator exceeds
$e^{-2}\lambda$. This part costs $O(\sqrt m+zm)$ by
Cauchy--Schwarz. For the remaining term translate back to
$w$. For each $B_V$ under consideration,
\[
 \sum_{U'}\mu_t(U',w)g(w-tU')(-U'\cdot B_V)_+
             \le2 A_1^2m_t(w)\log(1+e^{3z}/m_t(w)).
\]
Indeed apply Jensen to the exponential after scaling
by $t/A_1^2$, and use $e^{x_+}\le1+e^x$ and
\eqref{tr:penalty}. The bound survives averaging over
the winning labels. Concavity and $\E m_t=m$ give total
cost $O(A_1^2m\log(1+e^{3z}/m))$. Since
$A_1^2=O(z/\sigma^2)$ these costs are at most
$C e^{-2c_2 z}$ with the stated choices of constants.
The discarded cap complement has probability at most
$2e^{-2z}$, proving \eqref{tr:rare}.

\subsection{The correction and its derivative}

For independent standard $W,N$ put
\[
        X=rW+\sigma N,\qquad N'=\sigma W-rN.
\]
Then $X,N'$ are independent standard Gaussians. Given
$X$ choose a maximizing signed $t$ for $H_1(X)$ and
draw $V$ proportionally to $\mu_t(V,X)$. Use $M=tV$,
taking $M=0$ when the floor one wins. Use a fixed
measurable tie rule, for instance the least maximizing
strength when the floor does not win. The rule uses no
information from $N'$. By tangency
$\E[M\mid X]=\nabla H_1(X)$ at differentiability points.
Set
\[
 Q'=W-rM=r(X-M)+\sigma N',\qquad
 \langle A\rangle_w=\E[f(X)A\mid W=w]/p_s(w) .
\]
Applying \eqref{tr:rare} to $\{R_e>z\}$ in \eqref{tr:tail}
gives
\begin{equation}\label{tr:residual}
  \Prob\{R_e(Q')>z\}\le C e^{-c z},
       \qquad z\ge C_1(1+D+\log(1/\sigma)).
\end{equation}
Indeed at the chosen strength the normalizing sum of
likelihood weights is at least one. Conditional on $X,M$,
the probability uses $T_r\ind_{\{R_e>z\}}(X-M)$, so both the
exception and the bound off it in \eqref{tr:rare} apply.
Use \eqref{tr:tail} directly at $W$ on the floor branch.

Differentiating $p_s$ gives
\begin{align}
  B_s^0(w)&=\vartheta^{-1}\nabla l_s(w)=r\langle M\rangle_w,
                 & d_s(w)&=\langle e(Q')\rangle_w,\notag\\
  B_s^0(w)+d_s(w)&=w-\langle S(Q')\rangle_w .\label{tr:correct}
\end{align}
By convexity the average belongs to $C$.
For $A(w)=\E[f(X)e(Q')\mid W=w]$ differentiate the
conditional Gaussian density at fixed $X,M$ to get
\begin{align*}
 DA&=\E[f(X)(De(Q')+(r/\sigma)e(Q')N^\top)\mid W],\\
 \operatorname{div}_\gamma A
       &=\sigma^{-1}\E[f(X)R_1\mid W],
              \qquad R_1=\sigma\operatorname{tr} De(Q')-N'\cdot e(Q').
\end{align*}
These identities in weak derivatives follow by Fubini
and Lipschitz continuity of $e$. Conditional on $X,M$,
the maps $N'\mapsto N'\pm e(r(X-M)+\sigma N')/4$
are injective and have log Gaussian Jacobian at least
$\pm R_1/4-C R_e(Q')$ by \eqref{tr:taylor}.
Thus $|R_1|$ satisfies a bound of the form
\eqref{tr:residual}, by splitting at $R_e(Q')=z/(8C)$
and integrating both Jacobians.

Put
\[
               M_s(w)^2=\E[f(X)^2(1+\|e(Q')\|^2)\mid W=w].
\]
Here $M_s(w)$ with an observation argument denotes a scalar
moment bound, distinct from the empirical masses. In the
next estimates write $T=T_j$ and $s\in[s_{j+1},s_j]$.
Conditional Gaussian projection gives
$\|\E[\varphi(N)N^\top]\|_{\HS}^2\le\E\|\varphi(N)\|^2$
by orthogonality of the coordinates. In particular
$\sigma\|\nabla p_s(w)\|\le M_s(w)$ and
$\|d_s(w)\|\le M_s(w)$ since $p_s\ge1$.
Using the same projection for $DA$, H\"older's inequality,
\eqref{tr:residual} and $\|f\|_{1000p}\le C_p$, we obtain
\begin{equation}\label{tr:regular}
 \|M_s\|_{16p}+\big\|\|d_s\|\big\|_{16p}
   +\sigma\left(\big\|\|Dd_s\|_{\HS}\big\|_{8p}
                 +\|\operatorname{div}_\gamma d_s\|_{8p}\right)
                     \le C_p(1+D+T)^2 .
\end{equation}
Outer norms are Gaussian $L^p$ norms with the indicated
exponents. In detail the first two terms are at most
$C_p(1+D+T)$ by Jensen and \eqref{tr:residual},
since $\log(1/\sigma)=O(T)$. For the derivatives of $A$,
the same estimate applies after multiplication by $\sigma$,
using $R_e$ and the tail of $|R_1|$. In the quotient
$A=p_s d_s$ the added term in either scaled derivative
is bounded by $M_s^2$.

We will also use
\begin{equation}\label{tr:regularpair}
 \|d_s(w)-d_s(w')\|\le
      \frac{C}\sigma(1+M_s(w)^2+M_s(w')^2)\|w-w'\|.
\end{equation}
At distances larger than $\sigma$ use the value bound.
At smaller distances first change the explicit $w$ in
$e(w-rM)$ at cost at most $2p_s(w)\|w-w'\|$ in $A$.
Changing the conditional kernel to that at $w'$ then costs
at most $M_s(w')(\exp(r^2\|w-w'\|^2/\sigma^2)-1)^{1/2}$
by the Gaussian density ratio and Cauchy--Schwarz.
Apply the same bound to $p_s$ and divide.

\section{A displacement forced by the loss}
\label{tr:flow}

\subsection{Moving to the initial smoothing time}

Construct one flow per shell, using the common rescaled prior
and time $s_0$ throughout the band. Choose a smooth
nonincreasing $\psi$ with values in $[0,1/4]$, equal to
$1/4$ below $\log(c_* B)-1$ and zero above $\log(c_*B)$,
by translating one fixed function. Take $\Psi'=\psi$.
Starting at $X_0(w)=w$ solve
\[
                 \dot X_s=-\psi(l_s(X_s))\nabla l_s(X_s),
                    \qquad 0<s\le s_0.
\]
Here $X_s$ is a point of the Gaussian space. For the fixed
finite problem the velocity is bounded since $H_1$ is
Lipschitz. Its spatial derivative is
$O_{\rm data}(1+s^{-1/2})$. Indeed one can differentiate
$P_s f$ once using the bounded log gradient of $f$ and once
using the kernel at cost $O(s^{-1/2})$. Compare $f$ to
its value at $e^{-s}w$ by log Lipschitz continuity for
a bound on the ratio to $p_s$, uniform in $w$ for the
fixed dimension and prior. These integrable bounds give a
unique flow. Indeed subdivide so that the integral of the
spatial derivative bound on each piece is less than $1/2$.
The integral equation is then a contraction on continuous
paths in supremum norm, also backwards, proving injectivity.
Difference quotients converge to the solution of the
linearized integral equation by that same estimate and
dominated convergence. This gives differentiability in
the starting point and the Gaussian Jacobian formula by
the determinant calculation in Section~\ref{tr:projection}.

Write $g_s=\nabla l_s(X_s)$, $\psi_s=\psi(l_s(X_s))$
and similarly for $\psi_s'$. As
$\partial_s l_s=\cL l_s+\|\nabla l_s\|^2$, integrating
the Gaussian divergence of the velocity gives
\begin{equation}\label{tr:switch}
 \log J_\gamma X_s(w)=\Psi(\log f(w))-\Psi(l_s(X_s))
         +\int_0^s(\psi_v-\psi_v^2-\psi_v')\|g_v\|^2\dd v .
\end{equation}
Use continuity at zero. In particular $J_\gamma X_s\ge1$
on $\mathcal A_b=\{f\ge c_*B\}$, since the initial primitive
is maximal there. At retained observations $X_s(W)=W$
through $s_{i_*}$ by definition of $i_*$ and uniqueness.

For every fixed $K_1>1$ the selected cost of
$J_\gamma X_{s_0}\le K_1$ is $o(D)$. Indeed
\eqref{tr:switch} gives there
\[
 \int_0^{s_0}\psi_v\|g_v\|^2\dd v\le C\log K_1,\quad
 p_{s_0}(X_{s_0})\ge c_{K_1}B,\quad
 \|X_{s_0}-W\|\le C_{K_1}\sqrt{s_0}.
\]
The second uses the constant positive value of $\psi$
below the transition, the third Cauchy--Schwarz.
Changing the Gaussian center and using \eqref{tr:smoothcap}
gives $P_{s_0} f^2(X_{s_0})\le C_{K_1}B^2$
by Cauchy--Schwarz with the density ratio. Thus
$\|\nabla l_{s_0}(X_{s_0})\|\le C_{K_1}/\sqrt{s_0}$
by projection on the linear kernel coordinates.
The supporting plane gives $p_{s_0}(W)\ge c'_{K_1} B$.
Apply \eqref{tr:barrier}.

Use $\mathsf A_j$ for uniform averaging over
$s\in[s_{j+1},s_j]$. Define
\begin{align}
 \Pi_j^0(w)&=\mathsf A_j[\psi_s B_s^0(X_s)]
          =\frac{X_{s_{j+1}}(w)-X_{s_j}(w)}
                   {\vartheta(s_j-s_{j+1})},\notag\\
 D_j(w)&=\mathsf A_j[\psi_s(d_s(X_s)+w-X_s)],\qquad
       \Pi_j=\Pi_j^0+D_j,\qquad L_j=e^{(1-\rho)T_j}.
                                                   \label{tr:fields}
\end{align}
The symbol $L_j$ in these displacement estimates is a
deterministic threshold. By \eqref{tr:correct},
\begin{equation}\label{tr:fieldanchor}
     \Pi_j(w)=\lambda_j(w)(w-Z_j(w)),\qquad
        \lambda_j=\mathsf A_j[\psi_s]\in[0,1/4],\quad Z_j(w)\in C ,
\end{equation}
using convexity for the average, and any point of $C$ when
$\lambda_j=0$.

After discarding arbitrarily small cost divided by $D$,
we can choose a $j<i_*$ such that
\begin{equation}\label{tr:responsive}
           m'\{U:y U\cdot\Pi_j^0(W)\ge 4 L_j\}\ge b/T_j^3 .
\end{equation}
Otherwise, except for mass at most $b\sum_jT_j^{-3}=o(b)$
in $m'$, by telescoping
\[
       y U\cdot(W-X_{s_0})\le
                    4\vartheta\sum_{j\ge0} e^{-\rho T_j}=o(1).
\]
These labels still pass at $y-1/y$ at $X_{s_0}$.
Consequently $M_*(X_{s_0})\ge c'b$ by
\eqref{tr:haz} and \eqref{tr:nomination}. On
$J_\gamma X_{s_0}>K_1$ the probability is at most
$C/(K_1 b)$ by injectivity and the weak bound at the image.
Take $K_1$ sufficiently large and use the preceding paragraph.
Select the first successful $j$. There is no factor for
the number of groups since the flow is common to all of them.

\subsection{Uniform estimates away from small exceptions}

For each index, with $T=T_j$, we construct a Borel set
$\mathcal G_{b,j}\subseteq\mathcal A_b$ satisfying
\begin{equation}\label{tr:exception}
 \gamma(\mathcal A_b\setminus\mathcal G_{b,j})
            \le C/(bT)+C e^{-10D-3T}.
\end{equation}
On it the following entries are upper bounds, with
derivative bounds understood almost everywhere.
\begin{equation}\label{tr:table}
\begin{array}{c|ccc}
 &\text{norm}&\text{Lipschitz bound on pairs}&
       \|D(\cdot)\|_{\HS}+|\operatorname{div}_\gamma(\cdot)|\\ \hline
 \Pi_j^0&e^{(.5+\nu_1)T}&e^{(1+2\nu_1)T}&e^{(1+\nu_1)T}\\
 D_j&e^{.03T}&e^{.6T}&e^{.6T}.
\end{array}
\end{equation}
We need these estimates for points other than the original
selections.

Put
\[
 A(w)=\int_0^{s_0}\ind_{\{p_v(X_v(w))\ge c_*B/e\}}\|g_v\|^2\dd v ,
\]
using the base of natural logarithms in the denominator.
Then $\int_{\mathcal A_b} A\dd\gamma\le C/b$.
Indeed $J_\gamma X_v\ge1$ there, so it suffices to integrate
the same expression at ordinary Gaussian points. Use the
convex primitive with second derivative
$x^{-2}\ind_{\{x\ge c_*B/(2e)\}}$ and value and slope
zero below that threshold. The decrease of its Gaussian
integral at $p_v$ is the time integral of its second
derivative times $\|\nabla p_v\|^2$ by integration by parts.
The initial integral is at most
$C\E[f\ind_{\{f\ge c_*B/(2e)\}}]/B\le C/b$
by Lemma~\ref{bg:weak}. Smooth approximations with
the cutoff below $c_*B/e$ give the same bound.

Require $A(w)\le\delta_2 T$ with $\delta_2$ sufficiently
small. Call the resulting subset of $\mathcal A_b$
$\mathcal A_j'$. This costs the first term in
\eqref{tr:exception}. For two paths at $x,x'$ at time
$v$ assume $l_v(x)\ge l_v(x')$. By convexity,
\begin{align*}
 \tfrac12\partial_v\|x-x'\|^2
 &\le(\psi(l_v(x'))-\psi(l_v(x)))\,\nabla l_v(x)\cdot(x-x')\\
 &\le C\ind_{\{p_v(x)\ge c_*B/e\}}
                 \|\nabla l_v(x)\|^2\|x-x'\|^2 .
\end{align*}
The first inequality uses gradient monotonicity and
$\psi\ge0$. Reverse the roles as needed and integrate using
the sum of both energies. This bounds the Lipschitz
constant of every $X_v$ on $\mathcal A_j'$ by
$e^{\nu_1T/100}$.

Write $K_v=DX_v$, $u_v=X_v-I$ and
\[
 H_v=\psi_v \nabla^2 l_v(X_v)+\psi'_v g_v g_v^\top,\qquad
 Q_v=\int_0^v(-\psi_s')\|g_s\|^2\dd s .
\]
Then $\dot K_v=-H_v K_v$,
$\|K_v\|_{\op}\le e^{Q_v}$ by differentiating on
vectors, and $Q_v\le\nu_1T/1000$ on $\mathcal A_j'$
by choice of $\delta_2$. Here $I$ in matrix expressions
denotes the identity. Direct differentiation gives
\begin{align*}
 \partial_v\left(\tr(K_v-I)-\log\det K_v
                      -\tfrac12\|K_v-I\|_{\HS}^2\right)
   &=\tr\{H_v(I-K_v)(I-K_v)^\top\}\\
   &\ge-\dot Q_v(1+e^{Q_v})^2.
\end{align*}
Integrating and using $\log J_\gamma X_v\ge0$ gives
\[
  \operatorname{div}_\gamma u_v
   \ge\tfrac12(\|u_v\|^2+\|Du_v\|_{\HS}^2)-C e^{3Q_v}.
\]
For $\lambda=e^{-\nu_1 T/40}$ the map $I+\lambda u_v$
is injective on $\mathcal A_j'$ by the Lipschitz bound.
Its log Gaussian Jacobian by \eqref{tr:taylor} is at least
\[
 c\lambda\left(|\operatorname{div}_\gamma u_v|
                     +\|u_v\|^2+\|Du_v\|_{\HS}^2\right)
                                -C\lambda e^{3Q_v},
\]
using also the bound just obtained on the negative part.
The last term tends to zero. Integration of this Jacobian
gives for every fixed $p'>0$
\begin{equation}\label{tr:umoment}
 \left\|\ind_{\mathcal A_j'}
  \left(|\operatorname{div}_\gamma u_v|+\|u_v\|^2+
                 \|Du_v\|_{\HS}^2\right)\right\|_{p'}
        \le C_{p'} e^{\nu_1 T/40}
                         \qquad(0\le v\le s_0).
\end{equation}
Impose next
\begin{equation}\label{tr:average}
    \mathsf A_j[1+M_s(X_s)^8+\|u_s\|^2]\le e^{\nu_1 T/10}.
\end{equation}
Indeed \eqref{tr:umoment}, \eqref{tr:regular} and
$J_\gamma X_s\ge1$ on $\mathcal A_b$ bound the $L^p$ norm
on $\mathcal A_j'$ of the left side by
$C_p(1+D+T)^{16}e^{\nu_1 T/40}$. The probability of
failure is $O(e^{-10D-3T})$ by \eqref{tr:parameters}.
Here and below a margin of $\nu_1 T/100$ in the exponent
suffices when applying Markov with moment $p$, since
$T\ge6\rho D$.

For $\Pi_j^0$ use the endpoint formula in \eqref{tr:fields}.
Its pair estimate follows from that of $X_s$ since
$s_j-s_{j+1}\sim e^{-T}$. Its derivative and divergence
satisfy \eqref{tr:table} after applying \eqref{tr:umoment}
to $u_s$ at both endpoints and deleting another
$O(e^{-10D-3T})$ in probability. Its value bound follows by
averaging $\|B_s^0(X_s)\|\le C_\vartheta s^{-1/2}M_s(X_s)$
and using \eqref{tr:average}.

For $D_j$ put $D_s'=d_s(X_s)-u_s$ in its integrand.
The value bound follows directly from \eqref{tr:average}.
Use
\[
 \operatorname{div}_\gamma(d_s\circ X_s)
  =(\operatorname{div}_\gamma d_s)(X_s)
     +\tr\{Dd_s(X_s)(K_s-I)\}+u_s\cdot d_s(X_s).
\]
The derivative has Hilbert--Schmidt norm at most
$\|Dd_s(X_s)\|_{\HS}e^{Q_s}$. Multiplication by $\psi_s$
adds at most $C e^{Q_s}\|g_s\|\|D_s'\|$ to either
derivative estimate. Thus by \eqref{tr:regular} and
\eqref{tr:umoment}, using Cauchy--Schwarz in the trace
and H\"older in space, the $L^p$ norms on $\mathcal A_j'$
of the derivative norm and absolute divergence of the
integrand are bounded by
\[
          C_p(1+D+T)^4 e^{(1+\varepsilon_0)T/2+\nu_1T/10}.
\]
Indeed $\sigma^{-1}\le C e^{(1+\varepsilon_0)T/2}$
and composition with $X_s$ in an $L^{p'}$ estimate
on $\mathcal A_j'$ costs at most one by the Jacobian.
Average in $s$ and apply Markov. Differentiation under
the average is justified in weak derivatives by local
Lipschitz bounds on compact time intervals away from zero.
For the pair bound use \eqref{tr:regularpair} and
\[
 |l_s(x)-l_s(x')|\le
             (\|\nabla l_s(x)\|+\|\nabla l_s(x')\|)\|x-x'\|.
\]
The factor from $X_s$ is at most $e^{\nu_1 T/100}$.
The other factor is bounded by $C/\sigma$ times the
sum of $1+M_s(X_s)^2+\|u_s\|^2$ at the two endpoints,
using $2ab\le a^2+b^2$. Apply \eqref{tr:average}
to finish \eqref{tr:exception}--\eqref{tr:table}.

\subsection{One loading at two nearby observations}

Put $\mathcal B_s(x)=\psi(l_s(x))B_s^0(x)$,
\[
        \mathcal D_U(w)=\mathsf A_j[
                       \|D\mathcal B_s(X_s(w))^\top U\|].
\]
For $s\in[s_{j+1},s_j]$ we have
\begin{align*}
   \|D\mathcal B_s(x)\|_{\HS}&\le C s^{-1}(1+M_s(x)^2),\\
   \sup_{\|x'-x\|\le\sqrt s}\|D^2\mathcal B_s(x')\|_{\op}
                               &\le C s^{-3/2}(1+M_s(x)^3).
\end{align*}
For the second derivative of $p_s$ at $x$ the bound in
Hilbert--Schmidt norm is $C\sigma^{-2}(P_s f^2(x))^{1/2}$.
Indeed test the differentiated kernel on any symmetric
matrix of Hilbert--Schmidt norm one and use that the
corresponding centered Gaussian quadratic form has second
moment two by diagonalization. Derivatives of order
$i=1,2,3$ at $x'$ are bounded in operator norm by
$C_i\sigma^{-i}(P_s f^2(x))^{1/2}$. Differentiate the
Gaussian kernel against unit directions and change the
center to $x$. The density ratio has bounded fourth
moment since $\|x'-x\|/\sigma$ is bounded. The differentiated
factor after taking out $O(\sigma^{-i})$ is a polynomial
of bounded coefficients and degree in at most three unit
projections, also with bounded fourth moment. Use
Cauchy--Schwarz and then $p_s\ge1$ with the bounded
derivatives of $\psi$.

By \eqref{tr:average}, on $\mathcal G_{b,j}$ we have
\[
 \mathsf A_j[\|D\mathcal B_s(X_s(w))\|_{\HS}^2]
                                      \le e^{2(1+\nu_1)T}.
\]
For $w,w'$ there with
$e^{\nu_1 T/100}\|w-w'\|\le\sqrt{s_{j+1}}$, Taylor's
theorem at $X_s(w)$ and the Lipschitz bound on $X_s$ give
\begin{align}
 |U\cdot(\Pi_j^0(w')-\Pi_j^0(w))|
 &\le e^{\nu_1 T/100}\mathcal D_U(w)\|w'-w\|\notag\\
 &\quad+e^{(1.5+2\nu_1)T}\|w'-w\|^2 .\label{tr:individual}
\end{align}
This argument differentiates only the smoothed field in
the Taylor expansion.

\section{A gain in the number of rejections}
\label{tr:gainsection}

\subsection{Successive moves}

Use one map per shell and index, with
\[
 R_j(w)=w+\tau\Pi_j(w),\qquad
 \tau=e^{-(1+\rho)T},\quad N_j=\lceil\sqrt T\rceil,\quad
                   u=\tau L_j/10=e^{-2\rho T}/10.
\]
In addition to the tests for $\mathcal G_{b,j}$ require
\begin{equation}\label{tr:images}
 \begin{aligned}
     H_1(w\pm\lambda\Pi_j(w))&\le C_2(D+T),&
                      \lambda&=e^{-(1+\rho/2)T},\\
     M_*(w-e^{-.7T}D_j(w))&\le e^{C_2(D+T)}.
 \end{aligned}
\end{equation}
Indeed \eqref{tr:table} and \eqref{tr:taylor} give injectivity
on the good set for all three maps and $R_j$, with log
Gaussian Jacobians of absolute value $o(1)$ and in particular
$O(e^{-\rho T/2})$ for $R_j$. The weak bounds at their
images give an additional $O(e^{-10D-3T})$ probability in
\eqref{tr:exception} for sufficiently large $C_2$.
Keep the notation for the resulting good set.

At a good point, for any $J$ and $s\in I$, the positive part
of $\log B_s^J$ changes by at most $C(D+T)e^{-\rho T/2}$
in a step. Indeed on the line $w+\theta\Pi_j(w)$ this
positive part is a nonnegative convex function bounded by
$C_2(D+T)$ at $\theta=\pm\lambda$. Compare chords through
$0,\tau$ and those endpoints. Thus in $N_j$ steps the
accumulated change is $o(1)$. In particular the likelihood
at the original nomination from \eqref{tr:group} stays above
$.99\zeta b$ as long as preceding points are good.
Consequently $f\ge c_* b^\vartheta$ at a first failure.

Impose now that all points through step $N_j$, including the
starting point, are good. For a fixed shell and index the
union of first failures on paths from the selections assigned
to them has probability at most
\[
               C N_j\{(bT_j)^{-1}+e^{-10D-3T_j}\}.
\]
For each step use injectivity on surviving paths, the product
of the Jacobian bounds and \eqref{tr:exception}. There is
no factor for the number of groups. Since
$\sum_j N_j/T_j=O_{\varepsilon_0}(T_0^{-1/2})$,
the total cost is $o(D)$.

\subsection{Actual scores just below the cutoff}

Return to $y=\widehat x$ and the lower mesh point $z$,
$L=\log z$ from Section~\ref{tr:moderate}. Let $m^+$
be the part of $m'$ in \eqref{tr:responsive}, so that
$b/T^3\le|m^+|\le C b$ by \eqref{tr:nomination}.
Its second moment matrix $A'=\sum_U m^+(U)UU^\top$
satisfies
\[
 \|A'\|_{\HS}^2
 =\iint(U\cdot V)^2\dd m^+(U)\dd m^+(V)
 \le2\iint(U\cdot V)_+\dd m^+(U)\dd m^+(V)
 \le C b^2 y^{-\alpha}.
\]
Indeed the integral of the signed inner product is nonnegative.
Use $G_\alpha(y)$ for the last inequality. It follows from
\eqref{tr:responsive} and \eqref{tr:table} that
\[
 \frac{16b L_j^2}{T^3 y^2}
           \le\|A'\|_{\op}\|\Pi_j^0\|^2
           \le C b y^{-\alpha/2}e^{(1+2\nu_1)T}.
\]
This gives a ceiling
\begin{equation}\label{tr:ceiling}
            T\le (2-\alpha/3)\log z,\qquad u\ge z^{-5\rho}.
\end{equation}
In fact $(1-2\rho-2\nu_1)T-3\log T\le
(2-\alpha/2)\log y+O(1)$, with room for the rounding
by \eqref{tr:parameters} and $\rho<10^{-12}$.

Drop from $m^+$ labels with
$\mathcal D_U(w)>e^{(1+\nu_1)T}z^{-\alpha/10}$.
Their mass is $O(b z^{-3\alpha/10})=o(b/T^3)$
by Jensen and
\[
    \int\mathcal D_U(w)^2\dd m^+
       \le \|A'\|_{\op}\mathsf A_j[
                     \|D\mathcal B_s(X_s(w))\|_{\HS}^2].
\]
Write $r_z=z^{-1+\alpha/1000}$. For each remaining
label and any other good point $w'$ in this shell and index
with $\|w-w'\|\le 2r_z$ we have
\begin{equation}\label{tr:near}
             z|U\cdot(\Pi_j^0(w')-\Pi_j^0(w))|=o(L_j).
\end{equation}
Indeed $2r_z e^{\nu_1 T/100}\le\sqrt{s_{j+1}}$ by
\eqref{tr:ceiling}. In \eqref{tr:individual}, multiplying
by $z/L_j$ gives bounds
\[
 2 z^{\alpha/1000-\alpha/10}e^{(\rho+1.01\nu_1)T},
 \qquad
 4 z^{-1+2\alpha/1000} e^{(.5+\rho+2\nu_1)T}.
\]
Both tend to zero by \eqref{tr:ceiling}.

Except at $o(D)$ cost there is a fixed $c_1'>0$ such that
\begin{equation}\label{tr:strip}
          \sum_{\substack{U:\ y-u/y<Z_U<y\\
                         yU\cdot\Pi_j^0(w)\ge2L_j}}
                           w_U(y)\ge c_1' u b/T^3 .
\end{equation}
We prove this without conditioning on the direction
$\Pi_j^0(w)$. At a fixed $z,b,j$ satisfying the ceiling,
take ordered tuples of $k=\lceil L^2\rceil$ labels from
the remaining mass, with off-diagonal absolute inner
products at most $y^{-\alpha}$. Their product weight using
$w_U(z)$ at a failing point is at least $(b/(3T^3))^k$.
Indeed on independent sampling the probability of any
forbidden pair is at most
$C k^2 T^3(y^{-\alpha}+z^{-100})/b=o(1)$ by safety
and $G_\alpha(y)$, and $w_U(z)/w_U(y)=1+O(z^{-18})$.

As in \eqref{tr:move} move their actual margins $Z_U-z$
to the box $[-.7u/z,-.3u/z]^k$. The original margins are
in $[L^{-2}/z,L^2/z]$ by \eqref{tr:margins}, and
$d_U\le L^2/z$. All coefficients in the displacement
are negative of magnitude at most $3L^2/z$, by the row
sum estimate on the inverse Gram matrix. Its norm is
at most $r_z$. The Gaussian box ratio for the constant
product weights is at most $(C/u)^k$. Indeed in the
Gram notation of \eqref{tr:move} the entries of
$G^{-1}(z\mathbf1+\mathbf d)$ lie in $[z/2,2z]$.
As in the proof of \eqref{tr:arrivals}, integrate from
zero on the positive orthant for the upper bound and
use a density at least $e^{-C k}$ times that at zero
on the target.

At an image fix one generating observation $w$ and tuple
as reference. Every label of any generating tuple has
$y U\cdot\Pi_j^0(w)\ge2 L_j$ by \eqref{tr:near} applied
from its own generating observation, within $2r_z$ of $w$.
Here $y$ is the reference cutoff. Negative exceptions to
the reference tuple have constant image weight at most
$Ck z e^{-z^{.8}}$ by \eqref{tr:safe}.
Each remaining possible label increases its score by at
most $3k L^2 z^{-2-\nu}=o(u/z)$ in the reference move.
Thus old nonpassers belong to the open strip in
\eqref{tr:strip}, since $y-z=O(z^{-19})$. Old passers
must have positive correlation above $y^{-\alpha}$ with
some reference label, as otherwise their decrease also
would be $o(u/z)$. These cost at most
$(1+o(1))k y^{-\alpha}$ by $G_\alpha(y)$. Hence the sum
of weights $w_U(z)$ over possible generating labels is
at most $2c_1'u b/T^3$. The section comparison bounds
failure probability by $(6C c_1')^k$. Take $c_1'$ small
and sum over the mesh, $O(D)$ shells and indices with
$T_j\le 2\log z$, proving \eqref{tr:strip}.

Among these labels those with $yU\cdot D_j(w)<-L_j$
reach centered score $y+e^{-.7T}L_j/(2y)$ at the second
image in \eqref{tr:images}. Their weight is at most
$\exp(C_2(D+T)-e^{-.7T}L_j/2)=o(ub/T^3)$
by \eqref{tr:haz}. All others pass at $y$ at $R_j(w)$
because $\tau L_j=10u$. These are distinct new tests.
For two-sided testing the qualifying signed score at $w$
is positive and below $y$, so the opposite sign could
not have passed. In units of $K(y)$ the gain is at least
\begin{equation}\label{tr:gain}
                            c q\pi_0 u b/T^3 .
\end{equation}

\subsection{A second selection on the same orbit}

Write $B_J=\zeta b$. Require at the original selections
at most $N$ passages of $B_s^J$ on $I$ from below $.85B_J$
to above $.9B_J$. This costs arbitrarily little divided by
$D$ for $N$ sufficiently large by the passage estimate
of Section~\ref{tr:projection}, summing $p_J$ over groups
without any factor for indices.

Fix $b,J,j$ and the surviving selections so assigned.
Except at a further cost $o(D)$ after summation, each
has a predecessor $w^-$ among these same selections
before this last deletion satisfying
\begin{equation}\label{tr:return}
  w=R_j^n(w^-),\qquad 1\le n\le N_j,\qquad
  B_s^J(w)\ge .7 B_J
          \ \text{between }v_*(w^-)\text{ and }v_*(w).
\end{equation}
The superscript on $R_j$ denotes iteration. For
measurability one can first restrict each assigned set
to a compact subset at total cost $o(1)$, by inner
regularity and countability, partitioning also by the
finitely many possible values of $v_*$. All the maps
on good sets are continuous, so the image restrictions
and predecessor tests are Borel by compactness.

Let $E^-$ consist of points lacking such a predecessor.
Use the $N_j$ maps $R_j^n$ on $E^-$. All are injective
there with Gaussian Jacobian at least $1/2$, and their
images lie in $\{\sup_{s\in I} B_s^J\ge .99 B_J\}$ of
probability at most $C p_J/B_J$ by Lemma~\ref{bg:weak}.

At a common image the preimages are ordered along one
orbit by injectivity at all preceding good steps. Each
nominates a strength with likelihood at least $.99 B_J$
at the image. If two nominations lie in the same component
of $\{s\in I:B_s^J\ge .8 B_J\}$ there, the chord bounds
for successive moves transfer the intervening interval
to the later preimage with lower bound $.7B_J$. This gives
\eqref{tr:return}, including when nominations coincide.
Thus the nominations are separated by values below $.8B_J$.
At any one original preimage these still give highs above
$.9B_J$ separated by lows below $.85B_J$. The multiplicity
is therefore at most $N+1$. We obtain
\[
                  \gamma(E^-)\le C(N+1)p_J/(B_J N_j).
\]
This proves the assertion since
$\sum_j N_j^{-1}=O_{\varepsilon_0}(T_0^{-1/2})$.

\subsection{Comparing the ranks}

The surviving observations have total cost at least $cD$.
For each shell and group take its surviving set $E_{a,J}$,
with all indices combined. Apply Lemma~\ref{tr:project}
with level $B_J$, the nomination \eqref{tr:group} and
the deletion in \eqref{tr:continue}. Choose $\delta$
small enough that the sum of $\delta p_J$ over the
shells and groups is below half the retained mass in
$B_J$ units. Use $C_e\ge2C_\delta$ in that deletion,
which was valid for every fixed $C_e$ with the same
$c_*$. At the common right endpoint $r_0=1+8h$, disjointness gives
\[
   \sum_{a,J} B_J\gamma(E_{a,J}\cap\{B_{r_0}^J\ge .3B_J\})
                     \le 4\sum_J \E B_{r_0}^J=4 .
\]
Thus the sum of projected masses in \eqref{tr:projectineq}
is at least $c_\delta D$. The measure of all pairs
counting original labels is one. Some pair therefore
belongs to two projected sets with shell difference
larger than the fixed constant needed in
Lemma~\ref{tr:project}, since there is just one group
for its label.

Write $W=W_t$ for the lower witness and $W'=W_{t'}$
for the higher. Take a predecessor $W^-$ of $W$ from
\eqref{tr:return}. The interval assertion of
Lemma~\ref{tr:project}, \eqref{tr:order} and \eqref{tr:gap}
give, with $j$ the index at $W$ and $T=T_j$,
\[
 s(\widehat x(W^-))\le d_J t<s(\widehat x(W')),\qquad
       0<t'/t-1<D^2s_{i_*(W)-1}\le D^2e^{-T}.
\]
Thus $y=\widehat x(W^-)<\widehat x(W')$ by strict increase
of $s(y)=y-\log y$. Here $W^-$ and $W$ share the same
group and index by construction. The group at $W'$ is
the same, while its index may differ.

Each step from $W^-$ to $W$ extrapolates from $C$ by
\eqref{tr:fieldanchor}. The final step from $W$ to $W'$
extrapolates from $S(G)\in C$. Both the full displacement
and the remaining one from $R_j(W^-)$ to $W'$ therefore
have coefficients at most
\[
          (t'/t)(1+\tau)^{N_j}-1\le C' D^2e^{-T}=\theta_0,
\]
since $N_j e^{-\rho T}=o(1)$. Take $v=30(D+T)$.
By \eqref{tr:ceiling} at $W^-$, $v\le y/10$
and $v\theta_0=o(1)$. Use Lemma~\ref{tr:hull}
on the old rejections at $W^-$ and separately on
the new tests of \eqref{tr:gain} at $R_j(W^-)$.
They are disjoint. At $x'=y-2v\theta_0/y$ we get
\[
 \frac{N_{W'}(x')}{K(y)}
            \ge 1+c q\pi_0 u b/T^3-C'e^{-v/3}.
\]
But $0<x'<\widehat x(W')$, so \eqref{main:rank} and
\eqref{tr:haz} give a strict upper bound
$K(x')/K(y)\le1+C' v\theta_0$. The ratio of the
gain to $vD^2 e^{-T}$ is bounded below by a constant
times
\[
         \frac{\exp\{a-D+(1-2\rho)T\}}{T^3vD^2}.
\]
Since $a\ge\ell_0-1$, the exponent is at least
$(4\rho-12\rho^2)D+(1-2\rho)(T-T_0)-1$,
which grows faster than the logarithm of the denominator,
uniformly in $T\ge T_0$. Thus the gain dominates
both errors. This contradiction proves \eqref{eq:loss}
and completes Proposition~\ref{tr:goal}. \hfill$\square$

\appendix
\section{Integer witnesses}\label{app:data}
For independent reproduction, the tables below give all
test coefficients used in Sections~\ref{sc:sec}
and \ref{sec:certificate}. The column before the bar identifies
the array and the index of the first number on that line,
counting from one in row-major order. The index is for navigation
only. $N$ is \texttt{NUMERATORS} (557 entries, denominator $10^{10}$).
The remaining arrays form \texttt{POSTERIOR}, with denominator
$10^9$ except for the integer exponent pairs in \texttt{ij}.
Their shapes in order are $34$, $4$, $67\times6$, $99\times4$,
$12\times2$, $99\times12$ and $99$. These data and the tests
in the text suffice to reconstruct both finite calculations.
\par\medskip
\begingroup
\scriptsize\ttfamily
\setlength{\parindent}{0pt}\setlength{\parskip}{0pt}
\begin{verbatim}
N        1 | 10000000000 2947500000 1314013089 1261025328 3895845073 -2471246507 115996688 -1787642469 671113989
N       10 | -1015472766 -1922465778 -1346856639 -1211095991 -2654980963 -3064227605 -2572303754 -638033438 1588527622
N       19 | 3189149645 4738014573 10850702586 3780105823 1515792412 10657910690 1720939481 -5108910204 19120609405
N       28 | -5070877295 -7131648814 40901283131 267601119 7751652352 2282583245 -2285235948 1469059649 -14868905313
N       37 | 31184648428 -48983685537 18865533921 1458188616 -4270307300 13092858092 -1849344893 -2349045039 -881932703
N       46 | 17079963630 -3580883229 1885883142 8377167974 -10799521060 6786703256 6718998963 -5688066043 9592881798
N       55 | 542284229 2055942654 -1183385756 1855129820 569612118 3176838975 -3280787251 2959024096 -481954186 -938487276
N       65 | 11708161501 -14787524820 8700757826 -8917274606 14601774341 -1515361888 6986582547 -8634981072 17270479223
N       74 | -31620625441 26723721813 -13593088583 -4776255204 -6639446133 5400811455 -9233095314 32383118258 -50241326867
N       83 | 26475809639 2795574040 -5161029974 4528701260 5785000984 -21219707620 29804565546 -31616309816 13323368524
N       92 | -10545119781 2853367602 7955403906 -1601151410 5660303287 -6533694876 -6996547924 8424951622 5546388210
N      101 | 13825835335 -26523119945 55793071266 -45117275057 -42176447858 -9745162177 8258519227 -67165550120
N      109 | 78666219363 -102403361832 39291026212 10902696121 9390503553 -16549569459 29041884685 -32280590481
N      117 | 30434238331 -1301230442 -10669727659 -3632979058 6218821721 3460719218 -5126930381 3379668654 -1533276191
N      126 | -6506064939 13684837817 11300433900 -214482071 -23636298317 49692589569 -26983712279 -14560927740 28087880818
N      135 | 204441687 7271957850 -17865457092 59049159793 -77058276699 57260538349 26881316293 -56188990895 16442661164
N      144 | 1696160441 22925980445 -35797260290 42662071986 -33537500235 -14722483508 35626702973 -5452080856 2124758508
N      153 | -9166859880 16849149249 -10361771109 9035249238 6786950479 -13083303338 16222246858 1354221313 4318654132
N      162 | -6317234986 3896323504 4267871983 -1420553821 3648110133 -1841259638 862730142 8563590237 2504172097
N      171 | -19409642781 15202612939 9334630559 -8288557110 12893886563 -8319358770 7788081439 -18571748945 13612619439
N      180 | 2482352351 2239588443 -664092004 22117677425 -26932004862 4901080799 19873999552 -44638955859 46774384125
N      189 | 6156372131 -25892400007 28907838691 -18884834896 -8600557463 25473338389 -23817181699 -1960353582 16656281149
N      198 | -25946072778 21806362810 -3758725174 -1668249080 -8716908996 -6266242703 44218334265 -79612982689 60337461531
N      207 | 10437144264 -94379009960 49431871399 6981673552 -81318008229 126933502957 -147460028704 155907644254
N      215 | -87299667101 -20615777867 -7532249129 28179535855 -38885626505 9178858124 -40606255654 36713522900 1093912133
N      224 | 3331248936 -4489325940 -6685367632 32067625981 -32170765613 28601376616 -23365386458 -961366467 -1670390777
N      233 | -3511995816 42394192 3730869201 10021688478 -1022397581 -10954015097 -48469445077 104343984976 -90841919817
N      242 | 3513710985 -13289677128 26404426465 -51432774524 104673076686 -131356682455 67148455354 7457066435
N      250 | 23267342366 -42801767687 54803882024 -61293521545 32529559383 20826873675 5081244425 -14424849611 32351179159
N      259 | -33743820461 14053211741 527734988 -18627736580 -3325756243 10821385670 -61417684212 75620874688 2922730667
N      268 | -137642819468 126026624108 -5543904933 -53354957275 129369412958 -149951477674 83191407258 55740319506
N      276 | -89286467648 -4638732837 43428238999 -56556089853 53550204286 -43771610903 -25659973788 76529620634
N      284 | -7039001617 -7310869436 10477938824 2743821154 -5143654035 7480427370 -40486224650 1874288848 1465648829
N      293 | -1578803544 1321880930 1767750721 2913247715 533496141 2677983485 1611469001 1357129832 -1966897044
N      302 | 4148883685 -1637899830 -2126325268 -301264951 -436325552 -2118485335 950086155 2479690209 3885394635
N      311 | 685413983 8591869752 1829921652 1320761536 487617944 -729397996 2163795050 -885782257 -1157594005 -4148377843
N      321 | -611643696 -4045868504 326085327 14118728 -3683060068 1935255501 -2825784505 452537826 1226769159 184904938
N      331 | -2890164676 -3271461557 1355275138 2009869725 -1478794927 -2049148860 16431420439 -12013556318 -10379031074
N      340 | -1052708116 41268855381 1260274341 580377660 -2206784450 187143747 5256897249 -92546071 -1034878328 439427324
N      350 | 35945108 -153421081 -4454916830 18417774160 -21961462194 23308766447 12228631969 257408583 1403169672
N      359 | -7275844509 -1741128331 -3667003287 -4767536747 10602211644 12762453437 -1608991742 -4743905408 2518641245
N      368 | -8760974689 -8574101082 5090188360 -4905560117 -30897836658 -25680721188 -13207162697 33028530151
N      376 | -12791634580 6883232871 -50515470966 -164957066160 -24841154377 41586090469 -82115618644 -161920816206
N      384 | -54901004724 -3210712238 -49081255814 70391112387 64865490603 -160302011481 322013619 2159109057 -8978584695
N      393 | -940984121 -3328962745 11430554 10032112995 12700207490 -1089628643 -5075690722 -2202117501 -66749421
N      402 | -7464818948 8800796446 -4991086462 -29088655526 -29798080862 -8644281742 33135226057 -5375760425 -720082856
N      411 | -44081048700 -164069302729 -20233704513 40863148969 -81202750444 -167323665536 -49230321185 -5901992254
N      419 | -51718958063 70249997725 64435026732 -166604970442 16360690314 9306173965 7541413740 -2909717965 -69371400
N      428 | 8757489884 -7869823030 33823391605 2371997600 -8645837996 8601346973 -13878034776 -5901697000 10878264198
N      437 | 5055503330 -8032148048 8751879180 2343845216 -15922049118 24629100676 -41495714135 43932928612 -12645197890
N      446 | -21915396290 19457644908 2111875029 -17099381010 2367011800 15598395318 -24951492709 10523108456 4916288107
N      455 | 2817897557 -6282242371 3518142591 -7590535426 -9028785334 -1850156417 -2685108213 -4218433626 202 -5078296381
N      465 | -2013539260 -1925315816 -1648090521 -36 -8221357646 -17011877544 -10689191873 -9114361921 72 -3533209216
N      475 | -2434531569 245412952 -14534487710 -87721953 11803149083 -4412126120 7947907726 10865219223 -15454315
N      484 | -5888180965 3926989246 -4843686231 -5507482256 -48 23692569 56024749 200047433 -398281260 806586833
N      494 | -291135038 304799678 -655619018 541361749 -1511111169 1594185706 -1547422645 1527670564 -591399606 1637269092
N      504 | -1700191201 1433227402 -1359462060 -178662011 436765680 127799884 -525114981 88624656 342452681 -1161227114
N      514 | 1807447457 -1789582620 1174333127 -567284376 715026987 -955687661 999515974 -777008841 65670650 116661897
N      524 | -396886861 1903574662 679570522 2808003180 -6682760605 -2659802547 6084794559 1575706677 1899375766
N      533 | -3873419313 5324612514 -3978079305 -9267987200 12858158674 11128581817 -13546220833 -4859686356 -17269834649
N      542 | 29447426327 -25292300891 100522311126 -87660870672 11830066963 -43089579734 133441158455 -75037211504
N      550 | -26245754581 -1677300356 29785451104 -122393972040 179076425926 -88476710450 132661867 496286966
mesh     1 | 0 38844891 77689782 116534674 154229917 191925161 229620404 266077716 302535028 338992340 374104889 409217437
mesh    13 | 444329986 477965304 511600622 545235940 577224489 609213037 641201586 671316881 701432177 731547472 759467782
mesh    24 | 787388092 815308401 840530399 865752397 890974395 912556879 934139362 955721846 970481230 985240615
mesh    34 | 1000000000
c        1 | 0 2608165728 -4533318115 2871540659
f        1 | -3770674061 4513253662 -24870444461 58410424824 -58953005600 19492138113 -3800205492 4906223436 -27846990073
f       10 | 66057651644 -62208111132 17191887901 -3814003013 5033960598 -29769461564 74520387152 -72326590755 20601729930
f       19 | -3827800533 5161697760 -31691933055 82983122661 -82445070378 24011571959 -3825864143 5024202310 -32560330425
f       28 | 92261366859 -99426924091 33131506230 -3823927754 4886706861 -33428727795 101539611057 -116408777804
f       36 | 42251440501 -3806257453 4483978799 -33243051045 111633363943 -140254005608 57081467013 -3802096493 4411139167
f       45 | -33864726995 120160960691 -157384208443 66681095125 -3792044440 4156034553 -33019998927 123924542881
f       53 | -168092306122 73266537922 -3781992388 3900929940 -32175270860 127688125071 -178800403802 79851980718
f       61 | -3766049243 3463560344 -29864138773 126687692704 -183086396326 83423238198 -3750106099 3026190748
f       69 | -27553006686 125687260337 -187372388851 86994495679 -3728271862 2406556169 -23775470580 119922813413
f       77 | -185236276220 87551567843 -3741039686 2407644734 -22026667374 116054144418 -182934092957 87493620649
f       85 | -3749519264 2330298783 -19593024280 109733113488 -177040829665 85627399117 -3757998841 2252952833
f       93 | -17159381187 103412082557 -171147566374 83761177585 -3762190171 2097172368 -14040898207 94638689690
f      101 | -161663223055 80086681714 -3766381502 1941391903 -10922415228 85865296823 -152178879735 76412185843
f      109 | -3766284585 1707176923 -7119092361 74639542020 -139103456388 70929415634 -3799015317 1693271682 -3236550800
f      118 | 61068461872 -121916075613 63379031924 -3821070612 1600939438 963514580 46795341974 -103931730817 55459271389
f      127 | -3843125907 1508607193 5163579959 32522222077 -85947386020 47539510855 -3854505765 1337847945 9681169157
f      136 | 17547062429 -67166077204 39250373496 -3865885623 1167088697 14198758354 2571902781 -48384768387 30961236138
f      145 | -3866590045 917902444 19033871370 -13105296616 -28806495549 22302721955 -3903090508 1521466411 19637324247
f      154 | -20786988659 -15585994529 15389497704 -3933508562 2131582660 19911949974 -27249755333 -3964518757 9178580858
f      163 | -3963926615 2741698910 20186575701 -33712522008 7656957016 2967664012 -3988262258 3358367443 20132374278
f      172 | -38956363314 17679407542 -2540945429 -4012597902 3975035975 20078172855 -44200204620 27701858068 -8049554870
f      181 | -4030851134 4598256791 19695144282 -48225120558 36125283347 -12855856906 -4071890582 5721866832 16730068409
f      190 | -47143014828 40220821143 -16341819976 -4101490193 6904361814 12949867857 -43528412160 41214204969
f      198 | -18499498975 -4131089804 8086856795 9169667306 -39913809492 42207588794 -20657177975 -4149249577 9328236716
f      207 | 4574342077 -33766709886 40098818648 -21486572904 -4167409351 10569616638 -20983153 -27619610279 37990048502
f      216 | -22315967833 -4174129288 11869881499 -5431433060 -18940013734 32779124385 -21817078693 -4081033119
f      224 | 12153192939 -7477046352 -15094071979 30516285582 -21853205902 -3963359279 12251873570 -8981147530
f      232 | -11858241836 28302582098 -21677895651 -3845685439 12350554200 -10485248709 -8622411694 26088878615
f      240 | -21502585399 -3703433927 12264604021 -11447837772 -5996693165 23924310450 -21115837687 -3561182416
f      248 | 12178653841 -12410426836 -3370974635 21759742286 -20729089974 -3394353233 11908072852 -12831503786
f      256 | -1355367720 19644309440 -20130904800 -3223499663 11357273204 -11522959586 -3652752369 22319530367
f      264 | -21496434793 -3044130780 10916740023 -11156904727 -3401546521 22021896525 -21591818694 -2864761897
f      272 | 10476206843 -10790849868 -3150340672 21724262682 -21687202594 -2676877701 10145940130 -11367284350 -350544326
f      281 | 18453774072 -20512440402 -2488993505 9815673417 -11943718832 2449252020 15183285461 -19337678211 -2292593996
f      290 | 9595673172 -13462642656 7797638865 8939942081 -16892769927 -2096338394 9073234953 -13115167849 8706383751
f      299 | 7354688037 -16254032127 -1888743465 8692383809 -14013130481 12925246272 2030044509 -14063236402 -1681148537
f      308 | 8311532666 -14911093114 17144108792 -3294599019 -11872440677 -1462214282 8072268597 -17054493185 24673088946
f      317 | -12358632031 -8129587027 -1243280027 7833004529 -19197893257 32202069101 -21422665042 -4386733376 -1013006445
f      326 | 7735327536 -22586730767 43041166889 -34226087538 908178199 -806235352 7832039557 -27911715573 60609659879
f      335 | -56045221678 10300318132 -574596204 7753479991 -31909746563 73586134307 -71672009382 16875562589 -342957056
f      344 | 7674920424 -35907777554 86562608734 -87298797087 23450807046 -86449853 7421089270 -38578854729 94947064600
f      353 | -96733238354 27209156028 170057349 7167258115 -41249931904 103331520465 -106167679622 30967505009 451432606
f      362 | 6738155373 -42594055265 107123957768 -109409774454 31908958516 670963042 6060385011 -41646390366 105689180527
f      371 | -107664913269 31102583641 990046690 3944113635 -34840446661 93701153602 -96982318786 27379954801 1309130338
f      380 | 1827842259 -28034502956 81713126676 -86299724303 23657325962 1727767198 -1726930132 -15370280445 59171850067
f      389 | -66679396520 17018443157 2146404058 -5281702522 -2706057934 36630573458 -47059068738 10379560353 2664594130
f      398 | -10274975927 15816443384 3536047164 -18501007656 824423583
E        1 | -2145839424 14325798487 -23565746618 9695358428 -2119138541 14944246599 -26015407822 11625255849 -2100037220
E       10 | 15316937836 -27603460836 13008659958 -2100037220 15316937836 -27603460836 13008659958 -2080935899 15689629073
E       19 | -29191513849 14392064067 -2069434139 15816563435 -29917958671 15228974864 -2069434139 15816563435
E       27 | -29917958671 15228974864 -2057932380 15943497797 -30644403493 16065885662 -2054030183 15824675284
E       35 | -30509240123 16356303147 -2030470675 16233673529 -30667201171 14720719887 -2010455531 15942264373
E       43 | -29931812516 14325254333 -1998646629 15830515389 -29763619858 14373777846 -1998646629 15830515389
E       51 | -29763619858 14373777846 -1986837726 15718766405 -29595427200 14422301359 -1983235064 15786677593
E       59 | -29994430539 14914813941 -1983235064 15786677593 -29994430539 14914813941 -1979632402 15854588780
E       67 | -30393433878 15407326522 -1984235980 16102160139 -31359633215 16343828171 -1946761758 16771178564
E       75 | -34790607137 19771761032 -1907081941 16700977283 -35037390172 20221795826 -1871239629 16624483794
E       83 | -35252207485 20657864472 -1871239629 16624483794 -35252207485 20657864472 -1835397317 16547990306
E       91 | -35467024797 21093933117 -1803392510 16465204609 -35649876386 21516035615 -1803392510 16465204609
E       99 | -35649876386 21516035615 -1771387704 16382418912 -35832727976 21938138112 -1743220402 16293341008
E      107 | -35983613843 22346274460 -1776027618 17054336224 -39001553396 25224743015 -1710274353 16407602788
E      115 | -37375272979 24039523145 -1637690876 15697464672 -35538751540 22667949969 -1637690876 15697464672
E      123 | -35538751540 22667949969 -1565107399 14987326557 -33702230102 21296376792 -1485693709 14213783762
E      131 | -31655467642 19738450307 -1485693709 14213783762 -31655467642 19738450307 -1406280019 13440240968
E      139 | -29608705183 18180523823 -1320036117 12603293495 -27351701702 16436244031 -1263849023 12445616776
E      147 | -27395289158 16503284684 -1172822933 11481273922 -25360972979 15435663504 -1086658804 10606209119
E      155 | -23646355173 14633977896 -1086658804 10606209119 -23646355173 14633977896 -1000494676 9731144317 -21931737367
E      164 | 13832292289 -919192508 8945357567 -20536817934 13296542252 -919192508 8945357567 -20536817934 13296542252
E      173 | -837890340 8159570817 -19141898502 12760792216 -761450134 7463062118 -18066677442 12490977752 -738827526
E      182 | 7313213933 -17480652047 11887524629 -624454656 6097315379 -14458381457 9781070718 -539822023 5084149768
E      191 | -11954290780 8105097776 -539822023 5084149768 -11954290780 8105097776 -455189389 4070984156 -9450200103
E      200 | 6429124835 -400296991 3260551487 -7464289339 5183632863 -400296991 3260551487 -7464289339 5183632863
E      209 | -345404594 2450118817 -5478378575 3938140892 -320252432 1842419090 -4010647723 3123129890 -62699347 -6558294
E      219 | -105796939 577964681 -65182348 -497157421 1536309411 -945480399 -90120818 -838417275 2671280590 -1972094538
E      229 | -90120818 -838417275 2671280590 -1972094538 -115059288 -1179677129 3806251770 -2998708676 -162453226
E      238 | -1371597709 4434087779 -3528491874 -162453226 -1371597709 4434087779 -3528491874 -209847164 -1563518290
E      247 | 5061923788 -4058275072 -279696570 -1606099598 5182624626 -4091227328 -269002823 -1653942510 4869826845
E      256 | -3429517628 -353492781 -1439407822 4877374427 -3739470520 -445562924 -1266264828 4840689567 -3791392795
E      265 | -445562924 -1266264828 4840689567 -3791392795 -537633068 -1093121834 4804004707 -3843315070 -637283396
E      274 | -961370534 4723087405 -3637206727 -637283396 -961370534 4723087405 -3637206727 -736933725 -829619235
E      283 | 4642170103 -3431098384 -844164240 -739259631 4517020359 -2966959424 -809827311 -1234233651 5747265119
E      292 | -3736520447 -910159984 -902751695 5912004272 -4406327429 -1025066122 -399417292 5599976510 -4670051014
E      301 | -1025066122 -399417292 5599976510 -4670051014 -1139972260 103917111 5287948748 -4933774598 -1269451863
E      310 | 779103960 4499154072 -4791414785 -1269451863 779103960 4499154072 -4791414785 -1398931467 1454290809
E      319 | 3710359396 -4649054972 -1542984536 2301330105 2444797805 -4100611761 -1449594771 763525030 5929223378
E      328 | -5628902423 -1552989476 1656212854 5902514155 -7492979405 -1685155287 3275831405 3116686500 -6682224882
E      337 | -1685155287 3275831405 3116686500 -6682224882 -1817321098 4895449957 330858844 -5871470359 -1978258015
E      346 | 7241999235 -5214087243 -2385884331 -1978258015 7241999235 -5214087243 -2385884331 -2139194933 9588548513
E      355 | -10759033331 1099701696 -2328902958 12662028518 -19063097851 7260119228 -2181999078 10909659800 -11744648826
E      364 | 1145469102 -2534380774 13405132293 -18430574179 6172984942 -2793275760 12453335831 -15330738959 4279963253
E      373 | -2793275760 12453335831 -15330738959 4279963253 -3052170747 11501539369 -12230903739 2386941564 -3217579024
E      382 | 7102473952 654692054 -6426617655 -3217579024 7102473952 654692054 -6426617655 -3382987302 2703408534
E      391 | 13540287846 -15240176874 -3454908870 -5142925838 36211644211 -30974273622
ij       1 | 2 0 3 0 4 0 5 0 6 0 7 0 8 0 1 1 0 2 2 1 1 2 0 3
p        1 | 9211532965 -53391846390 99499397763 -55645633843 -32811375618 44072378023 -10084012817 -11328017823
p        9 | -8500742140 9835260707 12006767697 6352599350 10158930073 -58469146085 107533653829 -51701301462 -44720529883
p       18 | 43914326255 -5826387345 -12448428616 -8726687787 11962045183 11921097185 8236807555 10188268669 -60421797190
p       27 | 113754098790 -48089093466 -67473165637 63172767848 -10135961303 -12605481621 -8916267503 12467441261
p       35 | 12105416585 8716451814 10188268669 -60421797190 113754098790 -48089093466 -67473165637 63172767848
p       43 | -10135961303 -12605481621 -8916267503 12467441261 12105416585 8716451814 10217607265 -62374448296
p       51 | 119974543751 -44476885470 -90225801392 82431209441 -14445535260 -12762534626 -9105847219 12972837340
p       59 | 12289735984 9196096072 9328887348 -61202450812 124381177607 -41196801858 -123821918636 121106144395
p       67 | -27322308648 -11956229845 -9259061004 11856845020 12744045295 8271176385 9328887348 -61202450812 124381177607
p       76 | -41196801858 -123821918636 121106144395 -27322308648 -11956229845 -9259061004 11856845020 12744045295
p       84 | 8271176385 8440167432 -60030453328 128787811463 -37916718246 -157418035880 159781079349 -40199082036
p       92 | -11149925063 -9412274790 10740852700 13198354606 7346256697 6633389004 -55733807255 131380634213 -34968759018
p      101 | -201857634614 217872507663 -61643054854 -9380262495 -9529122644 8003471982 13922653828 5016773063 8432753552
p      110 | -61717692001 139881385748 -49634469271 -177320288072 202138988124 -59782424661 -12823654372 -8502053016
p      118 | 14363320188 11752049314 7375709730 7838111734 -59969807428 141757685963 -46391069804 -211301801770
p      126 | 248651585248 -78521525839 -12478574023 -8027567338 13801720584 11596706783 5634319279 7058708106 -57496839623
p      135 | 143944611410 -51269779278 -226491228823 278021196886 -91682328648 -12157247204 -7664874081 13281912907
p      143 | 11580038123 4164335676 7058708106 -57496839623 143944611410 -51269779278 -226491228823 278021196886
p      151 | -91682328648 -12157247204 -7664874081 13281912907 11580038123 4164335676 6279304477 -55023871817 146131536857
p      160 | -56148488752 -241680655877 307390808524 -104843131458 -11835920384 -7302180823 12762105229 11563369464
p      168 | 2694352073 5315139038 -51825820780 148629087536 -69149307168 -238077996287 319617434676 -112425635899
p      176 | -11538347093 -7051279986 12284089478 11685374678 1495775317 5315139038 -51825820780 148629087536 -69149307168
p      185 | -238077996287 319617434676 -112425635899 -11538347093 -7051279986 12284089478 11685374678 1495775317
p      193 | 4350973599 -48627769742 151126638216 -82150125583 -234475336696 331844060829 -120008140340 -11240773802
p      201 | -6800379150 11806073727 11807379892 297198561 3202046350 -44704635471 153934814129 -103273052940
p      209 | -212080590462 326927701496 -122012346414 -10966954040 -6661270733 11369849902 12068058978 -629971348
p      217 | 2007163072 -37656647351 141822160973 -87401231299 -239255645091 354827860770 -132471710082 -10122672940
p      225 | -7908451801 9964758529 13811643091 991035445 1915032586 -35663689271 142386885987 -101986542332 -216540852539
p      234 | 342360977797 -130513772259 -10057854374 -7864093829 9858217041 14107322191 417448986 1775203930 -33417640914
p      243 | 142939476740 -120089920031 -184630959755 321116853257 -125678365392 -9977544738 -7833719646 9747465525
p      251 | 14340784792 -11523931 1775203930 -33417640914 142939476740 -120089920031 -184630959755 321116853257
p      259 | -125678365392 -9977544738 -7833719646 9747465525 14340784792 -11523931 1635375273 -31171592556 143492067492
p      268 | -138193297729 -152721066972 299872728717 -120842958525 -9897235102 -7803345463 9636714009 14574247392
p      276 | -440496848 1447848446 -28672453921 144032523982 -159814742093 -111616073957 269851362610 -113130082614
p      284 | -9801434394 -7786955069 9521752464 14745493494 -724856223 1447848446 -28672453921 144032523982 -159814742093
p      293 | -111616073957 269851362610 -113130082614 -9801434394 -7786955069 9521752464 14745493494 -724856223 1260321618
p      302 | -26173315285 144572980472 -181436186457 -70511080943 239829996503 -105417206703 -9705633687 -7770564675
p      310 | 9406790919 14916739595 -1009215598 1025096621 -23421086372 145101302701 -206575697486 -20210987697
p      318 | 201031388830 -94826861747 -9594341908 -7768158070 9287619345 15025769197 -1148961431 -522959073 -19796027115
p      327 | 152181762392 -237001141611 11114644008 191939381826 -96086514351 -9291743985 -8485765684 8653032082
p      335 | 16200286098 131597910 -133192505 -17477527801 148953534918 -257692480393 69629537151 137278483359
p      343 | -78550881954 -9403373831 -8135258903 8940565991 15817809832 -355937659 349165704 -15621692611 146807854138
p      352 | -280296825969 130683283046 80759697241 -60489672932 -9527920241 -7818240518 9289293659 15331930588 -588869523
p      361 | 349165704 -15621692611 146807854138 -280296825969 130683283046 80759697241 -60489672932 -9527920241
p      369 | -7818240518 9289293659 15331930588 -588869523 831523913 -13765857421 144662173358 -302901171546 191737028941
p      378 | 24240911123 -42428463909 -9652466652 -7501222134 9638021327 14846051344 -821801387 1406473765 -12372686356
p      387 | 143599039272 -327418523917 255329627587 -34135762647 -23841678261 -9789929626 -7217692145 10047942755
p      395 | 14256769122 -800129546 1406473765 -12372686356 143599039272 -327418523917 255329627587 -34135762647
p      403 | -23841678261 -9789929626 -7217692145 10047942755 14256769122 -800129546 1981423616 -10979515290 142535905186
p      412 | -351935876289 318922226234 -92512436417 -5254892613 -9927392600 -6934162156 10457864183 13667486900
p      420 | -778457706 2648965110 -10049008349 142555317794 -378366235456 385053677633 -152746997838 13857469661
p      428 | -10077772138 -6684120563 10928979370 12974801699 -502182161 157257297 13576290596 74170008865 -289094963658
p      437 | 330265080140 -138572292818 12641832031 -10341392465 -5771961866 11649309762 11484430048 -364949288 1337025131
p      446 | 14418197469 63396941711 -278025781811 343084406726 -164401822636 23449151154 -10014486633 -5796693939
p      454 | 11216358695 11283856681 -59687626 2518102308 15071350326 52544012356 -263647581926 348055150707 -183251915800
p      463 | 32066288536 -9674087808 -5883265040 10760496981 11198303412 315438777 2518102308 15071350326 52544012356
p      472 | -263647581926 348055150707 -183251915800 32066288536 -9674087808 -5883265040 10760496981 11198303412
p      480 | 315438777 3699179486 15724503182 41691083002 -249269382040 353025894689 -202102008964 40683425918 -9333688982
p      489 | -5969836141 10304635266 11112750142 690565180 4881566008 16188902022 30758291448 -231582164116 350148056065
p      498 | -213972665473 47110381559 -8979797163 -6118246270 9825862904 11142216970 1135556325 4881566008 16188902022
p      507 | 30758291448 -231582164116 350148056065 -213972665473 47110381559 -8979797163 -6118246270 9825862904
p      515 | 11142216970 1135556325 6063952529 16653300861 19825499895 -213894946192 347270217441 -225843321983
p      523 | 53537337201 -8625905343 -6266656400 9347090542 11171683798 1580547470 7247648395 16928945684 8812846141
p      532 | -192898710229 336543796212 -230734541837 57774111101 -8258520530 -6476905557 8845407533 11316170724
p      540 | 2095403356 5041118160 37029690130 -51125559370 -111439725226 284346783045 -217254540584 57205520457
p      548 | -8561053028 -5485458636 9406208665 9584339067 1852941962 7147798601 36243474485 -72187315790 -54554350409
p      557 | 223806823131 -189054515846 52670716126 -8415914764 -5340263724 9408195249 8839430721 2444492363 9186732399
p      566 | 34922611238 -91463835012 2035603874 159246095533 -156390405900 46757289036 -8213144317 -5259106144 9323027563
p      575 | 8119287912 3263959754 9186732399 34922611238 -91463835012 2035603874 159246095533 -156390405900 46757289036
p      584 | -8213144317 -5259106144 9323027563 8119287912 3263959754 11225666196 33601747990 -110740354233 58625558157
p      593 | 94685367936 -123726295954 40843861946 -8010373870 -5177948563 9237859876 7399145102 4083427146 13196853350
p      602 | 31746237140 -128231636255 114920091905 26103872655 -86598100800 33551812096 -7749971240 -5160828315
p      610 | 9065537919 6703767829 5130811529 13196853350 31746237140 -128231636255 114920091905 26103872655 -86598100800
p      619 | 33551812096 -7749971240 -5160828315 9065537919 6703767829 5130811529 15168040504 29890726290 -145722918277
p      628 | 171214625654 -42477622626 -49469905646 26259762247 -7489568610 -5143708066 8893215962 6008390556 6178195912
p      637 | 17071481014 27500567838 -161428963100 227213738867 -115079885591 -7877625284 17589089638 -7171533797
p      645 | -5190625149 8633739735 5337778819 7453497285 26056359860 -9275912200 -87647880505 148163708136 -68925651273
p      654 | -22771381350 20303273882 -6952551661 -4643659411 8151481573 5340398649 5476907681 27793655445 -16022705780
p      663 | -80838221609 159859074322 -101011857902 3577149344 12714670049 -6868209738 -4377854799 8319157289 4676476170
p      672 | 5927221287 29188807833 -22093916560 -72875413381 166216076943 -126452543418 26314451176 5874292602
p      680 | -6607047484 -4161523438 8163383342 4304232161 5984702287 29188807833 -22093916560 -72875413381 166216076943
p      689 | -126452543418 26314451176 5874292602 -6607047484 -4161523438 8163383342 4304232161 5984702287 30583960221
p      698 | -28165127340 -64912605152 172573079564 -151893228935 49051753008 -966084845 -6345885231 -3945192078
p      706 | 8007609395 3931988151 6042183287 31636969411 -33560755319 -55796647591 173591718620 -170688393340 68177825978
p      715 | -7058235905 -5907902646 -3778333969 7528385785 3851422612 5706831680 31636969411 -33560755319 -55796647591
p      724 | 173591718620 -170688393340 68177825978 -7058235905 -5907902646 -3778333969 7528385785 3851422612 5706831680
p      733 | 32689978602 -38956383298 -46680690030 174610357677 -189483557744 87303898947 -13150386966 -5469920062
p      741 | -3611475860 7049162176 3770857072 5371480073 33400844595 -43676428477 -36411583136 170290633170 -201633201037
p      750 | 102818743054 -18494311639 -4855117147 -3494091003 6246488903 3981970002 4643295859 35139805295 -58925142016
p      759 | 20942668335 63330016381 -101063385091 59324304658 -12520559308 -4466277032 -3912084184 5670490188 4088153979
p      768 | 5280495423 34741769802 -55942861624 10263279761 78201532564 -102632747302 47380163747 -5807472367 -4657441955
p      777 | -3297657553 6146103252 3604262975 5037204916 34276275920 -52936507227 -1622867721 101567273732 -123468421545
p      786 | 53362049984 -5063247955 -4432140354 -2909603648 5909212562 3435232605 4648519089 34276275920 -52936507227
p      795 | -1622867721 101567273732 -123468421545 53362049984 -5063247955 -4432140354 -2909603648 5909212562 3435232605
p      804 | 4648519089 33810782038 -49930152830 -13509015203 124933014901 -144304095787 59343936221 -4319023544
p      812 | -4206838753 -2521549743 5672321872 3266202234 4259833262 33277829767 -46899724429 -26601921593 156792981056
p      821 | -184406082061 83251849607 -9543661661 -3565070628 -2359868564 4722927428 3412032497 3725752114 33277829767
p      830 | -46899724429 -26601921593 156792981056 -184406082061 83251849607 -9543661661 -3565070628 -2359868564
p      838 | 4722927428 3412032497 3725752114 32744877496 -43869296027 -39694827984 188652947211 -224508068335
p      846 | 107159762992 -14768299778 -2923302502 -2198187386 3773532985 3557862759 3191670967 32144466835 -40814793620
p      855 | -53994493282 229007138352 -283876366640 148993703525 -25961800425 -1865067853 -2262878934 2111634788
p      863 | 4018553654 2512194498 35079940478 -62226404833 17591832232 101881768767 -160234091904 86989465430
p      871 | -13496336868 -1942937580 -2258264785 2197978327 4187666627 2511014019 34370672731 -58030781105 2739782625
p      880 | 127090504390 -177408351387 87314065616 -10479111230 -1636344943 -2015183355 2171076939 2599568140 3622401231
p      889 | 33515654994 -53724767602 -13067068705 158946589477 -209218795494 100905338649 -11806469275 -1260281186
p      897 | -1786319229 1960850224 1222931775 4396450551 33515654994 -53724767602 -13067068705 158946589477 -209218795494
p      906 | 100905338649 -11806469275 -1260281186 -1786319229 1960850224 1222931775 4396450551 32660637257 -49418754100
p      915 | -28873920035 190802674565 -241029239601 114496611681 -13133827320 -884217428 -1557455103 1750623508
p      923 | -153704590 5170499872 31659869528 -45002350823 -45635573088 229306109117 -287475868331 141354557558
p      931 | -18805769048 -438682548 -1342808281 1357071465 -1318878832 5607211301 31659869528 -45002350823 -45635573088
p      940 | 229306109117 -287475868331 141354557558 -18805769048 -438682548 -1342808281 1357071465 -1318878832 5607211301
p      949 | 30659101800 -40585947546 -62397226141 267809543669 -333922497060 168212503436 -24477710775 6852331
p      957 | -1128161459 963519423 -2484053075 6043922729 29512584081 -36059154495 -80113680917 312960327686 -395005310413
p      966 | 208337122159 -34494236186 521858332 -927731942 386642052 -3437765195 6143296266 32124674261 -20078274092
p      975 | -220119429688 652053092049 -741213262352 344713927123 -42050534383 -195716842 134746919 221823785 259515589
p      984 | -433796702 32788510528 -37161136509 -127658273179 433666500142 -477928613571 185435735799 -3455987739
p      992 | -12318308 -36366734 245829021 -1698383800 2137583791 32370022728 -48050465294 -55566695882 261741235096
p     1001 | -282336117910 78717438732 18783738775 397131919 -378255854 -153506167 -2766916361 4024791508 32370022728
p     1010 | -48050465294 -55566695882 261741235096 -282336117910 78717438732 18783738775 397131919 -378255854 -153506167
p     1019 | -2766916361 4024791508 31951534928 -58939794079 16524881416 89815970050 -86743622249 -28000858335 41023465289
p     1028 | 806582145 -720144973 -552841354 -3835448922 5911999226 30450723061 -63635589232 68246879503 -35647968133
p     1037 | 41156720292 -82159261145 46908371672 1442084062 -1232809558 -1375516965 -4014614655 7115034167 30450723061
p     1046 | -63635589232 68246879503 -35647968133 41156720292 -82159261145 46908371672 1442084062 -1232809558 -1375516965
p     1055 | -4014614655 7115034167 28949911194 -68331384386 119968877590 -161111906316 169057062833 -136317663955
p     1063 | 52793278055 2077585979 -1745474142 -2198192576 -4193780389 8318069109 26366775260 -66833645907 151321296467
p     1072 | -240114517638 229265252253 -137916172508 42323364307 2939139588 -2428914192 -3444208610 -3483579294
p     1080 | 8836931276 35125768934 -117052616488 294574196532 -469766726100 424354033495 -209475504377 47171383297
p     1088 | 323928093 -225109442 -1252773098 -1817107037 2748730672 41142840403 -193257111044 530372001483 -789083397507
p     1097 | 632295232010 -265126553817 47585957714 16901689029 -13838327012 -23762274916 8005566982 3529955054
p     1105 | 53134556566 -276789822209 743444847360 -1056406937236 792813580664 -294671799516 41522545148 17843219576
p     1113 | -16422290925 -26055314830 9265874976 7453702208 53134556566 -276789822209 743444847360 -1056406937236
p     1121 | 792813580664 -294671799516 41522545148 17843219576 -16422290925 -26055314830 9265874976 7453702208
p     1129 | 65126272729 -360322533374 956517693237 -1323730476966 953331929317 -324217045214 35459132583 18784750123
p     1137 | -19006254838 -28348354743 10526182969 11377449361 83092633588 -451183461148 1146865580040 -1539060885018
p     1145 | 1066427428110 -327656487171 22917733035 4090050280 -10560965094 -10424932754 3224124937 18443719287
p     1153 | 83092633588 -451183461148 1146865580040 -1539060885018 1066427428110 -327656487171 22917733035 4090050280
p     1161 | -10560965094 -10424932754 3224124937 18443719287 101058994446 -542044388921 1337213466843 -1754391293071
p     1169 | 1179522926903 -331095929128 10376333487 -10604649563 -2115675350 7498489236 -4077933094 25509989214
p     1177 | 125000000000 -640233533304 1504836394573 -1917728569446 1245195575835 -308429567342 -8643053043 -40935579795
p     1185 | 17358868051 45638373129 -19942357152 35718781912
alpha    1 | -578195023 -534596498 -490679957 -490679957 -447867279 -403809650 -403809649 -359846238 -313952871 -270714122
alpha   11 | -218302831 -172269764 -172269764 -126242351 -86591349 -86591348 -47073422 -13868808 53633164 110606463
alpha   21 | 167758285 167758285 224734396 282024529 282024529 338899736 395757920 326611213 396450700 476046373 476046358
alpha   32 | 553637343 638162879 638162885 717832478 803558738 908644691 989663396 1071263444 1071263444 1152101103
alpha   42 | 1236782646 1236782646 1320683505 1407872833 1461785701 1592004079 1734206588 1734206580 1872743414 2020248455
alpha   52 | 2020248468 2164934033 2320993592 2886854751 3077098141 3268224073 3268224073 3459036768 3654961190 3654961190
alpha   62 | 3850683551 4050225664 4084781287 4265311456 4443988994 4443988994 4622624479 4801265589 4801265589 4979786283
alpha   72 | 5155280422 5225260991 5418263745 5602958803 5602958803 5787297242 5965118483 5965118483 6142868763 6314212020
alpha   82 | 6495927136 6711723652 6912277426 6912277427 7111248832 7302414590 7302414588 7493448886 7671288528 7962577358
alpha   92 | 7703488886 7405151780 7405151726 7105988137 6774975585 6774975585 6440765154 6032644566
\end{verbatim}
\endgroup

\section*{Disclosure}
Erdit Hoxha is the named contributor. OpenAI Codex (GPT-6),
including parallel agents, generated the arguments, manuscript
and numerical verification code and performed the checks.
Independent human review is pending. The computation certifies
specified inequalities conditional on the analytic reductions
and the arithmetic implementation. The proof has not been
formalized in a proof assistant.

\end{document}